\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\newcommand{\paperTitle}{Faster Linear Programming with \texorpdfstring{$\sqrt{\mathrm{rank}}$}{sqrt(rank)} Linear System Solves}
\newcommand{\paperAuthor}
{Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The author would like to thank Eleanor M. Song for encouraging the author to continue working on this problem. The first version of this draft was completed by September 2, 2026. This is version 3 of this draft. We provide a detailed comparison of the three versions in the Acknowledgments section of this paper.}}

\DeclareMathOperator{\nnz}{nnz}

\DeclareMathOperator{\tr}{tr}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\renewcommand{\d}{\mathop{}\mathrm{d}}

\tikzset{
  lpfig/base/.style={font=\normalsize,line width=.65pt,>=Stealth},
  lpfig/box/.style={draw=lpBlue,fill=lpBlue!5,rounded corners=2pt,
    align=center,inner sep=7pt},
  lpfig/teal/.style={draw=lpTeal,fill=lpTeal!7},
  lpfig/orange/.style={draw=lpOrange,fill=lpOrange!7},
  lpfig/purple/.style={draw=lpPurple,fill=lpPurple!6},
  lpfig/arrow/.style={->,line width=.85pt,draw=lpGray},
  lpfig/emph/.style={->,line width=1.3pt,draw=lpTeal},
  lpfig/note/.style={align=center,text=lpGray},
  lpfig/dot/.style={circle,fill=lpBlue,inner sep=2pt},
  lpfig/tree/.style={draw=lpBlue,fill=white,rounded corners=2pt,
    minimum width=1.25cm,minimum height=.55cm,align=center},
  lpfig/cell/.style={draw=lpGray,minimum width=.8cm,minimum height=.55cm,
    inner sep=2pt,align=center},
  lpfig/title/.style={font=\bfseries,align=center}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{November 29, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
Lee and Sidford~\cite{ls19} showed that the linear program $\min\{c^\top x\ :\ A^\top x=b,\ l\leq x\leq u\}$ over $x\in\R^m$, where $A\in\R^{m\times n}$, can be solved to accuracy $\epsilon$ using $O(\sqrt n\log^{13}m\cdot\log(mU/\epsilon))$ solves of linear systems in $A^\top\mathbf DA$ for positive diagonal matrices $\mathbf D$, where $U$ bounds the magnitudes of the input and of the initial point. Theirs is the first such bound governed by $\mathrm{rank}(A)=n$ rather than by the number of constraints $m$. Song \cite{son19} mentioned that reducing the $\log^{13}m$ factor is an interesting future direction.

Given an interior point and a finite certified magnitude bound $U$, we give an algorithm that  uses $O(\sqrt n\log^{1/2}m\cdot\log(mU/\epsilon))$ solves of such linear systems, improving the Lee--Sidford bound by a factor of $\log^{25/2}m$.

We conjecture that $O(\sqrt n\log(mU/\epsilon))$ such linear-system solves suffice.
\end{abstract}
\newpage
 
\section{Introduction}
\label{sec:intro}

Linear programming has driven the development of algorithmic optimization for
more than seven decades.  Dantzig's simplex method~\cite{d51} moves from
vertex to vertex and remains a foundational practical algorithm.  Its
worst-case running time, however, is exponential: the Klee--Minty family forces
standard pivot rules to visit exponentially many vertices~\cite{km72}.
Khachiyan's ellipsoid method gave the first polynomial-time algorithm for
linear programming~\cite{k79}.  For square instances of dimension $m$
and input bit length $L$, its classical analysis uses $O(m^4L)$ arithmetic
operations.  Karmarkar's projective method then initiated the modern theory of
polynomial-time interior-point algorithms~\cite{k84}, improving this
bound to $O(m^{3.5}L)$ arithmetic operations on $O(L)$-bit numbers.

The interior-point framework was subsequently simplified and generalized by
Newton and path-following methods~\cite{r88,nn94}.
Renegar obtained $\widetilde O(\sqrt m\log(1/\epsilon))$ Newton iterations for
an LP with $m$ inequalities, and Vaidya's volumetric-center method sharpened
the arithmetic complexity to
$O((mn^2+m^{3/2}n)L)$ for $m$ inequalities and $n$
variables~\cite{v89a}.  These developments shifted attention from polynomiality
alone to the cost of the linear algebra performed along a central path.

Modern work accelerates that linear algebra.  Lee and Sidford obtained
$\widetilde O(\sqrt{\operatorname{rank}(A)}\log(1/\epsilon))$ path-following
iterations, each using only $\widetilde O(1)$ linear-system solves
~\cite{ls14,ls19}.  For dense standard-form LPs with $m$ variables, Cohen,
Lee, and Song achieved
$\widetilde{O}(m^\omega+\allowbreak m^{2.5-\alpha/2}
+\allowbreak m^{2+1/6})$
time, which is $\widetilde{O}(m^\omega )$ for the current
matrix-multiplication parameters~\cite{cls19}. Here $\omega$ is the exponent of matrix multiplication;  $\omega =9/4 $~\cite{ope26_omega_upper,ope26_omega_lower} and $\alpha=1/2$~\cite{ope26_alpha_upper,uzn26}. This means that CLS algorithm runs in $m^{9/4}$ time. Brand subsequently
derandomized the Cohen--Lee--Song algorithm while preserving its asymptotic
running time~\cite{b20}.  For tall dense linear programs with $m$
constraints and $n$ variables, Brand, Lee, Sidford, and Song gave a
randomized $\widetilde O(mn+n^3)$-time algorithm~\cite{blss20}. Later, that running time time has been improved to $\widetilde O(mn+n^{2.5})$~\cite{bllsssw21}. Song improved it to $\sqrt{\nnz(A) mn} + n^{9/4}$ \cite{s26_lp}.

\subsection{Our results}
\label{subsec:our_results}

We study the linear program
\begin{equation}
\mathrm{OPT}:=
\min_{\substack{x\in\R^m\ :\ A^\top x=b\\ l_i\leq x_i\leq u_i\ \text{for all }i\in[m]}}
c^\top x ,
\label{eq:intro_lp}
\end{equation}
where $A\in\R^{m\times n}$, $b\in\R^n$, $c\in\R^m$ and
$l,u\in(\R\cup\{-\infty,+\infty\})^m$.  Throughout we assume, as in \cite{ls19},
that $A$ is nondegenerate, meaning that it has full column rank and no zero
row; that $l_i<u_i$ and $(l_i,u_i)\neq\R$ for every $i\in[m]$; and that the
feasible region
$\Omega:=\{x\in\R^m:A^\top x=b,\ l_i\leq x_i\leq u_i\}$
has nonempty interior
$\Omega^\circ:=\{x\in\R^m:A^\top x=b,\ l_i<x_i<u_i\}$.
Assume that $\Omega$ is bounded. The input includes a strictly feasible point
$x_0\in\Omega^\circ$ and a finite certified magnitude bound $U$.
Let $\mathcal S_0$ be the set of distances from $x_0$ to the finite coordinate endpoints,
\[
 \mathcal S_0:=\{x_{0,i}-l_i:l_i> -\infty\}
 \cup\{u_i-x_{0,i}:u_i<+\infty\}.
\]
We require
\begin{equation}\label{eq:input_magnitude}
 U\geq4\max\{1,\|c\|_\infty,\operatorname{diam}_\infty(\Omega),
              \max\mathcal S_0,\max\{s^{-1}:s\in\mathcal S_0\}\}.
\end{equation}
The theorem does not require the algorithm to compute this global bound.
This normalization implies the standard interval-barrier bounds
$\|\phi'(x_0)\|_\infty\leq U$ and
$\sqrt{\phi_i''(x_i)}\geq1/U$ for every $x\in\Omega^\circ$.
As usual, logarithmic factors in asymptotic complexity bounds in this section
are understood to be at least $1$.

Lee and Sidford \cite{ls19} solve Eq.~\eqref{eq:intro_lp} to accuracy $\epsilon$
using $\widetilde O(\sqrt n\log(1/\epsilon))$ iterations, each of which solves a
constant number of linear systems in $A^\top\mathbf DA$ for a positive diagonal
matrix $\mathbf D$.  Theirs is the first method whose iteration count is
governed by $\mathrm{rank}(A)=n$ rather than by the number of variables $m$,
and this distinction is substantive: no known transformation
puts Eq.~\eqref{eq:intro_lp} in standard form without increasing the rank. Written
out, the bound they obtain carries thirteen logarithmic factors,
\[
O(\sqrt n\log^{13}m\cdot\log(\frac{mU}{\epsilon})\cdot\mathcal T_w)\ \text{work}.
\]
The corresponding parallel depth bound has the same thirteen logarithmic
factors, with $\mathcal T_w$ replaced by $\mathcal T_d$, the depth of one
linear-system solve. Song \cite{son19} mentioned that reducing the $\log^{13}m$ factor is an interesting future direction.

We measure work and depth in the exact real-arithmetic model with
bounded-fan-in scalar operations.  Any preprocessing of $A$ is independent
of the input diagonal matrix and right-hand side of a solve.
We state our result as follows.

\begin{theorem}[Linear programming, informal version of Theorem~\ref{thm:main_formal}]
\label{thm:main}
Given $\epsilon\in(0,1)$, a strictly feasible point $x_0\in\Omega^\circ$ of
Eq.~\eqref{eq:intro_lp} and a finite certified bound $U$ satisfying Eq.~\eqref{eq:input_magnitude},
there is a randomized algorithm that outputs $x\in\Omega$ with
$c^\top x\leq\mathrm{OPT}+\epsilon$ with probability at least $2/3$. Let
\[
 T:=\sqrt n\log^{1/2}m
                 \cdot\log(\frac{mU}{\epsilon}).
\]
On every outcome the algorithm uses $O(T)$ linear-system solves,
$O(T\mathcal T_w)$ work and $O(T\mathcal T_d)$ parallel depth,
where $\mathcal T_w\geq\operatorname{nnz}(A)+m$
and $\mathcal T_d\geq1$ are upper bounds on the work and depth of computing
$(A^\top\mathbf DA)^{-1}\mathbf q$ for an input positive diagonal matrix
$\mathbf D\in\R^{m\times m}$ and a vector $\mathbf q\in\R^n$.  The work normalization charges sparse
matrix-vector products and vector operations as well as the solve.
\end{theorem}

The improvement over Lee and Sidford~\cite{ls19} is a factor of
$\log^{25/2}m$. 

We conjecture that $O(\sqrt n\log(mU/\epsilon))$ such linear-system solves suffice.

{\bf Organization of this paper.}
 
Section~\ref{sec:preliminaries} gives the notation and the tools used in the proof.
Sections~\ref{sec:delayed_gram} and~\ref{sec:public_frame} give the data structures for maintaining the delayed Gram matrix and the public frame.
Section~\ref{sec:spectral_prices} gives the data structure for maintaining spectral factors and row prices.
Section~\ref{sec:weighted_right_inverse} gives the data structure for maintaining a weighted right inverse.
Sections~\ref{sec:row_scores} and~\ref{sec:trial_estimates} give the data structures for maintaining the row scores and estimating the matrix terms in trial steps.
Section~\ref{sec:delayed_gram_progress} proves the progress bound for one period.
Section~\ref{sec:path_state} gives the data structure for maintaining the state of the path.
Section~\ref{sec:path_stepper} implements the steps and bounds the cost of an attempt.
Section~\ref{sec:linear_programming} proves Theorem~\ref{thm:main}, including the cases of small rank, small aspect ratio and small solve depth.

\begin{table}[!ht]
\centering
\begin{tabular}{|l|l|l|l|}
\hline
Year & Authors & Reference & Running time \\
\hline
1979 & Khachiyan & \cite{k79} & $m^4$ \\
1984 & Karmarkar & \cite{k84} & $m^{7/2}$ \\
1987 & Vaidya & \cite{v87} & $m^3$ \\
1989 & Vaidya & \cite{v89b} & $m^{5/2}$ \\
2015 & Lee, Sidford & \cite{ls15} & $m^{5/2}$ \\
2019 & Cohen, Lee, Song & \cite{cls19}
  & $m^\omega+m^{5/2-\alpha/2}+m^{2+1/6}$ \\
2019 & Lee, Song, Zhang & \cite{lsz19}
  & $m^\omega+m^{5/2-\alpha/2}+m^{2+1/6}$ \\
2019 & Lee, Sidford & \cite{ls19} & $\sqrt n\mathcal T_w\log^{13}m$ \\
2020 & Brand & \cite{b20}
  & $m^\omega+m^{5/2-\alpha/2}+m^{2+1/6}$ \\
2020 & Brand, Lee, Sidford, Song
  & \cite{blss20} & $mn+n^3$ \\
2021 & Song, Yu & \cite{sy21}
  & $m^\omega+m^{5/2-\alpha/2}+m^{2+1/6}$ \\
2021 & Jiang, Song, Weinstein, Zhang & \cite{jswz21}
  & $m^\omega+m^{5/2-\alpha/2}+m^{2+1/18}$ \\
2021 &  Brand, Lee, Liu, Saranurak,   Sidford, Song, Wang 
  & \cite{bllsssw21} & $mn+n^{5/2}$ \\
2026 & Song & \cite{s26_lp}
  & $m^\omega+m^2$ \\
2026 & Song & \cite{s26_lp}
  & $\sqrt{\nnz(A)mn}+n^{\omega}$ \\
2026 & Song & \cite{s26_lp} & $mn + n^{\omega}$ \\
2026 & This paper & Theorem~\ref{thm:main} & $\sqrt n\mathcal T_w\log^{1/2}m$ \\
\hline
\end{tabular}
\caption{History of linear programming.
Here $m$ is the number of variables and $n$ is the rank of the
equality-constraint matrix $A^\top$. The rows involving $n$ show how the running
time depends on the rank for $n\leq m$. The remaining rows give bounds
for dense instances with $n=\Theta(m)$.
The quantity $\mathcal T_w\geq\nnz(A)+m$ bounds the work of
computing $(A^\top\mathbf D A)^{-1}\mathbf q$ for $A\in\R^{m\times n}$ of full column rank, a positive
diagonal matrix $\mathbf D\in\R^{m\times m}$, and $\mathbf q\in\R^n$.
We omit accuracy-dependent factors, including $\log(mU/\epsilon)$ in the last row.
Matrix multiplication terms allow a factor of $m^{o(1)}$. $\omega=9/4$ and $\alpha=1/2$.}
\label{tab:lp_running_time}
\end{table}

\begin{figure}[!ht]
\centering
\begingroup
\definecolor{lpcurve}{RGB}{204,45,43}
\definecolor{mmcurve}{RGB}{18,113,197}
\definecolor{inkaxis}{RGB}{55,65,78}
\definecolor{inknote}{RGB}{39,45,55}
\definecolor{gridyear}{RGB}{220,226,232}
\definecolor{minoraxis}{RGB}{148,159,170}
\resizebox{\linewidth}{!}{
\begin{tikzpicture}[
  x=1cm,y=1cm,line cap=round,line join=round,
  every node/.style={inner sep=0pt,outer sep=0pt,text=inknote,font=\sffamily\fontsize{7}{8.1}\selectfont},
  series/.style={line width=.65pt},
  lp/.style={series,draw=lpcurve},
  mm/.style={series,draw=mmcurve},
  labelleft/.style={anchor=east,fill=white},
  labelright/.style={anchor=west,fill=white},
  axislabel/.style={text=inkaxis,font=\sffamily\fontsize{7}{8}\selectfont},
  tickyear/.style={text=inkaxis,font=\sffamily\fontsize{6.4}{7.4}\selectfont},
  lead/.style={line width=.33pt,draw=minoraxis},
  declare function={
    yearx(\yr)=0.13*(\yr-1945);
    lowy(\expt)=4.2*(\expt-2);
  }
]
\path[use as bounding box] (-.78,-.51) rectangle (10.92,6.95);

\foreach \yr in {1950,1960,...,2020,2026}{
  \draw[gridyear,line width=.27pt] ({yearx(\yr)},0) -- ({yearx(\yr)},6.49);
}
\foreach \yr in {1945,...,2026}{
  \draw[minoraxis,line width=.24pt] ({yearx(\yr)},0) -- ++(0,-.057);
}
\foreach \yr in {1945,1955,...,2025}{
  \draw[inkaxis,line width=.33pt] ({yearx(\yr)},0) -- ++(0,-.097);
}
\foreach \yr in {1950,1960,...,2020,2026}{
  \draw[inkaxis,line width=.44pt] ({yearx(\yr)},0) -- ++(0,-.139);
  \node[tickyear,anchor=north] at ({yearx(\yr)},-.202) {\yr};
}
\node[tickyear,anchor=north east] at (-.10,-.202) {Year};
\draw[inkaxis,->,line width=.41pt] (0,0) -- (10.84,0);
\draw[inkaxis,->,line width=.41pt] (0,0) -- (0,6.59);
\node[axislabel,anchor=west] at (-.57,6.82) {Exponent};
\foreach \val/\textval in {0/2,2.1/2.5,3.15/2.75,4.2/3,4.91/3.5,5.57/6,6.25/n}{
  \draw[inkaxis,line width=.33pt] (-.065,\val) -- (0,\val);
  \node[axislabel,labelleft] at (-.147,\val) {$\textval$};
}
\draw[inkaxis,line width=.42pt] (-.065,1.05) -- (0,1.05);
\node[labelleft,font=\sffamily\bfseries\fontsize{7.6}{8.2}\selectfont] at (-.147,1.05) {9/4};
\draw[inkaxis!57,dash pattern=on 1.45pt off 1.55pt,line width=.34pt] (0,1.05) -- ({yearx(2026)},1.05);
\foreach \yy in {4.52,5.24,5.91}{
  \draw[white,line width=2pt] (0,\yy-.038) -- (0,\yy+.038);
  \draw[inkaxis,line width=.37pt] (-.061,\yy-.037) -- (.061,\yy+.037);
}

\draw[lp] (7.04,6.23) -- (7.62,6.23);
\fill[lpcurve] (7.33,6.23) circle (1.32pt);
\node[labelright,text=lpcurve] at (7.77,6.23) {Linear programming};
\draw[mm] (7.04,5.84) -- (7.62,5.84);
\fill[mmcurve] (7.33,5.84) circle (1.32pt);
\node[labelright,text=mmcurve] at (7.77,5.84) {Matrix multiplication};

\coordinate (strassen) at ({yearx(1969)},{lowy(2.81)});
\coordinate (pan) at ({yearx(1978)},{lowy(2.79)});
\coordinate (bcrl) at ({yearx(1979)},{lowy(2.78)});
\coordinate (schoenhage) at ({yearx(1981)},{lowy(2.548)});
\coordinate (romani) at ({yearx(1981)},{lowy(2.517)});
\coordinate (cwone) at ({yearx(1981)},{lowy(2.496)});
\coordinate (strassentwo) at ({yearx(1986)},{lowy(2.479)});
\coordinate (cwtwo) at ({yearx(1990)},{lowy(2.376)});
\coordinate (stothers) at ({yearx(2010)},{lowy(2.374)});
\coordinate (williams) at ({yearx(2012)},{lowy(2.373)});
\coordinate (legall) at ({yearx(2014)},{lowy(2.373)});
\coordinate (openai) at ({yearx(2026)},{lowy(2.25)});
\coordinate (dantzig) at ({yearx(1947)},6.25);
\coordinate (khachiyan) at ({yearx(1979)},5.57);
\coordinate (karmarkar) at ({yearx(1984)},4.91);
\coordinate (vaidya) at ({yearx(1989)},{lowy(2.5)});
\coordinate (leeone) at ({yearx(2014)},{lowy(2.5)});
\coordinate (leetwo) at ({yearx(2015)},{lowy(2.5)});
\coordinate (cls) at ({yearx(2019)},{lowy(2.25)});

  \draw[mm] (0,4.2) -| (strassen);
  \fill[mmcurve] (strassen) circle (1.32pt);
  \node[labelleft] at (2.98,3.40) {Strassen '69};
  \draw[mm] (strassen) -| (pan) -| (bcrl) -| (schoenhage) -- (romani);
  \foreach \pt in {pan,bcrl,schoenhage,romani}{\fill[mmcurve] (\pt) circle (1.25pt);}
  \draw[lead] (pan) -- (4.17,3.65);
  \node[labelleft] at (4.13,3.73) {Pan '78};
  \draw[lead] (bcrl) -- (4.53,3.03);
  \node[labelleft] at (4.47,2.97) {BCRL '79};
  \draw[lead] (schoenhage) -- (4.32,2.55) -- (4.15,2.55);
  \node[labelleft] at (4.08,2.55) {Sch\"onhage '81};
  \draw[lead] (romani) -- (4.15,2.21);
  \node[labelleft] at (4.08,2.21) {Romani '81};
  \draw[mm] (romani) -- (cwone);
  \fill[mmcurve] (cwone) circle (1.25pt);
  \draw[lead] (cwone) -- (4.32,1.87) -- (4.15,1.87);
  \node[labelleft] at (4.08,1.87) {Coppersmith--Winograd '81};
  \draw[mm] (cwone) -| (strassentwo);
  \fill[mmcurve] (strassentwo) circle (1.32pt);
  \draw[lead] (strassentwo) -- (5.04,1.58);
  \node[labelleft] at (4.99,1.55) {Strassen '86};
  \draw[mm] (strassentwo) -| (cwtwo);
  \fill[mmcurve] (cwtwo) circle (1.32pt);
  \draw[lead] (cwtwo) -- (5.62,1.21) -- (5.52,1.21);
  \node[labelleft] at (5.45,1.21) {C--W '90};
  \draw[mm] (cwtwo) -| (stothers);
  \fill[mmcurve] (stothers) circle (1.32pt);
  \draw[lead] (stothers) -- (8.08,1.26) -- (7.98,1.26);
  \node[labelleft] at (7.91,1.26) {Stothers '10};
  \draw[mm] (stothers) -| (williams);
  \fill[mmcurve] (williams) circle (1.32pt);
  \draw[lead] (williams) -- (8.08,.87) -- (7.98,.87);
  \node[labelleft,inner sep=.55pt] at (7.93,.87) {Williams '12};
  \draw[mm] (williams) -- (legall);
  \fill[mmcurve] (legall) circle (1.32pt);
  \draw[lead] (legall) -- (8.08,.50) -- (7.98,.50);
  \node[labelleft] at (7.91,.50) {Le Gall '14};
  \draw[mm] (legall) -| (openai);
  \fill[mmcurve] (openai) circle (1.65pt);
  \draw[mmcurve,line width=.39pt] (openai) -- (10.24,.70);
  \node[labelleft,text=mmcurve,font=\sffamily\bfseries\fontsize{7.3}{8.2}\selectfont] at (10.58,.50) {OpenAI '26};
  \fill[lpcurve] (dantzig) circle (1.38pt);
  \node[labelright] at (.39,6.47) {Dantzig '47};
  \draw[lp] (dantzig) -| (khachiyan);
  \fill[lpcurve] (khachiyan) circle (1.38pt);
  \node[labelright] at (4.56,5.78) {Khachiyan '79};
  \draw[lp] (khachiyan) -| (karmarkar);
  \fill[lpcurve] (karmarkar) circle (1.38pt);
  \node[labelright] at (5.21,5.13) {Karmarkar '84};
  \draw[lp] (karmarkar) -| (vaidya);
  \fill[lpcurve] (vaidya) circle (1.38pt);
  \node[labelright] at (5.84,2.39) {Vaidya '89};
  \draw[lp] (vaidya) -- (leetwo);
  \foreach \pt in {leeone,leetwo}{\fill[lpcurve] (\pt) circle (1.35pt);}
  \draw[lead] (leeone) -- (8.78,2.43);
  \draw[lead] (leetwo) -- (8.93,2.43);
  \node[labelleft] at (9.42,2.59) {Lee--Sidford '14, '15};
  \draw[lp] (leetwo) -| (cls);
  \fill[lpcurve] (cls) circle (1.72pt);
  \draw[lpcurve,line width=.39pt] (9.62,2.1) -- (9.96,2.83) -- (9.96,3.11);
  \node[labelleft,text=lpcurve,font=\sffamily\bfseries\fontsize{7.3}{8.2}\selectfont] at (10.06,3.55) {Cohen--Lee--Song '19};
  \node[labelleft,font=\sffamily\fontsize{6.6}{7.5}\selectfont] at (9.90,3.22) {with 2026 bounds};
\end{tikzpicture}
}
\endgroup
\caption{With $\omega\le 9/4$ (OpenAI, 2026) and $\alpha\ge 1/2$ (Uzna\'nski, 2026), the CLS 2019 bound gives $9/4$.}
\label{fig:lp_matrix_multiplication_timeline}
\end{figure}
\section{Preliminaries}
\label{sec:preliminaries}

\subsection{Basic notation}
\label{subsec:basic_notation}

For a positive integer $d$, write $[d]:=\{1,\ldots,d\}$.  All vectors are
column vectors. $e_i$ denotes the $i$-th standard basis vector, and $\mathbf1$
denotes the all-ones vector of the dimension determined by context.  For
$x\in\R^d$, write $\|x\|_1:=\sum_{i=1}^d|x_i|$,
$\|x\|_2:=(\sum_{i=1}^d x_i^2)^{1/2}$, and
$\|x\|_\infty:=\max_{i\in[d]}|x_i|$.  The Euclidean inner product is
$\langle x,y\rangle:=x^\top y$.

For a matrix $M$, the symbols $M^\top$, $M^{-1}$, and $M^\dagger$ denote its
transpose, its inverse when it is nonsingular, and its Moore--Penrose
pseudoinverse, respectively.  A superscript $+$ is instead reserved for an
updated quantity.  The identity matrix $I$ always has the dimension determined
by context.  For symmetric matrices, $M\succeq N$ means that $M-N$ is positive
semidefinite.  If $M\succeq0$, then $M^{1/2}$ denotes its positive
semidefinite square root.  Negative powers are used only when the relevant
matrix is positive definite.  Given vector norms $\|\cdot\|_a$ and
$\|\cdot\|_b$, the induced operator norm is
$\|M\|_{a\to b}:=\sup_{x\neq0}\|Mx\|_b/\|x\|_a$.

For a vector $x$, $\operatorname{Diag}(x)$ is the diagonal matrix with diagonal
$x$.  For a square matrix $M$, $\operatorname{diag}(M)$ is its diagonal vector.
We use $\odot$ and $\circ$ for the coordinatewise and Hadamard products,
respectively.  Vector inequalities are coordinatewise, as are vector products,
quotients, powers, square roots, exponentials, and logarithms.

For a positive vector $w$, write $W:=\operatorname{Diag}(w)$ and define
\[
 \langle y,z\rangle_w:=y^\top Wz,\qquad
 \|y\|_w:=\sqrt{\langle y,y\rangle_w}.
\]
For a self-adjoint operator $Q$ in this inner product, $Q\succeq_w0$
means $\langle y,Qy\rangle_w\geq0$ for every $y$.
Write $\|M\|_{\mathrm F}:=(\sum_{i,j}M_{ij}^2)^{1/2}$ and
$\|M\|_{\mathrm{op}}:=\|M\|_{2\to2}$.  All logarithms are natural.
For a sufficiently large absolute integer $m_0$, define
\[
 m_*:=\max\{m,m_0\},\qquad \ell:=\log(4m_*),\qquad
 \kappa:=\log(emU/\epsilon).
\]
Thus $\ell=O(\kappa)$ and $\ell=\Theta(\log(4m))$ uniformly in $m$.
Only the numerical parameters use $m_*$. The matrix and all row
indices keep their original dimensions.
In local estimates $c,C$ denote positive absolute constants that may
change from line to line.  An entrywise $O$ bound on a vector controls
the absolute value of each coordinate.

\subsection{Permitted systems}
\label{subsec:permitted_systems}

\begin{definition}[Permitted systems]
\label{def:permitted_systems}
A \emph{permitted system} is a solve in $A^\top\mathbf DA$ for a
positive diagonal matrix $\mathbf D$ and one right-hand side.
A running time of $O(T)$ means $O(T\mathcal T_w)$ work and
$O(T\mathcal T_d)$ parallel depth, with $\mathcal T_w,\mathcal T_d$
as in Theorem~\ref{thm:main}.
We count a system separately for each right-hand side.
We count scalar barrier operations, logarithms, exponentials,
square roots, comparisons and independent standard Gaussian
draws in the exact real-arithmetic model of Subsection~\ref{subsec:our_results}.
\end{definition}

When $\mathcal T_d=\Omega(\ell)$, a sparse product or a constant number of vector operations and reductions takes $O(1)$ time in Definition~\ref{def:permitted_systems}.
Throughout, $[v]_+:=\max\{v,0\}$ and $(v)_+$ have the same meaning.

\subsection{Projection scores}
\label{subsec:projection_scores}

\begin{definition}[Projection scores]
\label{def:projection_scores}
Let $a_{[i]}^\top$ be row $i$ of $A$ in Eq.~\eqref{eq:intro_lp}.
For a diagonal matrix $D$ with $A^\top D^2 A$ invertible, define
\[
 \begin{aligned}
 M(D)&:=A^\top D^2 A, &P(D)&:=DA M(D)^{-1}A^\top D,\\
 \sigma(D)&:=\operatorname{diag}(P(D)), &q_i(D)&:=a_{[i]}^\top M(D)^{-1}a_{[i]} .
 \end{aligned}
\]
Write $V:=DA M(D)^{-1/2}$ and $P:=P(D)$.
\end{definition}

\begin{lemma}[Diagonal entries]
\label{lem:score_diagonal}
For the scores $q_i(D),\sigma_i(D)$ of Definition~\ref{def:projection_scores}, $q_i(D)>0$ and
$\sigma_i(D)=D_{ii}^2q_i(D)$ for every $i\in[m]$.
\end{lemma}
\begin{proof}
Let $D$ be diagonal with $M(D):=A^\top D^2A$ invertible. Let $V:=DA M(D)^{-1/2}$,
$P:=VV^\top$, $\sigma(D):=\operatorname{diag}(P)$ and
$q_i(D):=a_{[i]}^\top M(D)^{-1}a_{[i]}$ as in Definition~\ref{def:projection_scores}.
Since $M(D)\succ0$ and $a_{[i]}\ne0$, we have $q_i(D)>0$. Taking the $i$th diagonal entry of $P$ gives $\sigma_i(D)=D_{ii}^2q_i(D)$.
\end{proof}

\begin{lemma}[Diagonal compression]
\label{lem:diagonal_compression}
Let $V,P$ be as in Definition~\ref{def:projection_scores} and $C:=V^\top\operatorname{Diag}(y)V$ for $y\in\R^m$. Then $\|C\|_{\mathrm F}^2=y^\top(P\circ P)y$, $0\preceq P\circ P\preceq\operatorname{Diag}(\sigma(D))$ and $\|C\|_{\mathrm F}\le\sum_i\sigma_i(D)|y_i|$.
\end{lemma}
\begin{proof}
Set $v_i:=V^\top e_i$. By Lemma~\ref{lem:score_diagonal}, $\|v_i\|^2=\sigma_i(D)$.
Since $V^\top V=I$ and $P=VV^\top$, we have $P^2=P$ and
\[
 \begin{aligned}
 \|V^\top\operatorname{Diag}(y)V\|_{\mathrm F}^2
 &=\sum_{i,j} y_i y_j (v_i^\top v_j)^2
 =y^\top(P\circ P)y\\
 &\leq\frac{1}{2}\sum_{i,j}(y_i^2+y_j^2)P_{ij}^2
 =\sum_i y_i^2\sigma_i(D),
 \end{aligned}
\]
where the first step expands the squared norm of $\sum_i y_i v_i v_i^\top$,
the second uses $v_i^\top v_j=P_{ij}$, the third uses
$2y_i y_j\leq y_i^2+y_j^2$ and the last uses
$\sum_j P_{ij}^2=P_{ii}$.
The triangle inequality and
$\|v_i v_i^\top\|_{\mathrm F}=\sigma_i(D)$ give the last bound.
\end{proof}

\subsection{Interval barriers and centrality}
\label{subsec:centrality_prelim}

\begin{definition}[Interval barriers]
\label{def:interval_barriers}
For the coordinate intervals $(l_i,u_i)$ of Eq.~\eqref{eq:intro_lp},
we use the interval barriers of Lee and Sidford~\cite{ls19}.
On a lower half-line define $\phi_i(x_i):=-\log(x_i-l_i)$ and on an
upper half-line define $\phi_i(x_i):=-\log(u_i-x_i)$. Define $c_i^b:=0$
on either half-line. On a finite interval define
\[
 c_i^b:=\frac{\pi}{u_i-l_i},\qquad
 \phi_i(x_i):=-\log\cos(c_i^b(x_i-(l_i+u_i)/2)).
\]
\end{definition}

\begin{definition}[Barrier scales and weighted projection]
\label{def:barrier_scales_projection}
For $x_i\in(l_i,u_i)$, $i\in[m]$, define
\[
 s_i:=1/\sqrt{\phi_i''(x_i)},\quad
 \zeta_i:=s_i\phi_i'(x_i),\quad Z:=\operatorname{Diag}(\zeta),\quad A_x:=\operatorname{Diag}(s)A .
\]
For $w>0$ define the weighted projection
\[
 \Pi:=W^{-1}A_x(A_x^\top W^{-1}A_x)^{-1}A_x^\top .
\]
\end{definition}

\begin{definition}[Centrality residual]
\label{def:centrality_residual}
For an active cost vector $c_{\rm path}$, a path parameter $t>0$,
a positive weight vector $w$ and a multiplier $\pi_*\in\R^n$, define
\[
 r:=s(tc_{\rm path}-A\pi_*)/w+\zeta,\qquad X:=\|r\|_\infty .
\]
The multiplier is part of the state. At every step we have
\begin{equation}
\label{eq:stationarity}
 tc_{\rm path}-A\pi_*=W\operatorname{Diag}(s)^{-1}(r-\zeta) .
\end{equation}
\end{definition}

\begin{lemma}[Barrier derivatives]
\label{lem:interval_scales}
For the barrier $\phi_i$ of Definition~\ref{def:interval_barriers}, $\phi_i''=(c_i^b)^2+(\phi_i')^2$, $|\zeta_i|\le1$, $s_i'=-\zeta_i$ and $\zeta_i'=(1-\zeta_i^2)/s_i$ on $(l_i,u_i)$.
\end{lemma}
\begin{proof}
For $i\in[m]$ let $\phi_i$ and $c_i^b$ be the interval barrier and its constant
from Definition~\ref{def:interval_barriers}. For $x_i\in(l_i,u_i)$ let
$s_i:=1/\sqrt{\phi_i''(x_i)}$ and $\zeta_i:=s_i\phi_i'(x_i)$ as in
Definition~\ref{def:barrier_scales_projection}.
For the distance $d_i$ to the nearest finite endpoint on a half-line, we have $s_i=d_i$ and $\zeta_i=-1$ at a lower
bound and $\zeta_i=1$ at an upper bound. On a finite interval define
$\theta_i:=c_i^b(x_i-(l_i+u_i)/2)$.
We have
\[
 \phi_i'(x_i)=c_i^b\tan\theta_i,\qquad
 \phi_i''(x_i)=(c_i^b)^2/\cos^2\theta_i,\qquad
 s_i=\cos\theta_i/c_i^b,\qquad \zeta_i=\sin\theta_i,
\]
where the first two equations follow by differentiating $-\log\cos\theta_i$
with $\theta_i'=c_i^b$. The third follows from $\cos\theta_i>0$
and the definition of $s_i$, and the fourth from $\zeta_i=s_i\phi_i'$
in Definition~\ref{def:barrier_scales_projection}.
These formulas give the claimed identities by differentiation.
\end{proof}

\begin{lemma}[Distance to an endpoint]
\label{lem:endpoint_distance}
Let $d_i$ be the distance from $x_i$ to the nearest finite endpoint. Then $2d_i/\pi\le s_i\le d_i$ and $d_i\le U$ on $\Omega^\circ$. At $x_0$, $\|\phi^{\prime}(x_0)\|_\infty\le U$.
\end{lemma}
\begin{proof}
On a half-line $s_i=d_i$. On a finite interval let $\theta_i:=c_i^b(x_i-(l_i+u_i)/2)$. Since $c_i^bs_i=\cos\theta_i$ and
$\cos\theta_i=\sin(c_i^b d_i)$ and $0\le c_i^b d_i\le\pi/2$,
the bounds on $s_i$ follow from $2v/\pi\le\sin v\le v$ on this
interval. For $x\in\Omega^\circ$ the distance to a finite endpoint is at most its value
at $x_0$ plus $\|x-x_0\|_\infty$, hence at most $U$.
At $x_0$ we have $d_i\ge4/U$ by the assumption on $U$, so
$|\phi_i'(x_{0,i})|\le1/s_i(x_{0,i})\le\pi U/8\le U$.
\end{proof}

\begin{lemma}[Weighted projections]
\label{lem:centrality_projection}
For $A_x:=\operatorname{Diag}(s)A$ and $\Pi$ as in Definition~\ref{def:barrier_scales_projection}, $\Pi$ and $I-\Pi$ are the $w$-orthogonal projections onto $\operatorname{im}(W^{-1}A_x)$ and $\ker(A_x^\top)$, respectively.
\end{lemma}
\begin{proof}
For $w>0$ let $W:=\operatorname{Diag}(w)$, $A_x:=\operatorname{Diag}(s)A$ and
$\Pi:=W^{-1}A_x(A_x^\top W^{-1}A_x)^{-1}A_x^\top$ as in
Definition~\ref{def:barrier_scales_projection}.
For every $y\in\R^m$, $\Pi y$ is in the column space of
$W^{-1}A_x$ and $y-\Pi y\in\ker(A_x^\top)$. These subspaces are
$w$-orthogonal since $\langle W^{-1}A_x v,z\rangle_w=v^\top A_x^\top z$.
\end{proof}

\begin{lemma}[Projection cost]
\label{lem:centrality_projection_time}
Either projection in Lemma~\ref{lem:centrality_projection} takes one permitted system and $O(\nnz(A)+m)$ extra work.
\end{lemma}
\begin{proof}
We have $A_x^\top W^{-1}A_x=A^\top\operatorname{Diag}(s^2/w)A$.
The remaining operations are two sparse products and diagonal
scalings, and one subtraction for $I-\Pi$.
\end{proof}

\subsection{Sorting networks}
\label{subsec:sorting_networks}

\begin{lemma}[Ajtai, Koml\'os and Szemer\'edi~\cite{aks83}]
\label{lem:sorting_network}
There is a sorting network for $N$ keys using $O(\log(2N))$
layers of disjoint comparisons.
\end{lemma}

\subsection{A fixed point theorem}
\label{subsec:fixed_point_theorem}

\begin{lemma}[Brouwer, Satz 4 of {\cite{br11}}]
\label{lem:brouwer}
Every continuous map of a nonempty compact convex set in a
finite-dimensional Euclidean space into itself has a fixed point.
\end{lemma}

\newcommand{\op}{\mathrm{op}}
\newcommand{\F}{\mathrm F}
\newcommand{\diag}{\operatorname{Diag}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\pa}{\partial}
\newcommand{\calA}{\mathcal A}

\subsection{Matrix multiplication and the volumetric barrier}
\label{subsec:matrix_and_volume_tools}

\begin{lemma}[Matrix multiplication]
\label{lem:bilinear_product}
Real $b\times b$ multiplication has bilinear rank $r<b^{19/8}$ for some fixed integers $b\ge2$ and $r$.
\end{lemma}
\begin{proof}
Let $R(b)$ denote the bilinear rank of real $b\times b$
matrix multiplication. By Alman and Vassilevska
Williams~\cite[Sections~1 and~2.5]{av21}, we have
\[
  \inf_{b\ge 2}\log_b R(b)
  =\omega_{\mathbb R}<2.37286<19/8.
\]
Thus there is a fixed integer $b\ge 2$ such that
$r:=R(b)<b^{19/8}$.
\end{proof}

We use the volumetric barrier of Vaidya~\cite{v89a}.
For the cutting plane method and its central cut variant see
Bubeck~\cite[Section~2.3]{bub15} and Anstreicher~\cite{ans98}, respectively.

\begin{definition}[Volumetric barrier]
\label{def:volumetric_rows}
Let $a_i\in\R^n$ span $\R^n$ and let $a_i^\top y<\beta_i$ for every $i$.
Set
\[
 \begin{gathered}
 s_i:=\beta_i-a_i^\top y,\qquad b_i:=a_i/s_i,\qquad
 B:=(b_i^\top)_i,\qquad H:=B^\top B,\\
 V(y):=\tfrac12\log\det H,\qquad
 \sigma_i:=b_i^\top H^{-1}b_i,\qquad K:=B^\top\diag(\sigma)B .
 \end{gathered}
\]
\end{definition}

\begin{lemma}[Bubeck {\cite[Eqs.~(2.9) and~(2.10)]{bub15}}]
\label{lem:volumetric_gradient}
For $V(y):=\tfrac12\log\det H$ as in Definition~\ref{def:volumetric_rows}, $\nabla V(y)=B^\top\sigma$ and $\nabla^2 V(y)\succeq K$.
\end{lemma}

\subsection{The virtual point and the delayed path}
\label{subsec:delayed_path_parameters}

\begin{definition}[Virtual point]
\label{def:virtual_point}
Let $\phi_i$ and $c_i^b$ be the barrier and constant for $(l_i,u_i)$
from Definition~\ref{def:interval_barriers}. For $w>0$ and slacks $z$ define
$\bar x:=\bar x(w,z)$ by
\[
 \phi_i'(\bar x_i)=-z_i/w_i.
\]
We require $z_i>0$ on a lower half-line and $z_i<0$ on an upper
half-line. Define
\[
 k_i:=\sqrt{z_i^2+(c_i^b w_i)^2},\qquad
 s_i:=w_i/k_i,\qquad \zeta_i:=-z_i/k_i,\qquad
 \beta_i:=1-\zeta_i^2.
\]
The sign conditions and the range of $\phi_i'$ give a unique point.
By Lemma~\ref{lem:interval_scales}, $s_i=1/\sqrt{\phi_i''(\bar x_i)}$
and $\zeta_i=s_i\phi_i'(\bar x_i)$.
\end{definition}

\begin{definition}[Parameters of the delayed path]
\label{def:delayed_parameters}
For the delayed path define
\[
 R:=C_\lambda\ell,\qquad D:=\sqrt R,\qquad h:=a^2/D,
\]
where $C_\lambda$ is sufficiently large and $a>0$ is sufficiently small.
We use the delayed path on the branch
\[
 m\ge m_0,\qquad n\ge C_n R,\qquad m\ge nR^{C_m},\qquad
 \mathcal T_d=\Omega(R).
\]
We measure running time as in Definition~\ref{def:permitted_systems}.
One permitted solve together with $O(\mathcal T_w)$ work and
$O(\mathcal T_d)$ parallel depth takes $O(1)$ time.
A step has duration $0<t\le h$. A period ends at the first step
for which the accumulated duration reaches $D$, with a possible
shorter period at termination.
\end{definition}

\subsection{The state}
\label{subsec:delayed_state}

\begin{definition}[State of the delayed path]
\label{def:delayed_state}
Let $R:=C_\lambda\ell$, $D:=\sqrt R$ and $h:=a^2/D$, and assume the size
and depth bounds of Definition~\ref{def:delayed_parameters}. Intersect each interval
with $[x_{0,i}-U/2,x_{0,i}+U/2]$ and retain the notation $l_i,u_i$.
For a cost $\tilde c$, $r>0$, a multiplier $\pi$ and weights $w>0$,
define $z:=r\tilde c-A\pi$. On these intervals let $c_i^b:=\pi_{\rm circ}/(u_i-l_i)$
and let $\bar x$, $k_i$, $\zeta_i$ and $\beta_i$ be the virtual point, row scales
and coefficients determined by $w,z$ in Definition~\ref{def:virtual_point}.
For $G\succ0$ and row $a_i^\top$ of $A$, define
\[
 \begin{gathered}
 M:=A^\top\diag(w/k^2)A,\qquad e:=A^\top\bar x-b,\qquad
 W:=G^{-1/2}M G^{-1/2}-I,\\
 u_i':=M^{-1/2}a_i/k_i,\qquad v_i:=G^{-1/2}a_i/k_i .
 \end{gathered}
\]
\end{definition}

\begin{definition}[Spectral energy]
\label{def:spectral_energy}
Fix $\rho:=.01$, $H:=L^2$ with $L$ a sufficiently large constant,
$K\ge10$ fixed, and $\theta,\xi>0$ small. Set
\[
 X:=W/\omega,\qquad A_\sigma:=I-\sigma X,\quad
 B_X:=X^2(I+\omega X)^{-2},\quad Y_\sigma:=B_X A_\sigma^{-1}
 \quad(\sigma=\pm1)
\]
for $-\omega I\prec W\prec\omega I$, where $\omega>0$ is a
sufficiently small fixed constant. We use $\sigma$ locally for
a sign when it occurs as a subscript. Define
\[
\begin{gathered}
 B_m:=Y_+^2+Y_-^2,\qquad P:=(W+Y_+^2-Y_-^2)/D,\qquad
 Q:=P-\rho |P|,\\
 f(\omega x):=\frac{4x^5}{D(1+\omega x)^4(1-x^2)^2},\qquad
 \psi(w):=\frac{w^2}{2D}+\int_0^w f(z)\d z,\\
 j(w):=(1-\rho\operatorname{sign}(w))\psi(w),\qquad E_m:=\tr[j(W)]/2 .
\end{gathered}
\]
\end{definition}

\begin{definition}[Residual function]
\label{def:residual_function}
For the vector residual use $l:=\xi/L$ and constants $C_0$ large
after $l$ and $\Lambda$ large after $C_0$. Define
\[
\begin{gathered}
 N(s):=\min\{(1+D|s|)^{9/8},D(1+|s|)^{9/8}\},\\
 S_B(0):=0,\qquad S_B'(x)=\min\{C_0 N(S_B(x))/D,\Lambda D\},
 \qquad F_B(x):=\int_0^x S_B(z)\d z .
\end{gathered}
\]
\end{definition}

\begin{definition}[Row residual and energy]
\label{def:residual_energy}
Let $l:=\xi/L$, let $S_B$ be the residual function and let
$F_B(x):=\int_0^x S_B(z)\d z$ as in Definition~\ref{def:residual_function}.
Let $x_v$ denote the stored approximation to the virtual point
$\bar x$ of Definition~\ref{def:virtual_point}. Store $r^e$ satisfying
\[
 |r_i^e|\le l,\qquad
 A^\top\diag(w/k)r^e=A^\top x_v-b .
\]
Let $U_e$ have rows $(u_i')^\top$, write $\|s\|_w^2:=\sum w_i s_i^2$ and define
\[
\begin{gathered}
 s_i:=S_B(r_i^e),\qquad Y:=U_e^\top\diag(w)s,\qquad
 \Pi:=U_e U_e^\top\diag(w),\\
 E_e:=\sum_i w_i F_B(r_i^e),\qquad E:=E_m+H E_e .
\end{gathered}
\]
\end{definition}

\begin{lemma}[Residual functions]
\label{lem:slope_evaluation}
Evaluating $S_B,F_B$ of Definition~\ref{def:residual_function} takes $O(1)$ operations.
For $|z|\ge l/2$ we have
$F_B(z)\ge\Lambda D z^2/8$ and $|S_B(z)|\ge\Lambda D|z|/2$.
\end{lemma}
\begin{proof}
The scalar equation has an odd solution, increasing on the real line
and convex on the positive half. Until reaching slope $\Lambda D$
on the positive half, the distance traveled is at most
\[
 \frac{D}{C_0}\int_0^\infty
 ((1+Ds)^{-9/8}+D^{-1}(1+s)^{-9/8})\d s
 =16/C_0 .
\]
For the two terms of the minimum defining $N$, the only possible
switch on this half occurs at $1+Ds=D^{8/9}(1+s)$.
On either piece both integrals for the position and energy as
functions of $s$ are elementary powers, using the reciprocal of
the slope and $s$ times this reciprocal. The position can be
inverted by taking a power. The remaining part has constant slope.
This proves the operation bound and, by $16/C_0\le l/4$, both
lower estimates for $|z|\ge l/2$.
\end{proof}

\begin{lemma}[Residual step]
\label{lem:residual_slope}
Let $s:=S_B(z)$ as in Definition~\ref{def:residual_function}. For $|d|(1+D|s|)^{1/8}\le\eta_{\rm tr}$ with small fixed $\eta_{\rm tr}>0$, $1+D|S_B(z+d)|\le2(1+D|s|)$ and $F_B(z+d)-F_B(z)-sd\le CN(s)d^2/D$.
\end{lemma}
\begin{proof}
The function $(1+D|S_B(z)|)^{-1/8}$ is $C_0/8$-Lipschitz by the first term
in $N$. This gives the factor two throughout the stated interval
for small enough $\eta_{\rm tr}$. The factor two also holds for
$1+|S_B|$, so integrating the upper bound on $S_B'$ gives the
Taylor estimate.
\end{proof}

\begin{lemma}[Projection identities]
\label{lem:projection_identities}
For $u_i',v_i,s$ of Definitions~\ref{def:delayed_state}--\ref{def:residual_energy},
$\sum_iw_i u_i'(u_i')^\top=I$ and $\sum_iw_iv_iv_i^\top=I+W$. Also $\Pi$ is $w$-orthogonal and $\|Y\|=\|\Pi s\|_w\le\|s\|_w$.
\end{lemma}
\begin{proof}
Let $u_i':=M^{-1/2}a_i/k_i$, $v_i:=G^{-1/2}a_i/k_i$ and $W:=G^{-1/2}MG^{-1/2}-I$
as in Definition~\ref{def:delayed_state}. Let $P,Q$ be the spectral matrices of
Definition~\ref{def:spectral_energy}, and let $s_i:=S_B(r_i^e)$, $Y:=U_e^\top\diag(w)s$,
$\Pi:=U_e U_e^\top\diag(w)$ and $E:=E_m+H E_e$ as in
Definitions~\ref{def:residual_function} and~\ref{def:residual_energy}.
The two sums follow by congruence of $M$ with $M^{-1/2}$ and $G^{-1/2}$.
Since $U_e^\top\diag(w)U_e=I$, we have $\Pi^2=\Pi$ and $\Pi^\top\diag(w)=\diag(w)\Pi$. Thus $\Pi$ is $w$-orthogonal. Since $\Pi s=U_eY$, we obtain $\|\Pi s\|_w^2=Y^\top U_e^\top\diag(w)U_eY=\|Y\|^2\le\|s\|_w^2$ by orthogonality.
\end{proof}

\begin{lemma}[Energy bounds]
\label{lem:energy_comparison}
Let $E:=E_m+HE_e$ as in Definition~\ref{def:residual_energy}. For $P=\psi'(W)$ and $Q=j'(W)$ we have $\|W\|_\F^2/(10D)+H\|s\|_w^2/(2\Lambda D)\le E\le CD(\|P\|_\F^2+H\|s\|_w^2)$.
\end{lemma}
\begin{proof}
The function $f$ has the
sign of its argument and is increasing by differentiation. Subtracting
the two scalar squares gives $f(W)=(Y_+^2-Y_-^2)/D$. Thus
$w^2/(2D)\le\psi(w)\le w\psi'(w)\le D\psi'(w)^2$.
Summing gives the bounds for $E_m$.
The second derivative of $F_B$ lies in $[C_0/D,\Lambda D]$.
We have
\[
 S_B(z)^2/(2\Lambda D)\le F_B(z)\le D S_B(z)^2/(2C_0),
\]
where the first bound follows by evaluating the upper quadratic model at
$z-S_B(z)/(\Lambda D)$ and using $F_B\ge0$. The second follows by
completing the square in $F_B(z)\le zS_B(z)-C_0z^2/(2D)$,
the lower quadratic estimate evaluated at zero.
Multiply by $w_i$ and sum to obtain the bounds for $E_e$.
\end{proof}

\begin{lemma}[Spectral norms]
\label{lem:spectral_bounds}
If $-\omega I\prec W\prec\omega I$ and $E\le KD$ as in Definitions~\ref{def:spectral_energy} and~\ref{def:residual_energy}, then $\|X\|_\F\le CD$, $\|A_\sigma^{-1}\|_{\op}\le CD^2$ and $p:=\|P\|_\F\le CD^3$, with $C$ depending on $\omega,K$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:energy_comparison} gives $\|X\|_\F\le CD$ since $W=\omega X$.
For $|x|\ge1/2$,
$\operatorname{sign}(x) f(\omega x)$ is comparable to
$1/(D(1-|x|)^2)$. Integrating gives the bound on
$\|A_\sigma^{-1}\|_{\op}$ at energy $KD$.
On $|x|\le1/2$, $|\psi'(\omega x)|\le C|x|/D$ by bounded denominators. On $|x|>1/2$ the Euclidean norm is bounded by the sum of absolute values.
There $|\psi'|\le CD^3$ pointwise but also
$\sum |\psi'|\le C D^3$, since the sum of $1/(1-|x|)$ there
is $O(D^2)$ by the same integral bound. This proves the bound on
$p$.
\end{proof}

\begin{lemma}[Spectral comparison]
\label{lem:spectral_order}
Under the spectral and energy hypotheses of Lemma~\ref{lem:spectral_bounds}, $X^2 A_\sigma^{-2}\preceq C(X^2+B_m)\preceq C'D|P|$ and $A_\sigma^{-2}\preceq C(I+D|P|)$, with constants depending on $\omega,K$.
\end{lemma}
\begin{proof}
For $|x|\le1/2$ use $|\psi'(\omega x)|\ge\omega |x|/D$
and bounded denominators to get both matrix inequalities. For $|x|>1/2$ use $D|\psi'(\omega x)|\asymp(1-|x|)^{-2}$ as in Lemma~\ref{lem:spectral_bounds}.
\end{proof}

\begin{lemma}[Spectral squares]
\label{lem:spectral_frobenius}
For $E\le KD$ and $p:=\|P\|_\F$ as in Lemma~\ref{lem:spectral_bounds}, both signs satisfy $\|Y_\sigma\|_\F^2+\|X A_\sigma^{-1}\|_\F^2\le C D^2(1+p)$.
\end{lemma}
\begin{proof}
On $|x|\le1/2$ each squared summand is $O(x^2)$, with sum $O(D^2)$. There are $O(D^2)$ other eigenvalues by $\|X\|_\F\le CD$. Lemma~\ref{lem:spectral_order} bounds their contribution by $CD\sum_{|x|>1/2}|\psi'(\omega x)|\le CD^2p$ by Cauchy--Schwarz.
\end{proof}

\begin{definition}[Coordinates and row scores]
\label{def:delayed_coordinates}
For row scales $k_i$ and Gram matrices $M,G$, let $u_i':=M^{-1/2}a_i/k_i$
and $v_i:=G^{-1/2}a_i/k_i$ as in Definition~\ref{def:delayed_state}.
A primal matrix $B_o$ and an inverse matrix $C_o$ in the original
coordinates are represented, respectively, by
\[
 B:=G^{-1/2}B_oG^{-1/2},\qquad C:=G^{1/2}C_oG^{1/2}.
\]
Write $X:=W/\omega$ without a subscript. For row $i$ store a log estimate $l_i'$ and set
\[
 q_i:=a_i^\top G^{-1}a_i,\qquad \widehat q_i:=\exp(l_i'),\qquad
 h_i^G:=q_i/k_i^2,\qquad \widehat h_i:=\widehat q_i/k_i^2 .
\]
The row is active if $\widehat h_i\ge(1-\rho/8)H$.
For nonnegative increments $X_i$ define
\[
 C_X:=\sum_i X_i v_i v_i^\top,\qquad
 b_X:=\sum_i X_i\zeta_i u_i' .
\]
\end{definition}

\begin{definition}[Relative Gram matrices]
\label{def:relative_gram_matrices}
Start with $G=M$. End each period when its duration first reaches $D$, allowing a shorter final period as in Definition~\ref{def:delayed_parameters}.
Consider a prefix of committed steps followed by at most one
tentative step. At step $j$ write $G_j,M_j$ for the input matrices
and $M_{j+1}$ for the new diagonal Gram matrix. Define
\[
 B_j(N):=G_j^{-1/2}NG_j^{-1/2}-I .
\]
\end{definition}

\begin{definition}[Prefixes of Gram updates]
\label{def:gram_prefix}
For a prefix of committed steps followed by at most one tentative step, let
$B_j(N):=G_j^{-1/2}NG_j^{-1/2}-I$ as in Definition~\ref{def:relative_gram_matrices}.
Require the following bounds.
\begin{itemize}
\item[(a)] Each period contains $O(R)$ steps. The initial list and
all insertions for the primal correction $Z_{\rm p,o}$ use $O(R)$
columns in total per period, including any endpoint query.
\item[(b)] For $N=M_j,M_{j+1}$ we have
$\|B_j(N)\|_{\op}\le1/2$ and $\|B_j(N)\|_\F=O(D)$.
\item[(c)] In each period $\sum_j\|B_j(G_{j+1})\|_\F=O(D)$,
where the sum includes only steps $j$ for which $j+1$ is also
a step input in the prefix.
\end{itemize}
\end{definition}

\section{Data structure for maintaining the delayed Gram matrix}
\label{sec:delayed_gram}

\subsection{Main result}
\label{subsec:delayed_gram_main_result}

We present the main data-structure in this Section.

\begin{theorem}[\textnormal{\textsc{MaintainGram}}]
\label{thm:maintain_gram}
Let $A\in\R^{m\times n}$ have full column rank and no zero row, and let $a_i^\top$ be its $i$th row.
Let $R:=C_\lambda\ell$, $D:=\sqrt R$ and $h:=a^2/D$ be as in
Definition~\ref{def:delayed_parameters}. Assume $m\ge m_0$, $n\ge C_nR$,
$m\ge nR^{C_m}$ and $\mathcal T_d=\Omega(R)$.
As in Definition~\ref{def:permitted_systems}, a running time of $O(s)$ means
$O(s\mathcal T_w)$ work and $O(s\mathcal T_d)$ parallel depth.
Let $t\in(0,h]$ be the step duration. For $w,k\in\R_{>0}^m$ and $G\succ0$,
let $M:=A^\top\diag(w/k^2)A$, $W:=G^{-1/2}MG^{-1/2}-I$ and
$v_i:=G^{-1/2}a_i/k_i$ as in Definition~\ref{def:delayed_state}.
For a primal correction $Z_{\rm p,o}$ and nonnegative increments $X_i$, let
$Z_{\rm p}:=G^{-1/2}Z_{\rm p,o}G^{-1/2}$ and $C_X:=\sum_{i=1}^m X_i v_i v_i^\top$.
Let $\gamma,\gamma_{\rm r}>0$ be the fixed update coefficients and let
$\theta>0$ be the small scaling constant of Definition~\ref{def:spectral_energy}.
The data structure \textnormal{\textsc{MaintainGram}} in Algorithm~\ref{alg:maintain_gram} stores the delayed
Gram matrix $G$ as a diagonal Gram and a symmetric correction of
width $O(R\log(eR))$. On any prefix of Gram updates satisfying
Definition~\ref{def:gram_prefix}, it supports the following procedures.
\begin{itemize}
\item[(a)] $\textnormal{\textsc{Initialize}}(w,k\in\R_{>0}^m)$.
It takes the weights $w$ and row scales $k$ as input. It sets $G:=M$ and starts an empty list
of corrections. The running time is $O(1)$.
\item[(b)] $\textnormal{\textsc{Update}}(t\in(0,h],M\in\R^{n\times n},X_1,\ldots,X_m\in\R_{\ge0},Z_{\rm p,o}\in\R^{n\times n},z_b\in\R^n,M^+\in\R^{n\times n})$.
It takes as input the step duration $t$, the current and new diagonal
Gram matrices $M,M^+$ given by their weights and scales,
the increments $X_1,\ldots,X_m$, the primal correction
$Z_{\rm p,o}$ in original coordinates and a vector $z_b$.
It returns the tentative matrix $G^+:=(1+\theta t/\sqrt n)(\bar G+E_G)$ and
the tentative anchor data $\mathsf{anc}^+:=(M_a^+,G_a^+,\lambda^+,\tau^+)$, consisting of the two
anchor matrices, their coefficient and the elapsed time since the anchor.
The data structure installs these values only when the step commits.
The matrix before compression and scaling is
\[
 \bar G:=G+\frac{t}{D}G^{1/2}(W+Z_{\rm p}+\gamma C_X)G^{1/2}
       +\gamma_{\rm r}Rt^2(Gz_b)(Gz_b)^\top .
\]
The compression error $E_G$ is zero on an ordinary update.
After physical time $C_8D\log(eR)+O(D)$, the procedure compresses the
representation. For any fixed $A_*$, the error at compression satisfies
$\|G^{-1/2}E_GG^{-1/2}\|_\F\le tR^{-20}$ except with probability at most $m^{-A_*}$.
The running time is $O(1)$ for an ordinary update and $O(R)$ for an update
with compression.
\item[(c)] $\textnormal{\textsc{Query}}(y\in\R^n)$.
It takes a vector $y$ as input. It returns the exact product $Gy\in\R^n$.
The running time is $O(1)$.
\end{itemize}
\end{theorem}
\begin{proof}

\textbf{Proof of Part (a).}
By Lemma~\ref{lem:gram_initialize}, the initial diagonal represents
$M$, the list is empty and the anchor has coefficient one. The
initialization takes $O(1)$ time by Lemma~\ref{lem:gram_initialize_time}.

\textbf{Proof of Part (b).}
Suppose the stored representation is correct at a step input.
By Lemma~\ref{lem:gram_update}, the matrix before compression and scaling is
\[
 \bar G=(1-t/D)G+\frac{t}{D}(M+Z_{\rm p,o})
 +\frac{t\gamma}{D}\sum_{i=1}^m X_i a_i a_i^\top/k_i^2
 +\gamma_{\rm r}Rt^2(Gz_b)(Gz_b)^\top .
\]
Let $\widetilde G$ be the matrix just before scaling. Define the compression error
$E_G:=\widetilde G-\bar G$, its relative form $\Delta_*:=G^{-1/2}E_GG^{-1/2}$
and $V:=G^{1/2}z_b$. Since $G^{-1/2}MG^{-1/2}=I+W$ and $G^{-1/2}a_i/k_i=v_i$,
\[
 G^{-1/2}(\bar G+E_G)G^{-1/2}
 =I+\frac{t}{D}(W+Z_{\rm p}+\gamma C_X)
   +\gamma_{\rm r}Rt^2VV^\top+\Delta_* .
\]
Thus $\bar G$ has the form in part~(b). Scaling $\widetilde G$ gives
$G^+=(1+\theta t/\sqrt n)(\bar G+E_G)$. On commitment the new
representation has width $O(R\log(eR))$, with the new anchor at a
reset and the scaled old anchor otherwise. On rejection we retain
the previous representation. This proves the invariant by induction.

On an ordinary update Lemma~\ref{lem:reset_error} gives $\Delta_*=0$.
At a reset the candidate is fixed before the fresh draw, so the same
lemma gives $\|\Delta_*\|_\F\le tR^{-20}$ except with probability
at most $m^{-A_*}$. Lemma~\ref{lem:gram_update_time} gives the
running times of the ordinary update and the reset.

\textbf{Proof of Part (c).}
By Lemmas~\ref{lem:gram_query} and~\ref{lem:gram_query_time}, the stored representation gives the
exact product $Gy$ in $O(1)$ time.
\end{proof}

\begin{algorithm}[!ht]
\caption{\textsc{MaintainGram} initialization, updates and products}\label{alg:maintain_gram}
\begin{algorithmic}[1]
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\State \textbf{data structure} \textsc{MaintainGram} \Comment{Theorem~\ref{thm:maintain_gram}}
\Statex
\State \textbf{members}
  \State \hspace{\algorithmicindent} $A\in\R^{m\times n}$, $d\in\R^m$, list $\mathcal F$ of thin terms $F\in\R^{n\times n}$ \Comment{$G=A^\top\diag(d)A+\sum_{F\in\mathcal F}F$}
  \State \hspace{\algorithmicindent} $G,M_a,G_a\in\mathbb S_{++}^n$, $\lambda\in\R_{>0}$, $\tau\in\R_{\ge0}$ \Comment{Gram matrix, anchor, coefficient and elapsed time}
\State \textbf{end members}
\Statex
\Procedure{Initialize}{$w,k\in\R_{>0}^m$}\Comment{Lemmas~\ref{lem:gram_initialize} and~\ref{lem:gram_initialize_time}}
  \State $d\gets w/k^2$, $\mathcal F\gets\varnothing$, $M_a\gets A^\top\diag(d)A$, $G_a\gets M_a$.
  \State $\lambda\gets1$, $\tau\gets0$.
\EndProcedure
\Statex
\Procedure{Update}{$t\in(0,h],M\in\R^{n\times n},X_1,\ldots,X_m\in\R_{\ge0},$\Comment{Lemmas~\ref{lem:gram_update}--\ref{lem:gram_update_time}}\newline
  \hphantom{\textbf{public} \algorithmicprocedure\ \textproc{Update}(}$Z_{\rm p,o}\in\R^{n\times n},z_b\in\R^n,M^+\in\R^{n\times n}$}
  \State $y\gets$ \Call{Query}{$z_b$}. \Comment{Algorithm~\ref{alg:maintain_gram}}
  \State $s\gets 1-t/D$, $c\gets1+\theta t/\sqrt n$, $\theta'\gets s\lambda$.
  \State $\widetilde d_i\gets s d_i+(t/D)(w_i+\gamma X_i)/k_i^2$ for $i\in[m]$.
  \State Multiply the coefficients of $\mathcal F$ by $s$ in a temporary list $\widetilde{\mathcal F}$.
  \State Add $(t/D)Z_{\rm p,o}$ to that list, combining coefficients on shared columns.
  \State Append $\gamma_{\rm r}Rt^2 yy^\top$ to $\widetilde{\mathcal F}$. Set $\widetilde G\gets A^\top\diag(\widetilde d)A+\sum_{F\in\widetilde{\mathcal F}}F$.
  \If{$\tau+t\ge C_8D\log(eR)$ and $t\ge R^{-5}$}\Comment{Lemma~\ref{lem:gram_resets}}
    \State $M_b\gets M^+$, $H_b\gets M_b^{-1/2}M_aM_b^{-1/2}$.
    \State $T\gets M_b^{-1/2}(G_a-M_a)M_b^{-1/2}$.
    \State Draw $\lceil C'D^2\rceil$ fresh standard Gaussian columns $\Omega$ in the $M_b$ frame.
    \State $\Pi\gets$ the projection onto the range of $(H_b-I)\Omega$, $Q'\gets I-\Pi$.
    \State Replace $\theta'G_a$ in $\widetilde G$ by $\theta'M_a+\theta'M_b^{1/2}(T-Q'TQ')M_b^{1/2}$.
    \State Keep the new correction and all contributions added after the anchor, including on shared columns.
    \State $(M_a^+,G_a^+,\lambda^+,\tau^+)\gets(M_b,c\widetilde G,1,0)$.
  \Else
    \State $(M_a^+,G_a^+,\lambda^+,\tau^+)\gets(M_a,G_a,c\theta',\tau+t)$.
  \EndIf
  \State Scale the diagonal and all list coefficients by $c$ to obtain $G^+$.
  \State \Return $(G^+,(M_a^+,G_a^+,\lambda^+,\tau^+))$. \Comment{Install only on commitment}
\EndProcedure
\Statex
\Procedure{Query}{$y\in\R^n$}\Comment{Lemmas~\ref{lem:gram_query} and~\ref{lem:gram_query_time}}
  \State \Return $A^\top(d\odot(Ay))+\sum_{F\in\mathcal F}Fy$.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\subsection{Correctness and running time of the procedures}
\label{subsec:gram_procedures}

We firstly show the correctness of initialize procedure.

\begin{lemma}[Correctness of \textsc{Initialize} in Algorithm~\ref{alg:maintain_gram}]
\label{lem:gram_initialize}
Given $w,k\in\R_{>0}^m$, \textnormal{\textsc{Initialize}} sets
$G=M$ with an empty list of corrections, anchor $G_a=M_a=M$,
coefficient one and elapsed time zero.
\end{lemma}
\begin{proof}
Set $d_i:=w_i/k_i^2$. By Definition~\ref{def:delayed_state}, the diagonal represents
$M$. The list is empty, so $G=M$. Both anchors use this diagonal.
The assignments $\lambda:=1$ and $\tau:=0$ give the initial
coefficient and elapsed time.
\end{proof}

Both anchor matrices share the same diagonal, so one parallel pass suffices.

\begin{lemma}[Running time of \textsc{Initialize} in Algorithm~\ref{alg:maintain_gram}]
\label{lem:gram_initialize_time}
For $w,k\in\R_{>0}^m$, $\textnormal{\textsc{Initialize}}(w,k)$ takes $O(1)$ time.
\end{lemma}
\begin{proof}
One parallel pass computes $d_i:=w_i/k_i^2$ for every $i$.
The anchors use this same diagonal. Creating the empty list and
setting the two scalars take constant time.
\end{proof}

To isolate the effect of compression, we write the unscaled update in the original coordinates.

\begin{definition}[Unscaled Gram update]
\label{def:unscaled_gram}
On a prefix of Definition~\ref{def:gram_prefix}, let
\[
 \bar G:=(1-t/D)G+\frac{t}{D}(M+Z_{\rm p,o})
 +\frac{t\gamma}{D}\sum_i X_i a_i a_i^\top/k_i^2
 +\gamma_{\rm r}Rt^2(Gz_b)(Gz_b)^\top .
\]
\end{definition}

We check that the diagonal and the correction list account for every term of $\bar G$.

\begin{lemma}[Gram update]
\label{lem:gram_update}
On a prefix satisfying Definition~\ref{def:gram_prefix}, \textnormal{\textsc{Update}} in Algorithm~\ref{alg:maintain_gram} represents $\bar G$ of Definition~\ref{def:unscaled_gram} with width $O(R\log(eR))$ before compression and scaling.
\end{lemma}
\begin{proof}
Define $s:=1-t/D$ and $c:=1+\theta t/\sqrt n$. The input $M$ supplies
$w,k$. The new diagonal represents
\[
 s A^\top\diag(d)A+\frac{t}{D}M+
 \frac{t\gamma}{D}\sum_i X_i a_i a_i^\top/k_i^2 .
\]
Multiplying each old coefficient by $s$ supplies the rest of $sG$.
The primal list contributes $(t/D)Z_{\rm p,o}$. By
Lemma~\ref{lem:gram_query} the appended column is $Gz_b$, so the
resulting list and diagonal represent $\bar G$.
In the old relative coordinates the appended column is
$G^{-1/2}Gz_b=G^{1/2}z_b$. The width follows from Lemma~\ref{lem:gram_resets}.
\end{proof}

We next track how compression and scaling affect the tentative matrix and its anchor.

\begin{lemma}[Scaled Gram update]
\label{lem:reset_error}
For $\bar G$ of Lemma~\ref{lem:gram_update}, \textnormal{\textsc{Update}} returns $G^+=(1+\theta t/\sqrt n)(\bar G+E_G)$ and tentative anchors, installed only on commitment. $E_G$ satisfies Definition~\ref{def:gram_reset}.
\end{lemma}
\begin{proof}
Set $s:=1-t/D$ and $c:=1+\theta t/\sqrt n$.
The coefficient of $G_a$ before scaling is $s\lambda$. Without a reset $E_G=0$. The new coefficient is $cs\lambda$ and the elapsed time
increases by $t$. At a reset use $M_b:=M^+$ and replace only the
term $s\lambda G_a$. On a column shared with a later correction we
subtract only its coefficient in $s\lambda G_a$. In the $M_b$ frame
$G_a-M_a$ is represented by $T$. Thus the error before scaling is
\[
 E_G:=-s\lambda M_b^{1/2} Q'TQ'M_b^{1/2} .
\]
Lemma~\ref{lem:gram_resets} gives the error bound of Definition~\ref{def:gram_reset} and bounds the width and the time
between resets. After scaling, the new anchor is $G^+$ with coefficient
one and elapsed time zero. Thus \textnormal{\textsc{Update}} returns $(G^+,(M_a^+,G_a^+,\lambda^+,\tau^+))$ and installs it only on commitment.
\end{proof}

We bound the extra cost of a reset by counting the sampled directions.

\begin{lemma}[Running time of \textsc{Update} in Algorithm~\ref{alg:maintain_gram}]
\label{lem:gram_update_time}
On any prefix of Gram updates satisfying Definition~\ref{def:gram_prefix},
an ordinary update takes $O(1)$ time and a reset takes $O(R)$ time.
\end{lemma}
\begin{proof}
The query, the row operations and the changes to the thin list take
$O(1)$ time by Lemmas~\ref{lem:gram_query_time} and~\ref{lem:gram_resets}.
At a reset let $P$ have orthonormal columns spanning the sampled
range, so $\Pi=PP^\top$. We have
\[
 T-Q'TQ'=P(TP)^\top+(TP)P^\top-P(P^\top TP)P^\top
\]
by expansion and symmetry of $T$. Thus we need $T$ only on the
columns of $P$. In the representation of Lemma~\ref{lem:gram_basis},
$H_b-I$ acts by $M_b^{-1}M_a-I$ and $T$ by $M_b^{-1}(G_a-M_a)$.
Each action takes one permitted solve and $O(1)$ products, including
the product with the stored anchor. Drawing the columns, extracting
the basis and forming the correction take $O(R)$ time by
Lemmas~\ref{lem:gram_basis} and~\ref{lem:gram_resets}, since the sample
has $O(D^2)=O(R)$ columns.
\end{proof}

The rank-one correction in \textsc{Update} requires the exact product $Gz_b$.

\begin{lemma}[Correctness of \textsc{Query} in Algorithm~\ref{alg:maintain_gram}]
\label{lem:gram_query}
For every $y\in\R^n$, \textnormal{\textsc{Query}} returns the exact
product $Gy$ for the stored matrix.
\end{lemma}
\begin{proof}
We have
\[
 A^\top(d\odot(Ay))+\sum_{F\in\mathcal F}Fy
 = (A^\top\diag(d)A+\sum_{F\in\mathcal F}F)y
 = Gy,
\]
where the first step follows from coordinatewise multiplication and
linearity, and the second follows from the stored representation.
\end{proof}

The width bound controls the cost of applying all the stored corrections.

\begin{lemma}[Running time of \textsc{Query} in Algorithm~\ref{alg:maintain_gram}]
\label{lem:gram_query_time}
For every $y\in\R^n$, \textnormal{\textsc{Query}} takes $O(1)$ time
and uses no linear system solve.
\end{lemma}
\begin{proof}
The diagonal term uses two sparse products and one coordinatewise
product. The thin terms use $n\poly(R)$ work and $O(R)$ depth by
Lemma~\ref{lem:gram_resets}. Together these operations take $O(1)$ time by
Definition~\ref{def:delayed_parameters}. The two products, diagonal scaling and thin matrix operations require no solve.
\end{proof}

\subsection{Operations and sampling in the Gram metric}
\label{subsec:gram_operations}

We choose coordinates in which the Gram inner product preserves Euclidean lengths and angles.

\begin{definition}[Gram coordinates]
\label{def:gram_representation}
For $\delta\in\R_{>0}^m$, let $M:=A^\top\operatorname{Diag}(\delta)A$ and $N:=M^{-1}$.
Represent $y\in\R^n$ by $N^{1/2}y$.
\end{definition}

The reset uses an orthonormal basis to project onto the span of the sampled columns.

\begin{lemma}[Basis cost]
\label{lem:gram_basis}
For $b=O(\ell)$ columns $N^{1/2}y$ of Definition~\ref{def:gram_representation}, an orthonormal basis costs $O(b)$ sparse products, $O(nb^2+b^3)$ extra work and $O(\ell+b)$ scalar depth.
\end{lemma}
\begin{proof}
For the represented columns $Z$, form $MZ$ with $O(b)$ sparse products and then $Z^\top MZ$.
Skip zero pivots, which correspond to zero residuals. At each positive pivot, normalize the
residual, subtract its projections from the other columns and update the Gram matrix by a
rank-one Schur complement. Multiply $Z$ by the resulting coefficient matrix to obtain the basis.
The two dense products and $b$ pivots take $O(nb^2+b^3)$ work and $O(\ell+b)$ depth,
since the products use parallel reductions and each pivot reads the projection coefficients
from the Gram matrix in constant depth.
\end{proof}

We can draw the Gaussian columns for a reset without forming an inverse square root.

\begin{lemma}[Gaussian column]
\label{lem:gram_gaussian}
A standard Gaussian column in the coordinates of Definition~\ref{def:gram_representation} takes one permitted system.
\end{lemma}
\begin{proof}
For a standard Gaussian
$\mathbf g\in\R^m$ the column
$N A^\top\operatorname{Diag}(\sqrt{\delta})\mathbf g$ has covariance
$N M N=N$. Applying $N$ takes one permitted system.
\end{proof}

We express the full inverse as a restricted inverse plus a low-rank correction.

\begin{lemma}[Restricted inverse]
\label{lem:restricted_inverse}
For $F\succ0$, $U^\top U=I$ and $Q:=I-UU^\top$, $F^{-1}=Q(QFQ)^\dagger Q+F^{-1}U(U^\top F^{-1}U)^{-1}U^\top F^{-1}$.
\end{lemma}
\begin{proof}
Subtract the second term from $F^{-1}$ and denote the difference by $J$.
Then $J$ is symmetric, $JU=0$ and $QFJ=Q$. Thus $J=QJQ$ and
$(QFQ)J=Q$. Inverting on the range of $Q$ gives the identity.
\end{proof}

We sample the range of a symmetric matrix to capture its dominant directions.

\begin{definition}[Sampled subspace]
\label{def:sampled_space}
Let $B=B_0+B_1$ be fixed and symmetric with $\operatorname{rank}(B_0)\le c_0 b$ for sufficiently small $c_0>0$ and $\|B_1\|_\F\le f$. Let $U$ be an orthonormal basis of the span of the images under $B$ of $b$ independent standard Gaussians. Set $Q:=I-UU^\top$.
\end{definition}

To control the reset error, we bound the operator norm of the residual $QBQ$.

\begin{lemma}[Gaussian range]
\label{lem:gaussian_range}
For the residual projection $Q:=I-UU^\top$ and matrix $B$ of Definition~\ref{def:sampled_space}, $\Pr[\|QBQ\|_{\op}>Cf/\sqrt b]\le Ce^{-cb}$.
\end{lemma}
\begin{proof}
If $\operatorname{rank}(B)\le b$, the samples span the range almost
surely. Otherwise $f>0$. We may assume $b$ sufficiently large by
enlarging $C$ in the probability bound. In singular coordinates take
$d:=\lfloor 2c_0 b\rfloor$ leading directions and write the sampled
columns as $\binom{\Sigma_1 G_1}{\Sigma_2 G_2}$, with independent
Gaussian blocks of $b$ columns. Define $r:=\operatorname{rank}(B_0)$.
Projection off the range of $B_0$ leaves Frobenius norm at most $f$.
The sum of the squared singular values past $r$ is therefore at most
$f^2$, since a rank $r$ projection captures at most the sum of the
first $r$ squared singular values. Hence $\|\Sigma_2\|_{\rm F}\le f$
and $\|\Sigma_2\|_{\rm op}\le f/\sqrt{d+1-r}$.

For fixed unit $v\in\R^d$, $\|G_1^\top v\|_2^2$ lies in
$[b/2,2b]$ except with probability $Ce^{-cb}$ by exponential Markov
applied to the moment generating function $(1-2t)^{-b/2}$ of a sum
of $b$ independent standard Gaussian squares. Packing disjoint balls
of radius $1/16$ gives a $1/8$-net of size at most $17^d$. The upper
norm bound extends by a factor $8/7$ and the lower bound loses at
most $1/8$ of this extended bound. A union bound for small $c_0$
gives $\|G_1^\dagger\|_{\rm op}\le C/\sqrt b$ except with probability
$Ce^{-cb}$.

For a fixed unit vector $u\in\R^b$, $\|\Sigma_2 G_2u\|_2^2$ is a sum
of independent Gaussian squares with weights $s_i^2$ satisfying
$\sum_i s_i^2\le f^2$ and $\max_i s_i^2\le f^2/(d+1-r)$.
Its exponential moment at $(d+1-r)/(4f^2)$ is at most
$\exp((d+1-r)/2)$ by multiplication of the scalar moments. Apply
Markov's inequality at a sufficiently large constant times $f^2$
and take a $1/2$-net of size at most $5^b$. Since $d+1-r\ge c_0 b$,
we obtain $\|\Sigma_2G_2\|_{\rm op}\le Cf$ except with probability
$Ce^{-cb}$.

For a unit input $(x_1,x_2)$ the coefficients $G_1^\dagger x_1$
match the first block. The remaining error is at most
$\|\Sigma_2\|_{\rm op}+\|\Sigma_2 G_2\|_{\rm op}\|G_1^\dagger\|_{\rm op}$,
which is at most $Cf/\sqrt b$. Orthogonal projection minimizes the
error, giving the bound on $QB$ and hence on $QBQ$.
\end{proof}

\subsection{Comparison along a sequence of matrices}
\label{subsec:gram_transport}

Log singular values let us bound the distortion accumulated over successive steps.

\begin{lemma}[Log singular values]
\label{lem:initial_gram_loss}
For nonsingular square $B_j$ of equal order, let $x(B)$ list the log squared singular values in decreasing order. Then $\|x(B_s\cdots B_1)\|_2\le\sum_j\|x(B_j)\|_2$.
\end{lemma}
\begin{proof}
Define $x:=x(B_s\cdots B_1)$ and $y:=\sum_j x(B_j)$. For each $k$,
the maximum volume expansion of a $k$-frame is the product of the
first $k$ singular values, by singular value decomposition and the
sum of squared minors formula. Applying this to the product gives
$S_k:=\sum_{i\le k}(x_i-y_i)\le0$, with equality at the full
dimension $n$ by determinants. Define $v:=x+y$. Then
\[
 \|x\|_2^2-\|y\|_2^2
 =\sum_{i=1}^n(x_i-y_i)v_i
 =\sum_{i=1}^{n-1} S_i(v_i-v_{i+1})\le0,
\]
where the first step expands the difference of squares, the second
step follows by summation by parts with $S_n=0$, and the third step
uses $S_i\le0$ and the decreasing order of $v$. The triangle
inequality for $y$ gives the claim.
\end{proof}

We apply this bound to compare the diagonal Gram matrices at consecutive resets.

\begin{lemma}[Endpoint comparison]
\label{lem:endpoint_gram_comparison}
For endpoints $M_a,M_b$ at times $T$ apart in Definition~\ref{def:gram_prefix}, $\|\log(M_b^{-1/2}M_aM_b^{-1/2})\|_\F=O(T+D)$ even for a proposed endpoint before compression.
\end{lemma}
\begin{proof}
Take $a<b$. For $a\le j<b-1$, the matrix $M_{j+1}$ lies between
$G_j/2$ and $3G_j/2$ and also between $G_{j+1}/2$ and $3G_{j+1}/2$
by Definition~\ref{def:gram_prefix}(b). Thus the eigenvalues of
$I+B_j(G_{j+1})$ lie in $[1/3,3]$. In the notation of
Lemma~\ref{lem:initial_gram_loss},
\[
 \|x(G_j^{1/2}G_{j+1}^{-1/2})\|_2
 \le 3\|B_j(G_{j+1})\|_\F ,
\]
since the squared singular values are the reciprocals of these
eigenvalues and $|\log u|\le3|u-1|$ on $[1/3,3]$.
The interval meets $O(1+T/D)$ periods. The sum of the right hand
sides is $O(T+D)$ by Definition~\ref{def:gram_prefix}(c).

Factor $M_a^{1/2}M_b^{-1/2}$ as
\[
 (M_a^{1/2}G_a^{-1/2})
 (\prod_{j=a}^{b-2}G_j^{1/2}G_{j+1}^{-1/2})
 (G_{b-1}^{1/2}M_b^{-1/2}),
\]
with the factors ordered by increasing $j$. The middle product
is empty for one step. The two outside factors contribute $O(D)$
each by Definition~\ref{def:gram_prefix}(b) and the same logarithm
bound. Lemma~\ref{lem:initial_gram_loss} gives the claim.
The last factor uses only the old $G_{b-1}$ and the proposed $M_b$.
\end{proof}

\subsection{Storing and compressing the Gram matrix}
\label{subsec:gram_history}

We measure the compression error relative to the delayed Gram matrix at the start of the step.

\begin{definition}[Reset accuracy]
\label{def:gram_reset}
Off resets set $E_G:=0$. At each reset after $C_8D\log(eR)+O(D)$ physical time, require $\|G^{-1/2}E_GG^{-1/2}\|_\F\le tR^{-20}$ before scaling except with probability at most $m^{-A_*}$ for any fixed $A_*>0$.
\end{definition}

The endpoint bound limits how many directions a reset must capture to meet this tolerance.

\begin{lemma}[Resets]
\label{lem:gram_resets}
On prefixes of Definition~\ref{def:gram_prefix}, a diagonal Gram plus a symmetric term of width $O(R\log(eR))$ allows resets of Definition~\ref{def:gram_reset} in $O(R)$ time and products in $O(1)$.
\end{lemma}
\begin{proof}
Start with $G=M$ at initialization. In original coordinates
the update before common scaling retains $(1-t/D)G$, adds
$(t/D)M$, the positive diagonal Gram
$(t\gamma/D)\sum X_i a_i a_i^\top/k_i^2$, $t/D$ times the
thin primal matrix $Z_{\mathrm p,o}:=G^{1/2}Z_{\mathrm p}G^{1/2}$
and one rank-one term. Keep this primal matrix as a sum of
its corrections. On an ordinary step each such coefficient
in the history is multiplied by $d_j$
and increased by $c_j$ while it is part of the current list, where
\[
 d_j:=(1+\theta t_j/\sqrt n)(1-t_j/D),\qquad
 c_j:=(1+\theta t_j/\sqrt n)t_j/D .
\]
When replacing the current list keep the old coefficients in
the history and retain the new columns for subsequent steps.
By Definition~\ref{def:gram_prefix}(a) there are $O(R)$ steps
per period. For successive reset indices
$a,b$ use the first step ending after the prescribed duration with
$t\ge R^{-5}$. Steps with $t<R^{-5}$ have total duration $O(R^{-4})$
in a period, so they cannot fill a complete period. The postponement
is therefore $O(D)$. Two consecutive reset intervals meet
$O(\log(eR))$ periods. Each step contributes one rank-one term.
The initial primal lists and the insertions use $O(R)$ columns
per period by Definition~\ref{def:gram_prefix}(a). Reusing a column
changes only its coefficient. At a reset we retain the terms added
since the preceding reset and a correction of width $O(R)$.
Thus at any time the lists from at most two successive reset
intervals and one such correction have width $O(R\log(eR))$. A product uses the diagonal Gram and
$n\poly(R)$ work with $O(R)$ depth on the thin factors.

At the candidate reset $b$ before its final common scaling the
multiplier of $G_a$ satisfies
\[
 \theta':=(1-t_{b-1}/D)\prod_{i=a}^{b-2}d_i
 \le \exp(-\sum_{i=a}^{b-1}t_i/(2D))
 \le R^{-C_8/2},
\]
where the first step follows from $1+x\le e^x$ with
$\theta/\sqrt n\le1/(2D)$, and the second step follows from
$\sum_{i=a}^{b-1}t_i\ge C_8D\log(eR)$ at the reset in Algorithm~\ref{alg:maintain_gram}.

The candidate $M_b$ is known before the fresh draw.
Use its frame and define
\[
 H_b:=M_b^{-1/2}M_a M_b^{-1/2},\qquad
 T:=M_b^{-1/2}(G_a-M_a)M_b^{-1/2}.
\]
Choose a subspace with projection $\Pi$, $Q'=I-\Pi$ and
$\|Q'H_bQ'\|_{\op}\le C R^2$.
In the accumulated sum replace $\theta'G_a$ by
\[
 \theta'M_a+\theta'M_b^{1/2}(T-Q'TQ')M_b^{1/2}.
\]
The retained correction uses at most twice the dimension of
$\Pi$ in columns, with exact products by $G_a,M_a,M_b$ in
the $M_b$ inner product. Define $B:=B_a(M_a)$ and $S:=M_a^{-1/2}(G_a-M_a)M_a^{-1/2}$.
The eigenvalues of $I+S$ are the reciprocals of those of $I+B$.
Thus the eigenvalues of $S$ are $-x/(1+x)$ for the eigenvalues $x$
of $B$. We have $\|S\|_\F\le2\|B\|_\F=O(D)$ by
Definition~\ref{def:gram_prefix}(b). Define $L_b:=Q'M_b^{-1/2}M_a^{1/2}$.
Then
\[
 \|Q'TQ'\|_\F=\|L_b S L_b^\top\|_\F
 \le\|L_b\|_{\op}^2\|S\|_\F
 \le C R^2D ,
\]
where the first step follows from the definition of $T$, the
second from the Frobenius product inequality, and the third from
$L_b L_b^\top=Q'H_bQ'$ and the bounds on $Q'H_bQ'$ and $S$.
Since $M_b\preceq 3G_{b-1}/2$ by Definition~\ref{def:gram_prefix}(b),
the error in the old relative coordinates is at most
$3\theta'\|Q'TQ'\|_\F/2$. This is at most $tR^{-20}$ for
sufficiently large $C_8$, since $t\ge R^{-5}$ at a reset.
The new expression consists of just $M_a$, this interval's terms
and the new correction. After common scaling retain it as the sole anchor for the
next reset. No previous discarded terms reappear.

Use for $\Pi$ the range of $H_b-I$ on $\lceil C'D^2\rceil$
fresh independent Gaussian columns. The log eigenvalue list
of $H_b$ has Euclidean norm $O(D\log(eR))$ by
Lemma~\ref{lem:endpoint_gram_comparison}. Consequently $O(D^2)$ logarithms exceed
$\log R$ in magnitude. On the rest the deviations from one
have Euclidean norm $O(D R\log(eR))$. The Gaussian range
estimate in Lemma~\ref{lem:gaussian_range} applied to $H_b-I$ gives
$\|Q'H_bQ'\|_{\op}\le1+O(R\log(eR))\le CR^2$
except with probability $m^{-A_*}$, increasing $C'$ after $C_8$.
Condition on the candidate before the fresh draw. In original
coordinates take columns of covariance $M_b^{-1}$ and apply
$M_b^{-1}M_a-I$ with the $M_b$ inner product.
By Lemmas~\ref{lem:gram_gaussian} and~\ref{lem:gram_basis}, sampling and extracting a basis of $O(D^2)=O(R)$ columns costs $O(R)$ time. The correction uses products of $T$ with the basis columns. Each takes $O(1)$ time by the product bound and one permitted solve.
\end{proof}

\section{Data structure for maintaining the public frame}
\label{sec:public_frame}

\subsection{Main result}
\label{subsec:public_frame_main_result}

We present the data structure for maintaining the public frame.

\begin{theorem}[\textnormal{\textsc{MaintainFrame}}]
\label{thm:maintain_frame}
Let $A\in\R^{m\times n}$ have full column rank and nonzero rows $a_i^\top$ for $i\in[m]$.
Let $R:=C_\lambda\ell$ and $D:=\sqrt R$. Assume $m\ge m_0$, $n\ge C_nR$,
$m\ge nR^{C_m}$ and $\mathcal T_d=\Omega(R)$ as in Definition~\ref{def:delayed_parameters}.
As in Definition~\ref{def:permitted_systems}, $O(s)$ time means $O(s\mathcal T_w)$ work
and $O(s\mathcal T_d)$ parallel depth. For weights and scales $w,k\in\R_{>0}^m$,
let $M:=A^\top\diag(w/k^2)A$ and let $G$ be the delayed Gram matrix as in
Definition~\ref{def:delayed_state}. Both lie in $\mathbb S_{++}^n$, the set of real
symmetric positive definite $n\times n$ matrices. Theorem~\ref{thm:maintain_gram}(c)
gives the exact product $Gy$ in $O(1)$ time for any $y\in\R^n$.

Fix $A_*>0$ and a sufficiently small $c_0>0$. Choose $\omega,\Delta>0$ sufficiently
small in terms of $c_0$ as in Definition~\ref{def:public_cells}. Consider a public frame segment
satisfying Definition~\ref{def:frame_segment} with root Gram matrix $M_0$ and at most
$J:=2^{\lfloor\log_2(D/\Delta)\rfloor}$ cells. In cell $j$,
\textnormal{\textsc{MaintainFrame}} (Algorithm~\ref{alg:maintain_frame}) maintains
the transformation $T_j\in\R^{n\times n}$ from the root frame, the factor
$\Gamma:=T_jM_0^{-1/2}$ of $N:=\Gamma\Gamma^\top$ and upper estimates $q_i^{\rm up}$
of $a_i^\top N a_i$ for $i\in[m]$. It supports the following procedures.
\begin{itemize}
\item[(a)] $\textnormal{\textsc{Initialize}}(M_0\in\mathbb S_{++}^n)$.
It takes $M_0$ as input, specified by the root weights and scales. It sets $T_0:=I_n$, $N_0:=M_0^{-1}$
and draws independent batches of $\mathcal N(0,N_0)$ columns. For sufficiently large $C$, it uses a separate
batch of $b_0:=\lceil CR\rceil$ columns $x_l$ to compute
$q_{0i}^+:=3\sum_{l=1}^{b_0}(a_i^\top x_l)^2/(2b_0)$ for $i\in[m]$.
The running time is $O(R)$.
\item[(b)] $\textnormal{\textsc{Update}}(M,G\in\mathbb S_{++}^n)$.
It takes the diagonal Gram matrix $M$ and the delayed Gram matrix $G$ at the start
of a new cell as input. It computes and tests the change of frame.
On success it returns $\Gamma\in\R^{n\times n}$ and $q^{\rm up}\in\R^m$ with
$q_i^{\rm up}:=q_{0i}^++a_i^\top(N-N_0)a_i$ for $i\in[m]$.
Otherwise it returns \textnormal{\textsc{Fail}}.
The total running time for initialization and all updates in a segment is $O(R)$.
\item[(c)] $\textnormal{\textsc{Query}}(I\subseteq[m])$.
It takes a row set $I$ as input, with
$|I|\le n\poly(R)+\sqrt n\exp(o(R))+\exp(o(R))$ as in Definition~\ref{def:frame_lists}.
It returns $(a_i^\top x)_{i\in I}\in\R^{|I|}$ for each supplied or stored column $x\in\R^n$.
The supplied columns come from $\Gamma Z$ for a fixed number of Gaussian matrices
$Z\in\R^{n\times b}$ with $b=O(R)$. The stored lists contain $\poly(R)$ columns
in the original coordinates. The running time is $O(1)$ for the entire query.
\end{itemize}
With probability at least $1-m^{-A_*}$, the following bounds hold simultaneously
throughout every passed cell on the valid prefix.
\[
 \begin{gathered}
 \|I-\Gamma^\top G\Gamma\|_{\op}+\|I-\Gamma^\top M\Gamma\|_{\op}\le c_0,\\
 \|I-\Gamma^\top G\Gamma\|_\F+\|I-\Gamma^\top M\Gamma\|_\F\le CD,\\
 a_i^\top N a_i\le q_i^{\rm up}\le a_i^\top(N+M_0^{-1})a_i
 \qquad (i\in[m]).
 \end{gathered}
\]
The probability of premature failure on this prefix is at most $R^{-A_*}$.
\end{theorem}
\begin{proof}

\textbf{Proof of Part (a).}
By Lemma~\ref{lem:frame_initialize}, $N_0=M_0^{-1}$ and the Gaussian columns
are independent. With probability at least $1-m^{-A_*-2}$, the errors
$e_r:=q_{0r}^+-a_r^\top N_0a_r$ satisfy $0\le e_r\le a_r^\top M_0^{-1}a_r$
simultaneously for all $r\in[m]$. Lemma~\ref{lem:frame_initialize_time} gives
the $O(R)$ initialization time.

\textbf{Proof of Part (b).}
Lemma~\ref{lem:frame_update} gives the operator and Frobenius norm bounds for $\Gamma$
and the identity $q_{ir}^{\rm up}=a_r^\top N_i a_r+e_r$ in every passed cell.
Thus the same root error gives both row inequalities throughout the segment.
The probability of an incorrect
comparison, including a failure of the root estimates, is at most
$m^{-A_*}$. The probability of premature failure on the valid prefix
is at most $R^{-A_*}$.

Lemma~\ref{lem:frame_update_time} gives $O(R)$ time for all updates
together, so the initialization and updates take $O(R)$ time per
segment.

\textbf{Proof of Part (c).}
Lemmas~\ref{lem:frame_query} and~\ref{lem:frame_query_time} give all the
requested products in $O(1)$ time per admissible list.
\end{proof}

Algorithm~\ref{alg:maintain_frame} maintains the frame for at most
$J=2^{\lfloor\log_2(D/\Delta)\rfloor}$ cells per segment. Let $\mathbb S^n$ denote the real
symmetric $n\times n$ matrices and $\mathbb S_{++}^n$ the positive definite ones.
For cell $i>0$, let $j$ be the largest power of two dividing $i$ and let $p:=i-j$.
For small $c_1>0$ and large $C$, define the tolerance $\epsilon_j$ and batch size $b_i\in\mathbb Z_{>0}$ by
\[
 \epsilon_j:=c_1(j/J)^{1/8},\qquad
 b_i:=\lceil C(\log(eR)+(1+(j\Delta)^2)/\epsilon_j^2)\rceil .
\]
Choose $k_j\in\mathbb Z_{\ge0}$ with $k_j=O(1+\log(J/j))$ and $(2\omega)^{k_j+1}\le\epsilon_j$.
For the input matrices $M_i,G_i$ at the start of cell $i$, define $N_{*,i}\in\mathbb S^n$ by
\[
 N_{*,i}:=M_i^{-1/2}\sum_{r=0}^{k_j}(I-M_i^{-1/2}G_iM_i^{-1/2})^r M_i^{-1/2}.
\]
Choose the test threshold $c_2>0$ sufficiently small compared with $c_0$ as in
Lemma~\ref{lem:public_frame}. For the sample $Z\in\R^{n\times b_i}$, let
$d:=\operatorname{rank}((G_i-G_p)Z)\in\{0,\ldots,\min\{n,b_i\}\}$.
If $d=0$, keep $T_i=T_p$ and $q_i^{\rm up}=q_p^{\rm up}$ and proceed to the frame test.

For the frame test, let $\lambda_r':=w_{i,r}/k_{i,r}^2-w_{0,r}/k_{0,r}^2$ for $r\in[m]$.
Let $B_a:=\sqrt n R^{C_a}+\exp(R^{.6})$ and $b':=R^{-2J'-3}/B_a$ for fixed $J'>0$ and
sufficiently large $C_a$. Sample each row independently with probability
$\pi_r:=\min\{1,|\lambda_r'|q_{ir}^{\rm up}/b'\}$. For the sampled set $S$, let
$E:=\sum_{r\in S}(\lambda_r'/\pi_r)a_ra_r^\top$ as in Lemmas~\ref{lem:frame_sampling_error} and~\ref{lem:frame_row_changes}.

\begin{algorithm}[!ht]
\caption{\textsc{MaintainFrame} initialization, cell updates and queries}\label{alg:maintain_frame}
\begin{algorithmic}[1]
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\State \textbf{data structure} \textsc{MaintainFrame} \Comment{Theorem~\ref{thm:maintain_frame}}
\State \textbf{members}
  \State \hspace{\algorithmicindent} $A\in\R^{m\times n}$, $M_0\in\mathbb S_{++}^n$, $q_0^+\in\R_{\ge0}^m$, $i\in\{-1,0,\ldots,J-1\}$
  \State \hspace{\algorithmicindent} $G_p,N_p\in\mathbb S_{++}^n$, $T_p,T_p^{-1}\in\R^{n\times n}$, $q_p^{\rm up}\in\R^m$ \Comment{Active parents $p\in\{0,\ldots,i\}$}
  \State \hspace{\algorithmicindent} Root data $x,M_0x\in\R^n$, inner products in $\R$ and separate test pair $Z_1,Z_2\in\R^{n\times K'}$
\State \textbf{end members}
\Procedure{Initialize}{$M_0\in\mathbb S_{++}^n$}\Comment{Lemmas~\ref{lem:frame_initialize} and~\ref{lem:frame_initialize_time}}
  \State $i\gets-1$, $T_0\gets I_n$, $N_0\gets M_0^{-1}$. Draw independent root batches of covariance $N_0$.
  \State $K'\gets\lceil C'R\rceil$. Take independent standard Gaussian $Z_1,Z_2$ at the root. \Comment{Lemma~\ref{lem:frame_insert}}
  \State $b_0\gets\lceil CR\rceil$. Separately draw independent $x_l\sim\mathcal N(0,N_0)$ for $l\in[b_0]$. \Comment{$x_l\in\R^n$}
  \State $q_{0r}^+\gets 3\sum_{l=1}^{b_0}(a_r^\top x_l)^2/(2b_0)$ for $r\in[m]$. \Comment{$q_0^+\in\R_{\ge0}^m$}
  \State Rebuild the products with the surviving columns and store their high degree row images.
\EndProcedure
\Statex
\Procedure{Update}{$M,G\in\mathbb S_{++}^n$}\Comment{Lemmas~\ref{lem:frame_update} and~\ref{lem:frame_update_time}}
  \State $i\gets i+1$, $(M_i,G_i)\gets(M,G)$. \Comment{$i\in\{0,\ldots,J-1\}$}
  \If{$i=0$}
    \State $q_i^{\rm up}\gets q_0^+$.
  \Else
    \State $j\gets\max\{2^s:s\in\mathbb Z_{\ge0},\ 2^s\mid i\}$, $p\gets i-j$. \Comment{$1\le j\le i$, $0\le p<i$}
    \State Draw $Z\in\R^{n\times b_i}$ with fresh independent $\mathcal N(0,N_p)$ columns along the path to $p$.
    \State $T\gets$ an $N_p$-orthonormal basis of the range of $(G_i-G_p)Z$. \Comment{$T\in\R^{n\times d}$}
    \State $U\gets N_pT$, $Y\gets N_{*,i}T$ by the degree-$k_j$ series. \Comment{$U,Y\in\R^{n\times d}$}
    \State Factor $LL^\top\gets T^\top Y$. Set $B\gets YL^{-\top}$. \Comment{Lower triangular $L\in\R^{d\times d}$, $B\in\R^{n\times d}$}
    \State $T_i\gets(I_n+(B-U)T^\top)T_p$. Retain inverse factors in reverse order.
    \State $q_{ir}^{\rm up}\gets q_{pr}^{\rm up}+\|a_r^\top B\|_2^2-\|a_r^\top U\|_2^2$ for $r\in[m]$.
  \EndIf
  \State $\Gamma\gets T_i M_0^{-1/2}$, $N_i\gets\Gamma\Gamma^\top$ in root and thin factors. \Comment{$\Gamma\in\R^{n\times n}$, $N_i\in\mathbb S_{++}^n$}
  \State $E\gets$ the sampled difference $M_i-M_0$ using $q_i^{\rm up}$. \Comment{$E\in\mathbb S^n$, Lemmas~\ref{lem:frame_sampling_error} and~\ref{lem:frame_row_changes}}
  \State $H\gets(\Gamma Z_1)^\top(E+M_0-N_i^{-1})(\Gamma Z_2)/K'$. \Comment{$H\in\R^{K'\times K'}$, Lemma~\ref{lem:two_sided_sketch}}
  \If{a calculation fails, a budget is exceeded or $\|H\|_{\op}>c_2$}
    \State \Return \textsc{Fail}.
  \EndIf
  \State Keep the active parents and store the high degree images of new columns.
  \State \Return $\Gamma,q_i^{\rm up}$. \Comment{$q_i^{\rm up}\in\R^m$}
\EndProcedure
\Statex
\Procedure{Query}{$I\subseteq[m]$}\Comment{Lemmas~\ref{lem:frame_query} and~\ref{lem:frame_query_time}}
  \State Pack the selected nonzeros of low degree rows. Join to the columns by column index.
  \State Sum by row, merge the stored high degree products and apply the thin changes.
  \State \Return $(a_r^\top x)_{r\in I}\in\R^{|I|}$ for each requested column $x\in\R^n$. \Comment{Lemma~\ref{lem:frame_work}}
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\subsection{Correctness and running time of the procedures}
\label{subsec:frame_procedures}

We first define the sample used to estimate the row scores at the root.

\begin{definition}[Root sample]
\label{def:root_statistics}
Let $M_0:=A^\top\diag(w_0/k_0^2)A$ for root weights and scales $w_0,k_0\in\R_{>0}^m$.
Set $N_0:=M_0^{-1}$. For a separate batch of $b_0:=\lceil CR\rceil$ independent $x_l\sim\mathcal N(0,N_0)$, let $q_{0r}^+:=3\sum_{l=1}^{b_0}(a_r^\top x_l)^2/(2b_0)$ for $r\in[m]$.
\end{definition}

We verify that \textsc{Initialize} sets the root frame correctly and draws independent Gaussian samples.

\begin{lemma}[Root initialization]
\label{lem:frame_root_draw}
For the root Gram matrix $M_0$ of Definition~\ref{def:root_statistics}, \textnormal{\textsc{Initialize}} sets $T_0:=I_n$, $N_0:=M_0^{-1}$ and draws independent batches of $\mathcal N(0,N_0)$ columns.
\end{lemma}
\begin{proof}
The root transformation is the identity. For each column draw an
independent standard Gaussian vector $g$ and compute
\[
 x:=M_0^{-1}A^\top\diag(\sqrt{w_0}/k_0)g .
\]
Lemma~\ref{lem:gram_gaussian} gives covariance $N_0$.
\end{proof}

We bound the error in the root estimates simultaneously for all rows.

\begin{lemma}[Root estimates]
\label{lem:frame_initialize}
For fixed $A_*>0$ and large $C$, the estimates of Definition~\ref{def:root_statistics} from Lemma~\ref{lem:frame_root_draw} satisfy $a_r^\top N_0a_r\le q_{0r}^+\le2a_r^\top N_0a_r$ for all $r$ with probability $\ge1-m^{-A_*-2}$.
\end{lemma}
\begin{proof}
For each row $r$, the ratio of its sample
mean of squares to $a_r^\top N_0a_r$ has law $\chi_{b_0}^2/b_0$.
The chi-square tail bound and a union bound over the $m$ rows give probability
at most $2m\exp(-c b_0)$ that any ratio lies outside $[2/3,4/3]$.
Taking $C$ sufficiently large and multiplying the means by $3/2$ gives the claim.
\end{proof}

We now analyze the running time of \textsc{Initialize}.

\begin{lemma}[Running time of \textsc{Initialize} in Algorithm~\ref{alg:maintain_frame}]
\label{lem:frame_initialize_time}
For $M_0:=A^\top\diag(w_0/k_0^2)A$ given by $w_0,k_0\in\R_{>0}^m$,
$\textnormal{\textsc{Initialize}}(M_0)$ takes $O(R)$ time.
\end{lemma}
\begin{proof}
There are $O(R)$ Gaussian columns. Each takes $O(1)$ time by
Lemma~\ref{lem:gram_gaussian}, including the solve in $M_0$.
For the row estimates each column needs one product with
$A$ and one row scan. Rebuilding the products on surviving columns
and storing the high degree row images take $O(R)$ time in all by
Lemma~\ref{lem:frame_work}.
\end{proof}

We introduce notation for the frame and score estimates returned by \textsc{Update}.

\begin{definition}[Frame proposal]
\label{def:frame_proposal}
For $M_i,G_i\in\mathbb S_{++}^n$ at the start of cell $i$ in Definition~\ref{def:frame_segment}, a successful \textnormal{\textsc{Update}} returns $\Gamma:=T_iM_0^{-1/2}$ and $q_i^{\rm up}\in\R^m$. Set $N_i:=\Gamma\Gamma^\top$ and $N_0:=M_0^{-1}$.
\end{definition}

We show that each successful update preserves the initial error in every row score.

\begin{lemma}[Score increment]
\label{lem:frame_increment}
For $N_i:=\Gamma\Gamma^\top$ as in Definition~\ref{def:frame_proposal}, each successful update satisfies $q_{ir}^{\rm up}-a_r^\top N_i a_r=q_{0r}^+-a_r^\top N_0a_r$ for all $r\in[m]$.
\end{lemma}
\begin{proof}
For $i=0$, we have $T_0=I_n$ and $q_0^{\rm up}=q_0^+$ by
Lemma~\ref{lem:frame_root_draw} and the first update. For $i>0$, let $p$ be the parent.
If the sampled range is empty,
retain $T_p$ and $q_p^{\rm up}$. Then $N_i=N_p$ and the row bounds
are unchanged. Otherwise define $U:=N_pT$ and $B:=N_{*,i}TL^{-\top}$
as in Algorithm~\ref{alg:maintain_frame}.
The transformation gives
\[
 N_i=(I+(B-U)T^\top)N_p(I+T(B-U)^\top)
     =N_p-UU^\top+BB^\top,
\]
where the first step follows from the definition of $T_i$ and the
second follows by expansion using $T^\top N_pT=I$. The two squared
row norms in the update therefore give exactly the change in
$a_r^\top N_i a_r$. Induction from the root yields
$q_{ir}^{\rm up}=q_{0r}^++a_r^\top(N_i-N_0)a_r$.
\end{proof}

We establish the correctness and failure guarantees for \textsc{Update}.

\begin{lemma}[Frame update]
\label{lem:frame_update}
For cell inputs $M_i,G_i$ of Definition~\ref{def:frame_proposal}, \textnormal{\textsc{Update}} returns \textnormal{\textsc{Fail}} or $(T_iM_0^{-1/2},q_i^{\rm up})$ with the error and failure bounds of Lemma~\ref{lem:public_frame}.
\end{lemma}
\begin{proof}
Use the score identity of Lemma~\ref{lem:frame_increment}.
The test samples only $M_i-M_0$ and adds $M_0-N_i^{-1}$ exactly.
Lemmas~\ref{lem:frame_sampling_error} and~\ref{lem:frame_row_changes} give the sampling bound.
For independent standard Gaussian matrices $Z_1,Z_2\in\R^{n\times K'}$,
$K':=\lceil C'R\rceil$, the test compares the operator norm of
$H:=(\Gamma Z_1)^\top(E+M_0-N_i^{-1})(\Gamma Z_2)/K'$ with $c_2$,
where $E$ is the sampled difference. Lemma~\ref{lem:two_sided_sketch} bounds this norm.
The test releases only its pass bit. If a calculation fails or a budget is exceeded,
the update stops immediately. Apply Lemmas~\ref{lem:public_frame} and~\ref{lem:frame_initialize}
with exponent $A_*+2$ to the frame test and the root estimates, respectively.
A violation of the root bounds or
of any comparison on passed cells has probability at most
$2m^{-A_*-2}\le m^{-A_*}$. The premature failure bound of
Lemma~\ref{lem:public_frame} is at most $R^{-A_*}$.
\end{proof}

We bound the total running time of \textsc{Update} over one segment.

\begin{lemma}[Running time of \textsc{Update} in Algorithm~\ref{alg:maintain_frame}]
\label{lem:frame_update_time}
In a public frame segment satisfying Definition~\ref{def:frame_segment}, all calls to
$\textnormal{\textsc{Update}}(M_i,G_i)$ together take $O(R)$ time.
\end{lemma}
\begin{proof}
For an edge of length $j$, drawing and transforming the $b_i$ columns
takes $O(b_i)$ time. Each series has $k_j+1$ terms. Computing the
products with $G_i$ takes $O(1)$ time per term and column by
Lemma~\ref{lem:gram_query_time}. Computing $AB,AU$ takes $O(b_i)$ sparse
products. The total over positive indices is $O(R)$ time by the
sum of $b_i(1+k_j)$ in Lemma~\ref{lem:frame_path_work}. In each cell the
sampled products and the test $c_2^2I-H^\top H\succeq0$ take
$O(1)$ time by Lemmas~\ref{lem:frame_sampling_cost} and~\ref{lem:frame_work}.
There are $O(D)$ cells.
\end{proof}

We specify the rows and columns in a single query.

\begin{definition}[Frame batch]
\label{def:frame_batch}
Let $I\subseteq[m]$ satisfy $|I|\le n\poly(R)+\sqrt n\exp(o(R))+\exp(o(R))$.
Let $\Gamma:=T_jM_0^{-1/2}$ in cell $j$ and take a fixed number of Gaussian matrices
$Z\in\R^{n\times b}$ with $b=O(R)$. The batch consists of the columns of $\Gamma Z$ and the $\poly(R)$ stored columns in $\R^n$.
\end{definition}

We verify that \textsc{Query} returns the requested products for every column.

\begin{lemma}[Frame query]
\label{lem:frame_query}
For $I\subseteq[m]$ and each column $x$ in a batch satisfying Definition~\ref{def:frame_batch}, \textnormal{\textsc{Query}}$(I)$ returns $(a_r^\top x)_{r\in I}\in\R^{|I|}$.
\end{lemma}
\begin{proof}
For each selected low degree row $r$, joining by column index
assigns $x_j$ to every selected entry $A_{rj}$ of that column.
The sum by row is $a_r^\top x$. For each selected high degree row
this value was stored on insertion. Applying the coefficients of
the thin transformation to these values gives the row products in
the current frame by linearity.
\end{proof}

We analyze the running time of \textsc{Query} for an entire batch.

\begin{lemma}[Query cost]
\label{lem:frame_query_time}
For the row set $I$ of Definition~\ref{def:frame_batch}, \textnormal{\textsc{Query}}$(I)$ computes all products of Lemma~\ref{lem:frame_query} in $O(1)$ time per batch.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:sparse_packing} bounds the work and depth for
packing the selected entries. Lemma~\ref{lem:frame_work} gives
the $O(1)$ time bound for the joins, row sums, lookups and
thin products on the entire list.
\end{proof}

\subsection{Routing the data}
\label{subsec:routing_the_data}

We specify the input and output sizes for packing the marked records.

\begin{definition}[Sparse marks]
\label{def:packing_inputs}
Fix $L'>0$ and sufficiently large $C'$. Among $N\le2m^2$ records of width $w'=\poly(R)$, at most $N/R^{C'}$ are marked. The output length is a prescribed upper bound on their number.
\end{definition}

We bound the work and depth of packing the marked records and routing them back.

\begin{lemma}[Packing]
\label{lem:sparse_packing}
For the $N$ records of width $w'$ in Definition~\ref{def:packing_inputs}, packing, reduction to $O(N/R^{L'})$ positions before sorting and inverse routing each take $O(Nw')$ work and $O(R)$ depth.
\end{lemma}
\begin{proof}
Check the count by addition. For an empty output no routing is
needed. Take $L'\ge 2$, increasing it if necessary.
For each power of four $l'$ use a fixed $d$-regular bipartite
graph on two copies of $[l']$ with normalized second singular
value below $1/256$, allowing repeated edges and taking $d$ a
fixed multiple of eight. On the square torus
of side $\sqrt{l'}$ take the lazy walk holding with probability
one half and otherwise choosing uniformly the two unit
translations, the two shears adding three times one coordinate
to the other, and their inverses. Its norm on mean-zero
functions is bounded away from one. Otherwise there would be
mean-zero unit vectors asymptotically invariant under each map,
by the sum of squared differences and laziness. By the two
translations their squared Fourier mass outside frequencies
$(j,k)$ with $|j|,|k|<\sqrt{l'}/10$ tends to zero, using
centered representatives. Interchanging axes if needed,
the portion with $|j|\ge|k|$ there carries at least $1/2-o(1)$.
Its two shear images $(j,k\pm3j)$ are disjoint from it and
each other off zero, with no wraparound. Invariance gives
the same mass on both, a contradiction. Take a fixed power
with norm below $1/256$ on mean-zero vectors. The transition
matrix gives the claimed graph by clearing its fixed denominator.

Use $l'_0$ left vertices each holding $d/2$ blocks of $\lceil R\rceil$
records, rounding the vertex count up to a power of four and
padding with blank records. Each right vertex can hold $d/8$
blocks. Group four consecutive right vertices for the next
stage, so $l'_j=l'_0/4^j$ at stage $j$. Take
$\lceil L'\log_4 R\rceil$ stages. First find sets of possible
occupied vertices at every stage. Initially test for a mark in
each group. Propagate each flag to all its neighbors and then
take the disjunction in the grouping of four. Stage $j$ has at
most $d^jN/R^{C'}\le l'_j/16$ possible left vertices by choice of
$C'$. This part uses depth $O(\log R)$ and linear work.

Plan the routing decisions of all stages in parallel. Within a
stage start with the set of possible left vertices. At any round
let $U$ be the remaining set. Each right vertex accepts all
incident edges from $U$ if their count is at most $d/8$ and
rejects all otherwise. Remove left vertices with at least $d/2$
acceptances, assigning any $d/2$ of their accepted edges to their
blocks. If $H'$ denotes the set rejecting, then
\[
 |H'|/8\le |U|\,|H'|/l'_j+\sqrt{|U|\,|H'|}/256
\]
by splitting the two indicators into constant and mean-zero
parts. Thus $|H'|\le |U|/256$, and at most $2|H'|$ left vertices
remain by counting the rejected edges. We need only $O(R)$
rounds, each using constant depth and $O(l'_j)$ work. Every
right vertex receives at most $d/8$ assignments in total,
since after it first accepts, its candidate sets only decrease.
Order assignments there by fixed local edge labels.

All decisions together cost $O(R\sum_j l'_j)=O(N)$ work.
Move the blocks by these switches in order of the stages, using
blank blocks on unused edges. All marked records are retained
by the defining property of the possible sets. The work is
$O(w'R\sum_j l'_j)=O(w'N)$, of depth $O(\log R)$.
Sort the resulting records on their mark using
Lemma~\ref{lem:sorting_network} and take the required prefix.
The sorting uses $O(R)$ depth and $O(w'RN/R^{L'})$ work.
Store the switch decisions, including the sorting comparisons.
Reverse the switches with blanks on missing positions. Each stage
has the same work and depth in reverse order.
\end{proof}

We bound the work and depth of basic operations on small matrices.

\begin{lemma}[Small matrices]
\label{lem:small_matrix_arithmetic}
For real $k\times k$ matrices, the characteristic polynomial, determinant and inverse when defined take polynomial work and $O(\log^2(2k))$ depth.
\end{lemma}
\begin{proof}
Form the powers through
$k$ independently by binary powering. For a matrix $C$ let
$\det(I-zC)=\sum_{j=0}^k p_j z^j$.
We have
\[
 p_0=1,\qquad jp_j=-\sum_{i=1}^j p_{j-i}\tr[C^i],
\]
where the first equation follows by setting $z=0$. The second follows
by comparing coefficients of $z^{j-1}$ after multiplying the logarithmic
derivative $-\sum_{i\ge1}\tr[C^i]z^{i-1}$ by $\det(I-zC)$.

Compute the
solution of this unit triangular system by the finite geometric
series for its strictly triangular part, using the same parallel
powering. This gives the characteristic polynomial
$\sum_{j=0}^k p_j z^{k-j}$ and the determinant $(-1)^k p_k$. The characteristic equation then gives the inverse as
$-(C^{k-1}+p_1C^{k-2}+\cdots+p_{k-1}I)/p_k$.
Only real scalar operations are used.
\end{proof}

We specify the size limits on the stored lists and the selected row set.

\begin{definition}[Columns and selected rows]
\label{def:frame_lists}
Let $M_0\in\mathbb S_{++}^n$ be the root Gram matrix. In cell $j$, let
$\Gamma:=T_jM_0^{-1/2}$ and $N:=\Gamma\Gamma^\top$, where $T_j-I_n$ and $T_j^{-1}-I_n$
have rank $O(R)$ as in Lemma~\ref{lem:frame_path_work}. A stored list consists of $\poly(R)$ columns
in the original coordinates. A selected row set $I\subseteq[m]$ satisfies $|I|\le n\poly(R)+\sqrt n\exp(o(R))+\exp(o(R))$.
\end{definition}

We bound the cost of maintaining the Gaussian columns and inserting a new column.

\begin{lemma}[Frame columns]
\label{lem:frame_insert}
For the frame $\Gamma$ and Gaussian batch $Z$ of Definitions~\ref{def:frame_lists} and~\ref{def:frame_batch}, supplying $\Gamma Z$ across all changes costs $O(R)$ per segment. Inserting $x\in\R^n$ costs $O(1)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:delayed_parameters}, $R=\Theta(\log(4m))$,
$m\ge nR^{C_m}$ and $\mathcal T_d=\Omega(R)$. For the fixed powers in the
algorithm, $n\poly(R)=O(m)$ by the choice of $C_m$. Also
$\exp(o(R))=m^{o(1)}$, so $\sqrt n\exp(o(R))=O(m)$.
Thus $n\poly(R)+\sqrt n\exp(o(R))+\exp(o(R))$ work and $O(R)$ depth
correspond to $O(1)$ time by Definition~\ref{def:permitted_systems}. Only the
constants in the work and depth may depend on the fixed precision
and failure exponents.

At the root take independent columns $M_0^{-1}A^\top
\diag(\sqrt{w_0}/k_0)g$ with $g$ standard Gaussian.
These have covariance $M_0^{-1}$. Store a vector $x$ in the
root coordinates of a standard Gaussian as $h_x:=M_0^{-1/2}x$,
using $h_x^\top M_0 h_y$ for inner products. Include the
$M_0$ products at insertion whenever required. This uses only
permitted systems and sparse products. In particular the image
of $x$ by $\Gamma$ is $T_j h_x$. Applying the accumulated
transformation to a matrix of such columns uses the stored
root matrix and linear combinations of the transformation
columns. Keep public and private products separate. At restart
rebuild the inner products between all surviving columns and
the new matrices. These and the new inner products on insertion
use $n\poly(R)$ work of depth $O(R)$ by direct reductions.
For the earlier primal corrections $Z_{\rm p,o}$ retained in the representation
of $G$ in Lemma~\ref{lem:gram_resets}, we need only inner products with their stored columns.
Each insertion takes a constant number of sparse operations. The root has $O(R)$ columns and the transformations have total width $O(R)$.
\end{proof}

We analyze the cost of computing the row and matrix products in a batch.

\begin{lemma}[Frame products]
\label{lem:frame_work}
For rows $I$ and thin columns of Definition~\ref{def:frame_lists}, $O(1)$ batches of row images, $\poly(R)$ sampled diagonal and analogous thin products cost $O(1)$ given coefficients.
\end{lemma}
\begin{proof}
Let $\Gamma:=T_j M_0^{-1/2}$ be the frame in cell $j$. Let the stored lists of
$\poly(R)$ columns and the selected row set $I\subseteq[m]$ satisfy the bounds
of Definition~\ref{def:frame_lists}.
Use the stored products of Lemma~\ref{lem:frame_insert}. Take the threshold
for a high degree row to be $R^{J_0'}$ with a fixed exponent
exceeding the bound on all stored widths. At each insertion
of $x$ also retain $Ax$ on the high degree rows. The sum of
record widths there is at most $O(\nnz(A))$, padding each to
the maximum width. For the remaining rows mark the nonzeros
on the selected rows. Their count is at most $R^{J_0'}$ times
the selected count. Apply Lemma~\ref{lem:sparse_packing} to
the row records, to these nonzeros and to the high degree
records separately, padding the high degree list to
$\lceil(\nnz(A)+m)/R^{J_0'}\rceil$ positions. The full costs
are linear in $\nnz(A)+m$ and of depth $O(R)$. Choose $C_m$
sufficiently large for all the count bounds, including the
prescribed final length of each list.
Join the selected nonzeros with the $n$ source rows by sorting
on column index with a source flag by Lemma~\ref{lem:sorting_network}.
Copy a source within its run by parallel doubling. Sort by
row index and sum the contributions within each run by the
same method. This supplies the remaining images and also
permits the reverse products. The lengths after packing
allow $\poly(R)$ work per entry and depth $O(R)$ overall,
including all the stated products and reductions.
The cost does not include a factor $n$ multiplying the selected
length.

A full change of one vector can instead use $A$ or $A^\top$
directly. All scalar products with the thin factors then take
$n\poly(R)$ work. For small matrices of order $\poly(R)$ use
parallel products and traces of powers as in
Lemma~\ref{lem:small_matrix_arithmetic}. In particular test a spectral
norm at threshold $s$ using $F:=s^2I-B^\top B$. Nonnegativity
of every coefficient of $\det(I+zF)$ is equivalent to
$F\succeq0$, since a negative eigenvalue gives a positive root.
These tests use $\poly(R)$ work of depth $\poly(\log R)$.
\end{proof}

\subsection{Sampling the coefficients}
\label{subsec:sampling_signed_coefficients}

We define the sampling weight of each row.

\begin{definition}[Sampling weights]
\label{def:sampling_weights}
Let $N:=\Gamma\Gamma^\top$ and let $q^{\rm up}\in\R^m$ satisfy
$q_i^{\rm up}\ge a_i^\top N a_i$ for $i\in[m]$. For $\lambda'\in\R^m$, the sampling
weights are $|\lambda_i'|q_i^{\rm up}$. We assume
$\sum_{i=1}^m |\lambda_i'|q_i^{\rm up}\le B_a$ with
$1\le B_a\le\sqrt n\poly(R)+\exp(o(R))$.
\end{definition}

We specify the matrices to be approximated from a common sample of rows.

\begin{definition}[Sampled matrices]
\label{def:sample_targets}
Let $|\lambda_i'|q_i^{\rm up}$ be the sampling weights of Definition~\ref{def:sampling_weights}. For $\exp(O(R))$ prescribed multiplier vectors $v$ with $\|v\|_\infty\le1$ independent of the selectors, the targets are $\Gamma^\top A^\top\diag(v\lambda')A\Gamma$, with entrywise products.
\end{definition}

We bound the Frobenius error simultaneously for all these matrices.

\begin{lemma}[Sampling error]
\label{lem:frame_sampling_error}
For fixed $J'>0$, one sample of $n\poly(R)+\exp(o(R))$ rows gives Frobenius error at most $R^{-J'}$ on all targets of Definition~\ref{def:sample_targets} except with probability $e^{-\Omega(R^2)}$.
\end{lemma}
\begin{proof}
Fix $J'>0$. Let $q_i^{\rm up}\ge a_i^\top\Gamma\Gamma^\top a_i$ and suppose the
sampling weights $|\lambda_i'|q_i^{\rm up}$ have sum at most $B_a$ with $B_a$ in the
range of Definition~\ref{def:sampling_weights}.
Set $b':=R^{-2J'-3}/B_a$. Independently retain row $i$ with probability $\min\{1,|\lambda_i'|q_i^{\rm up}/b'\}$ and divide each retained coefficient by its probability. Uniform random numbers
are available as $\exp(-(g_1^2+g_2^2)/2)$ with two independent
standard normal variables. Test the indicated absolute budget
and a count cap $4B_a/b'$ by summation. Exponential Markov
bounds the probability of exceeding this count by
$\exp(-\Omega(B_a/b'))$.

For any prescribed multipliers write $Z$ for the centered
matrix sum, $Z'$ for an independent copy. The nonsaturated
summands before centering have Frobenius norm at most $b'$,
so $\E[\|Z\|_\F^2]\le b'B_a$. Thus
\[
 \Pr[\|Z\|_\F>R^{-J'}]\le2\Pr[\|Z-Z'\|_\F>R^{-J'}/2].
\]
For the difference condition on the unordered pair of selectors
at each position. Except on the event that their total count
exceeds $8B_a/b'$, this is a sum with independent signs and
squared Frobenius norms summing to at most $8b'B_a$. Its expected
norm is at most $\sqrt{8b'B_a}$. Revealing the signs successively
changes the conditional expectation of the norm by at most twice
each corresponding summand norm. Applying the exponential
moment bound for bounded martingale differences gives a tail
$\exp(-\Omega(R^3))$ at the required threshold. This moment
bound follows by convex interpolation of the exponential at
the two endpoints and $\cosh x\le e^{x^2/2}$. Take the union
bound.
\end{proof}

We analyze the cost of sampling rows and computing the matrix products for one or more coefficient vectors.

\begin{lemma}[Sampling cost]
\label{lem:frame_sampling_cost}
Sampling in Lemma~\ref{lem:frame_sampling_error} and the products of Lemma~\ref{lem:frame_work} cost $O(1)$ time for one full vector or $\poly(R)$ vectors on a common $I$ of Definition~\ref{def:frame_batch}.
\end{lemma}
\begin{proof}
The selectors and budget checks take one scan and parallel reductions. Pack the selected rows by Lemma~\ref{lem:sparse_packing} and apply Lemma~\ref{lem:frame_work} to their common list.
\end{proof}
We define a two-sided Gaussian sketch of a matrix.

\begin{definition}[Two Gaussian maps]
\label{def:cross_sketch}
Let $T$ be a fixed matrix of order at most $2m^2$ with $d_1$ rows and $d_2$ columns.
For $K'\in\mathbb Z_{>0}$, let $Z_1\in\R^{d_1\times K'}$ and $Z_2\in\R^{d_2\times K'}$
be independent standard Gaussian matrices. Let $T':=Z_1^\top T Z_2/K'$. Fix $c'>0$ and take $K'/R$ sufficiently large.
\end{definition}

We compare the operator and Frobenius norms of the sketch and the original matrix.

\begin{lemma}[Two-sided sketch]
\label{lem:two_sided_sketch}
For the sketch $T':=Z_1^\top T Z_2/K'$ of Definition~\ref{def:cross_sketch}, with probability at least $1-m^{-A_*}$, $\|T\|_{\op}/2\le\|T'\|_{\op}\le C(\|T\|_{\op}+\|T\|_\F/\sqrt{K'})$ and $|\|T'\|_\F-\|T\|_\F|\le c'\|T\|_\F$.
\end{lemma}
\begin{proof}
Apply $Z_2^\top$ to a leading right singular vector and use
its normalized image $v$ to see that
$\|T Z_2 v\|\ge\sqrt{K'/2}\|T\|_{\op}$ by the chi-square tail.
Condition on $Z_2$ and use the same lower estimate on this image
with $Z_1$. For the upper bound take $1/4$-nets of cardinality
at most $9^{K'}$ on the two spheres. Each scalar product on the
nets has log moment at $s$ bounded by
$s^2\|T\|_\F^2/(K')^2$ for $|s|\le K'/(2\|T\|_{\op})$ by
the product formula $\prod_i(1-s^2\sigma_i(T)^2/(K')^2)^{-1/2}$.
Exponential Markov, the union bound and approximation by the nets
prove the upper bound. For the Frobenius norm apply the chi-square tail
to all rows after the first multiplication, then to the columns
conditionally on those rows. This proves the two assertions.
\end{proof}

\subsection{The public frame}
\label{subsec:delayed_public_frame}

We introduce step weights that bound the relative change in the delayed Gram matrix.

\begin{definition}[Step weights for the public frame]
\label{def:frame_step_weights}
Consider a prefix of Gram updates satisfying Definition~\ref{def:gram_prefix} and
let $h:=a^2/D$ as in Definition~\ref{def:delayed_parameters}. At step $j$ of duration
$t\in(0,h]$, let $w,k$ be the weights and scales, $G,M$ the delayed and diagonal
Gram matrices, $W:=G^{-1/2}MG^{-1/2}-I$ and $v_i:=G^{-1/2}a_i/k_i$ as in
Definition~\ref{def:delayed_state}. Denote the updated weights, scales and delayed
matrix by $w^+,k^+>0$ and $G^+$.
Assume $\|W\|_{\op}\le\omega$ and $\|W\|_\F=O(D)$ at the input.
Let $b_j\ge1$ satisfy $tb_j\le Ch$, $\sum tb_j\le CD$ per period and
$\|G^{-1/2}G^+G^{-1/2}-I\|_\F\le Ctb_j$.
\end{definition}

We define the cells and segments of the public frame.

\begin{definition}[Segments of the public frame]
\label{def:frame_segment}
Let the step weights $b_j\ge1$ and the updates from $(w,k,G)$ to $(w^+,k^+,G^+)$
satisfy the bounds of Definition~\ref{def:frame_step_weights}.
For $X_i\ge0$ require both $C_X:=\sum_i X_i v_i v_i^\top$ of Definition~\ref{def:delayed_coordinates} and
\[
 \sum_i |w_i^+/(k_i^+)^2-w_i/k_i^2|G^{-1/2}a_i a_i^\top G^{-1/2}
\]
to have Frobenius norm $O(1)$ and trace $O(\sqrt n)$.
A segment starts at initialization or a restart with root Gram matrix $M_0$.
For sufficiently small fixed $\Delta>0$, it consists of
$J:=2^{\lfloor\log_2(D/\Delta)\rfloor}$ cells, truncated on rejection or group completion.
Each cell starts at a committed state and lasts until $\sum t b_j$ first reaches $\Delta$.
\end{definition}

We fix the parameters and notation for the public frame in each cell.

\begin{definition}[Public cells]
\label{def:public_cells}
Fix $A_*>0$ and a sufficiently small $c_0>0$. Choose $\omega,\Delta>0$ sufficiently
small in terms of $c_0$. Consider a public frame segment satisfying Definition~\ref{def:frame_segment}
with root Gram matrix $M_0$ and at most $J:=2^{\lfloor\log_2(D/\Delta)\rfloor}$ cells. In cell $j$ set $\Gamma:=T_jM_0^{-1/2}$ and $N:=\Gamma\Gamma^\top$.
\end{definition}

We relate segments to periods and bound the change in the Gram matrix across cells.

\begin{lemma}[Cell counts]
\label{lem:frame_periods}
For threshold $\Delta$ in Definition~\ref{def:public_cells}, each segment meets $O(1)$ periods and each period meets $O(1)$ full segments. The log eigenvalue distance across $j$ cells is $O(D+j\Delta)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:frame_segment} the relative Frobenius
change of $G$ is $O(t b_j)$, where $t b_j\le Ch=o(\Delta)$.
The travel over a cell is $O(\Delta)$ and since $b_j\ge1$
its physical duration is at most $2\Delta$. The segment
therefore lasts at most $2D$. Conversely on a period
$\sum t b_j\le C D$ by the same definition. A complete segment uses at least $D/2$
of this quantity over all the periods it touches. These bounds
prove both counting assertions.
For two observations $j$ cells apart the Euclidean norm of the
logarithms of the relative eigenvalues of $M$ is $O(D+j\Delta)$
by Lemma~\ref{lem:endpoint_gram_comparison} with $T\le2j\Delta$.
\end{proof}

We bound the logarithmic error of each proposal $N_i$ relative to $G_i^{-1}$.

\begin{lemma}[Frame error]
\label{lem:frame_path}
On a segment of Definition~\ref{def:public_cells} set $\epsilon_j:=c_1(j/J)^{1/8}$ for small $c_1>0$. Except with probability $R^{-A_*-2}$ all proposals $N_i$ have log error $O(\omega+c_1)$ relative to $G_i^{-1}$.
\end{lemma}
\begin{proof}
At the root take $N_0:=M_0^{-1}$. For $i>0$, let $j$ be the largest power
of two dividing $i$ and let $p:=i-j$ be the parent. Algorithm~\ref{alg:maintain_frame}
uses the tolerance and batch size
\[
 \epsilon_j:=c_1(j/J)^{1/8},\qquad
 b_i:=\lceil C(\log(eR)+(1+(j\Delta)^2)/\epsilon_j^2)\rceil .
\]
Take $b_i$ fresh independent Gaussian columns $z_l$ of
covariance $N_p$ using the transforms on the path to the
parent. Store $G_p$ for the active parents.
At the current cell use
\[
 N_{*,i}:=M_i^{-1/2}\sum_{r=0}^{k_j}
       (I-M_i^{-1/2}G_i M_i^{-1/2})^r M_i^{-1/2}.
\]
Since $\|I-M_i^{-1/2}G_i M_i^{-1/2}\|_{\op}\le 2\omega$, the relative operator error
for $G_i^{-1}$ is at most $(2\omega)^{k_j+1}\le\epsilon_j$ by the geometric series
identity. Thus $k_j=O(1+\log(J/j))$ suffices.
Each power series action uses $O(1+k_j)$ permitted solves
and products by $G_i$, pairing the two inverse square roots
at every occurrence of $M_i$.
Take a basis $T$ of the span of $(G_i-G_p)z_l$,
normalized by $T^\top N_p T=I$. Use
\[
 \begin{aligned}
 L L^\top&:=T^\top N_{*,i}T,\\
 N_i&:=N_p-N_pTT^\top N_p+
       N_{*,i}T(T^\top N_{*,i}T)^{-1}T^\top N_{*,i},
 \end{aligned}
\]
where $L$ is lower triangular with positive diagonal. If the
span is empty take $N_i=N_p$. A parent sample $z$ independent
of this pilot is transformed by
\[
 z\mapsto z+(N_{*,i}TL^{-\top}-N_pT)T^\top z.
\]
Indeed $z-N_pTT^\top z$ and $T^\top z$ are uncorrelated,
with the latter of covariance $I$. The transform is invertible
since it fixes $\ker T^\top$ and induces $L$ under $T^\top$.

For the analysis define
\[
 F:=N_p^{1/2}G_iN_p^{1/2},\quad F_p:=N_p^{1/2}G_pN_p^{1/2},
 \quad U:=N_p^{1/2}T,\quad Q:=I-UU^\top .
\]
The columns of $U$ span the range of $F-F_p$ applied to a
standard Gaussian matrix of width $b_i$.
Suppose the eigenvalues of $F_p$ lie in $[e^{-\eta_p},e^{\eta_p}]$
with $\eta_p\le1/10$. For the two matrices $G_p,G_i$ the
relative log eigenvalue list has Euclidean norm $O(j\Delta)$, since
only the travel in $G$ occurs. Discarding the logarithms of
magnitude above one gives a decomposition of $F-F_p$ into
a matrix of rank $O((j\Delta)^2)$ and one of Frobenius norm
$O(j\Delta)$ by the bounded congruence with $G_p^{1/2}N_p^{1/2}$.
The Gaussian range argument of Lemma~\ref{lem:gaussian_range} gives
\[
 \|Q(F-F_p)Q\|_{\op}\le \epsilon_j
\]
except with conditional probability $C e^{-c'b_i}$.
Indeed match the largest $\lfloor c'' b_i\rfloor$ coordinates by
the Gaussian right inverse of norm $O(1/\sqrt{b_i})$. The
remaining operator norm is $O(j\Delta/\sqrt{b_i})$ and the
tail times the Gaussian has norm $O(j\Delta)$ by a sphere net.
Use the entire range if smaller. On the image of $Q$ the
eigenvalues of $Q F Q$ thus lie in $[e^{-\eta'},e^{\eta'}]$
with $\eta':=\eta_p+O(\epsilon_j)$.

Write $B':=N_p^{-1/2}N_{*,i}N_p^{-1/2}$ and
$\mathcal C(V):=VU(U^\top VU)^{-1}U^\top V$.
We have
\[
 N_p^{-1/2}N_iN_p^{-1/2}=Q+\mathcal C(B'),\qquad
 F^{-1}=Q(QFQ)^\dagger Q+\mathcal C(F^{-1}),
\]
where the first equation follows by conjugating the update for $N_i$
by $N_p^{-1/2}$. The second equation follows from the elimination
formula in Lemma~\ref{lem:restricted_inverse}.
Replacing $Q(QFQ)^\dagger Q$ by $Q$ costs at most $\eta'$
in relative log error.

Define $W':=F^{-1/2}U(U^\top F^{-1}U)^{-1/2}$
and $V:=F^{1/2}B'F^{1/2}$. Then $(W')^\top W'=I$ and
$\|V-I\|_{\op}\le \epsilon_j$ by congruence. We have
\[
 F^{1/2}(\mathcal C(B')-\mathcal C(F^{-1}))F^{1/2}
 =VW'((W')^\top VW')^{-1}(W')^\top V-W'(W')^\top ,
\]
of norm $O(\epsilon_j)$ by expanding both outer factors and
the middle inverse at identity. The new log error is at most
$\eta_p+O(\epsilon_j)$. The root error is $O(\omega)$.
As each path has at most one edge of each length, the errors
sum to $O(\omega+c_1)$ on the event of accurate ranges.
Choose both constants sufficiently small. The event fails with
probability at most $R^{-A_*-2}$ by conditioning before each
range and summing the bounds.
\end{proof}

We bound the construction time and the width of the frame transformations.

\begin{lemma}[Path cost]
\label{lem:frame_path_work}
The construction of Lemma~\ref{lem:frame_path} takes $O(R)$ time per segment. Each $T_j$ and $T_j^{-1}$ differs from $I$ by a thin transformation of total width $O(R)$.
\end{lemma}
\begin{proof}
All columns and bases are computed using
Lemmas~\ref{lem:gram_basis}, \ref{lem:frame_work}
and~\ref{lem:gram_resets}. The accumulated transformation $T_i$
is the product of the transformations of Lemma~\ref{lem:frame_path} from the root,
so its inverse can be retained by using the inverses in reverse
order. Retain also the combined transformation and
its inverse in thin form at each active parent. In fact
\[
 (I+LB^\top)(I+UV^\top)=I+UV^\top+
                L(B^\top+(B^\top U)V^\top)
\]
locally for thin factors. Use the reversed product for the
inverse. Only the new left columns need images on insertion.
Each combination uses $n\poly(R)$ work and $O(R)$ depth.
Dense products, triangular inversions and eliminations of order
$O(R)$ use $\poly(R)$ work and $O(R)$ depth. In particular
successively pivot in a Gram matrix in the given order, skipping
zero pivots and using a parallel rank-one update for each
positive pivot. The independent columns can then be normalized by
a triangular inverse computed by repeated squaring. Products with
$n$ rows use $n\poly(R)$ work and depth $O(R)$.
The total width and sparse cost at positive indices are bounded by
\[
 \begin{aligned}
 &C\sum_{j=1,2,4,\ldots,J}\frac Jj
   (\log(eR)+(1+(j\Delta)^2)(J/j)^{1/4})(1+\log(J/j))\\
 &\qquad=O(J\log^2(eR)+J^{5/4}\log(eR)+J^2\Delta^2)=O(R),
 \end{aligned}
\]
where the first step follows by summing over $j=J2^{-k}$.
The quadratic term contributes $O(J^2\Delta^2)$ since
$\sum_{k\ge0}(1+k)2^{-3k/4}<\infty$.
The second step follows from $J\le D/\Delta$ in
Definition~\ref{def:frame_segment}, with $\Delta$ fixed and $D=\sqrt R$.
\end{proof}

We show that the row score estimates remain accurate throughout a segment.

\begin{lemma}[Public estimates]
\label{lem:public_scores}
For the proposals in Lemma~\ref{lem:frame_path}, $a_r^\top N a_r\le q_r^{\rm up}\le a_r^\top(N+M_0^{-1})a_r$ for all rows throughout the segment except with probability $m^{-A_*-2}$.
\end{lemma}
\begin{proof}
Use a fresh set of root columns independent of all
comparison, direction and trial arrays. With these columns
compute $q_{0r}^+$ between $a_r^\top M_0^{-1}a_r$
and twice this value by inflated sample means of squares on
$C R$ independent Gaussian columns, except with probability
$m^{-A_*-2}$ by the chi-square tail. Set
\[
 q_r^{\rm up}:=q_{0r}^++a_r^\top(N_i-M_0^{-1})a_r .
\]
The signed term is computed exactly from the parent by adding the
difference of the squared row norms of $A N_{*,i}T L^{-\top}$
and $A N_p T$. This costs $O(b_i)$ sparse products and row
operations per edge. Keep the vectors for the active parents.
The displayed row bounds hold even for an inaccurate proposal. The total cost is $O(R)$ by Lemma~\ref{lem:frame_path_work}.
\end{proof}

We specify the bounds that the frame and the score estimates must satisfy.

\begin{definition}[Frame comparisons]
\label{def:frame_comparisons}
For the frame of Definition~\ref{def:public_cells}, require the bounds of Lemma~\ref{lem:public_scores} and
\[
 \begin{gathered}
 \|I-\Gamma^\top G\Gamma\|_{\op}+\|I-\Gamma^\top M\Gamma\|_{\op}\le c_0,\\
 \|I-\Gamma^\top G\Gamma\|_\F+\|I-\Gamma^\top M\Gamma\|_\F\le CD.
\end{gathered}
\]
\end{definition}

We verify the bounds for accepted frames and estimate the probability of early failure.

\begin{lemma}[Public frame]
\label{lem:public_frame}
On a segment of Definition~\ref{def:public_cells} all passed cells meet Definition~\ref{def:frame_comparisons} with probability $\ge1-m^{-A_*}$. Early failure on the valid prefix has probability $\le R^{-A_*}$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:frame_path} and~\ref{lem:frame_path_work} to construct the proposals and Lemma~\ref{lem:public_scores} for their estimates. The log eigenvalue estimate is Lemma~\ref{lem:frame_periods}.
Test $M_i-N_i^{-1}$ in the proposed frame, using
Lemmas~\ref{lem:frame_sampling_error} and~\ref{lem:frame_sampling_cost} for $M_i-M_0$ with the absolute budget in
Lemma~\ref{lem:frame_row_changes}, and the exact thin term $M_0-N_i^{-1}$.
Test the operator norm by Lemma~\ref{lem:two_sided_sketch} with two
independent Gaussian arrays of width $K'=\lceil C'R\rceil$.
For the test use the estimates $q_r^{\rm up}$ without any further
minimum. Reject on excess of a budget or failure of a calculation.
Reject also if the compressed norm exceeds a small fixed $c_2$.
Use $c_2$ sufficiently small compared with $c_0$.
For the term $N_i^{-1}$ on these arrays one only needs the
products by $M_0$ and the exact thin transformations, as in
Lemma~\ref{lem:frame_work}.

By the lower bound in Lemma~\ref{lem:two_sided_sketch}, a pass gives
$\|I-\Gamma^\top M_i\Gamma\|_{\op}\le 3c_2$ except with
probability $m^{-A_*-2}$, including the sampling error.
Under this comparison the Frobenius norm is at most $C D$.
Indeed in the $M_i$ frame the difference $M_i-M_0$ is the sum
of a matrix of rank $O(D^2)$ and a matrix of Frobenius norm
$O(D)$ by the log eigenvalue estimate, splitting at log magnitude
one. Apply the bounded change to the proposed frame and add
$M_0-N_i^{-1}$ of rank $O(R)$. The tail after removing that
many singular values has Frobenius norm $O(D)$. The removed
part has the same bound by the full operator comparison.
Throughout the cell add the two endpoint differences between
$G$ and $M$ and the travel of $G$, taking $\omega,\Delta$
sufficiently small. This proves both comparisons.

On accurate proposals we may require a sufficiently small
multiple of $c_2$ as operator error, so the same Frobenius
argument and sufficiently large $K'/R$ give passage by the upper
bound of Lemma~\ref{lem:two_sided_sketch}. The budget for the accurate
proposal follows from Lemma~\ref{lem:frame_row_changes}.
Use a separate pair of arrays for this test and compare with
a computation prescribing passage every time. Until a first
rejection, the tests agree with this computation and their
inputs in it are independent of the pair. Sum the failure
probabilities on these inputs, stopping when a required true
bound fails. The tests take $O(1)$ time per cell after the
root setup. This proves the assertions.
\end{proof}

We define the changes in the diagonal coefficients relative to the segment root.

\begin{definition}[Diagonal differences]
\label{def:frame_changes}
On a committed prefix, let $w_s,k_s\in\R_{>0}^m$ be the weights and scales at a time $s$
within $O(D\log(eR))$ of the current time. Let $w_0,k_0$ be their values at the
segment root and let $\lambda_i':=w_{s,i}/k_{s,i}^2-w_{0,i}/k_{0,i}^2$ for $i\in[m]$. Also allow the coefficient of $a_i a_i^\top$ in the diagonal Gram part of $G_s$ from Lemma~\ref{lem:gram_resets} in place of $w_{s,i}/k_{s,i}^2$.
\end{definition}

We bound the total sampling weight of these changes.

\begin{lemma}[Row changes]
\label{lem:frame_row_changes}
Given the operator and score bounds of Definition~\ref{def:frame_comparisons} for frames or proposals, each change of Definition~\ref{def:frame_changes} gives $\sum_i|\lambda_i'|q_i^{\rm up}\le B_a:=\sqrt n R^{C_a}+e^{R^{.6}}$ for large $C_a$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:frame_segment} each absolute increment
and $C_X$ separately have Frobenius norm $O(1)$ and trace
$O(\sqrt n)$ in their own frame. Transport the increment to the inverse Gram at the
root or the current inverse Gram. The trace increases by at
most $\exp(O(D\log(eR)))$ by Frobenius Cauchy--Schwarz, since
Lemma~\ref{lem:endpoint_gram_comparison} with $T=O(D\log(eR))$
gives this bound for the Frobenius norm of the difference
between the relative matrix and the identity. A comparable change at the destination
costs a constant factor in the resulting trace, by positivity.
Thus the same upper bound up to constants applies to absolute
coefficients weighted by $q_i^{\rm up}$.
Sum over $\poly(R)$ steps using Definition~\ref{def:gram_prefix}.

For a step of duration $t_j$, let $d_j:=(1+\theta t_j/\sqrt n)(1-t_j/D)$ and
$c_j:=(1+\theta t_j/\sqrt n)t_j/D$ as in the proof of Lemma~\ref{lem:gram_resets}.
Then $1-d_j\ge t_j/(2D)$ and $c_j+d_j-1=\theta t_j/\sqrt n$.
Including the anchor, the coefficients of the Grams sum to
$1+O(D/\sqrt n)$ by summing
$(c_j+d_j-1)\prod_{i>j}d_i$. Each additional coefficient of
an increment $C_X$ is bounded by a constant. Subtract the
reference Gram with each term and add the remaining excess
times the reference Gram. Its trace in its own frame costs
$O(D\sqrt n)$ and its additional trace after transport satisfies
the preceding exponential bound, using the Frobenius norm
$O(D)$ of the excess. The reset in Lemma~\ref{lem:gram_resets}
starts the same calculation with a single Gram and thin terms.
This proves the claim.
\end{proof}

\section{Data structure for maintaining spectral factors and row prices}
\label{sec:spectral_prices}

\subsection{Main result}
\label{subsec:spectral_prices_main_result}

We present the data structure that maintains the two spectral factors and computes both prices for every row.

\begin{theorem}[\textnormal{\textsc{MaintainPrices}}]
\label{thm:maintain_prices}
Let $A\in\R^{m\times n}$ have full column rank and nonzero rows $a_i^\top$ for $i\in[m]$.
Let $R:=C_\lambda\ell$, $D:=\sqrt R$ and $h:=a^2/D$ as in Definition~\ref{def:delayed_parameters}.
Assume $m\ge m_0$, $n\ge C_nR$, $m\ge nR^{C_m}$ and $\mathcal T_d=\Omega(R)$.
As in Definition~\ref{def:permitted_systems}, $O(s)$ time means $O(s\mathcal T_w)$ work and
$O(s\mathcal T_d)$ parallel depth. For weights and scales $w,k\in\R_{>0}^m$ and a delayed
Gram matrix $G\in\mathbb S_{++}^n$, let
\[
 M:=A^\top\diag(w/k^2)A,\qquad W:=G^{-1/2}MG^{-1/2}-I,\qquad v_i:=G^{-1/2}a_i/k_i
\]
as in Definition~\ref{def:delayed_state}. Let $\Gamma:=T_j M_0^{-1/2}\in\R^{n\times n}$ be the public frame
with root Gram matrix $M_0$ and cell transformation $T_j$ from Theorem~\ref{thm:maintain_frame}.
Fix a sufficiently small $\omega>0$ and assume $-\omega I\prec W\prec\omega I$.
For $\sigma\in\{+1,-1\}$, let $X:=W/\omega$, $A_\sigma:=I-\sigma X$ and $B_X:=X^2(I+\omega X)^{-2}$ as in
Definition~\ref{def:spectral_energy}.

The data structure \textnormal{\textsc{MaintainPrices}} (Algorithms~\ref{alg:maintain_prices}
and~\ref{alg:prices_query}) stores two factors $S_\sigma\in\R^{n\times n}$ in the inverse representation. Let
\[
 F_\sigma:=S_\sigma A_\sigma-B_X,\qquad
 T_\sigma:=S_\sigma^\top S_\sigma,\qquad T:=T_+-T_- .
\]
It maintains a primal approximation $Z_{\rm p}$ and an inverse approximation $Z_{\rm i}$ to $T$,
and an inverse approximation $Z_c$ to $T_++T_-$. All three matrices are in $\mathbb S^n$.
Fix sufficiently small tolerances $\eta_f,\eta_z>0$ and then choose $a>0$ sufficiently small.
The error estimates are uniform as the tolerances decrease. The costs may depend on them.
The data structure supports the following procedures.
\begin{itemize}
\item[(a)] $\textnormal{\textsc{Initialize}}(M\in\mathbb S_{++}^n)$.
It takes the initial Gram matrix $M$ as input. It sets $G:=M$, starts both factors at zero
with all three lists empty and sets $b_j:=1$. The running time is $O(R)$.
\item[(b)] $\textnormal{\textsc{Update}}(M,G\in\mathbb S_{++}^n,\Gamma\in\R^{n\times n})$.
It takes the current Gram matrices $M,G$ and the public frame $\Gamma$ as input.
It corrects both factors and both approximations to $T$, then refreshes $Z_c$, the clock and the two stored diagonals.
It returns \textnormal{\textsc{Fail}} if a direction request fails or a budget is exceeded.
At each completed input,
\[
 \max_\sigma\|F_\sigma\|_{\op}\le\eta_f,\qquad
 \max_{v\in\{\mathrm p,\mathrm i\}}\|T-Z_v\|_{\op}\le\eta_z,\qquad
 \tfrac12(T_++T_-)\preceq Z_c\preceq 2(T_++T_-).
\]
After setup, each direction request or attempt takes $O(1)$ time. All updates together take
$O(R)$ time per segment, including refreshes and rebuilding at a restart.
\item[(c)] $\textnormal{\textsc{Query}}(k\in\R_{>0}^m)$.
It takes the current row scales $k$ as input. At a completed input it returns the clock $b_j$,
the stored representation of $Z_c$ and the row prices $(L_i)_{i\in[m]},(\nu_i^c)_{i\in[m]}\in\R^m$, where
\[
 b_j:=1+(\sqrt{a_+}+\sqrt{a_-})/D,\qquad
 L_i:=v_i^\top Z_{\rm i}v_i/D,\qquad \nu_i^c:=v_i^\top Z_c v_i \quad (i\in[m]).
\]
Here $a_\sigma$ is the sum of the fourth powers of the singular values of $S_\sigma$
computed with the estimated Gram on both sides. The running time is $O(1)$.
\item[(d)] $\textnormal{\textsc{Compress}}(M,G\in\mathbb S_{++}^n,\Gamma\in\R^{n\times n},k\in\R_{>0}^m)$.
It takes the Gram matrices $M,G$, the public frame $\Gamma$ and the row scales $k$
at a valid period boundary as input. It calls $\textnormal{\textsc{Update}}(M,G,\Gamma)$ once.
If the update fails, it returns \textnormal{\textsc{Fail}}. Otherwise it calls $\textnormal{\textsc{Query}}(k)$ once for all rows,
compresses both factors and resets $Z_{\rm p}$ and $Z_{\rm i}$ to the new $T$ for the next period.
Each compressed factor has rank $O(D^2/\eta_f)$ with $\|F_\sigma\|_{\op}\le33\eta_f$
and $\|F_\sigma\|_\F\le CD$. The next completed update restores the tolerance $\eta_f$.
It returns \textnormal{\textsc{Pass}} on success. The running time is $O(R)$ per boundary.
\end{itemize}
Consider a valid prefix of a period with $\sum h\le3D+h$ satisfying the input and movement bounds of
Definition~\ref{def:spectral_prefix}. The guarantees hold through the first budget crossing
provided that the corrections satisfy Lemma~\ref{lem:realize_poles} and the sampled
row sums meet the error bounds of Lemma~\ref{lem:frame_sampling_error}, as in Lemma~\ref{lem:pole_tracking}.
There are $O(R)$ inserted columns per period, including a final or unfinished query.
The total running time is $O(R)$ per segment.
\end{theorem}
\begin{proof}

\textbf{Proof of Part (a).}
By Lemma~\ref{lem:prices_initialize}, both factors and all three
lists start at zero. In particular $F_\sigma=0$ and $T-Z_v=0$
for $v\in\{\mathrm p,\mathrm i\}$.

\textbf{Proof of Part (b).}
On the stated events Lemma~\ref{lem:prices_update} gives the two
error bounds at every completed input. Its call to \textsc{Refresh}()
gives the comparison for $Z_c$ and maintains the clock by Lemma~\ref{lem:prices_refresh} and both diagonals by Lemma~\ref{lem:prices_diagonals}.

\textbf{Proof of Part (c).}
By Lemmas~\ref{lem:prices_query} and~\ref{lem:prices_query_time}, the stored clock and diagonals give
$b_j$ and both prices $L_i,\nu_i^c$ for every row in $O(1)$ time.

\textbf{Proof of Part (d).}
By Lemma~\ref{lem:prices_compress}, a failed update ends the call before the query.
By Lemma~\ref{lem:prices_restart}, after a successful compression both velocity errors vanish and each factor has rank $O(D^2/\eta_f)$ with
$\|F_\sigma\|_{\op}\le33\eta_f$ and $\|F_\sigma\|_\F\le CD$.
By the same lemma these are valid starting data for the next period.
The next completed update restores the tolerance $\eta_f$.

Lemma~\ref{lem:prices_update_time} counts $O(R)$ inserted columns per
period, including the endpoint corrections. The compressed lists
also have $O(R)$ columns since $D^2=R$ and $\eta_f$ is fixed.
Initialization takes $O(R)$ time by Lemma~\ref{lem:prices_initialize_time}.
Lemma~\ref{lem:prices_update_time} gives $O(R)$ time per segment for
the updates, including all refreshes and the rebuilding at a restart.
Lemmas~\ref{lem:prices_query_time} and~\ref{lem:prices_compress_time} give the
same total for all queries and boundary compressions. Summing gives
$O(R)$ time per segment.
\end{proof}

Algorithm~\ref{alg:maintain_prices} stores $S_\sigma,Z_{\rm i},Z_c$ in inverse coordinates
$C_o:=G^{-1/2}CG^{-1/2}$ and $Z_{\rm p}$ in primal coordinates $Z_{\rm p,o}:=G^{1/2}Z_{\rm p}G^{1/2}$
as in Definition~\ref{def:delayed_coordinates}. Write $\|u\|_G^2:=u^\top G u$ for $u\in\R^n$.
At the current input let $E_o:=(M-G)/\omega$ and $A_{\sigma,o}:=G-\sigma E_o$.
For the current lists define the following $n\times n$ matrices as in Lemmas~\ref{lem:public_correction_test} and~\ref{lem:pole_updates}.
\[
 \begin{gathered}
 F_o:=S_{\sigma,o}A_{\sigma,o}-(M^{-1}E_o)^2,\qquad F':=\Gamma^{-1}F_o\Gamma,\\
 N_{f,o}:=M^{-1}(G+(2\omega+\sigma)E_o)M^{-1}+(1+\sigma\omega)^2 S_{\sigma,o},\\
 T_o:=\sum_{\sigma\in\{+1,-1\}}\sigma S_{\sigma,o}^\top G S_{\sigma,o},\qquad R_v':=\Gamma^\top R_{v,o}\Gamma\quad(v\in\{\mathrm p,\mathrm i\}),\\
 R_{\rm p,o}:=GT_oG-Z_{\rm p,o},\qquad R_{\rm i,o}:=G(T_o-Z_{\rm i,o})G.
 \end{gathered}
\]
Fix $l_1\in\mathbb Z_{\ge0}$ large enough that $(\omega/(1-\omega))^{l_1+1}\le\varepsilon_0$
for a sufficiently small constant $\varepsilon_0>0$.
Choose $C_\Gamma\ge1$ bounding the operator norms of $G^{1/2}\Gamma$ and its inverse.
For each request at threshold $b>0$ with target $B_0\in\{F',R_v'\}$, draw fresh samples once
and use the same approximation $B\in\R^{n\times n}$ with $\|B-B_0\|_{\op}\le b/64$ throughout the request.
The direction procedure of Lemma~\ref{lem:adaptive_direction} uses six Gaussian arrays of width
$q:=\lceil C_q R\rceil$ and at most $\lceil C_T R\rceil$ attempts for $O(R)$ requests.
Choose $C_T$ sufficiently large and then $C_q$ sufficiently large. Each successful request either certifies $\|B\|_{\op}\le b$, ending the loop,
or returns a nonzero $w=(w_1,w_2)\in\R^{2n}$ with $2w_1^\top B w_2\ge b\|w\|^2/16$.
A failed request or an exceeded budget ends \textsc{Update} with \textsc{Fail}.
All corrections use the true products.

Let $r,r_{\rm R}\in\{0,\ldots,n\}$ be the current dimensions of the left and right spans of the factor lists.
For a new left column let $u\in\R^n$ be its residual after orthogonal projection onto the old span
with respect to the estimated Gram $\widehat G$. In Algorithm~\ref{alg:prices_query} the product
$S_{\sigma,o}^\top G_0 S_{\sigma,o}$ denotes the form $(x,y)\mapsto G_0(S_{\sigma,o}x,S_{\sigma,o}y)$ on $\R^n$.
For \textsc{Refresh}(), choose bases $U\in\R^{n\times r}$ and $V\in\R^{n\times r_{\rm R}}$ of the two spans
and let $\widehat S_\sigma\in\R^{r\times r_{\rm R}}$ be the coefficient matrix given by
\[
 S_{\sigma,o}=U\widehat S_\sigma V^\top,\qquad U^\top\widehat G U=I_r,\qquad V^\top\widehat G V=I_{r_{\rm R}}.
\]
For \textsc{Compress}, take a common basis $U_*\in\R^{n\times r'}$ of the joint span.
For each sign compute the coefficient matrix $S\in\R^{r'\times r'}$ in the true Gram, so that
\[
 S_{\sigma,o}=U_* S U_*^\top,\qquad U_*^\top G U_*=I_{r'}.
\]
Take $C$ sufficiently large in both column tests.

\begin{algorithm}[!ht]
\caption{\textsc{MaintainPrices} initialization and spectral corrections}\label{alg:maintain_prices}
\begin{algorithmic}[1]
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\State \textbf{data structure} \textsc{MaintainPrices} \Comment{Theorem~\ref{thm:maintain_prices}}
\Statex
\State \textbf{members}
  \State \hspace{\algorithmicindent} $S_{+,o},S_{-,o}\in\R^{n\times n}$, $Z_{\rm p,o},Z_{\rm i,o},Z_{c,o}\in\mathbb S^n$ \Comment{Stored as thin lists}
  \State \hspace{\algorithmicindent} $G_0\in\mathbb S_{++}^r$, $r\in\{0,\ldots,n\}$ \Comment{Form on the span of the retained left columns}
  \State \hspace{\algorithmicindent} $h^{\rm i},h^c\in\R^m$, $b_j\in[1,\infty)$ \Comment{$h_i^v=(AZ_{v,o}A^\top)_{ii}$ for $i\in[m]$, $v\in\{\mathrm i,c\}$}
  \State \hspace{\algorithmicindent} Six Gaussian arrays in $\R^{n\times q}$ and retained columns in $\R^n$ \Comment{$q=\lceil C_q R\rceil$}
\State \textbf{end members}
\Statex
\Procedure{Initialize}{$M\in\mathbb S_{++}^n$}\Comment{Lemmas~\ref{lem:prices_initialize} and~\ref{lem:prices_initialize_time}}
  \State $G\gets M$, $S_{+,o},S_{-,o}\gets0$. Start the three $Z$ lists empty.
  \State $h^{\rm i},h^c\gets0$, $b_j\gets1$. Start $G_0$ on the empty span.
  \State Draw the six independent standard Gaussian arrays in root coordinates.
\EndProcedure
\Statex
\Procedure{Update}{$M,G\in\mathbb S_{++}^n,\Gamma\in\R^{n\times n}$}\Comment{Lemmas~\ref{lem:prices_update} and~\ref{lem:prices_update_time}}
  \State Fix $H_{0,o}\gets\sum_{l=0}^{l_1}(I-M^{-1}G)^l M^{-1}\in\mathbb S_{++}^n$, $b_f\gets\eta_f/(2C_\Gamma^2)$, $b_z\gets\eta_z/(2C_\Gamma^2)$.
  \For{$\sigma\in\{+1,-1\}$}
    \While{a request for $F'$ at threshold $b_f$ returns $(w_1,w_2)\in\R^{2n}$}
      \State $x_o\gets\Gamma w_2/\|\Gamma w_2\|_G$, $y_p\gets A_{\sigma,o}N_{f,o}^\top Gx_o$. \Comment{$x_o,y_p\in\R^n$}
      \State $E\gets-(F_oH_{0,o}y_p)x_o^\top G N_{f,o}/(y_p^\top H_{0,o}y_p)\in\R^{n\times n}$.
      \State $S\gets S_{\sigma,o}$, $\Delta T_o\gets\sigma(S^\top GE+E^\top GS+E^\top GE)\in\mathbb S^n$.
      \State $S_{\sigma,o}\gets S+E$, $Z_{\rm i,o}\gets Z_{\rm i,o}+\Delta T_o$, $Z_{\rm p,o}\gets Z_{\rm p,o}+G\Delta T_oG$.
      \State For a nonzero left residual $u\in\R^n$, extend $G_0\gets G_0\oplus[u^\top\widehat G u]$.
    \EndWhile
  \EndFor
  \For{$v\in\{\mathrm p,\mathrm i\}$}
    \While{a request for $R_v'$ at threshold $b_z$ returns $(w_1,w_2)\in\R^{2n}$}
      \State Choose nonzero $z\in\{w_1+w_2,w_1-w_2\}$ with $|z^\top R_v'z|\ge b_z\|z\|^2/32$.
      \State $u_o\gets\Gamma z/\|\Gamma z\|_G$, $c\gets Gu_o$. \Comment{$z,u_o,c,d\in\R^n$}
      \If{$v=\mathrm p$}
        \State $d\gets R_{\rm p,o}u_o$, $Z_{\rm p,o}\gets Z_{\rm p,o}+cd^\top+dc^\top-(u_o^\top d)cc^\top$.
      \Else
        \State $d\gets(T_o-Z_{\rm i,o})c$, $Z_{\rm i,o}\gets Z_{\rm i,o}+u_od^\top+du_o^\top-(c^\top d)u_ou_o^\top$.
      \EndIf
    \EndWhile
  \EndFor
  \State \Call{Refresh}{}(). \Comment{Algorithm~\ref{alg:prices_query}}
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\begin{algorithm}[!ht]
\caption{\textsc{MaintainPrices} row prices and boundary compression}\label{alg:prices_query}
\begin{algorithmic}[1]
\State \textbf{data structure} \textsc{MaintainPrices} \Comment{Theorem~\ref{thm:maintain_prices}}
\Statex
\algrenewtext{Procedure}[2]{\textbf{private} \algorithmicprocedure\ \textproc{#1}(#2)}
\Procedure{Refresh}{}\Comment{Lemmas~\ref{lem:prices_refresh}--\ref{lem:prices_refresh_time}}
  \State Estimate the Gram of $G$ on both sides of the factor lists with fresh samples.
  \State Compute $\widehat S_\sigma\in\R^{r\times r_{\rm R}}$ from $S_{\sigma,o}=U\widehat S_\sigma V^\top$ for each sign.
  \State In the estimated left basis, $Y\gets G_0-I_r\in\mathbb S^r$, $s\gets\lceil C\log(2+r)\rceil$.
  \While{a normalized nonzero column $z\in\R^r$ of $(Y^2)^s$ satisfies $\|Yz\|\ge1/8$}
    \State $Y\gets(I_r-zz^\top)Y(I_r-zz^\top)$, $G_0\gets I_r+Y$ in this basis.
  \EndWhile
  \State Update $Z_{c,o}\gets\sum_\sigma S_{\sigma,o}^\top G_0 S_{\sigma,o}$ by the changes to the factors and form.
  \For{each new signed term $xy^\top$ in $Z_{v,o}$ with $x,y\in\R^n$, $v\in\{\mathrm i,c\}$}
    \State $h^v\gets h^v+(Ax)\odot(Ay)$. \Comment{Apply each term once}
  \EndFor
  \State $a_\sigma\gets\|\widehat S_\sigma^\top\widehat S_\sigma\|_\F^2\in\R_{\ge0}$ for $\sigma\in\{+1,-1\}$.
  \State $b_j\gets1+(\sqrt{a_+}+\sqrt{a_-})/D$.
\EndProcedure
\Statex
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\Procedure{Query}{$k\in\R_{>0}^m$}\Comment{Lemmas~\ref{lem:prices_query} and~\ref{lem:prices_query_time}}
  \State $L_i\gets h_i^{\rm i}/(D k_i^2)$, $\nu_i^c\gets h_i^c/k_i^2$ for $i\in[m]$. \Comment{$L_i\in\R$, $\nu_i^c\ge0$}
  \State \Return $b_j,Z_c,(L_i,\nu_i^c)_{i\in[m]}$. \Comment{$Z_c$ in its stored representation}
\EndProcedure
\Statex
\Procedure{Compress}{$M,G\in\mathbb S_{++}^n,\Gamma\in\R^{n\times n},k\in\R_{>0}^m$}\Comment{Lemmas~\ref{lem:prices_compress}--\ref{lem:prices_compress_time}}
  \State \textbf{if} \Call{Update}{$M,G,\Gamma$} fails \textbf{then} \Return \textsc{Fail}. \Comment{Algorithm~\ref{alg:maintain_prices}}
  \State $(b_j,Z_c,(L_i,\nu_i^c)_{i\in[m]})\gets$ \Call{Query}{$k$}. \Comment{Algorithm~\ref{alg:prices_query}}
  \State Compute the true Gram of $G$ on the joint span of the left and right columns.
  \State $s\gets\lceil C\log(2+r')\rceil$. \Comment{Joint span of dimension $0\le r'\le n$}
  \For{$\sigma\in\{+1,-1\}$}
    \State Compute $S\in\R^{r'\times r'}$ from $S_{\sigma,o}=U_* S U_*^\top$.
    \State $\Pi_0\gets0\in\mathbb S^{r'}$, $S_0\gets S$.
    \While{a normalized nonzero column $v\in\R^{r'}$ of $(S_0^\top S_0)^s$ satisfies $\|S_0v\|\ge8\eta_f$}
      \State $z\gets S_0v/\|S_0v\|\in\R^{r'}$, $\Pi_0\gets\Pi_0+zz^\top$, $S_0\gets(I_{r'}-\Pi_0)S$.
    \EndWhile
    \State $S_{\sigma,o}\gets U_*\Pi_0 S U_*^\top$. \Comment{Store the new left and right columns}
  \EndFor
  \State $T_o\gets\sum_\sigma\sigma S_{\sigma,o}^\top G S_{\sigma,o}$, $Z_{\rm p,o}\gets GT_oG$, $Z_{\rm i,o}\gets T_o$.
  \State Reset $G_0$ to the true Gram on the retained left span and $Z_{c,o}\gets\sum_\sigma S_{\sigma,o}^\top G S_{\sigma,o}$.
  \State $h_i^v\gets(AZ_{v,o}A^\top)_{ii}$ for $i\in[m]$, $v\in\{\mathrm i,c\}$.
  \State \Return \textsc{Pass}.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\subsection{Correctness and running time of the procedures}
\label{subsec:prices_procedures}

We first verify that \textsc{Initialize} sets the clock to one and starts with zero factor and velocity errors.

\begin{lemma}[Initial prices]
\label{lem:prices_initialize}
For $G=M\in\mathbb S^n_{++}$, \textnormal{\textsc{Initialize}}$(M)$ sets both factors to zero and $b_j:=1$. All three lists are empty and the factor and velocity errors vanish.
\end{lemma}
\begin{proof}
We have $X=0$ and $B_X=0$. Taking $S_\sigma=0$ gives
$F_\sigma=0$ for both signs and $T_+=T_-=0$. The three empty lists
therefore represent the required matrices. The restricted form has
zero-dimensional domain.
The two diagonals vanish and the clock starts at one.
\end{proof}

We analyze the running time of \textsc{Initialize}.

\begin{lemma}[Running time of \textsc{Initialize} in Algorithm~\ref{alg:maintain_prices}]
\label{lem:prices_initialize_time}
At $G=M\in\mathbb S^n_{++}$, \textnormal{\textsc{Initialize}}$(M)$ takes $O(R)$ time.
\end{lemma}
\begin{proof}
Initializing the two diagonals takes one
row scan. The six independent arrays of Lemma~\ref{lem:adaptive_direction}
have $O(R)$ columns in all. Their preparation takes $O(R)$ time by Lemma~\ref{lem:correction_request_time}.
\end{proof}

We show that a successful call to \textsc{Update} restores the accuracy bounds for the factors, the velocities and $Z_c$.

\begin{lemma}[Price update]
\label{lem:prices_update}
After successful \textnormal{\textsc{Update}}$(M,G,\Gamma)$ under Lemma~\ref{lem:pole_tracking}, $\|F_\sigma\|_{\op}\le\eta_f$ and $\|R_v\|_{\op}\le\eta_z$ for both signs and velocities, and $(T_++T_-)/2\preceq Z_c\preceq2(T_++T_-)$.
\end{lemma}
\begin{proof}
Use the original coordinates of Lemma~\ref{lem:public_correction_test}.
For each direction request sample the signed diagonal differences
afresh and use the same samples throughout that request. In
Lemma~\ref{lem:adaptive_direction} take $b:=d/(2C_\Gamma^2)$ with
$d:=\eta_f$ for a factor and $d:=\eta_z$ for a velocity. A norm
certificate ends the corresponding loop. If a request fails or a budget
is exceeded, \textsc{Update} returns \textsc{Fail}. Each correction
uses the true products.

For a factor correction define $x:=G^{1/2}x_o$, $y:=G^{-1/2}y_p$ and
$H_0:=G^{1/2}H_{0,o}G^{1/2}$. In the notation of
Lemma~\ref{lem:pole_updates}, the correction $E$ satisfies
\[
 G^{1/2}E G^{1/2}=-\frac{(F_\sigma H_0 y)x^\top N_f}{y^\top H_0y}
\]
by substitution of the original coordinates. The direction estimate
in that lemma gives $y\ne0$, and the geometric series estimate gives
$H_0\succ0$. Thus the denominator is positive. Let $S$ be the old
$S_{\sigma,o}$. The signed change of its square is
\[
 \sigma((S+E)^\top G(S+E)-S^\top GS)
 =\sigma(S^\top GE+E^\top GS+E^\top GE).
\]
Thus the procedure adds precisely $\Delta T_o$ in the inverse list
and $G\Delta T_oG$ in the primal list. Both velocity errors are
unchanged by this correction. The factor bound follows from the
stopping certificates in Lemma~\ref{lem:correction_test}.

For a velocity correction let $u:=G^{1/2}u_o$. In either representation
the new residual is $(I-uu^\top)(T-Z_v)(I-uu^\top)$ by the two rank
updates in Lemma~\ref{lem:velocity_update}. The certificate in Lemma~\ref{lem:correction_test} gives the velocity bound. Lemma~\ref{lem:prices_refresh} gives the
last comparison.
\end{proof}

We bound the total running time of \textsc{Update} and the number of columns it inserts.

\begin{lemma}[Update cost]
\label{lem:prices_update_time}
After setup on a prefix of Definition~\ref{def:tracking_start}, each attempt or direction costs $O(1)$. Updates cost $O(R)$ per segment with $O(R)$ insertions per period even for partial queries.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:pole_tracking} counts all insertions,
including those in an unfinished query. Every successful direction
adds a bounded number of columns. There are four terminating
certificates per completed call, one for each sign and each velocity.
Lemmas~\ref{lem:pole_actions} and~\ref{lem:realize_poles} give $O(1)$ time per request or
attempt and $O(R)$ time in all per segment, including unsuccessful
attempts. Lemma~\ref{lem:prices_refresh_time} gives the same total for
the refreshes. A restart retains the committed lists and their
restricted form. Rebuilding the products with the fresh arrays
takes $O(R)$ time by Lemmas~\ref{lem:frame_work} and~\ref{lem:pole_tracking}.
\end{proof}

We verify that \textsc{Refresh} gives the required bounds on the restricted Gram matrix, $Z_c$ and the clock.

\begin{lemma}[Refresh]
\label{lem:prices_refresh}
On the tracking prefix of Lemma~\ref{lem:pole_tracking}, \textnormal{\textsc{Refresh}} gives $G/2\preceq G_0\preceq2G$ on the retained left span, $\frac12\sum_\sigma T_\sigma\preceq Z_c\preceq2\sum_\sigma T_\sigma$ and $b_j\asymp1+\sum_\sigma\|T_\sigma\|_\F/D$.
\end{lemma}
\begin{proof}
In the estimated orthonormal coordinates write $Y:=G_0-I$.
In dimension $r'$ test the normalized nonzero columns of $(Y^2)^s$
with $s:=\lceil C\log(2+r')\rceil$ as in Lemma~\ref{lem:price_clock}.
A successful projection deletes the row and column in direction $z$.
The decrease of $\|Y\|_\F^2$ is at least $\|Yz\|^2\ge1/64$.
The column test in Lemma~\ref{lem:price_clock} gives
$\|Y\|_{\op}\le1/4$ on termination. The comparison of the estimated
and true restricted Grams in that lemma gives the stated bounds on
$G_0$. Applying them to each $S_{\sigma,o}$ and summing gives the
factor two comparison for $Z_c$.

The clock uses the estimated Gram on both sides of $S_{\sigma,o}$.
In the true Gram the sum of fourth powers is $\tr[T_\sigma^2]$.
Lemma~\ref{lem:price_clock} bounds the relative change for a nonzero
factor, and a zero factor contributes zero. This proves the clock bound.
\end{proof}

We show that \textsc{Refresh} computes both row diagonals exactly.

\begin{lemma}[Exact row diagonals]
\label{lem:prices_diagonals}
After \textnormal{\textsc{Refresh}} in Lemma~\ref{lem:prices_refresh}, $h^v=\operatorname{diag}(AZ_{v,o}A^\top)$ for $v\in\{\mathrm i,c\}$.
\end{lemma}
\begin{proof}
For $Z_{c,o}$ use the stored form $G_0$. Extending $G_0$ preserves
its restriction to the old span. Each projection changes that form
by rank at most two. Expanding $S_{\sigma,o}^\top G_0 S_{\sigma,o}$
shows that either such a change or a rank one factor correction
changes the product by bounded rank. Each signed term $xy^\top$ in
the change of either inverse list contributes exactly
$(Ax)\odot(Ay)$ to its diagonal. Applying these changes once preserves
both diagonals, including when there is no change to a list.
\end{proof}

We bound the cost of \textsc{Refresh} per call and per segment.

\begin{lemma}[Refresh cost]
\label{lem:prices_refresh_time}
On a prefix of Definition~\ref{def:tracking_start}, \textnormal{\textsc{Refresh}} costs $O(1)$ per call and $O(1)$ per bounded-rank change, including projections. The total is $O(R)$ per segment.
\end{lemma}
\begin{proof}
The restricted Gram and the short products for the clock take $O(1)$
time by Lemmas~\ref{lem:frame_work}, \ref{lem:frame_sampling_cost}
and~\ref{lem:price_clock}. Each projection and each bounded rank
change take $O(1)$ time. The prefix bound $\sum h\le3D+h$ allows
$O(D/h)=O(R)$ calls per period, including the endpoint.
Lemma~\ref{lem:price_clock} bounds the number of changes and
Lemma~\ref{lem:frame_periods} bounds the number of periods per segment.
\end{proof}

We verify that \textsc{Query} returns the clock, the stored representation of $Z_c$ and both prices for every row.

\begin{lemma}[Price query]
\label{lem:prices_query}
At a completed input with $k\in\R^m_{>0}$, \textnormal{\textsc{Query}}$(k)$ returns $b_j$, the
stored representation of $Z_c$ and the prices $L_i,\nu_i^c$ for all
$i\in[m]$.
\end{lemma}
\begin{proof}
For either inverse list $Z$ with original representation $Z_o$,
\[
 v_i^\top Z v_i= a_i^\top Z_o a_i/k_i^2
              = (A Z_o A^\top)_{ii}/k_i^2,
\]
where the first step follows from Definition~\ref{def:delayed_coordinates}
and the second follows from the definition of $a_i$. The two numerators
are stored by Lemma~\ref{lem:prices_diagonals}. Divide the first by
$D k_i^2$ and the second by $k_i^2$.
The clock and the list for $Z_c$ are already available.
\end{proof}

We bound the cost of a single call to \textsc{Query} and the total cost of step and endpoint queries in a segment.

\begin{lemma}[Running time of \textsc{Query} in Algorithm~\ref{alg:prices_query}]
\label{lem:prices_query_time}
At a completed input with $k\in\R^m_{>0}$, \textnormal{\textsc{Query}}$(k)$ takes $O(1)$ time.
The step and endpoint queries together take $O(R)$ time per segment.
\end{lemma}
\begin{proof}
The two divisions use one parallel pass over the rows. The clock
and the representation of $Z_c$ require no further computation.
On the prefix of Definition~\ref{def:spectral_prefix}, $\sum h\le3D+h$ gives
$O(D/h)=O(R)$ committed steps per period. There is one query at
each step input and at most one further query at the endpoint.
A rejection ends the segment, so at most one discarded trial is
charged to it. Lemma~\ref{lem:frame_periods} bounds the number of periods
meeting a segment by $O(1)$.
\end{proof}

We check when \textsc{Compress} reports failure and when it restarts.

\begin{lemma}[Compression]
\label{lem:prices_compress}
At a valid boundary of Lemma~\ref{lem:pole_tracking}, \textnormal{\textsc{Compress}}$(M,G,\Gamma,k)$ returns \textnormal{\textsc{Fail}} if the endpoint update fails. Otherwise it queries the endpoint, restarts and returns \textnormal{\textsc{Pass}}.
\end{lemma}
\begin{proof}
Call \textsc{Update}$(M,G,\Gamma)$ once. If a request fails or a budget is exceeded, return \textsc{Fail} before the query.
Otherwise both factors and both approximations to $T$ satisfy Lemma~\ref{lem:prices_update}.
The final call to \textsc{Refresh}() in \textsc{Update} gives the clock and both diagonals by Lemmas~\ref{lem:prices_refresh} and~\ref{lem:prices_diagonals}.
One call to \textsc{Query}$(k)$ then gives $b_j,Z_c$ and $(L_i,\nu_i^c)_{i\in[m]}$ at the same endpoint by Lemma~\ref{lem:prices_query}.
Both calls precede the loop over $\sigma$.

 The loop and the list resets end with \textnormal{\textsc{Pass}} in Algorithm~\ref{alg:prices_query}.
\end{proof}

We bound the ranks and errors of the factors after a successful restart.

\begin{lemma}[Restart bounds]
\label{lem:prices_restart}
On a pass in Lemma~\ref{lem:prices_compress}, both velocity errors vanish. Each new factor has rank $O(D^2/\eta_f)$ with $\|F_\sigma\|_{\op}\le33\eta_f$ and $\|F_\sigma\|_\F\le CD$.
\end{lemma}
\begin{proof}
Use the normalized column test of
Lemma~\ref{lem:pole_tracking} on $(S_0^\top S_0)^s$ with
$s:=\lceil C\log(2+r')\rceil$ in dimension $r'$. With the true
restricted Gram, every new column lies in the orthogonal complement
of the current projection.
Lemma~\ref{lem:pole_tracking} bounds the number of columns and gives
$\|(I-\Pi_0)S_\sigma\|_{\op}\le16\eta_f$ at termination. The new
residual is $F_\sigma-(I-\Pi_0)S_\sigma A_\sigma$. Its operator norm
is at most $\eta_f+32\eta_f$ since $\|A_\sigma\|_{\op}\le2$.
The Frobenius bound follows from the orthogonal decomposition in
Lemma~\ref{lem:pole_tracking}. Resetting both lists to the new $T$
makes the two errors zero. With the true Gram on the retained span,
$Z_c$ is the sum of the two new squares. This gives the starting
conditions of Lemma~\ref{lem:pole_tracking} with $C_f:=33$ in
Lemma~\ref{lem:realize_poles}.
\end{proof}

We bound the cost of \textsc{Compress} per boundary and per segment.

\begin{lemma}[Compression cost]
\label{lem:prices_compress_time}
On the tracking prefix of Definition~\ref{def:tracking_start}, \textnormal{\textsc{Compress}} costs $O(R)$ per valid boundary and $O(R)$ in total per segment.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:prices_update_time} includes the endpoint update in the $O(R)$ time per segment.
If the update succeeds, the single query takes $O(1)$ time by Lemma~\ref{lem:prices_query_time}.
There are $O(R)$ columns for
fixed $\eta_f$. Computing the Gram takes one product with $G$ per
column by Lemma~\ref{lem:gram_query_time}. The short matrix operations and
rebuilding the diagonals take $O(R)$ time by Lemma~\ref{lem:pole_tracking}.
There are $O(1)$ such boundaries per segment by Lemma~\ref{lem:frame_periods}.
\end{proof}

\subsection{Finding a direction under successive changes}
\label{subsec:finding_an_adaptive_direction}

We define a direction request and specify its valid answers.

\begin{definition}[Direction requests]
\label{def:direction_requests}
Consider $O(R)$ successive requests. At each request let
\[
 B:=\sum_{\nu} c_\nu B_{\nu,1}\cdots B_{\nu,l_\nu},\qquad
 W_B:=\begin{pmatrix}0&B\\ B^\top&0\end{pmatrix},
\]
where $B_{\nu,r}\in\R^{n\times n}$. Each length $l_\nu$ is positive.
The number of products, their lengths and $|c_\nu|$ are bounded by
constants and
\[
 \|B_{\nu,r}\|_{\op}\le C,\qquad
 \|B_{\nu,r}\|_\F\le C\sqrt R.
\]
For a fixed $b>0$ a valid answer certifies $\|B\|_{\op}\le b$ or supplies
a nonzero $w\in\R^{2n}$ with
$w^\top W_B w\ge b\|w\|^2/16$. Each request may depend on the earlier
answers and independent randomness.
\end{definition}

We fix the request and attempt limits and the width of the Gaussian arrays.

\begin{definition}[Direction attempts]
\label{def:direction_attempts}
Consider $O(R)$ successive direction requests with product sums $B$, symmetric
dilations $W_B$ and threshold $b>0$ as in Definition~\ref{def:direction_requests}. Fix a bound $C_d R$ on the requests. Allow $T:=\lceil C_T R\rceil$ attempts, reporting failure on excess. Take six independent Gaussian matrices of width $q:=\lceil C_qR\rceil$ with $C_q$ sufficiently large after $C_T$.
\end{definition}

We define the Gaussian slice on the undisclosed part of each array.

\begin{definition}[Gaussian slices]
\label{def:attempt_rectangles}
For $j\in[3]$ let $Z_j$ be a direction array of Definition~\ref{def:direction_attempts}. Let $U_j,V_j$ have orthonormal columns spanning the disclosed left and undisclosed right spaces. Set $k_j:=\operatorname{rank}(V_j)$, $Q_j:=I-U_jU_j^\top$, $X_j:=Q_j Z_j V_j/\sqrt{k_j}$ and $Y_j:=[U_j,X_j]$.
\end{definition}

We use these slices to define the short product and its symmetric dilation.

\begin{definition}[Short product]
\label{def:attempt_product}
For the $Y_j$ of Definition~\ref{def:attempt_rectangles}, let $j_{\nu,0},\ldots,j_{\nu,l_\nu}$ run from 1 to 2, alternating 1 and 2 for odd lengths and starting with $1,3,2$ before alternating for even lengths. Set $B':=\sum_\nu c_\nu\prod_{r=1}^{l_\nu}(Y_{j_{\nu,r-1}}^\top B_{\nu,r}Y_{j_{\nu,r}})$ and $C':=W_{B'}$, the symmetric dilation of $B'$.
\end{definition}

We give a spectral condition that bounds the acceptance probability away from zero.

\begin{lemma}[Acceptance]
\label{lem:short_direction_attempt}
For $C^\prime$ of Definition~\ref{def:attempt_product}, fix $B_+>\max\{b+1,\|B\|_{\op}\}$. An eigenvalue of $C'$ in $[b/4,B_++1/2]$ gives conditional acceptance probability at least a fixed $p_0>0$.
\end{lemma}
\begin{proof}
Let $Z_j$ denote the three independent standard Gaussian matrices used
to choose directions, $1\le j\le 3$. We retain orthonormal column
matrices $U_j\in\R^{n\times d_j}$ and $V_j\in\R^{q\times k_j}$.
Initially $d_j=0$ and $V_j=I$. The undisclosed rectangle of $Z_j$
is in the orthogonal complement of $U_j$ on the left and in the
range of $V_j$ on the right. Form $Y_j$ as in Definition~\ref{def:attempt_rectangles}.
In a successful attempt we disclose a bounded number of directions on
each side, appending the new left directions to $U_j$ and removing the
new right directions from the range of $V_j$. Thus $d_j,q-k_j=O(T)$.
We take $d_j\le q/2$ and $k_j\ge q/2$ by choice of $C_q$.
If $Q_j=0$, its random block is zero.

Form $B',C'$ as in Definition~\ref{def:attempt_product}. The independent comparison uses this formula with $Y_j$ replaced by
three independent Gaussian matrices divided by $\sqrt q$, kept fixed
for all comparisons with no disclosures. If the norm of the comparison
product is at most $b/2$, return the certificate. Otherwise make attempts
with $Z_1,Z_2,Z_3$ until a direction is supplied. The comparison releases
only its bit.

Let $B_+$ be a fixed upper bound for $\|B\|_{\op}$ from the factor bounds,
increased to exceed $b+1$. Define $\tau:=q^{-3}$.
Use a uniform grid $\mathcal L$ on $[b/8,B_++1]$ including both
endpoints with spacing $\Delta$ between $\tau^2/(2q^2)$ and $\tau^2/q^2$.
Let $a$ be the continuous piecewise linear function equal to one on
$[b/4,B_++1/2]$, zero off the grid interval and linear on the two
intervening intervals. Define
\[
 k(x):=\frac{\tau^2}{x^2+\tau^2},\quad
 L_\lambda:=\tr[k(C'-\lambda I)],\quad
 S:=\sum_{\lambda\in\mathcal L}\frac{\Delta}{\tau}a(\lambda)L_\lambda .
\]
With probability $1/2$ answer blank. Otherwise choose $\lambda$
with probability $(\Delta/\tau)a(\lambda)L_\lambda/(1+S)$,
answering blank on the remaining probability. After a choice,
define $H_\lambda:=C'-\lambda I$ and solve
\[
 H_\lambda t-\tau s=g_1,\qquad
 \tau t+H_\lambda s=g_2,
\]
where $g_1,g_2$ are independent centered Gaussians with covariances
$I,q^{-10}I$ in the short space. Accept only if
\begin{equation}\label{eq:short_direction_residual}
 s\ne0,\qquad \|H_\lambda s\|\le C_*\tau\|s\|
\end{equation}
for a sufficiently large fixed $C_*$. Otherwise answer blank.
A blank discloses no other data.

For $i=1,2$ and every real $x$,
\begin{equation}\label{eq:direction_grid_sum}
 \sum_{\lambda\in\mathcal L}\frac{\Delta}{\tau}a(\lambda)
          k(x-\lambda)^i
 =c_i a(x)+O(\tau\log(1/\tau)+\Delta/\tau),
 \qquad c_1:=\pi_{\rm circ},\quad c_2:=\pi_{\rm circ}/2 .
\end{equation}
Indeed the unscaled summand as a function of $\lambda$ has bounded
total variation, giving the stated Riemann sum error. In the integral
use $|a(\lambda)-a(x)|\le C\min(1,|\lambda-x|)$ and integrate
$k(x-\lambda)^i/\tau$ over the line. The error summed over the at
most $3q$ eigenvalues is $o(1)$, uniformly even for unbounded $C'$.
Thus $S=\pi_{\rm circ}\tr[a(C')]+o(1)$. If $C'$ changes by rank
at most $r$, then $S$ changes by $O(r+1)$ and each $L_\lambda$
by at most $2r$. Indeed the number of eigenvalues above each cut
changes by at most $r$ by restricting to the kernel of the change
in the variational characterization. Integrate this count difference
against the scalar functions, both of variation two.

If $C'$ has an eigenvalue in $[b/4,B_++1/2]$, then $S$ is bounded below
by a positive constant and
\[
 \sum_{\lambda\in\mathcal L}\frac{\Delta}{\tau}a(\lambda)
         \tr[k(H_\lambda)^2]\ge S/3
\]
by Eq.~\eqref{eq:direction_grid_sum}. Since $0\le k^2\le k$, with
probability bounded below by a fixed constant the algorithm chooses a
$\lambda$ for which $P:=k(H_\lambda)$ satisfies
$\tr[P^2]\ge\tr[P]/6$. Then $\|P\|_{\op}\ge1/6$. We have
\[
 \E[\|P g_1\|^2]=\tr[P^2],\qquad
 \E[\|P g_1\|^4]\le3\tr[P^2]^2,\qquad
 \E[\|H_\lambda P g_1/\tau\|^2]\le\tr[P],
\]
where the first two estimates follow by diagonalizing $P$ and using
the second and fourth normal moments, and the third follows from
$x^2 k(x)^2/\tau^2\le k(x)$. By Cauchy--Schwarz on the event
$\|P g_1\|^2\ge\tr[P^2]/2$ its probability is at least $1/12$.
By Markov's inequality simultaneously
$\|H_\lambda P g_1/\tau\|\le C\sqrt{\tr[P^2]}$ with a fixed positive
probability for large $C$. The solution satisfies
\[
 \tau s=-P g_1+H_\lambda P g_2/\tau,\qquad
 H_\lambda s=-H_\lambda P g_1/\tau+(I-P)g_2,
\]
where the first equation follows by eliminating $t$ and using
$P=\tau^2(H_\lambda^2+\tau^2 I)^{-1}$. The second follows by multiplying
the first by $H_\lambda/\tau$ and using $H_\lambda^2P/\tau^2=I-P$.
The two terms in $g_2$ have norms at most $\|g_2\|$, which is $o(1)$
with high probability by its second moment. Since $\tr[P^2]\ge1/36$,
Eq.~\eqref{eq:short_direction_residual} holds with probability at least
a fixed $p_0>0$ on each such input $C'$, conditional on the whole
matrices and all previous attempts.
\end{proof}

We compare the conditional probability of an event on an undisclosed slice with its Gaussian measure.

\begin{lemma}[Slice law]
\label{lem:direction_conditional_probability}
Given history and complementary coordinates in $T$ attempts of Definition~\ref{def:direction_attempts}, any event of Gaussian mass $p$ on an undisclosed slice has probability $\le e^{CT}\sqrt p$.
\end{lemma}
\begin{proof}
Let $Z_j$ be the three Gaussian matrices for the attempts in Lemma~\ref{lem:short_direction_attempt}.
Use the short matrices and acceptance test of Lemma~\ref{lem:short_direction_attempt}. On acceptance proceed as follows.
Include $\lambda,t,s$ in the history of the proof. Compute $C't,C's$
by the displayed product formulas, applying each product from the
right and its transpose in reverse order. Use the same $Y_j$ as at
the start of the attempt, including when a label occurs several times.
For $Y_j z$ disclose the unknown right direction determined by $z$.
For $Y_j^\top v$ disclose the unknown left direction determined by $v$.
More precisely, subtract the contributions of all the known rows and
columns, project the input onto the remaining subspace on its side,
and if nonzero normalize it and disclose the whole image of this
direction in the other remaining subspace. Include the disclosed
values in the history. Each input is fixed by the preceding disclosures,
since each intervening factor is fixed. Include $Y_1s_1,Y_2s_2$
among these computations, with $s=(s_1,s_2)$ in the two short spaces.
Return
\[
 w:=\frac{1}{\|s\|}(B Y_2s_2,B^\top Y_1s_1).
\]
The products here use the original $B$. These actions and the two
short matrix actions require a bounded number of individual factor
applications. Set the new $U_j,V_j$ for the next attempt as described
above. All directions and their images may be retained in the history,
even when only $w$ is passed to the caller.

Fix all independent randomness outside the three matrices $Z_j$ and
the internal random choices in the attempts, including the comparison
matrices among the fixed data. At any past history take orthonormal
coordinates on the remaining rectangles. The reference law on them
is a product of standard Gaussian laws. We claim that, conditional
also on all the other rectangles and all coordinates perpendicular to
a given unit direction on one side of one rectangle, the remaining
Gaussian vector has density proportional to $P_1 H_1$ relative to
its reference law, where $P_1$ is a positive polynomial of degree
$O(T)$ and the ratio of any two values of $H_1$ is at most
$\exp(O(T))$. This holds for directions fixed given the past history
and the other rectangles. We use regular conditional densities up to
sets of probability zero.

To verify the claim start with the product law. Each blank multiplies
its density by the probability of a blank, between $1/2$ and one.
For an acceptance, first at fixed rectangles change variables from
$g_1,g_2$ to $t,s$. Up to a factor depending only on the disclosed
atom and dimensions, the density multiplier is
\[
 \frac{L_\lambda}{1+S}\det(H_\lambda^2+\tau^2 I)
 \exp(-\|g_1\|^2/2-q^{10}\|g_2\|^2/2)
 {\bf 1}_{\{s\ne0,\ \|H_\lambda s\|\le C_*\tau\|s\|\}} .
\]
The first factor is from the selection probability, and the determinant
is the positive Jacobian of the pair of equations, by diagonalizing
$H_\lambda$. Now hold $t,s$ fixed. At each disclosure split a standard
Gaussian rectangle in the reference measure along the indicated direction.
This is an orthogonal decomposition conditional on the preceding disclosed
values. Thus successive integration gives standard Gaussian reference
measure on the final smaller rectangles, retaining the density multipliers.
A zero projection requires no split. Deterministic orthogonal completions
can be used at every rank. The two products $C't,C's$ are now fixed.
Consequently $g_1,g_2$ and the indicator are constant on all completions
of the undisclosed rectangles. This argument carries forward earlier
multipliers without any independence assertion for the conditional law.

Change one remaining rectangle along an affine line with rank-one
direction. Every earlier appearance of this matrix changes along a
rank-one line, since all intervening orthogonal subspaces and disclosed
entries are fixed. In each short factor, adjacent labels are distinct.
Thus its change is linear and of rank at most one. Telescoping each
product shows that the change of $C'$ has rank at most a fixed $r$.
Its entries are polynomials of degree at most $l_*:=\max_\nu l_\nu$
in the line parameter $z$. Hence
\[
 \deg_z\det(H_\lambda+\mathrm{i}\tau I)\le r l_* .
\]
Indeed, except for the largest $r$, all singular values are at most
the operator norm at $z=0$ by restriction to the kernel of the change.
The others are $O((1+|z|)^{l_*})$ for the fixed line. The growth of
the absolute determinant, the product of these singular values, gives
the degree bound. Its squared modulus is the real positive determinant
in the multiplier. Restricting to all lines through zero in a single
row or column of the remaining rectangle gives the same total degree
bound $2r l_*$ on that vector. The product of these determinants gives
$P_1$.

On every completion of an accepted disclosure, $L_\lambda\ge
1/(1+C_*^2)$ by the acceptance test of Lemma~\ref{lem:short_direction_attempt}, since some
eigenvalue must be within $C_*\tau$ of $\lambda$. Thus the bounded
changes of $L_\lambda,S$ and $1+S\ge1$ bound the ratio of the first
factors in the density multiplier by a constant. Multiplying over the
acceptances and blanks gives the claimed bound on $H_1$.

Here is the Gaussian polynomial estimate we need. For any nonnegative
polynomial $P_2$ of degree $l$ and a standard Gaussian $g$,
\[
 \E[P_2(g)^2]^{1/2}\le C^l \E[P_2(g)] .
\]
It suffices to consider $l\ge1$. For an independent copy $g'$ define
$f(x):=P_2(g\cos x+g'\sin x)$. On $N:=8l$ equally spaced angles
including zero at most $2l$ can have $f(x)<c^l f(0)$ for a small
absolute $c$. In fact $z^l f(x)$, for $z:=\exp(\mathrm{i}x)$, is a
polynomial of degree at most $2l$. Interpolation from any $2l+1$
grid points bounds its modulus at 1 by $C_0^l$ times its largest
modulus on those points. In the interpolation formula the numerator
of each basis polynomial at 1 has modulus at most $2^{2l}$. Its
denominator has modulus at least $(4/N)^{2l}(l!)^2$, since at most
two points have each cyclic distance $j$ from the given point and
their chord lengths are at least $4j/N$. This proves the bound by
$l!\ge(l/e)^l$ and gives the assertion for $c<1/C_0$.
For at least half the grid, both $f(x)$ and
$f(x+\pi_{\rm circ}/2)$ are at least $c^l f(0)$. Average their product
and take expectation. At each angle the two rotated Gaussian vectors
are independent, proving the polynomial estimate.

For an event on the indicated vector of reference probability $p$,
we have the conditional bound
\[
 \Pr(\text{event}\mid\text{history and fixed coordinates})
 \le \exp(C T)\sqrt p .
\]
Indeed in the ratio of the integrals with density $P_1H_1$ use the
oscillation bound on $H_1$, Cauchy--Schwarz in the numerator and the
polynomial estimate on $P_1$. The constants do not depend on $q$.
\end{proof}

We specify the accuracy required of the norm estimates and the accepted directions.

\begin{definition}[Direction accuracy]
\label{def:direction_precision}
For the short product $B'$ and dilation $C'$ of Definition~\ref{def:attempt_product}, take $C_q$ large and require the comparison norm and the top eigenvalue of $C'$ to approximate $\|B\|_{\op}$ within $\min(b/16,1/8)$. For an accepted output require $\|w\|\ge b/16$ and $w^\top W_Bw\ge b\|w\|^2/16$.
\end{definition}

We bound the probability that these accuracy requirements fail.

\begin{lemma}[Accuracy]
\label{lem:direction_accuracy}
The comparison and direction bounds of Definition~\ref{def:direction_precision} fail with probability $\le e^{-\Omega(q)}$ for fixed comparisons and given the history of Lemma~\ref{lem:direction_conditional_probability} for valid attempts.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:direction_conditional_probability} on the undisclosed rectangles. For a comparison on a fixed input use the reference law.
Fix the history just before an attempt. Take a small constant
$\varepsilon_1>0$, then a sufficiently small constant $a_1>0$.
Let $\Pi$ project onto the joint span of all left and right singular
vectors with singular value at least $a_1$ of the factors and of $B$.
The dimension is $O(R/a_1^2)$ by the Frobenius bounds, since multiplying
by a bounded factor preserves the required bounds up to a constant.
For each of these matrices $B_0$ define $L_0:=B_0-\Pi B_0\Pi$, so
$\|L_0\|_{\op}\le2a_1$ and $\|L_0\|_\F=O(\sqrt R)$. We claim that
simultaneously
\begin{equation}\label{eq:adaptive_direction_products}
 \begin{aligned}
  \|\Pi(Y_jY_j^\top-I)\Pi\|_{\op}&\le\varepsilon_1,\\
  \|L_0Y_j\|_{\op}+\|L_0^\top Y_j\|_{\op}
       &\le C(a_1+\sqrt{R/q}),\\
  \|Y_i^\top L_0Y_j\|_{\op}&\le C(a_1+\sqrt{R/q})\qquad(i\ne j),
 \end{aligned}
\end{equation}
except with conditional probability $\exp(-\Omega(q))$, by taking
$C_q$ sufficiently large.

We detail the estimates. Use $1/4$-nets on unit spheres of dimension
$d$ of size at most $9^d$, by packing disjoint radius $1/8$ balls.
The norm of a linear map is bounded by twice the maximum on such a
net, and the same holds for the absolute quadratic form of a symmetric
matrix by approximating both arguments. For a standard Gaussian $g$
and a fixed matrix $L$ of nonzero norm, diagonalization gives
\[
 \E[\exp(\|Lg\|^2/(4\|L\|_{\op}^2))]
 \le \exp(\|L\|_\F^2/(2\|L\|_{\op}^2)).
\]
Indeed use the normal square integral and $-\log(1-x)\le2x$
for $0\le x\le1/2$. Thus $\|Lg\|$ is at most
$\sqrt2\|L\|_\F+2\sqrt z\|L\|_{\op}$ except with probability $e^{-z}$.
Also for $g$ of length $k$ and $0<\alpha<1$ the deviation of
$\|g\|^2/k$ from one exceeds $\alpha$ with probability at most
$2e^{-c k\alpha^2}$, by applying
$\E[\exp(t(\|g\|^2-k))]\le\exp(2kt^2)$ at $t=\pm\alpha/4$.

For fixed unit $v$ in the range of $\Pi$,
$\|Y_j^\top v\|^2=\|U_j^\top v\|^2+\|X_j^\top v\|^2$. In the reference
law the latter term has distribution $\|Q_jv\|^2\|g\|^2/k_j$ for
$k_j$ Gaussian coordinates. Use Lemma~\ref{lem:direction_conditional_probability}
on the left direction $Q_jv$ when nonzero. A union over the net costs
$\exp(O(R/a_1^2))$, giving the first assertion since $q/2\le k_j$
and $C_q$ can absorb both this cost and $\exp(C T)$.
For a fixed unit vector $v$ in the $k_j$ random coordinates,
$L_0 X_j v$ has reference law $L_0 Q_j g/\sqrt{k_j}$ for a standard
$n$-dimensional $g$. Apply the norm bound at $z=C' q$ and
Lemma~\ref{lem:direction_conditional_probability} on this right direction.
A large $C'$ allows the union over $9^{k_j}$ points. Include the
deterministic columns with $\|L_0U_j\|_{\op}\le 2a_1$ and repeat for
$L_0^\top$.

For the last assertion fix all rectangles except $i$. When
$\|L_0Y_j\|_{\op}\le d_0:=C(a_1+\sqrt{R/q})$, each vector $L_0Y_jv$
on the net of the domain of $Y_j$ has norm at most $d_0$. For each
one use Lemma~\ref{lem:direction_conditional_probability} in its projected left
direction for $X_i^\top$, with the Gaussian norm bound at $z=C' q$.
This bounds the image by $O(d_0)$ simultaneously on the net of size
at most $9^{3q/2}$. The $U_i^\top$ part costs at most $d_0$.
Average this error on the stated condition on $Y_j$ and add the
failure probability for the second assertion. This proves
Eq.~\eqref{eq:adaptive_direction_products}. The proof for the
independent comparison on fixed inputs is identical with $d_j=0$,
$k_j=q$ and the reference law throughout.

On the space of $\Pi$ normalize the columns of $Y_j^\top\Pi$ by the
inverse square root of their Gram matrix, obtaining an isometry $J_j$
into the short space. Extend $J_j$ by zero off this domain. Then
$\|Y_j^\top\Pi-J_j\|_{\op}=O(\varepsilon_1)$ by the first estimate.
Take $a_1+\sqrt{R/q}\le\varepsilon_1$. We use $O_{\op}$ for an
operator norm bound. We have
\[
 \begin{aligned}
 Y_i^\top B_0Y_j&=J_i B_0 J_j^\top+O_{\op}(\varepsilon_1)
                                  &&(i\ne j),\\
 B_0Y_j&=\Pi B_0 J_j^\top+O_{\op}(\varepsilon_1),\\
 B'&=J_1 B J_2^\top+O_{\op}(\varepsilon_1),
 \end{aligned}
\]
where the first two estimates follow by splitting $B_0=\Pi B_0\Pi+L_0$
and using Eq.~\eqref{eq:adaptive_direction_products}. For the third,
telescope the first estimate in each product and use $J_j^\top J_j=\Pi$.
Removing the intermediate projections costs $O(a_1)$ since each
$B_0$ differs from $\Pi B_0\Pi$ by at most $2a_1$ in operator norm.
The number and lengths of the products are bounded.
Writing $J:=\diag(J_1,J_2)$ and $\Pi_2:=\diag(\Pi,\Pi)$ for block
diagonal matrices, we obtain
\[
 \|C'-J W_B J^\top\|_{\op}=O(\varepsilon_1),\qquad
 \|W_B-\Pi_2 W_B\Pi_2\|_{\op}\le 2 a_1,
\]
where the first bound follows by taking the symmetric dilation of the
error in $B'$. The second follows from $\|B-\Pi B\Pi\|_{\op}\le2a_1$,
since $\Pi$ contains the left and right singular spaces of $B$
above $a_1$.
In particular the top eigenvalue of $C'$ differs from $\|B\|_{\op}$
by at most $\min(b/16,1/8)$ for sufficiently small $\varepsilon_1$, since both
dilations have opposite pairs of eigenvalues. The same error bound
holds for the comparison norm. A low comparison therefore certifies
the claimed bound. A high one implies a short eigenvalue in
$[b/4,B_++1/2]$.

For a successful attempt define $s_0:=s/\|s\|$ and $y:=J^\top s_0$.
The estimates just obtained give
\[
 \begin{aligned}
  \|(I-JJ^\top)s_0\|&\le C(\varepsilon_1+\tau)/\lambda,\\
  \|(\Pi_2 W_B\Pi_2-\lambda I)y\|&\le C(\varepsilon_1+\tau),\\
  \|w-\lambda y\|&\le C(\varepsilon_1+\tau),
 \end{aligned}
\]
where the first and second follow by applying $I-JJ^\top$ and
$J^\top$, respectively, to the test of Lemma~\ref{lem:short_direction_attempt}
after normalization and substitution of $J W_B J^\top$.
The third follows from the one-sided product estimate for $B$ and
$B^\top$ and the second inequality. Hence $\|y\|=1-O((\varepsilon_1+
\tau)^2/b^2)$, and $\|(W_B-\lambda I)y\|=O(\varepsilon_1+\tau)$.
As $\lambda\ge b/8$ and $\|W_B\|_{\op}\le B_+$, reducing
$\varepsilon_1$ gives $\|w\|\ge b/16$ and
$w^\top W_B w\ge b\|w\|^2/16$.
\end{proof}

We show that adaptive direction requests succeed within the prescribed limits with high probability.

\begin{lemma}[Adaptive directions]
\label{lem:adaptive_direction}
For fixed $A_*>0$, the requests of Definition~\ref{def:direction_requests} succeed on the valid prefix within the limits of Definition~\ref{def:direction_attempts} except with probability $m^{-A_*}$.
\end{lemma}
\begin{proof}
Use the error estimates of Lemma~\ref{lem:direction_accuracy} and the acceptance probability in Lemma~\ref{lem:short_direction_attempt}.
For the comparison, fix all randomness except its three matrices.
Each preceding sequence of comparison bits determines the next
request, including all the data used for the products. Union bound
the fixed-input comparison error over the at most $2^{C_dR+1}$
nodes, using only those with valid inputs. For the attempts, fix
instead the randomness outside $Z_1,Z_2,Z_3$ and their internal
random choices as in Lemma~\ref{lem:direction_conditional_probability}. Use the conditional
error bounds at each reached valid input, with no conditioning on
the accuracy of previous undisclosed statistics. Union bound these
errors and the comparison errors.

For the count of attempts condition also on the whole matrices, and
use the fresh short randomness at each attempt. Count a success
automatically if the attempt is unused or its short matrix has no
eigenvalue in the asserted interval. Otherwise count the actual
acceptance. Each conditional probability is at least $p_0$ by Lemma~\ref{lem:short_direction_attempt}. If $N$
is the number counted, then
\[
 \Pr(N<p_0 T/2)
 \le e^{p_0T/2}\E[e^{-N}]
 \le e^{p_0T/2}(1-p_0(1-e^{-1}))^T
 \le e^{-c p_0 T},
\]
where the first step uses Markov's inequality, the second iterates
the conditional bound, and the third uses $1-x\le e^{-x}$.
On excess through the valid prefix with the stated accuracy, all
$T$ attempts were used and had such eigenvalues. There could be at
most $C_d R$ acceptances. Thus we take $C_T$ sufficiently large
after $p_0,C_d,A_*$, and $C_q$ sufficiently large after $C_T$ and
all the error tolerances. Since $R\ge C_\lambda\log(4m)$, the total
failure probability can be made at most $m^{-A_*}$.
\end{proof}

We analyze the work and depth of each request and each attempt.

\begin{lemma}[Cost]
\label{lem:direction_cost}
Each request or attempt in Lemma~\ref{lem:adaptive_direction} takes $O(1)$ short products and $n\poly(R)$ work of depth $O(R)$. Only successes need $O(1)$ actions and stored columns.
\end{lemma}
\begin{proof}
Each short product is $Y^\top B_{\nu,r}Y'$ with both lists of width $O(R)$ formed by linear combinations of the initial and retained columns. By the disclosure rule in Lemma~\ref{lem:direction_conditional_probability}, only a success applies factors and their transposes to individual vectors.
The grid has polynomial size in $R$. Compute all its traces in
parallel using exact short inverses, and use cumulative probabilities
and an independent uniform draw. These inverses and the comparison
by positive semidefiniteness take polynomial work and polylogarithmic
depth in $R$. For instance, compute the traces of powers by parallel
squaring and the coefficients of the characteristic polynomial by
truncating $\exp(-\sum_j z^j\tr[F^j]/j)$ through the dimension
of the short matrix $F$. Use Cayley--Hamilton for the inverse.
For the norm comparison test that $\det(I+zF)$ has nonnegative
coefficients for $F:=(b/2)^2 I-(B')^\top B'$ of the comparison.
This is equivalent to nonnegative eigenvalues since a negative
eigenvalue gives a positive root. The short random system always
has positive determinant. Each orthogonal split uses projections,
a norm, and an exact zero test. To remove a right direction one
can send it to the first coordinate by a reflection and retain
the other coordinates. These operations and the necessary
combinations of ambient columns cost $n\poly(R)$ work and
$O(R)$ depth per request or attempt by parallel reductions.
\end{proof}

\subsection{Computing the pole corrections}
\label{subsec:computing_the_pole_corrections}

We specify the bounds on the factor and velocity errors before a correction.

\begin{definition}[Inputs to a correction]
\label{def:correction_input}
On the successive inputs of Lemma~\ref{lem:pole_tracking} use the
frame of Lemma~\ref{lem:public_frame}. At a fixed $G,M$ start the corrections
with
\[
 \|F_\sigma\|_{\op}\le C_f\eta_f,\qquad
 \|R_v\|_{\op}\le C_z\eta_z,\qquad
 \|F_\sigma\|_\F+\|R_v\|_\F\le C D,
\]
where $F_\sigma:=S_\sigma A_\sigma-B_X$, $R_v:=T-Z_v$,
$T:=S_+^\top S_+-S_-^\top S_-$ and $v\in\{\mathrm{p},\mathrm{i}\}$
locally. The same procedure applies to the two summands of $T$
separately. The velocities here are before division by $D$.
The constants $C_f,C_z$ are fixed and $\eta_f$ is sufficiently small.
Write $\|\cdot\|_*$ for the sum of singular values.
\end{definition}

We express both errors in the public frame and set the threshold for each test.

\begin{definition}[Transformed errors]
\label{def:pole_target}
For errors $F_\sigma,R_v$ as in Definition~\ref{def:correction_input}, let $L:=G^{1/2}\Gamma$ with $\|L^{\pm1}\|_{\op}\le C_\Gamma$. Take $(B_0,d)=(F',\eta_f)$ or $(R_v',\eta_z)$, where $F':=L^{-1}F_\sigma L$, $R_v':=L^\top R_v L$. Set $b:=d/(2C_\Gamma^2)$.
\end{definition}

We bound the operator norm of the difference between a sampled request and its target in the public frame.

\begin{lemma}[Sampled request]
\label{lem:public_correction_test}
For fixed $A_*>0$, each target of Definition~\ref{def:pole_target} admits a request $B$ with $\|B-B_0\|_{\op}\le b/64$ except with conditional probability $m^{-A_*-3}$.
\end{lemma}
\begin{proof}
Fix $A_*>0$. Let the factor errors $F_\sigma:=S_\sigma A_\sigma-B_X$ and velocity
errors $R_v:=T-Z_v$ satisfy the input bounds of Definition~\ref{def:correction_input}.
Use the original coordinates with subscript $o$, so
\[
 S_{\sigma,o}:=G^{-1/2}S_\sigma G^{-1/2},\qquad
 Z_{\mathrm{i},o}:=G^{-1/2}Z_{\mathrm{i}}G^{-1/2},\qquad
 Z_{\mathrm{p},o}:=G^{1/2}Z_{\mathrm{p}}G^{1/2}.
\]
Let $M_0$ be the Gram matrix at the root of the segment, $N_0:=M_0^{-1}$
and $N=T_jN_0 T_j^\top$ the public inverse with its stored invertible
transformation $T_j$. Define
\[
 \Gamma:=T_j N_0^{1/2},\qquad L:=G^{1/2}\Gamma,\qquad
 H':=\Gamma^\top M\Gamma,\qquad E_o:=(M-G)/\omega .
\]
Here $L$ denotes just this change of coordinates in the proof.
Choose a fixed $C_\Gamma\ge1$ bounding $\|L\|_{\op}$ and
$\|L^{-1}\|_{\op}$. By Lemmas~\ref{lem:public_frame} and~\ref{lem:projection_identities},
\[
 \|I-H'\|_{\op}\le c_0<1,\qquad
 \|I-H'\|_\F+\|\Gamma^\top E_o\Gamma\|_\F\le C D,\qquad
 \|\Gamma^\top E_o\Gamma\|_{\op}\le C.
\]
For the Frobenius comparison with $M$ use $H'=L^\top(I+W)L$
and the comparison with $G$. These coordinates are only for analysis.

In the following formulas fix $\sigma$ and abbreviate $S:=S_\sigma$,
$F:=F_\sigma$. Define
\[
 A_{\sigma,o}:=G-\sigma E_o,\quad
 F_o:=S_{\sigma,o}A_{\sigma,o}-(M^{-1}E_o)^2,\quad
 F':=\Gamma^{-1} F_o\Gamma .
\]
Then $F_o=G^{-1/2}F G^{1/2}$ and $F'=L^{-1}F L$.
For a velocity use
\[
 \begin{aligned}
 T_o&:=S_{+,o}^\top G S_{+,o}-S_{-,o}^\top G S_{-,o},\\
 R_{\mathrm{p},o}&:=G T_o G-Z_{\mathrm{p},o},&
 R_{\mathrm{i},o}&:=G(T_o-Z_{\mathrm{i},o})G .
 \end{aligned}
\]
Thus $R_{v,o}=G^{1/2}R_v G^{1/2}$ in both cases and the matrix to
test is $R_v':=\Gamma^\top R_{v,o}\Gamma=L^\top R_v L$.
Use the following common rule for either target $B_0:=F'$ or
$B_0:=R_v'$. For $d=\eta_f$ or $\eta_z$, respectively, take
$b:=d/(2 C_\Gamma^2)$ in Lemma~\ref{lem:adaptive_direction}.
Supply a matrix $B$ with $\|B-B_0\|_{\op}\le b/64$.

We describe the factors of $B$. Before using the Gaussian matrices
of the direction procedure at a request, sample the signed diagonal
parts of $M-M_0,G-M_0$, retaining the other terms exactly.
Write $\widehat M,\widehat G$ for the results after adding back
$M_0$. By Lemmas~\ref{lem:frame_row_changes} and~\ref{lem:frame_sampling_error}, for arbitrarily
large fixed $J_0$ the two errors after congruence by $\Gamma$ have
Frobenius norm at most $R^{-J_0}$ except with conditional probability
$m^{-A_*-3}$. The coefficients and public norm bounds are fixed before
these fresh samples. Their absolute weighted sums are at most
$\sqrt n\poly(R)+\exp(o(R))$. In particular the sampled lists have
length $n\poly(R)+\exp(o(R))$ within the same failure bound.
Use the same samples in every occurrence within the request.
Set
\[
 \widehat E_o:=(\widehat M-\widehat G)/\omega,\qquad
 \widehat A_{\sigma,o}:=\widehat G-\sigma\widehat E_o .
\]
For $F'$ use the three factors and the sum of products
\[
 \begin{gathered}
 B_1:=\Gamma^{-1}S_{\sigma,o}\widehat A_{\sigma,o}\Gamma,\qquad
 B_2:=I-\Gamma^\top\widehat M\Gamma,\qquad
 B_3:=\Gamma^\top\widehat E_o\Gamma,\\
 B:=B_1-\sum_{i,j'=0}^{l_0} B_2^i B_3 B_2^{j'} B_3 .
 \end{gathered}
\]
A power zero is omitted. To see the error, with the true matrices
the subtracted product in $F'$ is
$((H')^{-1}\Gamma^\top E_o\Gamma)^2$.
The geometric sum through a sufficiently large fixed $l_0$ approximates
$(H')^{-1}$ in operator norm to any prescribed fixed error since
$\|I-H'\|_{\op}\le c_0$. Use this first to incur error at most $b/128$.
For the remaining error, $S=(B_X+F)A_\sigma^{-1}$ has polynomially
bounded norm by Lemma~\ref{lem:spectral_bounds}. In particular
$\|\Gamma^{-1}S_{\sigma,o}\Gamma^{-\top}\|_{\op}\le\poly(R)$.
Telescoping the finite products gives Frobenius error at most
$R^{-J_0}\poly(R)$ from the two samples. Take $J_0$ large enough.
Importantly the first factor is used as one matrix. Its unsampled
version is $L^{-1}(F+B_X)L$, of bounded operator norm and Frobenius
norm $O(D)$ by the input bounds and $\|X\|_\F=O(D)$.
The other two factors satisfy these bounds by the public comparisons.

For $R_v'$ use one factor $B:=\Gamma^\top\widehat R_{v,o}\Gamma$
with every $G$ in $T_o,R_{v,o}$ replaced by $\widehat G$ and the lists
unchanged. This has the same two norm bounds and the required error.
Indeed the true target has the bounds by hypothesis, and each replacement
costs at most $R^{-J_0}\poly(R)$ in Frobenius norm in the public frame.
Here the two $S_\sigma$ and $Z_v=T-R_v$ have polynomial operator
bounds, independently of the conditioning of their representations.
This comparison uses the norm of the whole matrix represented by each
list.

This gives $\|B-B_0\|_{\op}\le b/64$ for either request.
\end{proof}

We transfer the guarantees for certificates and directions from the sample to the target.

\begin{lemma}[Correction test]
\label{lem:correction_test}
For $(B_0,d)$ of Definition~\ref{def:pole_target} sampled as in Lemma~\ref{lem:public_correction_test}, a valid certificate bounds the original error by $d$. A valid direction gives $2w_1^\top B_0w_2\ge b\|w\|^2/32$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:public_correction_test}, $\|B-B_0\|_{\op}\le b/64$. Consider the two possible answers in Definition~\ref{def:direction_requests}. A certificate $\|B\|_{\op}\le b$ implies the desired norm bound $d$ in the $G$ frame
by the triangle inequality and the two change of coordinates bounds.
Otherwise the output $w=(w_1,w_2)$ satisfies
\[
 2 w_1^\top B_0 w_2\ge b\|w\|^2/32,
\]
since the norm of the change in the symmetric dilation is at most
$b/64$. The vector is obtained using the sampled finite product
in all disclosures, including the last two applications to the short
solution. The following corrections use the true matrices.
\end{proof}

We reduce the factor error by a rank-one correction that preserves both velocity errors.

\begin{lemma}[Factor correction]
\label{lem:pole_updates}
For $F'$ of Definition~\ref{def:pole_target} a direction of Lemma~\ref{lem:correction_test} gives a rank-one correction reducing $\|F_\sigma\|_\F^2$ by $\ge c\eta_f^2$ with both $R_v$ unchanged and $\|F_\sigma\|_{\op}\le2C_f\eta_f$.
\end{lemma}
\begin{proof}
At fixed $G,M$ suppose the factors $S_\sigma$ and velocities $Z_v$ satisfy the
initial error bounds of Definition~\ref{def:correction_input}.
Use the original coordinates of Lemma~\ref{lem:public_correction_test} with $S:=S_\sigma$ and $F:=F_\sigma$.
Apply Lemma~\ref{lem:correction_test} to $F'$. Then
$w_2\ne0$ and $\|F'w_2\|\ge b\|w_2\|/32$ by Cauchy--Schwarz
and $2\|w_1\|\|w_2\|\le\|w\|^2$. Define
\[
 x_o:=\Gamma w_2/\|\Gamma w_2\|_G,\qquad
 x:=G^{1/2}x_o,\qquad \mu:=(1+\sigma\omega)^2 .
\]
Thus $\|x\|=1$ and $\|Fx\|\ge c_1\eta_f$ for a fixed $c_1>0$
by the bounds on $L,L^{-1}$. Define
\[
 N_f:=(I+(2\omega+\sigma)X)(I+\omega X)^{-2}+\mu S,\qquad
 y:=A_\sigma N_f^\top x .
\]
We have
\[
 (I+(2\omega+\sigma)X)A_\sigma=(I+\omega X)^2-\mu X^2,
 \qquad N_f A_\sigma=I+\mu F ,
\]
where the first identity follows by multiplication and the second
by the definitions of $F,B_X$. While $\|F\|_{\op}\le2C_f\eta_f$,
$\|y-x\|\le2\mu C_f\eta_f$. Hence $y\ne0$ and for $u:=y/\|y\|$ we
have $\|Fu\|\ge c_1\eta_f/2$ by taking $\eta_f$ sufficiently small.

Choose a fixed positive definite matrix $H_0$ in the $G$ frame with
$\|H_0-I\|_{\op}\le\varepsilon_0$, for a sufficiently small fixed
$\varepsilon_0$ after $c_1,C_f$. Keep it throughout the corrections
at this $G,M$. We use the update
\[
 S^{\rm new}:=S-\frac{(F H_0 y)x^\top N_f}{y^\top H_0 y}.
\]
Then
\[
 F^{\rm new}=F(I-H_0 y y^\top/(y^\top H_0 y)).
\]
Each right factor is an orthogonal projection conjugated by the
same $H_0^{1/2}$, with projected direction $H_0^{1/2}y$. A product
of any number therefore has norm at most
$\sqrt{(1+\varepsilon_0)/(1-\varepsilon_0)}\le2$. This proves the
operator bound throughout by induction from the initial $C_f\eta_f$.
For $v':=H_0 u/(u^\top H_0u)-u$ we have
$\|v'\|\le2\varepsilon_0/(1-\varepsilon_0)$ and
\[
 \begin{aligned}
 \|F^{\rm new}\|_\F^2
   &=\|F\|_\F^2-\|Fu\|^2+\|Fv'\|^2\\
   &\le\|F\|_\F^2-c_1^2\eta_f^2/8,
 \end{aligned}
\]
where the first step evaluates the squared norm in a basis beginning
with $u$ and uses $F^{\rm new}u=-Fv'$, and the second uses the lower
bound on $\|Fu\|$, the operator bound and the choice of $\varepsilon_0$.

We give all the inverse actions in original coordinates. Use
\[
 \begin{aligned}
 N_{f,o}&:=M^{-1}(G+(2\omega+\sigma)E_o)M^{-1}+\mu S_{\sigma,o},\\
 H_{0,o}&:=\sum_{l=0}^{l_1}(I-M^{-1}G)^l M^{-1},\\
 y_p&:=A_{\sigma,o}N_{f,o}^\top G x_o .
 \end{aligned}
\]
Here $N_{f,o}=G^{-1/2}N_fG^{-1/2}$ and $y_p=G^{1/2}y$.
Take $H_0:=G^{1/2}H_{0,o}G^{1/2}$. The eigenvalues of
$I-M^{-1/2}GM^{-1/2}$ have modulus at most
$\omega/(1-\omega)$ by $\|W\|_{\op}\le\omega$. The geometric
series in this symmetric matrix, with $M^{-1/2}$ on both sides,
therefore gives the required relative approximation to $G^{-1}$
for fixed $l_1$. Subtract from $S_{\sigma,o}$ the rank-one term
\[
 \frac{(F_o H_{0,o} y_p)x_o^\top G N_{f,o}}{y_p^\top H_{0,o} y_p} .
\]
All inverse actions in this formula are solves with $M$.
For the change $\Delta S_o$ of $S_{\sigma,o}$ add
\[
 \Delta T_o:=\sigma(S_{\sigma,o}^\top G\Delta S_o+
                 \Delta S_o^\top G S_{\sigma,o}+
                 \Delta S_o^\top G\Delta S_o)
\]
to $Z_{\mathrm{i},o}$ and $G\Delta T_o G$ to $Z_{\mathrm{p},o}$,
using the old $S_{\sigma,o}$ on the right. This costs at most two
columns in each list since $\Delta S_o$ has rank one. Only the new
columns require products by $G$. Neither velocity discrepancy changes.
\end{proof}

We show that a correction of rank at most two reduces both the nuclear and Frobenius norms of the velocity error.

\begin{lemma}[Velocity correction]
\label{lem:velocity_update}
For $R_v'$ of Definition~\ref{def:pole_target} a direction of Lemma~\ref{lem:correction_test} gives a correction of rank $\le2$ reducing $\|R_v\|_*,\|R_v\|_\F^2$ by at least $c\eta_z,c\eta_z^2$, respectively, with $\|R_v\|_{\op}\le C_z\eta_z$.
\end{lemma}
\begin{proof}
Use the direction $w$ and coordinates of Lemma~\ref{lem:public_correction_test}.
For the symmetric $R_v'$ compare $z_+:=w_1+w_2$ and $z_-:=w_1-w_2$,
omitting a zero vector. At least one choice $z\in\{z_+,z_-\}$ satisfies
$|z^\top R_v'z|\ge b\|z\|^2/32$. Indeed the difference of the two
quadratic forms is $4w_1^\top R_v'w_2$ and the sum of the squared
norms is $2\|w\|^2$. Use the true products on these vectors and
take $u_o:=\Gamma z/\|\Gamma z\|_G$, $u:=G^{1/2}u_o$ for such a choice.
Then $|u^\top R_v u|\ge c_2\eta_z$ with fixed $c_2>0$. Define
\[
 Q_u:=I-uu^\top,\qquad c:=G u_o,\qquad
 d_p:=R_{\mathrm{p},o}u_o,\qquad
 d_i:=(T_o-Z_{\mathrm{i},o})c .
\]
For the primal correction add
$c d_p^\top+d_p c^\top-(u_o^\top d_p)c c^\top$ to
$Z_{\mathrm{p},o}$. For the inverse correction add
$u_o d_i^\top+d_i u_o^\top-(c^\top d_i)u_o u_o^\top$ to
$Z_{\mathrm{i},o}$. In either case the new residual in the $G$
frame is exactly $Q_u R_v Q_u$. This proves the rank and operator
claims. With $J_u:=I-2uu^\top$ we have
\[
 \begin{aligned}
 \|Q_u R_v Q_u\|_*+|u^\top R_v u|
 &=\|(R_v+J_u R_v J_u)/2\|_*\\
 &\le\|R_v\|_* ,
 \end{aligned}
\]
where the first step uses the two diagonal blocks on $u$ and its
orthogonal complement, and the second uses convexity and orthogonal
invariance. This gives the required decrease. Also the Frobenius
norm cannot increase and its square decreases by at least
$|u^\top R_v u|^2$. The change has nuclear norm $O(\eta_z)$ by its
rank and the operator bound. If tracking the two signs separately
use the corresponding single term of $T_o$ and the same updates.
\end{proof}

We bound the time to initialize the six Gaussian arrays and compute the required matrix products at the root.

\begin{lemma}[Root setup]
\label{lem:correction_request_time}
With the list budgets of Lemma~\ref{lem:pole_tracking}, preparing the six Gaussian arrays and root products for Lemma~\ref{lem:public_correction_test} takes $O(R)$ time.
\end{lemma}
\begin{proof}
Use $N_0:=M_0^{-1}$ and the coordinate formulas of Lemma~\ref{lem:public_correction_test}. Charge the short products as in Lemma~\ref{lem:direction_cost}.
We detail the actions in Lemma~\ref{lem:adaptive_direction}, since
a product by a full matrix on every Gaussian column at every request
would exceed the budget. Represent $b'\in\R^n$ in the coordinates of
that lemma by $h_{b'}:=N_0^{1/2}b'$. Inner products of the represented
vectors use $M_0$. A standard Gaussian column in this representation
is obtained as
\[
 N_0 A^\top\diag(\sqrt{w_0}/k_0)g_0 ,
\]
where $w_0,k_0$ are the root weights and denominators, and $g_0$ is
standard normal in $\R^m$. Indeed its covariance is $N_0 M_0 N_0=N_0$.
Initialize all six matrices independently with $O(R)$ root solves
and sparse products. Retain the root metric products and the required
rows of the images under $A$ of these columns as specified below.
Use the same storage on insertion for each new left direction. Thus the matrices $Y_j$ in the direction
procedure use only combinations of $O(R)$ columns. The letter $j$
there indexes the three Gaussian matrices independently of the cell
index on $T_j$.
Prepare the $M_0$ products for the inverse lists of width $O(R)$ at the root by Lemma~\ref{lem:frame_insert}.
\end{proof}

We analyze the cost of a single request or attempt once the root products are available.

\begin{lemma}[Cost of a correction]
\label{lem:pole_actions}
After root setup, each request or attempt for Lemmas~\ref{lem:pole_updates} and~\ref{lem:velocity_update} takes $O(1)$ time.
\end{lemma}
\begin{proof}
Use $h_{b'}:=N_0^{1/2}b'$ and the root products of Lemma~\ref{lem:correction_request_time}.
For any $b',d'$ and a symmetric primal factor $H_o$ we need the
products
\[
 \begin{aligned}
 (b')^\top\Gamma^\top H_o\Gamma d'
    &=(T_j h_{b'})^\top H_o(T_j h_{d'}),\\
 (b')^\top B_1 d'
    &=(T_j^{-\top}M_0 h_{b'})^\top
       S_{\sigma,o}\widehat A_{\sigma,o}(T_j h_{d'}).
 \end{aligned}
\]
The first identity uses $\Gamma d'=T_j h_{d'}$ and the second
also uses $\Gamma^{-\top} b'=T_j^{-\top}M_0 h_{b'}$.
Use the thin forms of $T_j,T_j^{-1}$ in Lemma~\ref{lem:frame_path_work}.
For the second product factor $S_{\sigma,o}$ through its stored
columns. This gives ordinary inner products on the left and primal
products with $\widehat A_{\sigma,o}$ on the right. For the velocities
factor each term of the form
$\widehat G S_{\sigma,o}^\top\widehat G S_{\sigma,o}\widehat G$
or $\widehat G Z_{\mathrm{i},o}\widehat G$ in the same way. The
remaining $Z_{\mathrm{p},o}$ uses only inner products. Every resulting
primal product uses an exact $M_0$ part, sampled diagonal differences
and stored thin terms. Add $M_0$ products for new columns on insertion. The older primal terms in the history of $G$
use only their stored columns and inner products.

Use Lemma~\ref{lem:frame_work} for these operations. More explicitly,
store the images of the inverse columns and public transformation
columns on the high degree rows on insertion. On the remaining
sampled rows join the compacted nonzero entries with the lists of
coordinates to compute their images. Each sampled row thus uses
only polynomial work in $R$ in the short products, including outer
products of the lists of images. The products with stored columns,
the metric projections and the remaining short arithmetic take
$n\poly(R)$ work. By the length bound on the sampled lists, the
work after compaction is $n\poly(R)+\exp(o(R))$, with depth $O(R)$.
The sampling and compaction take $O(1)$ time. There is no product
of the length of the sampled list with the ambient dimension.

On an acceptance we also need individual actions in the disclosures.
The actions on a represented vector $h$ are
\[
 \begin{aligned}
  \Gamma^\top H_o\Gamma&:\quad h\mapsto N_0T_j^\top H_oT_j h,\\
  B_1&:\quad h\mapsto T_j^{-1}S_{\sigma,o}
                            \widehat A_{\sigma,o}T_j h,\\
  B_1^\top&:\quad h\mapsto N_0T_j^\top\widehat A_{\sigma,o}
                      S_{\sigma,o}^\top T_j^{-\top}M_0 h .
 \end{aligned}
\]
All such actions use exactly the sampled matrices of the short
products. The masks on the diagonal terms can also be applied
directly by sparse products. Inverse applications in these actions
are only with $M_0$. Each new orthogonal split needs inner products
and at most a bounded number of further sparse products. After all
disclosures, $\Gamma b'=T_j h_{b'}$ gives the required input for
the true correction. That correction uses a bounded number of true
products and permitted solves, as shown above. All these operations take
$O(1)$ time per request or attempt after the root setup.
\end{proof}

We bound the total time and failure probability for correcting both factors and both velocities.

\begin{lemma}[Pole accuracy]
\label{lem:realize_poles}
Until the first budget crossing in Lemma~\ref{lem:pole_tracking}, $\|F_\sigma\|_{\op}\le\eta_f$ and $\|R_v\|_{\op}\le\eta_z$ cost $O(R)$ per segment with failure probability $\le m^{-A_*}$ for fixed $A_*>0$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:correction_test} until each certificate holds, correcting by Lemmas~\ref{lem:pole_updates} and~\ref{lem:velocity_update}. This gives $\|F_\sigma\|_{\op}\le\eta_f$ and $\|R_v\|_{\op}\le\eta_z$. Lemma~\ref{lem:pole_actions} gives the cost per attempt. Include the valid prefix of an unfinished query.
Charge one request for every successful correction and at most one
ending certificate per matrix per query. Lemma~\ref{lem:pole_tracking}
bounds their total through the first excess by $C_d R$ for a fixed
$C_d$, including the last request. Use this bound to set the caps
in Lemma~\ref{lem:adaptive_direction}. Retain all disclosures and
count all attempts, including those of any discarded trial if the
same matrices are used again. Only at a charged restart do we
initialize independent new matrices conditional on the retained
history.

At each request use fresh selectors for the two sampled differences.
The conditional bounds for the samples use only true hypotheses
at their input. Union bound their errors through the prescribed
caps. For Lemma~\ref{lem:adaptive_direction} we may fix in advance
the independent random sources for all these selectors, proposals,
pilots, decisions and checks, indexed separately by calls. The
sampled matrices are then determined by the preceding transcript.
Use the two integrations in that lemma, first fixing the direction
randomness for the comparison bound and separately fixing the
comparison matrices for the direction bound. Neither proof requires
the accuracy of a pilot or the success of any future check. Stop
the estimates at the first invalid input without conditioning on
any such later event.

Conversely, for a comparison execution in which the earlier decision
bits are prescribed, fixing the random sources for the directions
and their comparisons determines their whole transcript from those
bits and the remaining external data. The unused private values of a
check that releases only a pass bit never enter another calculation.
In a run with such checks prescribed to pass, the states agree with
the actual run through the first discrepancy. Thus all these uses
allow the independent checks and decisions to be analyzed with
their own histories. Taking the failure exponents in the direction
and sampling estimates sufficiently large gives the assertion.
\end{proof}

\subsection{Motion near the two poles}
\label{subsec:motion_near_the_two_poles}

We introduce notation for the changes in $G$ and $W$ over one step.

\begin{definition}[Changes of the spectral factors]
\label{def:spectral_changes}
At an input use Theorem~\ref{thm:maintain_prices} and define
\[
 \begin{gathered}
 p:=\|P\|_\F,\qquad P_*:=(W+Z_{\rm p})/D,\qquad
 E_*:=W+Z_{\rm p}-Z_{\rm i},\qquad L_c:=\tr[C_X Z_c],\\
 U:=G^{-1/2}G^+G^{-1/2}-I,\qquad J:=W^+-W-C_X,\qquad
 \mathcal C:=C_X/\omega,\qquad\mathcal J:=J/\omega .
 \end{gathered}
\]
Use symmetric normalization by $I+U$ for $W^+$.
\end{definition}

We specify the movement bounds for each step and for a prefix of a period.

\begin{definition}[Movements of the spectral factors]
\label{def:spectral_prefix}
Let $p:=\|P\|_\F$, $L_c:=\tr[C_X Z_c]$, $U:=G^{-1/2}G^+G^{-1/2}-I$ and
$J:=W^+-W-C_X$ in the coordinates of Definition~\ref{def:spectral_changes}.
Take a prefix in a period with $\sum h\le3D+h$. At step inputs require $E\le KD$
and $\max_i\|v_i\|\le2L$. For each movement require $X_i\ge0$,
$\|C_X\|_\F\le Ca$, $L_c\le C$ and $t(1+p^2)\le Ch$.
The movement bounds on the prefix are
\[
\begin{gathered}
 \|U\|_\F+\|J\|_\F\le C\sqrt{th},\qquad
 \sum(\|U\|_\F^2+\|J\|_\F^2)/t\le C D,\\
 \sum(1+p)(\|U\|_\F+\|J\|_\F)\le C D,\qquad
 \sum\|C_X\|_\F^2+\sum\tr[C_X(X^2+B_m)]\le C D^2 .
\end{gathered}
\]
We also require $\sum\tr[C_X|P|]\le CD$. The constants are
uniform for sufficiently small $\eta_f,\eta_z,a$.
\end{definition}

We state the assumptions on the increments and factor errors at a completed input.

\begin{definition}[Completed input]
\label{def:pole_input}
Let $p:=\|P\|_\F$ and $L_c:=\tr[C_XZ_c]$ as in Definition~\ref{def:spectral_prefix}.
At a single completed input with $E\le KD$, let $X_i\ge0$,
$\|C_X\|_\F\le Ca$ and $L_c\le C$. Assume
$\|F_\sigma\|_{\op}\le\eta_f$, $\|F_\sigma\|_\F\le CD$ and
$\sum_\sigma T_\sigma\preceq2 Z_c$.
\end{definition}

We bound the trace of $C_X|P|$ at a completed input.

\begin{lemma}[Input trace]
\label{lem:pole_input_trace}
At a single completed input of Definition~\ref{def:pole_input}, $\tr[C_X|P|]\le C(a+1/D)$.
\end{lemma}
\begin{proof}
Set $\mathcal C:=C_X/\omega$ and $p:=\|P\|_\F$.
Fix a sign and write $r_\sigma:=A_\sigma^{-1}$. Then
$S_\sigma=Y_\sigma+F_\sigma r_\sigma$ by multiplying
$S_\sigma A_\sigma=B_X+F_\sigma$ on the right by $r_\sigma$.
Also $T_\sigma=S_\sigma^\top S_\sigma$ by definition.
By Lemmas~\ref{lem:spectral_order} and~\ref{lem:spectral_frobenius},
\[
 \|r_\sigma\|_{\op}\le C\sqrt{1+D p},\qquad
 X^2 r_\sigma^2\preceq C(X^2+B_m),
\]
where the first bound follows by taking operator norms in
$r_\sigma^2\preceq C(I+D|P|)$ and using $\|P\|_{\op}\le p$.
The second follows by substituting $r_\sigma=A_\sigma^{-1}$
in the bound on $X^2 A_\sigma^{-2}$ in Lemma~\ref{lem:spectral_order}.
Since $r_\sigma=I+\sigma X r_\sigma$, we obtain
\[
 \begin{aligned}
 \tr[\mathcal C Y_\sigma^2]
 &\le 2\tr[\mathcal C T_\sigma]
     +4\tr[\mathcal C F_\sigma^\top F_\sigma]
     +C\eta_f^2\tr[\mathcal C(X^2+B_m)]\\
 &\le C L_c+C a\eta_f D+C\eta_f^2\tr[\mathcal C(X^2+B_m)] .
 \end{aligned}
\]
Here the first step expands $Y_\sigma\mathcal C^{1/2}$ in the
Frobenius norm using the factor identity, and the second uses
$\tr[C_X Z_c]=L_c$, $\|\mathcal C\|_\F\le C a$ and
$\|F_\sigma^\top F_\sigma\|_\F\le\eta_f\|F_\sigma\|_\F$.
Sum over the signs, use $\tr[\mathcal C X^2]\le C a D$ and absorb
the last term containing $B_m$. Then
$\tr[\mathcal C B_m]\le C(1+a\eta_f D)$ since $L_c\le C$.
Together with $D|P|\preceq |W|+B_m$ and $\|W\|_\F\le C D$
this proves the pointwise trace bound. This argument uses
only the completed input and the caps.
\end{proof}

We interpolate between consecutive values of $X$ and define the two resolvents.

\begin{definition}[Pole interpolation]
\label{def:pole_path}
On a prefix of Definition~\ref{def:spectral_prefix} with the bounds of Definition~\ref{def:pole_input}, set $\mathcal C:=C_X/\omega$, $\mathcal J:=J/\omega$, $X':=X+s\mathcal C+s'\mathcal J$ for $s,s'\in[0,1]$ and $r_\sigma':=(I-\sigma X')^{-1}$ whenever defined. Set $r_\sigma:=A_\sigma^{-1}$ and $p:=\|P\|_\F$.
\end{definition}

We show that both poles stay positive and bound the Frobenius norms of $r_\sigma'X'$ and its square.

\begin{lemma}[Interpolation bounds]
\label{lem:pole_comparison}
Along the path $X'$ of Definition~\ref{def:pole_path}, both poles stay positive, $\|r_\sigma'X'\|_\F\le CD\sqrt{1+p}$, $\|(r_\sigma'X')^2\|_\F\le CD(1+p)$ and $\sum\tr[\mathcal C((X')^2+B_m(X'))]\le CD^2$.
\end{lemma}
\begin{proof}
Use $\tr[\mathcal C B_m]\le C(1+a\eta_fD)$ from the input estimate of Lemma~\ref{lem:pole_input_trace}, and $r_\sigma^2\preceq C(I+D|P|)$ by Lemma~\ref{lem:spectral_order}.
Since $W^+-W=C_X+J$ and $X=W/\omega$, the endpoint of the
interpolation is $X^+=X+\mathcal C+\mathcal J$.
The comparison $r_\sigma^2\preceq C(I+Y_\sigma^2)$ follows by
splitting at $|X|=1/2$. Since
$\|S_\sigma\mathcal C^{1/2}\|_\F^2=\tr[\mathcal C T_\sigma]\le C$,
\[
 \begin{aligned}
 \|r_\sigma\mathcal C\|_{\op}
 &\le C(\|\mathcal C\|_{\op}+\|Y_\sigma\mathcal C\|_{\op})\\
 &\le C(a+\sqrt a)+C\eta_f\|r_\sigma\mathcal C\|_{\op},
 \end{aligned}
\]
where the first step follows by applying
$r_\sigma^2\preceq C(I+Y_\sigma^2)$ to $\mathcal C v$ for each unit vector $v$.
The second step follows from $Y_\sigma=S_\sigma-F_\sigma r_\sigma$,
since $\|S_\sigma\mathcal C\|_{\op}\le C\|\mathcal C\|_{\op}^{1/2}$
and $\|F_\sigma\|_{\op}\le\eta_f$.
Absorb again. Also
$\|r_\sigma\|_{\op}(\|\mathcal J\|_\F+\|U\|_\F)\le C a^2$
by $\sqrt{1+D p}\sqrt{th}\le C\sqrt D h$.
Thus for $\Delta:=s\mathcal C+s'\mathcal J$ we have
$\|r_\sigma\Delta\|_{\op}\le C\sqrt a$.
The symmetric matrix $r_\sigma^{1/2}\Delta r_\sigma^{1/2}$
is similar to $r_\sigma\Delta$. This proves positivity and
$r_\sigma':=(I-\sigma X')^{-1}\preceq2r_\sigma$.
In addition $r_\sigma'=(I-\sigma r_\sigma\Delta)^{-1}r_\sigma$,
so $\|r_\sigma' v\|\le2\|r_\sigma v\|$ for every $v$.
In particular
\[
 \|r_\sigma' X'\|_\F\le C D\sqrt{1+p},\qquad
 \|(r_\sigma' X')^2\|_\F\le C D(1+p).
\]
For the first use $\|r_\sigma X\|_\F$ from Lemma~\ref{lem:spectral_frobenius}
and $\|r_\sigma\Delta\|_\F\le C\sqrt{1+D p}\|\Delta\|_\F$.
For the second, $(r_\sigma')^2\preceq4 r_\sigma^2$ gives
\[
 \begin{aligned}
 \|(r_\sigma' X')^2\|_\F
 &\le4\|X' r_\sigma^2 X'\|_\F\\
 &\le8\|(X r_\sigma)^2\|_\F+8\|r_\sigma\Delta\|_\F^2 .
 \end{aligned}
\]
The first step uses monotonicity of the Frobenius norm on
positive matrices. The second uses equality of the Frobenius
norms of the two Gram matrices of $r_\sigma X'$ and the
matrix square inequality. Use $X^2r_\sigma^2\preceq C D|P|$
for the first term on the right.

Use $B_m(X')$ for $B_m$ evaluated at $X'$. Uniformly in the two
parameters, which may be chosen separately on each step, we have
\[
 \sum\tr[\mathcal C((X')^2+B_m(X'))]\le C D^2 .
\]
Indeed $(X')^2+B_m(X')\preceq C\sum_\sigma (X'r_\sigma')^2$.
For each sign
\[
 \begin{aligned}
 \|r_\sigma' X'\mathcal C^{1/2}\|_\F
 &\le2\|r_\sigma X\mathcal C^{1/2}\|_\F
     +2\|r_\sigma\mathcal C^{3/2}\|_\F
     +2\|r_\sigma\mathcal J\mathcal C^{1/2}\|_\F\\
 &\le C\|r_\sigma X\mathcal C^{1/2}\|_\F
     +C\sqrt a\|\mathcal C\|_\F+C\sqrt{a(1+D p)}\|\mathcal J\|_\F .
 \end{aligned}
\]
Here the first step uses the inverse comparison on columns and
the second expands $r_\sigma=I+\sigma Xr_\sigma$ on
$\mathcal C^{3/2}$ and uses the operator bounds on the last term.
Square and sum, using Definition~\ref{def:spectral_prefix} and
$t(1+D p)\le C D h$. This proves
the asserted sum bound.
\end{proof}

We bound the increase in spectral energy over one step and the accumulated remainder.

\begin{lemma}[Spectral energy]
\label{lem:pole_motion}
For $C_X,J$ in Definition~\ref{def:pole_path}, $E_m^+-E_m\le\tr[Q(C_X+J)]/2+C(\|C_X\|_\F^2+\|J\|_\F^2)/D+e_T$, with $C$ absolute and $\sum |e_T|\le\epsilon_*D$ for fixed $\epsilon_*>0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pole_comparison}, both poles stay positive. In particular $-\omega I\prec W^+\prec\omega I$.
For a continuously differentiable scalar function $g$ on the
spectral interval, the derivative of $g(X')$ in direction $V$,
in an eigenbasis with eigenvalues $x_i$, has entries
$g^{[1]}(x_i,x_j)V_{ij}$, with the divided difference taken as
$g'$ on the diagonal and at repeated values. Indeed this holds
for powers by the product rule. Subtract a polynomial matching
the values and derivatives at all the distinct eigenvalues.
The remainder on $X'+b V$ has operator norm $o(|b|)$, since
each eigenvalue is within $|b|\|V\|_{\op}$ of the old spectrum,
as follows by applying $X'-\lambda I$ to a unit eigenvector.
In particular the trace derivative is $\tr[g'(X')V]$.
The linear part $(W-\rho|W|)/D$ of $Q$ is Lipschitz in
Frobenius norm with constant $2/D$. For this, take entries in
the two respective eigenbases and use the scalar bound on the
difference of the eigenvalues. It accounts for the absolute
quadratic term of the lemma.

For $\varphi(x):=f(\omega x)-\rho|f(\omega x)|$ and
$r_\sigma(x):=(1-\sigma x)^{-1}$ we claim
\[
 |\varphi^{[1]}(x,y)|
 \le (C/D)\sum_\sigma
   (x^2 r_\sigma(x)^2 r_\sigma(y)+y^2 r_\sigma(y)^2 r_\sigma(x)).
\]
On $|x|,|y|\le1/2$ this follows from
$|\varphi'(z)|\le C z^4/D$. On the rest of the interval
subtract the simple and double principal parts of $D\varphi$
at both ends. The remainder has bounded first derivative
including at zero by the formula in Definition~\ref{def:spectral_energy}.
The divided differences of the principal parts are bounded by
fixed multiples of $r_\sigma(x)r_\sigma(y)$ and
$r_\sigma(x)r_\sigma(y)(r_\sigma(x)+r_\sigma(y))$.
When the larger resolvent exceeds two its argument has absolute
value above $1/2$, so these terms are controlled by the stated
bound. The bounded terms are covered since one of $|x|,|y|$
exceeds $1/2$ and each resolvent is at least $1/2$.

Interpolate now with $s'=s$. Split squared entries of
$\mathcal C+\mathcal J$ by $(x+y)^2\le2x^2+2y^2$.
For $\mathcal C$ the sum with the absolute divided differences
as coefficients is at most
\[
 \begin{aligned}
 &(C/D)\sum_\sigma
   \tr[(X')^2(r_\sigma')^2\mathcal C r_\sigma' \mathcal C]\\
 &\qquad\le (C\sqrt a/D)\tr[\mathcal C((X')^2+B_m(X'))].
 \end{aligned}
\]
The first bound is the entrywise inequality just proved.
For the next step use
$\mathcal C r_\sigma'\mathcal C\preceq C\sqrt a\mathcal C$,
since $\|\mathcal C^{1/2}r_\sigma'\mathcal C^{1/2}\|_{\op}
\le2\|r_\sigma\mathcal C\|_{\op}$ by order and similarity on
the nonzero spectrum, and use
$(X')^2(r_\sigma')^2\preceq C((X')^2+B_m(X'))$.
For $\mathcal J$ the absolute sum is at most
$C(1+D p)^{3/2}\|\mathcal J\|_\F^2/D$ by the operator bounds.
The first errors sum to $O(\sqrt a D)$ by
Lemma~\ref{lem:pole_comparison}. The second sum is
$O(a^2\sqrt D)$ by $t(1+p^2)\le C h$ and the squared variation
bound. These estimates are uniform on the interpolation.
Applying the trace derivative formula to $j$ and then the
directional estimate to the nonlinear part of $Q$ gives the
assertion for $e_T$ by taking $a$ sufficiently small.
\end{proof}

\subsection{Tracking the two factors and their squares}
\label{subsec:tracking_the_two_factors}

We specify the required accuracy of the factors, velocities, clock and row prices at a completed input.

\begin{definition}[Accuracy at a completed input]
\label{def:price_accuracy}
Write $R_v:=T-Z_v$ for $v\in\{\mathrm{p},\mathrm{i}\}$, in
the primal and inverse representations respectively. Define $p:=\|P\|_\F$.
The accuracy bounds at an input are
\[
 \begin{gathered}
 \|F_\sigma\|_{\op}\le\eta_f,\quad \|F_\sigma\|_\F\le C D,\quad
 \|R_v\|_{\op}\le\eta_z,\quad \|R_v\|_\F\le C\sqrt{\eta_z}D ,\\
 \|T_\sigma-Y_\sigma^2\|_\F\le C\eta_f D(1+p),\qquad
 \|P_*-P\|_\F\le C(\eta_f+\sqrt{\eta_z})(1+p).
 \end{gathered}
\]
The clock $b_j\ge1$ is to be comparable to
$1+\sum_\sigma\|T_\sigma\|_\F/D$ and to $1+p$.
For the inverse representation of $Z_c$ require
\[
 \tfrac12\sum_\sigma T_\sigma\preceq Z_c\preceq2\sum_\sigma T_\sigma,
 \qquad 0\le\nu_i^c\le C D(1+p).
\]
\end{definition}

We define the bounds on the price errors accumulated over a prefix.

\begin{definition}[Accumulated errors in the prices]
\label{def:price_sums}
Let the outer sums run over the steps of a prefix satisfying the input and movement
bounds of Definition~\ref{def:spectral_prefix}. The accumulated error bounds are
\[
 \begin{aligned}
 \sum\tr[C_X|R_v|]&\le C\sqrt{\eta_z}D^2,\qquad
 \sum\tr[C_X R_v^2]\le C\eta_z^{3/2}D^2 ,\\
 \sum\sum_i X_i|v_i^\top(T_\sigma-Y_\sigma^2)v_i|
    &\le C\eta_f^{1/3}D^2,\\
 \sum\sum_i X_i|v_i^\top(P_*-P)v_i|
    &\le C(\eta_f^{1/3}+\sqrt{\eta_z})D,\\
 \sum\sum_i X_i |v_i^\top E_*v_i|+
           \sum\tr[C_X E_*^2]&\le C D^2,\\
 \sum L_c/D&\le C_\omega\sum\tr[C_X|P|]+C\eta_f^{1/3}D .
 \end{aligned}
\]
\end{definition}

We specify how to start tracking the prices from zero factors or from the factors retained after compression.

\begin{definition}[Price tracking]
\label{def:tracking_start}
On a prefix of Definition~\ref{def:spectral_prefix} use the frame $\Gamma$ of Lemma~\ref{lem:public_frame}. Start with zero factors at $G=M$ or use boundary compression with rank $O(D^2/\eta_f)$, $\|F_\sigma\|_{\op}\le33\eta_f$ and $\|F_\sigma\|_\F\le CD$. Apply Lemma~\ref{lem:realize_poles} at each input. Assume its event and that of Lemma~\ref{lem:frame_sampling_error} up to the first budget crossing. For one sign define $S:=S_\sigma$, $F:=F_\sigma$, $\varepsilon:=\eta_f$ and $r_\sigma:=A_\sigma^{-1}$.
\end{definition}

We relate the Frobenius norms of each factor and its error to the initial rank and the number of insertions.

\begin{lemma}[Factor growth]
\label{lem:factor_growth}
For a factor $S$ and error $F$ as in Definition~\ref{def:tracking_start}, let $r$ count the initial rank and subsequent insertions. Then $\|F\|_\F\le C(D+\varepsilon\sqrt r)$ and $\|S\|_\F\le C(D\sqrt{1+p}+\varepsilon\sqrt r)$.
\end{lemma}
\begin{proof}
Define $r_\sigma:=A_\sigma^{-1}$. Multiplying $F=S A_\sigma-B_X$ on
the right by $r_\sigma$ gives $S=Y_\sigma+F r_\sigma$.
At the start we will have rank $O(D^2/\varepsilon)$,
$\|F\|_{\op}\le33\varepsilon$, $\|F\|_\F\le C D$ and
$R_v=0$. These hold at $G=M$ and we verify them for compression
below. We estimate each prefix including any number of corrections
at a query.

For consecutive inputs of the prefix in Definition~\ref{def:spectral_prefix}, let
$U:=G^{-1/2}G^+G^{-1/2}-I$ and $J:=W^+-W-C_X$ as in Definition~\ref{def:spectral_changes}.
Define $\mathcal C:=C_X/\omega$ and $\mathcal J:=J/\omega$. Then
$X^+=X+\mathcal C+\mathcal J$ since $W^+-W=C_X+J$ and $X=W/\omega$.
Interpolate first along $\mathcal C$, then along $\mathcal J$.
On the latter segment change $S$ by congruence with $(I+sU)^{1/2}$
as required for the inverse representation.
By the rational formula the operator change of $B_X$ is at most
$C(\|\mathcal C\|_{\op}+\|\mathcal J\|_{\op})$.
For the old $S=(B_X+F)r_\sigma$,
\[
 \|S(s_1\mathcal C+s_2\mathcal J)\|_{\op}
       +\|U\|_{\op}\|S\|_{\op}\le C(\sqrt a+a^2)
       \qquad (0\le s_1,s_2\le1)
\]
by Lemma~\ref{lem:pole_input_trace}. These terms bound the change in
$S A_\sigma$ up to constants. Thus $\|F\|_{\op}\le2\varepsilon$
through each movement. Use Lemma~\ref{lem:realize_poles} for
$\|F\|_{\op}\le C\varepsilon$ even within a query.
Use $C_f:=33$ in that lemma. We verify its Frobenius
requirement by stopping before the first call for which
$\|F\|_\F>C_F D$, with $C_F$ sufficiently large. In the input
trace estimate of Lemma~\ref{lem:pole_input_trace} the term involving
this cutoff is $O(a\varepsilon C_F D)$. Take
$\varepsilon C_F\le1$ so that the constants in the following
variation estimates are independent of $C_F$.

With $p$ on a movement taken at its input, we have
\[
 \|F\|_\F\le C(D+\varepsilon\sqrt r),\qquad
 \|S\|_\F\le C(D\sqrt{1+p}+\varepsilon\sqrt r).
\]
For the first estimate project on the image of $S$ and its
orthogonal complement. The first part costs $C\varepsilon\sqrt r$,
the second at most $\|B_X\|_\F\le C D$.
For the second estimate use
$S=Y_\sigma+F+\sigma F X r_\sigma$ and
Lemma~\ref{lem:pole_comparison}, since
$\|Y_\sigma\|_\F\le C\|Xr_\sigma\|_\F$.
\end{proof}

We define potentials that measure the error of a single factor along the interpolation.

\begin{definition}[Factor potentials]
\label{def:pole_potentials}
On the prefix of Definition~\ref{def:tracking_start} set $T_F:=F^\top F+FF^\top$. Along the $\mathcal C$ segment set $N_s^2:=\tr[\mathcal C(X^2+B_m)]$, $z_s^2:=\tr[\mathcal C T_F]$ and $Z:=\sum\int_0^1 z_s^2\d s$. For $0<d\le1$ let $K_d:=(I+X^2/d^2)^{-1}$ and $V_d:=X K_d$.
\end{definition}

We bound the number of insertions and the weighted error for each factor.

\begin{lemma}[Factor budget]
\label{lem:pole_factor_budget}
For rank plus insertions $r$ of Lemma~\ref{lem:factor_growth} and $\varepsilon:=\eta_f$, $r\le CD^2/\varepsilon^2$, $\|F\|_\F\le CD$ and $Z+\sum z_0^2\le C\varepsilon^{2/3}D^2$ for the potentials of Definition~\ref{def:pole_potentials}.
\end{lemma}
\begin{proof}
Fix a sign $\sigma$. Let $S:=S_\sigma$, $F:=S A_\sigma-B_X$ and $\varepsilon:=\eta_f$ as in Definition~\ref{def:tracking_start}. Let $r$ count the initial rank of $S$ and all insertions for this sign up to the first budget crossing.
Follow the two segments of the path $X':=X+s\mathcal C+s'\mathcal J$ in Definition~\ref{def:pole_path}. Each factor correction has the decrease in Lemma~\ref{lem:pole_updates}.
The certificates of Lemma~\ref{lem:correction_test} give $\|F\|_{\op}\le\varepsilon$ at completed inputs.
We track $\|F\|_\F^2$ and $\tr[V_d T_F]$.
We have $\|V_d\|_{\op}\le d$ and $V_d^2\preceq X^2$.

On the $\mathcal J$ segment the derivative of $S$ is
$D_U S+S D_U$ with $D_U:=(I+sU)^{-1}U/2$.
The derivative of $B_X$ has Frobenius norm $O(\|\mathcal J\|_\F)$.
In pairing the derivative of $F$ against $F$, use $\|F\|_\F$
for the term from $B_X$. For the terms $S\mathcal J$,
$D_U S A_\sigma$ and $S D_U A_\sigma$, use
$C\|F\|_{\op}\|S\|_\F(\|\mathcal J\|_\F+\|U\|_\F)$ by
Frobenius Cauchy--Schwarz across $\mathcal J$ or $D_U$.
The bounds gain a factor $d$ for pairings against $F V_d$
and $V_d F$. By Lemma~\ref{lem:factor_growth} and
Definition~\ref{def:spectral_prefix}, the total absolute cost on these
segments for the first potential is $O(D^2+\varepsilon D\sqrt r)$.
For the second it is $O((d+\varepsilon)(D^2+\varepsilon D\sqrt r))$,
including the derivative of $V_d$, since
$\|V_d'\|_\F\le C\|\mathcal J\|_\F$ and
$\|T_F\|_\F\le C\varepsilon(D+\varepsilon\sqrt r)$.
The derivative bound follows from the scalar derivative and the
divided differences in Lemma~\ref{lem:pole_input_trace}.

On the $\mathcal C$ segment define
$H_X:=(I+\omega X)^{-1}$ and $L_X:=X H_X^2$. Then
\[
 F'=-\sigma S\mathcal C-H_X\mathcal C L_X-L_X\mathcal C H_X ,
\]
since $(X H_X)'=H_X\mathcal C H_X$ and $B_X=(XH_X)^2$.
We use
\[
 \begin{aligned}
 \|S\mathcal C^{1/2}\|_\F&\le C(N_s+z_s),\qquad
 \|L_X\mathcal C^{1/2}\|_\F\le C N_s,\\
 \|F H_X\mathcal C^{1/2}\|_\F+
 \|F^\top H_X\mathcal C^{1/2}\|_\F&\le C(z_s+\varepsilon N_s).
 \end{aligned}
\]
The first estimate uses the expansion of $S$ above and
$X^2 r_\sigma^2\preceq C(X^2+B_m)$, the second uses
$L_X^2\preceq C X^2$ and the third uses
$H_X=I-\omega X H_X$.
Split $\mathcal C$ into two square roots in each trace.
For $S\mathcal C$ the pairing uses
$\|S\mathcal C^{1/2}\|_\F\|F\mathcal C^{1/2}\|_\F$.
For the other terms it uses $\|L_X\mathcal C^{1/2}\|_\F$
times one of the last two norms displayed. Hence
\[
 |(\|F\|_\F^2)'|\le C(N_s^2+z_s^2),\qquad
 |\tr[V_d T_F']|\le C(d+\varepsilon)(N_s^2+z_s^2).
\]
An outside $V_d$ costs its norm.
For $V_d$ beside $H_X$ or $\mathcal C^{1/2}$, use
$\|F V_d H_X\mathcal C^{1/2}\|_\F\le C\varepsilon N_s$
and the same bound with $F^\top$ or with $H_X$ omitted.
This uses commutation with $H_X$ and $V_d^2\preceq X^2$.

By Lemma~\ref{lem:pole_updates}, each factor correction decreases the
first potential by at least $c\varepsilon^2$. Since the change in $F$ has rank one, the change of $T_F$
has bounded rank and norm $O(\varepsilon^2)$.
The absolute change of the second potential is thus
$O(d\varepsilon^2)$ per correction.
Telescoping the first potential gives
\begin{equation}
\label{eq:pole_factor_drops}
 c\varepsilon^2 r\le C(D^2+\varepsilon D\sqrt r+Z)
\end{equation}
by Lemma~\ref{lem:pole_comparison} and the initial
rank and norm estimates. To use the second, differentiate
on the $\mathcal C$ segment. We get
\[
 V_d'=K_d\mathcal C K_d-V_d\mathcal C V_d/d^2,\qquad
 \tr[V_d' T_F]\ge z_s^2/2-C\varepsilon^2 N_s^2/d^2 .
\]
The identity follows by differentiating $K_d$ and using
$I-X^2 K_d/d^2=K_d$. For the inequality compare
$T_F^{1/2}K_d\mathcal C^{1/2}$ with
$T_F^{1/2}\mathcal C^{1/2}$ in squared Frobenius norm,
using $(I-K_d)^2+V_d^2/d^2\preceq C X^2/d^2$ and
$\|T_F\|_{\op}\le C\varepsilon^2$.
At each endpoint $|\tr[V_d T_F]|\le C d(D^2+\varepsilon^2 r)$.
Integration and summation now give
\[
 Z\le C(d+\varepsilon)(D^2+\varepsilon^2 r+Z)
                  +C\varepsilon^2 D^2/d^2 .
\]
First absorb $\varepsilon D\sqrt r$ in
Eq.~\eqref{eq:pole_factor_drops} by the square inequality.
Substitute the bound on $\varepsilon^2 r$ here and take
$d:=\varepsilon^{2/3}$. For sufficiently small $\varepsilon$
we get
\begin{equation}
\label{eq:pole_factor_count}
 r\le C D^2/\varepsilon^2,\qquad Z\le C\varepsilon^{2/3}D^2 .
\end{equation}
By Eq.~\eqref{eq:pole_factor_count}, the Frobenius bound on $F$ holds after each
correction and before asking for the next one, by
Lemma~\ref{lem:factor_growth}. Choosing $C_F$ larger than
this bound divided by $D$ excludes the stopping event.

We also have $\sum z_0^2\le C\varepsilon^{2/3}D^2$.
Indeed on each $\mathcal C$ segment
\[
 \|F'\mathcal C^{1/2}\|_\F+\|\mathcal C^{1/2} F'\|_\F
 \le C\|\mathcal C\|_{\op}(N_s+z_s).
\]
For example $\|\mathcal C^{1/2}S\mathcal C\|_\F
\le\|\mathcal C\|_{\op}\|S\mathcal C^{1/2}\|_\F$.
For the other terms use $\|L_X\mathcal C^{1/2}\|_\F$
and the operator bound on $H_X$.
Comparing $F(0)$ with $F(s)$ by integration of the derivative,
squaring and averaging $s$, gives
$z_0^2\le2\int_0^1 z_s^2\d s+C a^2\int_0^1(N_s^2+z_s^2)\d s$.
Use the two integrated estimates and take $a^2\le\varepsilon^{2/3}$.
\end{proof}

We derive the bounds on the squared factors, the row prices and the clock.

\begin{lemma}[Squared factors]
\label{lem:pole_factor_errors}
The factors $S_\sigma$ in Definition~\ref{def:tracking_start} satisfy the bounds of Definitions~\ref{def:price_accuracy} and~\ref{def:price_sums} on $T_\sigma-Y_\sigma^2$, $L_c$, $\nu_i^c$ and the clock.
\end{lemma}
\begin{proof}
Start with the rank bound on $S_\sigma$ and the norm bounds on $F_\sigma$ in Definition~\ref{def:tracking_start}. Apply the corrections of Lemma~\ref{lem:realize_poles} through the first budget crossing.
Set $z_0^2:=\tr[\mathcal C(F^\top F+FF^\top)]$ and $N_0^2:=\tr[\mathcal C(X^2+B_m)]$ at each step input. Their sums are bounded by Lemmas~\ref{lem:pole_factor_budget} and~\ref{lem:pole_comparison}, respectively.
Write $E_S:=S-Y_\sigma=F+\sigma F X r_\sigma$. We have
\[
 \sum\|E_S\mathcal C^{1/2}\|_\F^2
 \le C\sum(z_0^2+\varepsilon^2 N_0^2)
 \le C\varepsilon^{2/3}D^2 .
\]
The first step uses $X^2 r_\sigma^2\preceq C(X^2+B_m)$
and the second uses Lemma~\ref{lem:pole_factor_budget} and Definition~\ref{def:spectral_prefix}.
Since $\sum\|Y_\sigma\mathcal C^{1/2}\|_\F^2\le C D^2$,
the absolute row estimate for $T_\sigma-Y_\sigma^2$ follows
by applying Cauchy--Schwarz over all steps and rows to
$\sqrt{X_i} E_S v_i$ and $\sqrt{X_i}(S+Y_\sigma)v_i$.
The bound for $\sum L_c/D$ follows by $Z_c\preceq2\sum T_\sigma$
and $B_m\preceq C_\omega D |P|$. In fact the same row estimate
bounds the sum of the positive parts of
$L_c/D-C_\omega\tr[C_X|P|]$ by $C\varepsilon^{1/3}D$,
since it bounds the absolute errors at each step before summation.

Pointwise, define $H_\sigma:=X r_\sigma$.
Then $\|H_\sigma^2\|_\F+\|Y_\sigma^2\|_\F\le C D(1+p)$
by Lemma~\ref{lem:pole_comparison}.
In $T_\sigma-Y_\sigma^2=Y_\sigma E_S+E_S^\top Y_\sigma+E_S^\top E_S$,
terms with just one $H_\sigma$ or $Y_\sigma$ cost at most
$C\varepsilon D\sqrt{1+p}$ by Lemma~\ref{lem:factor_growth}.
The term $F^\top F$ costs $C\varepsilon D$.
The remaining terms cost $C\varepsilon D(1+p)$ by
$\|A B\|_\F^2\le\|A^\top A\|_\F\|B B^\top\|_\F$,
which is Frobenius Cauchy--Schwarz.
This proves the pointwise estimate also during interpolation.
Now $D p\le\|W\|_\F+\sum_\sigma\|Y_\sigma^2\|_\F$ and
$\|W\|_\F\le C D$. Thus $1+\sum_\sigma\|T_\sigma\|_\F/D$
is comparable to $1+p$ by taking $\varepsilon$ small.
The upper bound on $\nu_i^c$ follows by the row norm bound.
\end{proof}

We bound the nuclear variation of each velocity error and the number of velocity corrections.

\begin{lemma}[Velocity variation]
\label{lem:pole_velocity_errors}
For the velocity updates of Definition~\ref{def:tracking_start}, $R_v$ has nuclear variation $O(D^2)$ and Frobenius norm $O(\sqrt{\eta_z}D)$. There are $O(D^2/\eta_z)$ velocity corrections.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:pole_factor_errors} and~\ref{lem:velocity_update} for the square errors and correction decreases.
Initially $R_v=0$ for both lists, since at compression both are reset to
the new $T$ and at $G=M$ all three matrices start at zero.
At each correction of $S_\sigma$ add the change in $T$ to both
$Z_v$ in the current frame as in Lemma~\ref{lem:pole_updates}.
This preserves both errors $R_v$ and costs at most two columns
per list.

Between queries let $L_U:=(I+U)^{1/2}$ and
$J_S:=\sum_\sigma\sigma S_\sigma^\top U S_\sigma$.
Replacing each $S_\sigma$ by $L_U S_\sigma L_U$ gives
$T^+=L_U(T+J_S)L_U$ since $L_U^2=I+U$.
The inverse list becomes $Z_{\rm i}^+=L_U Z_{\rm i} L_U$,
whereas the primal list becomes $Z_{\rm p}^+=L_U^{-1} Z_{\rm p} L_U^{-1}$.

Before the next corrections, the errors $R_v^+=T^+-Z_v^+$ of
Definition~\ref{def:price_accuracy} satisfy
\[
 \begin{aligned}
 R_{\rm i}^+&=L_U R_{\rm i} L_U+L_U J_S L_U,\\
 R_{\rm p}^+&=L_U^{-1}R_{\rm p} L_U^{-1}
   +L_U^{-1}((I+U)T(I+U)-T)L_U^{-1}+L_U J_S L_U,
 \end{aligned}
\]
where the first equation follows by factoring $L_U$ out of
$T^+-Z_{\rm i}^+$ on both sides. The second follows by writing $L_U T L_U=L_U^{-1}(I+U)T(I+U)L_U^{-1}$.

For the nuclear norm, denoted by $\|\cdot\|_*$, we have
\[
 \begin{aligned}
 \|J_S\|_*&\le\|U\|_\F\sum_\sigma\|T_\sigma\|_\F ,\\
 \|R_v^+-R_v\|_*&\le C\|U\|_\F(D(1+p)+\|R_v\|_\F).
 \end{aligned}
\]
For the first bound pair with any orthogonal matrix $O$.
Each $\|S_\sigma O S_\sigma^\top\|_\F$ is at most
$\|T_\sigma\|_\F$ by the product inequality above, and the
maximal pairing gives the nuclear norm by singular value
decomposition. For the second expand the congruences using
$\|L_U^{\pm1}-I\|_\F\le C\|U\|_\F$ and
$\|A B\|_*\le\|A\|_\F\|B\|_\F$ by the same pairing.
In operator norm these changes are $O(a^2)$ since
$D(1+p)\sqrt{th}\le C D h$ and the old operator error
is at most $\eta_z$. Thus all velocity corrections start with error
at most $2\eta_z$, as required with $C_z:=2$.

Write $N$ for the total nuclear variation due to movement
and $m_R$ for the maximum Frobenius error on the prefix of a
list, including any unfinished query. Then
\[
 N\le C(D^2+D m_R),\qquad m_R^2\le 2\eta_z N.
\]
The first bound follows by summing the nuclear norm estimate with
$\sum(1+p)\|U\|_\F\le CD$ from Definition~\ref{def:spectral_prefix}. The second
uses $R_v=0$ initially and the nuclear decrease at every
correction in Lemma~\ref{lem:velocity_update}.
Thus $N\le C D^2$, $m_R\le C\sqrt{\eta_z}D$ and the correction
count is $O(D^2/\eta_z)$ by the decrease $c\eta_z$ per correction.
Each correction has rank at most two and operator norm
$O(\eta_z)$, so the total nuclear variation including corrections
is $O(D^2)$. This argument on every prefix verifies all norm
and count requirements for the next call.
Combining the two factor estimates with
$P_*=(W+T-R_{\rm p})/D$ proves the Frobenius bound on $P_*-P$ in Definition~\ref{def:price_accuracy}.
\end{proof}

We verify the accumulated error bounds for the row prices.

\begin{lemma}[Accumulated prices]
\label{lem:price_absolute}
For the corrections up to the first budget crossing in Definition~\ref{def:tracking_start}, the accumulated price errors satisfy the bounds of Definition~\ref{def:price_sums}.
\end{lemma}
\begin{proof}
Use the variation bound of Lemma~\ref{lem:pole_velocity_errors} and the square estimates of Lemma~\ref{lem:pole_factor_errors}.
Here is a bound on the total contribution of the discrepancies
to the row prices. Let $C_j\succeq0$ and
$L':=\|\sum C_j\|_\F$. For $H_j\succeq0$ with
$\|H_j\|_{\op}\le b$, append an initial zero and define
$B':=\sum|H_j-H_{j-1}|$. Then $H_j\preceq B'$.
Let $\Pi'$ denote the spectral projection of $B'$ above $b$
and $\Pi'':=I-\Pi'$. We have
\[
 H_j\preceq2(\Pi'H_j\Pi'+\Pi''H_j\Pi'')
          \preceq2(b\Pi'+\Pi''B'\Pi''),\qquad
 \sum\tr[C_j H_j]\le 2L'\sqrt{b\tr[B']}.
\]
Here the first step bounds the squared norm of a sum by twice
the sum of squares, the second uses the two upper bounds, and
the final estimate uses Cauchy--Schwarz on the common upper
bound, whose squared Frobenius norm is at most $4 b\tr[B']$.

Apply this with $C_j=C_X$ in the consecutive frames and
$H_j=R_v^2(R_v^2+s^2 I)^{-1}$ at input $j$ for $s>0$.
We have $L'\le C D$ by telescoping the movement and
$b:=\min\{1,\eta_z^2/s^2\}$. The total nuclear variation of
$H_j$ is at most $C D^2\min\{1/s,\eta_z/s^2\}$.
Indeed for symmetric $Y$ the function equals
\[
 I-\frac{s}{2\mathrm i}((Y-\mathrm i s I)^{-1}-
                                   (Y+\mathrm i s I)^{-1}),
\]
so the resolvent difference identity bounds its nuclear
Lipschitz constant by $1/s$. Alternatively subtract
$s^2(Y^2+s^2 I)^{-1}$ from $I$ and use the same identity
with $\|Y^2-\widetilde Y^2\|_*\le2\eta_z\|Y-\widetilde Y\|_*$
on the input range. Integrate in $s$ using
$|Y|=(2/\pi)\int_0^\infty Y^2(Y^2+s^2 I)^{-1}\d s$ on eigenvalues.
The resulting bound is
\[
 \sum\tr[C_X|R_v|]
 \le C D^2(\int_0^{\eta_z}s^{-1/2}\d s+
        \int_{\eta_z}^\infty\eta_z^{3/2}s^{-2}\d s)
 \le C\sqrt{\eta_z}D^2,
\]
where the first step follows by applying the trace bound with
$b=\min\{1,\eta_z^2/s^2\}$ and splitting the integral at $s=\eta_z$.
The second step follows by evaluating the two integrals, which equal
$2\sqrt{\eta_z}$ and $\sqrt{\eta_z}$, respectively.

The square bound follows from $R_v^2\preceq\eta_z |R_v|$.
For a symmetric matrix $Y$,
$\sum_i X_i |v_i^\top Y v_i|\le\tr[C_X|Y|]$.
Use this for $R_{\rm p}$ together with the absolute row
estimates for the two squares to get the price estimate for
$P_*-P$. Finally $E_*=W+R_{\rm i}-R_{\rm p}$.
Use $|W|\preceq D|P|$ and $\sum\tr[C_X|P|]\le C D$ by the
prefix definition and Lemma~\ref{lem:pole_input_trace} for the linear
estimate. For the square apply the matrix square inequality to $W+R_{\rm i}-R_{\rm p}$.
Since $W=\omega X$, the remaining term is bounded by $\sum\tr[C_X X^2]\le CD^2$ from
Definition~\ref{def:spectral_prefix}.
\end{proof}

We bound the time to maintain $Z_c$, its row coefficients and the clock.

\begin{lemma}[Maintaining the clock]
\label{lem:price_clock}
On a prefix with corrections as in Definition~\ref{def:tracking_start}, $Z_c$, its row coefficients and $b_j$ satisfying Definition~\ref{def:price_accuracy} can be maintained in $O(R)$ time per segment.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:pole_factor_budget} and~\ref{lem:pole_velocity_errors}, each period adds $O(R)$ columns.
Write $S_{\sigma,o}:=G^{-1/2}S_\sigma G^{-1/2}$.
Keep the span of all left columns inserted in either $S_{\sigma,o}$
in the period. On this span use a positive form $G_0$ satisfying
$G/2\preceq G_0\preceq2G$. Define
\[
 Z_{c,o}:=\sum_\sigma S_{\sigma,o}^\top G_0 S_{\sigma,o},\qquad
 Z_c:=G^{1/2} Z_{c,o} G^{1/2}.
\]
This gives the two promised inequalities. Use
Lemmas~\ref{lem:frame_row_changes}, \ref{lem:frame_work} and~\ref{lem:frame_sampling_error}
to compute the Gram of $G$ to relative error at most $R^{-B'}$
on the list columns, including both sides for $S_{\sigma,o}$,
where $B'$ is an arbitrarily large fixed constant.
Indeed the Frobenius error in the public frame is at most
$R^{-B'-1}$ and $\Gamma^\top G\Gamma\succeq c I$ there. Thus
the form comparison holds on all linear combinations of the
columns, including when the columns are dependent. The two Gram
matrices have the same kernel and a change of basis or restriction
preserves the relative tolerance. In coordinates orthonormal for this
estimated form compute the sum of fourth powers of the
singular values of each factor, namely $\tr[T_\sigma^2]$
in the exact form. The ratio for nonzero factors is
$1+O(R^{-B'})$ since replacing the Gram changes the factor
by congruence with both singular value bounds $1+O(R^{-B'})$.
Zero factors remain zero. Use these estimates for $b_j$.

Here and in the compression below we use short matrices of
order $O(R)$. Their exact Gram computations, orthonormalization
and solving take $\poly(R)$ work and $\log^{O(1)}(eR)$ depth.
For example independent columns are identified by increases
of the ranks of leading Gram matrices from the coefficients of
their characteristic polynomials. For a Gram matrix $A'$ of
order $k$ the coefficients of $\det(I-zA')$ through order $k$
come from exponentiating $-\sum_{i=1}^k\tr[(A')^i]z^i/i$
through that order, by the scalar logarithm identity on
eigenvalues. Compute all powers by parallel repeated squaring
with truncated products. On independent columns compute the
orthogonal projections onto preceding columns by the leading
Gram inverses, using minors, and normalize.

Initialize $G_0$ with the true restricted Gram. When appending
a column, use the estimated Gram to split it into its projection
on the old span and an orthogonal vector. For a nonzero new vector
extend $G_0$ by its estimated squared norm and zero cross terms
with the old span. This preserves the old form exactly.
At every query in coordinates orthonormal for the current
estimated Gram let $Y$ denote the matrix of $G_0$ minus $I$.
While a unit vector $z$ with $\|Y z\|\ge1/8$ is found, replace
$Y$ by $(I-zz^\top)Y(I-zz^\top)$ and update $G_0$ accordingly.
Use as candidates the normalized nonzero columns of $(Y^2)^s$
for $s:=\lceil C\log(2+r')\rceil$ in dimension $r'$.
When no candidate passes, $\|Y\|_{\op}\le1/4$.
Indeed some coordinate has overlap at least $1/\sqrt{r'}$
with a top singular direction. After the powers the part with
singular values below $3\|Y\|_{\op}/4$ has norm at most
$\sqrt{r'}(3/4)^{2s}$ times that top component.
Thus a normalized column achieves at least half the top singular
value. The requested comparison follows in the true Gram as well.
Every change has rank at most two and removes at least $1/64$
from $\|Y\|_\F^2$, as seen in coordinates starting with $z$.

Consider the Frobenius discrepancy in coordinates orthonormal
for the true restricted Gram. A change of $G$ increases it by
at most $C\|U\|_\F$. Indeed in the old orthonormal coordinates
the new Gram is $I+U'$ for an isometric restriction $U'$ of $U$.
Congruence of the bounded matrix of $G_0$ by $(I+U')^{-1/2}$
changes it by $O(\|U'\|_\F)$ in Frobenius norm.
Switching to the estimated Gram or back changes the discrepancy
by at most $C\sqrt{r'} R^{-B'}$ by the same estimate.
Extension adds a zero to the discrepancy in estimated coordinates.
The operator bounds stay constant since each movement costs
$O(\sqrt{th})$ in operator norm, extensions and projections in
the estimated coordinates do not increase that norm and each
finished query restores the strict comparison just shown.
Through a first excess of a sufficiently large multiple of
$D^2$ updates the Gram approximation costs sum to $o(1)$.
The other increases sum to $O(D)$ by Definition~\ref{def:spectral_prefix}.
The discrepancy is thus $O(D)$ and total increases of its
square are $O(D^2)$. Telescoping excludes the excess.

Keep the exact diagonal of $A Z_{c,o} A^\top$ and divide by
$k_i^2$ on each row to get $\nu_i^c$. Each change of $G_0$
on the old span or rank one edit of $S_{\sigma,o}$ changes
$Z_{c,o}$ by bounded rank, by expanding the product.
The columns involved are combinations of right columns and
the new insertion, formed with short coefficients and
$O(n\poly(R))$ work. Thus updating the diagonal takes a
constant number of sparse products and scans per insertion.
Changes of $G$ alone do not change $Z_{c,o}$.
This computation uses the actual stored form for all prices.
The estimate of the Gram only selects and updates that form.
\end{proof}

We combine the accuracy and cost bounds for tracking the factors and row prices.

\begin{lemma}[Tracking]
\label{lem:pole_tracking}
On the events of Definition~\ref{def:tracking_start} the bounds of Definitions~\ref{def:price_accuracy}--\ref{def:price_sums} cost $O(R)$ per segment with $O(R)$ insertions per period, including final and unfinished queries.
\end{lemma}
\begin{proof}
Consider a prefix satisfying the input and movement bounds of Definition~\ref{def:spectral_prefix}.
Let $\Gamma:=T_j M_0^{-1/2}$ be the public frame in cell $j$ from Lemma~\ref{lem:public_frame}.
Lemmas~\ref{lem:factor_growth} and~\ref{lem:pole_factor_budget}--\ref{lem:pole_velocity_errors} give the rank and pointwise bounds on each prefix. Lemmas~\ref{lem:price_absolute} and~\ref{lem:price_clock} supply the accumulated estimates and the clock. At $G=M$ zero factors give $F_\sigma=0$ and zero velocity lists give $R_v=0$. Each correction inserts a bounded number of columns by Lemmas~\ref{lem:pole_updates} and~\ref{lem:velocity_update}. These bounds cover an unfinished query and a final query without movement. Lemma~\ref{lem:realize_poles} gives the time per segment. It remains to verify the initial bounds after compression.
After establishing the endpoint energy bound, complete the update
and then the query at that endpoint. The preceding ranks and norm estimates
apply with no extra movement. Obtain the true $G$ Gram on
the list columns using $O(R)$ products and work in the short
orthonormal coordinates. Write $x_i$ for the eigenvalues of $X$
in decreasing absolute value and $s_i(S)$ for the singular values
of a factor. Then
\[
 s_i(S)\le (C x_i^2+\varepsilon)/(1-|x_i|),\qquad
 \sum_i\log_+(s_i(S)/(4\varepsilon))\le C D^2/\varepsilon .
\]
Here $\log_+(z):=\max\{0,\log z\}$ for positive $z$ and zero at
zero. The first estimate follows by restricting the domain of
$(B_X+F)r_\sigma$ away from the first $i-1$ eigenvectors.
For $|x_i|\le1/2$ the positive logarithm costs $C x_i^2/\varepsilon$.
The remaining $O(D^2)$ values cost at most
$C+\log(1/\varepsilon)+\log(1/(1-|x_i|))$ each.
Their last terms sum to $O(D^2)$ since
$\log(1/(1-|x|))\le C(1+D\psi(\omega x))$
by integrating the double pole of $f$ for $|x|\ge1/2$.

Grow an orthogonal projection $\Pi_0$ starting at zero.
For $S_0:=(I-\Pi_0)S$ use the normalized column test of
Lemma~\ref{lem:price_clock} on $(S_0^\top S_0)^s$ with $s:=\lceil C\log(2+r')\rceil$ in dimension $r'$, taking a unit $v$ with
$\|S_0 v\|\ge8\varepsilon$ and adjoining
$S_0 v/\|S_0 v\|$ to the projection. On stopping
$\|S_0\|_{\op}\le16\varepsilon$.
Each new $v$ belongs to the image of $S^\top(I-\Pi_0)$ and
is orthogonal to the preceding vectors since their images
under $S$ lie in $\Pi_0$. After $j$ additions the volume of
their images is at least $(8\varepsilon)^j$ by orthogonalization,
and at most $\prod_{i=1}^j s_i(S)$ by restricting $S^\top S$
to their span. Therefore $j\log 2\le C D^2/\varepsilon$ by
the logarithm bound. Store $S_{\rm new}:=\Pi_0 S$ with these
left columns and their right factors. The new error satisfies
\[
 F_{\rm new}=F-S_0 A_\sigma=\Pi_0 F-(I-\Pi_0)B_X,\qquad
 \|F_{\rm new}\|_{\op}\le33\varepsilon,\qquad
 \|F_{\rm new}\|_\F^2\le j\varepsilon^2+\|B_X\|_\F^2\le C D^2,
\]
where the first step in the equation for $F_{\rm new}$ follows from
$S_{\rm new}=S-S_0$ and the second from $SA_\sigma=F+B_X$.
The operator bound follows from $\|S_0\|_{\op}\le16\varepsilon$
and $\|A_\sigma\|_{\op}\le2$.
In the Frobenius bound, the first step follows from orthogonality of the
two projected terms and $\|\Pi_0 F\|_\F^2\le j\|F\|_{\op}^2$.
The second step follows from $j=O(D^2/\varepsilon)$ and
$\|B_X\|_\F\le C\|X\|_\F=O(D)$ by Lemma~\ref{lem:spectral_bounds}.

Reset the two velocity lists to the
new $T$ in their respective representations and initialize
$G_0$ on the new list. This provides all starting conditions.

There are $O(R)$ short iterations and each has polylogarithmic
depth in $R$. The final columns cost $O(n\poly(R))$ work
and one sparse image per column. These and the short operations
take $O(R)$ time since $m\ge n R^{C_m}$ with $C_m$ sufficiently
large and $\mathcal T_d=\Omega(R)$. At a segment restart within
a period keep the lists and their forms. The rank estimates
apply on the continued path, and reestablishing the frame
products and Gram data at a new segment takes $O(R)$ time by
Lemma~\ref{lem:frame_work}. This completes the count.
\end{proof}

\section{Data structure for maintaining a weighted right inverse}
\label{sec:weighted_right_inverse}

\subsection{Main result}
\label{subsec:weighted_right_inverse_main_result}

\begin{theorem}[\textnormal{\textsc{MaintainProjection}}]
\label{thm:maintain_projection}
Let $A\in\R^{m\times n}$ have full column rank and nonzero rows $a_i^\top$ for $i\in[m]$.
Let $R:=C_\lambda\ell$, $D:=\sqrt R$ and $h:=a^2/D$ as in Definition~\ref{def:delayed_parameters}.
Assume $m\ge m_0$, $n\ge C_nR$, $m\ge nR^{C_m}$ and $\mathcal T_d=\Omega(R)$.
As in Definition~\ref{def:permitted_systems}, $O(s)$ time means $O(s\mathcal T_w)$ work
and $O(s\mathcal T_d)$ parallel depth.
For weights and scales $w,k\in\R_{>0}^m$, let $A_k:=\diag(1/k)A$,
$M:=A_k^\top\diag(w)A_k$ and $U_e:=A_kM^{-1/2}$, with rows $(u_i')^\top$.
Let $l:=\xi/L$, $\Pi:=U_e U_e^\top\diag(w)$ and $\|z\|_w^2:=\sum_i w_i z_i^2$ as in
Definition~\ref{def:residual_energy}. Let $S_B$ be the residual function of Definition~\ref{def:residual_function}.
For the residual $r^e\in[-l,l]^m$ let
\[
 s_i:=S_B(r_i^e),\qquad H_i:=1+D|s_i|,\qquad J_i:=H_i^{1/8},\qquad
 N_i:=\min\{H_i^{9/8},D(1+|s_i|)^{9/8}\}.
\]
Fix a sufficiently small $\eta>0$ and $B'\ge2$. Let $C_{\rm cut}>0$ be the
sufficiently large fixed threshold of Definition~\ref{def:right_inverse_bounds}.
For the current coefficients
$0<\mathsf m_i\le w_i$, $\rho_i\ge N_i$ and $d_i:=(\rho_i-C_{\rm cut})_+$, let
\[
 M_\rho:=A_k^\top\diag(\mathsf m/\rho)A_k,\quad
 M_{\mathsf m}:=A_k^\top\diag(\mathsf m)A_k,\quad
 \mathsf A:=I+\sum_i\mathsf m_i d_i u_i'(u_i')^\top .
\]
The data structure \textnormal{\textsc{MaintainProjection}} (Algorithms~\ref{alg:maintain_projection}
and~\ref{alg:projection_update}) maintains the right inverse $\mathsf V\in\R^{m\times n}$ of
$U_e^\top\diag(w)$ given by Eq.~\eqref{eq:split_projection} and the matrix $\mathsf A\succeq I$.
On successive inputs satisfying the energy and movement bounds of Definition~\ref{def:projection_inputs},
it supports the following procedures.
\begin{itemize}
\item[(a)] $\textnormal{\textsc{Initialize}}(w,k\in\R_{>0}^m,r^e\in[-l,l]^m)$.
It takes the weights $w$, row scales $k$ and residual $r^e$ as input.
It starts a block with $\mu:=w$, $k_0:=k$ and $M_0:=M$.
If a probe fails, it returns \textnormal{\textsc{Fail}}. Otherwise it stores the final
iterate $x$ of the loop in Algorithm~\ref{alg:maintain_projection} as the initial block
weights $Z':=x\in\R_{>0}^m$ and schedules the refreshes.
The running time is $O(\log(eD))$.
\item[(b)] $\textnormal{\textsc{Update}}(w,k\in\R_{>0}^m,r^e\in[-l,l]^m)$.
It takes the current weights, row scales and residual as input. It starts a new block when needed,
refreshes the scheduled levels and checks the coefficients. On failure it returns \textnormal{\textsc{Fail}}.
On success it stores the coefficients of $\mathsf V$ and $\mathsf A$ with
\[
 U_e^\top\diag(w)\mathsf V=I,\qquad
 \sum_i w_i N_i(\mathsf V f)_i^2\le C f^\top\mathsf A f \qquad (f\in\R^n).
\]
The total running time for all updates and block initializations is $O(R)$ over the committed
steps of a period plus $O(\log(eD))$ per new segment.
\item[(c)] $\textnormal{\textsc{Apply}}(f\in\R^n)$.
It takes $f$ as input in the representation $f_o:=M^{1/2}f$. It computes $z:=\mathsf V f$
and clips each $z_i$ to $[-\eta/J_i,\eta/J_i]$ to obtain $z_i'$.
If $\|z-z'\|_w>R^{-B'}$, it returns \textnormal{\textsc{Fail}}. Otherwise it returns
$z'+\Pi(z-z')\in\R^m$, whose image under $U_e^\top\diag(w)$ is $f$.
The running time is $O(1)$, including the clipping test. Applying $\mathsf V^\top$ also takes $O(1)$ time.
\item[(d)] $\textnormal{\textsc{Query}}(s\in\R^m)$.
It takes a vector $s$ of row values as input. Let $Y_d:=\mathsf V^\top\diag(w)s$ and
$k':=\lceil C'D^2\rceil=O(R)$ for a sufficiently large constant $C'$. It returns the pair
$(Y_{d,o},M U_H)\in\R^n\times\R^{n\times k'}$, where $Y_{d,o}:=M^{1/2}Y_d$
and $M U_H$ is the sampled matrix in Algorithm~\ref{alg:projection_update}.
If $\sum_i\mathsf m_i d_i=0$, the second output is the zero matrix.
For the step input $s_i=S_B(r_i^e)$ with the public frame $\Gamma\in\R^{n\times n}$ of
Theorem~\ref{thm:maintain_frame}, the sample satisfies the bounds of
Lemma~\ref{lem:sampled_correction} except with probability $m^{-A_*}$ for any fixed $A_*>0$.
The running time is $O(1)$, including the sample.
\end{itemize}
For any fixed $A'>0$ and sufficiently small $c_\eta>0$, with probability at least $1-R^{-A'}$
per block, construction succeeds and the clipping test passes simultaneously for all
$f$ with $f^\top\mathsf A f\le c_\eta$ through the valid prefix.
\end{theorem}
\begin{proof}

\textbf{Proof of Part (a).}
At the start of each block, Lemmas~\ref{lem:projection_initialize}
and~\ref{lem:projection_initialize_time} give $\mu=w$ and the
initial levels in $O(\log(eD))$ time. The initial estimates use
the probes of Lemma~\ref{lem:projection_probe}.

\textbf{Proof of Part (b).}
The scheduled refreshes use the same probe procedure with fresh draws.
On passage of the direct checks Lemma~\ref{lem:projection_update}
gives $\mathsf A\succeq I$, the right inverse identity and the
energy bound for every $f\in\R^n$.

\textbf{Proof of Part (c).}
By Lemmas~\ref{lem:projection_apply} and~\ref{lem:projection_apply_time}, computing $z:=\mathsf V f$,
testing the clipped vector and correcting it on passage take
$O(1)$ time. The returned vector $z'+\Pi(z-z')$ has image $f$.
For any $y\in\R^m$ use the transpose calculation of
Lemma~\ref{lem:projection_query} with $s:=y/w$ and the current
coefficients held fixed. Since $w>0$, this gives
$\mathsf V^\top\diag(w)(y/w)=\mathsf V^\top y$ in $O(1)$ time by
Lemma~\ref{lem:projection_query_time}.

\textbf{Proof of Part (d).}
For the step vector $s$, Lemmas~\ref{lem:projection_query} and~\ref{lem:projection_query_time} give
$Y_d$ and the sample $M U_H$ of width $O(R)$ in $O(1)$ time,
with the stated sampling guarantee.

On the block event of Lemma~\ref{lem:projection_update} the
construction succeeds through the valid prefix. On this same event
Lemma~\ref{lem:projection_success} gives passage of the clipping test
simultaneously for every $f$ with $f^\top\mathsf A f\le c_\eta$.
Thus the failure probability for construction and clipping is at
most $R^{-A'}$ per block.

By Lemma~\ref{lem:projection_update_time}, all block initializations and
refreshes take $O(R)$ time per period and $O(\log(eD))$ time per
new segment. There are $O(R)$ committed steps per period by the same
lemma. A constant number of applications, tests and queries per step
therefore fits this bound.
\end{proof}

Algorithm~\ref{alg:maintain_projection} initializes the weights for a block of at most
$T:=\lceil\log(eD)\rceil$ committed steps. Let $S_0$ agree with $S_B$ until $S_B=D^{-1/4}$
on the positive half-line, continue it by its tangent there and extend it by oddness. Let
$u_s:=(1+\|s\|_w^2)^{1/2}$ and $v_s:=(1+\|S_0(r^e)\|_w^2)^{1/2}$ as in
Definitions~\ref{def:projection_bounds} and~\ref{def:projection_blocks}.
Fix $H_{\rm cut}\ge16$. Choose $\beta_0$ and then $\alpha_0$ sufficiently large that
$\beta_0(4L^2H'+1)^{3/5}\le\alpha_0$ for $H':=H_{\rm cut}\alpha_0$.
Each probe uses $\|q\|_{4/3,\mu}^{4/3}:=\sum_i\mu_i|q_i|^{4/3}$. A failed probe stops the caller with \textsc{Fail}.

Algorithm~\ref{alg:projection_update} refreshes level $j$ every $l_j'$ steps.
Let $\tau_j^\circ:=\tau_0^\circ(B_* /(j+B_*))^5$, $p_j:=\tau_j^\circ/\tau_{j-1}^\circ$ and
$\lambda_j':=\lambda_* /(j+B_*)^2$ for $j\ge1$. Let $J^\circ$ be the least positive $j$ with
$e^{\tau_j^\circ T}\le3/2$ as in Definition~\ref{def:projection_levels}. For $1\le j<J^\circ$ let
\[
 \begin{gathered}
 l_j':=\max\{1,\lfloor\log(3/2)/\tau_j^\circ\rfloor\},\qquad
 b_j':=\max\{1,\epsilon_0\log(eD)/(j+B_*)^3\},\\
 k_j':=\lceil C'\log(eD)/b_j'\rceil,\qquad y_j:=c_*(\lambda_j'/8)^{1/p_j}
 \end{gathered}
\]
as in Lemma~\ref{lem:projection_level_update}. If $b_j$ is the last refresh time, let
$\bar X_{ij}(b):=\min\{e^{\tau_j^\circ(b-b_j)}X_{ij},D^6C_{\rm cap}^j+2\lambda_j'Z_i'\}$
and $q_{ji}(b):=(\bar X_{ij}(b)-2\lambda_j' Z_i')_+$. Row assignments apply to all $i\in[m]$.
On commitment, $m_v:=\sum_i w_i|v_i'|$ uses the pre-step weights and the clipping excess
$v':=r^\circ-y$ of Definition~\ref{def:residual_transport}.

\begin{algorithm}[!ht]
\caption{\textsc{MaintainProjection} block initialization and probes}\label{alg:maintain_projection}
\begin{algorithmic}[1]
\State \textbf{data structure} \textsc{MaintainProjection} \Comment{Theorem~\ref{thm:maintain_projection}}
\Statex
\State \textbf{members}
  \State \hspace{\algorithmicindent} $\mu,k_0\in\R_{>0}^m$, $M_0\in\mathbb S_{++}^n$, $b\in\{0,\ldots,T\}$ \Comment{Block data and step count}
  \State \hspace{\algorithmicindent} $B,Z',W'\in\R_{>0}^m$, $Q\in\R_{\ge0}^m$ \Comment{$Q=\sum_{1\le j<J^\circ}q_j^{\rm out}$}
  \State \hspace{\algorithmicindent} $X_{\cdot j},q_j^{\rm out}\in\R_{\ge0}^m$, $b_j\in\{0,\ldots,b\}$ \Comment{Levels $j\in\{1,\ldots,J^\circ-1\}$}
  \State \hspace{\algorithmicindent} $v_s(0),\min u_s,\max u_s\in[1,\infty)$, $m_v\in\R_{\ge0}$ \Comment{Block extrema and last clipping mass}
  \State \hspace{\algorithmicindent} $\mathsf m,\rho\in\R_{>0}^m$, $d\in\R_{\ge0}^m$ \Comment{Current coefficients}
\State \textbf{end members}
\Statex
\algrenewtext{Procedure}[2]{\textbf{private} \algorithmicprocedure\ \textproc{#1}(#2)}
\Procedure{Probe}{$q\in\R_{\ge0}^m,h\in\mathbb Z_{>0}$}\Comment{Lemmas~\ref{lem:projection_probe} and~\ref{lem:projection_probe_time}}
  \If{$\|q\|_{4/3,\mu}^{4/3}>D^{10}$}
    \State \Return \textsc{Fail}.
  \EndIf
  \State Draw $h$ independent standard Gaussian columns $g_a\in\R^m$.
  \State $y_a\gets\diag(1/k_0)A M_0^{-1}A^\top\diag(\sqrt{\mu q}/k_0)g_a\in\R^m$ for $a\in[h]$.
  \State \Return $h^{-1}\sum_{a=1}^h y_a\odot y_a\in\R_{\ge0}^m$.
\EndProcedure
\Statex
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\Procedure{Initialize}{$w,k\in\R_{>0}^m,r^e\in[-l,l]^m$}\Comment{Lemmas~\ref{lem:projection_initialize} and~\ref{lem:projection_initialize_time}}
  \State $b\gets0$, $\mu\gets w$, $k_0\gets k$, $M_0\gets A^\top\diag(w/k^2)A$, $m_v\gets0$.
  \State Compute $N_i,u_s,v_s$ at $r^e$. Set $v_s(0)\gets v_s$ and start both extrema at $u_s$.
  \State $B_i\gets\max\{(1+D|S_0(r_i^e)|)^{9/8},N_i\}$ for $i\in[m]$.
  \State $x\gets\alpha_0 B\in\R_{>0}^m$, $\vartheta\gets3/5$, $H'\gets H_{\rm cut}\alpha_0$.
  \State $s'\gets\min\{j\in\mathbb Z_{\ge0}:\vartheta^j\log D\le1\}$.
  \For{$j=1,\ldots,s'$}
    \State $a\gets\vartheta^{-(s'-j)/2}$.
    \State $e\gets$ \Call{Probe}{$(x-H')_+,\lceil C'\log(eD)/a\rceil$}. \Comment{Algorithm~\ref{alg:maintain_projection}}
    \State \textbf{if} $e=\textsc{Fail}$ \textbf{then} \Return \textsc{Fail}.
    \State Set $e_i\gets0$ where $e_i\le\exp(a)$. Set $x_i\gets\min\{D^6,\alpha_0B_i+\beta_0(4L^2H'+e_i)^\vartheta\}$.
  \EndFor
  \State $Z'\gets x\in\R_{>0}^m$, $W_i'\gets(Z_i')^{1/\vartheta}$ and $Q\gets0$.
  \State $X_{\cdot j}\gets\lambda_j'Z'$, $q_j^{\rm out}\gets0$, $b_j\gets0$ for $1\le j<J^\circ$.
  \State Schedule level $j$ at the positive multiples of $l_j'$ up to $T$.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\begin{algorithm}[!ht]
\caption{\textsc{MaintainProjection} refreshes, clipping and direction}\label{alg:projection_update}
\begin{algorithmic}[1]
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\State \textbf{data structure} \textsc{MaintainProjection} \Comment{Theorem~\ref{thm:maintain_projection}}
\Procedure{Update}{$w,k\in\R_{>0}^m,r^e\in[-l,l]^m$}\Comment{Lemmas~\ref{lem:projection_update} and~\ref{lem:projection_update_time}}
  \State $s_i\gets S_B(r_i^e)$. Compute $H_i,J_i,N_i,u_s,v_s$ and update the extrema if a block is open.
  \State Close a block from a previous period or segment, or one with $b=T$ or $m_v>D^{-1}$.
  \State Close any remaining block if $v_s<v_s(0)/2$ or $\max u_s/\min u_s>D^{1/200}$.
  \State \textbf{if} no block is open and \Call{Initialize}{$w,k,r^e$} fails \textbf{then} \Return \textsc{Fail}. \Comment{Algorithm~\ref{alg:maintain_projection}}
  \State $q_{0i}(b)\gets c_0'(N_i-2B_i)_+$, $q_0\gets q_0(b)\in\R_{\ge0}^m$.
  \For{each level $j$ scheduled at $b$ in increasing order}
    \State $e\gets$ \Call{Probe}{$q_{j-1}(b),k_j'$}. \Comment{Algorithm~\ref{alg:maintain_projection}}
    \State \textbf{if} $e=\textsc{Fail}$ \textbf{then} \Return \textsc{Fail}.
    \State $V_{ij}\gets Z_i'(e^{b_j'}e_i/(c_*W_i'))^{p_j}$ if $e_i>e^{-b_j'}y_j$, and $0$ otherwise.
    \State $X_{ij}\gets\min\{\bar X_{ij}(b),\lambda_j'Z_i'+V_{ij}\}$, $b_j\gets b$.
    \State $Q\gets Q-q_j^{\rm out}$, $q_{ji}^{\rm out}\gets\min\{D^6 C_{\rm cap}^j,(e^{\tau_j^\circ(l_j'-1)}X_{ij}-2\lambda_j'Z_i')_+\}$.
    \State $Q\gets Q+q_j^{\rm out}$.
  \EndFor
  \State $\mathcal R\gets Z'+q_0+Q$, $d_i^*\gets C_d(N_i+J_i\sqrt D u_s)$.
  \State $\mathsf m_i\gets\min\{\mu_i,w_i\}$ for $H_i\le2$ and $\mathsf m_i\gets w_i$ otherwise.
  \State $\rho_i\gets\min\{\mathcal R_i,d_i^*\}$. Set $\rho_i\gets d_i^*$ if $\mathsf m_i/\mu_i>D^{B_1}$.
  \State $d_i\gets(\rho_i-C_{\rm cut})_+$. Check $N_i\le\rho_i\le d_i^*$ and $\sum_i\mathsf m_i(d_i+d_i^{4/3})\le CD^2u_s^2$.
  \State \textbf{if} a check fails \textbf{then} \Return \textsc{Fail}.
  \State Store $\mathsf m,\rho,d$ for $\mathsf A,M_\rho,M_{\mathsf m}$. On commitment set $b\gets b+1$, $m_v\gets\sum_i w_i|v_i'|$.
\EndProcedure
\Procedure{Apply}{$f\in\R^n$}\Comment{Lemmas~\ref{lem:projection_apply} and~\ref{lem:projection_apply_time}}
  \State $r\gets M^{-1} f_o$, $y\gets M_\rho^{-1}M_{\mathsf m} r$. \Comment{$r,y\in\R^n$}
  \State $z_i\gets(\mathsf m_i/(w_i\rho_i))(A_k y)_i+(1-\mathsf m_i/w_i)(A_k r)_i$ for $i\in[m]$.
  \State $z_i'\gets\min\{\eta/J_i,\max\{-\eta/J_i,z_i\}\}$ for $i\in[m]$.
  \State \textbf{if} $\|z-z'\|_w>R^{-B'}$ \textbf{then} \Return \textsc{Fail}.
  \State \Return $z'+A_k M^{-1} A_k^\top\diag(w)(z-z')\in\R^m$.
\EndProcedure
\Procedure{Query}{$s\in\R^m$}\Comment{Lemmas~\ref{lem:projection_query} and~\ref{lem:projection_query_time}}
  \State $y\gets M_\rho^{-1}A_k^\top\diag(\mathsf m/\rho)s$, $Y_{d,o}\gets M_{\mathsf m}y+A_k^\top\diag(w-\mathsf m)s\in\R^n$.
  \State $u\gets(1+\|s\|_w^2+Y_{d,o}^\top M^{-1}Y_{d,o})^{1/2}$, $k'\gets\lceil C'D^2\rceil$.
  \State $d_i'\gets\mathsf m_i d_i/u^2$, $B_{\rm sum}\gets\sum_i d_i'$. \textbf{if} $B_{\rm sum}=0$ \textbf{then} \Return $(Y_{d,o},0_{n\times k'})$.
  \State Draw $p'\gets\lceil C''D^6\rceil$ indices independently with probabilities $d_i'/B_{\rm sum}$.
  \State Form $V_0\in\R^{n\times p'}$ with columns $\sqrt{B_{\rm sum}/p'}a_i/k_i$ for the sampled indices.
  \State Draw $Z\in\R^{p'\times k'}$ independently with entries of law $\mathcal N(0,1/k')$.
  \State $M U_H\gets u V_0 Z/\sqrt D\in\R^{n\times k'}$.
  \State \Return $(Y_{d,o},M U_H)$.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\subsection{Correctness and running time of the procedures}
\label{subsec:projection_procedures}

\begin{lemma}[Probe law]
\label{lem:projection_probe}
For $q\in\R^m_{\ge0}$ and integer $h\ge1$, \textnormal{\textsc{Probe}} fails if $\|q\|_{4/3,\mu}^{4/3}>D^{10}$. Otherwise row $i$ has conditional law $(\mathcal G q)_i\chi_h^2/h$ and error as in Lemma~\ref{lem:projection_probe_tail}.
\end{lemma}
\begin{proof}
Let $M_0$ be the Gram matrix at the start of the block. If the
initial test fails, the probe returns \textsc{Fail} and the
calculation stops. Otherwise condition on the input and the preceding
probes. The columns are fresh, so for each $i$ the $h$ entries
$y_{ai}$ are independent centered Gaussians of variance
\[
 x_i:=\sum_j\mu_j q_j\frac{(a_i^\top M_0^{-1}a_j)^2}{k_{0i}^2 k_{0j}^2}.
\]
This is $(\mathcal G q)_i$ in Definition~\ref{def:projection_kernel}.
The mean of the squares is zero if $x_i=0$ and has law
$x_i\chi_h^2/h$ otherwise. Lemma~\ref{lem:projection_probe_tail} with $k:=h$
bounds the conditional expected weight of failed rows by $Ce^{-chb}y^{-4/3}\|q\|_{4/3,\mu}^{4/3}$ for $b\ge1$ and $y>0$.
\end{proof}

\begin{lemma}[Running time of \textsc{Probe} in Algorithm~\ref{alg:maintain_projection}]
\label{lem:projection_probe_time}
For $q\in\R^m_{\ge0}$ and an integer $h\ge1$, \textnormal{\textsc{Probe}}
takes $O(h)$ time.
\end{lemma}
\begin{proof}
The initial test takes one scan. Each column uses two sparse products,
one solve in the block Gram matrix $M_0$ and a constant number of vector operations.
Accumulating the squares takes one row scan per column.
\end{proof}

\begin{lemma}[Setup]
\label{lem:projection_initialize}
For $w,k\in\R^m_{>0}$ and $r^e\in[-l,l]^m$, \textnormal{\textsc{Initialize}} sets $\mu:=w$ and fails if probing fails. On the event of Lemma~\ref{lem:projection_block_event} it stores $Z'$ as in Eq.~\eqref{eq:frozen_projection_weights} (middle bound on good rows).
\end{lemma}
\begin{proof}
At time zero the stored weights, denominators and Gram are $w,k,M$.
The probe at iteration $j$ uses $(x-H')_+$ and discards values at most
$\exp(\vartheta^{-(s'-j)/2})$. By Lemma~\ref{lem:projection_probe}
these are the estimates in the initial iteration of
Lemma~\ref{lem:projection_initial_weights}, which gives the bounds on $Z'$.
Each $X_{ij}$ starts at $\lambda_j'Z_i'$, so every initial excess and
its stored sum are zero.
\end{proof}

\begin{lemma}[Initialization cost]
\label{lem:projection_initialize_time}
For the block inputs $w,k,r^e$ of Lemma~\ref{lem:projection_initialize}, \textnormal{\textsc{Initialize}} takes
$O(\log(eD))$ time.
\end{lemma}
\begin{proof}
The total number of probe columns is at most
\[
 s'+C'\log(eD)\sum_{a=0}^{s'-1}\vartheta^{a/2}=O(\log(eD)).
\]
Lemma~\ref{lem:projection_probe_time} gives $O(1)$ time per column.
The row scans, the $J^\circ=O(\log^{1/5}(eD))$ levels and their
refresh lists fit the same bound.
\end{proof}

\begin{lemma}[Gram congruences]
\label{lem:projection_congruences}
For the current weights $w$ in Algorithm~\ref{alg:projection_update}, $U_e=A_kM^{-1/2}$, $K_m=M^{-1/2}M_\rho M^{-1/2}$ and $B_m'=M^{-1/2}M_{\mathsf m}M^{-1/2}$.
\end{lemma}
\begin{proof}
In the current
coordinates,
\[
 U_e=A_kM^{-1/2},\qquad K_m=M^{-1/2}M_\rho M^{-1/2},\qquad
 B_m'=M^{-1/2}M_{\mathsf m}M^{-1/2},
\]
where the first equation follows by scaling row $i$ by $1/k_i$
before multiplying by $M^{-1/2}$. The second and third follow by
substituting $U_e=A_kM^{-1/2}$ into the two weighted Gram matrices.
\end{proof}

\begin{lemma}[Projection update]
\label{lem:projection_update}
If \textnormal{\textsc{Update}} passes, $\mathsf A\succeq I$ and $U_e^\top\diag(w)\mathsf V=I$. For all $f\in\R^n$, $\sum_i w_iN_i(\mathsf V f)_i^2\le C f^\top\mathsf A f$. The event of Lemma~\ref{lem:projection_block_event} ensures passage on the valid prefix.
\end{lemma}
\begin{proof}
Close the block at every period or segment boundary. At a restart
use Lemma~\ref{lem:projection_initialize}. Only on commitment do we
advance $b$ and record $m_v:=\sum_i w_i|v_i'|$ with the pre-step
weights and $v'=r^\circ-y$ of Definition~\ref{def:residual_transport}. Thus $b$
counts the preceding steps of the block and the tests for starting
a new block are those of Definition~\ref{def:projection_blocks}.

Before a refresh at time $b$, the capped extrapolation gives
$q_{ji}(b)=(X_{ij}(b)-2\lambda_j'Z_i')_+$ for $1\le j<J^\circ$.
The terminal level
$q_{J^\circ}$ is zero. At a scheduled level $j$ use the current value
of level $j-1$, including its refresh at the same time if one is due.
Subtracting the old contribution and adding the new one preserves
$Q=\sum_{1\le j<J^\circ}q_j^{\rm out}$. Thus $Z'+q_0+Q$ gives the
weights in Lemma~\ref{lem:projection_output}. The cap and the override for
$\mathsf m_i/\mu_i>D^{B_1}$ give the truncated weights $\rho_i$ of Definition~\ref{def:projection_truncation}.
Lemma~\ref{lem:projection_success} gives passage of the construction checks
through the valid prefix on the block event.

Every $\mathsf m_i/\rho_i$ is positive on passage. Since $A_k$ has
full column rank, $M_\rho\succ0$. Also $d_i\ge0$, so
$\mathsf A-I=\sum_i\mathsf m_i d_i u_i'(u_i')^\top\succeq0$.
The probes use the weights $\mu$ at the start of the block.
For the right inverse we use the current weights $w$. By Lemma~\ref{lem:projection_congruences}, $K_m$ is invertible.
Multiplication of Eq.~\eqref{eq:split_projection} by
$U_e^\top\diag(w)$ gives the two terms $K_m K_m^{-1}B_m'$ and
$I-B_m'$, since $U_e^\top\diag(w)U_e=I$. Their sum is $I$.
The energy estimate follows from the checks $\rho_i\ge N_i$
by Lemma~\ref{lem:projection_energy}.
\end{proof}

\begin{lemma}[Update cost]
\label{lem:projection_update_time}
In \textnormal{\textsc{Update}}, scheduled level $j$ with probe width $k_j^\prime$ costs $O(1+k_j^\prime)$. Including setup, $O(R)$ committed steps cost $O(R)$ per period plus $O(\log(eD))$ per new segment.
\end{lemma}
\begin{proof}
A scheduled level uses a constant number of row scans and a probe
with $k_j'$ columns. By Lemma~\ref{lem:projection_probe_time},
the total refresh time through step $b$ is at most
\[
 C\sum_{1\le j<J^\circ}\lfloor b/l_j'\rfloor(1+k_j')
 \le C'b\sum_{j\ge1}(j+B_*)^{-2}=O(b),
\]
where the inequality follows from $l_j'=\Theta((j+B_*)^5)$ and
$k_j'=O((j+B_*)^3)$, and the equality follows from summability.
Only scheduled levels are visited. The other checks take $O(1)$ time
per step. By Definition~\ref{def:projection_inputs} there are $O(R)$
committed steps per period. If $N_{\rm seg}$ segments start during
the period, the block count in Lemma~\ref{lem:projection_restarts}
is $O(1+R/\log(eD)+N_{\rm seg})$. Multiplying by the initialization
cost in Lemma~\ref{lem:projection_initialize_time} gives
$O(R+N_{\rm seg}\log(eD))$ time. The scheduled refreshes take
$O(R)$ time in total since the block lengths sum to the number
of committed steps.
\end{proof}

\begin{lemma}[Clipped image]
\label{lem:projection_apply}
For $f\in\R^n$ and $z,z'$ of Definition~\ref{def:projection_bounds}, \textnormal{\textsc{Apply}} returns \textnormal{\textsc{Fail}} if $\|z-z'\|_w>R^{-B'}$. Otherwise it returns $z'+\Pi(z-z')$ with image $f$ under $U_e^\top\diag(w)$.
\end{lemma}
\begin{proof}
For $r:=M^{-1}f_o$ and $y:=M_\rho^{-1}M_{\mathsf m}r$, we have
\[
 A_k r=U_e f,\qquad A_k y=U_e K_m^{-1}B_m'f,
\]
where the first identity follows from $f_o=M^{1/2}f$ and the second
from the two congruences of Lemma~\ref{lem:projection_congruences}.
Thus the row formula gives Eq.~\eqref{eq:split_projection}.
The procedure clips each entry to
$[-\eta/J_i,\eta/J_i]$. Lemma~\ref{lem:projection_success} therefore
gives passage on the block event for all $f$ with $f^\top\mathsf A f\le c_\eta$ on the valid prefix.
On passage,
\[
 U_e^\top\diag(w)(z'+\Pi(z-z'))=U_e^\top\diag(w)z=f,
\]
where the first step follows from $U_e^\top\diag(w)\Pi=U_e^\top\diag(w)$
by Lemma~\ref{lem:projection_identities} and the second from Lemma~\ref{lem:projection_update}.
For the residual step of Definition~\ref{def:residual_transport}, the input is
$f_o=A^\top(x_v^+-x_v)+t A_k^\top\diag(w)s$ by the definitions of
$g_e$ and $Y$.
\end{proof}

\begin{lemma}[Running time of \textnormal{\textsc{Apply}} in Algorithm~\ref{alg:projection_update}]
\label{lem:projection_apply_time}
For $f\in\R^n$, \textnormal{\textsc{Apply}} takes $O(1)$ time, including the clipping test
and the correction on passage in Lemma~\ref{lem:projection_apply}.
\end{lemma}
\begin{proof}
Computing $r:=M^{-1}f_o$ and $y:=M_\rho^{-1}M_{\mathsf m}r$
takes one solve in $M$ and one in $M_\rho$.
On passage the projection $\Pi=A_kM^{-1}A_k^\top\diag(w)$ uses one
further solve in $M$. All three solves are permitted. The other
operations are a constant number of sparse products and row scans.
\end{proof}

\begin{lemma}[Query]
\label{lem:projection_query}
For $s\in\R^m$, \textnormal{\textsc{Query}} returns $(M^{1/2}\mathsf V^\top\diag(w)s,M U_H)\in\R^n\times\R^{n\times k'}$ with $M U_H=0$ for zero mass. Step inputs satisfying Lemma~\ref{lem:sampled_correction} have its sampling guarantees.
\end{lemma}
\begin{proof}
Transposing Eq.~\eqref{eq:split_projection} gives
\[
 Y_d=B_m' K_m^{-1}U_e^\top\diag(\mathsf m/\rho)s
       +U_e^\top\diag(w-\mathsf m)s,
\]
since $K_m$ and $B_m'$ are symmetric. Substituting the two congruences of Lemma~\ref{lem:projection_congruences} gives
\[
 M^{1/2}Y_d=M_{\mathsf m} M_\rho^{-1}A_k^\top\diag(\mathsf m/\rho)s
              +A_k^\top\diag(w-\mathsf m)s .
\]
This is the returned $Y_{d,o}$.
If $B_{\rm sum}=0$, all $\mathsf m_i d_i$
vanish, so $\mathsf A=I$ and the correction is zero. Otherwise the
sampled columns have probabilities $d_i'/B_{\rm sum}$ and are
independent of $Z$. The product $uV_0Z/\sqrt D$ is precisely the
sample of Lemma~\ref{lem:sampled_correction}, which gives the width and
probability bounds.
\end{proof}

\begin{lemma}[Running time of \textsc{Query} in Algorithm~\ref{alg:projection_update}]
\label{lem:projection_query_time}
For any $s\in\R^m$, \textnormal{\textsc{Query}} takes $O(1)$ time,
including the sample at the input of Lemma~\ref{lem:sampled_correction}.
\end{lemma}
\begin{proof}
The first line takes one solve in
$M_\rho$. The norm $\|Y_d\|^2=Y_{d,o}^\top M^{-1}Y_{d,o}$ takes one
solve in $M$. All remaining products for $u$ take $O(1)$ time.
If $B_{\rm sum}=0$ the procedure stops after a row scan and a
reduction. Otherwise the sampling and the product $uV_0Z/\sqrt D$
take $O(1)$ time by Lemma~\ref{lem:sampled_correction_cost}.
\end{proof}

\subsection{A projection with coordinate bounds}
\label{subsec:trusted_projection}

\begin{definition}[Right inverse and its bounds]
\label{def:right_inverse_bounds}
Let $U_e$ have rows $(u_i')^\top$ and let $s_i:=S_B(r_i^e)$ for $i\in[m]$ as in
Definition~\ref{def:residual_energy}. Define
\[
 H_i:=1+D|s_i|,\quad J_i:=H_i^{1/8},\quad
 N_i:=\min\{H_i^{9/8},D(1+|s_i|)^{9/8}\},\qquad
 u_s:=(1+\|s\|_w^2)^{1/2}.
\]
For positive $\mathsf m_i\le w_i$, $\rho_i\ge N_i$ and a matrix
$\mathsf V$ with $m$ rows, require
\[
 \begin{gathered}
 U_e^\top\diag(w)\mathsf V=I,\qquad
 d_i:=(\rho_i-C_{\rm cut})_+,\qquad
 \mathsf A:=I+\sum_i\mathsf m_i d_i u_i'(u_i')^\top,\\
 \sum_i\mathsf m_i(d_i+d_i^{4/3})\le C D^2u_s^2,\qquad
 \tr[(\mathsf A-I)^{4/3}]\le C D^2u_s^2,\qquad
 \|\mathsf A\|_{\op}\le C D u_s^2,\\
 \sum_i w_i N_i(\mathsf V f)_i^2\le C f^\top\mathsf A f
 \quad(f\in\R^n),\qquad
 Y_d:=\mathsf V^\top\diag(w)s,\quad
 \|Y_d\|\le C\sqrt D u_s\|s\|_w .
 \end{gathered}
\]
Here $C_{\rm cut}$ is a sufficiently large fixed constant.
\end{definition}

\begin{definition}[Clipping a right inverse]
\label{def:projection_bounds}
Let $\mathsf V$ be a right inverse of $U_e^\top\diag(w)$ satisfying the bounds of
Definition~\ref{def:right_inverse_bounds}, and let $J_i:=(1+D|s_i|)^{1/8}$.
For $f\in\R^n$, fixed sufficiently small $\eta>0$ and fixed $B'\ge2$,
let $z:=\mathsf V f$ and clip $z_i$ to $[-\eta/J_i,\eta/J_i]$
to obtain $z_i'$. Require $\|z-z'\|_w\le R^{-B'}$.
Replace $z$ by $z'+\Pi(z-z')$, where
$\Pi:=U_e U_e^\top\diag(w)$.
The clipping bounds require that this replacement preserve the image
under $U_e^\top\diag(w)$ and that $\Pi(z-z')$ have weighted
and maximum norms at most $CR^{-B'}$.
\end{definition}

\begin{definition}[Residual increment]
\label{def:residual_increment}
Given successive stored points $x_v,x_v^+$, a weight increment $e'$
and log changes $R_i$ in $k_i$ at fixed slack, define
\[
 g_e:=M^{-1/2}A^\top(x_v^+-x_v),\qquad
 f:=g_e+tY,\qquad z':=\mathsf V f.
\]
Write $\bar z'$ for $z'$ clipped as in
Definition~\ref{def:projection_bounds}, with clipping constant at most
$\min(\eta_{\rm tr},l/8)$ and the required test on the discarded
part with exponent $30$. Define
\[
 \Delta:=\bar z'+\Pi(z'-\bar z')-ts,\qquad
 r^\circ:=r^e+\Delta .
\]
\end{definition}

\begin{definition}[Transport of the residual]
\label{def:residual_transport}
Let $r^\circ:=r^e+\Delta$, where $\Delta$ is the increment in Definition~\ref{def:residual_increment}.
Clip $r^\circ$ coordinatewise to $[-l/2,l/2]$ to obtain $y$. Set
\[
 v':=r^\circ-y,\quad r^c:=y+\Pi v',\qquad
 \nu_i:=(1+e_i'/w_i)e^{-R_i},\quad
 \chi_i':=e^{\sigma t}k_i^+/(e^{R_i} k_i),\qquad
 (r_i^e)^+:=\chi_i' r_i^c/\nu_i.
\]
Write $m_v:=\sum_i w_i|v_i'|$, $s_0:=\|s\|_w$ and
$y_0:=\|Y_d\|$.
\end{definition}

\begin{definition}[Inputs to the projection]
\label{def:projection_inputs}
At each state require $E\le KD$ and $\|u_i'\|\le2L$. At each prior committed step $j$,
let $e'_{ij}\ge0$ be the weight increment and $\nu_{ij}:=(1+e'_{ij}/w_i(j))e^{-R_{ij}}\ge1$
as in Definition~\ref{def:residual_transport}. Take $0\le\sigma=O(1/\sqrt n)$ and
$u_j^2:=u_s(j)^2+\|Y_d(j)\|^2$. For the slack shift $d'_{ij}$ in units of $k_i(j)$
before common scaling require
\begin{equation}
\label{eq:block_motion_bounds}
 \begin{gathered}
 t_j u_j^2\le C/D,\qquad
 \|R_{\cdot j}\|_{w(j)}\le C\sqrt{t_j/D},\quad 0\le R_{ij}\le C,\qquad
 \|d'_{\cdot j}\|_{w(j)}+\|d'_{\cdot j}\|_\infty\le C t_j u_j,\\
 w_i(j+1)=e^{-\sigma t_j}(w_i(j)+e'_{ij}),\qquad
 k_i(j+1)=e^{-\sigma t_j} k_i(j)e^{R_{ij}}(1+O(|d'_{ij}|)).
 \end{gathered}
\end{equation}
On completed steps use a passed clipping test with $f^\top\mathsf A f=O(1)$,
$\|r^c\|_\infty\le l$ and $\|S_B(r^c)\|_w\le C u_s$.
For the count of blocks use $O(R)$ committed steps and
$\sum m_v=O(1)$ per period.
\end{definition}

\begin{definition}[Rows in a block]
\label{def:projection_rows}
Consider a block whose states and committed steps satisfy the energy and movement bounds of
Definition~\ref{def:projection_inputs}. Let $U_i:=u_i'$ and let $\mu,k_0,M_0,U_i^0$
denote the initial weights, denominators, metric and rows.
Set $p:=4/3$ and $\|q\|_{a,\mu}:=(\sum_i\mu_i|q_i|^a)^{1/a}$ for $a\ge1$.
Write $\|q\|_\mu:=\|q\|_{2,\mu}$.
\end{definition}

\begin{definition}[Coefficient checks]
\label{def:projection_coefficients}
Set $\mathsf m_i:=\min\{\mu_i,w_i\}$ for $H_i\le2$ and $\mathsf m_i:=w_i$ otherwise.
For a sufficiently large fixed $C_d$, set $d_i^*:=C_d(N_i+J_i\sqrt D u_s)$.
Check $N_i\le\rho_i\le d_i^*$ and $\sum_i\mathsf m_i(d_i+d_i^p)\le C D^2u_s^2$
where $d_i:=(\rho_i-C_{\rm cut})_+$ as in Definition~\ref{def:right_inverse_bounds}.
\end{definition}

\begin{definition}[Right inverse]
\label{def:projection_formula}
For $\mathsf m_i,\rho_i$ from Definition~\ref{def:projection_coefficients}, set
$K_m:=\sum_i(\mathsf m_i/\rho_i)U_iU_i^\top$ and $B_m':=\sum_i\mathsf m_i U_iU_i^\top$.
Define $\mathsf V$ by
\begin{equation}
\label{eq:split_projection}
 (\mathsf V f)_i:=
 \frac{\mathsf m_i}{w_i\rho_i} U_i^\top K_m^{-1}B_m' f
 +(1-\mathsf m_i/w_i)U_i^\top f .
\end{equation}
\end{definition}

\begin{lemma}[Weighted energy]
\label{lem:projection_energy}
If $\rho_i\ge N_i$ for all $i$, Eq.~\eqref{eq:split_projection} gives
$U_e^\top\diag(w)\mathsf V=I$ and $\sum_iw_iN_i(\mathsf V f)_i^2\le C f^\top\mathsf A f$ for every $f\in\R^n$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:projection_identities}, the rows of Definition~\ref{def:projection_rows}
satisfy $\sum_iw_iU_iU_i^\top=I$. Thus $K_m\succ0$ and $0\prec B_m'\preceq I$.
The two contributions to $U_e^\top\diag(w)\mathsf V$ are
$B_m'$ and $I-B_m'$. For $g\in\R^n$,
\[
 |g^\top B_m' f|^2
 \le (g^\top K_m g)\sum_i\mathsf m_i\rho_i(U_i^\top f)^2
 \le C(g^\top K_m g) f^\top\mathsf A f ,
\]
where the first step is Cauchy--Schwarz and the second uses
$\rho_i\le C_{\rm cut}+d_i$ and $B_m'\preceq I$.
Taking $g=K_m^{-1}B_m'f$ gives
$B_m'K_m^{-1}B_m'\preceq C\mathsf A$.
By convexity of the square in Eq.~\eqref{eq:split_projection},
\[
 \sum_i w_i N_i(\mathsf V f)_i^2
 \le f^\top B_m'K_m^{-1}B_m'f+2^{9/8}\|f\|^2
 \le C f^\top\mathsf A f ,
\]
where the first step uses $N_i\le\rho_i$ in the first term and
$N_i\le 2^{9/8}$ whenever $\mathsf m_i<w_i$ in the second,
and the second step uses the preceding matrix bound.
\end{proof}

\begin{lemma}[Matrix bounds]
\label{lem:projection_moments}
If the checks of Definition~\ref{def:projection_coefficients} pass, then
$\mathsf A$ and $Y_d$ satisfy the norm and trace bounds of Definition~\ref{def:right_inverse_bounds}.
\end{lemma}
\begin{proof}
Since $N_i\le D(1+|s_i|)^{9/8}$ and $J_i=(1+D|s_i|)^{1/8}$, we have
$d_i\le d_i^*\le C C_d D(u_s^2+s_i^2)$. By $\|U_i\|\le2L$,
$\sum_i w_i s_i^2 U_iU_i^\top\preceq4L^2\|s\|_w^2 I$.
We have
\[
 \mathsf A-I\preceq C C_d D(u_s^2+4L^2\|s\|_w^2)I,
 \qquad \|\mathsf A\|_{\op}\le C D u_s^2,
\]
where the first bound follows by summing the bound on $d_i$ against
$\mathsf m_i U_iU_i^\top$, using $\mathsf m_i\le w_i$ and
Lemma~\ref{lem:projection_identities}. The second follows by taking operator norms
and using $u_s^2=1+\|s\|_w^2$.

For each unit eigenvector $v$ of $\mathsf A-I$, the weights
$\mathsf m_i(U_i^\top v)^2$ sum to at most one. Place the remaining weight at zero.
We have
\[
 \tr[(\mathsf A-I)^p]\le\sum_i\mathsf m_i d_i^p\|U_i\|^2
 \le 4L^2\sum_i\mathsf m_i d_i^p\le C D^2u_s^2,
\]
where the first step follows from Jensen's inequality for $x^p$ in each
eigendirection, summed over an orthonormal eigenbasis.
The second step follows from $\|U_i\|\le2L$, and the last step follows
from the scalar check in Definition~\ref{def:projection_coefficients}.

For $\|f\|=1$, Cauchy--Schwarz gives $|Y_d^\top f|\le\|s\|_w\|\mathsf V f\|_w$.
Lemma~\ref{lem:projection_energy} and $N_i\ge1$ bound the second factor by
$C\sqrt{\|\mathsf A\|_{\op}}$. Thus $\|Y_d\|\le C\sqrt D u_s\|s\|_w$.
\end{proof}

\begin{lemma}[Clipping]
\label{lem:projection_checks}
For $z:=\mathsf V f$ and its clipped vector $z'$ of Definition~\ref{def:projection_bounds}, $\|z-z'\|_w\le R^{-B'}$ implies the image and norm bounds of that definition.
\end{lemma}
\begin{proof}
Let $q:=z-z'$. By Lemma~\ref{lem:projection_identities},
$U_e^\top\diag(w)\Pi=U_e^\top\diag(w)$ and $\|\Pi q\|_w\le\|q\|_w$.
Thus $z'+\Pi q$ has the same image as $z$. Since $\|U_i\|\le2L$,
$\|\Pi q\|_\infty\le2L\|q\|_w$. The test gives $\|q\|_w\le R^{-B'}$.
\end{proof}

\begin{lemma}[Evaluation cost]
\label{lem:projection_evaluation}
In step coordinates the direct tests of Algorithm~\ref{alg:projection_update} and products by $\mathsf V$ or $\mathsf V^\top$ cost $O(1)$ each, including on a failed test.
\end{lemma}
\begin{proof}
All computations use actual coefficients.
When $f=M^{-1/2}v$, the first inner product of
Eq.~\eqref{eq:split_projection} is
\[
 (a_i/k_i)^\top
 (A^\top\diag(\mathsf m/(k^2\rho))A)^{-1}
 (A^\top\diag(\mathsf m/k^2)A)M^{-1}v .
\]
The transposed product gives $M^{-1/2}\mathsf V^\top$.
These use positive diagonal systems and a constant number of
sparse products. The scalar sum, the clipping test and
$f^\top\mathsf A f$ use the same operations.
\end{proof}

\begin{definition}[Block boundaries]
\label{def:projection_blocks}
Let $T:=\lceil\log(eD)\rceil$. Extend $S_B$ from $0\le S_B\le D^{-1/4}$ by the tangent at the right endpoint and by oddness to obtain $S_0$. Set $v_s:=(1+\|S_0(r^e)\|_w^2)^{1/2}$. Start a block at each period or segment start, after $T$ steps, or before a state with $v_s<v_s(0)/2$, $\max u_s/\min u_s>D^{1/200}$ including this state, or preceding $m_v>D^{-1}$.
\end{definition}

\begin{definition}[Change of coordinates]
\label{def:projection_scales}
Let $\mu,k_0,M_0$ be the initial weights, denominators and metric in Definition~\ref{def:projection_rows}. Set
\[
 P_0:=M^{-1/2}M_0^{1/2},\quad a_i^*:=k_{0i}/k_i,\quad
 h_i':=\min\{w_i/\mu_i,1\}(a_i^*)^2 .
\]
\end{definition}

\begin{lemma}[Loss in a block]
\label{lem:projection_loss}
Within a block of at most $T$ steps as in Definition~\ref{def:projection_blocks}, $\mu_i\le2w_i$, $D^{-B_0}\le a_i^*\le2$ for a fixed $B_0$ and $\sqrt D u_s\|(1-h')_+\|_\mu=o(1)$.
\end{lemma}
\begin{proof}
Sum only over earlier committed steps $j$ in this block. By Eq.~\eqref{eq:block_motion_bounds},
$w_i/\mu_i\ge e^{-\sum_j\sigma t_j}\ge1/2$ for large $D$.
Let $P_0:=M^{-1/2}M_0^{1/2}$ and $a_i^*:=k_{0i}/k_i$ as in Definition~\ref{def:projection_scales}.
Then $U_i=a_i^*P_0 U_i^0$ and $D^{-B_0}\le a_i^*\le2$ for
a fixed $B_0$, since $\sum_j(|d'_{ij}|+\sigma t_j)=O(T/D)$ and
$\sum_j R_{ij}=O(T)$.
Also $(1-h_i')_+\le C\sum_j(R_{ij}+|d'_{ij}|)$, since
$w_i/\mu_i\ge e^{-\sum_j\sigma t_j}$ and the squared scale
ratio contributes $e^{2\sum_j\sigma t_j}$.
Thus
\[
 \sqrt D u_s\|(1-h')_+\|_\mu
 \le C\sqrt D u_s\sum_j(\sqrt{t_j/D}+t_j u_j)
 \le C T D^{-1/2+1/200}=o(1),
\]
where the first step uses Eq.~\eqref{eq:block_motion_bounds}
and $\mu\le2w(j)$, and the second uses the duration bound
and $u_s\le D^{1/200}u_j$.
\end{proof}

\begin{definition}[Kernel in the initial coordinates]
\label{def:projection_kernel}
For the initial weights $\mu_i$ and rows $(U_i^0)^\top$ of Definition~\ref{def:projection_rows}, set
\[
 (\mathcal G q)_i:=\sum_j\mu_j q_j((U_i^0)^\top U_j^0)^2 .
\]
\end{definition}

\begin{lemma}[Kernel norm]
\label{lem:projection_kernel_bound}
The kernel of Definition~\ref{def:projection_kernel} satisfies
$\mathcal G\mathbf1\le4L^2\mathbf1$ and $\|\mathcal Gq\|_{p,\mu}\le4L^2\|q\|_{p,\mu}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:projection_identities}, $\sum_j\mu_j U_j^0(U_j^0)^\top=I$, so
$(\mathcal G\mathbf1)_i=\|U_i^0\|^2\le4L^2$. Jensen's inequality with the remaining
mass at zero gives $|(\mathcal G q)_i|^p\le(4L^2)^{p-1}(\mathcal G|q|^p)_i$.
The kernel is symmetric in the $\mu$ inner product. Summing against $\mu$ thus gives
$\|\mathcal Gq\|_{p,\mu}^p\le(4L^2)^p\|q\|_{p,\mu}^p$.
\end{proof}

\begin{definition}[Weight bounds]
\label{def:projection_majorant}
Require $\mathcal R\ge N$ and, for fixed large $C_r,C'$,
\begin{equation}
\label{eq:projection_weight_requirements}
 \mathcal R_i\ge C_r J_i\sqrt{(\mathcal G\mathcal R)_i},
 \qquad
 \|(\mathcal R-C')_+\|_{p,\mu}^p\le C D^2 u_s^2 .
\end{equation}
The row bound in Eq.~\eqref{eq:projection_weight_requirements} may fail on a set of $\mu$ weight at most $D^{-A_0}$ for fixed $A_0>0$.
\end{definition}

\begin{definition}[Truncated weights]
\label{def:projection_truncation}
Let $r_i^0:=\min\{\mathcal R_i,d_i^*\}$ and $K_0:=\sum_i(\mu_i/r_i^0)U_i^0(U_i^0)^\top$.
Set $\rho_i:=r_i^0$ unless $\mathsf m_i/\mu_i>D^{B_1}$, in which case set $\rho_i:=d_i^*$.
Fix $B_1>2B_0+10$ with $B_0$ from Lemma~\ref{lem:projection_loss}.
\end{definition}

\begin{lemma}[Row bound for the inverse]
\label{lem:projection_row_inverse}
For $\mathcal R\ge N$ and its truncated weights $\rho_i$ from Definition~\ref{def:projection_truncation},
$U_i^\top K_m^{-1}U_i\le2(a_i^*)^2\min\{(\mathcal G\mathcal R)_i,C C_d D u_s^2\}$.
\end{lemma}
\begin{proof}
Apply Cauchy--Schwarz as in Lemma~\ref{lem:projection_energy} with the initial rows and weights $\mu$ to obtain
\[
 K_0^{-1}\preceq\sum_i\mu_i r_i^0 U_i^0(U_i^0)^\top
 \preceq C C_d D u_s^2 I ,
\]
where the first bound uses the initial column identity and
the second uses $r_i^0\le d_i^*$, $\mu_i\le 2w_i$ and the
initial row norm bound. The energy bound and Lemma~\ref{lem:energy_comparison} imply $u_s=O(D)$.
Since $|s_i|\le\Lambda D l$, we have $d_i^*\le D^5$ for large $D$.
Consequently $\mathsf m_i(a_i^*)^2/\rho_i\ge\mu_i h_i'/r_i^0$
also on rows with the special assignment of $\rho_i$.
It follows that
\[
 K_m\succeq P_0(K_0-Q_0)P_0^\top,\qquad
 Q_0:=\sum_i(\mu_i/r_i^0)(1-h_i')_+ U_i^0(U_i^0)^\top .
\]
The rows $\sqrt{\mu_i/r_i^0}(U_i^0)^\top K_0^{-1/2}$
form a matrix with orthonormal columns. Multiplication by
its transpose is a contraction. Hence
\[
 \begin{aligned}
 \|K_0^{-1/2}Q_0K_0^{-1/2}\|_\F^2
 &\le\sum_i(\mu_i/r_i^0)(1-h_i')_+^2
                   \|K_0^{-1/2}U_i^0\|^2\\
 &\le C C_d D u_s^2\|(1-h')_+\|_\mu^2=o(1),
 \end{aligned}
\]
where the first step drops that multiplication and the second
uses $r_i^0\ge1$ and the inverse bound. The last estimate is
Lemma~\ref{lem:projection_loss}.
Inverting $K_m\succeq P_0 K_0P_0^\top/2$ now gives
\[
 U_i^\top K_m^{-1}U_i
 \le 2(a_i^*)^2\min\{(\mathcal G\mathcal R)_i,C C_d D u_s^2\}
\]
by $U_i=a_i^*P_0U_i^0$, the two bounds on $K_0^{-1}$ and $r^0\le\mathcal R$.
\end{proof}

\begin{lemma}[Simultaneous clipping]
\label{lem:projection_uniform_clip}
For the majorant $\mathcal R$ and truncated weights $\rho_i$ of Definitions~\ref{def:projection_majorant} and~\ref{def:projection_truncation}, for large $A_0$ and small $c_\eta>0$, clipping passes for all $f$ with $f^\top\mathsf A f\le c_\eta$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:projection_loss} and~\ref{lem:projection_row_inverse},
on rows satisfying Eq.~\eqref{eq:projection_weight_requirements},
and on every row with $\rho_i=d_i^*$, we have
$\rho_i\ge J_i\sqrt{U_i^\top K_m^{-1}U_i}$ by taking
$C_r,C_d$ large enough. In Eq.~\eqref{eq:split_projection}
the first term then has absolute value at most
$C\sqrt{f^\top\mathsf A f}/J_i$ by Cauchy--Schwarz in the $K_m^{-1}$ inner product
and $B_m'K_m^{-1}B_m'\preceq C\mathsf A$ as in Lemma~\ref{lem:projection_energy}. The second satisfies the same
bound everywhere since it is supported on $H_i\le2$.
Take $c_\eta$ small enough for each bound to be at most
$\eta/(3J_i)$. On the remaining rows the first term is
bounded by $C D^{3/2}\mathsf m_i/w_i$ by the inverse bound
and the bound on $u_s$. Therefore
\[
 \|z-z'\|_w^2\le C D^3\sum_{\rm remaining}\mathsf m_i
               \le C D^{3+B_1-A_0},
\]
where the first step uses the bound on the second term and
$\mathsf m_i^2/w_i\le\mathsf m_i$, and the second uses the
special assignment and the exceptional weight.
Since $R=D^2$, choosing $A_0>3+B_1+4B'$ gives $\|z-z'\|_w\le R^{-B'}$ for every such $f$.
\end{proof}

\begin{definition}[Residual movement]
\label{def:projection_movement}
Write $r_i(j):=r_i^e(j)$ and $r_i$ for the current residual. For each earlier committed step $j$ in the block, let $y_{ij}$ be the sum of the absolute values of the $i$th entries of $\bar z'+\Pi(z'-\bar z')$ and $\Pi v'$ in Definitions~\ref{def:residual_increment} and~\ref{def:residual_transport}.
\end{definition}

\begin{lemma}[Movement in one step]
\label{lem:projection_step_motion}
For the movements $y_{ij}$ in Definition~\ref{def:projection_movement}, $\|y_{\cdot j}\|_{w(j)}\le C$ and
$|r_i(j+1)|\le (1+C|d'_{ij}|)(|r_i(j)|+y_{ij})/\nu_{ij}$.
\end{lemma}
\begin{proof}
On a completed step, Lemmas~\ref{lem:projection_energy} and~\ref{lem:projection_checks}
bound the first movement in weighted norm by $C\sqrt{f^\top\mathsf A f}+C R^{-B'}=O(1)$.
The row bound gives $\|\Pi v'\|_w=\|U_e^\top\diag(w)v'\|\le2L m_v$.
Since $m_v\le D^{-1}$ within the block, the triangle inequality gives $\|y_{\cdot j}\|_{w(j)}\le C$.
The term $-t_j s_i(j)$ is inward with magnitude at most
$|r_i(j)|$, since $|S_B(x)|\le\Lambda D|x|$ and $Dh=a^2$
is sufficiently small. The clipping is also inward. Define
$\nu_{ij}:=(1+e'_{ij}/w_i(j))e^{-R_{ij}}$.
The transport in Definition~\ref{def:residual_transport} gives
\[
 |r_i(j+1)|\le (1+C|d'_{ij}|)(|r_i(j)|+y_{ij})/\nu_{ij}.
\]
\end{proof}

\begin{lemma}[Increased weights]
\label{lem:projection_heavy_rows}
For weights $\mathsf m$ and block length $T$ of Definitions~\ref{def:projection_coefficients} and~\ref{def:projection_blocks} and sufficiently large fixed $C_m'$, the rows with $\mathsf m_i>C_m'\mu_i$ have total $\mathsf m$ weight at most $C T^2$.
\end{lemma}
\begin{proof}
Let $I_+:=\{i:\mathsf m_i>C_m'\mu_i\}$. By Definition~\ref{def:projection_coefficients},
$i\in I_+$ implies $H_i>2$ and $\mathsf m_i=w_i$.
On $H_i>2$ we have $|r_i|\ge r_*>0$ for a fixed $r_*$.
Indeed before $|S_B|=1/D$ the slope of $S_B$ is at most $C/D$.
For $i\in I_+$ take the shortest terminal sequence of earlier steps
with $\sum_j R_{ij}\ge1$, or all earlier steps if none exists.
Let $b$ be its starting index. The sum on this sequence is at
most $1+C$ by Eq.~\eqref{eq:block_motion_bounds}. On every suffix
starting at $j$ the product of $1/\nu_{ik}$ is at most
$C w_i(j)/w_i$ by the update of the weights. Also the product
of $1+C|d'_{ij}|$ is bounded since $\sum_j |d'_{ij}|=O(T/D)$.
Iterating Lemma~\ref{lem:projection_step_motion} on this sequence gives
\[
 r_* w_i\le C l w_i(b)+C\sum_{j\ge b} w_i(j)y_{ij}.
\]
Here the sum includes just the steps up to the current input.
If the second term is at least $r_* w_i/2$, Cauchy--Schwarz and
$w_i(j)\le 2 w_i$ give
$w_i\le C T\sum_{j\ge b} w_i(j)y_{ij}^2$.
Otherwise $w_i\le C_m' w_i(b)$.
In this case $w_i>C_m'\mu_i$ forces $b>0$. Hence
 $\sum_{j\ge b}R_{ij}\ge1$, so
$w_i(b)\le 2T\sum_{j\ge b} w_i(j)R_{ij}^2$
by Cauchy--Schwarz and $w_i(b)\le2w_i(j)$.
We have
\[
 \sum_{i\in I_+}\mathsf m_i
 \le C T\sum_j(\|y_{\cdot j}\|_{w(j)}^2+\|R_{\cdot j}\|_{w(j)}^2)
 \le C T^2,
\]
where the first step follows by summing the two cases for $w_i$,
using $\mathsf m_i=w_i$ on $I_+$.
The second step follows from the motion bounds of
Lemma~\ref{lem:projection_step_motion} and Eq.~\eqref{eq:block_motion_bounds}
over at most $T$ steps.
\end{proof}

\begin{lemma}[Scalar weight check]
\label{lem:projection_scalar}
The weights of Definitions~\ref{def:projection_majorant} and~\ref{def:projection_truncation} pass the checks of Definition~\ref{def:projection_coefficients} for $C_{\rm cut}\ge C'+1$.
\end{lemma}
\begin{proof}
Both $\mathcal R_i$ and $d_i^*$ dominate $N_i$, so $N_i\le\rho_i\le d_i^*$.
Restrict the following sums to the rows in Lemma~\ref{lem:projection_heavy_rows}. Their total $\mathsf m$ weight is $O(T^2)$, so
\[
 \begin{aligned}
 \sum \mathsf m_i N_i^p
   &\le C D^{4/3}(T^2+u_s^2),\\
 \sum \mathsf m_i(J_i\sqrt D u_s)^p
   &\le C D^{5/6} u_s^{4/3} T^2(1+u_s^{1/6}) .
 \end{aligned}
\]
The first estimate uses $N_i^p\le D^{4/3}(1+|s_i|)^{3/2}$
and $\mathsf m_i\le w_i$. The second uses
$J_i^p\le C D^{1/6}(1+|s_i|^{1/6})$ and
Hölder's inequality with the same mass and second moment.
This bounds $\sum\mathsf m_i\rho_i^p$ there by $C D^2u_s^2$
since $\rho_i\le d_i^*$. On the complement use
$\mathsf m_i\le C_m'\mu_i$ and $\rho_i\le\mathcal R_i$.
For $C_{\rm cut}\ge C'+1$, we have $d_i+d_i^p\le2(\mathcal R_i-C')_+^p$
on this complement. Eq.~\eqref{eq:projection_weight_requirements} now gives
$\sum_i\mathsf m_i(d_i+d_i^p)\le C D^2u_s^2$.
\end{proof}

\begin{definition}[Initial weights and excess]
\label{def:projection_base}
For fixed large $c_0'$ and $S_0$ from Definition~\ref{def:projection_blocks}, set
\[
 B_i:=\max\{(1+D|S_0(r_i(0))|)^{9/8},N_i(0)\},\qquad
 q_{0i}:=c_0'(N_i-2 B_i)_+ .
\]
\end{definition}

\begin{lemma}[Growth of the input]
\label{lem:projection_rise}
For consecutive steps in a valid block and $N$ of Definition~\ref{def:right_inverse_bounds}, $a:=(\log N(j+1)-\log N(j))_+$ satisfies $\|a\|_\infty\le C$ and $\|a\|_\mu\le C D^{1/4}$.
\end{lemma}
\begin{proof}
Consider $\log N_i$ as a function of the residual. Its derivative,
where defined on $[-2l,2l]$, is bounded in absolute value by
$C(1+D|S_B|)^{1/8}\le C D^{1/4}$. Indeed on the first
branch divide $D S_B'$ by $1+D|S_B|$, and on the second
divide $S_B'$ by $1+|S_B|$, using Lemma~\ref{lem:residual_slope}.
The positive rise is bounded by a fixed constant at every row.
To see this, the movement up to $-ts$ is at most
$\eta/J_i+C R^{-B'}$ with the tested precision, which we take
sufficiently high. An outward change of that size increases
$1+D|S_B|$ at most by a constant factor by Lemma~\ref{lem:residual_slope}.
The term $-ts$ cannot increase the needed outward displacement.
Clipping is inward, its restoration is $O(m_v)=O(D^{-1})$
in maximum norm on steps within the block, and the last shift
adds at most $C|d_i'|$ after inward dilution. This proves the
constant bound using the derivative for the last two changes.
The positive rise also has $\mu$ norm $O(D^{1/4})$, by the
derivative estimate, $\mu\le2 w(j)$ and the weighted bounds
on $y_{\cdot j}$ and $d'_{\cdot j}$ in Lemma~\ref{lem:projection_step_motion} and Eq.~\eqref{eq:block_motion_bounds}, respectively.
\end{proof}

\begin{lemma}[Size of the input]
\label{lem:projection_input_norms}
For the initial weights $B_i$ and excesses $q_{0i}$ of Definition~\ref{def:projection_base},
$\|(B-4)_+\|_{p,\mu}^p\le C D^2u_s^2$ and $\|q_0\|_{p,\mu}^p\le D^{1.86}u_s^2$.
\end{lemma}
\begin{proof}
On the positive half-line $0\le S_0\le S_B$ by convexity of $S_B$.
For the first entry of the maximum, the positive excess to
power $p$ is at most $C D^2 S_0(r_i(0))^2$. Use
$v_s(0)\le2v_s\le2u_s$.
The second entry can increase the maximum only for
$|s_i(0)|>D^{-1/4}$. There
$(1+|s_i(0)|)^{3/2}\le C D^{1/2}s_i(0)^2$.
This costs at most $C D^{11/6+1/100}u_s^2$ since
$u_s(0)\le D^{1/200}u_s$.
Thus $\|(B-4)_+\|_{p,\mu}^p\le C D^2u_s^2$.

By Lemma~\ref{lem:projection_rise}, the sum of the positive rises of $\log N$
has $\mu$ norm at most $CTD^{1/4}$.
Thus the support of $q_0$ has $\mu$ weight $O(T^2 D^{1/2})$,
since its cumulative rise must exceed $\log 2$.
For $|s_i|\le1$ we have $N_i^p\le C D^{4/3}$, and for
$|s_i|>1$ use $N_i^p\le C D^{4/3}s_i^2$ and $\mu\le 2w$.
Consequently
\[
 \|q_0\|_{p,\mu}^p\le C D^{4/3}(T^2D^{1/2}+\|s\|_w^2)\le D^{1.86} u_s^2,
\]
where the first step follows by summing the two estimates for $N_i^p$
over the support of $q_0$. The second step follows from
$u_s^2=1+\|s\|_w^2$ and $D^{11/6}\lceil\log(eD)\rceil^2=o(D^{1.86})$.
\end{proof}

\begin{definition}[Accuracy of a probe]
\label{def:projection_accuracy}
For $q\ge0$ let $e_i$ be the mean of the squares of $k$ independent centered Gaussians of variance $x_i:=(\mathcal Gq)_i$. For $b\ge1$ and $y>0$, row $i$ passes if $e_i\le e^b\max\{x_i,y\}$ and, when $x_i\ge y$, also $e_i\ge e^{-b}x_i$.
\end{definition}

\begin{lemma}[Weight of inaccurate rows]
\label{lem:projection_probe_tail}
For a fresh probe of $q$ with $k$ columns and thresholds $b,y$ as in Definition~\ref{def:projection_accuracy},
the conditional expected $\mu$ weight of failing rows is at most $Ce^{-ckb}y^{-p}\|q\|_{p,\mu}^p$.
\end{lemma}
\begin{proof}
Condition on the input and all earlier estimates.
One evaluation on all rows uses independent standard normal
entries of $g$ in the vector
\[
 \diag(1/k_0) A M_0^{-1}A^\top\diag(\sqrt{\mu q}/k_0)g ,
\]
where $k_0$ is the vector of initial denominators.
This costs one permitted system and a constant number of products.
For a fixed row the failure probability is at most
$C\exp(-c k b)\min\{1,(x_i/y)^p\}$.
In fact for nonzero $x_i$ the upper tail at $z>1$ and lower
tail at $z<1$ of $e_i/x_i$ are at most
$\exp(-k(z-1-\log z)/2)$ by exponential Markov and the
Gaussian square integral. Use $z=e^{\pm b}$ for the relative
tests and $z=e^b y/x_i$ in the other case, absorbing
$(y/x_i)^p$ in the exponential. Zero variance gives zero exactly.
Consequently the expected total $\mu$ weight of failing rows is
at most
\[
 C e^{-ckb} y^{-p}\|\mathcal G q\|_{p,\mu}^p
 \le C' e^{-ckb} y^{-p}\|q\|_{p,\mu}^p,
\]
where we summed the row probabilities against $\mu$ and applied Lemma~\ref{lem:projection_kernel_bound}.
\end{proof}

\begin{definition}[Good rows]
\label{def:projection_good}
Stop a block at the first input violation or before any probe with $\|q\|_{p,\mu}^p>D^{10}$. A row is good if it passes every probe made before stopping. The block event is that the remaining rows have total $\mu$ weight at most $D^{-A_0}$.
\end{definition}

\begin{lemma}[Probability of the block event]
\label{lem:projection_block_event}
For fixed $A',A_0>0$ and sufficiently large $C'$, the event of Definition~\ref{def:projection_good} has probability at least $1-R^{-A'}$.
\end{lemma}
\begin{proof}
In Algorithms~\ref{alg:maintain_projection} and~\ref{alg:projection_update} there are at most polynomially many probes in $D$ per block. Each uses $kb\ge C'\log(eD)$ and $y^{-1}\le D^{O(1)}$.
By Lemma~\ref{lem:projection_probe_tail}, the sum of the expected failing weights up to stopping is at most $D^{O(1)}e^{-c C'\log(eD)}$, since each input passes the budget check before the draw.
The expected weight of the union is at most this sum.
Markov's inequality bounds the failure probability by $D^{A_0+O(1)}e^{-cC'\log(eD)}\le R^{-A'}$ since $R=D^2$.
The conditional estimate allows later inputs to depend on earlier probes.
\end{proof}

\begin{definition}[Weights at the start of a block]
\label{def:projection_frozen}
Let $\vartheta:=3/5$. For fixed large $C_z,C''$ and small $c_z>0$ require
\begin{equation}
\label{eq:frozen_projection_weights}
 Z'\ge C_z B,\qquad
 (\mathcal G Z')_i\le c_z (Z_i')^{1/\vartheta},\qquad
 \|(Z'-C'')_+\|_{p,\mu}^p\le C D^2u_s^2 .
\end{equation}
The middle inequality is required only on the good rows of Definition~\ref{def:projection_good}.
\end{definition}

\begin{lemma}[Initial fixed point]
\label{lem:projection_fixed_point}
For fixed $\alpha_0,\beta_0>0$, $x=\alpha_0B+\beta_0(\mathcal Gx)^\vartheta$ has a unique positive solution $x_*$ with $\|x_*\|_\infty\le D^4$ and $\|(x_*-H'')_+\|_{p,\mu}^p\le CD^2u_s^2$ for large $H''$.
\end{lemma}
\begin{proof}
For the vector $B$ of Definition~\ref{def:projection_base}, consider the map
\[
 \mathcal T(x):=\alpha_0 B+\beta_0(\mathcal G x)^\vartheta
\]
with powers taken coordinatewise. In the maximum norm of the logarithms, its Lipschitz
constant is at most $\vartheta$ by positivity of $\mathcal G$.
Successive iterates thus have summable log differences and
converge to a unique positive fixed point $x_*$. Its maximum
entry is at most $D^4$ for large $D$ by Lemma~\ref{lem:projection_kernel_bound} and
$\|B\|_\infty=O(D^{9/4})$.
For sufficiently small fixed $\epsilon'>0$ and then large $H''$,
\[
 (x_*-H'')_+\le \alpha_0(B-4)_+
                   +\epsilon'\mathcal G(x_*-H'')_+ .
\]
Indeed $\mathcal G x_*\le4L^2 H''+\mathcal G(x_*-H'')_+$
and $\beta_0 z^\vartheta\le\epsilon' z+C_{\epsilon'}$ for $z\ge0$.
Taking $p$ norms, absorbing the second term and using
Lemma~\ref{lem:projection_input_norms} gives $\|(x_*-H'')_+\|_{p,\mu}^p\le C D^2u_s^2$.
\end{proof}

\begin{lemma}[Construction of the initial weights]
\label{lem:projection_initial_weights}
On the block event, initialization satisfies Eq.~\eqref{eq:frozen_projection_weights} and every initial probe meets its budget.
\end{lemma}
\begin{proof}
In Algorithm~\ref{alg:maintain_projection}, start at $x:=\alpha_0 B$ and let $s'$ be the least
nonnegative integer with $\vartheta^{s'}\log D\le1$.
At iteration $j\in[s']$, the probe has input $q$, width $k$ and thresholds $b,y$ as in
Definition~\ref{def:projection_accuracy}, where
\[
 H':=H_{\rm cut}\alpha_0,\qquad
 q:=(x-H')_+,\quad b:=\vartheta^{-(s'-j)/2},\quad
 k:=\lceil C'\log(eD)/b\rceil,\quad y:=1 .
\]
Here the numerical cutoff $H_{\rm cut}\ge16$ is fixed,
and need not use the cutoff from the fixed point bound.
Replace $e_i$ by zero if $e_i\le e^b$ and update
\[
 x_i\ \gets\ \min\{D^6,\alpha_0 B_i+
                       \beta_0(4L^2H'+e_i)^\vartheta\}.
\]
Take $\alpha_0$ large enough that
$\beta_0(4L^2H'+1)^\vartheta\le\alpha_0$.
On good rows the logarithm of the untruncated update differs
from that of $\mathcal T(x)_i$ by at most $C+2b$ with an
absolute constant. Indeed a retained estimate is within a
factor $e^b$ of $(\mathcal G q)_i$ and this variance exceeds
one. A deleted estimate has variance at most $e^{2b}$.
The omitted part of $\mathcal G x$ is at most $4L^2H'$ and
the baseline is at least $\alpha_0$.
On the same rows
\[
 (x_i^{\rm new}-H')_+\le
 \alpha_0(B_i-4)_+ +\beta_0 e^b(\mathcal G q)_i .
\]
This follows by subadditivity, the choice of $H'$ and the
variance lower bound on retained entries. On the other rows
use the $D^6$ cap. Taking norms and iterating bounds the
intermediate $p$ norms by
$C D^{4/p}\exp(O(s'+\sqrt{\log D}))$, since
$\sum_j b=O(\sqrt{\log D})$. The contribution of capped bad
rows is negligible by $A_0$. Here $\|(B-4)_+\|_{p,\mu}^p\le CD^4$ by Lemma~\ref{lem:projection_input_norms} and $u_s=O(D)$ by Lemma~\ref{lem:energy_comparison}.
Thus every next input has $p$th power of its norm at most $D^{4+o(1)}<D^{10}$, ruling out a first failed budget.

For comparison with $x_*$ of Lemma~\ref{lem:projection_fixed_point}, restrict log distance to good rows.
The omitted rows contribute at most
$C D^6 D^{-A_0}$ to each application of $\mathcal G$ by
the row length bounds. Their additive effect on either
logarithm after the update is at most
$C(D^{6-A_0})^\vartheta$ by subadditivity and the positive
baseline. On the restricted set the same log contraction holds.
The upper cap cannot worsen distance to $x_*$. The final
distance is therefore bounded by
\[
 C\vartheta^{s'}\log D+
 C\sum_{j=1}^{s'}\vartheta^{s'-j}(1+\vartheta^{-(s'-j)/2})\le C_1 .
\]
The bound $C_1$ can be fixed before $\alpha_0,\beta_0$ by
increasing the minimum $D$ last.
Take $Z'$ to be the final vector. Its excess bound follows
from that of $x_*$ by enlarging the cutoff and using the cap
on the exceptional rows. Its lower bound holds everywhere.
Since $(\mathcal G x_*)^\vartheta\le x_*/\beta_0$,
comparison on good rows with the same additive error proves
Eq.~\eqref{eq:frozen_projection_weights}, by choosing $\beta_0$
and then $\alpha_0$ sufficiently large.
The sum of the $k$ is $O(\log(eD))$ by geometric summation.
\end{proof}

\begin{definition}[Refresh parameters]
\label{def:projection_levels}
Set $\lambda_0':=1$ and fix $\tau_0^\circ$ large. For $j\ge1$, let $\lambda_j':=\lambda_*/(j+B_*)^2$,
$\tau_j^\circ:=\tau_0^\circ(B_* /(j+B_*))^5$ and $p_j:=\tau_j^\circ/\tau_{j-1}^\circ$.
Choose $B_*$ large and $\lambda_*>0$ small so $p_j>\vartheta$ and $\sum_{j\ge1}\lambda_j'\le1/16$.
Let $J^\circ$ be the least positive $j$ with $e^{\tau_j^\circ T}\le3/2$.
\end{definition}

\begin{definition}[Target at a level]
\label{def:projection_targets}
For $Z'$ of Definition~\ref{def:projection_frozen}, $q\ge0$ and small fixed $c_*>0$, let
\[
 W_i':=(Z_i')^{1/\vartheta},\qquad
 z_i(q):=(\mathcal Gq)_i/W_i',\qquad
 T_j(q)_i:=Z_i'(z_i(q)/c_*)^{p_j}.
\]
\end{definition}

\begin{definition}[Growth and refresh bounds]
\label{def:projection_invariants}
For $0\le j\le J^\circ$ and $0\le b\le T$ require
\begin{align}
 q_j(b')&\le e^{\tau^\circ_j(b'-b)}(q_j(b)+2\lambda_j' Z')
       &&(b<b'\le T),\label{eq:projection_growth}\\
 T_j(q_{j-1}(b))_i&\le q_{ji}(b)+2\lambda_j' Z_i'
       &&(j\ge1,\ i\text{ good}).\label{eq:projection_refresh}
\end{align}
Take $q_j\ge0$ with $q_j(0)=0$ and $q_{J^\circ}\equiv0$. Set $\mathcal R_0:=Z'+\sum_{j=0}^{J^\circ}q_j$.
\end{definition}

\begin{lemma}[Domination on good rows]
\label{lem:projection_domination}
For $Z'$ and $q_j$ satisfying Definitions~\ref{def:projection_frozen} and~\ref{def:projection_invariants}, $\mathcal R_0\le\mathcal R\le2\mathcal R_0$ implies $\mathcal R\ge N$ and the row bound in Eq.~\eqref{eq:projection_weight_requirements} on good rows.
\end{lemma}
\begin{proof}
Let $T_j(q)_i:=Z_i'(z_i(q)/c_*)^{p_j}$ be the target in Definition~\ref{def:projection_targets},
where $p_j:=\tau_j^\circ/\tau_{j-1}^\circ$ as in Definition~\ref{def:projection_levels}.
For a sufficiently large fixed $K_*\ge1$ we have
\[
 C_r J_i\sqrt{2x}\le K_*(N_i+x^\vartheta)\qquad(x\ge0).
\]
Indeed $J_i\le C N_i^{1/8}$, and Young's inequality uses
$x^{4/7}\le1+x^\vartheta$. Choose $c_0'\ge2K_*$ and
$C_z\ge\max\{4K_*,c_0'\}$. Then $K_*N_i\le(Z_i'+q_{0i})/2$.
Choose $c_*$ sufficiently small and then $c_z$ small enough
that for arbitrary $z_j\ge0$,
\[
 K_*(c_z+\sum_{j=0}^{J^\circ-1} z_j)^\vartheta
 \le 1/4+\sum_{j=0}^{J^\circ-1}(z_j/c_*)^{p_{j+1}} .
\]
In fact $1/4$ suffices when the sum is small enough, and
$\sum_j\min\{z_j,z_j^\vartheta\}\ge
\min\{\sum_j z_j,(\sum_j z_j)^\vartheta\}$
by concavity and vanishing at zero.
Substituting $z_j:=z_i(q_j)$ on a good row, multiplying by $Z_i'$
and summing Eq.~\eqref{eq:projection_refresh} gives
\[
 K_*(\mathcal G\mathcal R_0)_i^\vartheta
 \le (1/4+2\sum_{j\ge1}\lambda_j') Z_i'
       +\sum_{j=1}^{J^\circ}q_{ji}.
\]
Since $2\sum_{j\ge1}\lambda_j'\le1/8$, adding $K_* N_i\le(Z_i'+q_{0i})/2$ gives
\[
 C_rJ_i\sqrt{(\mathcal G\mathcal R)_i}\le K_*(N_i+(\mathcal G\mathcal R_0)_i^\vartheta)
 \le (\mathcal R_0)_i\le\mathcal R_i,
\]
where the first step follows by applying the scalar bound at
$x=(\mathcal G\mathcal R_0)_i$, since positivity gives
$\mathcal G\mathcal R\le2\mathcal G\mathcal R_0$.
The second step follows by collecting the coefficients of $Z_i'$ and
$q_{ji}$ in $(\mathcal R_0)_i=Z_i'+\sum_j q_{ji}$.
The last step follows from the hypothesis $\mathcal R_0\le\mathcal R$.

The bound $N\le\mathcal R$ holds on every row by the choice of $c_0',C_z$ and Definition~\ref{def:projection_base}.
\end{proof}

\begin{lemma}[Prediction at level $j$]
\label{lem:projection_forecast}
For $1\le j\le J^\circ$, assume Eqs.~\eqref{eq:frozen_projection_weights} and~\eqref{eq:projection_growth} at level $j-1$. Then $F_i(b):=T_j(q_{j-1}(b))_i$ satisfies $F_i(b')\le e^{\tau_j^\circ(b'-b)}(F_i(b)+\lambda_j'Z_i'/8)$ on good rows for $0\le b<b'\le T$.
\end{lemma}
\begin{proof}
Decrease $c_z$ if necessary so that
$(2\lambda_{j-1}'c_z/c_*)^{p_j}\le\lambda_j'/8$ for all $j\ge1$.
This is possible since $(\lambda_{j-1}')^{p_j}/\lambda_j'$
is bounded, by $1-p_j=O(1/(j+B_*))$.
Apply $\mathcal G$ to Eq.~\eqref{eq:projection_growth} at level $j-1$ and divide row $i$ by $W_i'$. Since $z_i(Z')\le c_z$ on good rows,
\[
 z_i(q_{j-1}(b'))\le e^{\tau^\circ_{j-1}(b'-b)}(z_i(q_{j-1}(b))+2\lambda_{j-1}'c_z).
\]
By subadditivity of the $p_j$ power and $p_j\tau_{j-1}^\circ=\tau_j^\circ$,
\[
 T_j(q_{j-1}(b'))_i
 \le e^{\tau^\circ_j(b'-b)}
      (T_j(q_{j-1}(b))_i+\lambda_j' Z_i'/8).
\]
Here the error term uses the choice of $c_z$.
\end{proof}

\begin{lemma}[Refresh of the levels]
\label{lem:projection_level_update}
On the block event, the updates in Algorithm~\ref{alg:projection_update} satisfy Definition~\ref{def:projection_invariants} up to the first failed budget or input violation.
\end{lemma}
\begin{proof}
Let $Z'$ be the initial weight vector from Lemma~\ref{lem:projection_initial_weights}.
At level zero, $q_0(0)=0$ by Definition~\ref{def:projection_base}.
Lemma~\ref{lem:projection_rise} gives $N_i(b')\le e^{\tau_0^\circ(b'-b)}N_i(b)$ for large $\tau_0^\circ$.
As $c_0'N_i(b)\le q_{0i}(b)+2c_0'B_i$ and $Z'\ge c_0'B$, this proves Eq.~\eqref{eq:projection_growth} at level zero.

Refresh level $j$, $1\le j<J^\circ$, at each positive multiple of
$l_j':=\max\{1,\lfloor\log(3/2)/\tau^\circ_j\rfloor\}$.
At each refresh time $b$ evaluate $q_{j-1}(b)$ after any
refreshes of smaller indices. The probe of Definition~\ref{def:projection_accuracy} has parameters
\[
 \begin{gathered}
 b_j':=\max\{1,\epsilon_0\log(eD)/(j+B_*)^3\},\quad
 k_j':=\lceil C'\log(eD)/b_j'\rceil,\quad
 y_j:=c_*(\lambda_j'/8)^{1/p_j},\\
 q:=q_{j-1}(b),\quad
 \text{logarithmic tolerance }b_j',\quad
 k:=k_j',\qquad y:=e^{-2b_j'}y_j .
 \end{gathered}
\]
Here $\epsilon_0>0$ is sufficiently small and fixed.
With $e_i$ the resulting mean, define
\[
 V_{ij}(b):=
 \begin{cases}
 Z_i'(e^{b_j'}e_i/(c_*W_i'))^{p_j}&e_i>e^{-b_j'}y_j,\\
 0&\text{otherwise}.
 \end{cases}
\]
On good rows each retained entry has variance
$(\mathcal G q)_i>y$, so
$T_j(q)_i\le V_{ij}(b)\le e^{2b_j'p_j}T_j(q)_i$.
For a deleted entry the variance is at most $y_j$, hence
$T_j(q)_i\le\lambda_j' Z_i'/8$.

Initialize $X_{ij}(0):=\lambda_j' Z_i'$.
Between refreshes increase $X_{ij}$ by the factor $e^{\tau^\circ_j}$
per step. At a refresh take the minimum of this prediction and
$\lambda_j'Z_i'+V_{ij}(b)$. In either case impose an upper cap
$D^6 C_{\rm cap}^j+2\lambda_j' Z_i'$ after the operation, and define
\[
 q_{ji}(b):=(X_{ij}(b)-2\lambda_j' Z_i')_+ .
\]
Then Eq.~\eqref{eq:projection_growth} holds everywhere because
$X$ grows at most at its prescribed rate.

Every target $T_j(q_{j-1})_i$ is bounded by $D^6 C_{\rm cap}^j$
for a fixed sufficiently large $C_{\rm cap}$, by induction.
Indeed $\|q_0\|_\infty\le D^6$ and the target is bounded by
$C\max\{1,\|q_{j-1}\|_\infty\}$ by Lemma~\ref{lem:projection_kernel_bound} and
$1-p_j/\vartheta\le0$.
The initial condition, each new minimum candidate and each
cap dominate the target on good rows even after extrapolation.
For the first two use Lemma~\ref{lem:projection_forecast}
from their respective times and the preceding estimate for
$V_{ij}$, and for the cap use the uniform target bound.
Taking their minimum proves Eq.~\eqref{eq:projection_refresh}.
At the last level take $q_{J^\circ}=0$. Lemma~\ref{lem:projection_forecast} from time zero gives $T_{J^\circ}(q_{J^\circ-1}(b))_i\le (3/2)\lambda_{J^\circ}'Z_i'/8$ on good rows since $q_{J^\circ-1}(0)=0$. This proves the final refresh bound, and the growth bound is immediate.
\end{proof}

\begin{lemma}[Probe budgets]
\label{lem:projection_budgets}
On the block event, every refresh before the first input violation meets its budget and $\|\sum_{j=0}^{J^\circ}q_j\|_{p,\mu}^p\le C D^2u_s^2$.
\end{lemma}
\begin{proof}
Consider a prefix up to a proposed probe. Apply Lemma~\ref{lem:projection_level_update} to the levels already computed. For $1\le j<J^\circ$ the gap from the most recent refresh $b_0$ (or zero) to $b$ is at most $l_j'-1$, so $e^{\tau_j^\circ(b-b_0)}\le3/2$.
Thus $q_{ji}(b)>0$ requires an actual refresh and
$V_{ij}(b_0)>\lambda_j' Z_i'/3$.
On good rows this yields
\[
 q_{ji}(b)\le C e^{2b_j'}(\lambda_j')^{-1/p_j}
                    (\mathcal G q_{j-1}(b_0))_i .
\]
Indeed $q_{ji}(b)\le(3/2)V_{ij}(b_0)$, and in the upper
estimate for $V_{ij}$ the quantity
$e^{2b_j'}(\mathcal G q_{j-1}(b_0))_i$ is at least
$c_*(\lambda_j'/3)^{1/p_j}$. This permits replacing its
$p_j$ power by its first power at the stated cost, since
$(Z_i')^{1-p_j/\vartheta}\le1$.
On the exceptional rows use the caps, which are at most
$D^{6+o(1)}$. Their norm contribution is at most $D^{-10}$
for $A_0$ large enough. Taking $p$ norms and using
Lemma~\ref{lem:projection_input_norms} gives
\[
 \max_{b'\le b}\|q_j(b')\|_{p,\mu}
 \le C D^{(1.86+1/100)/p} u_s(b)^{2/p}
       \prod_{i=1}^j(C e^{2b_i'}(\lambda_i')^{-1/p_i}) .
\]
Here we iterated Lemma~\ref{lem:projection_kernel_bound} with the preceding
estimate, absorbing the small additive contributions by taking
each factor at least two. We used $u_s(b')\le D^{1/200}u_s(b)$.
The logarithm of the product is
$O(\epsilon_0\log(eD)+J^\circ\log(eJ^\circ))$.
Since $J^\circ=O(T^{1/5})$ by Definition~\ref{def:projection_levels}, the second term is $o(\log D)$. Taking $\epsilon_0$ small
and summing the norms over the levels gives
$\|\sum_{j=0}^{J^\circ} q_j\|_{p,\mu}^p\le C D^2u_s^2$.
In particular the next probe input has $p$th power of its norm at most $C D^2u_s^2\le C'D^4<D^{10}$ by Lemma~\ref{lem:energy_comparison}. The initial probes meet the same budget by Lemma~\ref{lem:projection_initial_weights}, so a first budget failure is impossible.
\end{proof}

\begin{lemma}[Stored weights]
\label{lem:projection_output}
On the block event the output $\mathcal R$ satisfies Definition~\ref{def:projection_majorant} up to the first input violation.
\end{lemma}
\begin{proof}
At a refresh of level $j$ we can supply its predecessor by
one scan from the last stored $X$ and refresh time, extrapolating
with its cap. For the output store after each refresh at $b_0$,
including initialization, the vector
\[
 q_{ji}^{\rm out}:=
 \min\{D^6C_{\rm cap}^j,
       (e^{\tau^\circ_j(l_j'-1)}X_{ij}(b_0)-2\lambda_j' Z_i')_+\}.
\]
Before the next refresh
$q_j(b)\le q_j^{\rm out}\le(3/2)q_j(b)+\lambda_j' Z'$,
by the formula for the capped extrapolation.
All initial outputs vanish. Maintain their sum by replacing
one vector at each refresh. Add $Z'+q_0$ to obtain $\mathcal R$.
Since $\sum_{j\ge1}\lambda_j'\le1/16$ and the final level is zero,
$\mathcal R_0\le\mathcal R\le2\mathcal R_0$ for $\mathcal R_0$ of Definition~\ref{def:projection_invariants}.
Lemmas~\ref{lem:projection_initial_weights}, \ref{lem:projection_level_update} and~\ref{lem:projection_budgets} give the hypotheses of Lemma~\ref{lem:projection_domination} through the valid prefix. Thus $\mathcal R\ge N$ and the row bound holds on good rows.
The exceptional rows have total $\mu$ weight at most $D^{-A_0}$ by Definition~\ref{def:projection_good}. The construction need not identify them.

For $C'\ge2C''$,
\[
 \|(\mathcal R-C')_+\|_{p,\mu}\le 2\|(Z'-C'')_+\|_{p,\mu}
       +2\|\sum_{j=0}^{J^\circ}q_j\|_{p,\mu}\le C(D^2u_s^2)^{1/p}.
\]
Here the first step uses the upper bound on $\mathcal R$ and the triangle inequality. The second uses Eq.~\eqref{eq:frozen_projection_weights} and Lemma~\ref{lem:projection_budgets}.
\end{proof}

\begin{lemma}[Cost of a block prefix]
\label{lem:projection_prefix}
The first $b$ steps of a block, including initialization, take $O(\log(eD)+b)$ time, even if a check fails.
\end{lemma}
\begin{proof}
The initial probes cost $O(\log(eD))$ by the geometric sum in Lemma~\ref{lem:projection_initialize_time}.
The stored sum in Lemma~\ref{lem:projection_output} needs one scan per refresh.
No scan through the levels is needed at an ordinary step.
Since $l_j'=\Theta((j+B_*)^5)$ and $k_j'=O((j+B_*)^3)$,
the sum of $k_j'/l_j'$ is bounded. The first refresh on
level $j$ is only after $l_j'$ steps. Every prefix of $b$ steps
therefore uses $O(b)$ probes and scans beyond the
$O(\log(eD))$ setup cost. All scalar scheduling for a block
also fits this bound, for instance by precomputing the
refresh lists at their stated indices. The same analysis
A failed check truncates this schedule and adds at most the work of the current step. Each remaining direct test costs $O(1)$ by Lemma~\ref{lem:projection_evaluation}.
\end{proof}

\begin{lemma}[Variation in one step]
\label{lem:projection_variation}
On a completed step of Definition~\ref{def:projection_inputs}, $u_s^+\le C u_s$ and $v_s^+\le v_s+C D^{-5/32}$.
\end{lemma}
\begin{proof}
For a completed step let $r^c$ be the residual after clipping
and restoration, before the final transport. By
Definition~\ref{def:projection_inputs} we have
$\|S_B(r^c)\|_w\le C u_s$ and $\|r^c-r^e\|_w\le C$.
For the second bound, Lemmas~\ref{lem:projection_energy} and~\ref{lem:projection_checks} bound the weighted norm of the update by
$C\sqrt{f^\top\mathsf A f}+t\|s\|_w+C R^{-B'}$.
Clipping cannot increase distance from the old residual and
the restoration has norm $O(m_v)=O(1)$.
Set $\nu_i:=(1+e_i'/w_i)e^{-R_i}$. Here $\nu_i\ge1$ by Definition~\ref{def:projection_inputs}.
Transport divides $r_i^c$ by $\nu_i$ with an additional error
of size $O(l|d_i'|/\nu_i)$. By convexity on the positive branch
$|S_B(r_i^c/\nu_i)|\le|S_B(r_i^c)|/\nu_i$, and
$\sqrt{w_i^+/w_i}/\nu_i\le e^{R_i}\le C$.
The additional error costs at most $C D\|d'\|_w\le C$ in
the new slope norm by the global Lipschitz bound.
Thus $u_s^+\le C u_s$.

The function $S_0$ of Definition~\ref{def:projection_blocks} is convex and nonnegative on the positive half-line. Its Lipschitz constant is $O(D^{-5/32})$ by Lemma~\ref{lem:residual_slope}, since $-1+(3/4)(9/8)=-5/32$.
Applying the transport estimate with $S_0$ at step $j$ gives
\[
 v_s^+\le v_s+C D^{-5/32}
 + C\|R_{\cdot j}\|_w\max_i |S_0(r_i^c)|
 + C D^{-5/32}\|d'\|_w
 \le v_s+C' D^{-5/32}.
\]
Here the first step uses the Lipschitz bound on $S_0$, the
weighted movement estimate and $e^{R_i}-1\le C R_i$, and the
second uses $|r_i^c|\le l$ and Eq.~\eqref{eq:block_motion_bounds}.
\end{proof}

\begin{lemma}[Block count]
\label{lem:projection_restarts}
In a period with $N_{\rm seg}$ new segments, the restart rules of Definition~\ref{def:projection_blocks}
start $O(1+R/\log(eD)+N_{\rm seg})$ blocks on committed steps.
\end{lemma}
\begin{proof}
By Definition~\ref{def:projection_inputs} the period has $O(R)$
steps and $\sum m_v\le C$.
By Lemma~\ref{lem:projection_variation}, the upward variation of $\log v_s$ is $O(R D^{-5/32})$.
Its downward variation is at most this plus $O(\log(eD))$,
since $1\le v_s\le u_s\le C D$ on step inputs.
Similarly the total variation of $\log u_s$ is $O(R)$.
Thus the factor two drops of $v_s$, the range restarts for
$u_s$ and the clipping restarts cost, respectively,
$O(R D^{-5/32}+\log(eD))$, $O(R/\log(eD))$ and $O(D)$ block
starts. The prescribed lengths add $O(1+R/\log(eD))$ starts.
Since $R=D^2$, these counts sum to $O(1+R/\log(eD))$. Each new segment adds at most one further start.
\end{proof}

\begin{lemma}[Time per period]
\label{lem:projection_period_cost}
Projection construction costs $O(R)$ per period of committed steps plus $O(\log(eD))$ per new segment.
\end{lemma}
\begin{proof}
Sum Lemma~\ref{lem:projection_prefix} over the blocks. The committed lengths sum to $O(R)$ by Definition~\ref{def:projection_inputs}. By Lemma~\ref{lem:projection_restarts}, the setup times sum to $O(R+N_{\rm seg}\log(eD))$. A discarded segment incurs the cost of its own prefix.
\end{proof}

\begin{lemma}[Contribution to the force]
\label{lem:projection_force}
Let $u^2:=u_s^2+\|Y_d\|^2$, $C_u:=\sum_i X_iU_iU_i^\top$. If $\max_i\|U_i\|\le2L$, $\|C_u\|_{\op}\le C$ and $tu^2\le C/D$, then $Rt\max_i|U_i^\top Y_d|\le CD/u$ and $Y_d^\top C_uY_d\le Cu^2$.
\end{lemma}
\begin{proof}
The row bound and $\|Y_d\|\le u$ give $Rt\max_i|U_i^\top Y_d|\le 2LRtu\le C D/u$, using $R=D^2$ and the bound on $tu^2$ in the last step.
We have
\[
 \sum_i X_i(U_i^\top Y_d)^2=Y_d^\top C_uY_d\le\|C_u\|_{\op}\|Y_d\|^2\le C u^2,
\]
where the first step follows from $C_u=\sum_i X_i U_i U_i^\top$,
the second step follows from the operator norm inequality, and the last
step follows from $\|C_u\|_{\op}\le C$ and $\|Y_d\|\le u$.
\end{proof}

\begin{lemma}[Success on a block]
\label{lem:projection_success}
On the block event, construction succeeds and clipping passes for all $f^\top\mathsf A f\le c_\eta$ simultaneously until the first input violation, for small enough $c_\eta>0$.
\end{lemma}
\begin{proof}
For the prescribed $B'\ge2$ choose $A_0$ as in Lemma~\ref{lem:projection_uniform_clip}.
Lemmas~\ref{lem:projection_initial_weights} and~\ref{lem:projection_budgets} give passage of all probe budgets.
By Lemma~\ref{lem:projection_output}, the output satisfies Eq.~\eqref{eq:projection_weight_requirements}.
For the truncation of Definition~\ref{def:projection_truncation}, Lemma~\ref{lem:projection_scalar} gives the coefficient checks. Lemma~\ref{lem:projection_uniform_clip} then gives $\|z-z'\|_w\le R^{-B'}$ for every $f$ in the stated ellipsoid. The argument at each input uses only earlier committed motions.
\end{proof}

\begin{lemma}[Projection on a block of steps]
\label{lem:trusted_projection}
For steps in Definition~\ref{def:projection_inputs}, the direct checks certify Definitions~\ref{def:right_inverse_bounds} and~\ref{def:projection_bounds} with the cost and success bounds of Lemmas~\ref{lem:projection_period_cost} and~\ref{lem:projection_success}.
\end{lemma}
\begin{proof}
Let $\mathsf m_i,\rho_i,d_i$ be the coefficients in Definition~\ref{def:projection_coefficients}
and $\mathsf V$ the map in Definition~\ref{def:projection_formula}.
Whenever the direct checks pass, Lemmas~\ref{lem:projection_energy}, \ref{lem:projection_moments} and~\ref{lem:projection_checks} give the right inverse, energy, matrix and clipping bounds independently of the probe outcomes. Under the additional hypotheses of Lemma~\ref{lem:projection_force}, the same $Y_d$ satisfies its force estimates.

For any fixed $A'>0$, Lemma~\ref{lem:projection_block_event} bounds the failure probability by $R^{-A'}$ per block. On the complementary event Lemma~\ref{lem:projection_success} gives simultaneous passage through the valid prefix.

Lemma~\ref{lem:projection_period_cost} gives $O(R)$ construction time per period of committed steps plus $O(\log(eD))$ per new segment. Lemma~\ref{lem:projection_evaluation} gives $O(1)$ time per direct test or application of $\mathsf V$ or its transpose in step coordinates.
\end{proof}

\subsection{An inverse with prescribed trace}
\label{subsec:inverse_prescribed_trace}

\begin{definition}[Gaussian width and norms]
\label{def:gaussian_width}
For a bounded set $\mathcal V$ of vectors write
\[
 r(\mathcal V):=\sup_{v\in\mathcal V}\|v\|,\qquad
 w(\mathcal V):=\E[\sup_{v\in\mathcal V}|g^\top v|],
\]
where $g$ is a standard Gaussian of the appropriate dimension.
For a matrix $T$ write $\|T\|_*$ for its nuclear norm.
We use $\|Y\|_{L^p}:=(\E[|Y|^p])^{1/p}$ for a scalar variable.
\end{definition}

\begin{definition}[Gaussian arrays and normalization]
\label{def:inverse_arrays}
Let $K$ be a positive integer and $D_p$ a fixed real symmetric matrix of order $n$ with
$\|D_p\|_{\op}\le c$ and $\|D_p\|_\F\le c\sqrt K$ for a sufficiently small absolute $c$.
Let $Z$ have $K$ independent standard Gaussian columns in $\R^n$.
Set
\[
 \begin{gathered}
 X:=Z/\sqrt K,\qquad H_X:=X^\top D_p X,\qquad F:=(I-D_p)^{-1},\\
 Q_X:=(\alpha I-H_X)^{-1},\qquad
 \tr[Q_X]=K,\qquad \alpha>\lambda_{\max}(H_X),\qquad
 W_X:=X Q_X X^\top .
 \end{gathered}
\]
For $2\le p\le K$, measure scalar moments by $\|Y\|_{L^p}:=(\E[|Y|^p])^{1/p}$ as in
Definition~\ref{def:gaussian_width}. We may condition on data fixed before the independent arrays are drawn.
\end{definition}

\begin{definition}[Gaussian increments]
\label{def:bilinear_process}
Consider a Gaussian process $G_{u,v}$ linear in
a standard Gaussian array and bilinear in $u,v$, on symmetric
bounded sets $\mathcal U,\mathcal V$. Suppose the standard
deviation of $G_{u,v}-G_{u',v'}$ is at most
$L\|uv^\top-u'(v')^\top\|_\F$ for arbitrary vectors.
\end{definition}

\begin{lemma}[Bilinear form]
\label{lem:gaussian_bilinear}
For the Gaussian process $G_{u,v}$ of Definition~\ref{def:bilinear_process} and $p\ge2$, $\|\sup_{u,v}|G_{u,v}|\|_{L^p}\le CL(r(\mathcal U)w(\mathcal V)+r(\mathcal V)w(\mathcal U)+\sqrt p\,r(\mathcal U)r(\mathcal V))$.
\end{lemma}
\begin{proof}
If $f$ is a continuously differentiable function of a standard Gaussian vector $Z$
with values in a finite dimensional normed space, then
\[
 \|\|f(Z)-\E[f(Z)]\|\|_{L^p}
   \le (\pi_{\rm circ}/2)\|\|\d f(Z)[Z']\|\|_{L^p}
\]
for an independent copy $Z'$. Indeed Jensen bounds the left
side by the corresponding norm of $f(Z)-f(Z')$. Integrate the
derivative on $Z\cos x+Z'\sin x$ for $0\le x\le\pi_{\rm circ}/2$
and apply Minkowski. The vector and its tangent at each $x$ are
independent standard Gaussians. The smooth functions used below
and their first derivatives have polynomial growth in each fixed
dimension. For a scalar function this bound gives
$C\sqrt p\|\|\nabla f(Z)\|\|_{L^p}$ by the Gaussian moment
bound. For a Lipschitz function it gives $C\sqrt p$ times
the Lipschitz constant by smoothing with an independent Gaussian
of variance tending to zero.

We also use the following comparison. For finite centered
Gaussian families $(A_i),(B_i)$ with
$\E[(A_i-A_j)^2]\le\E[(B_i-B_j)^2]$ for every pair,
$\E[\max_i A_i]\le\E[\max_i B_i]$.
For a proof take the families independent, and apply
$f(x):=\log(\sum_i e^{\lambda x_i})/\lambda$ to
$x:=\sqrt{1-t}A+\sqrt t B$ for $0<t<1$ and $\lambda>0$.
With $p_i:=e^{\lambda x_i}/\sum_j e^{\lambda x_j}$,
\[
 \frac{\d}{\d t}\E[f(x)]
 =\frac\lambda4\sum_{i,j}\E[p_i p_j]
       (\E[(B_i-B_j)^2]-\E[(A_i-A_j)^2])\ge0,
\]
where the first step follows from Gaussian integration by parts with
$\nabla^2 f=\lambda(\diag(p)-pp^\top)$. The second step follows from
the increment comparison since $p_i p_j\ge0$.
Use continuity at the endpoints and let $\lambda$
tend to infinity. For bounded sets below take increasing finite
subsets dense in their closures and use continuity.

Apply this comparison to the Gaussian process $G_{u,v}$ of Definition~\ref{def:bilinear_process}. Then
\[
 \|\sup_{u,v}|G_{u,v}|\|_{L^p}
 \le C L(r(\mathcal U)w(\mathcal V)+r(\mathcal V)w(\mathcal U)
                       +\sqrt p\,r(\mathcal U)r(\mathcal V)).
\]
To see the mean bound, compare with
$\sqrt2 L(r(\mathcal V)g^\top u+r(\mathcal U)(g')^\top v)$
for independent standard Gaussians. The increment bound follows
by expanding the difference of the two outer products through
$u'v^\top$. The Lipschitz constant of the supremum in the
generating Gaussian is at most $L r(\mathcal U)r(\mathcal V)$,
by also comparing with zero. Apply the rotation estimate.
We may always replace either set by its union with its negative.
\end{proof}

\begin{lemma}[Gaussian images]
\label{lem:gaussian_radius}
For $X:=Z/\sqrt K$ of Definition~\ref{def:inverse_arrays}, $2\le q\le C_1 K$ and fixed bounded $\mathcal V$, $\|r(X^\top\mathcal V)\|_{L^q}\le C(r(\mathcal V)+w(\mathcal V)/\sqrt K)$ and $\|w(X^\top\mathcal V)\|_{L^q}\le Cw(\mathcal V)$ for fixed $C_1$.
\end{lemma}
\begin{proof}
For the radius apply Lemma~\ref{lem:gaussian_bilinear} to
$v^\top X u$ on the unit ball in $\R^K$ and $\mathcal V$.
For the width first condition on a standard Gaussian $g$ of
dimension $K$. Since $Xg$ then has covariance $\|g\|^2 I/K$,
the mean width is at most $w(\mathcal V)$. Its Lipschitz constant
in $Z$ is at most $r(\mathcal V)/\sqrt K$ by Cauchy--Schwarz in $g$.
Apply the rotation estimate and $w(\mathcal V)\ge c r(\mathcal V)$.
For the first estimate the unit ball has radius one and width at most $\sqrt K$.
\end{proof}

\begin{lemma}[Gaussian columns]
\label{lem:gaussian_columns}
Fix $P$ and take $X,q$ as in Lemma~\ref{lem:gaussian_radius}. Then $\|\|X^\top P\|_{\op}\|_{L^q}\le C(\|P\|_{\op}+\|P\|_\F/\sqrt K)$ and $\|\|X^\top P\|_\F\|_{L^q}\le C\|P\|_\F$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:gaussian_radius}.
For the operator norm take the image of a unit ball by $P$,
whose width is at most $\|P\|_\F$. For the Frobenius estimate
apply Minkowski to the squared column norms and use the radius
estimate on singletons. We will also use
$w(B\mathcal V)\le\|B\|_{\op} w(\mathcal V)$, by the Gaussian
comparison on the symmetrized set.
\end{proof}

\begin{lemma}[Gaussian cross products]
\label{lem:gaussian_cross}
For fixed square $T$, independent copies $X_1,X_2$ of $X$ and $q$ as in Lemma~\ref{lem:gaussian_radius}, $\|X_1^\top T X_2\|_\F$ and $\|X^\top T X-\tr[T]I/K\|_\F$ have $L^q$ norms at most $C\|T\|_\F$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:gaussian_columns} twice.
For the first bound condition on $X_2$, apply the Frobenius
estimate to $TX_2$, then apply it to $T^\top$. For the second
subtract an independent copy by Jensen. Rotating the two
arrays by $\pi_{\rm circ}/4$ gives the sum
$X_1^\top T X_2+X_2^\top T X_1$ up to sign.
\end{proof}

\begin{lemma}[Trace parameter]
\label{lem:inverse_parameter}
For symmetric $H$ of order $K$, $\tr[(\alpha I-H)^{-1}]=K$ has a unique root above $\lambda_{\max}(H)$, in $[1+\lambda_{\min}(H),1+\lambda_{\max}(H)]$. Scalar shifts preserve the inverse.
\end{lemma}
\begin{proof}
For a symmetric $H$ of order $K$ the function
$\tr[(\alpha I-H)^{-1}]$ decreases strictly from infinity
to zero on $\alpha>\lambda_{\max}(H)$. The solution at value
$K$ lies between $1+\lambda_{\min}(H)$ and $1+\lambda_{\max}(H)$.
Adding a scalar matrix to $H$ translates $\alpha$ by the same
scalar and leaves the inverse unchanged.
\end{proof}

\begin{lemma}[Gaussian compression]
\label{lem:inverse_event}
Let $H_X:=X^\top D_pX$ as in Definition~\ref{def:inverse_arrays}. Except with probability $e^{-c'K}$ for an absolute $c'>0$, we have $\|H_X-\tr[D_p]I/K\|_{\op}\le1/16$.
\end{lemma}
\begin{proof}
Let $X:=Z/\sqrt K$ and $H_X:=X^\top D_pX$ as in Definition~\ref{def:inverse_arrays}.
Except with probability $e^{-c'K}$ we have
\[
 \|H_X-\tr[D_p] I/K\|_{\op}\le1/16 .
\]
Indeed for any unit $b$ the quadratic form in this matrix is
distributed as $\sum_j d_j(g_j^2-1)/K$ for eigenvalues $d_j$
of $D_p$ and independent standard normals $g_j$.
For $|z|\|D_p\|_{\op}\le1/4$, the log moment at $z$ of the
unscaled sum is at most $C z^2\|D_p\|_\F^2$ by
$-z d_j-\log(1-2z d_j)/2\le C z^2 d_j^2$.
Exponential Markov with $|z|$ a sufficiently large fixed constant
and then $c$ small gives failure at most $2e^{-10K}$ at
threshold $1/32$ for the scaled form. Use a $1/4$-net of
size at most $9^K$ and approximation of a maximizing vector.
Such a net is obtained by a maximal separated set and volume
comparison of disjoint balls of radius $1/8$.
\end{proof}

\begin{lemma}[Mean of the inverse]
\label{lem:inverse_mean}
For $W_X:=XQ_XX^\top$ and $F:=(I-D_p)^{-1}$ as in Definition~\ref{def:inverse_arrays}, $\|\E[W_X]-F\|_{\op}\le C/K$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:inverse_parameter} to $H_X$ on the event of Lemma~\ref{lem:inverse_event}.
On this event $\|Q_X\|_{\op}\le2$. Always $0\prec Q_X\preceq K I$
by its trace, so all fixed moments of its norm are bounded by
constants. In the following calculation write $Q:=Q_X$.
We have
\[
 \d Q=Q(\d H_X-\d\alpha I)Q,\qquad
 \d\alpha=\tr[Q^2\d H_X]/\tr[Q^2],
\]
where the first equation follows by differentiating
$(\alpha I-H_X)Q=I$, and the second by setting $\tr[\d Q]=0$
and using cyclicity of the trace.
The solution is smooth by the nonzero derivative of the scalar
trace equation. These formulas with $\tr[Q^2]\ge K$ justify
integration by parts since the first derivatives have polynomial
growth. For indices $i,j$ we obtain
\[
 \begin{aligned}
 \E[(W_X)_{ij}]
 &=\frac1K\sum_{a=1}^K
       \E[\frac{\partial (XQ)_{ja}}{\partial X_{ia}}]\\
 &=I_{ij}+\E[(D_p W_X)_{ij}]\\
 &\quad+\frac1K\E[(D_p XQ^2X^\top)_{ij}
              -2(D_p XQ^4X^\top)_{ij}/\tr[Q^2]],
 \end{aligned}
\]
where the first step is Gaussian integration by parts in
$X_{ia}$ of variance $1/K$, and the second step differentiates
the product. In detail, the derivative of $X$ gives $I_{ij}$
by $\tr[Q]=K$. The two terms from $\d H_X$ give $D_pW_X$
and $D_pXQ^2X^\top/K$. The scalar term uses
$\partial\alpha/\partial X_{ia}=2(D_p XQ^2)_{ia}/\tr[Q^2]$
paired with $-(XQ^2)_{ja}$.

For any fixed unit $v$ the fourth moment of $\|X^\top v\|$
is bounded. Hence testing against $v$ and using Cauchy--Schwarz
with the fixed moments of $\|Q\|_{\op}$ shows that
$\E[XQ^2X^\top]$ and $\E[XQ^4 X^\top/\tr[Q^2]]$ have bounded
operator norm. Multiply the preceding identity by $F$ on the
left after collecting the terms involving $\E[W_X]$ to get
$\|\E[W_X]-F\|_{\op}\le C/K$.
\end{proof}

\begin{definition}[Auxiliary inverse]
\label{def:aux_inverse}
For a continuously differentiable $J_X=J(H_X)$, require $0\prec J_X\preceq2I$, $\tr[J_X]=K$ and $\|\d J_X\|_\F\le C\|\d H_X\|_\F$. Set $W_X^\circ:=XJ_XX^\top$.
\end{definition}

\begin{lemma}[Smooth inverse]
\label{lem:inverse_smooth}
For $Q_X:=(\alpha I-H_X)^{-1}$ as in Definition~\ref{def:inverse_arrays}, there is a map $J_X$ satisfying Definition~\ref{def:aux_inverse} with $\Pr[J_X\ne Q_X]\le e^{-c'K}$ for absolute $c'>0$.
\end{lemma}
\begin{proof}
Set $H_c:=H_X-\tr[H_X]I/K$. Choose a smooth scalar function
$\psi$ equal to the identity on $[-1/8,1/8]$, with $|\psi|\le1/4$
and $|\psi'|\le1$. For example, integrate from zero a smooth
cutoff of $[-1/8,1/8]$ supported in $[-1/4,1/4]$.
Set $H_b:=\psi(H_c)$ and use the same trace equation with $H_b$
to define $J_X$ with parameter $\alpha_b$. By Lemma~\ref{lem:inverse_parameter}, $\alpha_b\ge 1+\lambda_{\min}(H_b)$,
so $\alpha_b I-H_b\succeq I/2$. Thus $0\prec J_X\preceq2I$
and $\tr[J_X]=K$. On the event of Lemma~\ref{lem:inverse_event}, centering gives
$\|H_c\|_{\op}\le1/8$, so $H_b=H_c$ and $J_X=Q_X$ by Lemma~\ref{lem:inverse_parameter}.
Hence $\Pr[J_X\ne Q_X]\le e^{-c'K}$.

In an eigenbasis of $H_c$ with eigenvalues $x_i$, the
derivative of $\psi$ multiplies entry $i,j$ of the perturbation
by $(\psi(x_i)-\psi(x_j))/(x_i-x_j)$, interpreted as
$\psi'(x_i)$ at equality. Indeed write the difference of the two
matrix values in the eigenbases of the two arguments on the
left and right. Each entry is exactly the corresponding divided
difference times the entry of the difference of arguments.
Pass to a convergent subsequence of the two bases as the
perturbation tends to zero. Continuity of the divided difference,
including on the diagonal, gives the stated derivative
independently of the limiting bases. The same argument with a
convergent sequence of base points gives its continuity. This gives
$\|\d H_b\|_\F\le\|\d H_X\|_\F$ since centering is an orthogonal
projection. The trace equation has nonzero derivative in $\alpha_b$,
so $J_X$ is continuously differentiable and
\[
 \d J_X=J_X(\d H_b-\d\alpha_b I)J_X,\qquad
 |\d\alpha_b|\le \frac{\|J_X^2\|_\F}{\tr[J_X^2]}\|\d H_b\|_\F
     \le\frac4{\sqrt K}\|\d H_b\|_\F ,
\]
where the first inequality follows from Cauchy--Schwarz in the
differentiated trace equation and the second follows from
$\|J_X\|_{\op}\le2$ and $\tr[J_X^2]\ge K$.
Thus $\|\d J_X\|_\F\le 4(\|\d H_b\|_\F+\sqrt K|\d\alpha_b|)
\le 20\|\d H_X\|_\F$.
\end{proof}

\begin{lemma}[Normalized inverse]
\label{lem:normalized_inverse}
For $J_X$ of Lemma~\ref{lem:inverse_smooth}, the corresponding $W_X^\circ$ of Definition~\ref{def:aux_inverse} satisfies $\|\E[W_X^\circ]-F\|_{\op}\le C/K$.
\end{lemma}
\begin{proof}
Take $J_X$ from Lemma~\ref{lem:inverse_smooth}.
For any fixed unit vector $v$,
\[
 \begin{aligned}
 |v^\top\E[W_X^\circ-W_X]v|
 &\le (K+2)\E[\|X^\top v\|^2{\bf1}_{\{J_X\ne Q_X\}}]\\
 &\le (K+2)(\E[\|X^\top v\|^4])^{1/2}\Pr[J_X\ne Q_X]^{1/2}\\
 &\le CK e^{-c'K/2},
 \end{aligned}
\]
where the first step uses the operator bounds on $J_X,Q_X$,
the second step follows from Cauchy--Schwarz, and the third step
uses the fourth moment bound and the disagreement probability. Taking the supremum
over $v$ gives $\|\E[W_X^\circ-W_X]\|_{\op}\le C/K$.
The triangle inequality and Lemma~\ref{lem:inverse_mean} give $\|\E[W_X^\circ]-F\|_{\op}\le C/K$.
\end{proof}

\begin{definition}[Width parameters]
\label{def:width_parameters}
Let $W_X^\circ,F$ be as in Lemma~\ref{lem:normalized_inverse}. Fix $2\le p\le K$, a matrix $P$ with $n$ rows and a bounded set $\mathcal V\subset\R^n$. Set $a:=\|P\|_{\op}$, $b:=\|P\|_\F$, $w:=w(\mathcal V)$ and $r:=r(\mathcal V)$.
\end{definition}

\begin{lemma}[Width estimate]
\label{lem:inverse_width}
For $P,\mathcal V,p$ as in Definition~\ref{def:width_parameters}, $\|\sup_{v\in\mathcal V}\|P^\top(W_X^\circ-F)v\|\|_{L^p}\le C(aw+(b+\sqrt p\,a)r)/\sqrt K+Cbw/K$. The last term is dispensable for $b\le C_0\sqrt K a$.
\end{lemma}
\begin{proof}
Write $\mathcal U$ for the image under $P$ of the unit ball.
Use the Gaussian estimates of Lemmas~\ref{lem:gaussian_bilinear}--\ref{lem:gaussian_cross}.
We apply the rotation estimate to the seminorm
$\sup_{u\in\mathcal U,v\in\mathcal V}|u^\top Bv|$ of a matrix
$B$. The same proof applies to seminorms, by passing to the
quotient. Conditional on $X$, differentiate in the direction
$X':=Z'/\sqrt K$. Then
\[
 \d W_X^\circ=X'J_X X^\top+XJ_X(X')^\top+X(\d J_X)X^\top .
\]
For the first term apply Lemma~\ref{lem:gaussian_bilinear}
to $\mathcal U,J_X X^\top\mathcal V$ with $L=1/\sqrt K$.
For the second term interchange $\mathcal U,\mathcal V$.

For the third term, conditionally on $X$, the map from $Z'$
to $\d J_X$ is linear with Frobenius operator norm at most
$C\|D_p X\|_{\op}/\sqrt K$, by the differential bound and
$\d H_X=(X')^\top D_p X+X^\top D_p X'$.
Thus for every fixed $B$ of order $K$ the conditional standard
deviation of $\tr[B^\top\d J_X]$ is at most
$C\|B\|_\F\|D_p X\|_{\op}/\sqrt K$, by duality for this map.
Taking $B$ a difference of outer products verifies the
increment condition of Lemma~\ref{lem:gaussian_bilinear}
on $X^\top\mathcal U,X^\top\mathcal V$. This argument needs
only the Frobenius derivative bound.

For any set $\mathcal T$ define
$r_1(\mathcal T):=r(\mathcal T)+w(\mathcal T)/\sqrt K$.
Taking the $L^p$ norm of these conditional bounds gives at most
\[
 \frac C{\sqrt K}
 (r_1(\mathcal U)w(\mathcal V)+r_1(\mathcal V)w(\mathcal U)
           +\sqrt p\, r_1(\mathcal U)r_1(\mathcal V)).
\]
Indeed $\|\|D_p X\|_{\op}\|_{L^{3p}}\le C$ by
Lemma~\ref{lem:gaussian_columns}. Apply Lemma~\ref{lem:gaussian_radius} to both sets at order $3p$, use
$\|J_X\|_{\op}\le2$ for the conditional widths and radii,
and use Hölder for each product. Expand $r_1$, use $p\le K$,
$r(\mathcal U)=\|P\|_{\op}$ and $w(\mathcal U)\le\|P\|_\F$.
This proves the asserted width estimate after including the
bias $C\|P\|_{\op} r(\mathcal V)/K$. The extra product of
widths contributes $C\|P\|_\F w(\mathcal V)/K$, absorbed in
the first term when $b\le C_0\sqrt K a$ for fixed $C_0$, in particular for rank at most $K$.
\end{proof}

\begin{lemma}[Trace bound]
\label{lem:inverse_trace}
For $W_X^\circ$ of Lemma~\ref{lem:normalized_inverse}, fixed $T\in\R^{n\times n}$ and $2\le p\le K$, $\|\tr[T(W_X^\circ-\E[W_X^\circ])]\|_{L^p}\le C\sqrt{p/K}\|T\|_\F$.
\end{lemma}
\begin{proof}
Use the Gaussian estimates of Lemmas~\ref{lem:gaussian_bilinear}--\ref{lem:gaussian_cross}.
We may symmetrize $T$. For $f(Z):=\tr[T W_X^\circ]$ we have
\[
 \|\nabla f(Z)\|_\F
 \le \frac C{\sqrt K}
   (\|T X\|_\F+\|D_p X\|_{\op}\|X^\top T X-\tr[T] I/K\|_\F).
\]
Indeed the first two terms of $\d W_X^\circ$ in the proof of Lemma~\ref{lem:inverse_width} use
$\|J_X\|_{\op}\le2$, and the third can use the centered
matrix since $\tr[\d J_X]=0$. The differential bound on $J_X$
gives the coefficient of this last norm. Taking the $L^p$ norm
and using Lemmas~\ref{lem:gaussian_columns} and~\ref{lem:gaussian_cross} at order $2p$ bounds
it by $C\|T\|_\F/\sqrt K$. The rotation estimate for a scalar
function proves the centered trace assertion. In particular,
the bias and the centered bound with $p=2$ give
\[
 |\E[u^\top(W_X^\circ-F)u]|\le C\|u\|^2/K,\qquad
 \E[(u^\top(W_X^\circ-F)u)^2]\le C\|u\|^4/K
\]
for each fixed $u$. For $K=1$ the second bound follows directly
from $J_X=I$ and the fourth Gaussian moment.
\end{proof}

\begin{definition}[Functions of quadratic forms]
\label{def:inverse_sum}
For a finite list of vectors $u_i$, scalars $b_i$ and functions
$f_i$ of Lipschitz constant at most one, define
\[
 C_b:=\sum_i |b_i|u_i u_i^\top,\qquad
 Y:=\sum_i b_i f_i(u_i^\top W_X^\circ u_i).
\]Let $B:=\|C_b\|_\F+\tr[C_b]/\sqrt K$.
\end{definition}

\begin{lemma}[Nonlinear moments]
\label{lem:inverse_nonlinear}
For $2\le p\le K$ and $Y,B$ of Definition~\ref{def:inverse_sum}, $\|Y-\E Y\|_{L^p}\le C\sqrt{p/K}B$ and $\|\sum_i|b_i||u_i^\top(W_X^\circ-F)u_i|\|_{L^p}\le CB$.
\end{lemma}
\begin{proof}
Use the Gaussian bounds of Lemmas~\ref{lem:gaussian_bilinear}--\ref{lem:gaussian_cross}
and the two individual estimates in the proof of Lemma~\ref{lem:inverse_trace}.
For the nonlinear sum first take smooth $f_i$ and set
\[
 t_i:=b_i f_i'(u_i^\top W_X^\circ u_i),\qquad
 T_Z:=\sum_i t_i u_i u_i^\top .
\]
The derivative of $Y$ is $\tr[T_Z \d W_X^\circ]$. Use the
same gradient estimate, now keeping $X^\top T_Z X$ uncentered.
Although $T_Z$ depends on $Z$, the bounds
\[
 \|T_Z X\|_\F^2\le\|C_b\|_\F\|X^\top C_b X\|_\F,\qquad
 \|X^\top T_Z X\|_\F\le\|X^\top C_b X\|_\F
\]
hold pointwise. For the first expand the square and apply
Cauchy--Schwarz to the products
$(u_i^\top u_j)(u_i^\top XX^\top u_j)$ with weights
$|b_i b_j|$. For the second the products are
$(u_i^\top XX^\top u_j)^2\ge0$, and $|t_i|\le|b_i|$.
By Lemma~\ref{lem:gaussian_cross},
\[
 \|\|X^\top C_b X\|_\F\|_{L^{2p}}
 \le C\|C_b\|_\F+\tr[C_b]/\sqrt K .
\]
The scalar rotation estimate and Hölder now give the claimed
centered bound for $Y$. Smoothing each $f_i$ and taking a
limit proves the Lipschitz version. The individual quadratic
form estimates bound the mean of the sum of absolute errors by
$C\tr[C_b]/\sqrt K$. Apply the centered bound to the absolute
values to obtain the second assertion.
\end{proof}

\begin{lemma}[Nonlinear bias]
\label{lem:inverse_bias}
For the functions $f_i$ and sum $Y$ of Definition~\ref{def:inverse_sum}, if $|f_i''|\le1$, then $|\E Y-\sum_i b_i f_i(u_i^\top F u_i)|\le (C/K)\sum_i|b_i|(\|u_i\|^2+\|u_i\|^4)$.
\end{lemma}
\begin{proof}
Expand at $u_i^\top F u_i$. Lemma~\ref{lem:inverse_trace} bounds the mean linear error by $C\|u_i\|^2/K$ and the second moment of the increment by $C\|u_i\|^4/K$. Multiply by $|b_i|$ and sum.
\end{proof}

\begin{definition}[Product trace]
\label{def:product_trace}
For fixed $j\ge1$ take independent copies $X_0,\ldots,X_j$. Take fixed
matrices $B_1,\ldots,B_j,C_0'$ of order $n$ with
$\|B_i\|_{\op}\le\tau$, $\|B_i\|_\F\le\tau\sqrt S$ and
$1\le S\le K$. Set $\Phi(V):=\tr[C_0'V_0 B_1 V_1\cdots B_j V_j]$, with $\Phi(F)$ using $F$ in all positions.
\end{definition}

\begin{lemma}[Product traces]
\label{lem:inverse_product}
For the trace $\Phi$ of Definition~\ref{def:product_trace}, for $2\le p\le K$ and $V_i:=W_{X_i}^\circ$, $\|\Phi(V)-\Phi(F)\|_{L^p}\le C_j\|C_0'\|_\F\tau^j(\sqrt{p/K}+\sqrt S/K)$.
\end{lemma}
\begin{proof}
Use the Gaussian estimates of Lemmas~\ref{lem:gaussian_bilinear}--\ref{lem:gaussian_cross}
and the trace bound of Lemma~\ref{lem:inverse_trace}.
Starting with the deterministic product, insert the random
matrices from left to right. Define $U_0:=C_0'$ and
$U_i:=U_{i-1} W_{X_{i-1}}^\circ B_i$ for $1\le i\le j$.
For $i\ge1$,
\[
 \|U_i\|_\F\le2\|U_{i-1} X_{i-1}\|_\F
                           \|X_{i-1}^\top B_i\|_{\op},\qquad
 \|U_i\|_*\le2\|U_{i-1} X_{i-1}\|_\F
                           \|X_{i-1}^\top B_i\|_\F .
\]
The first bound is submultiplicativity and the second follows
by testing against an arbitrary contraction and applying
Frobenius Cauchy--Schwarz. Conditional on $U_{i-1}$ the next
array is independent. Use Lemma~\ref{lem:gaussian_columns}
at order $2p$ and Hölder, then iterate to obtain
\[
 \|\|U_i\|_\F\|_{L^p}
      +\|\|U_i\|_*\|_{L^p}/\sqrt S
          \le C_i\|C_0'\|_\F\tau^i .
\]
Here $\|B_i\|_\F/\sqrt K\le\tau$. Define $T_j:=U_j$
and $T_i:=B_{i+1}F\cdots B_j F U_i$ for $0\le i<j$.
The change at position $i$ is $\tr[T_i(W_{X_i}^\circ-F)]$
by cyclic invariance of the trace. The preceding bounds and $\|F\|_{\op}\le2$ give
\[
 \|\|T_i\|_\F\|_{L^p}
       +\|\|T_i\|_*\|_{L^p}/\sqrt S
             \le C_j\|C_0'\|_\F\tau^j .
\]
At $i=0$ use $\|B_1\|_\F$ on one side and $\|C_0'\|_\F$
on the other in the nuclear estimate. Conditional on $T_i$,
the centered trace bound gives $C\sqrt{p/K}\|T_i\|_\F$
and the bias costs $C\|T_i\|_*/K$ by nuclear and operator norm duality. Take $L^p$ norms and
sum over the fixed number of positions.
\end{proof}

\begin{lemma}[
Small inverse]
\label{lem:inverse_bisection}
On the event of Lemma~\ref{lem:inverse_event}, $Q_X$ is computable from $H_X$ to operator error $K^{-A_*}$ in $\poly(K)$ work and $\poly(\log(2K))$ depth for fixed $A_*>0$.
\end{lemma}
\begin{proof}
Set $H_c:=H_X-\tr[H_X]I/K$ as in the proof of
Lemma~\ref{lem:inverse_smooth}.
Use $H_c$ in the trace equation. Check
$\tr[H_c^{2K}]\le(1/4)^{2K}$ by parallel matrix products.
The check passes when $\|H_c\|_{\op}\le1/8$ and implies
$\|H_c\|_{\op}\le1/4$. Abort if the check fails.
Otherwise bisect the scalar equation on $[1/2,3/2]$.
Throughout this interval the shifted inverse has norm at most
four and the normalized trace has derivative of magnitude at
least $(7/4)^{-2}$. A geometric series in $H_c/\alpha$ of length
$O_{A_*}(\log(2K))$ gives any prescribed inverse polynomial
accuracy uniformly on the interval. If the computed normalized
trace is within twice the error tolerance of one, use this
point. Otherwise its side of one is correct. With sufficiently
small tolerance, $O_{A_*}(\log(2K))$ bisections give the
specified operator error by the derivative bounds.
The procedure uses only the centered input and so is unchanged
by any scalar shift of $H_X$. The map from the centered input
to the exact small inverse is Frobenius Lipschitz on the
operator ball of radius $1/4$, by the same differentiated trace
equation used for $J_X$.
\end{proof}

\begin{lemma}[Numerical trace]
\label{lem:inverse_computation}
Given the small cross products in Lemma~\ref{lem:inverse_product}, the costs of Lemma~\ref{lem:inverse_bisection} suffice for trace error $K^{-A_*}\|C_0'\|_\F\tau^j$ except with probability $e^{-\Omega(K)}$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:inverse_bisection} for each inverse.
For the product trace, the short factors between the inverses
are $X_{i-1}^\top B_i X_i$ and $X_j^\top C_0' X_0$.
By Lemma~\ref{lem:gaussian_cross} at order $K$,
their Frobenius norms are at most $C_j\tau\sqrt S$ and
$C_j\|C_0'\|_\F$ respectively, except with probability
$e^{-\Omega(K)}$. Thus taking a larger fixed exponent for
the inverse accuracy bounds the numerical error of this trace
by $K^{-A_*}\|C_0'\|_\F\tau^j$ by telescoping the small factors.
All products, sums, checks and bisections have the asserted costs.
To use the estimates for the actual inverses, first apply
the moment estimates to the auxiliary matrices and then add the
probability that any one of them differs from the actual matrix.
\end{proof}

\subsection{Sampling a correction to the direction}
\label{subsec:sample_direction_correction}

\begin{definition}[Directional tests]
\label{def:direction_tests}
Let $u^2:=1+\|s\|_w^2+\|Y_d\|^2$, $J_L:=u^2 I/D$ and
$b_L^2:=b_X^\top J_L b_X$. For $B_H:=U_H^\top M^{1/2}b_X$,
a proposed $\widehat B_H$ and a sufficiently large constant $C'$,
the tests are
\[
\begin{aligned}
 b_X^\top\mathsf A b_X/D&\le C'(b_L^2+\|B_H\|^2)+R^{-10}.\\
 \|M^{1/2}U_H\widehat B_H\|&\le C'u\|\widehat B_H\|+R^{-10}.
\end{aligned}
\]
\end{definition}

\begin{definition}[Correction bounds]
\label{def:correction_quality}
With $\Gamma$ of Definition~\ref{def:public_cells}, set $Q:=\Gamma^{-1}U_H/u$. Require
\[
 \begin{gathered}
 \mathsf A/D\preceq C(J_L+M^{1/2}U_H U_H^\top M^{1/2}),\\
 \|Q\|_{\op}\le C,\qquad \|Q\|_\F^2\le C D,\qquad
 \tr[(QQ^\top)^{4/3}]\le C D^{2/3}.
 \end{gathered}
\]
\end{definition}

\begin{lemma}[Sampled correction]
\label{lem:sampled_correction}
For fixed $A_*>0$ under Lemmas~\ref{lem:public_frame} and~\ref{lem:trusted_projection}, the width-$O(R)$ sample $M U_H$ meets Definitions~\ref{def:direction_tests}--\ref{def:correction_quality} except with probability $m^{-A_*}$.
\end{lemma}
\begin{proof}
Use $\mathsf m_i,d_i$ from Lemma~\ref{lem:trusted_projection}
and define
\[
 d_i':=\mathsf m_i d_i/u^2,\qquad
 B':=\sum_i d_i',\qquad T:=(\mathsf A-I)/u^2 .
\]
We have
\[
 T=\sum_i d_i' u_i'(u_i')^\top,\qquad
 B'+\tr[T]+\tr[T^{4/3}]\le C D^2,\qquad \|T\|_{\op}\le C D,
\]
where the equation follows from the expansion of $\mathsf A-I$.
The scalar check in Definition~\ref{def:projection_coefficients}
gives $B'\le CD^2$, hence $\tr[T]\le4L^2B'$ by the row bound.
The remaining bounds follow by scaling the estimates of
Lemma~\ref{lem:projection_moments}, since $u\ge u_s\ge1$.
If $B'=0$ use a zero matrix. Otherwise draw $p':=\lceil C''D^6\rceil$
independent indices with probabilities $d_i'/B'$. Form $V_0$
with corresponding columns $\sqrt{B'/p'}a_i/k_i$ and write
$V_1:=M^{-1/2}V_0$.
We have $\E[V_1 V_1^\top]=T$ and
$\|V_1\|_\F^2\le C D^2$.
Each summand has Frobenius norm at most $C D^2/p'$, so
\[
 \E[\|V_1V_1^\top-T\|_\F]\le C D^2/\sqrt{p'},\qquad
 \Pr[\|V_1V_1^\top-T\|_\F>.01]\le e^{-c C'' D^2}.
\]
The first estimate follows by expanding the second moment,
and the second follows by revealing the indices in order as in
Lemma~\ref{lem:frame_sampling_error}. Increase $C''$ to obtain the desired
failure exponent.

Independently take $Z$ of size $p'$ by $k'$ with independent
$N(0,1/k')$ entries, $k':=\lceil C'D^2\rceil$. Write
$B:=V_1 Z$, $V':=(I+T)^{-1/2}V_1$.
On the preceding event $\|V'\|_{\op}\le2$ and
$\|V'\|_\F\le C D$. By Lemma~\ref{lem:inverse_width}
with $D_p=0$, $P=(V')^\top$ and $\mathcal V$ the image of
the unit ball by $(V')^\top$, the $L^{c k'}$ norm of
$\|V'(ZZ^\top-I)(V')^\top\|_{\op}$ is at most
$C(D/\sqrt{k'}+\sqrt c+D^2/k')$. Here use
$w(\mathcal V)\le\|V'\|_\F$. Take $c$ small then $C'$ large
and apply Markov. Except with probability $e^{-\Omega(k')}$,
\[
 -.2(I+T)\preceq BB^\top-T\preceq .2(I+T),
\]
where both bounds follow by conjugating the normalized error by
$(I+T)^{1/2}$. Indeed, the sampling error is at most $.01$ in operator
norm, and the Gaussian projection contributes at most $.19$ in the
normalized coordinates.
In particular $T\preceq C(I+BB^\top)$. The nonzero eigenvalues
of $BB^\top$ are bounded by $C(1+\lambda_j(T))$ in decreasing
order. Summing their first and $4/3$ powers over at most $k'$
terms gives $O(D^2)$ for each sum, and $\|B\|_{\op}^2\le C D$.

Take $M U_H:=u V_0 Z/\sqrt D$. Thus
$M^{1/2}U_H=uB/\sqrt D$ and the asserted comparison follows.
Changing frame by $\Gamma^{-1}M^{-1/2}$ costs a constant on each
singular value, giving the three bounds for $Q$.
Use $B_H=U_H^\top M^{1/2} b_X$ for the first test.
\end{proof}

\begin{lemma}[Correction cost]
\label{lem:sampled_correction_cost}
Sampling in Lemma~\ref{lem:sampled_correction}, the direct tests at any trial and a fixed number of actions of $U_H$ or $U_H^\top$ each take $O(1)$ time.
\end{lemma}
\begin{proof}
Use the draws and the matrix $Z$ of Lemma~\ref{lem:sampled_correction}.
These tests use the formulas for $\mathsf A$, $M U_H$ and
$M^{1/2}b_X$, pairing inverse square roots to use permitted
solves. They do not require a spectral test.

For the draws take prefix sums and split the rows into
blocks of length $p'$. Compare all $p'$ random keys with the
block intervals using $O(m)$ work and mark the blocks receiving
a key. Mark their rows by copying the flags, and pack the rows
and their entries with Lemma~\ref{lem:sparse_packing}.
There are at most $(p')^2$ rows with at most $n(p')^2$
entries. Pad the entry list initially to $\nnz(A)+m$ if needed.
Find the selected rows within the packed blocks, and copy
their entries, including repeated draws, using $n\poly(R)$
work. For example insert all pairs of sample and column indices
with zero entries and sort by those indices to fill the dense
$n$ by $p'$ array. Use Lemma~\ref{lem:sorting_network}.
All depths are $O(R)$ and the final multiplication by $Z$ uses
$n\poly(R)$ work. This constructs $M U_H$ directly. In
particular actions of $U_H$ use one solve per vector.
\end{proof}

\section{Data structure for maintaining the row scores}
\label{sec:row_scores}

\subsection{Main result}
\label{subsec:row_scores_main_result}

\begin{theorem}[\textnormal{\textsc{MaintainScores}}]
\label{thm:maintain_scores}
Let $A\in\R^{m\times n}$ have full column rank and nonzero rows $a_i^\top$ for $i\in[m]$.
Let $m_*:=\max\{m,m_0\}$, $\ell:=\log(4m_*)$, $R:=C_\lambda\ell$, $D:=\sqrt R$ and $h:=a^2/D$ as in Definition~\ref{def:delayed_parameters}.
Assume $m\ge m_0$, $n\ge C_nR$, $m\ge nR^{C_m}$ and $\mathcal T_d=\Omega(R)$.
As in Definition~\ref{def:permitted_systems}, $O(s)$ time means $O(s\mathcal T_w)$ work
and $O(s\mathcal T_d)$ parallel depth.
For weights and row scales $w,k\in\R_{>0}^m$ and a delayed Gram matrix $G\in\mathbb S_{++}^n$,
let $M:=A^\top\diag(w/k^2)A$, $v_i:=G^{-1/2}a_i/k_i$ and $q_i:=a_i^\top G^{-1}a_i$
as in Definitions~\ref{def:delayed_state} and~\ref{def:delayed_coordinates}.
Let $\Omega^\circ:=\{x\in\R^m:A^\top x=b,\ l_i<x_i<u_i\text{ for }i\in[m]\}$ be the strictly feasible set.
Fix a sufficiently small $\delta>0$ and let $s_*:=C_sR$ with $C_s\ge1$.
The data structure \textnormal{\textsc{MaintainScores}} (Algorithms~\ref{alg:maintain_scores}
and~\ref{alg:score_residual}) maintains log estimates $l_i'$ of $q_i$ for $i\in[m]$.
It supports the following procedures.
\begin{itemize}
\item[(a)] $\textnormal{\textsc{Initialize}}(x_0\in\Omega^\circ)$.
It takes a strictly feasible point $x_0$ as input. Let $s_i:=1/\sqrt{\phi_i''(x_{0,i})}$
as in Definition~\ref{def:barrier_scales_projection}. It reports failure if a final score estimate is zero.
With probability at least $1-m_*^{-50}$ it returns weights $w\in\R_{>0}^m$ and log estimates
$l'\in\R^m$ that satisfy the bounds of Lemma~\ref{lem:starting_state} for $k_i:=w_i/s_i$ and $G:=M$,
\[
 \sum_i w_i=n,\qquad w_i\ge n/(4m),\qquad q_i/k_i^2\le H/4,\qquad
 \log q_i\le l_i'\le\log q_i+\delta\quad(i\in[m]),
\]
where $H:=L^2$ for a sufficiently large constant $L$. The running time is $O(\ell)$.
\item[(b)] $\textnormal{\textsc{Update}}(w,k\in\R_{>0}^m,G,G^+\in\mathbb S_{++}^n,t\in(0,h],L_0\in\mathbb S^n,V\in\R^n)$.
It takes the pre-step weights $w$ and scales $k$, the old and new Gram matrices $G,G^+$,
the duration $t$, the inverse correction $L_0:=Z_{\rm i}/D$ and the vector $V:=G^{1/2}z_b$ as input.
Here $Z_{\rm i}$ is the inverse approximation in Theorem~\ref{thm:maintain_prices} and $z_b$
is the vector supplied to Theorem~\ref{thm:maintain_gram}.
After commitment it draws fresh samples and updates $l'$ without rejecting the step.
Let $d_i:=\log q_i-l_i'$ and $d_i^+:=\log(a_i^\top(G^+)^{-1}a_i)-(l_i')^+$.
Under the score and movement bounds of Definition~\ref{def:score_step}, for any fixed $A_*>0$
and every $i\in[m]$,
\[
 \E[\exp(s_*d_i^+)\mid\text{state and committed step}]
 \le \exp(m^{-A_*})\exp(s_*d_i)+\exp(-s_*\delta/2).
\]
The running time is $O(1)$ in conditional expectation and at most $\poly(R)$ on every draw.
\item[(c)] $\textnormal{\textsc{Query}}(k\in\R_{>0}^m)$.
It takes the current row scales $k$ as input. It returns $\widehat q,\widehat h\in\R_{>0}^m$ with
$\widehat q_i:=\exp(l_i')$ and $\widehat h_i:=\widehat q_i/k_i^2$ for $i\in[m]$.
The running time is $O(1)$.
\end{itemize}
\end{theorem}
\begin{proof}

\textbf{Proof of Part (a).}
Lemma~\ref{lem:scores_initialize} gives the required weights
and initial scores with failure probability at most $m_*^{-50}$.
Lemma~\ref{lem:scores_initialize_time} gives $O(\ell)$ time,
including all calls to \textsc{Estimate}. Indeed,
$k_i=w_i/s_i(x_0)$ gives $M(D(w))=M=G$, so the scores in the
initialization are those of the stored Gram matrix. Every row is
nonzero by the nondegeneracy of $A$.

\textbf{Proof of Part (b).}
Condition on the state and the committed step.
The pre-step scores give $d_i=\log(q_i/\widehat q_i)$ by
Lemma~\ref{lem:scores_query}. With fresh draws,
Lemmas~\ref{lem:scores_ratio} and~\ref{lem:scores_multiplier}
give the multiplier used in Lemma~\ref{lem:scores_residual}.
That lemma supplies the conditional moment bounds for the residual.
Lemma~\ref{lem:scores_update} then gives the asserted inequality
for $d_i^+$ with the same conditioning. By Lemma~\ref{lem:scores_update_time},
the update takes $O(1)$ time in conditional expectation and at
most $\poly(R)$ time on every draw, including all rows.

\textbf{Proof of Part (c).}
The update stores the new log estimates. Applying
Lemmas~\ref{lem:scores_query} and~\ref{lem:scores_query_time} with the current $k$ returns
$\widehat q_i,\widehat h_i$ for every row in $O(1)$ time.
\end{proof}

Algorithm~\ref{alg:maintain_scores} uses $D(w'):=\diag(s/\sqrt{w'})$ for $w'\in\R_{>0}^m$.
For a positive diagonal matrix $D'$, let $P(D'):=D'A(A^\top(D')^2 A)^{-1}A^\top D'$
as in Definition~\ref{def:projection_scores}. All row assignments are for $i\in[m]$.
The correction in Algorithm~\ref{alg:score_residual} uses the stored representations
$Z_{\rm i,o}:=G^{-1/2} Z_{\rm i} G^{-1/2}$ and $z_b:=G^{-1/2}V$.
Thus $L_{\rm ex}:=G^{-1/2}(tL_0+\gamma_{\rm r}Rt^2VV^\top)G^{-1/2}$ can be applied in the original coordinates.

In \textsc{Ratio} and \textsc{Multiplier}, $k$ denotes a sample count.
For $j\in\mathbb Z_{\ge0}$ let $\pi_j:=(1-2^{-3/2})2^{-3j/2}$.
Fix $A'$ sufficiently large after $A_*$. Let $k_0'$ be a sufficiently large even integer and
$k_1$ a sufficiently large integer depending on $\delta$. Let $K_0$ and $N$ be the first terms
of the sequences $2^j k_0'$ and $2^j k_1$ reaching $C_{A'}R$ and $C_{A',\delta}R$, respectively.
For $k<K_0$ in \textsc{Ratio} let $Z_k'\sim\operatorname{Beta}(k_0'/2,k-k_0'/2)$.
The functions $F_k,H_k$ correct the square averages and $G_k,D_k$ correct the bit averages
as defined in the proofs of Lemmas~\ref{lem:score_ratio_mean} and~\ref{lem:score_polynomial_mean}, respectively. In \textsc{Residual} take a sufficiently large
fixed number $b\in\mathbb Z_{>0}$ of independent repetitions.

\begin{algorithm}[!ht]
\caption{\textsc{MaintainScores} initialization, updates and queries}\label{alg:maintain_scores}
\begin{algorithmic}[1]
\State \textbf{data structure} \textsc{MaintainScores} \Comment{Theorem~\ref{thm:maintain_scores}}
\Statex
\State \textbf{members}
  \State \hspace{\algorithmicindent} $A\in\R^{m\times n}$, $l'\in\R^m$ \Comment{Log estimates on the nonzero rows}
\State \textbf{end members}
\Statex
\algrenewtext{Procedure}[2]{\textbf{private} \algorithmicprocedure\ \textproc{#1}(#2)}
\Procedure{Estimate}{$D'\in\diag(\R_{>0}^m),\xi>0$}\Comment{Lemmas~\ref{lem:scores_estimate} and~\ref{lem:scores_estimate_time}}
  \State $b\gets\lceil C\ell/\min\{\xi,\xi^2\}\rceil$. Draw independent $g_a\sim\mathcal N(0,I_m)$ for $a\in[b]$.
  \State $\widetilde q_i\gets\sum_{a=1}^b(P(D')g_a)_i^2/(b(D'_{ii})^2)$ for $i\in[m]$.
  \State \Return $\widetilde q\in\R_{\ge0}^m$.
\EndProcedure
\Statex
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\Procedure{Initialize}{$x_0\in\Omega^\circ$}\Comment{Lemmas~\ref{lem:scores_initialize} and~\ref{lem:scores_initialize_time}}
  \State $s\gets s(x_0)\in\R_{>0}^m$, $v\gets n/m$, $w'\gets\mathbf1\in\R^m$, $d\gets2\ell$.
  \While{$d>1/16$}
    \State $\widetilde q\gets$ \Call{Estimate}{$D(w'),d/2$}. \Comment{Algorithm~\ref{alg:maintain_scores}}
    \State $w_i'\gets\sqrt{v w_i'+s_i^2\widetilde q_i}$ for $i\in[m]$, $d\gets3d/4$.
  \EndWhile
  \State $w\gets nw'/\sum_i w_i'$.
  \State $\widetilde q\gets$ \Call{Estimate}{$D(w),\delta/2$}. \Comment{Algorithm~\ref{alg:maintain_scores}}
  \State \textbf{if} $\min_{i\in[m]}\widetilde q_i=0$ \textbf{then} \Return \textsc{Fail}.
  \State $l_i'\gets\log\widetilde q_i+\delta/2$ for $i\in[m]$.
  \State \Return $w,l'$.
\EndProcedure
\Statex
\Procedure{Update}{$w,k\in\R_{>0}^m,G,G^+\in\mathbb S_{++}^n,$\Comment{Lemmas~\ref{lem:scores_update} and~\ref{lem:scores_update_time}}\newline
  $t\in(0,h],L_0\in\mathbb S^n,V\in\R^n$}
  \State $(\widehat q,\widehat h)\gets$ \Call{Query}{$k$}. \Comment{Algorithm~\ref{alg:maintain_scores}}
  \State $\eta_t\gets\log(1+\theta t/\sqrt n)/t$, $\widetilde G^+\gets G^+/(1+\theta t/\sqrt n)\in\mathbb S_{++}^n$.
  \State $L_i\gets v_i^\top L_0v_i$, $\lambda_i\gets(L_i-3\delta|L_i|)/\widehat h_i$.
  \State $(J_i)_{i\in[m]}\gets$ \Call{Residual}{$w,k,G,\widetilde G^+,t,L_0,V,\widehat q$}. \Comment{Algorithm~\ref{alg:score_residual}}
  \State $l_i'\gets l_i'-t\lambda_i-.9\gamma_{\rm r}Rt^2(v_i^\top V)^2/\widehat h_i-J_i-t\eta_t$ for $i\in[m]$.
\EndProcedure
\Statex
\Procedure{Query}{$k\in\R_{>0}^m$}\Comment{Lemmas~\ref{lem:scores_query} and~\ref{lem:scores_query_time}}
  \State $\widehat q_i\gets\exp(l_i')$, $\widehat h_i\gets\widehat q_i/k_i^2$ for $i\in[m]$.
  \State \Return $\widehat q,\widehat h\in\R_{>0}^m$.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\begin{algorithm}[!ht]
\caption{\textsc{MaintainScores} sampling the score correction}\label{alg:score_residual}
\begin{algorithmic}[1]
\State \textbf{data structure} \textsc{MaintainScores} \Comment{Theorem~\ref{thm:maintain_scores}}
\Statex
\algrenewtext{Procedure}[2]{\textbf{private} \algorithmicprocedure\ \textproc{#1}(#2)}
\Procedure{Ratio}{$T\in\mathbb S^n,(y_i)_{i\in[m]}\in(\R^n)^m$}\Comment{Lemmas~\ref{lem:scores_ratio} and~\ref{lem:scores_ratio_time}}
  \State Set $P_0\gets I_n$ with probability $1/2$ or $P_0\gets2^{(r+1)/2}T^r(I_n+T)$ with probability $2^{-r-2}$ for each $r\in\mathbb Z_{\ge0}$.
  \State Set $P_0\gets0$ for degrees $r>C_{A'}R$. Independently draw $j\sim(\pi_j)_{j\ge0}$ and set $k\gets2^j k_0'$.
  \If{$k\ge K_0$}
    \State For each $i$, form the mean $S_{k_0'}$ of $k_0'$ squares $(y_i^\top P_0g)^2$ with fresh $g\sim\mathcal N(0,I_n)$.
    \State \Return $F_{k_0'}(S_{k_0'})$ on each row.
  \EndIf
  \State Form $S_{2k}$ from $2k$ such squares. Evaluate the beta integrals for each row.
  \State \Return $\E_{Z_k'}[F_{k_0'}((2k/k_0')S_{2k}Z_k')]+H_k(S_{2k})/\pi_j$.
\EndProcedure
\Statex
\Procedure{Multiplier}{$T\in\mathbb S^n,(y_i)_{i\in[m]}\in(\R^n)^m$}\Comment{Lemmas~\ref{lem:scores_multiplier} and~\ref{lem:scores_multiplier_time}}
  \State Draw $j\sim(\pi_j)_{j\ge0}$ and set $k\gets2^j k_1$.
  \State $b_*\gets 2k$ if $k<N$, and $b_*\gets k_1$ otherwise.
  \State $Y^{(a)}\gets$ \Call{Ratio}{$T,(y_i)_i$} independently for $a\in[b_*]$. \Comment{Algorithm~\ref{alg:score_residual}}
  \State For each $i\in[m]$ and $a\in[b_*]$, draw a bit of probability $Y_i^{(a)}/C_Y$ with a fresh uniform.
  \State Let $B_h$ count successes in the first $h$ bits of each row. Set $U_i\gets G_{k_1}(B_{k_1}/k_1)$.
  \State If $k<N$, set $U_i\gets U_i+D_k(B_{2k})/\pi_j$ for each $i\in[m]$.
  \State \Return $U\in\R^m$.
\EndProcedure
\Statex
\Procedure{Residual}{$w,k\in\R_{>0}^m,G,\widetilde G^+\in\mathbb S_{++}^n,$\Comment{Lemmas~\ref{lem:scores_residual} and~\ref{lem:scores_residual_time}}\newline
  $t\in(0,h],L_0\in\mathbb S^n,V\in\R^n,\widehat q\in\R_{>0}^m$}
  \State $M\gets A^\top\diag(w/k^2)A$, $y_i\gets M^{-1/2}a_i/\sqrt{\widehat q_i}\in\R^n$ for $i\in[m]$.
  \State $T\gets I-M^{-1/2}GM^{-1/2}$, $T_+\gets I-M^{-1/2}\widetilde G^+M^{-1/2}$.
  \State $L_{\rm ex}\gets(t/D)Z_{\rm i,o}+\gamma_{\rm r}Rt^2z_bz_b^\top\in\mathbb S^n$ in the stored coordinates.
  \State Form the action of $\mathcal S\gets M^{-1/2}(\widetilde G^+-G-G L_{\rm ex}\widetilde G^+)M^{-1/2}/t$.
  \For{$a=1,\ldots,b$ independently}
    \State $U\gets$ \Call{Multiplier}{$T,(y_i)_i$}. \Comment{Algorithm~\ref{alg:score_residual}}
    \State Draw independent $r,r_+$ with probabilities $2^{-j}$ for $j\ge1$.
    \State $P\gets I+2^r T^r$, $P_+\gets I+2^{r_+}T_+^{r_+}$. Use $I$ for each degree exceeding $C_{A'}R$.
    \State Draw independent $g',g_1,g_2\sim\mathcal N(0,I_n)$.
    \State $Z_{ia}\gets t(y_i^\top g')(y_i^\top P\mathcal S P_+g')U_i$.
    \State $V_{ia}\gets t^2(y_i^\top\mathcal S g_1+(K_F/D)y_i^\top T g_2)^2$.
  \EndFor
  \State $J_i\gets b^{-1}\sum_a Z_{ia}-C's_* b^{-2}\sum_a V_{ia}$ for $i\in[m]$.
  \State \Return $(J_i)_{i\in[m]}\in\R^m$.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\subsection{Correctness and running time of the procedures}
\label{subsec:scores_procedures}

\begin{lemma}[Score estimate]
\label{lem:scores_estimate}
For positive diagonal $D'$ and $\xi>0$, $b:=\lceil C\ell/\min\{\xi,\xi^2\}\rceil$ samples give $|\log(\widetilde q_i/q_i(D'))|\le\xi$ on all nonzero rows except with conditional probability $2me^{-cC\ell}$.
\end{lemma}
\begin{proof}
Condition on $D'$. Since $P(D')$ is an orthogonal projection,
the variance of $(P(D')g_a)_i$ is $P(D')_{ii}=(D'_{ii})^2 q_i(D')$.
Thus $\widetilde q_i/q_i(D')$ has law $\chi_b^2/b$. The two tails
at $e^{\pm\xi}$ in Lemma~\ref{lem:starting_state} and a union bound
over the rows give the claim.
\end{proof}

\begin{lemma}[Running time of \textnormal{\textsc{Estimate}} in Algorithm~\ref{alg:maintain_scores}]
\label{lem:scores_estimate_time}
For a positive diagonal $D'$ and $\xi>0$, let $b:=\lceil C\ell/\min\{\xi,\xi^2\}\rceil$ as in
Lemma~\ref{lem:scores_estimate}. The running time of \textnormal{\textsc{Estimate}} is $O(b)$.
\end{lemma}
\begin{proof}
Each of the $b$ columns requires one permitted solve and a
constant number of sparse products and vector operations.
The sums of squares take one row scan per column.
\end{proof}

\begin{lemma}[Initial scores]
\label{lem:scores_initialize}
For $x_0\in\Omega^\circ$ and $G=M$, \textnormal{\textsc{Initialize}} fails on a zero final estimate. Except with probability $m_*^{-50}$ it returns $(w,l^\prime)$ satisfying Definition~\ref{def:initial_scores} on all nonzero rows.
\end{lemma}
\begin{proof}
Let $w_*$ be the fixed point in Lemma~\ref{lem:weight_updates}.
Initially $\|\log(w'/w_*)\|_\infty\le2\ell$. If this distance is at
most $d$, the exact map reduces it to at most $d/2$. A logarithmic
error at most $d/2$ in the estimate changes the log of the square
root by at most $d/4$. Thus the next distance is at most $3d/4$.
At termination the normalization gives the weight and leverage bounds
of Lemma~\ref{lem:starting_state}. Since $k_i=w_i/s_i(x_0)$, the
Gram for $D(w)$ is $M$. On the accuracy event the last estimates are
positive. Adding $\delta/2$ to their logarithms gives the two score
bounds. Apply Lemma~\ref{lem:scores_estimate}
conditionally at each call and take a union bound over
$O(\log(2+\ell))$ calls.
\end{proof}

\begin{lemma}[Initialization cost]
\label{lem:scores_initialize_time}
For $x_0\in\Omega^\circ$, \textnormal{\textsc{Initialize}}$(x_0)$ takes $O(\ell)$ time.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:starting_cost}, the batch sizes sum to $O(\ell)$ by the geometric decrease
of $d$ and the fixed final tolerance. Lemma~\ref{lem:scores_estimate_time}
therefore gives $O(\ell)$ time for all estimates. Each iteration
uses a constant number of further row operations per row.
The normalization and final checks take $O(1)$ time.
\end{proof}

\begin{lemma}[Score query]
\label{lem:scores_query}
For $k\in\R^m_{>0}$, \textnormal{\textsc{Query}}$(k)$ returns $\widehat q_i=e^{l_i'}$ and $\widehat h_i=\widehat q_i/k_i^2$ on all nonzero rows as in Definition~\ref{def:delayed_coordinates}.
\end{lemma}
\begin{proof}
The stored quantity is $l_i'$. Exponentiating gives $\widehat q_i$,
and division by the current $k_i^2$ gives $\widehat h_i$.
\end{proof}

\begin{lemma}[Running time of \textsc{Query} in Algorithm~\ref{alg:maintain_scores}]
\label{lem:scores_query_time}
For $k\in\R^m_{>0}$, \textnormal{\textsc{Query}}$(k)$ takes $O(1)$ time.
\end{lemma}
\begin{proof}
The exponentiations and divisions take one parallel pass over
the rows and use no solve.
\end{proof}

\begin{definition}[Inputs to the score draws]
\label{def:score_draw_inputs}
Fix the state and committed step of Definition~\ref{def:score_step} before drawing any columns. For Algorithm~\ref{alg:score_residual} let $T:=I-M^{-1/2}GM^{-1/2}$, $y_i:=M^{-1/2}a_i/\sqrt{\widehat q_i}$ and $\varrho_i:=q_i/\widehat q_i$ on every nonzero row.
\end{definition}

\begin{lemma}[Ratio draw]
\label{lem:scores_ratio}
For $T,y_i$ of Definition~\ref{def:score_draw_inputs} and parameters of Lemma~\ref{lem:score_ratio_mean}, \textnormal{\textsc{Ratio}} returns $Y_i$ with $0\le Y_i\le C_Y$ and
$\E[Y_i]=\varrho_i+O(m^{-A'})$.
\end{lemma}
\begin{proof}
Fix $P_0$. For $k<K_0$ the first beta integral averages the base
statistic conditional on $S_{2k}$. For $k\ge K_0$ the procedure draws
the base statistic directly. Averaging the correction over the level
cancels $\pi_j$. The conditional beta identity for $H_k$ in
Lemma~\ref{lem:score_ratio_mean} telescopes the resulting sum to
\[
 \E[Y_i\mid P_0]=\E[F_{K_0}(S_{K_0})\mid P_0].
\]
The bounds on the base statistic and the correction in
Lemma~\ref{lem:score_ratio_mean} give $0\le Y_i\le C_Y$ on every draw. The
truncation estimate there gives conditional mean $\|P_0y_i\|^2$
up to $O(m^{-A'})$. Averaging over $P_0$ gives the claim since
$\E[P_0^2]=(I-T)^{-1}+O_{\op}(m^{-A'})$ and
$y_i^\top(I-T)^{-1}y_i=\varrho_i$.
\end{proof}

\begin{lemma}[Ratio cost]
\label{lem:scores_ratio_time}
Given the state and step of Definition~\ref{def:score_step} under Lemma~\ref{lem:score_ratio_mean}, \textnormal{\textsc{Ratio}} takes $O(1)$ time in conditional expectation and at most $\poly(R)$ time on every draw.
\end{lemma}
\begin{proof}
Let $r$ be the sampled exponent, taking $r:=0$ for a constant
polynomial. At an active level the $2k$ columns take $O(k(1+r))$
time. The beta integrals cost $O(k)$ operations per row in parallel
by Lemma~\ref{lem:score_ratio_mean}. On the level tail only $k_0'$ columns are
used. The conditional expected time is $O(1)$ since $\sum_j2^j\pi_j<\infty$
and $r$ is independent with a geometric tail. Both the column count
and the degree are bounded by $O(R)$ on every draw.
\end{proof}

\begin{lemma}[Multiplier draw]
\label{lem:scores_multiplier}
For $T,y_i$ of Definition~\ref{def:score_draw_inputs} and parameters of Lemma~\ref{lem:score_polynomial_mean}, \textnormal{\textsc{Multiplier}} returns $U_i$ with
$|U_i-1|\le C\delta$ and
$\E[U_i]=\mathfrak u(\varrho_i)+O_\delta(m^{-A'})$.
\end{lemma}
\begin{proof}
For a fixed row the independent calls of Lemma~\ref{lem:scores_ratio}
and the independent uniforms give Bernoulli trials of parameter
$\E[Y_i]/C_Y$. Conditional on $B_{2k}$, the first $k$ trials have a
hypergeometric count. Thus the level corrections in Lemma~\ref{lem:score_polynomial_mean}
give
\[
 \E[U_i]=\E[G_N(B_N/N)]=\mathfrak u(\E[Y_i]),
\]
where the first step follows by telescoping the hypergeometric
averages and the second from the binomial formula for $\mathfrak u$.
The derivative bound and Lemma~\ref{lem:scores_ratio} give the mean.
The uniform bound on $D_k/\pi_j$ in Lemma~\ref{lem:score_polynomial_mean} gives the
range together with the bound on $G_{k_1}$.
\end{proof}

\begin{lemma}[Multiplier cost]
\label{lem:scores_multiplier_time}
Given the state and step of Definition~\ref{def:score_step} under Lemma~\ref{lem:score_polynomial_mean}, \textnormal{\textsc{Multiplier}} takes $O(1)$ time in conditional expectation and at most $\poly(R)$ time on every draw.
\end{lemma}
\begin{proof}
At $k<N$ the
hypergeometric average takes $O(k)$ operations per row. The $2k$
independent calls to \textsc{Ratio} take $O(k)$ time in expectation
conditional on the level by Lemma~\ref{lem:scores_ratio_time}. For $k\ge N$
there are only $k_1$ calls and no correction. Sum over the levels using
$\sum_j2^j\pi_j<\infty$. The cutoff $N=O(R)$ and the deterministic
bound in Lemma~\ref{lem:scores_ratio_time} give the maximum.
\end{proof}

\begin{lemma}[Score residual]
\label{lem:scores_residual}
For a step in Definition~\ref{def:score_step}, \textnormal{\textsc{Residual}} supplies $J_i$ satisfying Definition~\ref{def:score_moments} on each nonzero row.
\end{lemma}
\begin{proof}
Condition on the state and the committed step as in
Lemma~\ref{lem:score_residual_moments}. Use fresh independent repetitions, sharing the
levels, degrees and Gaussian columns across rows within each repetition.
The stored inputs for $L_0,V$ are $Z_{\rm i,o}/D,z_b$, respectively.
Since $L_0=Z_{\rm i}/D$ and $G^{-1/2}V=z_b$, we have
\[
 G^{-1/2}(tL_0+\gamma_{\rm r}Rt^2VV^\top)G^{-1/2}
 = (t/D) Z_{\rm i,o}+\gamma_{\rm r}Rt^2z_bz_b^\top .
\]
Thus the stored action of $L_{\rm ex}$ is exact. With the matrix $J$
of Definition~\ref{def:score_increments}, the procedure computes $\mathcal S$ by the identity
\[
 G J\widetilde G^+=\widetilde G^+-G-G L_{\rm ex}\widetilde G^+.
\]
The independent multiplier of Lemma~\ref{lem:scores_multiplier} and
the two independent matrix polynomials therefore give the sample
$Z_{ia}$ of Lemma~\ref{lem:score_residual_moments}. The Gaussian inside the square
in $V_{ia}$ has variance $V_i'/t^2$ by independence of $g_1,g_2$.
The procedure subtracts $C's_*\sum_a V_{ia}/b^2$ from the sample mean
of $Z_{ia}$. This is the correction in the two moment estimates of
Lemma~\ref{lem:score_residual_moments}.
\end{proof}

\begin{lemma}[Residual cost]
\label{lem:scores_residual_time}
Given the state and step of Definition~\ref{def:score_step} under Lemma~\ref{lem:conditional_score_cost}, \textnormal{\textsc{Residual}} takes $O(1)$ time in conditional expectation and at most $\poly(R)$ time on every draw.
\end{lemma}
\begin{proof}
Represent a column $g$ by $M^{-1/2}g$ as in Lemma~\ref{lem:gram_basis}.
Then $T,T_+$ act by $I-M^{-1}G$ and $I-M^{-1}\widetilde G^+$,
respectively. Each degree takes one solve in $M$ and one product by
Lemma~\ref{lem:gram_query_time}. An action of $\mathcal S$ uses a constant
number of these products, one application of the thin $L_{\rm ex}$
and one solve in $M$. A product with $A$ gives all the row inner
products after division by $\sqrt{\widehat q_i}$. Stop the level draw
when $k$ reaches $K_0$ in \textsc{Ratio} or $N$ in \textsc{Multiplier}.
By Lemma~\ref{lem:conditional_score_cost}, the degrees have geometric tails and cutoff $C_{A'}R$. At each cutoff
use the prescribed tail value for the remaining outcomes. Thus
Lemma~\ref{lem:scores_multiplier_time} and the fixed number $b$ of independent
repetitions give both time bounds.
\end{proof}

\begin{lemma}[Score update]
\label{lem:scores_update}
For each nonzero row $i$, fixed $A_*>0$ and deficits of Definition~\ref{def:score_precision}, \textnormal{\textsc{Update}} under Lemma~\ref{lem:conditional_score_bound} gives $\E[e^{s_*d_i^+}\mid\text{state and step}]\le e^{m^{-A_*}+s_*d_i}+e^{-s_*\delta/2}$.
\end{lemma}
\begin{proof}
Use the pre-step weights $w$ and scales $k$ in \textsc{Update}.
Apply Lemma~\ref{lem:scores_query} with $k$. Since $L_0=Z_{\rm i}/D$,
the value $v_i^\top L_0v_i$ is the price $L_i$ already computed
at the step input by Lemma~\ref{lem:prices_query}. With $z_b$ of
Theorem~\ref{thm:maintain_gram}, $V=G^{1/2}z_b$ and hence
$v_i^\top V=a_i^\top z_b/k_i$. The common scaling subtracts
$t\eta_t$ from both log scores. Define
$\widetilde q_i^+:=a_i^\top(\widetilde G^+)^{-1}a_i$. Subtraction
gives
\[
 d_i^+-d_i=\log(\widetilde q_i^+/q_i)+t\lambda_i
   +.9\gamma_{\rm r}Rt^2(v_i^\top V)^2/\widehat h_i+J_i.
\]
Lemma~\ref{lem:scores_residual} supplies the conditional moment
bound used in Lemma~\ref{lem:conditional_score_bound}. Its deficit estimate gives the
first term for $|d_i|\le\delta$ and the second for $d_i<-\delta$.
All draws follow commitment and the update never rejects a step.
\end{proof}

\begin{lemma}[Update cost]
\label{lem:scores_update_time}
Given the state and step of Definition~\ref{def:score_step} under Lemma~\ref{lem:conditional_score_cost}, \textnormal{\textsc{Update}} takes $O(1)$ time in conditional expectation and at most $\poly(R)$ time on every draw.
\end{lemma}
\begin{proof}
The call to \textsc{Query} takes $O(1)$ time by Lemma~\ref{lem:scores_query_time}.
The update reuses the prices $L_i$ from the step input. Apart from
the residual, it needs only one multiplication by $A$ for $Az_b$
and a constant number of operations per row. Lemma~\ref{lem:scores_residual_time} gives both
time bounds.
\end{proof}

\subsection{Initialization of the weights and scores}
\label{subsec:initial_weights}

\begin{definition}[Weight map]
\label{def:weight_map}
Let $q_i(D):=a_{[i]}^\top(A^\top D^2A)^{-1}a_{[i]}$ as in Definition~\ref{def:projection_scores}. For $s>0$ set
\[
 v:=n/m,\qquad D(w'):=\operatorname{Diag}(s/\sqrt{w'}),\qquad
 F_i(w'):=\sqrt{v w_i'+s_i^2 q_i(D(w'))} .
\]
\end{definition}

\begin{lemma}[Weight iteration]
\label{lem:weight_updates}
The weight map $F$ of Definition~\ref{def:weight_map} halves log distances in $\ell_\infty$. Its unique positive fixed point satisfies $w_*=v\mathbf1+\sigma(D(w_*))$, $\sum_iw_{*,i}=2n$ and $v\le w_{*,i}\le2$.
\end{lemma}
\begin{proof}
For $w',w''>0$ we first show
\[
 \|\log(F(w')/F(w''))\|_\infty\le\frac{1}{2}\|\log(w'/w'')\|_\infty .
\]

Define $a:=\|\log(w'/w'')\|_\infty$. The two Gram matrices
are within factors $e^{\pm a}$ in positive semidefinite
order. The same holds for their inverses and each $q_i$.
Both summands of $F_i^2$ are within the same factors.
This proves the contraction. Iteration in log coordinates
converges to the unique fixed point by the geometric bound
on successive differences. The fixed point identity after
squaring and dividing by each weight is exactly the
regularized equation. The size bounds follow from the
diagonal and trace of the rank $n$ orthogonal projection.
\end{proof}

\begin{definition}[Starting scores]
\label{def:initial_scores}
Given $x_0\in\Omega^\circ$, use $s:=s(x_0)$ in Lemma~\ref{lem:weight_updates}. Fix large $L$, $H:=L^2$ and $0<\delta<1$. Require $w_i\ge n/(4m)$, $\sum_iw_i=n$, $h_i:=s_i^2 q_i(D(w))/w_i^2\le H/4$ and $0\le l_i'-\log q_i(D(w))\le\delta$ for all $i$.
\end{definition}

\begin{lemma}[Starting state]
\label{lem:starting_state}
For $x_0\in\Omega^\circ$ and $\mathcal T_d=\Omega(\ell)$, the initial weights $w_i$ and log estimates $l_i'$ satisfy Definition~\ref{def:initial_scores} except with probability $m_*^{-50}$.
\end{lemma}
\begin{proof}
Let $v:=n/m$ and $w_*$ be the fixed point of the map $F$ in Lemma~\ref{lem:weight_updates}
for $s:=s(x_0)$ and $D(w'):=\diag(s/\sqrt{w'})$. We evaluate the contraction with successively higher accuracy.

For any positive diagonal $D'$ estimate $\sigma_i(D')$ by
\[
 \widetilde\sigma_i:=\frac1b\sum_{a=1}^b(P(D')g_a)_i^2,
 \qquad
 b:=\lceil C\ell/\min(\xi,\xi^2)\rceil ,
\]
with fresh independent standard Gaussian vectors $g_a$ and
logarithmic tolerance $\xi>0$. Use
$\widetilde q_i:=\widetilde\sigma_i/(D'_{ii})^2$.
Conditionally on the input,
$\widetilde q_i/q_i(D')$ has law $\chi_b^2/b$. For $t>1$ the
probability of exceeding $t$ is at most
$\exp(-b(t-1-\log t)/2)$, and for $0<t<1$ the same bound holds
for falling below $t$. Indeed apply exponential Markov with
parameter $(1-1/t)/2$ to the sum of the $b$ Gaussian squares,
whose moment generating function at $a<1/2$ is
$(1-2a)^{-b/2}$. Taking $t=e^{\pm\xi}$ and using
$e^{\pm\xi}-1\mp\xi\ge c\min(\xi,\xi^2)$ gives a failure
probability at most $2m e^{-c C\ell}$ for all coordinates in
one estimation step.

Start with $w':=\mathbf1$ and $d:=2\ell$. While $d>1/16$,
use $D':=D(w')$ and $\xi:=d/2$, replace $w'$ by $F(w')$
using $\widetilde q$ in the formula, and replace $d$ by $3d/4$.
With accurate estimates the logarithmic distance to $w_*$ is at most
the current $d$ throughout. Indeed the initial bound follows
from $v\le w_{*,i}\le2$, the exact map contracts by $1/2$,
and the estimate adds at most $\xi/2$.

Set $w:=n w'/\sum_i w_i'$. Then
$\|\log(2w/w_*)\|_\infty\le1/8$ by the preceding accuracy and
$\sum_iw_{*,i}=2n$. This implies the weight floor.
For $z:=-w\phi'(x_0)$ the point of Definition~\ref{def:virtual_point}
is $\bar x=x_0$ and $k_i=w_i/s_i$. Thus the Gram matrix
$A^\top\operatorname{Diag}(w/k^2)A$ equals $M(D(w))$.

The coordinate bounds $e^{-1/8}w_{*,i}/2\le w_i\le e^{1/8}w_{*,i}/2$
control the two factors in $h_i$ separately.
The lower bound gives $w_i^{-2}\le4e^{1/4}w_{*,i}^{-2}$.
For the upper bound, $D(w)^2=\diag(s^2/w)$ by Definition~\ref{def:weight_map},
so $M(D(w))\succeq 2e^{-1/8}M(D(w_*))$.
We have
\[
 h_i=\frac{s_i^2 q_i(D(w))}{w_i^2}
 \le 2e^{3/8}\frac{s_i^2 q_i(D(w_*))}{w_{*,i}^2}
 \le 2e^{3/8}\le H/4,
\]
where the first step follows from Definition~\ref{def:initial_scores}.
The second step uses the bound on $w_i^{-2}$, since inverting
the Gram comparison gives $q_i(D(w))\le e^{1/8}q_i(D(w_*))/2$.
The third step follows from $s_i^2 q_i(D(w_*))=w_{*,i}(w_{*,i}-v)$
by Lemma~\ref{lem:weight_updates}. The last step follows from
$H=L^2$ for sufficiently large $L$.

Use a final independent estimate at
$D(w)$ with $\xi:=\delta/2$ and set $l_i':=\log\widetilde q_i+\xi$.
This gives the two bounds on $l_i'$ whenever the logarithmic error
is at most $\xi$.

There are $O(\log(2+\ell))$ estimation steps. Taking $C$ sufficiently
large gives the stated probability by a union bound.
\end{proof}

\begin{lemma}[Initial systems and work]
\label{lem:starting_cost}
For $\mathcal T_d=\Omega(\ell)$, the construction of Lemma~\ref{lem:starting_state} uses $O(\ell)$ permitted systems, $O(\ell\mathcal T_w)$ work and $O(\ell\mathcal T_d)$ depth on every outcome.
\end{lemma}
\begin{proof}
The sum
of the sample counts is $O(\ell)$ by the geometric decrease
of $d$ to an absolute constant. Each sample requires one
permitted system and $O(m+\nnz(A))$ further work, with scalar
depth $O(\ell)$ including the additions and the weight
normalization. Even processing the samples successively gives
the asserted depth. The sample counts are deterministic and
one may stop on any undefined logarithm.
\end{proof}

\subsection{Sampling the change of the row scores}
\label{subsec:sampling_row_scores}

\begin{definition}[Score increments]
\label{def:score_increments}
Condition on the state and the committed step before drawing the new
score estimates. Write
\[
 \begin{gathered}
 q_i:=a_i^\top G^{-1}a_i,\qquad
 \widehat q_i:=\exp(l_i'),\qquad
 \widehat h_i:=\widehat q_i/k_i^2,\qquad
 \varrho_i:=q_i/\widehat q_i,\qquad d_i:=\log\varrho_i,\\
 L_i:=v_i^\top L_0v_i,\qquad
 \lambda_i:=(L_i-3\delta |L_i|)/\widehat h_i,\qquad
 \eta_t:=\log(1+\theta t/\sqrt n)/t,\\
 G^+:=(1+\theta t/\sqrt n)\widetilde G^+,\qquad
 L_{\rm ex}:=G^{-1/2}(tL_0+\gamma_{\rm r} Rt^2VV^\top)G^{-1/2},\\
 J:=G^{-1}-(\widetilde G^+)^{-1}-L_{\rm ex},\qquad
 F:=G^{1/2}JG^{1/2}/t,\qquad
 \mu_i:=t v_i^\top Fv_i/\widehat h_i .
 \end{gathered}
\]
\end{definition}

\begin{definition}[Data for a score update]
\label{def:score_step}
For each nonzero row let $d_i:=\log(q_i/\widehat q_i)$. Let $\widetilde G^+:=G^+/(1+\theta t/\sqrt n)$
and $F:=G^{1/2}JG^{1/2}/t$ for the inverse residual $J$ of Definition~\ref{def:score_increments}.
Omit zero rows from the score calculation. Require $d_i\le\delta$, $0<t\le h=a^2/D$, $\|W\|_{\op}\le\omega$,
$t\|L_0\|_{\op}\le C h$,
$\|G^{-1/2}\widetilde G^+G^{-1/2}-I\|_{\op}\le C h$ and
$\|F\|_{\op}\le K_F/D$, with $\delta,\omega$ sufficiently small
fixed constants. Let $s_*:=C_s R$ for a fixed $C_s\ge1$.
\end{definition}

\begin{definition}[Polynomial approximation of the reciprocal]
\label{def:score_polynomial}
For $A_*>0$ require a polynomial $\mathfrak u$ of
degree $O(R)$ satisfying
\[
 \begin{gathered}
 |\mathfrak u(r)-1|\le C\delta,\qquad
 |\mathfrak u'(r)|+|\mathfrak u''(r)|\le C_\delta
      \quad (0\le r\le C_Y),\\
 |\mathfrak u(r)-1/r|\le m^{-A_*}\quad (|\log r|\le\delta),
 \end{gathered}
\]
where $C_Y\ge8$ is an absolute constant.
\end{definition}

\begin{definition}[Conditional moment bounds]
\label{def:score_moments}
Let $\mathfrak u$ be a polynomial of degree $O(R)$ satisfying all the bounds in Definition~\ref{def:score_polynomial},
including $|\mathfrak u(r)-1/r|\le m^{-A_*}$ for $|\log r|\le\delta$. Let $\varrho_i:=q_i/\widehat q_i$,
$\mu_i:=t v_i^\top Fv_i/\widehat h_i$ and $s_*:=C_sR$. For a sufficiently large fixed integer $b$,
require the following conditional moment bounds on the draws $J_i$
\[
 \begin{aligned}
 \log\E[\exp(s_*(J_i-\mu_i\mathfrak u(\varrho_i)))]&\le m^{-A_*},\\
 \log\E[\exp(-zJ_i)]&\le -z\mu_i\mathfrak u(\varrho_i)+m^{-A_*}
                       +C(z^2+zs_*)V_i'/b\qquad(0\le z\le s_*),
 \end{aligned}
\]
for nonnegative $V_i'$ satisfying
\[
 \mu_i^2\le C V_i',\qquad
 V_i'\le \frac{Ct^2}{\widehat h_i}
    v_i^\top (F^2+(K_F/D)^2 W^2)v_i,\qquad
 \sqrt{V_i'}\le Ct K_F/D .
\]
\end{definition}

\begin{definition}[Score update]
\label{def:score_precision}
For a committed step satisfying the score and movement bounds of Definition~\ref{def:score_step},
let $J_i$ satisfy the conditional moment bounds of Definition~\ref{def:score_moments}.
Define the updated log estimate by
\[
 (l_i')^+:=l_i'-t\lambda_i
-\frac{.9\gamma_{\rm r} R t^2(v_i^\top V)^2}{\widehat h_i}-J_i-t\eta_t.
\]
Set $d_i:=\log q_i-l_i'$ and $d_i^+:=\log(a_i^\top(G^+)^{-1}a_i)-(l_i')^+$.
\end{definition}

\begin{lemma}[Score ratio]
\label{lem:score_ratio_mean}
Conditional on the state and step of Definition~\ref{def:score_draw_inputs}, with $\varrho_i:=q_i/\widehat q_i$, for any fixed $A'>0$ one can draw $0\le Y_i\le C_Y$ with $\E[Y_i]=\varrho_i+O(m^{-A'})$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:score_step}, $d_i:=\log(q_i/\widehat q_i)\le\delta$ on every nonzero row.
Use auxiliary error $m^{-A'}$, increasing the internal exponent if necessary.
We use independent
copies in all repetitions for a given row. Share the random
levels, matrix degrees and Gaussian columns across rows at
each repetition. This keeps the number of successive operations
common to all rows.
The matrices
\[
 T:=I-M^{-1/2}GM^{-1/2},\qquad
 T_+:=I-M^{-1/2}\widetilde G^+M^{-1/2}
\]
have operator norm at most $1/4$. Indeed the eigenvalues of
$M^{-1/2}GM^{-1/2}$ are those of $(I+W)^{-1}$, and the relative
change to $\widetilde G^+$ has norm $O(h)$. Define
$y_i:=M^{-1/2}a_i/\sqrt{\widehat q_i}$ locally. Then
$\varrho_i=y_i^\top(I-T)^{-1}y_i$ and $\|y_i\|\le C$.

We give the construction uniformly down to zero.
Draw a matrix polynomial $P_0$ equal to $I$ with probability
$1/2$ and to $2^{(j+1)/2}T^j(I+T)$ with probability $2^{-j-2}$
for each $j\ge0$. Use zero on the tail $j>C_{A'}R$.
We have $\|P_0\|_{\op}\le C$ and
\[
 \begin{aligned}
 \E[P_0^2]
 &=I/2+\tfrac12\sum_{j\ge0}T^{2j}(I+T)^2+O_{\op}(m^{-A'})\\
 &=(I-T)^{-1}+O_{\op}(m^{-A'}),
 \end{aligned}
\]
where the first step follows from the probabilities and the
geometric bound on the omitted terms, and the second step follows
from $I-T^2=(I-T)(I+T)$. Here $O_{\op}(x)$ denotes a matrix
of operator norm at most $Cx$.

Fix $P_0$ temporarily. We use means $S_k$ of $k$ independent
squared centered normals of variance $s:=\|P_0 y_i\|^2$.
Take an absolute $B_0\ge4\sup s$ and a nonnegative $C^6$
piecewise polynomial $f$ equal to $x$ on $[0,B_0]$ and constant
on $[2B_0,\infty)$. On the intervening interval take the
derivative decreasing from one to zero by integrating a normalized
multiple of $-z^6(1-z)^6$ on the rescaled interval $[0,1]$.
For even $k$ define
\[
 F_k(x):=f(x)-x^2 f''(x)/k,\qquad
 H_k(x):=F_{2k}(x)-\E[F_k(2x Z_k)],\qquad
 Z_k\sim\operatorname{Beta}(k/2,k/2).
\]
Conditionally on $S_{2k}=x$, the first $k$ squares have mean
distributed as $2x Z_k$, by changing variables from the two
independent half sums to their sum and ratio in the gamma densities.
At $s=0$ the means are zero. For sufficiently large $k$,
$F_k(x)$ is between fixed positive multiples of $\min(x,B_0)$,
and $H_k(x)=0$ for $x\le B_0/2$.

Uniformly $|H_k(x)|\le C/k^2$. In fact the first and third
centered moments of $2Z_k$ vanish, and the second and fourth
are $1/(k+1)$ and $3/((k+1)(k+3))$ by beta integration.
For $x\le4B_0$, Taylor expansion of $f$ through degree three
and of $x^2 f''(x)$ through degree one gives
\[
 H_k(x)=x^2 f''(x)(-1/(2k)-1/(2(k+1))+1/k)+O(k^{-2}).
\]
For $x>4B_0$ both constant tails agree unless $Z_k<1/4$.
This event has probability $O(k^{-2})$ by the fourth moment.

Choose a sufficiently large fixed even $k_0'$ and take $K_0$
the first doubling of $k_0'$ at least $C_{A'}R$.
Draw $j\ge0$ with probability
$\pi_j:=(1-2^{-3/2})2^{-3j/2}$ and define $k:=2^j k_0'$.
If $k\ge K_0$, use $Y_i:=F_{k_0'}(S_{k_0'})$.
Otherwise, with $Z_k'\sim\operatorname{Beta}(k_0'/2,k-k_0'/2)$,
use
\[
 Y_i:=\E_{Z_k'}[F_{k_0'}((2k/k_0')S_{2k} Z_k')]
                    +H_k(S_{2k})/\pi_j .
\]
Here the first term is a deterministic integral at the observed
$S_{2k}$. It is the conditional expectation of the base statistic.
It is bounded below by a fixed positive constant when $S_{2k}\ge B_0/2$,
since $(2k/k_0')Z_k'$ has mean one and variance at most $2/k_0'$.
The second term is uniformly $O((k_0')^{-2})$ and vanishes
for smaller means. Hence $0\le Y_i\le C_Y$ for an absolute
$C_Y\ge8$. We obtain
\[
 \begin{aligned}
 \E[Y_i\mid P_0]
 &=\E[F_{k_0'}(S_{k_0'})\mid P_0]
    +\sum_{k=k_0',2k_0',\ldots,K_0/2}\E[H_k(S_{2k})\mid P_0]\\
 &=\E[F_{K_0}(S_{K_0})\mid P_0]\\
 &=s+O(m^{-A'}),
 \end{aligned}
\]
where the first step averages the level choice, the second step
telescopes by the conditional beta law, and the third step uses
$F_{K_0}(x)=x$ for $x\le B_0$. For this last estimate the
probability of $S_{K_0}>B_0$ is $e^{-\Omega(K_0)}$ by the
Gaussian square moment generating function and $s\le B_0/4$.
Cauchy--Schwarz with the bounded second moment of $S_{K_0}$
controls the omitted expectation. Averaging over $P_0$ proves
the desired mean estimate.
\end{proof}

\begin{lemma}[Reciprocal multiplier]
\label{lem:score_polynomial_mean}
For large $A'$ and independent $Y_i$ draws of Lemma~\ref{lem:score_ratio_mean}, \textnormal{\textsc{Multiplier}} gives $|U_i-1|\le C\delta$ and $\E[U_i]=\mathfrak u(\varrho_i)+O_\delta(m^{-A'})$ with $\mathfrak u$ of Definition~\ref{def:score_polynomial}.
\end{lemma}
\begin{proof}
For the exponent $A_*$ of Definition~\ref{def:score_polynomial} choose
$A'$ sufficiently large and apply Lemma~\ref{lem:score_ratio_mean}.
Turn each independent copy of $Y_i$ into a Bernoulli variable
by comparison of $Y_i/C_Y$ with an independent uniform on $(0,1)$.
The success probability is $p:=\E[Y_i]/C_Y$. We estimate
$1/(C_Yp)$ when $C_Yp$ is near one and keep the estimate close
to one on every input.

Take a $C^6$ piecewise polynomial $b_0(x)$ equal to one on
$|x-1|\le3\delta$, zero on $|x-1|\ge6\delta$, between zero
and one elsewhere, with the two joins obtained as for $f'$.
For $0\le z\le1$ define
\[
 \begin{aligned}
 f_0(z)&:=1+b_0(C_Y z)(1/(C_Y z)-1),\\
 G_k(z)&:=1+b_0(C_Y z)((k+1)/(C_Y(kz+1))-1)\\
   &\quad-\frac1k(z(1-z) f_0''(z)/2-b_0(C_Y z)(1-z)/(C_Y z^2)).
 \end{aligned}
\]
Terms with a vanishing cutoff multiplying an inverse power of $z$
are zero at zero. On the support of the cutoff $z$ is bounded
away from zero. Expansion there gives
\[
 G_k(z)=f_0(z)-z(1-z)f_0''(z)/(2k)+O_\delta(k^{-2})
\]
uniformly with two derivatives. Where $|C_Y z-1|\le3\delta$
the correction in parentheses vanishes, so
$G_k(z)=(k+1)/(C_Y(kz+1))$ exactly.

Write $B_k$ for the number of successes in $k$ trials. For
$0\le j\le2k$ set
\[
 D_k(j):=G_{2k}(j/(2k))-\E[G_k(B_k/k)\mid B_{2k}=j],
\]
where the conditional average uses the hypergeometric law even
for values of zero probability. We have
$|D_k(j)|\le C_\delta/k^2$ uniformly. Indeed, writing
$z:=j/(2k)$, the conditional fraction $B_k/k$ has mean $z$,
variance $z(1-z)/(2k-1)$, zero third centered moment and fourth
centered moment $O(k^{-2})$. To check the moments, let
$\epsilon_1,\ldots,\epsilon_{2k}$ be a random ordering of $k$
copies each of $1,-1$. The centered fraction has the law of
$\sum_{i=1}^j\epsilon_i/(2k)$. For distinct indices the product
expectations of two and four signs are $-1/(2k-1)$ and
$3/((2k-1)(2k-3))$ respectively, by multiplying
$\sum\epsilon_i=0$ by one or three signs and taking expectations.
Expanding the fourth power now gives the bound. Taylor expansion
through degree three for $f_0$ and degree one for $z(1-z)f_0''(z)$
gives
\[
 D_k(j)=z(1-z)f_0''(z)(-1/(4k)-1/(2(2k-1))+1/(2k))
             +O_\delta(k^{-2}).
\]

Take a sufficiently large fixed $k_1$ after $\delta$ and $N$
the first doubling of $k_1$ at least $C_{A',\delta} R$.
Independently draw $j$ with probabilities $\pi_j$ and take
$k:=2^j k_1$. Start with $U_i:=G_{k_1}(B_{k_1}/k_1)$ and
add $D_k(B_{2k})/\pi_j$ if $k<N$. The correction is
$O_\delta(k_1^{-2})$, so $|U_i-1|\le C\delta$ on every draw.
Define
\[
 \mathfrak u(r):=\sum_{j=0}^N \binom Nj
     (r/C_Y)^j(1-r/C_Y)^{N-j}G_N(j/N).
\]
The first two derivatives are bounded by $C_\delta$ on
$[0,C_Y]$. Indeed differentiation gives the Bernstein averages
of first and second forward differences of $G_N(j/N)$ multiplied
by $N/C_Y$ and $N(N-1)/C_Y^2$ respectively. Use the uniform
derivative bounds on $G_N$. Also $|\mathfrak u-1|\le C\delta$
there by the uniform bounds on $G_N$. We have
\[
 \begin{aligned}
 \E[U_i]&=\E[G_N(B_N/N)]\\
        &=\mathfrak u(\E[Y_i])\\
        &=\mathfrak u(\varrho_i)+O_\delta(m^{-A'}),
 \end{aligned}
\]
where the first step telescopes the successive hypergeometric
corrections, the second step uses the binomial law with parameter
$p$, and the third step uses the derivative bound and the mean
estimate for $Y_i$.

For $|\log r|\le\delta$ take instead a binomial variable $Z$
with parameters $N,r/C_Y$. The probability of
$|C_Y Z/N-1|>3\delta$ is $e^{-\Omega_\delta(N)}$ by exponential
Markov applied to the sum of the centered Bernoulli variables.
Each centered summand has log moment at most $Cz^2$ for
$|z|\le1$ by Taylor expansion. The exact identity
\[
 \E[(N+1)/(C_Y(Z+1))]=(1-(1-r/C_Y)^{N+1})/r
\]
follows by shifting the index in the binomial sum. Outside
the reciprocal region the difference of the two statistics
is at most $C(N+1)$. Increasing $C_{A',\delta}$ gives
$\mathfrak u(r)=1/r+O(m^{-A'})$ in the stated interval.
\end{proof}

\begin{lemma}[Residual sample]
\label{lem:score_residual_moments}
For any fixed $A_*>0$, the multiplier of Lemma~\ref{lem:score_polynomial_mean} permits draws $J_i$ satisfying both bounds of Definition~\ref{def:score_moments}.
\end{lemma}
\begin{proof}
For a committed step satisfying the bounds of Definition~\ref{def:score_step}, let
$F:=G^{1/2}JG^{1/2}/t$ and $s_*:=C_sR$. For any fixed $A_*>0$ take the polynomial
$\mathfrak u$ and independent multipliers of Lemma~\ref{lem:score_polynomial_mean}.
Take $T,T_+,y_i$ as in the proof of Lemma~\ref{lem:score_ratio_mean},
so $\|T\|_{\op},\|T_+\|_{\op}\le1/4$ and $\|y_i\|\le C$.
Choose $A'$ as in Lemma~\ref{lem:score_polynomial_mean}.
We first subtract the explicit price. Set
\[
 \mathcal S:=M^{-1/2}(\widetilde G^+-G-G L_{\rm ex}\widetilde G^+)M^{-1/2}/t.
\]
For $B:=G^{1/2}M^{-1/2}$ and
$U:=G^{-1/2}\widetilde G^+G^{-1/2}-I$ we have
\[
 \begin{aligned}
 \mathcal S&=M^{-1/2}G J\widetilde G^+ M^{-1/2}/t\\
  &=(I-T)(M^{1/2}J M^{1/2}/t)(I-T_+)\\
  &=B^\top F(I+U)B,
 \end{aligned}
\]
where the first step follows from the definition of $J$, the
second step inserts the two factors of $M^{1/2}$ using $T,T_+$,
and the third step substitutes $F$ and $U$. In particular
$\|\mathcal S\|_{\op}\le C K_F/D$. Define
\[
 V_i':=t^2(\|\mathcal S^\top y_i\|^2+(K_F/D)^2\|T y_i\|^2).
\]
The bound on $\sqrt{V_i'}$ follows since $\|y_i\|\le C$.
For the row estimate note that $BB^\top=(I+W)^{-1}$ and
$y_i=B^\top v_i/\sqrt{\widehat h_i}$. Thus
\[
 \begin{aligned}
 \mathcal S^\top y_i
    &=B^\top(I+U)F(I+W)^{-1}v_i/\sqrt{\widehat h_i},\\
 T y_i&=B^\top(I-(I+W)^{-1})v_i/\sqrt{\widehat h_i},
 \end{aligned}
\]
where the first equation follows by substituting
$\mathcal S=B^\top F(I+U)B$ and $BB^\top=(I+W)^{-1}$.
The second follows from $T=I-B^\top B$ applied to $y_i$.
Use $\|(I-(I+W)^{-1})v_i\|\le C\|Wv_i\|$ and
$\|F\|_{\op}\le K_F/D$ to obtain the asserted upper bound on $V_i'$.

For $T$ draw the matrix $P:=I+2^j T^j$ with probabilities
$2^{-j}$ for $j\ge1$, using $I$ for $j>C_{A'}R$. Draw $P_+$
independently by the same rule for $T_+$. These matrices have
bounded operator norm and
\[
 \E[P]=(I-T)^{-1}+O_{\op}(m^{-A'}),\qquad
 \|(P-I)y_i\|\le2\|T y_i\|,
\]
where the first estimate follows by summing the truncated Neumann
series with $\|T\|_{\op}\le1/4$. The second follows from
$2^j\|T\|_{\op}^{j-1}\le2$ for $j\ge1$. Both estimates hold for $T_+$.

With a fresh standard Gaussian $g'$ and an independent
$U_i$ as above take
\[
 Z_i:=t(y_i^\top g')(y_i^\top P\mathcal S P_+ g')U_i.
\]
We have
\[
 \begin{aligned}
 \E[Z_i]
 &=t y_i^\top \E[P]\mathcal S \E[P_+]y_i\E[U_i]\\
 &=t y_i^\top(I-T)^{-1}\mathcal S(I-T_+)^{-1}y_i
            \mathfrak u(\varrho_i)+O_\delta(m^{-A'})\\
 &=\mu_i\mathfrak u(\varrho_i)+O_\delta(m^{-A'}),
 \end{aligned}
\]
where the first step uses Gaussian covariance and independence,
the second step uses the three expectation estimates, and the
third step follows from the factorization of $\mathcal S$ and
$a_i^\top J a_i/\widehat q_i=\mu_i$. The standard deviations of
the two Gaussian factors, with $tU_i$ included in the second,
are at most $C$ and $C\sqrt{V_i'}$ conditional on $P,P_+,U_i$.
Indeed
\[
 t\|P_+\mathcal S^\top P y_i\|
 \le C t(\|\mathcal S^\top y_i\|+(K_F/D)\|T y_i\|).
\]
The same norm estimate with the exact inverses in place of
$P,P_+$ proves $\mu_i^2\le C V_i'$ by Cauchy--Schwarz.

For $|z|\sqrt{V_i'}\le c$ we obtain
\[
 \log\E[\exp(z(Z_i-\E[Z_i]))]\le C z^2 V_i'.
\]
In fact the conditional product is a Gaussian quadratic form
of rank at most two with eigenvalues bounded in modulus by
$C\sqrt{V_i'}$. For each eigenvalue $x$ the centered log moment
is $-zx-\log(1-2zx)/2\le C z^2 x^2$. The conditional mean has
modulus at most $C\sqrt{V_i'}$ by the same deviation bounds.
Taylor expansion after centering this bounded mean gives the
same log moment estimate for the remaining randomness. These
bounds include $V_i'=0$ by direct substitution.

Let $\widehat V_i$ be the mean of $b$ independent squares of
\[
 t(y_i^\top\mathcal S g_1+(K_F/D)y_i^\top T g_2)
\]
using independent standard Gaussian pairs. Take $b$ independent
copies $Z_{ij}$ of the entire statistic $Z_i$, independent of
these squares, and set
\[
 J_i:=\frac1b\sum_{j=1}^b Z_{ij}-C' s_*\widehat V_i/b.
\]
For the average the centered log moment is bounded by
$Cz^2 V_i'/b$ on $|z|\le s_*$, since
$s_*\sqrt{V_i'}\le C C_s K_F R h/D=C C_s K_F a^2$ and $b$
can be sufficiently large. The correction has log moment at $s_*$
equal to
\[
 -\frac b2\log(1+2C's_*^2 V_i'/b^2)
       \le -C's_*^2 V_i'/(2b).
\]
Here we used the Gaussian square integral and took $b$ large
enough that $2C's_*^2 V_i'/b^2\le1/2$. At $-z$ for
$0\le z\le s_*$ its log moment is at most $2C' z s_* V_i'/b$
by the same formula. Choose $C'$ sufficiently large to pay the
centered cost at $s_*$, then $b$ sufficiently large. The bias
in $\E[Z_i]$ times $s_*$ is at most $m^{-A_*}/4$ for large $A'$.
This proves both moment assertions with room in the first one.
\end{proof}

\begin{lemma}[Conditional score bound]
\label{lem:conditional_score_bound}
For steps in Definition~\ref{def:score_step}, the update of Definition~\ref{def:score_precision} using Lemma~\ref{lem:score_residual_moments} satisfies $\E[e^{s_*d_i^+}]\le e^{m^{-A_*}+s_*d_i}+e^{-s_*\delta/2}$ conditionally for fixed $A_*>0$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:score_ratio_mean} and~\ref{lem:score_polynomial_mean}
give $\mathfrak u$ and $U_i$. Draw $J_i$ by
Lemma~\ref{lem:score_residual_moments}.
In these constructions take the error exponent $A_*+1$ in place
of $A_*$ to absorb the polynomial approximation error.

Define $h_i^G:=\|v_i\|^2$. The factor $1+\theta t/\sqrt n$ gives
the same decrement $t\eta_t$ in the true and stored log scores.
With $\widetilde q_i^+:=a_i^\top(\widetilde G^+)^{-1}a_i$,
\[
 \begin{aligned}
 d_i^+-d_i
 &=\log(\widetilde q_i^+/q_i)
      +t\lambda_i+.9\gamma_{\rm r} Rt^2(v_i^\top V)^2/\widehat h_i+J_i\\
 &\le t(\lambda_i-L_i/h_i^G)+J_i-\mu_i/\varrho_i,
 \end{aligned}
\]
where the first step follows from the common translation, and
the second step uses $\log x\le x-1$ with the exact identity
$q_i-\widetilde q_i^+=a_i^\top(L_{\rm ex}+J)a_i$ and
$.9\varrho_i\le1$ for the rank-one term.
When $|d_i|\le\delta$, the inequality
$|1/\varrho_i-1|\le3\delta$ gives $\lambda_i\le L_i/h_i^G$.
In this case
\[
 \begin{aligned}
 \log\E[\exp(s_*d_i^+)]
 &\le s_*d_i+\log\E[\exp(s_*(J_i-\mu_i/\varrho_i))]\\
 &\le s_*d_i+(1+s_*|\mu_i|)m^{-A_*-1}\\
 &\le s_*d_i+m^{-A_*},
 \end{aligned}
\]
where the first step uses $\lambda_i\le L_i/h_i^G$, the second
step uses the first moment bound and the reciprocal approximation,
and the third step uses $s_*|\mu_i|\le C s_*tK_F/D=O(1)$
for sufficiently large $m$.

For $d_i<-\delta$, Definition~\ref{def:score_increments} gives
$\lambda_i=\varrho_i(L_i-3\delta|L_i|)/h_i^G$.
Since $\varrho_i<1$ and $|L_i|/h_i^G\le\|L_0\|_{\op}$,
we obtain $t|\lambda_i-L_i/h_i^G|\le Ch$ by Definition~\ref{def:score_step}.
To center $J_i$, note that $|\mu_i|/\varrho_i\le tK_F/D$.
By Definition~\ref{def:score_polynomial}, $|\mathfrak u(\varrho_i)|\le1+C\delta$.
It follows that $|\mu_i(\mathfrak u(\varrho_i)-1/\varrho_i)|\le CtK_F/D$.
We have
\[
 \log\E[\exp(s_*d_i^+)]
 \le s_*(-\delta+C h+C t K_F/D)+m^{-A_*}
 \le -s_*\delta/2,
\]
where the first step follows from the conditional moment bound for
$J_i-\mu_i\mathfrak u(\varrho_i)$ in Lemma~\ref{lem:score_residual_moments}.
The second step follows from $t\le h=a^2/D$, since
$h+tK_F/D+m^{-A_*}/s_*=o(\delta)$ for fixed $\delta>0$.
This proves the stated one-step
bound.
\end{proof}

\begin{lemma}[Cost]
\label{lem:conditional_score_cost}
The update of Lemma~\ref{lem:conditional_score_bound} averages $O(1)$ solves, stored and sparse products and operations per row, with $\poly(R)$ maxima. For $\mathfrak u$ work is $\poly(R)$ and depth $\poly(\log R)$.
\end{lemma}
\begin{proof}
Use the samples of Lemmas~\ref{lem:score_ratio_mean}--\ref{lem:score_residual_moments}
with common levels, degrees and Gaussian columns across rows
and fresh randomness at each repetition.
Apply $M^{-1}A^\top\diag(\sqrt w/k)$ to a standard Gaussian column to draw a Gaussian with covariance $M^{-1}$.
Store $M^{-1/2}g$ for a conceptual standard normal $g$. An
application of $M^{-1/2}B'M^{-1/2}$ to a represented vector
uses $M^{-1}B'$ on its stored image. Inner products with every
$y_i$ use one multiplication by $A$ and division by
$\sqrt{\widehat q_i}$ on each row. This realizes the polynomials,
$\mathcal S$ and its transpose by the permitted systems and
products with the stored matrices and $L_{\rm ex}$. The scalar
polynomial $\mathfrak u$ is used in the expectation calculation.
Drawing $J_i$ does not require evaluating it at the true ratio.

For even $k$, both beta integrals in $Y_i$ use $O(k)$ operations
per row. Expand the integer power of $1-z$ in the beta density
successively and integrate each polynomial piece. The
hypergeometric average in $D_k(j)$ likewise takes $O(k)$
operations by successive binomial coefficients. A uniform
draw uses $\exp(-(g_1^2+g_2^2)/2)$ for independent scalar standard
Gaussians by polar integration. The levels may be drawn by
successive continuation tests, stopping at the cutoff. Their
expected sizes are bounded since $\sum_j 2^j\pi_j<\infty$,
and the polynomial degrees of the randomized matrix operations
have geometric tails. Independence at the successive levels
bounds the expected product of the costs by a constant, including
the $b$ full repetitions. The expected parallel depth
is $O(\mathcal T_d)$, since the scalar loops on the rows
run in parallel with the common sizes. All cutoffs are polynomial
in $R$.
Finally the Bernstein sum for $\mathfrak u$ uses only polynomial
work and polylogarithmic depth in $R$ by parallel products
and summation.
\end{proof}

\section{Data structure for maintaining trial estimates}
\label{sec:trial_estimates}

\subsection{Main result}
\label{subsec:trial_estimates_main_result}

\begin{theorem}[\textnormal{\textsc{MaintainTrials}}]
\label{thm:maintain_trials}
Let $A\in\R^{m\times n}$ have full column rank and nonzero rows $a_i^\top$ for $i\in[m]$.
Let $R:=C_\lambda\ell$, $D:=\sqrt R$ and $h:=a^2/D$ as in Definition~\ref{def:delayed_parameters}.
Assume $m\ge m_0$, $n\ge C_nR$, $m\ge nR^{C_m}$ and $\mathcal T_d=\Omega(R)$.
As in Definition~\ref{def:permitted_systems}, $O(s)$ time means $O(s\mathcal T_w)$ work
and $O(s\mathcal T_d)$ parallel depth.
For weights and row scales $w,k\in\R_{>0}^m$ and a delayed Gram matrix $G\in\mathbb S_{++}^n$, let
\[
 M:=A^\top\diag(w/k^2)A,\quad W:=G^{-1/2}MG^{-1/2}-I,\quad
 v_i:=G^{-1/2}a_i/k_i,\quad q_i:=a_i^\top G^{-1}a_i .
\]
Let $\Gamma:=T_j M_0^{-1/2}$ be the public frame at cell $j$ with root Gram matrix $M_0$
from Theorem~\ref{thm:maintain_frame}. Let $Z_{\rm p},Z_{\rm i}\in\mathbb S^n$ be the primal and inverse
approximations of Theorem~\ref{thm:maintain_prices}. For the log estimates $l'$ of
Theorem~\ref{thm:maintain_scores}, let $\widehat q_i:=\exp(l_i')$, $\widehat h_i:=\widehat q_i/k_i^2$ and
$\mathcal I:=\{i\in[m]:\widehat h_i\ge(1-\rho/8)H\}$ as in Definition~\ref{def:delayed_coordinates},
where $\rho:=.01$ and $H:=L^2$. Assume $\log q_i-l_i'\le\delta$ and $\|v_i\|^2\le(1+\rho/8)H$
for $i\in[m]$ at a completed input of Definition~\ref{def:public_trial_matrices}.

Fix $A_*>0$ and let $K:=\lceil C_KR\rceil$ for a sufficiently large constant $C_K$.
Let $\mathfrak u$ be the polynomial of Lemma~\ref{lem:score_polynomial_mean} satisfying
$|\mathfrak u(r)-1/r|\le m^{-A_*}$ for $|\log r|\le\delta$, and let $K_F$ bound
$D\|F\|_{\op}$ in Definition~\ref{def:score_step}.
For trial increments $X\in\R_{\ge0}^m$ supported on $\mathcal I$, let
$C_X:=\sum_i X_i v_i v_i^\top$. The data structure \textnormal{\textsc{MaintainTrials}}
(Algorithms~\ref{alg:maintain_trials} and~\ref{alg:trial_checks}) estimates the three terms
\[
 \begin{gathered}
 J_0(X):=\|C_X\|_\F^2,\qquad
 J_1(X):=\sum_{i\in\mathcal I}X_i\mathfrak u(q_i/\widehat q_i)
                 \frac{v_i^\top E_*v_i}{\widehat h_i},\\
 J_2(X):=\tr[C_X(E_*^2+K_F^2 W^2)],\qquad
 E_*:=W+Z_{\rm p}-Z_{\rm i} .
 \end{gathered}
\]
Let $\mathcal D:=\{d\in\R^m:d_i=0\text{ for }i\notin\mathcal I\}$. For signed weights $d\in\mathcal D$,
define $J_j(d)$ by replacing $X$ with $d$. The data structure supports the following procedures.
\begin{itemize}
\item[(a)] $\textnormal{\textsc{Initialize}}(M_0\in\mathbb S_{++}^n)$.
It takes the root Gram matrix $M_0$ as input and initializes its member {\rm mFrame} at $M_0$.
It prepares three independent sets of four Gaussian arrays for estimation, decisions and commitment.
Each stored array has $K$ independent columns with distribution $\mathcal N(0,M_0^{-1}/K)$.
The running time is $O(R)$.
\item[(b)] $\textnormal{\textsc{Query}}(d\in\mathcal D\subseteq\R^m)$.
It takes signed weights $d$ with envelope $|d_i|\le d_i^+$ as input.
A single full vector has $\sum_i d_i^+\le C\sqrt n$. A batch of $\poly(R)$ vectors shares a
compacted list of length $n\poly(R)+\exp(o(R))$. Each vector may also contain a multiple
in $[0,1]$ of a common nonnegative vector of mass at most $C\sqrt n$ supported outside the list,
as in Definition~\ref{def:matrix_batches}.
It returns estimates $(\widehat P_0,\widehat P_1,\widehat P_2)\in\R^3$ of the values
$P_j(d)$ of Definition~\ref{def:matrix_trial_traces} for each vector, or reports failure.
Let $u_i^\circ:=\Gamma^\top a_i/k_i$ and $C(d):=\sum_i d_i u_i^\circ(u_i^\circ)^\top$.
For a fixed input independent of the estimation arrays with $\|C(d^+)\|_\F\le C$,
\[
 \Pr[\max_{0\le j\le2}|P_j(d)-J_j(d)|>x]\le C e^{-cKx^2}
 \qquad(C/\sqrt K\le x\le1).
\]
For any fixed $J>0$, the numerical error $\max_j|\widehat P_j-P_j(d)|$ is at most $R^{-J}$
except with probability $e^{-\Omega(K)}$, counting failure as an error.
The running time is $O(1)$ per batch for either input form.
\item[(c)] $\textnormal{\textsc{Compare}}(d\in\mathcal D\subseteq\R^m,I=[a_0,a_1]\subset\R)$.
It takes trial weights $d$ and an interval $I$ of fixed positive length as input.
On success it returns one bit indicating the upper or lower side, using the decision arrays and a fresh
uniform draw. If an evaluation fails, a time allowance is exceeded or a further refinement
is needed after $N_f$ refinements in the same search, it returns \textnormal{\textsc{Fail}}
and ends the search. Here $N_f$ is the fixed refinement limit of Definition~\ref{def:comparison_inputs}.
For the adaptive requests of Lemma~\ref{lem:binary_decisions} with at most $C_N R\log R$
sensitive comparisons, all ideal arguments have error at most $R^{-.3}$ through the prescribed
limits except with probability $R^{-A_*}$. The running time is $O(1)$ per call and $O(1)$
in total after setup for a search with $O(\log^2 R)$ requests and at most $N_f$ refinements.
\item[(d)] $\textnormal{\textsc{Test}}(t\in[t_{\min},\widehat h_{\rm time}],v\in(0,\chi],\widehat B_{\rm aug}\in\R^{k'+1})$.
It takes the duration $t$, rate $v$ and proposed augmented vector $\widehat B_{\rm aug}$ as input.
Here $t_{\min}:=m^{-20}$, $\chi>0$ is the rate cap and
$\widehat h_{\rm time}:=\min\{h,C_{\rm time}h/(u^2+b_j^2)\}$ as in Definition~\ref{def:trial_force}.
Let $u^2:=1+\|s\|_w^2+\|Y_d\|^2$ as in Definition~\ref{def:direction_tests}, let $b_j$ be the clock value
of Lemma~\ref{lem:pole_tracking} and let $k'=O(R)$ be the number of columns of $U_H$ in Lemma~\ref{lem:sampled_correction}.
It recomputes the impulse $X$ at $\widehat B_{\rm aug}$ and returns only the joint
\textnormal{\textsc{Pass}} or \textnormal{\textsc{Fail}} decision.
Let $\widehat P_j$ be the estimate of $J_j(X)$ from the commitment arrays for $j=0,1,2$.
Fix sufficiently small tolerances $\epsilon_0,\epsilon_1,\epsilon_2>0$.
With probability at least $1-m^{-A_*}$ per segment, the following bounds hold through
the first rejection on the valid prefix, as in Lemma~\ref{lem:trials_test}.
Each computed first estimate satisfies $|\widehat P_0-J_0(X)|\le\epsilon_0(1+J_0(X))$.
When $3\widehat P_0/(D C_b h)\le .45$, each subsequent estimate satisfies
$|\widehat P_j-J_j(X)|\le\epsilon_j$ for $j=1,2$.
The running time is $O(1)$.
\end{itemize}
\end{theorem}
\begin{proof}

\textbf{Proof of Part (a).}
By Lemmas~\ref{lem:trials_initialize} and~\ref{lem:trial_draws}, {\rm mFrame} starts at $M_0$ and the three sets of
arrays have the stated joint law. Lemma~\ref{lem:trials_initialize_time} gives $O(R)$ time in total.

\textbf{Proof of Part (b).}
Use the estimation arrays. For either input form,
Lemma~\ref{lem:trials_evaluate} gives the numerical precision and
Lemma~\ref{lem:trials_query_time} gives $O(1)$ time for the whole
batch. For a fixed independent input with the stated envelope,
Lemma~\ref{lem:trials_query} gives the
claimed tail for $P_j(d)$. Counting a failed evaluation as an error,
for $C/\sqrt K\le x\le1$ we have
\[
 \Pr[\max_j |\widehat P_j-J_j(d)|>x+R^{-J}]
 \le C e^{-cKx^2}+e^{-\Omega(K)},
\]
where we take the union of the deviation event for $P_j(d)$ and
the failure of the numerical estimate on the same arrays.

\textbf{Proof of Part (c).}
Use the decision arrays. Each completed comparison
releases one bit. Lemma~\ref{lem:trials_compare} bounds the error
of the ideal arguments by $R^{-.3}$ through the prescribed limits
except with probability $R^{-A_*}$. The simultaneous calculation,
all lookups and at most $N_f$ refinements together take $O(1)$ time
per search after setup by Lemma~\ref{lem:trials_compare_time}.

\textbf{Proof of Part (d).}
Use the separate commitment arrays.
Lemma~\ref{lem:trials_test} recomputes the impulse and returns only
the joint bit. Its first comparison uses the error scaled by
$1+J_0(X)$. Passage on this event bounds $J_0(X)$, so the additive
estimates apply to the remaining comparisons. The same lemma gives
these bounds through the first rejection with failure probability
at most $m^{-A_*}$ per segment. Lemma~\ref{lem:trials_test_time}
gives $O(1)$ time for the test.
\end{proof}

\subsection{An elementary scalar response}
\label{subsec:elementary_scalar_response}

\begin{definition}[Row cost and response]
\label{def:scalar_response}
For $w_i>0$ define $m_i(x):=(\beta_i x/w_i)(1+x/(2w_i))$.
For a response $r_i$ define
\[
 J_i(x):=x r_i(x)-\int_0^x r_i(t)\d t.
\]
\end{definition}

\begin{definition}[Response accuracy]
\label{def:response_accuracy}
Fix $\epsilon_0>0$ small. For the response $r_i$ and cost $J_i$ of Definition~\ref{def:scalar_response}, require $r_i,r_i',J_i$ to approximate $.95m_i$, $.95m_i'$ and the cost for $.95m_i$ to relative error $\epsilon_0$ on $(0,\infty)$, with $.45x m_i(x)\le J_i(x)\le1.01x m_i(x)$.
\end{definition}

\begin{lemma}[Smooth response]
\label{lem:response_construction}
There is a smooth increasing response satisfying Definition~\ref{def:response_accuracy} with $r_i(0)=0$ by continuity.
\end{lemma}
\begin{proof}
We specify the inverse first. Locally define
$A x+B x^2:=.95R m_i(x)$, with $A,B\ge0$.
For $A=B=0$ the answer is $e^z$. Otherwise define
\[
 a:=A e^z,\qquad b:=B e^{2z},\qquad
 L:=1+\log(1+a+b),\qquad
 q_0:=\log(1+(a/L+b/(L+\sqrt{bL}))/10).
\]
Starting at $q_0$, take a fixed number $N$ of Newton iterations
on $q-a e^{-q}-b e^{-2q}=0$. Return $x(z):=e^{z-q_N}$
and define $R r_i(x(z)):=q_N$.

Let $q$ be the exact root and define
$\bar x:=e^{z-q}$, $p:=A\bar x$ and $s:=B\bar x^2$.
Then $q=p+s$, $a=p e^q$, $b=s e^{2q}$ and
$1+q\le L\le1+3q$. The latter estimates use
$e^q\le1+q e^q$ and $1+q e^{2q}\le e^{3q}$.
For $q\ge1$ we have
\[
 e^{q_0-q}=e^{-q}+
 \tfrac1{10}(p/L+s/(L e^{-q}+\sqrt{sL})).
\]
The expression is at most $e^{-1}+.2<1$ and at least a
positive constant since $p$ or $s$ is at least $q/2$.
For $q\le1$, $(a+b)/10\le q e^2/10\le e^q-1$.
Thus for $m_0:=\min\{q,1\}$, $m_1:=m_0/(1+q)$ and
$e_j:=q-q_j$, we have $0\le e_0\le C m_0$.

We also have $|e_0^{(k)}|\le C m_1$ for $1\le k\le3$,
with derivatives in $z$. Indeed
\[
 q'=\frac{p+2s}{1+p+2s},\qquad
 p'=\frac p{1+p+2s},\qquad s'=\frac{2s}{1+p+2s}.
\]
For $q\le1$, the first three derivatives of $q,a,b,L$ are
$O(q)$ and those of $\sqrt b=\sqrt B e^z$ are bounded.
Both fractions in $q_0$ have derivatives $O(q)$ since their
denominators are at least one. For $q\ge1$ the first three
derivatives of $q,p,s,L$ are bounded by the formulas above and
the logarithm of the sum of exponentials for $L$.
The first three derivatives of $\log p,\log s,\log L$ for
nonzero terms are $O(1/q)$. In the expression for $e^{q_0-q}$
the second fraction is $t^2/(t+v)=t-vt/(t+v)$ for
$t:=\sqrt{s/L}$ and $v:=e^{-q}$.
The derivatives of $t$ are $O(1/q)$ and those of $v$ are
$O(v)$. When $t>0$ the fraction $t/(t+v)$ has bounded
derivatives since it is $(1+\exp(\log v-\log t))^{-1}$.
When $t=0$ the whole term vanishes identically.
Taking the logarithm proves the derivative bound.

For $e:=e_j$ we have
\[
 e_{j+1}=\frac{pJ(e)+sJ(2e)}{1+p \exp(e)+2s \exp(2e)}
      =e^2 T_0(e,z),\qquad J(v):=(v-1)e^v+1,
\]
where the first step follows by substituting $q_j=q-e$ into Newton's
formula and using $q=p+s$. The second step follows by factoring out
$e^2$, since $J(0)=J'(0)=0$.
On $[0,C]$ the ratio $J(v)/(v e^v)$ is nonnegative and
bounded strictly below one, with continuous value zero at zero.
Taking the interval large enough for both arguments gives
$0\le e_{j+1}\le\theta' e_j$ for a fixed $\theta'<1$.
The function $T_0$ and its first three derivatives in $e$ are
bounded uniformly. Its derivatives of orders one through three
in $z$, including mixed derivatives through order three, are
$O(m_1)$ at fixed $e$. Indeed divide numerator and denominator
by $1+q$. The denominator stays at least one, the derivatives
of $1/(1+q),p/(1+q),s/(1+q)$ are $O(m_1)$ by the displayed
derivative identities and $J(v)/v^2$ extends smoothly to zero.

Consequently $e_N/m_0$ and $e_N^{(k)}/m_1$ for $1\le k\le3$
tend uniformly to zero as $N$ increases.
For the first ratio this follows from the contraction.
Induct on $k$ for the others after differentiating $e^2 T_0$.
At every fixed iteration the ratios are bounded. The coefficient
of $e_j^{(k)}$ is $O(e_j)$, hence at most $1/2$ in absolute
value after a fixed number of iterations. In every remaining
term there is a lower positive derivative tending to zero
after division by $m_1$, or a factor $e_j^2$ times an explicit
$z$ derivative of $T_0$ of size $O(m_1)$. The geometric
recurrence proves uniform convergence.

Now $x=\bar x\exp(e_N)$ and
\[
 x'/x=(1+p+2s)^{-1}+e_N'.
\]
This is positive and at most one for fixed sufficiently large
$N$, since the first term has gap at least $c m_0$ below one.
The next two derivatives of $\log x$ after its first are bounded
by $C/(1+q)$, giving the estimates for $x''$ and $x'''$.
Also $\bar x$ ranges from zero to infinity, so $x$ is an
increasing bijection onto $(0,\infty)$. This defines $r_i$.
We have $q_N=q-e_N$ and $x/\bar x\to1$ uniformly.
Furthermore
\[
 R x r_i'(x)=(x'/x)^{-1}-1
            =p+2s+O((1+q)^2|e_N'|),
\]
where the first step follows by differentiating
$\log x+Rr_i(x)=z$ with respect to $z$. The second step follows by
expanding the reciprocal of $(1+p+2s)^{-1}+e_N'$,
using $(1+p+2s)|e_N'|\le1/2$ for sufficiently large $N$.
The last error divided by $q$ tends uniformly to zero, giving
both relative error claims. Finally $J_i(x)=\int_0^x t r_i'(t)\d t$.
Replacing $r_i'$ by $.95m_i'$ gives its elementary estimate with
the stated accuracy. For the monomials of degrees one and two
the primitive costs are respectively $1/2$ and $2/3$ times
the endpoint product. This proves the inequalities.
In the commitment test of $M_2$ use the elementary cost with
$\epsilon_0$ smaller than the fixed slack of the test.
The exact primitive is used only in the analysis.
\end{proof}

\begin{lemma}[Inverse response]
\label{lem:scalar_response}
For $r_i$ of Lemma~\ref{lem:response_construction}, $\log x+Rr_i(x)=z\in\R$ uniquely defines $x=x(z)>0$ with $0<x'\le x$ and $|x^{(k)}|\le C_kx'$. For fixed $k\ge1$, $x,x^{(k)},r_i(x)$ take $O(1)$ operations.
\end{lemma}
\begin{proof}
Use the inverse in Lemma~\ref{lem:response_construction}. Strict monotonicity gives uniqueness and $x'=x/(1+Rxr_i')$.
For any fixed higher order the same bounds on the initial
error derivatives and the mixed derivatives of $T_0$ hold, with
constants depending on that order. Indeed the rational formulas
for $p',s'$, the logarithm of the exponential sum and the
fraction $t/(t+v)$ have the same derivative bounds at each
fixed order by repeated differentiation. The finite recurrence
then gives $|e_N^{(k)}|\le C_{k,N}m_1$ for every fixed $k$.
Hence derivatives of $\log x$ of every positive fixed order
are $O_k(1/(1+q))$ at the chosen $N$. Differentiating the
exponential gives the bound relative to $x'$, and differentiating
the fixed sequence of operations gives the evaluations.
\end{proof}

\subsection{Trial directions and comparisons}
\label{subsec:trial_directions}

\begin{definition}[Inputs to a trial]
\label{def:trial_inputs}
Let $\mathcal I:=\{i\in[m]:\widehat h_i\ge(1-\rho/8)H\}$ be the active set of Definition~\ref{def:delayed_coordinates}.
Let $\Gamma:=T_jM_0^{-1/2}$ be the public frame of Theorem~\ref{thm:maintain_frame}.
Let $Z_{\rm p},Z_{\rm i}$ and $Z_c\succeq0$ be the price matrices of Theorem~\ref{thm:maintain_prices}
and Lemma~\ref{lem:pole_tracking}. The primal matrix $Z_{\rm p}$ is represented by congruence with
$G^{-1/2}$ and the inverse matrices $Z_{\rm i},Z_c$ by congruence with $G^{1/2}$.
Let $\mathsf V,\mathsf A$ be the matrices in Lemma~\ref{lem:trusted_projection} and $U_H$ the matrix
in Lemma~\ref{lem:sampled_correction}. For $Y_d:=\mathsf V^\top\diag(w)s$, let
$u^2:=1+\|s\|_w^2+\|Y_d\|^2$ and $J_L:=u^2 I/D$ as in Definition~\ref{def:direction_tests}.
Take $\sigma,p_i^0$ and $p_i>0$ as inputs and let $\varrho_i:=q_i/\widehat q_i$.
\end{definition}

\begin{definition}[Force and duration of a trial]
\label{def:trial_force}
Let $Z_{\rm p},Z_{\rm i},Z_c$ be the price matrices and $Y_d$ the projected vector of Definition~\ref{def:trial_inputs}.
For a trial of duration $t>0$, define
\[
\begin{gathered}
 P_*:=(W+Z_{\rm p})/D,\qquad L_0:=Z_{\rm i}/D,\qquad
 E_*:=D(P_*-L_0),\qquad \nu_i^c:=v_i^\top Z_c v_i ,\\
 L_i:=v_i^\top L_0 v_i,\qquad
 \lambda_i:=(L_i-3\delta|L_i|)/\widehat h_i,\qquad
 \eta_t:=\log(1+\theta t/\sqrt n)/t,\\
 F_i:=\sigma+\zeta_i(p_i^0+(u_i')^\top Y_d)
              -\lambda_i/2-\eta_t/2+\epsilon_c\nu_i^c/D .
\end{gathered}
\]
Let $b_j$ be the clock value comparable to $1+\|P\|_\F$ in Lemma~\ref{lem:pole_tracking} and define
\[
 \widehat h_{\rm time}:=\min\{h,C_{\rm time}h/(u^2+b_j^2)\}.
\]
\end{definition}

\begin{definition}[Direction of a trial]
\label{def:trial_direction}
Let $Z_c$ be the inverse matrix of Definition~\ref{def:trial_inputs} and let
$\nu_i^c:=v_i^\top Z_c v_i$ as in Definition~\ref{def:trial_force}.
For the matrix $U_H$ with $O(R)$ columns in original coordinates from Lemma~\ref{lem:sampled_correction}, define
\[
 \begin{gathered}
 y_i^0:=\zeta_i U_H^\top a_i/k_i,\qquad
 y_i:=(y_i^0,\nu_i^c/\sqrt D),\\
 B_H:=\sum_i X_i y_i^0,\qquad L_c:=\sum_i X_i\nu_i^c,\qquad
 B_{\rm aug}:=(B_H,L_c/\sqrt D).
 \end{gathered}
\]
\end{definition}

\begin{definition}[Response at a trial]
\label{def:trial_response}
Let $y_i:=(y_i^0,\nu_i^c/\sqrt D)$ and $B_{\rm aug}:=(B_H,L_c/\sqrt D)$ as in Definition~\ref{def:trial_direction}.
Set $X_i:=0$ for $i\notin\mathcal I$. For $i\in\mathcal I$, the response $r_i$ of Lemma~\ref{lem:scalar_response}
and the increment $X_i$ satisfy
\[
\begin{gathered}
 .93m_i(x)\le r_i(x)\le .97m_i(x),\\
 \ell_i:=\gamma Rt y_i^\top\widehat B_{\rm aug},\qquad
 X_i=vt p_i\exp(R(tF_i-r_i(X_i))-\ell_i).
\end{gathered}
\]
Require $\|\widehat B_{\rm aug}-B_{\rm aug}\|\le R^{-20}$,
with $\widehat B_H$ denoting the proposed first coordinates.
\end{definition}

\begin{definition}[Quantities for the trial caps]
\label{def:trial_cap_quantities}
For the increments $X_i$ and responses $r_i$ of Definition~\ref{def:trial_response}, define
\[
\begin{aligned}
 C_X&:=\sum_i X_i v_i v_i^\top,\quad
 C_u:=\sum_i X_i u_i'(u_i')^\top,\quad b_X:=\sum_i X_i\zeta_i u_i',\\
 M_1&:=\sum_i X_i m_i(X_i),\qquad b_L^2:=b_X^\top J_L b_X,\\
 M_2&:=\sum_i(X_i r_i(X_i)-\int_0^{X_i}r_i(x)\d x)/t
       +\gamma\|B_{\rm aug}\|^2/2,\\
 B_1&:=M_2+\|C_X\|_\F^2/D+H b_L^2 .
\end{aligned}
\]
\end{definition}

\begin{definition}[Trial impulse and caps]
\label{def:trial_impulse}
For the impulse $X$ of Definition~\ref{def:trial_response}, let $B_1$ and $C_X$ be the scalar and matrix
of Definition~\ref{def:trial_cap_quantities}. Require
\[
 B_1\le C_b h,\qquad \tr[C_X(E_*^2+K_F^2 W^2)]\le\eta_0 .
\]
Here $K_F$ is the fixed constant of Theorem~\ref{thm:maintain_trials}.
On commitment require the two directional tests for $b_X$ and $\widehat B_H$ in
Definition~\ref{def:direction_tests} with the constant from Lemma~\ref{lem:sampled_correction}.
\end{definition}

\begin{definition}[Gain of a trial]
\label{def:trial_gain}
Using the polynomial $\mathfrak u$ of Lemma~\ref{lem:score_polynomial_mean}, set
\[
\begin{aligned}
 g_0&:=\frac{H}{Rt}(vt\sum_{\rm active}p_i-\sum_i X_i),\\
 g&:=g_0+\frac{H}{2D}\sum_i X_i\mathfrak u(\varrho_i)
          \frac{v_i^\top E_*v_i}{\widehat h_i}
          +c_3\|C_X\|_\F^2/D+c_4 H b_L^2 .
\end{aligned}
\]
\end{definition}

For $k_0>0$ use the normalized caps and gain
\begin{equation}\label{eq:normalized_search_caps}
 \begin{gathered}
 C_1':=\frac{3M_2}{C_b h},\quad C_2':=\frac{3J_0(X)}{D C_b h},
 \quad C_3':=\frac{3H b_L^2}{C_b h},\quad
 C_4':=\frac{J_2(X)}{\eta_0},\\
 \mathcal C:=\max_{1\le i\le4}C_i',\qquad d:=g/(k_0 h).
 \end{gathered}
\end{equation}

In Algorithm~\ref{alg:maintain_trials}, let $Z_{\rm p,o}:=G^{1/2}Z_{\rm p}G^{1/2}$ and
$Z_{\rm i,o}:=G^{-1/2}Z_{\rm i}G^{-1/2}$ be the stored matrices. In the frame $\Gamma$ let
\[
 D_p:=I-\Gamma^\top G\Gamma,\quad B_0:=\Gamma^\top(M-G)\Gamma,\quad
 B:=\Gamma^\top(M-G+Z_{\rm p,o}-GZ_{\rm i,o}G)\Gamma
\]
as in Definition~\ref{def:public_trial_matrices}. For $i\in\mathcal I$ let
$\varphi_i(s):=\mathfrak u_e(s/\widehat h_i)/\widehat h_i$, where $\mathfrak u_e$ is the bounded $C^2$
extension of $\mathfrak u$ from $[0,2]$ in the proof of Lemma~\ref{lem:matrix_pilot}.
The member {\rm mFrame} of \textsc{MaintainTrials} maintains the factor $\Gamma$ for the current segment.
For the stored arrays $M_0^{-1/2}X_j$ supplied to \textsc{Evaluate}, write $Y_{ij}:=(\Gamma X_j)^\top a_i\in\R^K$.

For Algorithm~\ref{alg:trial_checks}, let $s(x):=e^{-1/x}$ for $x>0$ and $s(x):=0$ otherwise.
Let $\varepsilon:=R^{-A_0}$, $p(x):=\varepsilon+(1-2\varepsilon)s(x)/(s(x)+s(1-x))$ and $\delta':=R^{-b'}$
for sufficiently large $A_0$ and fixed $b'>0$ as in Definitions~\ref{def:binary_rule}
and~\ref{def:comparison_inputs}. Each search allows $N_f$ refinements. A failed operation or
an exhausted time allowance causes the calling procedure to report failure.

\begin{algorithm}[!ht]
\caption{\textsc{MaintainTrials} initialization and matrix estimates}\label{alg:maintain_trials}
\begin{algorithmic}[1]
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\State \textbf{data structure} \textsc{MaintainTrials} \Comment{Theorem~\ref{thm:maintain_trials}}
\State \textbf{members}
  \State \hspace{\algorithmicindent} \textbf{private} $M_0\in\mathbb S_{++}^n$, $K\in\mathbb Z_{>0}$ \Comment{Root Gram matrix and array width}
  \State \hspace{\algorithmicindent} \textbf{private} $M_0^{-1/2}X_j\in\R^{n\times K}$, $j\in\{0,1,2,3\}$ \Comment{Three independent sets}
  \State \hspace{\algorithmicindent} \textbf{public} \textsc{MaintainFrame} {\rm mFrame} \Comment{Algorithm~\ref{alg:maintain_frame}}
  \State \hspace{\algorithmicindent} \textbf{private} $\mathcal I\subseteq[m]$ \Comment{Active rows}
  \State \hspace{\algorithmicindent} \textbf{private} $(p_{0,a})_{a\in[q]}\in[0,1]^q$, $q\in\mathbb Z_{\ge0}$, $q=O(\log^2 R)$ \Comment{Initial search probabilities}
\State \textbf{end members}
\Procedure{Initialize}{$M_0\in\mathbb S_{++}^n$}\Comment{Lemmas~\ref{lem:trials_initialize}--\ref{lem:trials_initialize_time}}
  \State {\rm mFrame}.\Call{Initialize}{$M_0$}. \Comment{Algorithm~\ref{alg:maintain_frame}}
  \State $K\gets\lceil C_KR\rceil$. Allocate separate sets for estimation, decisions and commitment.
  \For{each set and $j\in\{0,1,2,3\}$}
    \State Draw $X_j\in\R^{n\times K}$ with independent $\mathcal N(0,1/K)$ entries. Store $M_0^{-1/2}X_j$.
    \State Retain the root inner products and the images on high degree rows.
  \EndFor
\EndProcedure

\Procedure{Query}{$d\in\mathcal D\subseteq\R^m$}\Comment{Lemmas~\ref{lem:trials_query} and~\ref{lem:trials_query_time}}
  \State \Return \Call{Evaluate}{$d$, estimation arrays} for the batch. \Comment{Algorithm~\ref{alg:maintain_trials}}
\EndProcedure

\algrenewtext{Procedure}[2]{\textbf{private} \algorithmicprocedure\ \textproc{#1}(#2)}
\Procedure{Evaluate}{$d\in\mathcal D,(X_j)_{j=0}^3\in(\R^{n\times K})^4$}\Comment{Lemmas~\ref{lem:trials_evaluate} and~\ref{lem:trials_evaluate_time}}
  \State $S\gets$ rows sampled for the diagonal changes in $M,G$ from $M_0$, independently of the arrays.
  \State $(Y_{ij})_{i\in S,\,0\le j\le3}\gets$ {\rm mFrame}.\Call{Query}{$S$}. \Comment{Algorithm~\ref{alg:maintain_frame}}
  \State Use $Y_{ij}$ on $S$ and the exact thin terms for the short products with $D_p,B_0,B$.
  \For{$j\in\{0,1,2,3\}$ in parallel}
    \State $H_j\gets X_j^\top D_p X_j$, $H_{c,j}\gets H_j-\tr[H_j]I_K/K\in\mathbb S^K$ from the sampled products.
    \State \textbf{if} $\tr[H_{c,j}^{2K}]>(1/4)^{2K}$ \textbf{then} \Return \textsc{Fail}.
    \State Bisect for $\alpha\in[1/2,3/2]$ with $Q_j\gets(\alpha I_K-H_{c,j})^{-1}$ and $\tr[Q_j]=K$. \Comment{Lemma~\ref{lem:inverse_bisection}}
    \State $W_j\gets X_j Q_j X_j^\top\in\mathbb S^n$ in factored form.
  \EndFor
  \State Sample the full part using its envelope. Scale a common sample only after selection.
  \State Form $\widetilde d\in\R^m$ on the reweighted sample and the compacted list. $I\gets$ their union.
  \State $(Y_{ij})_{i\in I,\,0\le j\le3}\gets$ {\rm mFrame}.\Call{Query}{$I$}. \Comment{Algorithm~\ref{alg:maintain_frame}}
  \State $X_j^\top u_i^\circ\gets Y_{ij}/k_i$ for $i\in I$, $0\le j\le3$. Form $\widetilde C_d\gets C(\widetilde d)$ in the short products.
  \State $\widehat P_0\gets\tr[\widetilde C_d W_1\widetilde C_d W_2]$. \Comment{Estimate of $J_0(d)$}
  \State \textbf{if} using the commitment arrays and $3\widehat P_0/(D C_b h)>.45$ \textbf{then} \Return \textsc{Fail}.
  \State $r_i'\gets\varphi_i((u_i^\circ)^\top W_0u_i^\circ)$, $\widetilde C_r\gets C((\widetilde d_i r_i')_i)$ using the same rows.
  \State $\widehat P_1\gets\tr[\widetilde C_r W_1 B W_2]$. \Comment{Estimate of $J_1(d)$}
  \State $\widehat P_2\gets\tr[\widetilde C_d W_1(BW_2B+K_F^2 B_0W_2B_0)W_3]$. \Comment{Estimate of $J_2(d)$}
  \State \Return $(\widehat P_0,\widehat P_1,\widehat P_2)\in\R^3$.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\begin{algorithm}[!ht]
\caption{\textsc{MaintainTrials} comparisons and commitment tests}\label{alg:trial_checks}
\begin{algorithmic}[1]
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\State \textbf{data structure} \textsc{MaintainTrials} \Comment{Theorem~\ref{thm:maintain_trials}}

\Procedure{Compare}{$d\in\mathcal D\subseteq\R^m,I=[a_0,a_1]\subset\R$}\Comment{Lemmas~\ref{lem:trials_compare} and~\ref{lem:trials_compare_time}}
  \State \textbf{if} a time allowance is exceeded \textbf{then} \Return \textsc{Fail}. \Comment{Definition~\ref{def:comparison_inputs}}
  \State Read the initial argument $y\in\R$ for $d$ from the simultaneous decision estimates.
  \State $x\gets(y-a_0)/(a_1-a_0)$, $p_0\gets p(x)\in[0,1]$. Draw a fresh $U\sim\operatorname{Unif}(0,1)$.
  \If{$|U-p_0|\le2\delta'$}
    \State \textbf{if} this search has used $N_f$ refinements \textbf{then} \Return \textsc{Fail}.
    \State Charge one refinement. Refine the scalar terms and the nonlinear point.
    \State $d\gets$ the refined weights in $\R^m$.
    \State $\widehat P\gets$ \Call{Evaluate}{$d$, decision arrays}. \Comment{Algorithm~\ref{alg:maintain_trials}}
    \State \textbf{if} the evaluation fails \textbf{then} \Return \textsc{Fail}.
    \State Recompute $y$ from $\widehat P$ and the refined scalar terms. Set $x\gets(y-a_0)/(a_1-a_0)$.
  \EndIf
  \State \Return the upper side if $U\le p(x)$ and the lower side otherwise. \Comment{Same $U$}
\EndProcedure

\Procedure{Test}{$t\in[t_{\min},\widehat h_{\rm time}],v\in(0,\chi],$\Comment{Lemmas~\ref{lem:trials_test} and~\ref{lem:trials_test_time}}\newline
  $\widehat B_{\rm aug}\in\R^{k'+1}$}
  \State \textbf{if} $t\notin[t_{\min},\widehat h_{\rm time}]$ or $v\notin(0,\chi]$ \textbf{then} \Return \textsc{Fail}.
  \State Record whether $t=\widehat h_{\rm time}$ and whether $v=\chi$.
  \State $y_i^0\gets\zeta_i U_H^\top a_i/k_i\in\R^{k'}$, $y_i\gets(y_i^0,\nu_i^c/\sqrt D)\in\R^{k'+1}$ for $i\in\mathcal I$.
  \State Solve $X_i=vt p_i\exp(R(tF_i-r_i(X_i))-\gamma Rt y_i^\top\widehat B_{\rm aug})$ for $i\in\mathcal I$. Set $X_i\gets0$ elsewhere.
  \State $B_H\gets\sum_{i\in\mathcal I}X_i y_i^0$, $L_c\gets\sum_{i\in\mathcal I}X_i\nu_i^c$, $B_{\rm aug}\gets(B_H,L_c/\sqrt D)$.
  \State $b_X\gets\sum_i X_i\zeta_i u_i'\in\R^n$, $b_L^2\gets u^2\|b_X\|^2/D$, $g_0\gets H(vt\sum_{i\in\mathcal I}p_i-\sum_i X_i)/(Rt)$.
  \If{$\|\widehat B_{\rm aug}-B_{\rm aug}\|>R^{-20}$ or $\sum_i X_i>C\sqrt n a$}
    \State \Return \textsc{Fail}.
  \EndIf
  \State $(\widehat P_0,\widehat P_1,\widehat P_2)\gets$ \Call{Evaluate}{$X$, commitment arrays}. \Comment{Algorithm~\ref{alg:maintain_trials}}
  \State \textbf{if} the evaluation fails \textbf{then} \Return \textsc{Fail}. \Comment{Includes $3\widehat P_0/(D C_b h)>.45$}
  \State Compute $\widehat M_2$ with $\|B_{\rm aug}\|^2$ and the primitives for $.95m_i$.
  \State $\widehat g\gets g_0+H\widehat P_1/(2D)+c_3\widehat P_0/D+c_4 H b_L^2$, $\widehat d\gets\widehat g/(k_0 h)$.
  \State $\widehat{\mathcal C}\gets\max\{3\widehat M_2/(C_b h),3\widehat P_0/(D C_b h),3H b_L^2/(C_b h),\widehat P_2/\eta_0\}$.
  \If{$\widehat{\mathcal C}>.45$ or $\widehat d>1.1$}
    \State \Return \textsc{Fail}.
  \EndIf
  \If{$(t<\widehat h_{\rm time}$ and $\widehat{\mathcal C}<.06)$ or $(v<\chi$ and $\widehat d<.70)$}
    \State \Return \textsc{Fail}.
  \EndIf
  \State \Return \textsc{Pass}.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\subsection{Correctness and running time of the procedures}
\label{subsec:trials_procedures}

\begin{lemma}[Initial frame]
\label{lem:trials_initialize}
At the root $M_0\in\mathbb S_{++}^n$, \textnormal{\textsc{Initialize}} sets $T_0=I_n$ and $N_0=M_0^{-1}$ in {\rm mFrame}.
\end{lemma}
\begin{proof}
The call to {\rm mFrame}.\textsc{Initialize}$(M_0)$ sets $T_0$ and $N_0$ as claimed by Lemma~\ref{lem:frame_root_draw}.
\end{proof}

\begin{lemma}[Trial arrays]
\label{lem:trial_draws}
Given $M_0$, \textnormal{\textsc{Initialize}} draws three sets of four arrays of width $K$. The $12K$ columns are independent $\mathcal N(0,M_0^{-1}/K)$ vectors independent of the frame draws.
\end{lemma}
\begin{proof}
For the trial arrays, draw $12K$ fresh independent columns as in
Lemma~\ref{lem:frame_root_draw}, independently of the draws for {\rm mFrame}.
Dividing each column by $\sqrt K$ changes its covariance from $M_0^{-1}$
to $M_0^{-1}/K$ and preserves independence.
\end{proof}

\begin{lemma}[Running time of \textsc{Initialize} in Algorithm~\ref{alg:maintain_trials}]
\label{lem:trials_initialize_time}
At a segment root \textnormal{\textsc{Initialize}}$(M_0\in\mathbb S_{++}^n)$ takes $O(R)$ time.
\end{lemma}
\begin{proof}
The call to {\rm mFrame}.\textsc{Initialize}$(M_0)$ takes $O(R)$ time by
Lemma~\ref{lem:frame_initialize_time}. Each of the $12K$ trial columns takes
$O(1)$ time to draw and store by Lemmas~\ref{lem:gram_gaussian},
\ref{lem:frame_insert} and~\ref{lem:frame_work}, including the inner products
and high degree row images. Since $K=O(R)$, the total running time is $O(R)$.
\end{proof}

\begin{lemma}[Evaluation]
\label{lem:trials_evaluate}
For either batch of Definition~\ref{def:matrix_batches}, \textnormal{\textsc{Evaluate}} fails on matrix rejection or, at commitment, $3\widehat P_0/(DC_bh)>.45$. Otherwise it returns $\widehat P_0,\widehat P_1,\widehat P_2$ as in Lemma~\ref{lem:matrix_precision}.
\end{lemma}
\begin{proof}
Centering $H$ changes the scalar in the trace equation by the same
shift and leaves the inverse unchanged. The trace power check implies
$\|H_c\|_{\op}\le1/4$. Lemma~\ref{lem:inverse_bisection} then gives
the bisection for the trace $K$ inverse. In the exact products, the
first pair of factors $W_1,W_2$ gives $P_0$. Inserting the row
multipliers from $W_0$ gives $C_r$ for $P_1$, and the last factor
$W_3$ gives the stated product for $P_2$.

By Lemma~\ref{lem:frame_query}, both calls to {\rm mFrame}.\textsc{Query} return the row products
$Y_{ij}$ for the supplied columns of $\Gamma X_j$. On $I$ we have $X_j^\top u_i^\circ=Y_{ij}/k_i$
by the definition of $u_i^\circ$. The procedure forms only the short products. It reuses the sampled
diagonal differences and keeps the thin terms exactly. Each selected
entry of the full vector is divided by its selection probability
before any common scaling. The compacted entries are unchanged.
Thus the product estimates of Lemma~\ref{lem:matrix_precision} apply
on the same four arrays.
They give the stated precision, including the scaled error for the
first comparison. Only the commitment arrays trigger \textnormal{\textsc{Fail}} at $3\widehat P_0/(DC_bh)>.45$. For the estimation arrays the procedure continues to $\widehat P_1,\widehat P_2$ whenever the matrix tests pass.
\end{proof}

\begin{lemma}[Evaluation cost]
\label{lem:trials_evaluate_time}
For either input in Definition~\ref{def:matrix_batches}, \textnormal{\textsc{Evaluate}} takes $O(1)$ time per batch.
\end{lemma}
\begin{proof}
The sampled rows $S$ and the union $I$ of the full sample and the compacted list
satisfy Definition~\ref{def:frame_batch} by Lemma~\ref{lem:pilot_products}.
The two calls to {\rm mFrame}.\textsc{Query} take $O(1)$ time by Lemma~\ref{lem:frame_query_time}. Lemma~\ref{lem:frame_work} bounds the
work and depth of the short products for the entire batch. The four
inverses cost $\poly(R)$ work and $\poly(\log R)$ depth by
Lemma~\ref{lem:inverse_bisection}. Together these operations take $O(1)$ time.
\end{proof}

\begin{lemma}[Query accuracy]
\label{lem:trials_query}
For either batch of Definition~\ref{def:matrix_batches}, \textnormal{\textsc{Query}} fails or gives three estimates per vector as in Lemma~\ref{lem:trials_evaluate}. Lemma~\ref{lem:matrix_pilot} bounds sampling error at fixed bounded inputs.
\end{lemma}
\begin{proof}
The four estimation arrays of Lemma~\ref{lem:trial_draws}
have the joint law in Lemma~\ref{lem:matrix_pilot}. Its fixed input
bound applies to the three values on these arrays. The procedure
makes one call to \textsc{Evaluate} with no commitment comparison.
Lemma~\ref{lem:trials_evaluate} gives the precision. On its
accuracy event the output obeys
\[
 \max_j|\widehat P_j-J_j(d)|\le R^{-J}+\max_j|P_j(d)-J_j(d)|
\]
by the triangle inequality.
\end{proof}

\begin{lemma}[Running time of \textnormal{\textsc{Query}} in Algorithm~\ref{alg:maintain_trials}]
\label{lem:trials_query_time}
The running time of \textnormal{\textsc{Query}} is $O(1)$ per batch for either a full weight vector or
vectors on a common compacted list as in Definition~\ref{def:matrix_batches}.
\end{lemma}
\begin{proof}
The procedure uses the four stored estimation arrays in one
call to \textsc{Evaluate} and returns the three values.
The bound follows from Lemma~\ref{lem:trials_evaluate_time}.
\end{proof}

\begin{definition}[Comparison requests]
\label{def:comparison_inputs}
A search makes $q=O(\log^2 R)$ successive binary comparisons as in Lemma~\ref{lem:binary_decisions}.
It estimates the initial probabilities $p_0$ simultaneously and computes at most $N_f$ individual
refinements $p_1$, with $N_f$ fixed.
Write $p_*$ for the ideal probability on the same decision arrays.
For $\delta':=R^{-b'}$ with fixed $b'>0$ and fixed $J_{\rm ref}>0$,
the accuracy bounds are $|p_0-p_*|\le\delta'$ and
$|p_1-p_*|\le R^{-J_{\rm ref}}$ when refined. The time allowances
are $O(1)$ for the simultaneous estimates and $O(1)$ per refinement.
Reject on exhaustion of either allowance or of the refinement budget.
\end{definition}

\begin{lemma}[Ideal bits]
\label{lem:compare_ideal}
\textnormal{\textsc{Compare}} gives a bit or \textnormal{\textsc{Fail}}. With shared arrays and $\le C_NR\log R$ sensitive tests in Lemma~\ref{lem:binary_decisions}, ideal arguments have error $\le R^{-.3}$ except with probability $R^{-A_*}$.
\end{lemma}
\begin{proof}
The caller applies its prefix rule before calling \textsc{Compare}
with row weights $d$. It supplies the argument
$y$, interval $I$ and tolerance $\delta'$. The affine change of variable
sends the endpoints of $I$ to $0,1$. Use the same decision arrays
throughout the segment.
Write $p_*$ for the probability at the ideal argument, $p_0$ for
the initial estimate of this probability and $p_1$ for its refinement.
Use the same uniform $U$ in both comparisons. In the ideal execution
the earlier bits and the external choices determine the next request.
Lemma~\ref{lem:binary_decisions} gives the ideal argument bound.
\end{proof}

\begin{lemma}[Comparison errors]
\label{lem:trials_compare}
For $q$ comparisons of Definition~\ref{def:comparison_inputs}, disagreement with the ideal bit or exceeding $N_f$ refinements before accuracy fails has probability $\le2qR^{-J_{\rm ref}}+(6q\delta')^{N_f+1}$.
\end{lemma}
\begin{proof}
Use $p_*,p_0,p_1,U$ from the proof of Lemma~\ref{lem:compare_ideal}.
Up to the first discrepancy the estimates are used at requests of
the ideal execution. Prior to an accuracy failure the bounds in
Definition~\ref{def:comparison_inputs} hold, using the same decision
arrays in Lemma~\ref{lem:trials_evaluate}.
If $|U-p_0|>2\delta'$, the two decisions agree. Otherwise
$|U-p_*|\le3\delta'$, and different decisions require
$|U-p_*|\le R^{-J_{\rm ref}}$.

Fix the ideal history and the decision arrays before drawing $U$.
The two intervals about $p_*$ have probabilities at most $6\delta'$
and $2R^{-J_{\rm ref}}$, respectively. These bounds precede any
conditioning on the accuracy events. Let $q$ be the comparison
budget of a search, so $q=O(\log^2 R)$. A union over ordered
choices of $N_f+1$ slots
bounds the probability of that many visits to the first interval
by $(6q\delta')^{N_f+1}$. A union over all slots bounds the probability
of visiting the second interval by $2qR^{-J_{\rm ref}}$.
\end{proof}

\begin{lemma}[Running time of \textsc{Compare} in Algorithm~\ref{alg:trial_checks}]
\label{lem:trials_compare_time}
Each call to \textnormal{\textsc{Compare}} takes $O(1)$ time.
After setup all comparisons in a search of Definition~\ref{def:comparison_inputs}
together take $O(1)$ time.
\end{lemma}
\begin{proof}
The simultaneous calculation takes $O(1)$ time under the stated allowance.
Each lookup and prefix comparison takes $\poly(R)$ work and
$O(\log R)$ depth by parallel reductions. There are $O(\log^2 R)$ calls per search,
so their total depth is $O(\log^3 R)$. At most $N_f$ calls use a refinement,
each with the stated allowance and one $O(1)$ evaluation by
Lemma~\ref{lem:trials_evaluate_time}. Rejection at the budgets
of Definition~\ref{def:comparison_inputs} gives the bound on every execution.
\end{proof}

\begin{lemma}[Commitment test]
\label{lem:trials_test}
For $t\in[t_{\min},\widehat h_{\rm time}]$, $0<v\le\chi$ and $\widehat B_{\rm aug}\in\R^{k'+1}$, \textnormal{\textsc{Test}} returns only \textnormal{\textsc{Pass}} or \textnormal{\textsc{Fail}} for the actual impulse $X$, with the accuracy and failure bound of Lemma~\ref{lem:commitment_precision}.
\end{lemma}
\begin{proof}
If any operation fails or any budget is exceeded, \textsc{Test}
returns \textsc{Fail} immediately. First check the interval constraints.
For each active row the procedure uses $y_i^\top\widehat B_{\rm aug}$
in the scalar equation of Definition~\ref{def:trial_response}.
Lemma~\ref{lem:scalar_response} gives its
unique response $X_i$. The full sums give the actual augmented vector
and the mass. If either check fails, the procedure rejects before
using the commitment arrays.

The first comparison in Lemma~\ref{lem:trials_evaluate} requires
$3\widehat P_0/(DC_bh)\le .45$. On the scaled error event of
Lemmas~\ref{lem:pilot_scaled} and~\ref{lem:matrix_precision}, with
half the tolerance for each error, we have
\[
 (1-\epsilon_0)J_0(X)\le\widehat P_0+\epsilon_0
 \le .45 C_b a^2/3+\epsilon_0,
\]
where the first step follows from
$|\widehat P_0-J_0(X)|\le\epsilon_0(1+J_0(X))$ and the second from
passage of the first comparison and $Dh=a^2$. Thus a sufficiently
small fixed $\epsilon_0$ gives a fixed bound on $J_0(X)$. Include the
additive estimates on all prescribed inputs with that true bound.
The formula for $\widehat g$ substitutes $\widehat P_1,\widehat P_0$
for $J_1,J_0$ in the gain of Definition~\ref{def:trial_gain}. For the estimated
normalized gain $\widehat d:=\widehat g/(k_0 h)$ and the estimated
cap $\widehat{\mathcal C}$, the remaining comparisons are exactly
\[
 \begin{gathered}
 \widehat{\mathcal C}\le .45,\qquad \widehat d\le1.1,\\
 t=\widehat h_{\rm time}\ \text{or}\ \widehat{\mathcal C}\ge .06,
 \qquad v=\chi\ \text{or}\ \widehat d\ge .70 .
 \end{gathered}
\]
Lemma~\ref{lem:commitment_precision} applies through the first rejection since the procedure releases only the joint bit.
\end{proof}

\begin{lemma}[Running time of \textsc{Test} in Algorithm~\ref{alg:trial_checks}]
\label{lem:trials_test_time}
For the inputs of Lemma~\ref{lem:trials_test}, \textnormal{\textsc{Test}} costs $O(1)$ time, including early rejection.
\end{lemma}
\begin{proof}
One product by $U_H$ on the first coordinates of $\widehat B_{\rm aug}$
and one by $A$ suffice for all the row arguments, using the stored
prices for the last coordinate. Define $r:=A^\top(X\odot\zeta/k)$.
The full sums satisfy
\[
 B_H=U_H^\top r,\qquad b_L^2=(u^2/D)r^\top M^{-1}r,
\]
where the first equation follows by summing $X_i y_i^0$ over the rows.
The second follows by substituting $b_X=M^{-1/2}r$ and $J_L=(u^2/D)I$
into $b_L^2=b_X^\top J_L b_X$ in Definition~\ref{def:trial_cap_quantities}.
The products by $U_H$
and $U_H^\top$ take $O(1)$ time by Lemma~\ref{lem:sampled_correction_cost}.
The remaining solve in $M$, the reductions for $L_c,g_0$, the
primitives for $.95m_i$ and the single call of
Lemma~\ref{lem:trials_evaluate_time} take $O(1)$ time.
\end{proof}

\subsection{Estimates for the matrix terms}
\label{subsec:estimates_for_matrix_terms}

\begin{definition}[Matrices in the public frame]
\label{def:public_trial_matrices}
Let $\Gamma:=T_jM_0^{-1/2}$ be the public frame of Lemmas~\ref{lem:public_frame} and~\ref{lem:frame_work},
and let $Z_{\mathrm{p},o},Z_{\mathrm{i},o}$ be the stored price matrices of Lemma~\ref{lem:pole_tracking}.
Assume $\log q_i-l_i'\le\delta$ for $i\in[m]$ and $\max_i\|v_i\|^2\le(1+\rho/8)H$.
At a completed input let $N:=\Gamma\Gamma^\top$ as in Definition~\ref{def:public_cells}. Define
\[
 \begin{gathered}
 u_i^\circ:=\Gamma^\top a_i/k_i,\quad
 D_p:=I-\Gamma^\top G\Gamma,\quad F:=(I-D_p)^{-1},\\
 B_0:=\Gamma^\top(M-G)\Gamma,\qquad
 B:=\Gamma^\top(M-G+Z_{\mathrm{p},o}-G Z_{\mathrm{i},o}G)\Gamma .
 \end{gathered}
\]
Here $Z_{\mathrm{p},o}:=G^{1/2}Z_{\rm p}G^{1/2}$ and $Z_{\mathrm{i},o}:=G^{-1/2}Z_{\rm i}G^{-1/2}$ are taken before division by $D$.
\end{definition}

\begin{definition}[Matrix terms in the public frame]
\label{def:matrix_inputs}
Let $u_i^\circ:=\Gamma^\top a_i/k_i$ and $F:=(I-D_p)^{-1}$, with $D_p,B_0,B$ the matrices in
Definition~\ref{def:public_trial_matrices}. For weights $d$ supported on the active rows, define
\[
 \begin{aligned}
 C(d)&:=\sum_i d_i u_i^\circ(u_i^\circ)^\top,\qquad
 h_i^G:=(u_i^\circ)^\top F u_i^\circ,\qquad
 b_i':=(u_i^\circ)^\top F B F u_i^\circ,\\
 A_i'&:=\mathfrak u(h_i^G/\widehat h_i)b_i'/\widehat h_i,\\
 V_i'&:=(u_i^\circ)^\top F(B F B+K_F^2 B_0 F B_0)F u_i^\circ,\\
 J_0(d)&:=\tr[C(d) F C(d) F],\qquad
 J_1(d):=\sum_i d_i A_i',\qquad J_2(d):=\sum_i d_i V_i' .
 \end{aligned}
\]
Evaluate expressions involving $\widehat h_i$ only on active rows. Here $K_F$ is the constant
in the score bound of Theorem~\ref{thm:maintain_trials}.
\end{definition}

\begin{definition}[Batches of weights]
\label{def:matrix_batches}
For weights $|d_i|\le d_i^+$ consider the following two input forms.
\begin{itemize}
 \item[(a)] Use one full vector with $\sum_i d_i^+\le C\sqrt n$.
 \item[(b)] Use polynomially many vectors on a common compacted list
       of length $n\poly(R)+\exp(o(R))$. Each may also include
       a multiple in $[0,1]$ of one common nonnegative full vector
       of mass at most $C\sqrt n$, on rows disjoint from this list.
\end{itemize}
\end{definition}

\begin{definition}[Fixed matrix trial]
\label{def:matrix_trial}
For a full or batched vector $d$ use $C(d),J_j(d)$ of Definitions~\ref{def:matrix_inputs} and~\ref{def:matrix_batches}.
Let $K:=\lceil C_K R\rceil$ locally with $C_K$ sufficiently large. Fix the input conditionally before drawing four independent Gaussian arrays of width $K$. For a bounded input require $|d_i|\le d_i^+$ and $\|C(d^+)\|_\F\le C$. Take $C/\sqrt K\le x\le1$ with constants independent of $C_K$.
\end{definition}

\begin{lemma}[Row estimates]
\label{lem:matrix_rows}
For a bounded trial input $d$ as in Definition~\ref{def:matrix_trial}, $|b_i'|+|A_i'|+V_i'\le C$, $(A_i')^2\le C V_i'$, $V_i'\ge0$ and $\sum_i d_i^+|b_i'|\le CD\|C(d^+)\|_\F$.
\end{lemma}
\begin{proof}
Define $L':=G^{1/2}\Gamma$. Since $I-D_p=(L')^\top L'$ and $L'$ is
invertible, $L'F(L')^\top=I$ and $\Gamma F\Gamma^\top=G^{-1}$.
For $d=X$ we have
\[
 \begin{gathered}
 u_i^\circ=(L')^\top v_i,\qquad C(X)=(L')^\top C_X L',\\
 B=(L')^\top E_* L',\qquad B_0=(L')^\top W L',
 \end{gathered}
\]
where the first line follows from the definitions of $v_i,C_X$ and
the second line follows from the representations of $Z_{\rm p},Z_{\rm i}$
in Definition~\ref{def:delayed_coordinates} and the definition of $W$.
Substituting $L'F(L')^\top=I$
gives $h_i^G=q_i/k_i^2$, $b_i'=v_i^\top E_*v_i$ and
$V_i'=v_i^\top(E_*^2+K_F^2W^2)v_i$. By cyclicity of the trace,
$J_0(X)=\|C_X\|_\F^2$. Thus $J_1(X)$ is the sum multiplied by
$H/(2D)$ in $g$ and $J_2(X)$ is the left side of the second cap
in Definition~\ref{def:trial_impulse}.

The comparison and tracking estimates give
\[
 \begin{gathered}
 \|D_p\|_{\op}\le c_0,\quad \|D_p\|_\F\le C D,\quad
 \|B\|_{\op}+\|B_0\|_{\op}\le C,\qquad
 \|B\|_\F+\|B_0\|_\F\le C D,\\
 \|u_i^\circ\|\le C,\qquad
 c\le\widehat h_i\le C,\qquad 0\le h_i^G/\widehat h_i\le 2
                 \quad\text{on active rows}.
 \end{gathered}
\]
Here $c_0$ is sufficiently small for Definition~\ref{def:inverse_arrays}.
For $B$ use $E_*=W+R_{\mathrm{i}}-R_{\mathrm{p}}$ with the unscaled
errors in Lemma~\ref{lem:realize_poles}. The Frobenius hypothesis
on $D_p$ in Definition~\ref{def:inverse_arrays} follows by taking
$C_K$ large. We have
\[
 \begin{gathered}
 |b_i'|+|A_i'|+V_i'\le C,\quad
 (A_i')^2\le C V_i',\quad V_i'\ge0,\qquad
 \sum_i d_i^+|b_i'|\le C D\|C(d^+)\|_\F .
 \end{gathered}
\]
The pointwise bounds follow from the operator bounds and
$|b_i'|^2\le h_i^G V_i'$ by Cauchy--Schwarz. For the sum, replace
$F B F$ in the quadratic form by $|F B F|$ and apply Frobenius
Cauchy--Schwarz. Also $\|C(d)\|_\F\le\|C(d^+)\|_\F$ by expanding
the squares, since every pair of rows contributes the nonnegative
factor $((u_i^\circ)^\top u_j^\circ)^2$.
\end{proof}

\begin{definition}[Exact trial products]
\label{def:matrix_trial_arrays}
For $d$ of Definition~\ref{def:matrix_trial} and $j=0,1,2,3$, take independent $X_j$ of Definition~\ref{def:inverse_arrays} at $D_p$. Set $W_j:=X_j Q_{X_j}X_j^\top$, $C_d:=C(d)$, $r_i':=\varphi_i((u_i^\circ)^\top W_0u_i^\circ)$ and $C_r:=C((d_ir_i')_i)$, where $\varphi_i(s):=\mathfrak u_e(s/\widehat h_i)/\widehat h_i$ for the bounded $C^2$ extension $\mathfrak u_e$ of $\mathfrak u$ from $[0,2]$ in Lemma~\ref{lem:matrix_pilot}.
\end{definition}

\begin{definition}[Exact estimates]
\label{def:matrix_trial_traces}
For the matrices of Definition~\ref{def:matrix_trial_arrays}, define the three traces by $P_0(d):=\tr[C_dW_1C_dW_2]$, $P_1(d):=\tr[C_rW_1BW_2]$ and $P_2(d):=\tr[C_dW_1(BW_2B+K_F^2B_0W_2B_0)W_3]$.
\end{definition}

\begin{lemma}[Matrix estimates]
\label{lem:matrix_pilot}
For fixed bounded $d$ of Definition~\ref{def:matrix_trial} and $C/\sqrt K\le x\le1$, the estimates of Definition~\ref{def:matrix_trial_traces} satisfy $\Pr(\max_{0\le j\le2}|P_j(d)-J_j(d)|>x)\le Ce^{-cKx^2}$.
\end{lemma}
\begin{proof}
Use the coordinate identities and bounds of Lemma~\ref{lem:matrix_rows}.
Extend $\mathfrak u$ from $[0,2]$ to a bounded twice continuously
differentiable function on the line with both derivatives bounded
by fixed constants. For example at either endpoint use the constant
endpoint value plus the linear and quadratic Taylor terms multiplied
by $1-10z^3+15z^4-6z^5$ at distance $0\le z\le1$ outside this
interval. At larger distances take only that constant value.
The bounds and evaluation cost follow from Lemmas~\ref{lem:score_polynomial_mean} and~\ref{lem:conditional_score_cost},
computing the first two derivatives at endpoints by differentiating
the polynomial there. Denote the extension by $\mathfrak u_e$ and
define $\varphi_i(s):=\mathfrak u_e(s/\widehat h_i)/\widehat h_i$.

Take the four arrays of Definition~\ref{def:matrix_trial_arrays} and the traces of Definition~\ref{def:matrix_trial_traces}.
In particular $P_j$ involves neither samples of the row coefficients
nor a numerical trace equation. Use the auxiliary matrices
$W_{X_j}^\circ$ of Definition~\ref{def:aux_inverse} for the moment
bounds. By Lemma~\ref{lem:inverse_smooth} and a union bound, the probability
that any replacement changes a value is at most $4e^{-cK}$.

For the multiplier estimate define $C_b:=C((|d_i b_i'|)_i)$. By
Lemma~\ref{lem:matrix_rows} and bounded row norms we have
$\|C_b\|_\F\le C$ and $\tr[C_b]\le C D$. Apply the scalar sum
estimates of Lemmas~\ref{lem:inverse_nonlinear} and~\ref{lem:inverse_bias} with coefficients
$d_i b_i'$ and functions $\varphi_i$, scaling by a fixed derivative
bound. For $2\le p\le K$ this gives
\[
 \|\sum_i d_i b_i'\varphi_i((u_i^\circ)^\top W_{X_0}^\circ u_i^\circ)
                 -J_1(d)\|_{L^p}\le C(\sqrt{p/K}+D/K).
\]
Indeed the bias is at most $C\sum_i |d_i b_i'|/K\le C D/K$.
No lower bound on $h_i^G$ is needed.

Condition on the first array. Then $\|C_r\|_\F\le C$ since the
multipliers are bounded, also for the auxiliary version. In the
remaining independent positions use the product trace estimate
of Lemma~\ref{lem:inverse_product}. For $P_0$ take $S=1$ in
that lemma, and for $P_1$ and the two terms of $P_2$ take
$S=D^2$ and the corresponding fixed bounds on $B,B_0$. Thus the
same $L^p$ error estimate holds for each auxiliary answer about
the corresponding true value. Since $D\le\sqrt K$, Markov's
inequality at $p=c'K x^2$ for small $c'$ proves the stated tail
after including the probability of a change from the auxiliary
matrices.
\end{proof}

\begin{lemma}[First comparison]
\label{lem:pilot_scaled}
For fixed $d\ge0$ of Definition~\ref{def:matrix_trial} without the norm restriction and $C/\sqrt K\le x\le1$, $\Pr(|P_0(d)-J_0(d)|>x(1+J_0(d)))\le Ce^{-cKx^2}$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:matrix_pilot} with a constant rescaling of the tolerance.
For the first test on unrestricted $d\ge0$ apply the argument to
$d/s$ where $s:=\max(1,\|C_d\|_\F)$. The two expressions are
homogeneous of degree two and $s^2\le C(1+J_0(d))$ by the
metric comparison. This rescaling is only used in the proof.
\end{proof}

\begin{definition}[Evaluation tolerance]
\label{def:pilot_tolerance}
Fix $J>0$. On the arrays of Definition~\ref{def:matrix_trial} allow error $R^{-J}$ for each bounded-input estimate and $R^{-J}(1+J_0(d))$ for the first test alone at unrestricted $d\ge0$. For polynomially many prescribed inputs impose these bounds on the eligible trials.
\end{definition}

\begin{lemma}[Evaluation error]
\label{lem:matrix_precision}
For both batches of Definition~\ref{def:matrix_batches} the three bounded estimates and scaled first test meet Definition~\ref{def:pilot_tolerance} except with probability $e^{-\Omega(K)}$.
\end{lemma}
\begin{proof}
Let $X_0,\ldots,X_3$ be the four independent Gaussian matrices and $W_j:=X_j Q_{X_j}X_j^\top$
the corresponding matrices in the proof of Lemma~\ref{lem:matrix_pilot}.
By Lemmas~\ref{lem:trial_draws} and~\ref{lem:trials_initialize_time}, preparing the Gaussian columns
takes $O(R)$ time at the segment root.

Take a sufficiently large fixed $J'$ after $J$ and use
$\epsilon':=R^{-J'}$ in the intermediate calculations.
Here and below a sample or numerical inverse may have a higher
fixed precision to meet this intermediate tolerance.
Draw the selectors independently of the Gaussian matrices.
Use Lemmas~\ref{lem:frame_row_changes} and~\ref{lem:frame_sampling_error} on the diagonal
differences of $M,G$ from the root matrix $M_0$. As in
Lemma~\ref{lem:realize_poles}, this gives approximations to
$D_p,B_0,B$ with Frobenius errors at most $\epsilon'$, except
with probability $e^{-\Omega(K)}$. Indeed the absolute weighted
budgets are at most $\sqrt n\poly(R)+\exp(o(R))$ and
$\|\Gamma^{-1} Z_{\mathrm{i},o}\Gamma^{-\top}\|_{\op}$
is polynomially bounded by Lemmas~\ref{lem:spectral_bounds}
and~\ref{lem:pole_tracking}. Expand the two replacements of
$G$ in $G Z_{\mathrm{i},o}G$ after congruence by $\Gamma$.
This requires only the norm of the represented operator,
regardless of the conditioning of its lists. Use the same
approximation of each matrix throughout.

Given these samples, use Lemma~\ref{lem:gaussian_cross}
at order $K$. With failure probability $e^{-\Omega(K)}$ the
changes in all $X_i^\top B X_j,X_i^\top B_0 X_j$ for $i\ne j$
have Frobenius norm $O(\epsilon')$. For $\Delta$ the error in
$D_p$ we also have
\[
 \begin{aligned}
 \|X_j^\top\Delta X_j-\tr[X_j^\top\Delta X_j]I/K\|_\F
 &\le \|X_j^\top\Delta X_j-\tr[\Delta]I/K\|_\F\\
 &\le C\epsilon',
 \end{aligned}
\]
where the first step is orthogonal projection off the scalar
matrices and the second step uses the centered estimate in
Lemma~\ref{lem:gaussian_cross}. The trace equation is
invariant under scalar shifts of its input. On the event of
Lemma~\ref{lem:inverse_event}, the centered true input has operator norm
at most $1/8$ since centering at most doubles the $1/16$ bound.
This event fails with probability at most $e^{-\Omega(K)}$.
Under the preceding estimates the centered perturbed input has norm at most $1/6$ and passes
the trace power check in the proof of Lemma~\ref{lem:inverse_bisection}.
The Lipschitz bound there gives a change of $O(\epsilon')$ in the inverse.
The bisection in the same proof gives additional operator error $\epsilon'$.

By Lemma~\ref{lem:gaussian_columns}, at order $K$,
all $\|X_0^\top u_i^\circ\|$ are bounded by a constant except
with probability $e^{-\Omega(K)}$, taking a union over $m$ rows
and $C_K$ sufficiently large. Thus the computed multipliers
change by $O(\epsilon')$ simultaneously by their Lipschitz
bound. For the full vector apply Lemma~\ref{lem:frame_sampling_error} to its
coefficients using the upper bounds $C d_i^+$ for their absolute
weighted contributions. For a nonnegative common vector use its
entries in place of $d_i^+$. The uniform upper bound
$\|u_i^\circ\|^2\le C$ suffices for these selectors. Use the
same selectors for the coefficients and their products with
the multipliers, scaling a common vector only after sampling.
The compacted part needs no such sampling.

To justify this operation first condition on the multiplier
array $X_0$. For the exact multipliers and for the original
coefficients the common sample gives Frobenius errors
$O(\epsilon')$ in the represented Grams with the same failure
allowance. Include the positive coefficients in this assertion.
The sampled positive Gram therefore has bounded Frobenius norm
for each required input, after scaling the baseline, since
the original positive Gram does. The uniform change of the
multipliers now costs another $O(\epsilon')$ by positive
domination. The resulting errors of $C_r,C_d$ are independent
of $X_1,X_2,X_3$. Conditional on all the preceding samples and
$X_0$, use Lemma~\ref{lem:gaussian_cross} on these errors
between the distinct sides of every such product. The Frobenius
error of each short product is $O(\epsilon')$ except with
probability $e^{-\Omega(K)}$. This conditioning is on the actual
samples and $X_0$, with no restriction involving any of the
other three Gaussian matrices.

For the exact short products the same estimate gives Frobenius
bounds $O(1)$ on the products containing $C_r,C_d$ and $O(D)$
on those containing $B,B_0$. All small inverses have bounded
operator norm on the good event. Lemma~\ref{lem:inverse_computation} bounds the bisection error for the exact short products. To include the sampling errors, telescope the traces over
these finitely many factors, using Frobenius Cauchy--Schwarz
on two factors and operator norms on the others. The error
is at most $C(1+D^2)\epsilon'$, which suffices. For the unrestricted
first test use the sample error on $C_d$ itself, available by the
mass bound, and the exact short product bound on $C_d/s$.
Each occurrence of $C_d$ then costs a factor at most $s$, giving
the asserted scaled error. The exceptional probabilities can be
summed over all the prescribed trials.
\end{proof}

\begin{lemma}[Paired estimates]
\label{lem:matrix_pair}
For bounded $d,\bar d$ of Definition~\ref{def:matrix_trial} fixed independently of the arrays, $\max_{0\le j\le2}|P_j(\bar d)-P_j(d)|\le C\|C(|\bar d-d|)\|_\F$ except with probability $e^{-\Omega(K)}$.
\end{lemma}
\begin{proof}
Apply the product estimates in Lemma~\ref{lem:matrix_precision}. The same calculation compares the mathematical answers at $d$ and
a second prescribed vector $\bar d$ with
$\|C(|\bar d-d|)\|_\F\le\epsilon'$. Indeed the two exact Grams,
also with the same bounded random multiplier, differ by
$O(\epsilon')$ in Frobenius norm. The small products obey the
preceding comparison conditional on $X_0$. This allows, in
particular, relative changes $O(\epsilon')$ in the coefficients
at a nonnegative vector of bounded Gram. The input pairs in
this comparison must be prescribed independently of the arrays.
\end{proof}

\begin{lemma}[Short products]
\label{lem:pilot_products}
The columns in Lemma~\ref{lem:matrix_precision} cost $O(R)$ time at the root. Evaluating either input form on them costs $O(1)$ time.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:trials_initialize_time} gives the root cost.
Use the representation $\Gamma=T_jM_0^{-1/2}$ of
Lemma~\ref{lem:realize_poles}. Thus $\Gamma X_i$ can be obtained
by applying the thin public change to the stored Gaussian columns
of root covariance $M_0^{-1}/K$. The term $X_i^\top X_i$ in
$X_i^\top D_p X_i$ uses their root inner products. All the other
products with $D_p,B_0,B$ use the same stored columns, exact
root products, compacted signed diagonal differences and thin
terms as in that lemma. The products with $G Z_{\mathrm{i},o}G$
use two primal products with the inverse lists.
For the other products use on the selected rows
$X_j^\top u_i^\circ=(\Gamma X_j)^\top a_i/k_i$.
One quadratic form on each such row with the small inverse at
$X_0$ suffices for $r_i'$. Evaluate the polynomial only on
these rows. Accumulate the outer products across distinct arrays
with coefficients $d_i$ or $d_i r_i'$. This gives all remaining
short products including the closing factor of every trace.

For one full vector, generate the selectors in one pass over the
rows. By Lemma~\ref{lem:frame_work}, gathering the selected rows
and their images takes $O(1)$ time. The short products take
$n\poly(R)+\exp(o(R))$ work and $O(R)$ depth, so the total cost
is $O(1)$ time.

For the second input form, keep every entry of the common compacted list. If a common full
vector is present, sample it once and apply each trial's coefficient
after sampling. By Lemma~\ref{lem:frame_work}, gathering the list
and the common sample takes $O(1)$ time. Compute the short products
for all trials in parallel on these rows. The polynomial number of
trials fits the same work and depth bounds as for a single vector. No new
solve per trial or per matrix column is required.
\end{proof}

\begin{definition}[Commitment tolerances]
\label{def:trial_commitment_errors}
Fix small $\epsilon_0,\epsilon_1,\epsilon_2>0$. For the impulse $X$ in Algorithm~\ref{alg:trial_checks} require $|\widehat P_0-J_0(X)|\le\epsilon_0(1+J_0(X))$ whenever computed. If $3\widehat P_0/(DC_bh)\le.45$, require $|\widehat P_j-J_j(X)|\le\epsilon_j$ for each subsequent estimate $j=1,2$.
\end{definition}

\begin{lemma}[Test accuracy]
\label{lem:commitment_precision}
Through first rejection on the valid prefix, commitment estimates meet Definition~\ref{def:trial_commitment_errors} except with probability $m^{-A_*}$ per segment for fixed $A_*>0$.
\end{lemma}
\begin{proof}
Combine Lemmas~\ref{lem:matrix_pilot}--\ref{lem:pilot_scaled} and~\ref{lem:matrix_precision}--\ref{lem:pilot_products}.
For the commitment test use an independent set of the four
matrices, and release only the bit for the complete test.
On a failed operation or exceeded budget reject. First check
the mass directly and then compare the computed first value to
a fixed upper threshold. For any prescribed small tolerance
$\epsilon_0>0$ its error is at most $\epsilon_0(1+J_0(d))$
with failure probability at most $m^{-A_*}$ for any fixed $A_*$
by increasing $C_K$. Thus passage implies a fixed bound on
$J_0(d)$ and hence on $\|C_d\|_\F$. At the inputs with that
true bound we may include the other two estimates with
arbitrarily small fixed additive tolerances. We use a union
of fixed-input assertions, without conditioning on passage
of the first comparison. By $Dh=a^2$ the multipliers of
the errors in the caps and $g$ after division by their
thresholds are fixed constants.

For successive checks in a segment prescribe all passes,
retaining the true computations and even erroneous proposals
made with the other random sources. Give the tests fixed
operation allowances and use no other data from them. On
fixing those other random sources, the inputs through the
first failed true hypothesis in this execution are independent
of the commitment matrices and their selectors. A union bound
therefore suffices, increasing $A_*$ before the union. The
actual states agree until the first rejection, which ends the
segment. This argument concerns only these pass bits. For
successive decisions using numerical values from a separate
set of arrays one must account for the information in the
decisions.
\end{proof}

\subsection{Changing the weights in the matrix estimates}
\label{subsec:changing_matrix_weights}

\begin{definition}[Candidate weights]
\label{def:weight_candidates}
Let $C(d):=\sum_i d_i u_i^\circ(u_i^\circ)^\top$ and $J_2(d):=\sum_i d_i V_i'$ as in Definition~\ref{def:matrix_inputs}.
Let $d^*\ge0$ satisfy $\|C(d^*)\|_\F+J_2(d^*)\le C$. Write the weights
at a candidate $y$ as $d_i=d_i(y):=f_i(q_i'(y))$, where
$d_i^*=f_i(0)$. Omit identically zero rows. The positive functions
$f_i$ satisfy
\[
  -C\le(\log f_i)'\le0,\qquad
  |f_i''|+|f_i'''|\le C f_i .
\]
We require the comparison at candidates satisfying
\[
 \sum_i q_i'(y)(d_i^*-d_i(y))\le\epsilon,\qquad 0\le\epsilon\le1.
\]
In particular for an angular displacement one can take
$\epsilon$ to be the tilt pairing in this display.
\end{definition}

\begin{definition}[Marked and unmarked weights]
\label{def:marked_weights}
Fix a common set of unmarked rows and a set of marked rows. On the unmarked rows let $d_i^b$
be the nonnegative baseline in Definition~\ref{def:matrix_batches}(b). Suppose its relative error compared
with $d_i$ is at most $\exp(-cR^{.66})$ off an exception of
total $d_i^b+d_i$ mass at most $\exp(-cR^{.66})$.
On the marked rows form a list with independent inclusion probabilities
\[
 \pi_i:=\min(1,\exp(R^{.72})Y_i),\qquad
 \sum_{\rm marked}Y_i\le\exp(CR^{.66}).
\]
Here on a prescribed subset of a ball of polynomial dimension
and radius polynomial in $R$, $d_i(y)$ and its Lipschitz constant
are bounded by $\exp(CR^{.6})Y_i$. The candidate in this subset
may depend on the list.
\end{definition}

\begin{definition}[Estimates on the marked set]
\label{def:marked_estimates}
Fix the candidate in Definition~\ref{def:marked_weights} and take two independent estimates of
each marked argument, of the form
\[
 q_i'(y)+\kappa' n_{ij},\qquad
 n_{ij}:=\sqrt D\, z_i^\top e_j,\qquad j=1,2,\qquad |\kappa'|\le C .
\]
The vectors $z_i$ have bounded norm, and for all nonnegative $d'$
on the marked set,
\[
 \|\sum_i d_i' z_i z_i^\top\|_\F\le C\|C(d')\|_\F .
\]
For any fixed vector $v$ the independent $e_j$ have
$\|v^\top e_j\|_{L^p}\le C\sqrt{p/R}\|v\|$ for $2\le p\le R$.
It suffices to have such a representation up to absolute
$R^{-10}$ errors in the arguments on the list outside an
exception of probability $R^{-A_*}$ for any required fixed $A_*$.
\end{definition}

\begin{definition}[Candidate accuracy]
\label{def:candidate_accuracy}
Let $d^*$ be the target weights and take the baseline, marked list and estimates of Definitions~\ref{def:weight_candidates}--\ref{def:marked_estimates}. For signed weights on the list and baseline require a positive envelope $\widetilde d^+$ with $\|C(\widetilde d^+)\|_\F+J_2(\widetilde d^+)\le C'$ and $\max_{0\le j\le2}|J_j(\widetilde d)-J_j(d^*)|\le C'(\sqrt\epsilon+D^{-1/3})$.
\end{definition}

\begin{lemma}[Marked sample]
\label{lem:marked_caps}
Outside the exception of Definition~\ref{def:marked_weights}, baseline and sampled weights at true arguments meet the envelope and $J_j$ bounds of Definition~\ref{def:candidate_accuracy} for all prescribed $y$.
\end{lemma}
\begin{proof}
For a row with positive weights write $q':=q_i'(y)$.
Then
\[
 \frac{(d_i-d_i^*)^2}{d_i+d_i^*}
       \le C q'(d_i^*-d_i).
\]
Indeed the ratio $|d_i-d_i^*|/(d_i+d_i^*)$ is at most the
absolute log ratio, which is bounded by $C|q'|$, and the signs
agree by monotonicity. On the rows where $d_i/d_i^*$ is outside
$[1/2,2]$ the total mass of both vectors is therefore $O(\epsilon)$.
These rows cost $O(\epsilon)$ for the change of $C(d)$ in
Frobenius norm and the changes of $J_1,J_2$ by
Lemma~\ref{lem:matrix_rows}. On the other rows the sum
of $(d_i-d_i^*)^2/d_i^*$ is $O(\epsilon)$, whereas
\[
 \sum_i d_i^*((A_i')^2+(V_i')^2)\le C J_2(d^*)\le C,
\]
where the first step follows from $(A_i')^2\le C V_i'$ and
$0\le V_i'\le C$ in Lemma~\ref{lem:matrix_rows}. The second step
follows from the bound on $J_2(d^*)$ in Definition~\ref{def:weight_candidates}.
Thus the two scalar changes are $O(\sqrt\epsilon)$ by
Cauchy--Schwarz. For a matrix $T$ of Frobenius norm one,
\[
 \begin{aligned}
 \sum_i d_i^*((u_i^\circ)^\top T u_i^\circ)^2
   &\le C\tr[C(d^*) T^\top T]\\
   &\le C\|C(d^*)\|_{\op},
 \end{aligned}
\]
where the first step uses bounded row norms and Cauchy--Schwarz,
and the second uses $\tr[T^\top T]=1$. Testing the change of
$C(d)$ against these $T$ gives the same bound in Frobenius norm.
This implies the bound for $J_0$ as well by expanding its
quadratic expression. In each remaining comparison it suffices
to estimate the Frobenius change of $C$ and the changes in the
two linear sums.

On the unmarked rows use $d_i^b$. The exceptional mass has
negligible effect by bounded row norms and coefficients. Elsewhere
the relative bound suffices by positive domination for $C$,
positivity for $J_2$ and
$\sum_i d_i|A_i'|\le C D\|C(d)\|_\F$ for $J_1$, from
Lemma~\ref{lem:matrix_rows}.

On the marked rows let $\omega_i$ be the inclusion indicator
divided by $\pi_i$ and define $d_i^m:=\omega_i d_i$. Rows with
$Y_i=0$ contribute zero. For the moment keep the true argument
of $f_i$. We show that replacing the marked weights by $d_i^m$
makes a negligible change uniformly in $y$. Use the Euclidean
space of a matrix and two scalars, with row vectors
\[
 T_i':=(u_i^\circ(u_i^\circ)^\top,A_i',V_i').
\]
These have bounded norm. For fixed $y$ the sum
$\sum_{\rm marked}(\omega_i-1)d_i(y)T_i'$ has expected squared
norm at most $\exp(-R^{.72}+O(R^{.66}))$, by independence
and the bounds on $d_i,Y_i$.

For clarity we give the uniform estimate. Except with probability
$\exp(-\exp(cR^{.72}))$, the number of selected records is at most
$\exp(R^{.72}+C'R^{.66})$ for a sufficiently large $C'$.
Indeed the expectation is at most $\exp(R^{.72}+CR^{.66})$
and for a sum $N'$ of independent indicators,
$\E[\exp(N')]\le\exp((e-1)\E[N'])$ by multiplying their
moments. Take an independent second list. At threshold
$\exp(-R^{.67})$, the fixed-point tail is at most twice
the tail for the difference of the two sums at half the
threshold by the second moment bound on the copy.
Apply the count bound to the combined count. Conditional on
the unordered pairs of selection indicators on every row,
the difference is a sum of independent symmetric signs times
fixed vectors. On the count bound the sum $V'$ of their
squared lengths is at most $\exp(-R^{.72}+O(R^{.66}))$, since
each nonsaturated contribution has length at most
$\exp(-R^{.72}+O(R^{.6}))$. The mean norm is at most $\sqrt{V'}$
by the second moment. Its upper tail at distance $r$ from the
mean is at most $\exp(-r^2/(2V'))$ for $V'>0$. In fact, revealing
the signs in turn, each change of conditional mean is a symmetric
sign times a scalar bounded by the corresponding vector length,
by the triangle inequality. Iterate $\cosh(t)\le\exp(t^2/2)$
and use exponential Markov. The case $V'=0$ is immediate.

This proves a fixed-point failure bound
$\exp(-\exp(c'R^{.72}))$. Take a net of spacing $\exp(-R^{.68})$
of size $\exp(\poly(R))$ in the prescribed set by volume comparison.
Both the sampled and true sums have Lipschitz constants at most
$\exp(O(R^{.66}))$ on the first count bound, using the same bound
on each sampled Lipschitz contribution and the sum of the original
envelopes for saturated terms. Extension from the net proves the
claim.
\end{proof}

\begin{lemma}[Marked mass]
\label{lem:marked_mass}
For the positive sampled weights $d^m$ of Lemma~\ref{lem:marked_caps}, extended by zero on unmarked rows, $\|C(d^m)\|_\F+J_2(d^m)\le C$ and $\sum_i d_i^m|A_i'|\le CD$.
\end{lemma}
\begin{proof}
By positivity and Lemma~\ref{lem:marked_caps}, the positive weights on the sampled marked
rows satisfy
\[
 \|C(d^m)\|_\F+J_2(d^m)\le C,\qquad
 \sum_i d_i^m|A_i'|\le C D ,
\]
where $d^m$ is extended by zero on unmarked rows. The second
estimate follows from the first by Lemma~\ref{lem:matrix_rows}.
\end{proof}

\begin{lemma}[Weights]
\label{lem:matrix_weights}
For a polynomial trial list, the draws of Definition~\ref{def:marked_estimates} meet Definition~\ref{def:candidate_accuracy} even with independent matrix estimates except with probability $R^{-A_*}$ for fixed $A_*>0$.
\end{lemma}
\begin{proof}
Increase the intermediate exponents for the prescribed $A_*$. Apply Lemma~\ref{lem:marked_caps} with shared lists and arrays.
Keep the unmarked baseline. On the marked list fix all candidates
before the two new estimates. For one of them write
\[
 D_i(s):=\omega_i f_i(q_i'(y)+s),\qquad
 \bar n_i:=(n_{i1}+n_{i2})/2 .
\]
Use the weights
\begin{equation}\label{eq:matrix_two_estimates}
 \widetilde d_i:=2D_i(\kappa'\bar n_i)
           -(D_i(\kappa'n_{i1})+D_i(\kappa'n_{i2}))/2
\end{equation}
and take the envelope by changing the minus sign to a plus.
These expressions require only the two supplied arguments and
their midpoint.

For any fixed $p\ge2$, integer $l\ge0$ and fixed $L'>0$ we use
\begin{equation}\label{eq:matrix_noise_moments}
 \||n_{ij}|^l\exp(L'|n_{ij}|)\|_{L^p}\le C_{p,l,L'} D^{-l/2}
\end{equation}
after clipping $n_{ij}$ to $[-C_1\sqrt D,C_1\sqrt D]$ for the
moment estimate. Indeed $\|n_{ij}\|_{L^q}\le C\sqrt{q/D}$ for
$2\le q\le R$. With $q$ a sufficiently small multiple of $D r^2$
Markov gives a tail $C\exp(-c D r^2)$ at level $r$ through
$C_1\sqrt D$ for any fixed $C_1$, with constants depending on it.
Integration for the clipped variable gives
Eq.~\eqref{eq:matrix_noise_moments}. The list has $\exp(o(R))$
rows on the count bound. Taking $C_1$ large gives probability
$e^{-\Omega(R)}$ that any clipping is needed. We keep the
original linear errors in all contractions, applying the
clipped estimates only to absolute remainders on the event
of agreement.

By the logarithmic derivative bound we have
\[
 |\widetilde d_i-d_i^m|+
 |\widetilde d_i^+-3d_i^m|
     \le C d_i^m\sum_{j=1}^2 |n_{ij}|\exp(C|n_{ij}|).
\]
For $J_2$ this gives an error of $L^p$ norm $O_p(D^{-1/2})$
by Lemma~\ref{lem:marked_mass}, positivity and Minkowski.

For the Frobenius norm, suppose $\|a_i'\|_{L^p}\le c'$.
In the square of the norm, the inner product of the two rank-one
matrices in Definition~\ref{def:matrix_inputs} is
$((u_i^\circ)^\top u_j^\circ)^2$.
We have
\[
 \|\|C((d_i^m a_i')_i)\|_\F\|_{L^p}^2
 \le \sum_{i,j} d_i^m d_j^m ((u_i^\circ)^\top u_j^\circ)^2
                       \|a_i'a_j'\|_{L^{p/2}}
 \le (c')^2\|C(d^m)\|_\F^2,
\]
where the first step follows from Minkowski's inequality in $L^{p/2}$
applied to the expanded square. The second step follows from
Hölder's inequality, since $\|a_i'a_j'\|_{L^{p/2}}\le(c')^2$.
Thus the same error
bound holds for the two Gram changes on the marked set.

For $J_1$ absolute first order errors would not suffice. Write
$a_i^{(1)}:=f_i'(q_i'(y))/d_i$ and
$a_i^{(2)}:=f_i''(q_i'(y))/(2d_i)$, both bounded. Taylor expansion
in Eq.~\eqref{eq:matrix_two_estimates} gives
\[
 \begin{aligned}
 \widetilde d_i-d_i^m
   &=d_i^m(\kappa' a_i^{(1)}\bar n_i
                 +(\kappa')^2 a_i^{(2)} n_{i1}n_{i2})+\rho_i',\\
 |\rho_i'|&\le C d_i^m\sum_{j=1}^2 |n_{ij}|^3\exp(C|n_{ij}|).
 \end{aligned}
\]
Indeed $2\bar n_i^2-(n_{i1}^2+n_{i2}^2)/2=n_{i1}n_{i2}$,
and the remainder follows from the third derivative and
logarithmic derivative bounds. Define
\[
 v':=\sum_i d_i^m A_i'a_i^{(1)}z_i,\qquad
 T':=\sum_i d_i^m A_i'a_i^{(2)}z_i z_i^\top .
\]
We have $\|v'\|+\|T'\|_\F\le C$. For the vector use
Cauchy--Schwarz in each unit direction,
$\sum_i d_i^m(A_i')^2\le C J_2(d^m)$ and the bound on the
$z_i$ Gram. For the matrix use positive domination by that Gram
up to a fixed constant.

It follows that $\sqrt D(v')^\top(e_1+e_2)/2$ has $L^p$ norm
$O_p(D^{-1/2})$. Also
\[
 \begin{aligned}
 \|D e_1^\top T' e_2\|_{L^p}
     &\le C\sqrt p\,\|\|T'e_2\|\|_{L^p}\\
     &\le C p\|T'\|_\F/D ,
 \end{aligned}
\]
where the first step uses independence and the fixed-vector
bound conditional on $e_2$, and the second uses the same bound
on each row of $T'$ and Minkowski on the squares. These are
the linear and quadratic terms after summing against $A_i'$,
up to fixed multipliers. Finally by
Lemma~\ref{lem:marked_mass} and Eq.~\eqref{eq:matrix_noise_moments} the absolute remainder
sum has $L^p$ norm $O_p(D\cdot D^{-3/2})$. Thus also this
linear sum has error of $L^p$ norm $O_p(D^{-1/2})$ on the
event of agreement.

Extra argument errors at most $R^{-10}$ change each expression
by at most $O(R^{-10})$ times its positive envelope by the
logarithmic derivative bound. The resulting costs in the
Gram and $J_2$ are $O(R^{-10})$ on the bounded envelope event,
and in $J_1$ at most $O(D R^{-10})$ by
Lemma~\ref{lem:matrix_rows}. Use Markov at a sufficiently
large fixed $p$ to obtain the error $D^{-1/3}$ at the desired
failure probability. Include the unmarked baseline in the
envelope with its original coefficient. The preceding comparisons,
the triangle inequality and a union over the prescribed trials
give the assertion. Conditional on the resulting weights,
Lemma~\ref{lem:matrix_pilot} applies to the independent matrix
estimates with $x=D^{-1/3}$.

For the trial direction $y_i=(y_i^0,\nu_i^c/\sqrt D)$ of Definition~\ref{def:trial_direction},
the angular rows $z_i:=\zeta_i u_i'$ meet the Gram condition, since
$u_i'=M^{-1/2}\Gamma^{-\top}u_i^\circ$ and the left factor
has bounded operator norm. The same holds with $u_i^\circ$
in place of $u_i'$. When the response is written in terms
of a displacement $q_i'(y)$ in the scalar exponent, the
derivative bounds are those of Lemma~\ref{lem:scalar_response}
with the sign chosen for decreasing response. The extra scalar
coordinate in the exponent is fixed at the candidate when
forming Eq.~\eqref{eq:matrix_two_estimates}.
\end{proof}

\subsection{Binary comparisons with shared matrices}
\label{subsec:binary_comparisons_with_shared_matrices}

\begin{definition}[Binary comparison]
\label{def:binary_rule}
For a comparison on an interval $[a_0,a_1]$ of fixed positive length
with argument $y$, define $x:=(y-a_0)/(a_1-a_0)$ and
\[
 s(x):=\begin{cases}e^{-1/x}&x>0,\\0&x\le0,\end{cases}\qquad
 P(x):=\frac{s(x)}{s(x)+s(1-x)},\qquad
 p(x):=\varepsilon+(1-2\varepsilon)P(x),\qquad
 \varepsilon:=R^{-A_0}.
\]
Here $A_0$ is a sufficiently large fixed constant. A comparison
returns the upper side with probability $p(x)$ and the lower
side otherwise, using a fresh uniform variable.
\end{definition}

\begin{definition}[Fixed-input comparison bound]
\label{def:comparison_deviation}
Consider a succession of polynomially many comparisons and
a single collection $Z$ of random matrices independent of the
initial data and external random choices. The next input and
comparison interval depend only on these external choices
and earlier bits. At a prescribed input let the exact argument
be $f_0$ and the argument used for the bit be $f(Z)$. In $p(f_0)$
and $p(f(Z))$ we include the affine rescaling in $p$. For
$K:=\lceil C_K R\rceil$ suppose the fixed-input estimates are
\[
 \Pr(|f(Z)-f_0|>x)\le C e^{-c K x^2},
       \qquad C/\sqrt K\le x\le1 ,
\]
uniformly for sufficiently large $C_K$.
\end{definition}

\begin{definition}[Successive comparison requests]
\label{def:decision_sequence}
Let $Z$ be the shared collection of random matrices and let $f_0$ and $f(Z)$ be the exact
and estimated arguments in the sequence of comparisons satisfying Definition~\ref{def:comparison_deviation}.
The intervals range over a fixed finite collection. A comparison is sensitive if it uses $Z$ and
$f_0$ is within $R^{-.2}$ of the closed comparison interval. Allow at most $C_N R\log R$ sensitive
comparisons for fixed $C_N$.
\end{definition}

\begin{definition}[Queries and tests]
\label{def:binary_prefix}
For the comparison rule and requests of Definitions~\ref{def:binary_rule} and~\ref{def:decision_sequence}, allow stopping by external data and bits up to the input and count limits. Allow polynomially many estimates with the same
fixed-input tails at the reached inputs, and tests there with
fixed-input failure probability $e^{-\Omega(R)}$, provided
their values are unused in the interaction.
\end{definition}

\begin{lemma}[Decision accuracy]
\label{lem:binary_decisions}
For fixed $A_*$ and sufficiently large $C_K$, all queried arguments in Definition~\ref{def:binary_prefix} have error at most $R^{-.3}$ and the extra tests succeed except with probability $R^{-A_*}$.
\end{lemma}
\begin{proof}
Compare with the experiment using $p(f_0)$ for every probability.
Call this the reference law and the law using $p(f(Z))$ the
ideal law. In both laws include the external data, $Z$ and
the comparison bits. Integrate out the fresh uniforms for the
bits. In particular, under the reference law the input at
each comparison is independent of $Z$. We may prescribe stops
based on the preceding bits and external choices in both
experiments, and pad shorter runs with unused comparisons
of identical probabilities. All stopping in the estimates
below refers to the analysis of these laws before any
additional restriction involving $Z$.

For $p_1:=p(f(Z))$ and $p_0:=p(f_0)$, if
$|f(Z)-f_0|\le R^{-.2}$ we have
\begin{equation}\label{eq:comparison_probability_ratio}
 \frac{(p_1-p_0)^2}{p_0}+\frac{(p_1-p_0)^2}{1-p_0}
      \le C |f(Z)-f_0|^2 .
\end{equation}
To see this, on $0<x<1$ the log odds of $P$ have derivative
$x^{-2}+(1-x)^{-2}$. At zero $P(x)\le C e^{-1/x}$ and the
reflected estimate holds at one. Thus $\sqrt p,\sqrt{1-p}$
are Lipschitz with fixed constants, including at the endpoints.
The logarithms of $p,1-p$ are $O_{A_0}(\log^2 R)$-Lipschitz.
Indeed near zero bound the log derivative of $p$ by
$C x^{-2}\min(1,e^{-1/x}/\varepsilon)$, splitting at
$1/x=\log(1/\varepsilon)$. Near one reflect the argument.
For the indicated distance both probability ratios, for the
upper and lower sides, lie in $[1/2,2]$. Factor the differences
as differences of square roots times their sums to obtain
Eq.~\eqref{eq:comparison_probability_ratio}. The left side is
zero at every nonsensitive comparison under this error bound.

Let $L_j$ be the log likelihood ratio of the ideal to the
reference prefix through comparison $j$, with $L_0:=0$.
The new factor is $p_1/p_0$ or $(1-p_1)/(1-p_0)$ according to
the bit. Define $B_*:=C_*\log R$ locally and $L_j^+:=\max(0,L_j)$.
With failure at most $R^{-A_*-2}$ under the ideal law every
input reached with $L_{j-1}\le R^{.3}$ has
\begin{equation}\label{eq:comparison_likelihood_bound}
 |f(Z)-f_0|^2\le C_1(B_*+L_{j-1}^+)/K .
\end{equation}
This holds also for the additional estimates and the stated
tests succeed there. Indeed split by the integer
$k:=\lceil L_{j-1}^+\rceil$. On this part an event before the
bit has ideal probability at most $e^k$ times its reference
probability. Discard the restriction to the part under the
reference law, testing the weaker squared threshold
$C_1(B_*+\max(0,k-1))/K$. The fixed-input tail gives a sum
bounded by
\[
 \sum_{0\le k\le\lceil R^{.3}\rceil}
        C e^{k-c C_1(B_*+\max(0,k-1))}.
\]
This is sufficiently small for a polynomial union by choosing
$C_1,C_*$ large. For the extra tests the corresponding cost
per test is at most $\exp(R^{.3}-\Omega(R))$ directly. Any
independent randomness for these unused tests can be included
in the laws, averaged in the fixed-input estimate, and kept
out of all decisions.

Now stop just before a bit violating
Eq.~\eqref{eq:comparison_likelihood_bound} or with
$L_{j-1}>R^{.3}$. Such a stop is determined before the fresh
uniform when $Z$ is included in the history. Before stopping
the error is at most $R^{-.3}$ for large $R$. Under the ideal
law, conditionally on this history,
\[
 \begin{aligned}
 \E[\exp(L_j-L_{j-1})\mid\text{history}]
   &=p_1^2/p_0+(1-p_1)^2/(1-p_0)\\
   &\le \exp(C_2{\bf 1}_{\{\text{sensitive}\}}|f(Z)-f_0|^2),
 \end{aligned}
\]
where the first step sums over the two bits, and the second
subtracts one and uses Eq.~\eqref{eq:comparison_probability_ratio}
and $1+x\le e^x$. Thus except with probability $e^{-B_*}$,
at all unstopped prefixes
\[
 L_j\le B_*+
 C_2\sum_{\substack{i\le j\\\text{sensitive}}}|f_i(Z)-f_{0,i}|^2 .
\]
Indeed the exponential of the difference between $L_j$ and
the sum with coefficient $C_2$ has conditional mean at most
its preceding value. Freeze it also at its first crossing
of $e^{B_*}$, iterate expectations and apply Markov.

By Eq.~\eqref{eq:comparison_likelihood_bound}, induction over
the sensitive indices now gives
\[
 \begin{aligned}
 B_*+L_j^+
 &\le 2B_*(1+C_1 C_2/K)^{C_N R\log R}\\
 &\le 2B_* R^{C_1 C_2 C_N/C_K}<R^{.25},
 \end{aligned}
\]
where the first step sums the geometric bound at earlier
sensitive indices, the second uses $1+x\le e^x$ and
$K\ge C_K R$, and the third follows by taking $C_K$ large
after $C_N$ and the fixed error constants. Thus a first
crossing of the likelihood threshold is excluded on the
events above. Increasing $C_*$ for the required failure
exponent proves the claim.
\end{proof}

\section{Progress with a delayed Gram matrix}
\label{sec:delayed_gram_progress}

\subsection{One physical period}
\label{subsec:delayed_one_physical_period}

\begin{theorem}[Progress in one period]
\label{thm:period_progress}
Consider Eq.~\eqref{eq:intro_lp} with a strictly feasible point $x_0\in\Omega^\circ$,
a certified bound $U$ as in Eq.~\eqref{eq:input_magnitude} and accuracy $\epsilon\in(0,1)$
under the hypotheses of Theorem~\ref{thm:main}. Let $\ell:=\log(4\max\{m,m_0\})$,
$R:=C_\lambda\ell$, $D:=\sqrt R$ and $h:=a^2/D$. Assume $m\ge m_0$,
$n\ge C_nR$, $m\ge nR^{C_m}$ and $\mathcal T_d=\Omega(R)$ as in Definition~\ref{def:delayed_parameters}.

Let $w,k\in\R_{>0}^m$ be the weights and row scales and let $G\succ0$ be the delayed Gram matrix.
Define $M:=A^\top\diag(w/k^2)A$, $W:=G^{-1/2}MG^{-1/2}-I$ and $v_i:=G^{-1/2}a_i/k_i$ for $i\in[m]$.
Let $P:=(W+Y_+^2-Y_-^2)/D$, $\rho:=.01$, $H:=L^2$ and $l:=\xi/L$.
For the row residual $r^e\in[-l,l]^m$, let $s_i:=S_B(r_i^e)$ and let
$E:=E_m+H\sum_i w_i F_B(r_i^e)$ be the energy of Definitions~\ref{def:delayed_state}--\ref{def:residual_energy}.
Start the period with $E\le KD/4$. With the phases and clock of Lemma~\ref{lem:clock},
the period ends when its duration first reaches $D$ or the path terminates.

For $q_i:=a_i^\top G^{-1}a_i$ and the stored estimates $l_i'$ of $\log q_i$, let
$p_i:=\exp(R(l_i'/2-\log k_i-\log L))$, $\Phi:=\sum_i p_i/R$ and
$\chi:=Q_0/(\Phi+Q_0)$, where $Q_0:=q_0\sqrt n/R$ as in Definition~\ref{def:mass_start}.
Consider the prefix on which every step input satisfies the bounds of Lemma~\ref{lem:mass},
\[
 \sum_i w_i\le2n,\qquad \log q_i-l_i'\le\delta,\qquad
 \Phi\le m^{C_1},\qquad \|v_i\|^2\le(1+\rho/8)H\quad(i\in[m]).
\]
At each step let $Y_d:=\mathsf V^\top\diag(w)s$ be the projected vector of
Theorem~\ref{thm:maintain_projection}(d) and $b_j$ the clock value of Lemma~\ref{lem:pole_tracking}.
Let $u^2:=1+\|s\|_w^2+\|Y_d\|^2$ and
$\widehat h_{\rm time}:=\min\{h,C_{\rm time}h/(u^2+b_j^2)\}$ as in Definition~\ref{def:trial_force}.
For a trial of rate $v\in(0,\chi]$ and duration $t\in[m^{-20},\widehat h_{\rm time}]$,
let $X:=(X_i)_{i\in[m]}$ be the vector of increments, $C_X:=\sum_i X_i v_i v_i^\top$,
and $B_1:=M_2+\|C_X\|_\F^2/D+H b_L^2$ as in Definitions~\ref{def:trial_response}
and~\ref{def:trial_cap_quantities}. Let $g:=g_0+H J_1(X)/(2D)+c_3J_0(X)/D+c_4 H b_L^2$
be the gain of Definition~\ref{def:trial_gain}.
Assume the trial satisfies the caps of Definition~\ref{def:trial_impulse} and
\[
 g\le2k_0h,\qquad g\ge k_0h/2\quad\text{if }v<\chi.
\]
If $t<\widehat h_{\rm time}$, require $B_1\ge C_b h/100$ or
$J_2(X)\ge\eta_0/100$, where $J_2(X):=\tr[C_X(E_*^2+K_F^2W^2)]$ as in Theorem~\ref{thm:maintain_trials}.

For the trial of Lemma~\ref{lem:trial_bounds}, let $Y_c$ be the corrected direction
of Definition~\ref{def:path_direction}. Denote the updated Gram matrices by $M^+,G^+$,
the new residual by $(r^e)^+$ and the new log estimates by $(l_i')^+$ as in
Lemmas~\ref{lem:gram_motion}, \ref{lem:row_residual} and~\ref{lem:conditional_score_bound}, with the spectral
corrections of Lemma~\ref{lem:pole_tracking}.
Let $m_v:=\sum_i w_i|v_i'|$ for the clipping excess $v'$ of Definition~\ref{def:residual_transport}.
Then each step satisfies
\begin{align}
 E^+-E&\le g-c\calA+C\theta^2 t+\eta h+e_{\rm err},
       \label{eq:energy_step}\\
 H v \E[\Phi-\Phi^+\mid\text{before the draw}]&\ge g-\eta h ,
       \label{eq:phi_step}
\end{align}
where $c,C>0$ are absolute, $\eta>0$ can be arbitrarily small and
\[
\begin{aligned}
 \calA:={}&t(\|P\|_\F^2+H(\|s\|_w^2+\|Y_d\|^2)+E/D)+B_1\\
 &+\theta H\sum_i X_i/\sqrt n+\tr[C_X|P|]+H\Lambda D l m_v .
\end{aligned}
\]
Here $e_{\rm err}$ is determined before the fresh score sample.
For any fixed sufficiently small $\eta_*>0$ we can arrange
$\sum |e_{\rm err}|\le\eta_* D$ on the period.
For sufficiently small $k_0,\theta,\eta,\eta_*$, there are at most
$2D/h$ steps, $E\le KD$ throughout and $E\le(1-c_*)KD/4$ at
the end of a full period for an absolute $c_*>0$. Also
$\sum\calA\le C(K+1)D$. The total number of inserted columns
in Lemma~\ref{lem:pole_tracking} is $O(R)$, including a final query
at the period endpoint.
\end{theorem}
\begin{proof}
Use Lemmas~\ref{lem:motion_prefix_bounds}, \ref{lem:pole_motion}
and~\ref{lem:pole_tracking} through a first crossing of the bounds
in Lemma~\ref{lem:period_step_count}. Lemmas~\ref{lem:energy_change} and~\ref{lem:score_noise}
give Eqs.~\eqref{eq:energy_step} and~\eqref{eq:phi_step}.
Lemma~\ref{lem:period_step_count} excludes a crossing of the step and
dissipation bounds used there. In particular $\sum h\le2D$.

By Eq.~\eqref{eq:energy_step},
\[
 E^+\le(1-ct/D)E+(2k_0+\eta)h+C\theta^2t+|e_{\rm err}| .
\]
Take $4k_0+2\eta+2C\theta^2+\eta_*<(1-e^{-c})K/8$.
The sum of the additive terms is at most $(1-e^{-c})KD/8$,
and at the end of a full period the product of the contractions
is at most $e^{-c}$. This excludes the energy crossing and gives
the strict endpoint bound.
\end{proof}

\subsection{The clock}
\label{subsec:delayed_the_clock}

\begin{definition}[Phases of the path]
\label{def:path_phases}
Set $\sigma:=C_S/(H\sqrt n)$ and choose $g_*>0$ such that
$2C_S/H<g_*$ and $g_*+C_S/H<\theta/100$.
Start with $r=1,\pi=0,\bar x=x_0$, $x_v=x_0$, $r^e=0$, $G=M$ and
$\tilde c=c_a:=-w\phi'(x_0)$.
In physical time, decrease $\log r$ at rate $g_*/\sqrt n$ until
$r\le r_0:=c_{\rm sw}(mU)^{-12}$, interpolate $\tilde c$ linearly
from $c_a$ to $c$ over an interval of length one at fixed $r$, then increase
$\log r$ at rate $g_*/\sqrt n$ until $r\ge8n/\epsilon$.
\end{definition}

\begin{definition}[Clock and forcing]
\label{def:path_clock}
During the decrease of $r$, interpolation of $\tilde c$ and increase of $r$ in
Definition~\ref{def:path_phases}, end each period when its duration first reaches $D$.
Test the two thresholds on $r$ at period ends.
Start the increasing phase on the first step after interpolation,
holding $r$ fixed for the whole step completing interpolation.
Weights increase before common shrinkage by $\exp(-\sigma t)$
on a step of duration $0<t\le h$.
Here and below $\exp(-\sigma t)$ uses the duration, while $r$ is
the objective parameter. Write $+$ for the next value. Define
\[
 p_i^0:=\frac{e^{\sigma t}r^+\tilde c_i^+-r\tilde c_i}{t k_i}
              -\frac{(e^{\sigma t}r^+/r-1)(A\pi)_i}{t k_i}.
\]
\end{definition}

\begin{lemma}[Start]
\label{lem:path_start}
For $x_0\in\Omega^\circ$, the state and clock of Definitions~\ref{def:path_phases}--\ref{def:path_clock} take $O(R)$ time to set up. With probability $\ge1-m^{-40}$, $\sum_i w_i=n$, $w_i\ge n/(4m)$, $\max_i\|u_i'\|^2\le H/4$ and $E=0$.
\end{lemma}
\begin{proof}
Use the weight initialization of Lemma~\ref{lem:starting_state}, with the
truncated box and magnitude bound $2U$. Its contraction and independent squared Gaussian
norm estimates give the claimed bounds, and $e=0$.
\end{proof}

\begin{lemma}[Path clock]
\label{lem:clock}
The forcing $p_i^0$ of Definition~\ref{def:path_clock} satisfies $|p_i^0|\le\theta/(20\sqrt n)$ with Lipschitz constant $O(\theta/\sqrt n)$ in $\log t$. The periods have total length $\Theta(\sqrt n\kappa)$.
\end{lemma}
\begin{proof}
Let $r$ be the objective parameter and $p_i^0$ the forcing on a step of duration
$t\in(0,h]$, with the period and phase rules of Definition~\ref{def:path_clock}.
Start as in Lemma~\ref{lem:path_start}.
The distance to each new finite end point is at least $1/U$,
so $\|c_a\|_\infty\le nU$. Throughout the switch
$w_i\ge c(n/m)r^{1/2}$ by $2C_S/H<g_*$, including the extra
time at constant parameter. Also $k_i\ge w_i/U$.
Writing the numerator of $p_i^0$ as
$(e^{\sigma t}r^+/r-1)z_i+e^{\sigma t}r^+(\tilde c_i^+-\tilde c_i)$
gives the stated bounds by taking $c_{\rm sw}$ small. The remaining fraction
of the linear interpolation, divided by $t$ and capped at one, is
one-Lipschitz in $\log t$. The other factors satisfy the derivative
bound by the exponential series. Overshoot is at most $D+h$ at
either threshold, and $D\le\sqrt n$. This gives the length claim.
\end{proof}

\begin{lemma}[Path endpoint]
\label{lem:path_endpoint}
At termination, if $\sum_i w_i\le 2n$ and the residual satisfies
Definition~\ref{def:residual_energy}, then $x:=x_v-\diag(w/k)r^e$
is feasible and satisfies $c^\top x\le\mathrm{OPT}+\epsilon$.
\end{lemma}
\begin{proof}
The scaled errors $(x_{v,i}-\bar x_i)k_i/w_i$
are at most $R^{-10}$ in maximum and $w$-weighted Euclidean norm
by Lemma~\ref{lem:virtual_point_cost}. The affine identity gives $A^\top x=b$
exactly. Since $|r_i^e|\le l$, the point $x$ differs from $\bar x$
by less than
one half of each inverse scale. That scale is at most the distance to
either end point. For $z_i\ne0$ the distance to the end point
minimizing $z_i x_i$ times $|z_i|$ at $\bar x_i$ is at most $w_i$,
by $s\cot s\le1$ for $0<s\le\pi_{\rm circ}/2$.
The displacement adds at most $w_i/2$ since $|z_i|\le k_i$.
Thus the dual gap times $r$ is at most $2\sum_i w_i\le4n$.
\end{proof}

\subsection{The two probability bounds}
\label{subsec:delayed_the_two_probability_bounds}

\begin{definition}[Weights and initial score bounds]
\label{def:mass_start}
Use periods of length in $[D,D+h]$ with a possible final shorter
period, and at most $m^{15}$ steps or attempts. Use the parameters of
Theorem~\ref{thm:period_progress}. Let $q_i:=a_i^\top G^{-1}a_i$.
Store a log estimate $l_i'$ and define $\widehat q_i:=\exp(l_i')$,
$\widehat h_i:=\widehat q_i/k_i^2$ and
\[
 \begin{gathered}
 p_i:=\exp(R(l_i'/2-\log k_i-\log L)),\qquad
 \Phi:=\sum_i p_i/R,\qquad Q_0:=q_0\sqrt n/R,\\
 \chi:=Q_0/(\Phi+Q_0),\qquad S:=H Q_0\log(1+\Phi/Q_0)+E.
 \end{gathered}
\]
Take $q_0:=d_0\theta/H$ with $d_0$ a large fixed constant.
At the start require the residual conditions of
Definition~\ref{def:residual_energy},
$\sum w_i\le5n/4$, $E\le KD/4$,
$l_i'\ge\log q_i$ and
\[
 S\le KD/2+4J_0,\qquad
 J_0:=100 H Q_0\ell .
\]
\end{definition}

\begin{definition}[Mass bounds]
\label{def:mass_bounds}
For fixed $C_1$ independent of $C_\lambda$, require $\sum_iw_i\le2n$, $\log q_i-l_i'\le\delta$, $\Phi\le m^{C_1}$ and $\max_i\|v_i\|^2\le(1+\rho/8)H$. At the end of a physical interval of length at least $m^{10}$ also require $\sum_iw_i\le6n/5$ and $S\le KD+2J_0$.
\end{definition}

\begin{lemma}[Mass control]
\label{lem:mass}
From the weights and scores of Definition~\ref{def:mass_start}, the path of Theorem~\ref{thm:period_progress} meets Definition~\ref{def:mass_bounds} through the last valid input except with probability $m^{-30}$.
\end{lemma}
\begin{proof}
Assume the initial bounds and step limit of Definition~\ref{def:mass_start}.
Let $q_i:=a_i^\top G^{-1}a_i$, $\widehat q_i:=\exp(l_i')$ and $\Phi:=\sum_i p_i/R$
as in that definition.
Apply Lemma~\ref{lem:conditional_score_bound} with
$A_*=100$, $s_*:=C_s R$ and $C_s$ so large that
$\exp(-s_*\delta/2)\le m^{-80}$. Starting at log deficit at most
zero, its exponential moment at $s_*$ is at most two up to the
step limit, by iterating the inequality with error $m^{-80}$.
Freeze the process before a step with invalid inputs or a failed
trial. Exponential Markov and a union bound on the rows and times
give the deficit estimate except with probability $m^{-40}$.
The bound on $\Phi$ gives $\widehat h_i\le(1+\rho/16)H$
for sufficiently large $C_\lambda$. Together with the deficit
bound this gives the row estimate for $\delta$ sufficiently small.

For a committed step the only remaining randomness is the fresh
score computation, conditional on the state, the step and all prior
decisions. Write $g,\calA,v$ for the test value, dissipation and rate
in Theorem~\ref{thm:period_progress}. By its two bounds and $1-x\le e^{-x}$,
\[
 \E[\exp(\frac{S^+-S-e_{\rm err}+c\calA-C\theta^2 t
   -2\eta h+(k_0/4)(\chi/v-1)h}{H Q_0})
          \ \mid\ \text{before the draw}]\le1.
\]
Indeed the factor from the logarithm has mean at most
$1-(\chi/v)(g-\eta h)/(H Q_0)$,
while $E^+-E\le g-c\calA+C\theta^2t+\eta h+e_{\rm err}$ is predictable.
Use $g\ge k_0h/2$ if $v<\chi$ and $\eta<k_0/4$.
At a stop freeze the process before
taking any step with invalid hypotheses. Stop tests may use the
true quantities in the analysis. The bound includes the result
of the last step, even if it violates an invariant. Thus for every
interval $I$ of physical length $T$ within the attempt, simultaneously
except with probability $m^{-40}$,
\begin{equation}\label{eq:s_window}
 S_{\rm end}-S_{\rm start}\le J_0+C\theta^2 T+2\eta\sum_I h+C\eta_*(T+D)
       -\sum_I(c\calA+(k_0/4)(\chi/v-1)h).
\end{equation}
Use exponential Markov at $100\ell$ and sum over both end indices.
By Theorem~\ref{thm:period_progress}, $\sum_I h\le C(T+D)$.
The signed sum of the predictable errors $e_{\rm err}$ is
$O(\eta_*(T+D))$ by the same theorem on each intersected period, including
the two possibly partial periods.

On any subinterval with $\Phi\ge Q_0$ at each input, consider first
steps with $\chi/v<2$. Then $vt\sum_{\rm active}p_i\ge q_0 t\sqrt n/5$
by the inactive estimate of Lemma~\ref{lem:active_mass}.
The formula for $g$, its upper bound and the absolute row
estimate in Lemma~\ref{lem:pole_tracking} imply on this subset
$\mathcal I$
\[
 \sum_{\mathcal I}\sum_i X_i
 \ge (q_0\sqrt n/5)\sum_{\mathcal I} t
      -C R h(T+D).
\]
Here the sum of the absolute residual pairings divided by $D$ is
$O(T+D)$, and the two quadratic terms have favorable sign.
Using $R h/\sqrt n=a^2 D/\sqrt n\le a^2/\sqrt{C_n}$, the term
$c\theta H\sum_i X_i/\sqrt n$ in the dissipation contributes at least
$(c d_0\theta^2/5)\sum_{\mathcal I} t$ up to an error of at most
$\theta^2(T+D)$ in total, by taking $C_n$ large.
On the other steps the extra rate is at least $k_0/4$.
Choose $d_0$ large, then $\theta$ small and $\eta,\eta_*$ still smaller.
This gives
\[
 S_{\rm end}\le S_{\rm start}+J_0+O(D)-c'\theta^2 T .
\]
At an input below $Q_0$ we have $S\le KD+H Q_0\log 2$.
Including one such step in the interval costs only $O(h)$ in
the positive rates of Eq.~\eqref{eq:s_window} apart from the
already counted error for the whole interval.
Consequently $S\le 6J_0+O(D)$ throughout.
The bound on $\Phi$ follows with, for example, $C_1=1000$ since
$D/(H Q_0)\le C_\lambda\ell/(d_0\theta\sqrt{C_n})$ and $C_n$
can be taken sufficiently large. An interval of length $m^{10}$ must
visit $\Phi<Q_0$. The estimate from its last such visit is
$KD+J_0+H Q_0\log 2+O(D)\le KD+2J_0$ for large $m$.

Finally Eq.~\eqref{eq:s_window} on any interval gives
\[
 \sum_I\sum_i X_i\le C\theta\sqrt n T/H+C'd_0 n/H,
\]
with constants uniform in large $L$. Here we use $D/\sqrt n\le1/\sqrt{C_n}$
with $C_n$ sufficiently large.
Each unscaled weight increase is at most $2X_i$.
Multiply by the subsequent shrinkage including the step itself
and integrate the interval estimate against the exponential kernel.
At time $T$ from initialization this gives
\[
 \sum_i w_i\le (5n/4)e^{-\sigma T}
              +2C\theta n/C_S+2C'd_0 n/H .
\]
Choose $C_S$ large, then $L$ large, so the last two terms sum to
at most $n/4$. These estimates close the simultaneous stopping
argument because the energy bound of Theorem~\ref{thm:period_progress}
is deterministic on the same prefix.
\end{proof}

\subsection{Choosing the direction}
\label{subsec:delayed_choosing_the_direction}

\begin{definition}[Prediction inputs]
\label{def:prediction_inputs}
Assume the bounds of Lemma~\ref{lem:mass}. Let $p_i^0$ be the forcing of Definition~\ref{def:path_clock}
and $X_i,g$ the impulses and gain of Definitions~\ref{def:trial_inputs}--\ref{def:trial_gain}. For trial estimates use fixed enlargements of the caps, $v\le\chi$ and $t\le\widehat h_{\rm time}$.
\end{definition}

\begin{lemma}[Active rows]
\label{lem:active_mass}
For a trial of Definition~\ref{def:prediction_inputs} with rows and $p_i$ as in Definitions~\ref{def:delayed_coordinates} and~\ref{def:mass_start}, $\sum_{\rm inactive}p_i\le m^{-C_4}$ for fixed $C_4$ and large $C_\lambda$. Active rows have $|H/\widehat h_i-1|\le\rho/6$.
\end{lemma}
\begin{proof}
The row estimates follow from the definition of $p_i$ and Lemma~\ref{lem:mass}.
\end{proof}

\begin{lemma}[Trial bounds]
\label{lem:trial_bounds}
For a trial $(t,v)$ satisfying Definition~\ref{def:prediction_inputs}, $M_1\le Cth$, $\|C_u\|_\F+\|C_X\|_\F+u\|b_X\|+L_c\le Ca$, $Rta\|J_L\|_{\op}\le C_{\rm time}a^3$ and $\gamma\sqrt D|(\widehat B_{\rm aug})_{\rm last}|\le\epsilon_c/2$.
\end{lemma}
\begin{proof}
Assume the bounds of Lemma~\ref{lem:mass}. Let $p_i^0$ be the forcing in
Definition~\ref{def:path_clock}. For a trial $(t,v)$, let $\mathcal I$ be the active set,
$X_i$ the impulses, $B_{\rm aug}$ the augmented vector and $g$ the gain of Definitions~\ref{def:trial_inputs}--\ref{def:trial_gain}.
We have
\[
 .45 M_1/t\le M_2-\gamma\|B_{\rm aug}\|^2/2\le 1.01 M_1/t,
\]
where the first bound follows by summing $J_i(X_i)\ge .45X_i m_i(X_i)$
and the second by summing $J_i(X_i)\le1.01X_i m_i(X_i)$ from
Lemma~\ref{lem:response_construction}. In both cases we use
$M_2-\gamma\|B_{\rm aug}\|^2/2=\sum_i J_i(X_i)/t$ from
Definition~\ref{def:trial_cap_quantities}.
The bounds on $M_1,C_X,b_X,L_c$ follow from the first cap and
$Dh=a^2$. Congruence gives $\|C_u\|_\F\le2\|C_X\|_\F$.
The last two inequalities follow from $tu^2\le C_{\rm time}h$
and the estimate on $L_c$ by taking $a$ small.
\end{proof}

\begin{lemma}[Trial mass]
\label{lem:trial_mass}
For a trial $(t,v)$ satisfying the hypotheses of Lemma~\ref{lem:trial_bounds}, $\sum_i X_i\le C\sqrt n a$.
\end{lemma}
\begin{proof}
Use the bounds on $b_X,L_c,C_X$ in Lemma~\ref{lem:trial_bounds}.
For the mass, write $m_X:=\sum_i X_i$.
The two squared factors in Lemma~\ref{lem:pole_tracking} sum to
a matrix bounded above by $2Z_c$, and the error in their signed
difference for $Z_{\rm i}$ has Frobenius norm $O(D)$. Thus
\[
 \sum X_i |L_i|\le 2L_c/D+C\|C_X\|_\F .
\]
On each active row apply $e^x\ge1+x$ to the expression for
$vt p_i/X_i$. Summing after multiplying by $X_i$ gives
\[
 m_X\le vt\sum_{\rm active}p_i+
 Rt(Cm_X/\sqrt n+C u\|b_X\|+C\sum_i X_i|L_i|+
          \epsilon_c L_c/D+O(R^{-20})) .
\]
Here the vector term pairs with $Y_d$ through $b_X$, the scalar
penalties are nonnegative, and
$B_{\rm aug}^\top\widehat B_{\rm aug}\ge-O(R^{-40})$.
Use $v\sum p_i\le q_0\sqrt n$, $Rt\le a^2D$ and $D\le\sqrt n$.
For small $a$ the term with $m_X$ is absorbed and the claim follows.
\end{proof}

\subsection{A scalar change of weights}
\label{subsec:scalar_displacement}

\begin{definition}[Capped displacement]
\label{def:displacement}
For weights $w$ and slacks $z$, let $\zeta_i:=-z_i/k_i$ and $\beta_i:=1-\zeta_i^2$
as in Definition~\ref{def:virtual_point}. For $X\ge0$, $\eta>0$ and a
sufficiently small fixed $\tau>0$, define
\[
 \begin{gathered}
 r_i^*:=w_i(\sqrt{1+\tau/\beta_i}-1)\quad(\beta_i>0),\qquad
 r_i^*:=+\infty\quad(\beta_i=0),\\
 r_i:=\min\{\eta X_i,r_i^*\},\qquad
 m_i(v):=\frac{\beta_i v}{w_i}(1+v/(2w_i)).
 \end{gathered}
\]
\end{definition}

\begin{definition}[Displacement scale]
\label{def:slack_scale}
For $r_i:=\min\{\eta X_i,r_i^*\}$ as in Definition~\ref{def:displacement}, let $t_i'\ge0$ solve $w_i\int_0^{t_i'}\d v/(1+\beta_i(2v+v^2))=r_i$. Set $e_i:=w_it_i'$, $w_i^\circ:=w_i+e_i$ and $R_i(r_i):=\log(k_i(w^\circ,z)/k_i(w,z))$.
\end{definition}

\begin{lemma}[Displacement equation]
\label{lem:displacement_solution}
The equation in Definition~\ref{def:slack_scale} has a unique solution $t_i'\ge0$ computable in $O(1)$ scalar operations, with $r_i\le e_i\le(1+3\tau)r_i$.
\end{lemma}
\begin{proof}
Write $v_i':=r_i/w_i$. For $0\le t'\le(1+3\tau)v_i'$ one has
$\beta_i(2t'+(t')^2)\le(1+3\tau)^2\tau\le2\tau$.
Consequently the increasing integral at the right endpoint is at
least $v_i'$. Its integrand is at most one. These two bounds give
existence, uniqueness and the bounds on $e_i$.
For $0<\beta_i<1$ define
\[
 b_i':=\sqrt{\beta_i(1-\beta_i)},\qquad
 t_i':=\frac{\tan(b_i'v_i')}{b_i'-\beta_i\tan(b_i'v_i')}.
\]
Differentiating verifies $\d t_i'/\d v_i'=1+\beta_i(2t_i'+(t_i')^2)$
and the value at zero is zero. The argument is at most $\sqrt\tau$
and $\beta_i\tan(b_i'v_i')/b_i'\le 2\beta_i v_i'\le\tau$.
The tangent here is a finite-interval barrier derivative at an angle
in $(-\pi/2,\pi/2)$. For $\beta_i=0$ take $t_i':=v_i'$, and for
$\beta_i=1$ take $t_i':=v_i'/(1-v_i')$. Thus no inverse trigonometric
evaluation is required.
\end{proof}

\begin{lemma}[Scale change]
\label{lem:implement_displacement}
For the capped displacement $r_i$ of Definitions~\ref{def:displacement}--\ref{def:slack_scale} at the step of Lemma~\ref{lem:displacement_solution}, $m_i(r_i)\le R_i(r_i)\le2m_i(r_i)\le\tau$ and $R_i(r_i)\ge\tau/3$ at $r_i=r_i^*$.
\end{lemma}
\begin{proof}
At fixed slack,
\[
 R_i(r_i)=\frac{1}{2}\log(1+\beta_i(2t_i'+(t_i')^2)),\qquad
 R_i'(r_i)=\frac{\beta_i}{w_i}(1+t_i').
\]
Here the first identity follows from the formula for $k_i$ and the
second follows by differentiating the integral defining $t_i'$.
Integrating the derivative using $r_i\le e_i\le(1+3\tau)r_i$
gives both comparisons with $m_i(r_i)$. The cap gives
$2m_i(r_i)\le\tau$, with equality on a capped row.
\end{proof}

\begin{lemma}[Fixed slacks]
\label{lem:displacement_derivative}
For $w_i^\circ:=w_i+e_i$ and $R_i$ as in Definition~\ref{def:slack_scale}, at fixed slacks, $\bar x_i(w^\circ,z)-\bar x_i(w,z)=-r_i\zeta_i/k_i$ and $\frac{\d}{\d r_i}((w_i+e_i)e^{-2R_i})=1-2\beta_i-2\zeta_i^2(1-e^{-2R_i})$.
\end{lemma}
\begin{proof}
The partial derivative of $\bar x_i$ in the weight is
$z_i/(z_i^2+(c_i^b w_i)^2)$ by implicit differentiation.
Its integral over the weight change is $-r_i\zeta_i/k_i$ by the
formula for $t_i'$. Finally set $d_i:=1-e^{-2R_i(r_i)}$. We have
\[
 \frac{\d}{\d r_i}((w_i+e_i)e^{-2R_i(r_i)})
 =1-2\beta_i(1+t_i')^2(1-d_i)
 =1-2\beta_i-2\zeta_i^2 d_i,
\]
where the first step uses $\d e_i/\d r_i=e^{2R_i(r_i)}$ and the
formula for $R_i'$, and the second step uses
$\beta_i(1+t_i')^2=e^{2R_i(r_i)}-\zeta_i^2$.
\end{proof}

\subsection{Expanding the step}
\label{subsec:delayed_expanding_the_step}

\begin{definition}[Direction of a path step]
\label{def:path_direction}
Besides the bounds of Lemma~\ref{lem:clock} choose the forcing
so that $\max_i|p_i^0|\le c_p\theta/(L\sqrt n)$,
$\sigma\le c_p\theta/(L\sqrt n)$ for a small absolute $c_p$.
This is possible by taking $L$ large compared with $C_S/\theta$
and $g_*:=c_p\theta/(4L)$. Take $c_{\rm sw}$ in that lemma small enough.
Use Lemma~\ref{lem:trial_bounds} and define
\[
\begin{gathered}
 Y_c:=Y_d-\gamma(J_L b_X+M^{1/2}U_H\widehat B_H),\\
 d_i':=t(p_i^0+(u_i')^\top Y_c),\quad
 V:=G^{1/2}M^{-1/2} J_L b_X .
\end{gathered}
\]
\end{definition}

\begin{definition}[Forcing and step of the path]
\label{def:path_step}
Let $Y_c$ be the corrected direction and $d_i':=t(p_i^0+(u_i')^\top Y_c)$ the
slack shift of Definition~\ref{def:path_direction}. Apply Lemma~\ref{lem:implement_displacement}
with proposed increments $X_i$ (its $\eta=1$), and a small fixed
cap parameter $\tau_0$. Let $r_i'$ be its capped displacement,
$e_i'$ the resulting increase in weight and $R_i$ the log increase
in $k_i$ at fixed slack. Set
\[
 w^+:=e^{-\sigma t}(w+e'),\quad
 z_i^+:=e^{-\sigma t}(z_i+k_i d_i'),\quad
 \pi^+:=(r^+/r)\pi-e^{-\sigma t}tM^{-1/2}Y_c .
\]
Supply $z_b:=M^{-1/2}J_L b_X$ to \textnormal{\textsc{MaintainGram}}.
\end{definition}

\begin{definition}[Relative changes of the two matrices]
\label{def:gram_change}
For the step with $z_b:=M^{-1/2}J_L b_X$ in Definition~\ref{def:path_step}, $G^{1/2}z_b=V$ and $(W+Z_{\rm p})/D=P_*$.
In the old relative frame, define
\[
 G^{-1/2} \widetilde G^+ G^{-1/2}:=I+t(P_*+\gamma C_X/D)
                    +\gamma_{\rm r} R t^2 VV^\top+\Delta_*,
\]
and set $G^+:=(1+\theta t/\sqrt n)\widetilde G^+$.
Use $\|\Delta_*\|_\F\le t R^{-20}$ for the truncation
of Lemma~\ref{lem:gram_resets}. Write
\[
 U:=G^{-1/2}G^+G^{-1/2}-I,\quad
 A_0:=\sum_i\beta_i X_i v_i v_i^\top,\quad
 S_d:=\sum_i w_i\zeta_i ((u_i')^\top Y_d)v_i v_i^\top .
\]
Define $J:=W^+-W-C_X$ in the frame obtained by symmetric
normalization of $I+U$.
\end{definition}

\begin{lemma}[Compression]
\label{lem:motion_compression}
For the step and matrices $A_0,S_d$ of Definitions~\ref{def:path_direction}--\ref{def:gram_change}, $\|A_0-t S_d\|_\F\le1.02L\sqrt{M_1+t^2\|Y_d\|^2}$.
\end{lemma}
\begin{proof}
The underlying scalar displacement increases the weight by
$w_i u_0$, where
\[
 w_i\int_0^{u_0}(1+\beta_i(2v+v^2))^{-1}\d v=r_i'
 :=\min\{X_i,w_i(\sqrt{1+\tau_0/\beta_i}-1)\}.
\]
It is implemented by the tangent formula in Lemma~\ref{lem:displacement_solution}.
We have $r_i'\le e_i'\le(1+3\tau_0)r_i'$,
$R_i\le C m_i(X_i)$, $w_iR_i\le C X_i$, and
$R_i\ge m_i(X_i)$ off the cap. Capped rows have
$m_i(X_i)\ge\tau_0/2$ and $R_i\ge\tau_0/3$.
Therefore $\sum_i (X_i-r_i')=O(M_1)$.
At fixed slack the virtual change is $-r_i'\zeta_i/k_i$.
The coefficient of $v_i v_i^\top$ in the Gram change is
\[
 (w_i+e_i')e^{-2R_i}-w_i=(1-2\beta_i)X_i+O(X_i m_i(X_i)),
\]
by integrating the derivative in Lemma~\ref{lem:displacement_derivative}, $1-2\beta_i-2\zeta_i^2(1-e^{-2R_i})$
in $r_i'$. This gives the first two terms in the expansion of $W^+-W$
with Frobenius error $O(M_1)=O(th)$.
For any scalar coefficients $l_i''$ the column identity gives
\[
 \|\sum_i w_i l_i''v_i v_i^\top\|_\F^2
 \le(1+\omega)\sum_i w_i(l_i'')^2\|v_i\|^2 .
\]
Apply it to $\beta_i X_i/w_i-t\zeta_i((u_i')^\top Y_d)$ and use
$\beta_i+\zeta_i^2=1$ with Cauchy--Schwarz to prove the joint estimate.
\end{proof}

\begin{lemma}[Gram motion]
\label{lem:gram_motion}
For $J$ of Definition~\ref{def:gram_change} under Lemma~\ref{lem:motion_compression}, $J=-2A_0+2t S_d-t(I+W)P+E_J$ with $\|E_J\|_\F\le C\theta t+\epsilon't(u+\|P\|_\F)$ for absolute $C$ and arbitrarily small $\epsilon'>0$.
\end{lemma}
\begin{proof}
Take $Y_c$ and $(w^+,z^+,\pi^+)$ from Definitions~\ref{def:path_direction} and~\ref{def:path_step}. Set
$U:=G^{-1/2}G^+G^{-1/2}-I$ and $J:=W^+-W-C_X$. Let $A_0,S_d$ be the matrices
of Definition~\ref{def:gram_change}, with $W^+$ in the symmetrically normalized frame.
Use the fixed-slack expansion and compression inequality in Lemma~\ref{lem:motion_compression}. Decrease the tracking tolerances and then $a$.
For the slack shift the exact squared denominator in the old coordinates
is $e^{2R_i}-2\zeta_i d_i'+(d_i')^2$. Its reciprocal multiplied
by $w_i+e_i'$ has linear coefficient $2w_i\zeta_i+O(X_i)$ in
$d_i'$. Its quadratic error is $O((w_i+X_i)(d_i')^2)$.
By Lemmas~\ref{lem:trial_bounds} and~\ref{lem:trial_mass} we have
\[
 \|Y_c-Y_d\|\le C u\sqrt h,\quad
 \|d'\|_\infty+\|d'\|_{w+X}\le C t u .
\]
For the second estimate use the column identity, $\sum X_i=O(\sqrt n a)$
and the norm bound on $C_u$. The preceding compression inequality
on the original weights and
$\|\sum X_i l_i'' v_i v_i^\top\|_\F\le\max_i|l_i''|\|C_X\|_\F$
on increments bound the quadratic error and the error from the $O(X_i)$
part of the linear coefficient by $O(t^2u^2+tua)$ in
Frobenius norm. The comparison on increments follows by expanding
the squared norm. Also
\[
 2t\|\sum_i w_i\zeta_i p_i^0v_i v_i^\top\|_\F
 \le 2t\sqrt{1+\omega}\max_i\|v_i\|\|p^0\|_w
 \le C c_p\theta t ,
\]
where the first step follows from the same compression
inequality and the second uses $\sum w_i\le2n$, the row
bound and the bound on $p_i^0$. The constant is absolute.
Replacing $Y_c$ by $Y_d$ costs $O(tu\sqrt h)$.
Common scaling multiplies the new Gram by $e^{\sigma t}$,
costing $O(c_p\theta t/L)$ since its Frobenius norm in this
frame is at most $2\sqrt n$.

In $\widetilde G^+$ the rank-one term divided by $t$ has
Frobenius norm $O(Rt h u^2/D)=O(a^4)$ by $tu^2\le C_{\rm time}h$.
The velocity $P_*$ has Frobenius norm $O(b_j)$ by
Lemma~\ref{lem:pole_tracking}. Thus $\|U\|_\F=O(t b_j)$, including
an additional $O(\theta t)$ for the common factor, and both new
metrics are positive since $t b_j=O(h)$.
Expanding $(I+U)^{-1/2}$ gives the anticommutator of $-tP/2$
with $I+W$ to first order. These two matrices commute.
The cost of replacing $P_*$ by $P$ is at most
$C(\eta_f+\sqrt{\eta_z})t(1+\|P\|_\F)$ by
Lemma~\ref{lem:pole_tracking}. This comparison uses only the motion
up to the input. The quadratic and mixed products cost, respectively,
$O(t^2 b_j^2)$ and $O(t b_j(a+tu+\sqrt{M_1}))$. The common factor
of $G^+$ contributes at most $C\theta t$ with an absolute constant
since the operator norms of both normalized Grams are at most two.
These estimates give the stated bound on $E_J$.
\end{proof}

\begin{lemma}[Motion bounds]
\label{lem:motion_size}
For the changes $U,J$ of Definition~\ref{def:gram_change} under Lemma~\ref{lem:gram_motion}, $\|U\|_\F\le Ctb_j$ and $\|J\|_\F\le C(\sqrt{M_1}+t(u+b_j))$, including the first crossing of Definition~\ref{def:motion_prefix}.
\end{lemma}
\begin{proof}
The velocity and rank-one estimates in Lemma~\ref{lem:gram_motion} give $\|U\|_\F=O(tb_j)$. Apply Lemma~\ref{lem:motion_compression} to the first two terms of $J$ and use $\|Y_d\|\le u$, $\|P\|_\F=O(b_j)$ and $\|I+W\|_{\op}=O(1)$ at the input.
\end{proof}

\subsection{The virtual point and the row residual}
\label{subsec:virtual_point_residual}

\begin{lemma}[Virtual point]
\label{lem:virtual_point_cost}
Certified $R^{-C}$ accuracy for $x_v$ in scaled maximum and weighted Euclidean norms and products with $\Pi$ of Definition~\ref{def:residual_energy} cost $O(1)$ time for fixed $C>0$.
\end{lemma}
\begin{proof}
Keep $x_v$ with errors $(x_{v,i}-\bar x_i)k_i/w_i$ of size
$\le R^{-C'}$ in maximum and weighted norm. Start at $x_0$.
Use the exact displacement of Lemma~\ref{lem:gram_motion} from $x_v$,
preserving absolute error. The scale ratio in the weight change
is $(1+e_i'/w_i)e^{-R_i}\ge1$, and the squared error contribution
in the new weighted norm is multiplied by at most $e^{2\tau_0}$.
The slack change displaces the true point by $O(|d_i'|)$
in the local norm using the integrated first derivative, with
scale ratio bounded by two. We have
$\sum(w_i+e_i')(d_i')^2\le C h^2$ by the old column identity,
the bound on $\sum X_i$ and the $C_u$ bound in
Lemmas~\ref{lem:trial_mass} and~\ref{lem:trial_bounds}, respectively. Common scaling leaves the point fixed.
Starting with these errors, Newton iteration for
$w_i\phi_i'(x)+z_i=0$ reduces each normalized error $r_i''$
to $O((r_i'')^2)$ by integrating the second derivative of
$\phi_i$, whose inverse square root is one-Lipschitz.
The iterates remain interior. This squares the maximum error and
multiplies the weighted error by at most a constant times the
maximum. A fixed number of steps suffices.
The residual $(\phi_i'(x_{v,i})+z_i/w_i)/\sqrt{\phi_i''(x_{v,i})}$
certifies both bounds up to constants by monotonicity and integrating
within twice the residual distance in the local norm at $x_{v,i}$.

Take the exponent $C'$ larger than $C$ by a fixed constant,
so that the residual test passes with slack at each step,
including after restarting at a certified point.
The stored vector $r^e$ uses the actual $x_v$, so that its
affine constraint is exact. An application of the weighted
projection to a vector $v$ uses
\[
 \diag(1/k) A M^{-1} A^\top \diag(w/k)v .
\]
Likewise $M^{-1/2}Y=M^{-1}A^\top\diag(w/k)s$.
\end{proof}

\begin{definition}[Residual allowance]
\label{def:row_error_budget}
For fixed small $\epsilon'>0$ set $B_e:=-Y_d^\top b_X-t(.2s_0^2+.6875y_0^2)+C\theta t(s_0+y_0)/L+Cl(M_1/t+t(s_0^2+y_0^2))+C'(b_L^2+\|B_H\|^2)-\Lambda Dl m_v/8+\epsilon'h$. Here $C$ is absolute and $C'$ is independent of $C_b,C_{\rm time}$.
\end{definition}

\begin{lemma}[Residual expansion]
\label{lem:residual_linear}
For the step and virtual point of Lemmas~\ref{lem:gram_motion} and~\ref{lem:virtual_point_cost} with $y_0:=\|Y_d\|$, $g_e=-b_X-tY_d+e_g$ with $y_0\|e_g\|\le C c_p\theta t y_0/L+\epsilon'h/10$ for fixed small $\epsilon'>0$.
\end{lemma}
\begin{proof}
First work in the old scales. We claim that
\[
 \begin{aligned}
 g_e&=-b_X-tY_d+e_g,\\
 \|e_g\|&\le C_L(M_1+t a u+tu\sqrt h+t^2u^2+R^{-10})
          +C c_p\theta t/L .
 \end{aligned}
\]
The endpoint errors of $x_v$ in the normalized equation have
norm at most $O(R^{-10})$ by the column identity, since $M^+$
and $M$ are comparable by Lemma~\ref{lem:gram_motion}.
The capped displacement contributes $-b_X+O_L(M_1)$ in these
coordinates. The derivative of the virtual point in $z_i$ is
$-w_i/k_i^2$. After the weight change the normalized linear
coefficient of $-d_i'$ is $(w_i+e_i')e^{-2R_i}=w_i+O(X_i)$.
Its quadratic remainder is $O((w_i+X_i)(d_i')^2)$ by the same
derivative along the shift. The part with coefficient $w_i$
gives $-tY_c$ and the forcing of norm at most $C c_p\theta t/L$.
For $|c_i'|\le C X_i$ we have
\[
 \|\sum_i c_i'd_i' u_i'\|
 \le C\|C_u\|_{\op}^{1/2}\|d'\|_X
 \le C_L t u a ,
\]
where the first step follows from Cauchy--Schwarz against
each unit vector, and the second follows from
$\|C_u\|_{\op}=O(a)$, $\sum_i X_i=O(\sqrt n a)$ and the
formula for $d_i'$. The quadratic remainder costs $O_L(t^2u^2)$
by the weighted shift estimate of Lemma~\ref{lem:gram_motion}.
Common scaling leaves the exact virtual point unchanged.
The estimate on $Y_c-Y_d$ proves the claim. In particular
$y_0\|e_g\|\le C c_p\theta t y_0/L+\epsilon'h/10$
by $tu^2\le C_{\rm time}h$, $M_1=O(th)$ and $u=O(D^{5/2})$,
taking $a$ sufficiently small.
\end{proof}

\begin{lemma}[Clipping]
\label{lem:residual_clipping}
For the residuals $r^\circ,r^c$ of Definition~\ref{def:residual_transport}, if $\sum_i w_iF_B(r_i^\circ)\le2KD/H$, then $\sum_iw_i(F_B(r_i^c)-F_B(r_i^\circ))\le-\Lambda Dlm_v/8$ and $\|r^c\|_\infty\le3l/4$.
\end{lemma}
\begin{proof}
Set
$\mathcal I:=\{i:v_i'\ne0\}$ and $m_v:=\sum_i w_i |v_i'|$.
Since $0\le S_B'\le\Lambda D$ and $S_B(0)=0$,
$|r_i^e-ts_i|\le |r_i^e|\le l$ for $t\Lambda D\le a^2\Lambda\le1$.
The clipped increment and its projected remainder in
Definition~\ref{def:residual_increment} contribute at most $l/8+O(R^{-30})$.
Thus $|v_i'|\le|r_i^\circ|\le2l$.
We have
\[
 \sum_{\mathcal I} w_i\le C K/(H\Lambda l^2),\qquad
 m_v\le2l\sum_{\mathcal I} w_i,\qquad
 \|\Pi v'\|_w\le2L m_v,\qquad \|\Pi v'\|_\infty\le4L^2m_v,
\]
where the first bound follows from the energy assumption since
Lemma~\ref{lem:slope_evaluation} gives $F_B(r_i^\circ)\ge\Lambda D l^2/32$
on $\mathcal I$. The second follows from
$|v_i'|\le2l$. For the third, Lemma~\ref{lem:projection_identities} gives
$\|\Pi v'\|_w=\|\sum_i w_i v_i' u_i'\|\le2Lm_v$.
The last bound follows by taking the inner product of this sum
with each $u_i'$ of norm at most $2L$.

Choose $\Lambda$ large enough that $4L^2m_v\le l/4$. We have
\[
\begin{aligned}
 \sum_iw_i(F_B(r_i^c)-F_B(r_i^\circ))
 &\le -(\Lambda D l/4)m_v+\|S_B(y)\|_w\|\Pi v'\|_w
             +(\Lambda D/2)\|\Pi v'\|_w^2\\
 &\le -(\Lambda D l/4)m_v+2L m_v\sqrt{4\Lambda KD^2/H}
             +(\Lambda D/2)(2L m_v)^2\\
 &\le-\Lambda D l m_v/8 ,
\end{aligned}
\]
where the first step follows from the slope on the removed parts
and the upper quadratic bound at $y$, the second from the energy
bound at $r^\circ$ and $S_B^2\le2\Lambda D F_B$, and the third from
the bound on $m_v$ and sufficiently large $\Lambda$.
Thus $\|r^c\|_\infty\le3l/4$. Moreover
\[
 \|S_B(r^c)\|_w\le\|S_B(r^\circ)\|_w+2L\Lambda D m_v
                  \le 2\|S_B(r^\circ)\|_w ,
\]
where the first step uses monotonicity under clipping and the
Lipschitz bound on $S_B$. For the second step use
$\|S_B(r^\circ)\|_w\ge(\Lambda D l/4)(\sum_{\mathcal I} w_i)^{1/2}$
and the estimates for $\mathcal I,m_v$, increasing $\Lambda$
if necessary.
\end{proof}

\begin{lemma}[Residual]
\label{lem:row_residual}
For $g_e$ of Lemma~\ref{lem:residual_linear}, the update of Definition~\ref{def:residual_transport} preserves the identity and row bound of Definition~\ref{def:residual_energy} with $E_e^+-E_e\le B_e$ as in Definition~\ref{def:row_error_budget}.
\end{lemma}
\begin{proof}
After the updates of Lemmas~\ref{lem:gram_motion} and~\ref{lem:virtual_point_cost}, let
$r^\circ:=r^e+\Delta$, $r^c:=y+\Pi(r^\circ-y)$ and $(r_i^e)^+:=\chi_i' r_i^c/\nu_i$,
with $y$ obtained by clipping $r^\circ$ as in Definition~\ref{def:residual_transport}.
Apply the expansion of Lemma~\ref{lem:residual_linear} in the old scales, with $C,C'$ as in the residual allowance $B_e$ of Definition~\ref{def:row_error_budget}.

By the directional test and the operator bound on $\mathsf A$,
\[
 f^\top\mathsf A f\le
 C'D(b_L^2+\|B_H\|^2)+C_L D t^2 u^4+O(R^{-8}).
\]
Indeed $f+b_X$ has norm $O_L(tu+R^{-10})$. Thus
$f^\top\mathsf A f=O(a^2)$ and the test in
Lemma~\ref{lem:trusted_projection} has the required small input
on the ordinary success event of that lemma. For any passed test
$\|\Delta\|_\infty\le l/2$ by the clipping radius,
$\|s\|_\infty\le\Lambda D l$ and $t\le h$. We have
\[
\begin{aligned}
 \sum_i w_i s_i\Delta_i
 &=Y_d^\top f-t s_0^2+O(R^{-20})\\
 &\le -Y_d^\top b_X+y_0\|e_g\|-t(s_0^2+y_0^2-s_0y_0)+O(R^{-20})\\
 &\le -Y_d^\top b_X+y_0\|e_g\|-t(.2s_0^2+.6875y_0^2)+O(R^{-20}),
\end{aligned}
\]
where the first step uses the test and the formula for $Y_d$,
the second uses the expression for $g_e$ and $\|Y\|\le s_0$,
and the third uses $s_0y_0\le .8s_0^2+.3125y_0^2$.

For the Taylor remainder first move by $\bar z'$. Its cost is
at most $C f^\top\mathsf A f/D$ by Lemmas~\ref{lem:residual_slope}
and~\ref{lem:trusted_projection}. The squared change of the slope
in weighted norm is at most $2\Lambda D$ times this cost. Indeed
subtract the tangent at the initial point and use the upper
quadratic estimate at the new point, taking the minimum of the
quadratic and using nonnegativity of the function after subtraction.
Apply the upper quadratic estimate to the remaining displacement,
whose weighted norm is at most $t s_0+O(R^{-30})$. By Cauchy--Schwarz
and the preceding slope estimate the full remainder is bounded by
\[
 C'(b_L^2+\|B_H\|^2)+C_L(t^2u^4+D t^2s_0^2)+O(R^{-8}).
\]
The terms with $C_L$ are at most $\epsilon'h/10$ by the time
bound and $Dh=a^2$. The same slope estimate on the full
displacement gives $\|S_B(r^\circ)\|_w\le s_0+C_L a$.

We next check the clipping. The cost $\sum w_i F_B(r_i^\circ)$ is
at most $2KD/H$ by the preceding estimates and
$|Y_d^\top b_X|\le C\sqrt{hD}$. Hence Lemma~\ref{lem:residual_clipping} gives the decrease $\Lambda D l m_v/8$ and $\|S_B(r^c)\|_w\le2\|S_B(r^\circ)\|_w$.

Finally transport the residual. At fixed slack $\nu_i\ge1$
by the formula for $k_i$. Convexity gives
\[
 (w_i+e_i')F_B(r_i^c/\nu_i)\le e^{R_i} w_i F_B(r_i^c).
\]
The additional cost summed over the rows is at most
\[
 C l \sum_i w_i R_i|S_B(r_i^c)|
 \le C l\sqrt{M_1}(\|s\|_w+C_L a),
\]
where the first bound uses $F_B(z)\le |z S_B(z)|$ and bounded
$R_i$, and the second uses $w_i R_i\le C X_i$ and
$R_i\le C m_i(X_i)$.
For the slack shift $\chi_i'=1+O(|d_i'|)$ with
$\|d'\|_\infty=o(1)$. The cost is at most
\[
 \begin{aligned}
 &C l\sum_i w_i |d_i'||S_B(r_i^c)|+C\Lambda D l^2\|d'\|_w^2\\
 &\quad\le C l t(y_0+C c_p\theta/L+C_L u\sqrt h)(s_0+C_L a)
       +C_L D t^2u^2 ,
 \end{aligned}
\]
where the first bound uses $(w_i+e_i')/\nu_i=e^{R_i} w_i$,
$\nu_i\ge1$ and the global upper bound on $F_B''$, and the
second uses Cauchy--Schwarz, the clipped slope bound and
$\|d'\|_w\le t(\|Y_c\|+C c_p\theta/L)$. Common scaling only
decreases the cost. Use $2\sqrt{M_1}s_0\le M_1/t+t s_0^2$
and $2s_0 y_0\le s_0^2+y_0^2$.
The terms carrying $a$ or $\sqrt h$ and the last quadratic term
fit in the remaining $\epsilon'h$ by the time restriction.

These estimates verify the conditions on a completed update in
Definition~\ref{def:projection_inputs}. In particular the bound on
$S_B(r^c)$ follows from $\|S_B(r^\circ)\|_w\le s_0+C_L a$.
For Eq.~\eqref{eq:block_motion_bounds} the clock gives $tu^2\le C/D$.
Since $w_i R_i\le C X_i$ and $R_i\le C m_i(X_i)$, we have
$\sum_i w_i R_i^2\le C M_1\le Cth$ by Lemma~\ref{lem:trial_bounds}.
The displacement cap bounds $R_i$ by a constant. The remaining
estimates are the slack shift and the updates of $w,k$ in
Lemma~\ref{lem:gram_motion}.

The transported residual has magnitude at most $l$ in each row.
Since $U_e^\top\diag(w)\Delta=g_e$ and $\Pi$ preserves the
image under $U_e^\top\diag(w)$, the vector $r^c$ represents
$A^\top x_v^+-b$ in the old scales. Transport preserves each
coefficient $(w_i/k_i)r_i^c$ in the affine identity.
\end{proof}

\begin{lemma}[Transport cost]
\label{lem:row_transport_cost}
Given $x_v^+$, the residual update of Lemma~\ref{lem:row_residual} takes $O(1)$ time.
\end{lemma}
\begin{proof}
Clipping and transport are coordinatewise. Lemma~\ref{lem:projection_apply_time} bounds the time to apply the right inverse. Products with $U_e g_e$ or $\Pi$ pair two inverse square roots
of $M$ and hence use one permitted solve each.
\end{proof}

\subsection{Variation over a period}
\label{subsec:delayed_variation_over_a_period}

\begin{definition}[Motion prefix]
\label{def:motion_prefix}
Use the successively normalized coordinates of Lemma~\ref{lem:gram_motion}.
$\calA_0:=\calA-H\Lambda D l m_v$.
Consider the steps up to a first crossing of $E>KD$,
$\sum h>3D$ or $\sum\calA_0>C_*D$ in the period, where
$C_*$ is a sufficiently large fixed constant. Use the completed
correction bounds of Lemma~\ref{lem:pole_tracking} at step inputs.
\end{definition}

\begin{lemma}[Prefix bounds]
\label{lem:motion_prefix_bounds}
The prefix of Definition~\ref{def:motion_prefix} satisfies Definitions~\ref{def:gram_prefix}, \ref{def:frame_segment} and~\ref{def:spectral_prefix} through first crossing, including the tentative diagonal Gram before compression.
\end{lemma}
\begin{proof}
At fixed $\omega,C_*$ the sum bounds are
uniform for sufficiently small $\eta_f,\eta_z,a$.
Use Lemma~\ref{lem:motion_size}, $M_1\le C th$ and
$t(u^2+b_j^2)\le C_{\rm time}h$ for the pointwise estimate.
For the first sum the terms to be bounded are
$\sum(M_1/t+t(u^2+b_j^2))$. Through the penultimate step
these are $O(D)$ by the bound on $\sum\calA_0$, the time
allowance and $b_j\le C(1+p)$.
The additional step contributes $O(h)$. Cauchy--Schwarz gives
the second sum using $\sum t(1+p^2)\le C D$.
The input bound on $W$ and the one-step estimates give
$\|W_{\rm end}\|_\F\le C D$. Thus $\|\sum C_X\|_\F\le C D$
by telescoping $W^+-W=C_X+J$, giving
$\sum\|C_X\|_\F^2\le C D^2$ by positivity.

For the last trace use $X^2+B_m\preceq C D|P|$ and the bound on
$\sum\calA_0$. In the last step $\tr[C_X|P|]\le C(a+1/D)$ by
the pointwise estimate of Lemma~\ref{lem:pole_input_trace}, which uses
only the completed input and the caps. All other terms of
$\calA_0$ at this step are $O(1)$ by Lemma~\ref{lem:trial_bounds}
and the time bound. In particular $\sum\calA_0\le C_*D+O(1)$.

This verifies the sums in Definition~\ref{def:spectral_prefix},
including $\sum\tr[C_X|P|]\le\sum\calA_0$. The row bound follows
from Lemma~\ref{lem:mass}. The caps on $C_X,L_c$ follow from
Lemma~\ref{lem:trial_bounds}. The clock bound follows from $b_j\ge1$
and $b_j$ comparable to $1+p$ by Lemma~\ref{lem:pole_tracking}.

For the cell weights $b_j$ in Definition~\ref{def:frame_segment}, $tb_j\le Ch$ by the time
allowance and $\sum tb_j\le CD$ by Cauchy--Schwarz and
$\sum t(1+p^2)\le CD$. Lemma~\ref{lem:motion_size} gives
$\|U\|_\F\le Ctb_j$. At fixed slack the absolute change in the
coefficient, after multiplication by $k_i^2$, is at most $X_i$ by the
derivative in Lemma~\ref{lem:displacement_derivative}. The slack
shift and common scaling contribute at most
$C(w_i+X_i)(|d_i'|+\sigma t)$ by the denominator formula in
Lemma~\ref{lem:gram_motion} and $\|d'\|_\infty=o(1)$. The $X_i$ terms
give at most $C C_X$ in the old frame. The $w_i$ terms have
Frobenius norm at most $C_Ltu$ by the row compression inequality,
$\sum w_i=O(n)$, $\sigma=O(1/\sqrt n)$ and
$\|d'\|_w\le Ctu$ from Lemma~\ref{lem:gram_motion}. Hence each absolute
increment and $C_X$ separately have Frobenius norm $O(1)$ and
trace $O(\sqrt n)$ by Cauchy--Schwarz.

We verify Definition~\ref{def:gram_prefix} in the order of the
updates. The bound $\sum h\le3D+h$ gives $O(D/h)=O(R)$ steps.
The initial columns and the insertions through the current input
use $O(R)$ columns by Lemma~\ref{lem:pole_tracking}, including
the endpoint query. This proves the column and step bounds of Definition~\ref{def:gram_prefix}(a).
For the total movement in Definition~\ref{def:gram_prefix}(c), the bound
on $\sum(1+p)(\|U\|_\F+\|J\|_\F)$ gives $\sum\|U\|_\F=O(D)$
on the preceding steps.

To check the relative Gram bounds of Definition~\ref{def:gram_prefix}(b), note that
$B_j(M_j)=W$ at the input, so
$\|B_j(M_j)\|_{\op}\le\omega$ and $\|B_j(M_j)\|_\F=O(D)$
by the input condition of Definition~\ref{def:spectral_energy} and Lemma~\ref{lem:energy_comparison}. For the proposed $M_{j+1}$ apply
Lemma~\ref{lem:gram_motion} with $\Delta_*=0$ before drawing the
compression sample. Write $U^\circ,J^\circ$ for the resulting
changes. Both have Frobenius norm $O(\sqrt{th})$ by the pointwise
estimate above. Define $L_0':=(I+U^\circ)^{1/2}$. We have
\[
 I+B_j(M_{j+1})=L_0'(I+W+C_X+J^\circ)L_0',
\]
by the symmetric normalization in Lemma~\ref{lem:gram_motion}.
Here $\|L_0'-I\|_\F=O(\sqrt{th})$ and $\|C_X\|_\F=O(a)$
by the square root identity and Lemma~\ref{lem:trial_bounds},
respectively. Expanding the product gives
$\|B_j(M_{j+1})-W\|_\F=O(a+h)$. Thus $\|B_j(M_{j+1})\|_\F=O(D)$
and $\|B_j(M_{j+1})\|_{\op}\le\omega+O(a+h)\le1/2$ for
sufficiently small $a$.

Theorem~\ref{thm:maintain_gram} now applies before the draw.
On its success event Lemma~\ref{lem:gram_motion} applies with the
actual truncation error. This order allows induction on the queries.
The bounds for a completed input use only previous movements and the corrections
at that input. The movement estimates then extend through the
next step, allowing the next query if the prefix continues.
\end{proof}

\subsection{The energy inequality}
\label{subsec:delayed_the_energy_inequality}

\begin{lemma}[Change of the energy]
\label{lem:energy_change}
On the prefixes in Lemma~\ref{lem:motion_prefix_bounds},
Eq.~\eqref{eq:energy_step} holds with
$\sum |e_{\rm err}|\le\eta_*D$ for any prescribed fixed
$\eta_*>0$. Here $c,C$ in Eq.~\eqref{eq:energy_step} are
independent of $C_*,C_b,C_{\rm time},H,\eta,\eta_*$.
\end{lemma}
\begin{proof}
Use $p:=\|P\|_\F$, $s_0:=\|s\|_w$ and $y_0:=\|Y_d\|$.
By Lemmas~\ref{lem:pole_motion} and~\ref{lem:motion_prefix_bounds},
\[
 E_m^+-E_m\le \tr[Q C_X+QJ]/2+C\|C_X\|_\F^2/D
                  +o(h)+e_T ,
 \qquad \sum |e_T|\le\eta_*D/3 .
\]
Indeed $\|J\|_\F^2=O(th)$.

By Definition~\ref{def:spectral_energy}, $Q=P-\rho|P|$ with $\rho=.01$,
so $\|Q\|_\F\le(1+\rho)p$.
Since $P,Q,W$ share an eigenbasis and $I+W\succeq(1-\omega)I$,
$\tr[Q(I+W)P]\ge(1-\rho)(1-\omega)p^2$.
We have
\[
 \begin{aligned}
 \tr[QJ]/2
 &\le -\frac{(1-\rho)(1-\omega)}2 tp^2
   +1.04L p\sqrt{M_1+t^2 y_0^2}
   +C\theta tp+C\epsilon' tp(u+p)\\
 &\le -.49tp^2+1.04L p\sqrt{M_1+t^2 y_0^2}
   +C\theta^2t+\eta h/8,
 \end{aligned}
\]
where the first step follows by applying Frobenius Cauchy--Schwarz
to the terms $A_0-tS_d$ and $E_J$ in Lemma~\ref{lem:gram_motion}.
Lemma~\ref{lem:motion_compression} gives the coefficient
$1.02(1+\rho)\le1.04$.
For the second step, Young's inequality absorbs $C\theta tp$ into
$.003tp^2+C'\theta^2 t$ since $(1-\rho)(1-\omega)/2\ge.493$
for $\omega\le.003$. Taking $\epsilon'$ small bounds $C\epsilon'tp(u+p)$
by $\eta h/8$ since $t(u^2+p^2)=O(h)$.

Use
\[
 1.04L p\sqrt{M_1+t^2y_0^2}
 \le .45tp^2+.61H(M_1/t+ty_0^2).
\]
Adding $H$ times the estimate in Lemma~\ref{lem:row_residual} gives
\[
\begin{aligned}
 E^+-E\le{}&\tr[Q C_X]/2-H Y_d^\top b_X+.8H M_1/t\\
 &+C\|C_X\|_\F^2/D+C'H(b_L^2+\|B_H\|^2)\\
 &-ct(p^2+H(s_0^2+y_0^2)+E/D)-H\Lambda D l m_v/8\\
 &+C\theta^2t+\eta h/2+|e_T| .
\end{aligned}
\]
Here $1.04^2/(4\cdot .45)<.61<.6875$. Take $l$ sufficiently
small and use Young's inequality on $C L\theta t(s_0+y_0)$.
For the term with $E$ use $E_m\le Dp^2$ and
$E_e\le D s_0^2/(2C_0)$. The constants multiplying
$\|C_X\|_\F^2/D$ and $H(b_L^2+\|B_H\|^2)$ are independent
of $C_b,C_{\rm time}$ and $\gamma$.

For comparison, the definition of the response gives
\[
 \begin{aligned}
 g_0
 &\ge H\sum_i X_i(r_i(X_i)/t-F_i)
                   +\gamma H B_{\rm aug}^\top\widehat B_{\rm aug}\\
 &\ge -H Y_d^\top b_X+.93H M_1/t+\gamma H\|B_{\rm aug}\|^2
     +\frac H2\sum_i X_i\lambda_i-\epsilon_c H L_c/D\\
 &\hspace{12mm}+.3\theta H\sum_i X_i/\sqrt n-o(h),
 \end{aligned}
\]
where the first step follows from $e^z\ge1+z$ applied to
$vt p_i/X_i$ on each active row. The second step follows from
the bounds on $r_i$ and the computed vector in
Definition~\ref{def:trial_response} and Lemma~\ref{lem:trial_bounds}, the identity
$\sum X_i\zeta_i(u_i')^\top Y_d=Y_d^\top b_X$ and
$\eta_t/2-\sigma-|p_i^0|\ge .3\theta/\sqrt n$.

By $L_0+E_*/D=P_*$,
\[
\begin{aligned}
 &\frac H2\sum_i X_i(\lambda_i+
       \frac{\mathfrak u(\varrho_i)v_i^\top E_* v_i}{D\widehat h_i})\\
 &\quad\ge\tr[C_X P_*]/2
   -(\rho/12+C\delta)\sum_i X_i|v_i^\top P_*v_i|
   -\frac{C\delta}D\sum_i X_i|v_i^\top E_*v_i|.
\end{aligned}
\]
Indeed $|H/\widehat h_i-1|\le\rho/6$ on active rows and
$|\mathfrak u(\varrho_i)-1|\le C\delta$ by Lemma~\ref{lem:score_polynomial_mean}.
Use
$|L_i|\le |v_i^\top P_*v_i|+|v_i^\top E_*v_i|/D$
for the explicit correction. Replace $P_*$ by $P$ in the trace
and absolute sum, charging the absolute row errors of
Lemma~\ref{lem:pole_tracking}. The absolute sum for $P$ is
at most $\tr[C_X|P|]$. Also that lemma gives
\[
 \sum L_c/D\le C_\omega\sum\tr[C_X|P|]+C\eta_f^{1/3}D .
\]
Take $\epsilon_c H C_\omega\le\rho/16$.
We may charge the positive part of
$L_c/D-C_\omega\tr[C_X|P|]$ as a predictable error, by the
absolute comparison with $B_m$ in that lemma.
For the term with $E_*$ use $E_*=W+R_{\rm i}-R_{\rm p}$,
$|W|\preceq D|P|$ and the absolute bounds for the two lags
there. Thus for $\delta$ sufficiently small the comparison with
$\tr[Q C_X]/2$ leaves at least $(\rho/5)\tr[C_X|P|]$.
All errors besides $e_T$ just charged have absolute sum at most
$C(\eta_f^{1/3}+\sqrt{\eta_z})D$ and use only the state and
the chosen step. Choose the tracking tolerances to make this
at most $2\eta_*D/3$.

Finally take $c_3,c_4$ sufficiently large and then $\gamma$
sufficiently large. These cover the two quadratic costs and leave
a fixed fraction of $B_1$ because
$M_2\le1.01M_1/t+\gamma\|B_{\rm aug}\|^2/2$.
This proves Eq.~\eqref{eq:energy_step}.
\end{proof}

\subsection{Change of the score potential}
\label{subsec:change_score_potential}

\begin{lemma}[Score noise]
\label{lem:score_noise}
Given the step of Lemma~\ref{lem:gram_motion}, the fresh update of Lemma~\ref{lem:conditional_score_bound} meets Eq.~\eqref{eq:phi_step} and the row deficit bound for large $\gamma$, then large $\gamma_{\rm r}$ and small $\eta_0,a$.
\end{lemma}
\begin{proof}
For the score update in Definition~\ref{def:score_step}, let
$F:=G^{1/2}(G^{-1}-(\widetilde G^+)^{-1}-L_{\rm ex})G^{1/2}/t$ as in
Definition~\ref{def:score_increments}, before common scaling. By Lemma~\ref{lem:gram_motion},
\[
 F=E_*/D+\gamma C_X/D+F_1,\qquad
 \|F_1\|_\F\le C h+R^{-20},\qquad
 \|F\|_{\op}\le K_F/D .
\]
Indeed the second-order inverse remainder divided by $t$ is
$O_\F(t b_j^2)=O_\F(h)$ and the rank-one term cancels exactly.
We have $\|E_*\|_{\op}\le\omega+2\eta_z$ by
Lemma~\ref{lem:pole_tracking} and $\|C_X\|_\F=O(a)$.
This allows a fixed $K_F$ for small $a$.
Also $t\|L_0\|_{\op}\le Ct b_j\le C h$.
Apply Lemma~\ref{lem:conditional_score_bound} with $A_*\ge100$ for the deficit
and for the conditional moments below.

On an active row without capping in Lemma~\ref{lem:gram_motion},
\[
 \begin{aligned}
 -\log(k_i^+/k_i)
 \le{}&tF_i+t(\lambda_i+\eta_t)/2-r_i(X_i)-\ell_i/R\\
 &-\gamma t\zeta_i(u_i')^\top J_L b_X
              +Ct^2(p_i^0+(u_i')^\top Y_c)^2 .
 \end{aligned}
\]
To see this, expand the logarithm of
$e^{2R_i}-2\zeta_i d_i'+(d_i')^2$ to first order in $d_i'$.
The mixed error $O(R_i|d_i'|)$ fits in $.03R_i$ since
$\|d'\|_\infty=O(tu)=o(1)$, and
$.97R_i\ge r_i(X_i)$. The first coordinates in $\ell_i/R$
are exactly the contribution of the high direction.
The last coordinate is paid by $t\epsilon_c\nu_i^c/D$ since
$\gamma\sqrt D |(\widehat B_{\rm aug})_{\rm last}|\le\epsilon_c/2$.

Subtracting the explicit decrements and applying the moment
bound at $z=R/2$ gives
\[
 vt\E[p_i^+\mid\text{before the draw}]
 \le X_i\exp(a_i'+b_i'-(a_i')^2),
\]
where
\[
 \begin{aligned}
 a_i'&:=-\gamma Rt\zeta_i(u_i')^\top J_L b_X,\\
 b_i'&:=-R\mathfrak u(\varrho_i)\mu_i/2+C R^2 V_i'
       +C Rt^2(p_i^0+(u_i')^\top Y_c)^2+m^{-100}.
 \end{aligned}
\]
Indeed $v_i^\top V=(u_i')^\top J_L b_X$, so the explicit rank-one
decrement supplies the negative square by $\widehat h_i\le2H$
and sufficiently large $\gamma_{\rm r}$. The common term $t\eta_t$
cancels. We have $|b_i'|\le1$ for small $a$, since
$Rt/D\le a^2$, $R^2 V_i'\le C a^4$ and
$Rt^2u^2\le C_{\rm time}a^4$.
Use
\[
 e^{x+y-x^2}\le1+x+y+C(x^2+y^2)\qquad(|y|\le1)
\]
by Taylor's formula for $|x|\le1$ and boundedness otherwise.

For inactive and capped rows the total expected new mass
$\sum\E[p_i^+\mid\text{before the draw}]$ is at most $m^{-50}$.
Indeed $t|\lambda_i|\le Ct\|L_0\|_{\op}\le C h$ by the one-sided
deficit, the rank-one term helps, the remaining changes in
$-\log k_i$ besides $-R_i$ are $O(tu)$, and the log moment
divided by $R$ is $O(1/R)$. Use the inactive bound of
Lemma~\ref{lem:active_mass} and $R_i\ge\tau_0/3$ on capped rows,
with $p_i\le R m^{C_1}$ and $C_\lambda$ sufficiently large.
We can extend the polynomial estimate to all active rows
since its right side is nonnegative, adding the preceding error.

Sum with weights $H X_i/(Rt)$. The linear decreases besides
$g_0$ are at least
\[
 \frac{H}{2D}\sum_i X_i\mathfrak u(\varrho_i)
      \frac{v_i^\top E_*v_i}{\widehat h_i}
     +\frac{\gamma}{3D}\|C_X\|_\F^2+\gamma H b_L^2
     -C a\|F_1\|_\F .
\]
Here $\sum X_i\zeta_i(u_i')^\top J_L b_X=b_L^2$,
$\sum X_i v_i^\top C_X v_i=\tr[C_X^2]$ and
$H\mathfrak u(\varrho_i)/\widehat h_i\ge1-\rho/4$ on active
rows. The last loss uses
$\sum X_i|v_i^\top F_1v_i|\le\|C_X\|_\F\|F_1\|_\F$.

By $\mu_i^2\le C V_i'$ and the uniform bounds above, the
remaining costs are bounded by
\[
 \begin{aligned}
 &C Rt b_X^\top J_L C_u J_L b_X
  +C Rt\tr[C_X(F^2+K_F^2 W^2/D^2)]+Ctu^2 a+o(h)\\
 &\quad\le C Rt a\|J_L\|_{\op} b_L^2+
      C Rt D^{-2}(\eta_0+\gamma^2 a^3+D^2a\|F_1\|_\F^2)
          +Ctu^2 a+o(h)\\
 &\quad\le C' h(\eta_0+a)+o(h),
 \end{aligned}
\]
where the first bound uses Lemma~\ref{lem:score_residual_moments} on active rows
and $\sum X_i(p_i^0+(u_i')^\top Y_c)^2=O(u^2a)$ by
Lemmas~\ref{lem:trial_bounds} and~\ref{lem:gram_motion}. For the second bound
use $\|C_u\|_{\op}=O(a)$, the formula for $F$, the variance cap
and $\tr[C_X^3]\le\|C_X\|_\F^3$. The third bound uses
$Rt a\|J_L\|_{\op}\le C_{\rm time}a^3$, $t u^2\le C_{\rm time}h$
and $R=D^2$. The errors from $m^{-100}$ use $t\ge m^{-20}$.
Taking $\gamma>3c_3+c_4$, then $\gamma_{\rm r}$ large and
$\eta_0,a$ sufficiently small proves Eq.~\eqref{eq:phi_step}.
\end{proof}

\subsection{Number of steps in a period}
\label{subsec:period_step_count}

\begin{lemma}[Step count]
\label{lem:period_step_count}
On prefixes of Lemma~\ref{lem:motion_prefix_bounds} selected as in Theorem~\ref{thm:period_progress}, $\sum\calA\le C(K+1)D$ and at most $2D/h$ steps occur. Also $\sum\calA_0\le C_*D$ and $\sum h\le3D$ as in Definition~\ref{def:motion_prefix}.
\end{lemma}
\begin{proof}
Include the possible crossing step. By Lemma~\ref{lem:pole_motion} the final energy is nonnegative.
We have
\[
 c\sum\calA\le KD/4+(2k_0+\eta)(3D+h)+C\theta^2(D+h)+\eta_*D
              \le C'(K+1)D,
\]
where the first step follows by telescoping the energy difference
in Lemma~\ref{lem:energy_change}, using $E_{\rm start}\le KD/4$ and $E_{\rm end}\ge0$.
The second step follows from $h=a^2/D\le D$ with fixed coefficients.

Take $C_*>2C'(K+1)/c$, possible by the uniformity in
Lemma~\ref{lem:energy_change}. This excludes the crossing for $\calA_0$.
In particular $\sum m_v\le C$. Together with the step count this
verifies the period bounds for counting blocks in
Definition~\ref{def:projection_inputs}.

Charge $h$ per step. Steps of full length contribute
at most $D+h$. A shortened time endpoint contributes in total
at most $C_{\rm time}^{-1}\sum t(u^2+b_j^2)=O(D/C_{\rm time})$
by the preceding bound and Lemma~\ref{lem:pole_tracking}.
The first cap contributes at most $100\sum B_1/C_b=O(D/C_b)$.
For the other cap use
\[
 \begin{aligned}
 \sum\tr[C_X(E_*^2+K_F^2W^2)]
 &\le C\sum\tr[C_X(W^2+R_{\rm p}^2+R_{\rm i}^2)]\\
 &\le C'D^2 ,
 \end{aligned}
\]
where the first step uses $E_*=W+R_{\rm i}-R_{\rm p}$ and
Cauchy--Schwarz, and the second uses Lemmas~\ref{lem:motion_prefix_bounds}
and~\ref{lem:pole_tracking}. Thus its contribution is at most
$100C' h D^2/\eta_0=100C'a^2D/\eta_0$.
Take $C_{\rm time},C_b$ sufficiently large and then $a$
sufficiently small. This proves the claim.
\end{proof}

\section{Data structure for maintaining the state of the path}
\label{sec:path_state}

\subsection{Main result}
\label{subsec:path_state_main_result}

\begin{theorem}[\textnormal{\textsc{PathState}}]
\label{thm:path_state}
For the linear program in Eq.~\eqref{eq:intro_lp}, let $\Omega^\circ$ be its strictly
feasible set and let $U$ satisfy Eq.~\eqref{eq:input_magnitude}.
Let $m_*:=\max\{m,m_0\}$, $\ell:=\log(4m_*)$, $R:=C_\lambda\ell$,
$D:=\sqrt R$ and $h:=a^2/D$. Assume $m\ge m_0$, $n\ge C_nR$, $m\ge nR^{C_m}$
and $\mathcal T_d=\Omega(R)$ as in Definition~\ref{def:delayed_parameters}.
As in Definition~\ref{def:permitted_systems}, $O(s)$ time means
$O(s\mathcal T_w)$ work and $O(s\mathcal T_d)$ parallel depth.

The data structure \textnormal{\textsc{PathState}} in Algorithm~\ref{alg:path_state}
stores the weights and scales $w,k\in\R_{>0}^m$, the objective parameter $r>0$,
the cost $\tilde c\in\R^m$, the multiplier $\pi\in\R^n$ and $z:=r\tilde c-A\pi$.
It maintains $M:=A^\top\diag(w/k^2)A$, the delayed Gram matrix $G\succ0$,
the approximate virtual point $x_v$ and the residual $r^e\in[-\xi/L,\xi/L]^m$
as in Definitions~\ref{def:delayed_state} and~\ref{def:residual_energy}.
It stores the initial weights $w^{(0)}$, the initial cost $c_a$, the current phase,
the elapsed time and the interpolation time of Definitions~\ref{def:path_phases}
and~\ref{def:path_clock}. Its public member {\rm mScores} has type \textnormal{\textsc{MaintainScores}}.

Let $\mathcal P$ be the set of such states. For $s\in\mathbb Z_{\ge0}$, let $\mathfrak H_s$
be the set of records of $s$ committed steps, listing their durations in $[m^{-20},h]$,
period ends and phase changes. The data structure supports the following procedures.
\begin{itemize}
\item[(a)] $\textnormal{\textsc{Initialize}}(x_0\in\Omega^\circ)$.
It takes a strictly feasible point $x_0$ as input. It returns \textnormal{\textsc{Pass}} or
\textnormal{\textsc{Fail}}. With probability at least $1-m_*^{-50}$ it returns
\textnormal{\textsc{Pass}} with $G=M$, $x_v=x_0$, $r^e=0$ and the initial bounds
of Theorem~\ref{thm:maintain_scores}(a) and Definition~\ref{def:mass_start}.
The running time is $O(R)$.
\item[(b)] $\textnormal{\textsc{ResetAndCheck}}(\mathcal X\in\mathcal P,\mathcal H\in\mathfrak H_s)$.
It takes a starting state $\mathcal X$ and a step record $\mathcal H$ as input
and acts on the candidate state $\mathcal Y\in\mathcal P$.
It replays the clocks from $\mathcal X$ over $\lceil m^{10}/D\rceil$ nonfinal periods.
It returns \textnormal{\textsc{Pass}} if the record and $\mathcal Y$ pass the clock
and endpoint tests of Definitions~\ref{def:path_state_clock} and~\ref{def:path_state_endpoint}.
Otherwise it returns \textnormal{\textsc{Fail}}.
On a pass, $\mathcal Y$ has $G=M$ and exact log scores
$l_i'=\log(a_i^\top M^{-1}a_i)$ for $i\in[m]$. It leaves $\mathcal X$ unchanged.
The running time is $O(n+s)$ with at most $n$ permitted systems.
\end{itemize}
\end{theorem}
\begin{proof}

\textbf{Proof of Part (a).}
Lemmas~\ref{lem:path_state_initialize} and~\ref{lem:path_start_bounds} give the return value and the initial bounds.
Lemma~\ref{lem:path_state_initialize_time} gives the running time.

\textbf{Proof of Part (b).}
Apply Lemma~\ref{lem:path_state_scores} to the weights and scales of $\mathcal Y$.
Lemma~\ref{lem:path_state_reset} gives the decision and the state on a pass.
The cost follows from Lemma~\ref{lem:path_state_reset_time}.
\end{proof}

\begin{algorithm}[!ht]
\caption{\textsc{PathState} initialization and boundary checks}\label{alg:path_state}
\begin{algorithmic}[1]
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\State \textbf{data structure} \textsc{PathState} \Comment{Theorem~\ref{thm:path_state}}
\State \textbf{members}
  \State \hspace{\algorithmicindent}\textbf{public} \textsc{MaintainScores} {\rm mScores} \Comment{Algorithm~\ref{alg:maintain_scores}}
  \State \hspace{\algorithmicindent} $w,k\in\R_{>0}^m$, $r\in\R_{>0}$, $\pi\in\R^n$, $\tilde c,z\in\R^m$, $M,G\in\mathbb S_{++}^n$
  \State \hspace{\algorithmicindent} $x_v\in\prod_{i=1}^m(l_i,u_i)$, $r^e\in[-\xi/L,\xi/L]^m$, fixed $w^{(0)}\in\R_{>0}^m$ and $c_a\in\R^m$
  \State \hspace{\algorithmicindent} Phase in $\{\text{decrease},\text{interpolate},\text{increase}\}$, elapsed and interpolation times in $\R_{\ge0}\times[0,1+h]$
\State \textbf{end members}
\Statex
\Procedure{Initialize}{$x_0\in\Omega^\circ$}\Comment{Lemmas~\ref{lem:path_state_initialize}--\ref{lem:path_state_initialize_time}}
  \State $\mathsf{ans}\gets$ {\rm mScores}.\Call{Initialize}{$x_0$}. \Comment{$(w,l')$ or \textsc{Fail}}
  \State \textbf{if} $\mathsf{ans}=\textsc{Fail}$ \textbf{then} \Return \textsc{Fail}. \Comment{Final $\min_i\widetilde q_i=0$}
  \State $(w,l')\gets\mathsf{ans}$, $w^{(0)}\gets w$, $c_a\gets-w\phi'(x_0)$.
  \State $r\gets1$, $\pi\gets0$, $\tilde c\gets c_a$, $z\gets c_a$, $x_v\gets x_0$, $r^e\gets0$.
  \State $k_i\gets w_i\sqrt{\phi_i''(x_{0,i})}$ for $i\in[m]$, $M\gets A^\top\diag(w/k^2)A$, $G\gets M$.
  \State Set the elapsed and interpolation times to zero. Start decreasing $r$.
  \State \Return \textsc{Pass}.
\EndProcedure
\Statex
\Procedure{ResetAndCheck}{$\mathcal X\in\mathcal P,\mathcal H\in\mathfrak H_s$}\Comment{Lemmas~\ref{lem:path_state_reset} and~\ref{lem:path_state_reset_time}}
  \State \textbf{if} the clock test fails \textbf{then} \Return \textsc{Fail}. \Comment{Definition~\ref{def:path_state_clock}}
  \State \textbf{if} $r\le0$ or $\min_i w_i\le0$ or $z\ne r\tilde c-A\pi$ \textbf{then} \Return \textsc{Fail}.
  \State Recompute $k,M$ from $w,z$. Set $G\gets M$ and $d\gets0\in\R^m$.
  \For{$j=1,\ldots,n$}
    \State $y\gets A(M^{-1}e_j)$, $d_i\gets d_i+A_{ij}y_i$ for $i\in[m]$. \Comment{Lemma~\ref{lem:path_state_scores}}
  \EndFor
  \State \textbf{if} $\min_i d_i\le0$ \textbf{then} \Return \textsc{Fail}.
  \State Store $l_i'\gets\log d_i$ in {\rm mScores} for $i\in[m]$. Retain $x_v,r^e$.
  \State \textbf{if} the remaining endpoint tests fail \textbf{then} \Return \textsc{Fail}. \Comment{Definition~\ref{def:path_state_endpoint}}
  \State \Return \textsc{Pass}.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\subsection{Initialization}
\label{subsec:path_state_initialize}

\begin{lemma}[Initial path state]
\label{lem:path_state_initialize}
For $x_0\in\Omega^\circ$, \textnormal{\textsc{Initialize}} fails exactly on a zero final score estimate in Algorithm~\ref{alg:maintain_scores}. Otherwise it returns \textnormal{\textsc{Pass}} with $G=M$, $x_v=x_0$ and $r^e=0$.
\end{lemma}
\begin{proof}
Use the intervals of Definition~\ref{def:delayed_state}.
By Algorithm~\ref{alg:maintain_scores}, the call to {\rm mScores}.\textsc{Initialize}$(x_0)$
tests $\min_i\widetilde q_i=0$ before taking logarithms.
If the test holds, propagate \textsc{Fail}. Otherwise the call returns $(w,l')$
and already stores $l'$ in {\rm mScores}. Use these same weights to define $c_a$.

 Algorithm~\ref{alg:path_state} sets $G=M$, $x_v=x_0$ and $r^e=0$ before returning \textnormal{\textsc{Pass}}.
\end{proof}

\begin{lemma}[Initial bounds]
\label{lem:path_start_bounds}
With probability at least $1-m_*^{-50}$, \textnormal{\textsc{Initialize}}$(x_0)$ of Lemma~\ref{lem:path_state_initialize} passes with the bounds of Theorem~\ref{thm:maintain_scores}(a) and Definition~\ref{def:mass_start}.
\end{lemma}
\begin{proof}
Let $(w,l^\prime)$ be the output of the score initialization in Lemma~\ref{lem:path_state_initialize}. On the event of Theorem~\ref{thm:maintain_scores}(a) we have
$z=c_a=-w\phi'(x_0)$. Thus $\bar x=x_0$ by Definition~\ref{def:virtual_point},
and $k_i=w_i\sqrt{\phi_i''(x_{0,i})}$ is the scale used in that theorem.
The identity $A^\top x_0=b$ gives the residual condition with $r^e=0$.
Since $G=M$, both terms of $E$ vanish.
Also $\sum_iw_i=n$ and $\widehat h_i\le e^\delta H/4$.
We have
\[
 \Phi\le\frac{m}{R}(e^\delta/4)^{R/2},
 \qquad S=H Q_0\log(1+\Phi/Q_0)\le H\Phi,
\]
where the bound on $\Phi$ follows from $p_i=(\widehat h_i/H)^{R/2}$
and $\widehat h_i\le e^\delta H/4$. In the formula for $S$, the first
step follows from Definition~\ref{def:mass_start} with $E=0$ and the second step
follows from $\log(1+x)\le x$ at $x=\Phi/Q_0$.
For the chosen small $\delta$ and large $C_\lambda$ this gives the required
initial bound on $S$. The probability bound uses only the single
call to {\rm mScores}.\textsc{Initialize}$(x_0)$.
\end{proof}

\begin{lemma}[Running time of \textsc{Initialize} in Algorithm~\ref{alg:path_state}]
\label{lem:path_state_initialize_time}
For $x_0\in\Omega^\circ$, \textnormal{\textsc{Initialize}}$(x_0)$ takes $O(R)$ time on every outcome.
\end{lemma}
\begin{proof}
The call in Theorem~\ref{thm:maintain_scores}(a) takes $O(\ell)$ time.
The remaining assignments use a constant number of parallel passes over the rows.
Store $M$ by its diagonal $w/k^2$ and use this same representation for $G$.
By Definition~\ref{def:permitted_systems} these assignments take $O(1)$ time.
\end{proof}

\subsection{Resetting the state at a boundary}
\label{subsec:path_state_reset}

\begin{definition}[Clock test]
\label{def:path_state_clock}
Let $\mathcal H$ list the committed durations, period ends and phase changes
of a nonfinal group. From the clocks of $\mathcal X$ replay
Definitions~\ref{def:path_phases} and~\ref{def:path_clock} with $m^{-20}\le t\le h$.
Check the recorded events and require the record to end at the completion of
$\lceil m^{10}/D\rceil$ periods without termination. Require the resulting times, phase, $r$ and $\tilde c$
to agree with $\mathcal Y$. Use the fixed $w^{(0)},c_a$ of $\mathcal X$.
\end{definition}

\begin{definition}[Endpoint tests]
\label{def:path_state_endpoint}
Require $r,w>0$ and $z=r\tilde c-A\pi$. With $G=M$ and the exact log scores,
require Definition~\ref{def:mass_start} at the new start and
$w_i\ge e^{-\sigma T_{\rm elapsed}}w_i^{(0)}$ for $i\in[m]$.
Require $x_v$ interior and the scaled residual of Lemma~\ref{lem:virtual_point_cost}
within its maximum and weighted Euclidean tolerances with the prescribed slack.
Reject an undefined calculation.
\end{definition}

\begin{lemma}[Exact row scores]
\label{lem:path_state_scores}
For $w,k\in\R_{>0}^m$ and $M:=A^\top\diag(w/k^2)A$, the loop of \textnormal{\textsc{ResetAndCheck}} gives
$d_i=a_i^\top M^{-1}a_i>0$ for each $i\in[m]$ using $n$ permitted systems.
\end{lemma}
\begin{proof}
The diagonal $w/k^2$ is positive and $A$ has full column rank.
Thus $M$ is positive definite. For the coordinate vectors $e_j$ of $\R^n$ we have
\[
 d_i=\sum_{j=1}^n A_{ij}(AM^{-1}e_j)_i
     =a_i^\top M^{-1}\sum_{j=1}^n A_{ij}e_j
     =a_i^\top M^{-1}a_i,
\]
where the first step sums the updates, the second uses row $i$ of $A$,
and the last uses the coordinates of $a_i$. This is positive since $a_i\ne0$.
There is one system for each $e_j$.
\end{proof}

\begin{lemma}[Reset check]
\label{lem:path_state_reset}
For $\mathcal X,\mathcal Y\in\mathcal P$, $\mathcal H\in\mathfrak H_s$, \textnormal{\textsc{ResetAndCheck}} preserves $\mathcal X$ and passes exactly the tests in Definitions~\ref{def:path_state_clock}--\ref{def:path_state_endpoint}. On passage $\mathcal Y$ has $G=M$ and exact log scores.
\end{lemma}
\begin{proof}
Read the starting clocks and fixed data from $\mathcal X$.
Accumulate each duration once and check the first crossing of $D$ in each period.
Test the thresholds on $r$ only at period ends. Hold $r$ fixed through the step
finishing interpolation and start its increase at the next step.
This checks Definition~\ref{def:path_state_clock}.

After the sign and slack tests, Definition~\ref{def:virtual_point} gives
$k_i=\sqrt{z_i^2+(c_i^b w_i)^2}>0$ on the truncated intervals.
Lemma~\ref{lem:path_state_scores} gives the exact scores for $G=M$.
By Definition~\ref{def:residual_energy} the residual identity and energy test reduce to
\[
 A^\top(x_v-\diag(w/k)r^e)=b,\qquad E=H\sum_i w_i F_B(r_i^e)\le KD/4,
\]
where the first equation uses the retained $x_v,r^e$. In the energy
test, the first step follows from $G=M$, which gives $W=0$ and $E_m=0$.
The second step is the required bound in Definition~\ref{def:mass_start}.
Check $|r_i^e|\le l$, the weight sum, the weight floor
and $S$ with these values. The remaining two norm tests use the vector with entries
$(\phi_i'(x_{v,i})+z_i/w_i)/\sqrt{\phi_i''(x_{v,i})}$ by Lemma~\ref{lem:virtual_point_cost}.
These are precisely the endpoint tests. All writes, including those to
{\rm mScores}, are to the copy $\mathcal Y$.
\end{proof}

\begin{lemma}[Endpoint cost]
\label{lem:path_state_reset_time}
For a record $\mathcal H\in\mathfrak H_s$ of $s$ committed steps, \textnormal{\textsc{ResetAndCheck}} takes $O(n+s)$ time and at most $n$ permitted solves on every outcome.
\end{lemma}
\begin{proof}
Replay the scalar clocks in $O(1+s)$ time. The interpolation fraction determines
the active cost from $c_a,c$ in one parallel pass at the endpoint.
By Lemma~\ref{lem:path_state_scores}, each of the $n$ iterations uses one solve,
one sparse product and a parallel row update. The residual checks use a constant
number of sparse products. All other tests use row operations and reductions
by Lemmas~\ref{lem:slope_evaluation} and~\ref{lem:virtual_point_cost}.
The bound follows from Definition~\ref{def:permitted_systems}.
\end{proof}

\section{Data structure for advancing the delayed path}
\label{sec:path_stepper}

\subsection{Main result}
\label{subsec:path_stepper_main_result}

\begin{theorem}[\textnormal{\textsc{PathStepper}}]
\label{thm:path_stepper}
For the delayed path of Theorem~\ref{thm:period_progress}, let $R:=C_\lambda\ell$,
$D:=\sqrt R$ and $h:=a^2/D$. A full period has duration in $[D,D+h]$.
Let $D\le T\le5m^{10}$ bound the physical time of a group in the chosen mode.
The randomized data structure \textnormal{\textsc{PathStepper}}
(Algorithms~\ref{alg:path_stepper_private} and~\ref{alg:path_stepper_public}) stores a private
\textnormal{\textsc{PathState}} $\mathcal X$ and supports the following procedures.
\begin{itemize}
\item[(a)] $\textnormal{\textsc{Initialize}}(x_0\in\Omega^\circ)$.
It takes a strictly feasible point $x_0$ as input. It initializes $\mathcal X$ and
returns \textnormal{\textsc{Pass}} or \textnormal{\textsc{Fail}} with the guarantees
of Theorem~\ref{thm:path_state}(a). The running time is $O(R)$.
\item[(b)] \textnormal{\textsc{RemainingTime}()}.
At a group boundary, let $d_{\log}$ and $\tau$ be the remaining log distance
and interpolation time computed from the phase and clocks of $\mathcal X$ as in
Lemma~\ref{lem:stepper_remaining}. It returns $\sqrt n d_{\log}/g_*+\tau$,
an estimate of the remaining physical time with additive error at most $3(D+h)+h$.
It leaves $\mathcal X$ unchanged.
The running time is $O(1)$.
\item[(c)] $\textnormal{\textsc{OneStep}}(N_{\rm per}\in\mathbb Z_{>0},
\mathsf{mode}\in\{\textnormal{\textsc{Nonfinal}},\textnormal{\textsc{Final}}\})$.
It takes a period limit $N_{\rm per}$ and a mode as input and attempts at most
$N_{\rm per}$ periods. In \textnormal{\textsc{Nonfinal}} mode it installs the endpoint
and returns \textnormal{\textsc{Pass}} if the group completes without termination
and passes the clock and endpoint tests of Theorem~\ref{thm:path_state}(b).
Otherwise it preserves $\mathcal X$ and returns \textnormal{\textsc{Fail}}.
In \textnormal{\textsc{Final}} mode it preserves $\mathcal X$ and returns
$(x,r,\pi)\in\R^m\times\R_{>0}\times\R^n$ at termination or $\bot$ on failure
or exhaustion of the period limit.
On every outcome the running time is $O(R+T\sqrt R+n)$ in \textnormal{\textsc{Nonfinal}}
mode and $O(R+T\sqrt R)$ in \textnormal{\textsc{Final}} mode.
\end{itemize}
In Algorithm~\ref{alg:main}, let $\kappa:=\log(emU/\epsilon)$.
A nonfinal group uses $N_{\rm per}=\lceil m^{10}/D\rceil$ and $T=2m^{10}$.
For the final group, $T=\min\{5m^{10},C\sqrt n\kappa\}$ bounds the remaining
physical time and $N_{\rm per}=\lceil T/D\rceil$.
Each step commits before the fresh score sample. From a certified start,
implementation failure or cap exhaustion before the first violation of
Lemma~\ref{lem:mass} has probability at most $1/100$.
\end{theorem}
\begin{proof}

\textbf{Proof of Part (a).}
Lemmas~\ref{lem:stepper_initialize} and~\ref{lem:stepper_initialize_time}
give the initialization guarantee and its cost.

\textbf{Proof of Part (b).}
Lemmas~\ref{lem:stepper_remaining} and~\ref{lem:stepper_remaining_time}
give the estimate and its running time.

\textbf{Proof of Part (c).}
By Lemma~\ref{lem:step_commit}, the procedure advances a copy of
$\mathcal X$ and installs it only after a passed nonfinal check.
The same lemma gives the commitment order. Lemmas~\ref{lem:one_step}
and~\ref{lem:one_step_time} give the probability and time bounds.
\end{proof}

\begin{algorithm}[!ht]
\caption{\textsc{PathStepper} members and private procedures}\label{alg:path_stepper_private}
\begin{algorithmic}[1]
\algrenewtext{Procedure}[2]{\textbf{private} \algorithmicprocedure\ \textproc{#1}(#2)}
\State \textbf{data structure} \textsc{PathStepper} \Comment{Theorem~\ref{thm:path_stepper}}
\State \textbf{members}
  \State \hspace{\algorithmicindent} \textbf{private} \textsc{PathState} $\mathcal X,\mathcal Y$, $\mathcal H\in\mathfrak H_s$ after $s$ steps \Comment{Algorithm~\ref{alg:path_state}, Definition~\ref{def:path_state_clock}}
  \State \hspace{\algorithmicindent}\textbf{private} \textsc{MaintainGram} {\rm mGram}, \textsc{MaintainPrices} {\rm mPrices} \Comment{Algorithms~\ref{alg:maintain_gram} and~\ref{alg:maintain_prices}}
  \State \hspace{\algorithmicindent}\textbf{private} \textsc{MaintainProjection} {\rm mProj}, \textsc{MaintainTrials} {\rm mTrials} \Comment{Algorithms~\ref{alg:maintain_projection} and~\ref{alg:maintain_trials}}
  \State \hspace{\algorithmicindent} \textbf{private} $\Gamma\in\R^{n\times n}$, $q^{\rm up}\in\R^m$, $j\in\{0,\ldots,J-1\}$, $T_{\rm per}\in[0,D+h]$, $T_{\rm cell}\ge0$, Boolean $\mathsf{start}$
\State \textbf{end members}
\Procedure{BeginAttempt}{}\Comment{Lemmas~\ref{lem:begin_attempt} and~\ref{lem:begin_attempt_time}}
  \State $\mathcal Y\gets$ a copy of $\mathcal X$ including its scores. Start an empty list $\mathcal H$. \Comment{Theorem~\ref{thm:path_state}}
  \State Read $w,k,M$ from $\mathcal Y$. {\rm mGram}.\Call{Initialize}{$w,k$}. {\rm mPrices}.\Call{Initialize}{$M$}.
  \State $\mathsf{start}\gets\mathsf{true}$, $j\gets0$, $T_{\rm cell}\gets0$. \Comment{Definition~\ref{def:frame_segment}}
\EndProcedure
\Procedure{StartSegment}{}\Comment{Lemmas~\ref{lem:start_segment} and~\ref{lem:start_segment_time}}
  \State Read $M,G,w,k,r^e$ from $\mathcal Y$. Use fresh arrays for this segment.
  \State {\rm mTrials}.\Call{Initialize}{$M$}. \Comment{Algorithm~\ref{alg:maintain_trials}}
  \State \textbf{if} {\rm mProj}.\Call{Initialize}{$w,k,r^e$} returns \textsc{Fail} \textbf{then} \Return \textsc{Fail}. \Comment{Algorithm~\ref{alg:maintain_projection}}
  \State $\mathsf{ans}\gets$ {\rm mTrials.mFrame}.\Call{Update}{$M,G$}. \Comment{Algorithm~\ref{alg:maintain_frame}}
  \State \textbf{if} $\mathsf{ans}=\textsc{Fail}$ \textbf{then} \Return \textsc{Fail}.
  \State Rebuild the products of {\rm mPrices} for any retained lists. \Comment{Lemma~\ref{lem:prices_update_time}}
  \State $(\Gamma,q^{\rm up})\gets\mathsf{ans}$, $j\gets0$, $T_{\rm cell}\gets0$. \Return \textsc{Pass}.
\EndProcedure
\Procedure{TryStep}{}\Comment{Lemmas~\ref{lem:try_step} and~\ref{lem:try_step_time}}
  \State Work in temporary storage. \Return \textsc{Fail} if any calculation, comparison or test fails.
  \State \textbf{if} {\rm mPrices}.\Call{Update}{$M,G,\Gamma$} returns \textsc{Fail} \textbf{then} \Return \textsc{Fail}. \Comment{Algorithm~\ref{alg:maintain_prices}}
  \State $(b_j,Z_c,(L_i,\nu_i^c)_{i\in[m]})\gets$ {\rm mPrices}.\Call{Query}{$k$}. \Comment{Algorithm~\ref{alg:prices_query}}
  \State \textbf{if} {\rm mProj}.\Call{Update}{$w,k,r^e$} returns \textsc{Fail} \textbf{then} \Return \textsc{Fail}. \Comment{Algorithm~\ref{alg:projection_update}}
  \State $s_i\gets S_B(r_i^e)$ for $i\in[m]$, $Y\gets U_e^\top\diag(w)s$. \Comment{Lemma~\ref{lem:slope_evaluation}}
  \State $(Y_{d,o},M U_H)\gets$ {\rm mProj}.\Call{Query}{$s$}. \Comment{Algorithm~\ref{alg:projection_update}}
  \State $u\gets(1+\|s\|_w^2+Y_{d,o}^\top M^{-1}Y_{d,o})^{1/2}$. \Comment{Definition~\ref{def:direction_tests}}
  \State $(\widehat q,\widehat h)\gets$ $\mathcal Y$.{\rm mScores}.\Call{Query}{$k$}, $\mathcal I\gets\{i\in[m]:\widehat h_i\ge(1-\rho/8)H\}$. \Comment{Algorithm~\ref{alg:maintain_scores}}
  \State $\widehat P\gets$ {\rm mTrials}.\Call{Query}{$d$} for each batch of trials. \Comment{Algorithm~\ref{alg:maintain_trials}}
  \State $\text{side}\gets$ {\rm mTrials}.\Call{Compare}{$d,I$} for each search decision. \Comment{Algorithm~\ref{alg:trial_checks}}
  \State Choose $t,v,\widehat B_{\rm aug}$ and compute the $X_i$. Check both directions. \Comment{Lemma~\ref{lem:search}}
  \State \textbf{if} {\rm mTrials}.\Call{Test}{$t,v,\widehat B_{\rm aug}$} returns \textsc{Fail} \textbf{then} \Return \textsc{Fail}. \Comment{Algorithm~\ref{alg:trial_checks}}
  \State Compute $r^+,\tilde c^+,w^+,z^+,\pi^+,k^+,M^+,z_b,V$ in temporary storage. \Comment{Lemma~\ref{lem:gram_motion}}
  \State $(G^+,\mathsf{anc}^+)\gets$ {\rm mGram}.\Call{Update}{$t,M,X_1,\ldots,X_m,Z_{\rm p,o},z_b,M^+$}. \Comment{Algorithm~\ref{alg:maintain_gram}}
  \State Compute and test $x_v^+$. Set $f\gets g_e+tY$. \Comment{Lemmas~\ref{lem:virtual_point_cost} and~\ref{lem:row_residual}}
  \State $\mathsf{ans}\gets$ {\rm mProj}.\Call{Apply}{$f$}. \Comment{Algorithm~\ref{alg:projection_update}}
  \State \textbf{if} $\mathsf{ans}=\textsc{Fail}$ \textbf{then} \Return \textsc{Fail} \textbf{else} $z_{\rm out}\gets\mathsf{ans}$.
  \State $\Delta\gets z_{\rm out}-ts$. Compute and test $(r^e)^+$ from $r^e+\Delta$. \Comment{Lemma~\ref{lem:row_residual}}
  \State \Return the tentative updates, including $\mathsf{anc}^+$, with $t,b_j,Z_{\rm i}/D,V$.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\begin{algorithm}[htp]
\caption{\textsc{PathStepper} public procedures}\label{alg:path_stepper_public}
\begin{algorithmic}[1]
\algrenewtext{Procedure}[2]{\textbf{public} \algorithmicprocedure\ \textproc{#1}(#2)}
\State \textbf{data structure} \textsc{PathStepper} \Comment{$\mathcal M\gets\{\textsc{Nonfinal},\textsc{Final}\}$, members in Algorithm~\ref{alg:path_stepper_private}}
\Procedure{Initialize}{$x_0\in\Omega^\circ$}\Comment{Lemmas~\ref{lem:stepper_initialize} and~\ref{lem:stepper_initialize_time}}
  \State \Return $\mathcal X$.\Call{Initialize}{$x_0$}. \Comment{Algorithm~\ref{alg:path_state}}
\EndProcedure
\Procedure{RemainingTime}{}\Comment{Lemmas~\ref{lem:stepper_remaining} and~\ref{lem:stepper_remaining_time}}
  \State \Return $\sqrt n d_{\log}/g_*+\tau$. \Comment{From the phase and clocks of $\mathcal X$}
\EndProcedure
\Procedure{OneStep}{$N_{\rm per}\in\mathbb Z_{>0},\mathsf{mode}\in\mathcal M$}\Comment{Lemmas~\ref{lem:step_sample}--\ref{lem:one_step_time}}
  \State Before exceeding a cap, \Return \textsc{Fail} in \textsc{Nonfinal} mode and $\bot$ in \textsc{Final} mode.
  \State Use fresh randomness. \textsc{BeginAttempt}(). \Comment{Algorithm~\ref{alg:path_stepper_private}}
  \For{$p=1,\ldots,N_{\rm per}$}
    \State $T_{\rm per}\gets0$. \Comment{Lemma~\ref{lem:clock}}
    \While{$T_{\rm per}<D$}
      \If{$\mathsf{start}$ or $(j=J-1$ and $T_{\rm cell}\ge\Delta_{\rm cell})$}
        \State $\mathsf{start}\gets(\textnormal{\textsc{StartSegment}()}=\textsc{Fail})$. \textbf{if} $\mathsf{start}$ \textbf{then continue}. \Comment{Algorithm~\ref{alg:path_stepper_private}}
      \ElsIf{$T_{\rm cell}\ge\Delta_{\rm cell}$}
        \State $\mathsf{ans}\gets$ {\rm mTrials.mFrame}.\Call{Update}{$M,G$}. \Comment{Algorithm~\ref{alg:maintain_frame}}
        \State \textbf{if} $\mathsf{ans}=\textsc{Fail}$ \textbf{then} $\mathsf{start}\gets\mathsf{true}$ and \textbf{continue}.
        \State $(\Gamma,q^{\rm up})\gets\mathsf{ans}$, $j\gets j+1$, $T_{\rm cell}\gets0$.
      \EndIf
      \State $\mathsf{ans}\gets$ \textsc{TryStep}(). \Comment{Algorithm~\ref{alg:path_stepper_private}}
      \State \textbf{if} $\mathsf{ans}=\textsc{Fail}$ \textbf{then} discard the trial, set $\mathsf{start}\gets\mathsf{true}$ and \textbf{continue}.
      \State Commit the proposal in $\mathsf{ans}$ with $t,b_j,Z_{\rm i}/D,V$. Retain the old $w,k,G$.
      \State $\mathcal Y$.{\rm mScores}.\Call{Update}{$w,k,G,G^+,t,Z_{\rm i}/D,V$} with fresh samples. \Comment{Algorithm~\ref{alg:maintain_scores}}
      \State Install $\mathsf{anc}^+$ in {\rm mGram}. Update $\mathcal Y$ and its clocks. \Comment{Definition~\ref{def:path_clock}}
      \State Log $t$ and phase changes in $\mathcal H$. $T_{\rm per}\gets T_{\rm per}+t$, $T_{\rm cell}\gets T_{\rm cell}+t b_j$.
    \EndWhile
    \State Record the period end and update the phase and $\mathcal H$. \Comment{Definition~\ref{def:path_clock}}
    \If{the increasing phase reaches its target}
      \State \textbf{if} $\mathsf{mode}=\textsc{Nonfinal}$ \textbf{then} \Return \textsc{Fail}.
      \State \Return $(x_v-\diag(w/k)r^e,r,\pi)$. \Comment{Lemma~\ref{lem:path_endpoint}}
    \EndIf
    \While{{\rm mPrices}.\Call{Compress}{$M,G,\Gamma,k$} returns \textsc{Fail}}\Comment{Algorithm~\ref{alg:prices_query}}
      \State Discard tentative changes to {\rm mPrices}.
      \State \textbf{repeat} \textsc{StartSegment}() \textbf{until} it returns \textsc{Pass}. \Comment{Algorithm~\ref{alg:path_stepper_private}}
    \EndWhile
  \EndFor
  \State \textbf{if} $\mathsf{mode}=\textsc{Final}$ \textbf{then} \Return $\bot$.
  \State \textbf{if} $\mathcal Y$.\Call{ResetAndCheck}{$\mathcal X,\mathcal H$} returns \textsc{Fail} \textbf{then} \Return \textsc{Fail}. \Comment{Algorithm~\ref{alg:path_state}}
  \State $\mathcal X\gets\mathcal Y$. \Return \textsc{Pass}.
\EndProcedure
\State \textbf{end data structure}
\end{algorithmic}
\end{algorithm}

\subsection{Initialization and remaining time}
\label{subsec:path_stepper_initialize}

\begin{lemma}[Initial state]
\label{lem:stepper_initialize}
For $x_0\in\Omega^\circ$, \textnormal{\textsc{Initialize}} returns the decision of Theorem~\ref{thm:path_state}(a) on $\mathcal X$. It passes with $G=M$ and the stated bounds with probability $\ge1-m_*^{-50}$.
\end{lemma}
\begin{proof}
Call $\mathcal X$.\textsc{Initialize}$(x_0)$ once and return its decision.
On a pass the weights and log scores in $\mathcal X$ come from the same call
to \textsc{MaintainScores}. The claim follows from Theorem~\ref{thm:path_state}(a).
\end{proof}

\begin{lemma}[Initialization cost]
\label{lem:stepper_initialize_time}
For $x_0\in\Omega^\circ$, \textnormal{\textsc{Initialize}}$(x_0)$ takes $O(R)$ time.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:path_state_initialize_time} to the sole call on $\mathcal X$.
\end{proof}

\begin{lemma}[Remaining time]
\label{lem:stepper_remaining}
At a group boundary \textnormal{\textsc{RemainingTime}} preserves $\mathcal X$. Its estimate $\sqrt n d_{\log}/g_*+\tau$ differs by at most $3(D+h)+h$ from any remaining duration under Definition~\ref{def:path_clock}.
\end{lemma}
\begin{proof}
Let $r_f:=8n/\epsilon$ and let $u$ denote elapsed interpolation time in $\mathcal X$. The phase and $r$ in Definition~\ref{def:path_phases} give the estimates
\[
 (d_{\log},\tau):=
 \begin{cases}
 (\log(r/r_0)+\log(r_f/r_0),1) & \text{during the decrease},\\
 (\log(r_f/r),1-u) & \text{during interpolation},\\
 (\log(r_f/r),0) & \text{during the increase}.
 \end{cases}
\]
The speed in log scale is $g_*/\sqrt n$. Each threshold is tested at
period ends, so the excess time at either threshold is at most $D+h$.
An excess of $v$ at the end of the decrease adds $v$ to the decrease
and another $v$ to the increase from the actual switching value.
After the switch the formula already uses this value or the current $r$.
The last interpolation step adds at most $h$ at fixed $r$.
This gives the claimed error without changing any clock.
\end{proof}

\begin{lemma}[Running time of \textsc{RemainingTime} in Algorithm~\ref{alg:path_stepper_public}]
\label{lem:stepper_remaining_time}
The procedure takes $O(1)$ time.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:stepper_remaining} uses only a constant number of scalar operations.
\end{proof}

\subsection{Beginning an attempt}
\label{subsec:path_stepper_begin_attempt}

\begin{lemma}[Attempt initialization]
\label{lem:begin_attempt}
\textnormal{\textsc{BeginAttempt}} copies certified $\mathcal X$ and its log scores to $\mathcal Y$, preserving $\mathcal X$. It sets anchor $M$, empty price lists and record, $\mathsf{start}=\mathsf{true}$ and $j=T_{\rm cell}=0$.
\end{lemma}
\begin{proof}
Copy the numerical fields of $\mathcal X$ and the log estimates in
$\mathcal X$.{\rm mScores} into separate storage for $\mathcal Y$.
Only the fixed instance is shared. In particular the scores are copied
without drawing new samples. Read $w,z,M$ from $\mathcal Y$ and compute
$k,\zeta,\beta$ by Definition~\ref{def:virtual_point}.

By Theorem~\ref{thm:path_state} we have $G=M$ at the certified start.
By Lemma~\ref{lem:gram_initialize}, {\rm mGram} represents this $M$
with one anchor and no corrections. By Lemma~\ref{lem:prices_initialize},
{\rm mPrices} starts with zero factors, three empty lists and $b_j=1$.
The new record is empty. The last assignments require a new segment
before the first trial, so no frame from a preceding call is used.
\end{proof}

\begin{lemma}[Running time of \textsc{BeginAttempt} in Algorithm~\ref{alg:path_stepper_private}]
\label{lem:begin_attempt_time}
The procedure takes $O(R)$ time on every outcome.
\end{lemma}
\begin{proof}
After initialization or a passed reset in Algorithm~\ref{alg:path_state},
the diagonal $w/k^2$ represents both $M$ and $G$ irrespective of score accuracy.
Copying the vectors and clocks and computing the scales take $O(1)$ time
by Definition~\ref{def:permitted_systems}. Start an empty $\mathcal H$
in constant time without scanning the old record.
By Lemmas~\ref{lem:gram_initialize_time} and~\ref{lem:prices_initialize_time},
initializing {\rm mGram} and {\rm mPrices} takes $O(1)$ and $O(R)$ time, respectively.
\end{proof}

\subsection{Starting a segment}
\label{subsec:path_stepper_start_segment}

\begin{lemma}[Segment start]
\label{lem:start_segment}
\textnormal{\textsc{StartSegment}} returns \textnormal{\textsc{Fail}} or opens cell zero at $M_0=M$ and returns \textnormal{\textsc{Pass}}. It preserves $\mathcal Y,\mathcal H,T_{\rm per}$, the Gram history and the committed price lists.
\end{lemma}
\begin{proof}
During a segment all path variables refer to the working state
$\mathcal Y$. Read $M,G,w,k,r^e$ at this state.
By Lemma~\ref{lem:trials_initialize}, initializing {\rm mTrials} at $M$
also initializes {\rm mTrials.mFrame} at $M$.
Initialize a new block of {\rm mProj} at $w,k,r^e$ as in
Lemmas~\ref{lem:projection_initialize} and~\ref{lem:trusted_projection}.
If the initialization or the first frame update fails, return \textsc{Fail}.
Otherwise Theorem~\ref{thm:maintain_frame}(b) gives $(\Gamma,q^{\rm up})$
for cell zero. Rebuild the products on the retained lists with the new arrays
as in Lemma~\ref{lem:prices_update_time}. Store the returned pair and set
$j=T_{\rm cell}=0$. This leaves the path, its scores and the committed lists unchanged.

Use independent root columns for the frame checks, corrections, comparisons,
estimates of Lemma~\ref{lem:prescribed_trial_estimates} and commitment tests. Transform the
columns from this root within the segment. Use independent arrays for
successive computations in one nonlinear calculation, for each refinement
and for the final calculation. Lemma~\ref{lem:search_rounding_stability} permits reusing
these sets across searches in this segment.
\end{proof}

\begin{lemma}[Running time of \textsc{StartSegment} in Algorithm~\ref{alg:path_stepper_private}]
\label{lem:start_segment_time}
Each call to \textnormal{\textsc{StartSegment}()} takes $O(R)$ time,
including a failed call.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:trials_initialize_time} and~\ref{lem:projection_initialize_time},
the two initializations take $O(R)$ and $O(\log(eD))$ time, respectively.
The first frame update is included in the $O(R)$ bound of
Theorem~\ref{thm:maintain_frame}(b). Rebuilding the products takes $O(R)$ time
by Lemma~\ref{lem:prices_update_time}. Lemmas~\ref{lem:prescribed_trial_estimates}
and~\ref{lem:search_time} give $O(R)$ time for the remaining root columns.
Stop a failed call within these allowances.
\end{proof}

\subsection{Computing a trial step}
\label{subsec:path_stepper_try_step}

\begin{lemma}[Tentative step]
\label{lem:try_step}
\textnormal{\textsc{TryStep}} keeps the committed state, scores and clocks and draws no scores. It fails or returns a proposal passing trial and commitment tests with $\mathsf{anc}^+,t,b_j,Z_{\rm i}/D,V$.
\end{lemma}
\begin{proof}
Use the current $\Gamma$ and the fields of $\mathcal Y$.
At each completed input, Lemmas~\ref{lem:prices_update}
and~\ref{lem:prices_query} give the corrections $Z_{\rm p},Z_{\rm i}$
and the values $b_j,Z_c,(L_i,\nu_i^c)_{i\in[m]}$ at the same input.
Use $Z_{\rm p,o}$ for the tentative Gram update and retain
$Z_{\rm i}/D$ for the score update after commitment.
The call to $\mathcal Y$.{\rm mScores}.\textsc{Query}$(k)$ reads
the stored estimates by Lemma~\ref{lem:scores_query}.
Use these estimates to form $\mathcal I$ and use the trial queries and
comparisons of Theorem~\ref{thm:maintain_trials} in Lemma~\ref{lem:search}.

Within a search, exceeding a local branch allowance discards
that branch. A missing estimate at a trial is handled by the
prefix rule of Lemma~\ref{lem:search_rounding_stability}. Reject the step only
on failure of a required calculation or a check on the
selected proposal, or on exceeding a total allowance.

We detail the direct checks. Use the coefficient and norm tests
in Lemma~\ref{lem:trusted_projection}, the two directional tests
of Definition~\ref{def:direction_tests}, and all the checks of
Lemma~\ref{lem:search_commit} on the actual proposed impulse. Enforce
the coordinate clipping test before the affine adjustment in
Lemma~\ref{lem:row_residual}. Require the new interior virtual
point and its residual certificate in Lemma~\ref{lem:virtual_point_cost},
and check the affine identity and coordinate bound of the
new row residual. Compute the actual quantities on the selected
trial even when approximations to them have previously been
obtained. In particular the scalar responses use
Lemma~\ref{lem:scalar_response} at the rounded point.

No square root of a large matrix is needed. In original
coordinates use
\[
 z_b:=M^{-1/2}J_L b_X=(u^2/D)M^{-1}A^\top(X\zeta/k),\qquad
 b_L^2=(X\zeta/k)^\top A z_b,
\]
where the first equation follows by substituting
$b_X=M^{-1/2}A^\top(X\zeta/k)$ and $J_L=(u^2/D)I$.
The second follows from $b_L^2=b_X^\top J_L b_X$ in
Definition~\ref{def:trial_cap_quantities}.
The two vectors for the slack shift and the extra rank-one
term in $G$ are $M^{-1/2}Y_d-\gamma(z_b+U_H\widehat B_H)$
and $G z_b$. The explicit inverse decrement uses $z_b$ itself.
On each insertion of a correction to $Z_{\mathrm i,o}$ retain
the corresponding diagonal of $A Z_{\mathrm i,o}A^\top$ by
a constant number of sparse products per inserted column.
This supplies $L_i$ after dividing by $D k_i^2$. The analogous
diagonal for $Z_c$ is given by Lemma~\ref{lem:price_clock}.

Keep the changes to {\rm mGram} and {\rm mPrices} in temporary storage.
The update of Theorem~\ref{thm:maintain_gram} supplies $G^+$ and the
anchors. On failure discard the tentative changes. On success return
them with the proposed path variables and the inputs for the score update.
Neither branch calls $\mathcal Y$.{\rm mScores}.\textsc{Update}.
\end{proof}

\begin{lemma}[Cost of \textnormal{\textsc{TryStep}}]
\label{lem:try_step_time}
On the stopped prefixes of Theorem~\ref{thm:period_progress}, all calls to \textnormal{\textsc{TryStep}} cost $O(R)$ per segment, including the last unfinished trial.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:frame_periods} the segment meets $O(1)$ periods.
Theorem~\ref{thm:period_progress} gives $O(D/h)=O(R)$ steps and $O(R)$ insertions
per period. A rejection ends the segment, so there is at most one
further trial. Lemmas~\ref{lem:prices_update_time} and~\ref{lem:prices_query_time}
give $O(R)$ time for the price updates and queries, including an unfinished query.

The projection refreshes take $O(R)$ time by
Lemmas~\ref{lem:projection_update_time} and~\ref{lem:trusted_projection}.
The projection queries and applications,
score queries and commitment tests take $O(1)$ time per step by
Lemmas~\ref{lem:projection_query_time}, \ref{lem:projection_apply_time},
\ref{lem:scores_query_time} and~\ref{lem:trials_test_time}.
An ordinary Gram update takes $O(1)$ time and a history reset takes
$O(R)$ time by Lemma~\ref{lem:gram_update_time}. Each period
has length at most $D+h$ by Definition~\ref{def:path_clock}, so the physical
time of the segment is $O(D)$. Thus there
are $O(1)$ committed resets by Lemma~\ref{lem:gram_resets} and at
most one further reset on the discarded trial.
The search and the angular estimates take $O(1)$ time per step after
the root computations by Lemmas~\ref{lem:search_time} and~\ref{lem:prescribed_trial_estimates}.
The direct checks use Lemmas~\ref{lem:virtual_point_cost} and~\ref{lem:row_transport_cost}.
For a tentative write save the old entry in the same parallel round.
On failure restore these entries in reverse round order. This costs
at most a constant times the work and depth of the trial.
\end{proof}

\subsection{Advancing a group of periods}
\label{subsec:path_stepper_one_step}

\begin{lemma}[Score draw]
\label{lem:step_sample}
Before truncation, Algorithm~\ref{alg:path_stepper_public} draws scores after commitment. Given the state and committed step, the sample follows Algorithm~\ref{alg:maintain_scores}.
\end{lemma}
\begin{proof}
Algorithm~\ref{alg:path_stepper_public} commits the proposal returned by \textnormal{\textsc{TryStep}} before it calls \textnormal{\textsc{Update}} with fresh randomness. Lemma~\ref{lem:try_step} shows that the trial used none of this randomness. No check of the draw can reject that step.
\end{proof}

\begin{lemma}[Step decision]
\label{lem:step_commit}
From a certified start \textnormal{\textsc{OneStep}} returns \textnormal{\textsc{Pass}} or \textnormal{\textsc{Fail}} in nonfinal mode and $(x,r,\pi)$ or $\bot$ in final mode as in Theorem~\ref{thm:path_stepper}(c). Only a nonfinal pass changes $\mathcal X$.
\end{lemma}
\begin{proof}
Call \textsc{BeginAttempt}() once per call to \textsc{OneStep}.
By Lemma~\ref{lem:begin_attempt}, $\mathcal Y$ starts with the scores
of $\mathcal X$ and $\mathcal H$ is empty. All path updates within
the group act on $\mathcal Y$ while $\mathcal X$ retains the starting state.
Set $T_{\rm per}=0$ at the beginning of each period.

Define $\Delta_{\rm cell}:=\Delta$ as in Definition~\ref{def:frame_segment}.
At the first step, after a rejection or after $J$ cells, call
\textsc{StartSegment}(). By Lemma~\ref{lem:start_segment} the first
successful call opens cell zero at the last committed state.
At the next step after $T_{\rm cell}$ reaches $\Delta_{\rm cell}$, open the
next cell of the same segment if one remains and no restart is pending.
Thus Theorem~\ref{thm:maintain_frame}(b) applies once per cell.
By Lemma~\ref{lem:try_step}, a failed \textsc{TryStep}() leaves no
change to the committed path or its scores. After any such failure or
a failed frame update, discard the segment arrays and restart without
advancing $T_{\rm per}$ or appending to $\mathcal H$. Retain the
committed price lists, the last anchor and the Gram history of Lemma~\ref{lem:gram_resets}.

First analyze the calculation before the final cost cutoff,
stopping on the first failed true hypothesis. In each segment
use the high probability implications for the actual computation,
including any inaccurate proposals. The separate tests for the
public frame and commitment release only their pass bits,
with fixed operation allowances. Prescribe passage for one
such set of tests at a time, fixing the other tapes. Until its
first rejection the inputs coincide. Thus the implications
of Lemmas~\ref{lem:public_frame} and~\ref{lem:search_commit} hold by a
union bound, including on trials at which the preliminary
estimates are wrong.

For the corrections apply Lemma~\ref{lem:realize_poles}
to the actual queries, fixing the independent tapes between
its allowed observations. All changes and guesses may depend
on the preceding answers. The fresh samples for the Gram
restrictions in Lemma~\ref{lem:price_clock} and the ranges
in Lemma~\ref{lem:gram_resets} have the required estimates
conditionally at their respective inputs. Use a failure bound
$m^{-80}$ in these applications. Until the first such error, the checks
of Lemma~\ref{lem:try_step} and the commitment implications enforce
the deterministic requirements of Theorem~\ref{thm:period_progress} at each
committed step, even for inaccurate search results.

Lemma~\ref{lem:step_sample} puts the score draw after commitment. Call $\mathcal Y$.{\rm mScores}.\textsc{Update}
with the pre-step $w,k,G$, the new $G^+$ and $t,Z_{\rm i}/D,V$.
Use fresh randomness independent of all preceding data and retain the
updated log estimates in $\mathcal Y$. Record only committed durations,
period ends and phase changes as in Definition~\ref{def:path_state_clock}.
No test of the fresh sample may reject the step. Lemma~\ref{lem:conditional_score_bound} gives the
conditional estimates used in Lemma~\ref{lem:mass}. Only now increase
$T_{\rm per}$ by $t$ and $T_{\rm cell}$ by $t b_j$. Hold $r$ fixed on
the step completing interpolation and start increasing it on the next step
as in Definition~\ref{def:path_clock}.

At a period end test for termination. On termination return
$(x_v-\diag(w/k)r^e,r,\pi)$ in \textsc{Final} mode by Lemma~\ref{lem:path_endpoint},
and \textsc{Fail} in \textsc{Nonfinal} mode. Otherwise call
{\rm mPrices}.\textsc{Compress}$(M,G,\Gamma,k)$ as in Lemma~\ref{lem:prices_compress}.
On failure discard its tentative changes, start a new segment at the same
endpoint and retry compression with its frame. This repeats no committed
step or period. After $N_{\rm per}$ periods without termination,
return $\bot$ in \textsc{Final} mode.

In \textsc{Nonfinal} mode call
$\mathcal Y$.\textsc{ResetAndCheck}$(\mathcal X,\mathcal H)$ at this boundary.
By Theorem~\ref{thm:path_state}(b) the tests use the original clocks of
$\mathcal X$ and write only to $\mathcal Y$. In particular the clock test
of Definition~\ref{def:path_state_clock} requires exactly $\lceil m^{10}/D\rceil$
completed periods. On failure return \textsc{Fail}.
On a pass install the checked state, including its exact log scores,
as $\mathcal X$ and return \textsc{Pass}. This is the only assignment
to $\mathcal X$ in \textsc{OneStep}. Thus the next attempt copies the
last accepted state even after a failed check. The next segment within
an attempt instead starts at the last committed step in $\mathcal Y$.
Couple the capped and uncapped computations by using the same draws until
the first cap is reached.
\end{proof}

\begin{lemma}[Group caps]
\label{lem:one_step}
From a certified start under Theorem~\ref{thm:path_stepper}, implementation failure or cap exhaustion before the first violation of Lemma~\ref{lem:mass} has probability $\le1/100$.
\end{lemma}
\begin{proof}
Use the stopped coupling of Lemma~\ref{lem:step_commit}.
Given a valid starting state the conditional probability of a
premature restart before the stopping event is at most $R^{-A'}$
for any fixed $A'>0$. Indeed use Lemma~\ref{lem:public_frame} for
the range preparations, Lemma~\ref{lem:trusted_projection}
at the fresh blocks and Lemma~\ref{lem:sampled_correction} at each
trial. For the corrections, including the endpoint update in
Lemma~\ref{lem:prices_compress}, use Lemma~\ref{lem:realize_poles}.
For the searches use the comparison with the ideal
execution of Lemma~\ref{lem:search_rounding_stability}, including its prescribed
rounding and fixed refinement limit. Use a union bound within
the segment, increasing the exponents before taking this bound.
On agreement and success of these preparations the checks
pass by the slack in the corresponding lemmas and
Lemma~\ref{lem:row_residual}. This is where the agreement
of the two searches is required. A discrepancy can be
charged for this entire segment even if some steps commit.

Take a deterministic limit of $C'(1+T/D)$ attempted segments.
By Lemma~\ref{lem:frame_periods}, for sufficiently large $C'$ a
fixed fraction would have to restart prematurely to exhaust
this limit. Up to the stopping event the expected number of
such restarts is at most $R^{-A'}$ times the limit by
successive conditioning at fresh starts. Apply Markov's
inequality. Before the nonfinal check, the ordinary running time is
$O(R+T\sqrt R)$ by Lemma~\ref{lem:one_step_time}. The score update
time has conditional expectation $O(1)$ per committed step by
Lemma~\ref{lem:scores_update_time}.
Sum up to the stopped step bound and apply Markov with a
sufficiently large constant multiplier to the solve, work
and depth costs together.

The nonfinal check has its own deterministic allowance by
Lemma~\ref{lem:path_state_reset_time}. It draws no samples and
returns the exact decision by Lemma~\ref{lem:path_state_reset}.
A correct rejection is distinct from an implementation failure.
All probability estimates precede truncation by the cost
bound. In particular they do not condition a fresh draw
on fitting that bound. For $T\le5m^{10}$ the step and segment
limits are below $m^{15}$ for large $m$. Thus the union of
the errors with probability $m^{-80}$ per call, and the two
Markov bounds, have total probability at most $1/100$ with
suitable choices of constants.
\end{proof}

\begin{lemma}[Step cost]
\label{lem:one_step_time}
For $T$ of Theorem~\ref{thm:path_stepper}, \textnormal{\textsc{OneStep}} costs $O(R+T\sqrt R)$ including scores on every outcome. Only the nonfinal check adds $O(n+s)$ time and $\le n$ solves for $s$ steps.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:begin_attempt_time}, the single call to
\textsc{BeginAttempt}() takes $O(R)$ time.
A segment restart does not repeat this call.
Appending to $\mathcal H$ takes $O(1)$ time per committed step.
Allow $O(R)$ steps and insertions per segment, counting an unfinished trial.
This suffices on the stopped prefixes by Theorem~\ref{thm:period_progress}
and Lemma~\ref{lem:frame_periods}. By Lemmas~\ref{lem:start_segment_time}
and~\ref{lem:try_step_time}, starting the segment and computing its trials
take $O(R)$ time together. All frame updates take $O(R)$ time by
Theorem~\ref{thm:maintain_frame}(b). Lemma~\ref{lem:prices_compress_time}
charges $O(R)$ time for the period compressions, including a last failed call.
Charge each retry to its new segment. Impose these allowances on every outcome.

Let $N$ be the number of attempted segments and let $c_j$ count the
steps committed in segment $j$, including those before a premature restart.
The cap in the proof of Lemma~\ref{lem:one_step} gives $N\le C'(1+T/D)$.
Each committed step belongs to exactly one segment, so
$s=\sum_{j=1}^N c_j$.
We have
\[
 s=O(R(1+T/D))=O(R+T\sqrt R),
\]
where the first step follows by summing $c_j=O(R)$ over the $N$ attempts,
and the second step follows from $D=\sqrt R$.
The same bound covers initialization and the ordinary segment costs.
Include the score updates in the cap on the solves, work and parallel depth
of the path computation. Before exceeding this cap or on an undefined
operation outside a tentative calculation, return \textsc{Fail} in
\textsc{Nonfinal} mode and $\bot$ in \textsc{Final} mode.

Reserve a separate allowance for at most one call to
\textsc{ResetAndCheck}. Theorem~\ref{thm:path_state}(b) gives
$O(n+s)$ time and at most $n$ solves even on rejection.
On a pass exchange the two state records in constant time.
Thus the nonfinal call takes $O(R+T\sqrt R+n)$ time.
The final call returns before the check and takes $O(R+T\sqrt R)$ time.
\end{proof}

\subsection{Choosing the duration and the rate}
\label{subsec:choosing_duration_and_rate}

\begin{definition}[Exact impulse and enlarged caps]
\label{def:exact_impulse}
Throughout the search keep the state, direction, matrices and
the endpoint $\widehat h_{\rm time}$ of Definitions~\ref{def:trial_inputs}--\ref{def:trial_direction}
fixed. In particular use one $U_H$ satisfying the bounds of
Lemma~\ref{lem:sampled_correction}. For $0<t\le\widehat h_{\rm time}$
and $0<v\le\chi$ the exact impulse refers to the equations of
Definition~\ref{def:trial_response} with
$\widehat B_{\rm aug}=B_{\rm aug}=\sum_i X_i y_i$.
All sums are over active rows. Use the ratios $\mathcal C$
and $d$ of Eq.~\eqref{eq:normalized_search_caps}.
The enlarged caps are $\mathcal C\le3$.
\end{definition}

\begin{lemma}[Exact impulse]
\label{lem:impulse_root}
For fixed $0<t\le\widehat h_{\rm time}$, the exact impulse $X$ of Definition~\ref{def:exact_impulse} exists uniquely and is smooth in $\log v$ for $0<v\le\chi$.
\end{lemma}
\begin{proof}
Maximize the following function over $x_i\ge0$, using its
continuous extension at zero.
\[
 \sum_i x_i(1+\log(vtp_i/x_i)+RtF_i)
 -R\sum_i\int_0^{x_i}r_i(z)\d z
 -\frac{\gamma Rt}2\|\sum_i x_i y_i\|^2 .
\]
The function is strictly concave, tends to $-\infty$ at infinity
and has positive infinite right derivative in each zero coordinate.
Its unique maximizer is interior with the asserted equations.
The Hessian is negative definite, giving smooth dependence on
$\log v$. The empty active set gives the zero impulse.
\end{proof}

\begin{lemma}[Rate derivative]
\label{lem:impulse_slope}
For $\partial:=\partial_{\log v}$ in Lemma~\ref{lem:impulse_root}, $\frac1{Rt}\sum_i(\partial X_i-X_i)^2/X_i\le\partial M_2=(\partial g_0-g_0)/H\le C M_2$.
\end{lemma}
\begin{proof}
Use the maximum in Lemma~\ref{lem:impulse_root}. Set $B':=B_{\rm aug}$. Substitution gives the maximum value $\sum_i X_i+Rt M_2$. Its derivative is $\sum_i X_i$
by stationarity. Thus $Rt\,\partial M_2=\sum_i(X_i-\partial X_i)$,
giving the identity with $g_0$.

Define
\[
 z_i':=(1+R X_i r_i'(X_i))^{-1},\qquad
 B_z:=\sum_i z_i' X_i y_i,\qquad
 K_z:=I+\gamma Rt\sum_i z_i' X_i y_i y_i^\top .
\]
For each active row, Definition~\ref{def:trial_response} gives
$\log X_i+Rr_i(X_i)=\log(vtp_i)+RtF_i-\gamma Rt y_i^\top B'$.
The derivative of the left side with respect to $X_i$ is
$1/X_i+Rr_i'(X_i)=1/(z_i'X_i)$.
Since $r_i$ is increasing, $z_i'>0$ and hence $K_z\succeq I$.

At fixed $t$, $\partial B'=\sum_i y_i\partial X_i$ because the vectors
$y_i$ do not depend on $v$.
We have
\[
 \begin{aligned}
 \partial X_i&=z_i' X_i(1-\gamma Rt y_i^\top\partial B'),\qquad
 \partial B'=K_z^{-1}B_z,\\
 \partial M_2&=\frac{\sum_i(1-z_i')X_i}{Rt}
                      +\gamma B_z^\top K_z^{-1}B_z,
 \end{aligned}
\]
where the first equation follows by differentiating the log response
with respect to $\log v$ and multiplying by $z_i' X_i$.
The second follows by summing $y_i\partial X_i$ and solving
$K_z\partial B'=B_z$. The third follows by substituting these
derivatives into $Rt\,\partial M_2=\sum_i(X_i-\partial X_i)$.

For $\Delta X_i:=\partial X_i-X_i$ we have
\[
 \begin{aligned}
 \sum_i(\Delta X_i)^2/X_i
 &\le\sum_i(1-z_i')X_i+\gamma Rt(\partial B')^\top
                                    (K_z-I)\partial B'\\
 &\le Rt\,\partial M_2,
 \end{aligned}
\]
where the first step bounds the square of a convex combination
of $1$ and $\gamma Rt y_i^\top\partial B'$ and the second uses
$K_z-I\preceq K_z$ and the two identities above. Also
\[
 \begin{aligned}
 \sum_i X_i(1-z_i')^2/z_i'
 &\le \sum_i X_i(1-z_i')/z_i'
 \le 2R M_1,\\
 (B'-B_z)^\top K_z^{-1}(B'-B_z)
 &\le 2 M_1/(\gamma t),
 \end{aligned}
\]
where the first line uses $0<z_i'\le1$ and
$X_i r_i'(X_i)\le2m_i(X_i)$ from Lemma~\ref{lem:response_construction}.
For the second line apply Cauchy--Schwarz to the sum defining
$B'-B_z$ against any vector in the $K_z$ unit ball, and use
the first line. With $K_z\succeq I$ and
$M_2\ge .45M_1/t+\gamma\|B'\|^2/2$ these bounds prove
$\partial M_2\le C M_2$.
\end{proof}

\begin{lemma}[Cap ratios]
\label{lem:cap_ratios}
By Eq.~\eqref{eq:normalized_search_caps}, the ratios $B_1/(C_b h)$ and $J_2(X)/\eta_0$ of Definition~\ref{def:trial_impulse} are $(C_1'+C_2'+C_3')/3$ and $C_4'$. Their maximum lies in $[\mathcal C/3,\mathcal C]$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:trial_impulse} and the coordinate identities in Lemma~\ref{lem:matrix_rows},
$J_0(X)$ and $J_2(X)$ in Eq.~\eqref{eq:normalized_search_caps}
are the squared norm and the left side of the second cap.
The two original cap ratios are $(C_1'+C_2'+C_3')/3$ and $C_4'$.
Since $M_2\ge0$ by Lemma~\ref{lem:response_construction}, all three summands
in the average are nonnegative. Thus the larger ratio lies in
$[\mathcal C/3,\mathcal C]$.

\end{proof}

\begin{lemma}[Column bounds]
\label{lem:impulse_columns}
For $\mathcal C\le3$ of Definition~\ref{def:exact_impulse} and $\partial$ of Lemma~\ref{lem:impulse_slope}, $b':=J_L^{1/2}b_X$ satisfies $\|\partial C_X-C_X\|_\F^2/D+\|\partial b'-b'\|^2\le Ca^3\partial M_2\le C'a^3h$.
\end{lemma}
\begin{proof}
Take the enlarged caps of Lemma~\ref{lem:cap_ratios} and the derivative in Lemma~\ref{lem:impulse_slope}. Set $b':=J_L^{1/2}b_X$.
We have
\[
 \begin{aligned}
 \|\partial C_X-C_X\|_\F^2&\le C a Rt\,\partial M_2,\\
 \|\partial b'-b'\|^2&\le C\|J_L\|_{\op} a Rt\,\partial M_2 .
 \end{aligned}
\]
For the first multiply the matrix with columns $\sqrt{X_i}v_i$
by the matrix with rows $\Delta X_i v_i^\top/\sqrt{X_i}$.
The first matrix has squared operator norm $\|C_X\|_{\op}\le C a$
by Lemma~\ref{lem:trial_bounds}, and for the second use the row norm
bound and Lemma~\ref{lem:impulse_slope}. For the second line
use the analogous columns $\sqrt{X_i}u_i'$ with
$\|C_u\|_{\op}\le C a$, and $|\zeta_i|\le1$.
We have
\[
 \|\partial C_X-C_X\|_\F^2/D+\|\partial b'-b'\|^2
       \le C a^3\partial M_2\le C' a^3 h,
\]
where the first step follows by adding the two column bounds with
weights $1/D$ and $1$, using $Rta(1/D+\|J_L\|_{\op})\le Ca^3$.
The second step follows from $\partial M_2\le Ch$ by
Lemma~\ref{lem:impulse_slope} and the enlarged cap on $M_2$.
\end{proof}

\begin{lemma}[Cap derivatives]
\label{lem:impulse_comparison}
For $\mathcal C\le3$ of Definition~\ref{def:exact_impulse}, $\partial$ of Lemma~\ref{lem:impulse_slope} and $i\in[4]$, $|\partial C_i'|,|\partial d-d|\le C$, $\partial C_j'\ge C_j'-.001$ for $2\le j\le4$, and $\partial d\ge d-.1$ for small $\eta_0$ then small $a$.
\end{lemma}
\begin{proof}
Fix the trial data of Definition~\ref{def:exact_impulse}. For $0<t\le\widehat h_{\rm time}$
and $0<v\le\chi$ consider the exact impulse equations with
$\widehat B_{\rm aug}=B_{\rm aug}=\sum_i X_i y_i$ on the active rows.
Let $\partial:=\partial_{\log v}$.
Use the column bounds of Lemma~\ref{lem:impulse_columns} and $b':=J_L^{1/2}b_X$.
We have $\partial\|b'\|^2-\|b'\|^2
=\|\partial b'\|^2-\|\partial b'-b'\|^2$ and the same identity
for $C_X$. Thus the lower derivative bounds for $C_2',C_3'$ follow
for small $a$, and the upper bounds follow by Cauchy--Schwarz.
For $C_1'$ use the estimates on $\partial M_2$.

Use the fixed coefficients $A_i',V_i'$ in
Lemma~\ref{lem:matrix_rows}. We have
\[
 \begin{aligned}
 |\partial J_2(X)-J_2(X)|^2
 &\le(\max_i V_i')J_2(X)Rt\,\partial M_2
 \le C\eta_0 a^4,\\
 \frac{H}{2D}|\partial J_1(X)-J_1(X)|
 &\le\frac{CH}D\sqrt{J_2(X)Rt\,\partial M_2}\\
 &\le H\partial M_2/4+C H\eta_0 h,
 \end{aligned}
\]
where the first step for $J_2$ follows from weighted Cauchy--Schwarz
and the bound on $\sum_i(\partial X_i-X_i)^2/X_i$ in
Lemma~\ref{lem:impulse_slope}. The second step follows from
$J_2(X)\le3\eta_0$, $\partial M_2=O(h)$ and $Rh^2=a^4$.
For $J_1$, the first step follows from the same weighted inequality with
$(A_i')^2\le C V_i'$ by Lemma~\ref{lem:matrix_rows}. The second step
follows from Young's inequality with $R=D^2$ and $t\le h$.

Taking $a$ small after $\eta_0$ gives the assertions for $C_4'$.
In $\partial g-g$ the two squared norms cost at most
$C a^3\partial M_2$ in the lower bound. The identity for $g_0$
therefore gives $\partial g-g\ge-k_0 h/10$ for small $\eta_0$
and $a$. All absolute bounds give $|\partial g-g|\le C h$.
The constants in the coefficient estimates here may be fixed
before $\eta_0,a$, using the operator bounds on $E_*,W$ and
the row bounds.
\end{proof}

\begin{lemma}[Smaller rates]
\label{lem:rate_comparison}
Fix $t,v$ as in Lemma~\ref{lem:impulse_comparison}. If $\mathcal C(t,v)\le2$ and $0<v'\le v$, then $\mathcal C(t,v')\le\mathcal C(t,v)+.001$ and $d(t,v')\le .1+(d(t,v)-.1)v'/v$.
\end{lemma}
\begin{proof}
Let $\mathcal C(t,v)$ and $d(t,v)$ be the ratios at the exact impulse of
Lemma~\ref{lem:impulse_comparison}.
By Lemma~\ref{lem:impulse_slope}, $C_1'$ is nondecreasing.
For $2\le i\le4$, integrate $\partial C_i'\ge C_i'-.001$
backwards in $\log v$ to get
\[
 C_i'(t,v')\le .001+(C_i'(t,v)-.001)v'/v
\]
on the interval of validity by Lemma~\ref{lem:impulse_comparison}. Starting at $\mathcal C(t,v)\le2$,
continuity excludes a first exit across $3$. Taking the maximum
gives the first assertion. Integrating $\partial d\ge d-.1$
on the same interval gives the second assertion.
\end{proof}

\begin{lemma}[Duration bounds]
\label{lem:duration_matrix}
For fixed $0<v\le\chi$, $0<t\le\widehat h_{\rm time}$ and $\mathcal C\le3$ of Definition~\ref{def:exact_impulse}, $\|\sum_i X_i y_i y_i^\top\|_{\op}+\sum_i X_i F_i^2+|\sum_i X_i F_i|\le\poly(R)$.
\end{lemma}
\begin{proof}
Let $X_i$ be the exact impulses of Lemma~\ref{lem:impulse_root}.
A dot denotes $\partial_{\log t}$ at points of differentiability.
The force is locally Lipschitz by Lemma~\ref{lem:clock} and the
formula for $\eta_t$. The same holds for the solution by the
nonsingular Hessian. Set
\[
 A_y:=\sum_i X_i y_i y_i^\top,\qquad
 d_i':=Rt(F_i+\dot F_i)-\ell_i .
\]
The row costs, including the last coordinate of $y_i$, satisfy
\[
 \max_i\|y_i\|\le\poly(R),\qquad
 |F_i|\le C(u+b_j),\qquad |\dot F_i|\le C/\sqrt n,\qquad
 Rt\max_i|F_i|\le C D .
\]
Indeed $\|M^{1/2}U_H\|_{\op}\le C u$ by
Lemma~\ref{lem:sampled_correction}, and
$\|L_0\|_{\op}+\max_i\nu_i^c/D\le C b_j$ by
Lemma~\ref{lem:pole_tracking}. The quantities $b_j,u$ are
polynomial by Lemmas~\ref{lem:spectral_bounds} and~\ref{lem:trusted_projection}.
Use also $\dot\eta_t=\theta/(\sqrt n+\theta t)-\eta_t$
and $t(u^2+b_j^2)\le C_{\rm time}h$.

On the enlarged caps,
\[
 \begin{gathered}
 \|A_y\|_{\op}+\sum_i X_i F_i^2+|\sum_i X_i F_i|\le\poly(R),\\
 \sum_i X_i(1-z_i')\le 2R M_1,\qquad
 \sum_i X_i(d_i')^2+|\sum_i X_i d_i'/(Rt)|\le\poly(R).
 \end{gathered}
\]
For the first coordinates in $A_y$ use $\|C_u\|_{\op}$
and $\|M^{1/2}U_H\|_{\op}$. In the last coordinate use
$\sum_i X_i(\nu_i^c)^2\le L_c\max_i\nu_i^c$, and apply the
matrix square inequality to the two blocks. The terms with
$Y_d$ in the force use $C_u$ in the square and $b_X$ in the
signed sum. The terms of size $O(1/\sqrt n)$ use
$\sum_i X_i\le C\sqrt n a$. The absolute sum with $\lambda_i$
is at most $C\tr[C_X|L_0|]\le C\|C_X\|_\F\|L_0\|_\F$
by the lower bound on $\widehat h_i$ and Cauchy--Schwarz.
Bound the squared terms by also using the maximum of
$|\lambda_i|$. The terms with $\nu_i^c$ use $L_c$ as above.
For the second line use $1-z_i'\le 2R m_i(X_i)$ and
$\ell_i/(Rt)=\gamma y_i^\top B'$ with the bounds on
$A_y$ and $B'$.
\end{proof}

\begin{lemma}[Continuity]
\label{lem:impulse_continuity}
For fixed $v\in(0,\chi]$ and $t\in(0,\widehat h_{\rm time}]$ of Definition~\ref{def:exact_impulse}, the cap ratios and $d$ are locally $\poly(R)$-Lipschitz in $\log t$ through first exit from the enlarged caps.
\end{lemma}
\begin{proof}
Let a dot denote differentiation with respect to $\log t$.
Let $A_y:=\sum_i X_i y_i y_i^\top$ and $d_i':=Rt(F_i+\dot F_i)-\ell_i$
as in Lemma~\ref{lem:duration_matrix}.
For $B'=\sum_i X_i y_i$, write $B_z:=\sum_i z_i' X_i y_i$ and
$K_z:=I+\gamma Rt\sum_i z_i' X_i y_i y_i^\top$
as in the proof of Lemma~\ref{lem:impulse_slope}.
We have
\[
 \dot X_i=z_i'X_i(1+d_i'-\gamma Rt y_i^\top\dot B'),\qquad
 K_z\dot B'=B_z+\sum_i z_i'X_i d_i' y_i,
\]
where the first equation follows by differentiating the logarithm of
the response in Definition~\ref{def:trial_response} at fixed $v$.
The second follows by summing $y_i\dot X_i$ and collecting the terms
in $\dot B'$ on the left.

The norm of $B_z$ is polynomial by subtracting
$\sum_i(1-z_i')X_i y_i$ from $B'$. The norm of the other sum
is bounded by $(\|A_y\|_{\op}\sum_i X_i(d_i')^2)^{1/2}$.
Thus $\|\dot B'\|$ is polynomial by $K_z\succeq I$. The relative
derivatives of $X_i$ and $\sum_i(\dot X_i-X_i)^2/X_i$ are
polynomially bounded, the latter by Lemma~\ref{lem:duration_matrix}
and the quadratic form of $A_y$ on $\dot B'$. For $M_2$ use
$\d J_i(x)/\d x=x r_i'(x)$ for the scalar primitive of
Lemma~\ref{lem:scalar_response}, the bound $M_1/t\le C h$,
and the estimate on $\dot B'$. The other positive matrix
terms follow by the relative derivative bound and order
comparison. For $b_X$ use the column estimate in
Lemma~\ref{lem:impulse_columns} applied to $\dot X-X$.
For $J_1(X)$ use the absolute sum in
Lemma~\ref{lem:matrix_rows}.

For the first term of $g$ we have the cancellation
\[
 \dot g_0=\frac H{Rt}
  (\sum_i (1-z_i')X_i-\sum_i z_i'X_i d_i'
                          +\gamma Rt B_z^\top\dot B').
\]
After division the first term is $O(M_1/t)$. The cost of
replacing $z_i'$ by one in the second term is bounded by
$2H M_1\max_i|d_i'|/t$. Use Lemma~\ref{lem:duration_matrix}
on the remaining signed sum. These polynomial bounds imply
the claimed Lipschitz estimates even at the changes of the
forcing formula, since the function is locally Lipschitz
and the derivative bounds hold almost everywhere.
\end{proof}

\begin{lemma}[Search endpoints]
\label{lem:impulse_endpoints}
Uniformly for $0<t\le\widehat h_{\rm time}$, $\mathcal C+|d|=o(1)$ at $v_{\min}:=m^{-C_v}$ for large $C_v$. At $t_{\min}:=m^{-20}$, $\mathcal C\ge .39$ implies $d>.81$ for large $C_b$.
\end{lemma}
\begin{proof}
Use $B'$ and the notation of Lemma~\ref{lem:impulse_continuity}.
We next check the endpoints without assuming any cap.
For all trials
\[
 \gamma Rt\|B'\|^2=\sum_i X_i\ell_i
          \le vt\sum_i p_i e^{RtF_i},
\]
where the equality follows from the definition of $\ell_i$
and the inequality keeps only positive terms and uses
$x e^{-x}\le1$ for $x\ge0$. At $v=m^{-C_v}$ use
$\sum_i p_i\le R m^{C_1}$ and $e^{RtF_i}\le e^{C D}=m^{o(1)}$.
Thus $B'$ is arbitrarily polynomially small in $m$ for a
sufficiently large fixed $C_v$. This gives $\max_i|\ell_i|=o(1)$,
and the sum of the $X_i/t$ is also arbitrarily small. The
bound
\[
 X_i m_i(X_i)\le C vt p_i e^{RtF_i-\ell_i}/R
\]
follows using $r_i(X_i)\ge .93 m_i(X_i)$ and the same scalar
inequality. These estimates give the first endpoint assertion,
including the ratios with $t$ in their denominator. By
Lemma~\ref{lem:mass} we can take $C_v$ so large that
$\log(\chi/v_{\min})$ is between two positive fixed multiples
of $R$.

At $t=m^{-20}$, $Rt\max_i|F_i|=o(1)$. The inequality for
$B'$ and $\chi\sum_i p_i\le q_0\sqrt n$ give
$\|B'\|\le C n^{1/4}$. Thus $\max_i|\ell_i|=o(1)$ and
$\sum_i X_i\le C t\sqrt n$. The norm of $B'$ is now at most
$t\sqrt n\poly(R)$, and all normalized caps except the
primitive part of $C_1'$ are negligible by the individual
coefficient bounds. In the gain use
$vt p_i/X_i\ge 1+R(r_i(X_i)-tF_i)+\ell_i$ and
$\sum_i X_i\ell_i\ge0$ to obtain
\[
 g\ge .93 H M_1/t-o(h),\qquad
 M_2\le 1.01 M_1/t+o(h).
\]
If $\mathcal C\ge .39$, then $M_2\ge .13 C_b h$. This excludes
$d\le .81$ for sufficiently large $C_b$. The lower duration
is below $\widehat h_{\rm time}$ by the polynomial bounds
on $u,b_j$.
\end{proof}

\begin{definition}[Impulse errors]
\label{def:impulse_error}
For the responses $x_i(b)$ at $\ell_i:=\gamma Rt y_i^\top b$, define
$\mathcal R(b):=b-\sum_i x_i(b)y_i$ and let $B'$ be the exact
$B_{\rm aug}$. For fixed $A_*>0$ and sufficiently large fixed $J$ suppose
$\|\mathcal R(b)\|\le R^{-J}$ or $\|b-B'\|\le R^{-J}$. Require the exact or returned weights to meet the enlarged caps. For the returned $B_{\rm aug}$ use both actual sums.
\end{definition}

\begin{lemma}[Impulse accuracy]
\label{lem:impulse_accuracy}
On enlarged caps, either hypothesis in Definition~\ref{def:impulse_error} bounds $\|\mathcal R(b)\|$, $\|b-B'\|$, relative errors in positive weights and absolute errors in $d,C_i'$ for $i\in[4]$ by $R^{-A_*}$.
\end{lemma}
\begin{proof}
The derivative of $\mathcal R$ is $K_z$ at the current argument
and dominates $I$. Integrating along the segment from $B'$ to
$b$ gives $\|b-B'\|\le\|\mathcal R(b)\|$. Along this segment
\[
 \d\log x_i(b)=-\gamma Rt z_i' y_i^\top\d b ,
\]
where $z_i'$ uses $x_i(b)$. The uniform bound on $y_i$ makes
all relative changes $O(R^{-J}\poly(R))$. Thus the positive
sums, including the scalar primitives, have comparable relative
changes. For the primitives use $x^2 r_i'(x)\le C J_i(x)$.
The same comparison holds in matrix order for $C_X,C_u,A_y$.
Their norms remain polynomial by the bounds at the endpoint
with enlarged caps, using $L_c$ there for the last coordinate
of $A_y$ as in Lemma~\ref{lem:duration_matrix}.

The derivatives in $b$ of $\sum_i x_i(b)y_i$ and of $b_X$
have operator norms bounded by $\gamma Rt\|A_y\|_{\op}$ and
$C Rt\sqrt{\|A_y\|_{\op}\|C_u\|_{\op}}$, respectively, by
the derivative formula and Cauchy--Schwarz. Thus the changes
in these vectors and both squared norms are $O(R^{-J}\poly(R))$.
This proves also the residual estimate. For the signed term
$J_1$ use its absolute row bound. For the large mass term use
\[
 \frac{\d\sum_i x_i(b)}{Rt}
     =-\gamma(\sum_i z_i' x_i(b)y_i)^\top\d b .
\]
The coefficient is polynomial since the sum without $z_i'$
was just bounded and $\sum_i(1-z_i')x_i(b)\le 2R M_1$ at the
current argument. This gives the required error even for
arbitrarily small $t$. The remaining normalizations cost only
fixed powers of $R$.
\end{proof}

\subsection{The two searches}
\label{subsec:the_two_searches}

\begin{definition}[Accuracy of a selected trial]
\label{def:search_accuracy}
At the exact solution require
\[
 \begin{gathered}
 \mathcal C\le .402,\qquad d\le1.002,\\
 t=\widehat h_{\rm time}\ \text{or}\ \mathcal C\ge .07,\qquad
 v=\chi\ \text{or}\ d\ge .79 .
 \end{gathered}
\]
\end{definition}

\begin{definition}[Search grids]
\label{def:search_grids}
Let $v_{\min}:=m^{-C_v}$ and $t_{\min}:=m^{-20}$ be the lower endpoints
of Lemma~\ref{lem:impulse_endpoints}. Prescribe the trials before the search. In $\log v$ use equal spacings in $[\Delta/2,\Delta]$ for small fixed $\Delta$ from $\log v_{\min}$ to $\log\chi$. Bisect the duration interval in $\log t$ to separation $R^{-C_t}$ for large fixed $C_t$. Use exact endpoints.
\end{definition}

\begin{definition}[Ideal comparisons]
\label{def:search_reports}
On the rate and duration grids of Definition~\ref{def:search_grids}, replace $J_j(X)$ in Eq.~\eqref{eq:normalized_search_caps} and $g$ by $P_j(X)$ at the exact impulse using the same arrays of Lemma~\ref{lem:matrix_pilot} per segment. Keep the other terms exact. Use independent uniforms as in Lemma~\ref{lem:binary_decisions}.
\end{definition}

\begin{definition}[Rate reports]
\label{def:search_rates}
For the rate comparisons of Definition~\ref{def:search_reports}, report non-low if $\mathcal C>.6$. Otherwise report low precisely when the four cap tests on $[.399,.401]$ and gain test on $[.999,1.001]$ all report low. At fixed $t$ take $\chi$ if low. Otherwise bisect from $v_{\min}$ to $\chi$ to adjacent low and non-low indices. Use each index once and take the low endpoint.
\end{definition}

\begin{definition}[Duration reports]
\label{def:search_durations}
At the rate of Definition~\ref{def:search_rates} compare caps on $[.079,.081]$ and gain on $[.799,.801]$. Report low time if $t<\widehat h_{\rm time}$ and all four caps report low. Otherwise accept for $v=\chi$ or an upper gain report, and report high time in the remaining case.
\end{definition}

\begin{lemma}[Search grids]
\label{lem:search_grid}
For a polynomial trial list as in Lemmas~\ref{lem:trial_bounds} and~\ref{lem:prescribed_trial_estimates}, the grid search of Definitions~\ref{def:search_grids}--\ref{def:search_durations} uses $O(\log R)$ durations and $O(\log^2 R)$ comparisons.
\end{lemma}
\begin{proof}
The $\log t$ and $\log v$ intervals of Definition~\ref{def:search_grids} have length $O(R)$, so polynomially many durations suffice, each with $O(R)$ rates. For the duration reports of Definition~\ref{def:search_durations}, retain only the conjunction of the five rate bits. For analysis include all five.
Test both time endpoints, stopping at an acceptance. If still
needed bisect between a low and a high time. Use at most
$O(\log R)$ visited durations and $O(\log^2 R)$ individual
comparisons per search. Failure to maintain the endpoints
or to find an acceptance within the prescribed grids rejects
the step and starts a new segment at the last committed state.
Each bisection uses logarithmically many comparisons in the grid size, giving the stated counts.
\end{proof}

\begin{lemma}[Report separation]
\label{lem:search_separation}
For the search of Lemma~\ref{lem:search_grid}, ideal errors at most $.0005$ and uniforms in $(\varepsilon,1-\varepsilon)$ ensure an accepted $(t,v)$ meeting Definition~\ref{def:search_accuracy}.
\end{lemma}
\begin{proof}
Use the grid and report rules of Lemma~\ref{lem:search_grid}.
For now suppose all relevant ideal estimates are within
$.0005$ of their true arguments, and each uniform is in
$(\varepsilon,1-\varepsilon)$. Thus a comparison outside
its transition interval reports the indicated side. The
smallest rate starts low and every low report has
$\mathcal C\le .402$, $d\le1.002$. At the chosen low endpoint
\[
 v=\chi\quad\text{or}\quad\mathcal C\ge .39
                           \quad\text{or}\quad d\ge .99 .
\]
Indeed, if both ratios were smaller and $v<\chi$, then at
the next rate the caps could not reach $.398$ by
Lemma~\ref{lem:impulse_comparison} with $\Delta$ small.
The gain could not traverse $[.99,.998]$ by the bound
$|\partial d-d|\le C$ on that interval. These estimates apply
up to a first exit. This contradicts the adjacent non-low
report. At an acceptance the two lower bounds required in
the statement follow from the last comparisons.

A high time report implies $\mathcal C\ge .39$ and $d\le .81$.
A low time report implies $\mathcal C\le .09$ and either
$v=\chi$ or $d\ge .99$. The lower duration cannot report
high time by Lemma~\ref{lem:impulse_continuity} and the upper
one cannot report low time. Opposite reports at distance
at most $R^{-C_t}$ in log time are impossible. Indeed at
the high time evaluate the rate from the low time. The
ratios at that rate change by at most $.01$ by the same
lemma for sufficiently large $C_t$. The rate giving the
high time report must then be larger by the backward cap
comparison in Lemma~\ref{lem:rate_comparison}. This
excludes the case where the low time used $\chi$. Otherwise
the smaller rate has gain at least $.98$ and the larger
one at most $.81$, contradicting the backward gain comparison.
Thus duration bisection must accept. No monotonicity in time
is required.
\end{proof}

\begin{lemma}[Sensitive comparisons]
\label{lem:search_sensitive}
In $O(R)$ searches of Lemma~\ref{lem:search_grid}, at most $C_N R\log R$ comparisons are sensitive for any bit sequence, with $C_N$ independent of $C_K$.
\end{lemma}
\begin{proof}
Consider $O(R)$ searches in one segment, with the rate and duration grids and
comparison rules of Definitions~\ref{def:search_grids}--\ref{def:search_durations}.
The fixed-input deviations of the ideal arguments satisfy
Lemma~\ref{lem:binary_decisions} by Lemma~\ref{lem:matrix_pilot}
since $Dh=a^2$ and the true impulse on the enlarged caps has
bounded Gram. In particular the coefficients of the two
matrix terms in $d$ are fixed constants. At one duration
only $O(1)$ rate indices can have $\mathcal C\le .6$ and
one specified $C_i'$ for $i=2,4$ within $.01$ of its
rate comparison interval. In fact, for the smallest and
largest such rates $v_1\le v_2$,
\[
 .389\le C_i'(t,v_1)\le .001+(.411-.001)v_1/v_2 .
\]
The first bound follows from the specified interval, and
the second uses the integrated derivative bound in the proof of
Lemma~\ref{lem:rate_comparison}, valid on this whole
interval by the backward cap comparison. This bounds
$\log(v_2/v_1)$ by a constant. The grid separation gives
the assertion. For $d$ the same argument uses
$.989\le .1+(1.011-.1)v_1/v_2$. The other two ratios
do not use $Z$. The final comparisons at the chosen rate
add at most a fixed number. Thus at most $C_N R\log R$
comparisons are sensitive in a segment of $O(R)$ searches,
with $C_N$ independent of the width multiplier $C_K$.
This count applies even to exceptional sequences of bits
up to the prescribed caps.
\end{proof}

\begin{lemma}[Ideal searches]
\label{lem:search_ideal}
On the valid prefix of Lemma~\ref{lem:search_sensitive}, ideal decisions give $(t,v)$ satisfying Definition~\ref{def:search_accuracy} except with probability $R^{-A_*}$ per segment for fixed $A_*>0$.
\end{lemma}
\begin{proof}
Use the count of Lemma~\ref{lem:search_sensitive} and the separation in Lemma~\ref{lem:search_separation}.
To apply the binary estimate, prescribe the external random
choices for the ordinary operations, including the public
frame, correction procedures, the shifts for rounding in
Lemma~\ref{lem:implicit_mesh} and later score updates. Use
positions indexed by calls to each procedure. In the ideal
execution use the implicitly defined exact trial for comparisons
and the rounded exact solution for the selected proposal.
Ignore the independent numerical approximations for this
execution. A check releasing only a pass bit may be prescribed
to pass through the first discrepancy as in
Lemma~\ref{lem:trials_test}. The preceding bits and external
choices now determine each new input, including the entire
state of the correction procedures. In particular no internal
values of $Z$ affect these procedures except through the
indicated bits. The four Gaussian matrices are independent
of these external choices at the segment root.

Use Lemma~\ref{lem:binary_decisions} on this execution.
We obtain error at most $R^{-.3}$ on all the arguments
used. We can require the same at all prospective inputs on
the enlarged caps at each reached state as unused estimates,
by their polynomial number. Choose $A_0$ sufficiently large
so the probability of any uniform outside
$(\varepsilon,1-\varepsilon)$ is sufficiently small by a
union bound. These assertions and the preceding separation
prove the result for the ideal decisions.
\end{proof}

\begin{lemma}[Refinement]
\label{lem:search_refinement}
For the ideal searches of Lemma~\ref{lem:search_ideal} on enlarged caps, independent refinements estimate $P_0(X),P_1(X),P_2(X)$ on the same arrays to $R^{-J_{\rm ref}}$ for fixed $J_{\rm ref}>0$.
\end{lemma}
\begin{proof}
Use the failure allowance of Lemma~\ref{lem:search_ideal} and the unused tests in
Lemma~\ref{lem:binary_decisions}. At every prospective input
satisfying the enlarged caps, prescribe the more accurate
evaluation of Lemma~\ref{lem:pilot_single} on an independent source,
whether or not it will be used. If that source fails to
give the specified accuracy for the nonlinear point, scalar
terms or weight bounds, set this additional test to succeed
for purposes of the likelihood estimate. Otherwise test
that the numerical evaluation of the matrix terms at this
point agrees to $R^{-J_{\rm ref}}$ with their mathematical values
$P_j(X)$ on the same $Z$ at the exact solution. Here $J_{\rm ref}$
is an arbitrarily large fixed exponent locally. Under the
reference law the prospective input is fixed independently
of $Z$. Conditional also on the prescribed nonlinear point
the relative weight errors can be made arbitrarily small
inverse powers by Lemma~\ref{lem:impulse_accuracy}. Apply
the comparison in Lemma~\ref{lem:matrix_pair} and the evaluation estimate in Lemma~\ref{lem:matrix_precision}. The extra test has
failure $e^{-\Omega(R)}$, averaging over the independent row
selectors for this evaluation and $Z$. In particular the
selectors for the products with the random multipliers are
left independent of those multipliers. This justifies the
test under the reference law and hence its transfer to
the ideal execution. Only the exponential error estimate
is used in this transfer.
\end{proof}

\begin{lemma}[Rounding]
\label{lem:search_rounding_stability}
On the valid prefix, rounding by Lemma~\ref{lem:implicit_mesh} preserves ideal decisions and proposals except with probability $R^{-A_*}$ per segment for fixed $A_*>0$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:search_ideal} and~\ref{lem:search_refinement} with an increased exponent.
We now generate the same ideal law using its fresh uniforms,
using those uniforms also for the computed comparisons.
In the likelihood argument just given these uniforms were
integrated out. Conditional on the ideal execution, the
independent sources of Lemma~\ref{lem:prescribed_trial_estimates} for approximating
the true quantities and for refining the nonlinear point
still have their original law. At all prescribed trials on
the enlarged caps we may therefore use their estimates by a
polynomial union. In particular the accurate points in the
preceding additional tests satisfy their prerequisites. We
combine the two probability estimates by a union bound on
the ideal execution. We do not condition the matrices on
success of the numerical calculations.

For every grid point first use the simultaneous estimates of
Lemma~\ref{lem:prescribed_trial_estimates}. Denote their accuracy by $R^{-b}$ for
some fixed $b>0$. For a gain already known to exceed the
comparison intervals by a fixed margin it suffices to report
a value above both intervals with such a margin. For each
duration form the prefix maximum of the four estimated cap
ratios over increasing rates, using $+\infty$ on a missing
cap estimate. Report non-low immediately if the prefix
maximum exceeds $.70$ or the current estimated maximum
exceeds $.55$. This rule deals also with trials on which no
accuracy is available.
\begin{itemize}
 \item If $\mathcal C>1$, the true maximum has crossed $.8$
       on the prefix. The last grid index at or just before
       the first crossing has maximum at least $.79$ by
       the derivative bounds with $\Delta$ sufficiently
       small. Its estimate forces the report.
 \item If $\mathcal C\le1$, all earlier rates obey
       $\mathcal C\le1.001$ by the backward comparison.
       A forced report therefore implies $\mathcal C>.54$
       at the current rate. It agrees with the ideal non-low
       report, either by the direct cutoff or because some
       ideal cap comparison reports the upper side. If the
       rule does not force a report then $\mathcal C\le .6$
       and the ideal comparisons apply.
\end{itemize}
Only the resulting report affects later queries. Even if
some bits are skipped, their uniforms are assigned the same
indices in the two executions. The comparisons following
selection of a low rate have $\mathcal C\le .402$ on the
ideal trajectory.

At each remaining comparison use the transition probability
from the simultaneous estimates. Its distance to the ideal
probability is at most $\delta':=R^{-b'}$ with
$0<b'<\min(b,.3)$ for large $R$, by the uniform derivative
bound. If the current uniform is within $2\delta'$ of the
computed probability, refine just this trial by
Lemmas~\ref{lem:pilot_single} and~\ref{lem:pilot_refinement}. Use the refined probability and the
same uniform. The additional tests and the independent
estimates give error at most $R^{-J_{\rm ref}}$ in this probability
by increasing the intermediate accuracies. Outside the
refinement interval the original comparison already agrees.
Inside it a discrepancy requires that the uniform be within
$R^{-J_{\rm ref}}$ of the ideal probability. A union over visited
ideal comparisons bounds the latter probability by
$2R^{-J_{\rm ref}}$ times their number. In this last bound fix
the history and $Z$ before the uniform, without conditioning
on later decisions or successful estimates.

Use a fixed cap $N_f$ on the number of refinements in each
search. On the preceding estimates, a refinement before a
first discrepancy requires a uniform within $3\delta'$ of
the ideal probability. Along the ideal execution each
conditional probability of such an event is at most
$6\delta'$ given the preceding history and $Z$. Thus
the probability of more than $N_f$ such events during a
search is at most
\[
 (C\delta'\log^2 R)^{N_f+1}
\]
by a union over ordered indices and iteration of the
conditional bounds. Take $N_f$ sufficiently large after
$b',A_*$. If different sources are used at successive
refinements, prescribe the evaluations for every index
up to this fixed cap and take a union over the indices.
This verifies Definition~\ref{def:comparison_inputs} with the time
allowances of Lemma~\ref{lem:prescribed_trial_estimates}. Taking $J_{\rm ref}$ and $N_f$
sufficiently large, Lemmas~\ref{lem:trials_compare}
and~\ref{lem:trials_compare_time} give the claimed bounds over all
searches in the segment by a union bound.

At the final chosen point use one further accurate
calculation and the rounding of Lemma~\ref{lem:implicit_mesh}.
The shifts there give the same rounded proposal as in the
ideal execution except with the stated inverse polynomial
failure probability. Use the true scalar responses at this
proposal in both executions. This proves agreement by
induction through the first possible discrepancy. All
claims of inverse polynomial accuracy here concern a single
segment up to the first failure of a true input hypothesis.
\end{proof}

\begin{lemma}[Trial choice]
\label{lem:search}
For fixed $A_*>0$, $O(R)$ searches under Lemmas~\ref{lem:trial_bounds} and~\ref{lem:prescribed_trial_estimates} meet Definition~\ref{def:search_accuracy} on the valid prefix except with probability $R^{-A_*}$ per segment.
\end{lemma}
\begin{proof}
On the grids in $\log v$ and $\log t$, compare the rate and duration reports of
Definitions~\ref{def:search_grids}--\ref{def:search_durations} for the ideal and computed
searches. Apply Lemmas~\ref{lem:search_ideal} and~\ref{lem:search_rounding_stability} with exponent $A_*+1$.
A union bound gives the required accuracy and agreement through the valid prefix.
\end{proof}

\begin{lemma}[Search cost]
\label{lem:search_time}
For a segment of $O(R)$ steps in Lemma~\ref{lem:search_rounding_stability}, the decision and commitment arrays take $O(R)$ root time and each search takes $O(1)$ time.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:trials_initialize_time} gives the cost of the arrays.
The simultaneous evaluations over all grid points take
$O(1)$ time by Lemma~\ref{lem:prescribed_trial_estimates}. The prefix maxima
and the lookups at visited indices take polynomial work
in $R$ with $O(\log R)$ depth each by parallel comparisons
and reductions. Thus all sequential comparisons take
$O(\log^3 R)$ depth besides the fixed number of refined
evaluations and the final calculation. The latter take
$O(1)$ time in all. The deterministic caps may be enforced
on every execution. Exceeding the allowance for a single
trial gives a missing estimate for that trial. Exceeding the
allowance for the search rejects the step.
\end{proof}

\begin{lemma}[Commitment]
\label{lem:search_commit}
For arbitrary answers, a pass of the commitment and direct checks implies the actual caps and gain of Theorem~\ref{thm:period_progress} except with probability $m^{-A_*}$ through valid inputs.
\end{lemma}
\begin{proof}
Fix $A_*>0$ and use the checks of Lemma~\ref{lem:trials_test}.
The separate checks use no accuracy of the searches.
Require $t_{\min}\le t\le\widehat h_{\rm time}$ and
$0<v\le\chi$ and test the two endpoint equalities exactly.
Use the active support and recompute the actual $X_i$ with
the proposed $\widehat B_{\rm aug}$. Compute $B_H,L_c$ and
$b_L^2$ from these weights and check the proposed vector
against $(B_H,L_c/\sqrt D)$ to the tolerance $R^{-20}$ of Definition~\ref{def:trial_response}. Check also the mass bound of Lemma~\ref{lem:trial_mass},
$\sum_i X_i\le C\sqrt n a$ with fixed slack before sampling.
For $M_2$ take the actual squared norm and replace only
the scalar primitives by those for $.95m_i$ as in
Lemma~\ref{lem:response_construction}. This incurs at most an
arbitrarily small fixed relative error, uniformly in the
arguments. The values of $g_0$ and $b_L^2$ use the direct
full sums. The first uses exact arithmetic even when the
two sums are large.

Use the separate commitment matrices of
Lemma~\ref{lem:matrix_pilot}. Compare the estimated $C_2'$
first with $.45$. The scaled error statement of that lemma,
with sufficiently small fixed tolerance since $Dh=a^2$,
ensures that passage implies $C_2'\le .455$ and all
$C_2'\le .41$ pass. On the true domain $C_2'\le .455$
take the additive tolerances in the normalized tests to
be at most $.005$, also taking the relative tolerance in
the primitive sufficiently small near its threshold.
With hats for estimates require
\[
 \begin{gathered}
 \widehat{\mathcal C}\le .45,\qquad \widehat d\le1.1,\\
 t=\widehat h_{\rm time}\ \text{or}\ \widehat{\mathcal C}\ge .06,
 \qquad v=\chi\ \text{or}\ \widehat d\ge .70 .
 \end{gathered}
\]
For a large $C_1'$ the relative estimate alone forces
rejection, and at a passing value it gives the stated
additive accuracy. Every pass has both original cap ratios
at most one and $d\le2$, with $d\ge .5$ when $v<\chi$.
When $t<\widehat h_{\rm time}$ one of the original cap
ratios is at least $.055/3>.01$. Conversely the accepted
ideal margins ensure these tests pass also after sufficiently
accurate rounding by Lemma~\ref{lem:impulse_accuracy}.

The only output of the commitment estimates is the bit for
passing all tests. Apply the prescribed-pass argument of
Lemma~\ref{lem:trials_test} to the actual execution with
its actual pilots, through the first failed true hypothesis.
This gives the $m^{-A_*}$ assertion for these tests even
after a discrepancy of the searches. It also bounds a
premature rejection of an accurate proposal. The directional,
state and movement checks are separate, as in
Theorem~\ref{thm:path_stepper}.
\end{proof}

\subsection{The common list of active rows}
\label{subsec:common_list_of_active_rows}

\begin{definition}[Scaled impulse]
\label{def:scaled_impulse}
Let $X_i$ be the exact impulses of Definition~\ref{def:exact_impulse}.
Assume $\mathcal C\le3$ for the ratios in Eq.~\eqref{eq:normalized_search_caps}.
In this subsection and in computing the impulse define
\[
 \begin{gathered}
 a':=vt,\quad \alpha:=\gamma Dt,\quad \beta:=\alpha u,\quad
 \tau:=\alpha u^2,\qquad q_i^s(X):=Rr_i(X),\\
 z_i:=\zeta_i\Gamma^\top a_i/k_i,\quad
 Q:=\Gamma^{-1}U_H/u,\quad
 y:=(x,h_c),\qquad P_i(y):=\sqrt D z_i^\top Q x+\nu_i^c h_c/u .
 \end{gathered}
\]
Here $z_i$ denotes the transformed row. Use
\[
 \log X_i(y)+q_i^s(X_i(y))
   =\log(a'p_i)+RtF_i-\beta P_i(y)
\]
on the active set and zero elsewhere. Write $y_*:=(x_*,h_*)$
for $\sqrt D B_{\rm aug}$ at the exact impulse, and set
$W(y):=u\sum_i X_i(y)z_i$.
\end{definition}

\begin{lemma}[Scaled root]
\label{lem:angular_identity}
The scaled impulse $y_*$ of Definition~\ref{def:scaled_impulse} satisfies $\|y_*\|+\|W(y_*)\|\le C$ and $y_*=\sum_i u X_i(y_*)(\sqrt D Q^\top z_i,\nu_i^c/u)$.
\end{lemma}
\begin{proof}
Since $u Q^\top z_i=y_i^0$, the argument
$\beta P_i(y)$ equals $\gamma Rt y_i^\top y/\sqrt D$.
This proves the first equation. Use the $M_2$ and $b_L^2$
bounds for $y_*$ and $W(y_*)=u\Gamma^\top M^{1/2} b_X$.
\end{proof}

\begin{lemma}[Root estimates]
\label{lem:angular_setup}
For the root $y_*$ of Lemma~\ref{lem:angular_identity} on the enlarged caps, let $X_i:=X_i(y_*)$. Then $\|\sum_i X_i z_i z_i^\top\|_\F\le C$, $\sum_i X_iq_i^s(X_i)\le C\alpha$ and $\sum_i X_i\|Q^\top z_i\|^2\le CD^{1/3}$.
\end{lemma}
\begin{proof}
Let $X_i(y)$ be the scaled responses of Definition~\ref{def:scaled_impulse}, let
$y_*:=\sqrt D B_{\rm aug}$ at the exact impulse and let $W(y):=u\sum_i X_i(y)z_i$.
The Gram estimate follows by domination by
$\Gamma^\top G^{1/2}C_X G^{1/2}\Gamma$.
The charge estimate follows from $M_1\le C th$, and the
last root estimate follows by Frobenius Cauchy--Schwarz
since $\|QQ^\top\|_\F^2\le
\|Q\|_{\op}^{4/3}\tr[(QQ^\top)^{4/3}]\le C D^{2/3}$
by Lemma~\ref{lem:sampled_correction}.
\end{proof}

\begin{definition}[Force decomposition]
\label{def:force_terms}
For the scaled root $y_*$ of Lemma~\ref{lem:angular_identity} fix $L_y>\|y_*\|+1$. A decomposition $F_i=f_i+\sum_{r=1}^{r_0}f_{ir}s_r(t)$ has fixed $r_0$, $f_i$ independent of $t$ and $f_{ir}s_r(t)=O(1/\sqrt n)$.
\end{definition}

\begin{lemma}[Angular exponents]
\label{lem:force_exponents}
For $\|x\|,|h_c|\le L_y$ in Definition~\ref{def:force_terms}, $\tau\le C$, $|Rt F_i|+\alpha\nu_i^c L_y\le CD$ and $|\beta\sqrt D z_i^\top Qx|\le C\sqrt D$.
\end{lemma}
\begin{proof}
Use the bound on $y_*$ in Lemma~\ref{lem:angular_identity} to fix $L_y$.
For the force use $f_i:=\zeta_i(u_i')^\top Y_d
-\lambda_i/2+\epsilon_c\nu_i^c/D$. Write $p_i^0$ in the form
used in the proof of Lemma~\ref{lem:clock}, using the old
slack divided by $k_i$ and, in the interpolation, the fixed
cost difference divided by $k_i$. The two terms separately
are $O(1/\sqrt n)$ there, as are $\sigma,\eta_t$.
By Lemma~\ref{lem:pole_tracking},
\[
 |\lambda_i|\le C b_j,\qquad
 \nu_i^c\le C D b_j,\qquad
 \sum_i X_i(y_*)|\lambda_i|\le C\|C_X\|_\F b_j .
\]
For the last inequality use $|v_i^\top L_0v_i|\le v_i^\top|L_0|v_i$
and the lower bound on $\widehat h_i$. These estimates, the
time restriction and $\|z_i\|\le C$ give the exponent bounds.
\end{proof}

\begin{lemma}[Force bounds]
\label{lem:angular_force}
The force decomposition of Definition~\ref{def:force_terms} can be chosen so that $|f_i|+|\sum_j X_j(y_*)F_j|+\sum_j X_j(y_*) f_j^2\le\poly(R)$.
\end{lemma}
\begin{proof}
Use $f_i$ and the estimates in Lemma~\ref{lem:force_exponents}.
Both $u,b_j$ are polynomial. For the signed sum use the linear
pairing with $b_X$, the bound on $L_c$ and the mass bound in
Lemma~\ref{lem:trial_mass}. For the squares use $Y_d^\top C_u Y_d$
and bound the squares of the other two terms of $f_i$ by their
absolute values times their maxima.
\end{proof}

\begin{definition}[Sampling probabilities on the marked rows]
\label{def:marked_selectors}
Use a prescribed list of $\poly(R)$ pairs $t,v$ as in
Lemma~\ref{lem:angular_setup}. Write $Y_i(a')$ for the response
$X_i$ with both force and tilt zero. For a partition of the active
rows into $\mathcal M,\mathcal U$, use $y_*$ for the root of each trial.
On $\mathcal M$ require a common amplitude $a_0\ge a'$ with
\[
 \begin{gathered}
 \sum_{\mathcal M}Y_i(a_0)\le\exp(O(R^{.66})),\qquad
 X_i(y)+\|\nabla X_i(y)\|\le\exp(O(R^{.6})) Y_i(a_0)
 \end{gathered}
\]
on $\|x\|,|h_c|\le L_y$. On $\mathcal M$ use independent
selectors of probabilities $\min(1,\exp(R^{.72})Y_i(a_0))$
and let $\omega_i$ be the indicator divided by this probability.
Set $\omega_i:=1$ on $\mathcal U$.
\end{definition}

\begin{definition}[Sample on the marked rows]
\label{def:marked_sample}
For the active row partition $\mathcal M,\mathcal U$ of Definition~\ref{def:marked_selectors},
let $\omega_i$ be the selector divided by its inclusion probability on $\mathcal M$
and let $\omega_i:=1$ on $\mathcal U$.
Require the marked list to have
length at most $\exp(2R^{.72})$ and to supply the root
sums of $X_i$ times $u z_i,\nu_i^c,z_i z_i^\top$, and also
\[
 H(y-y_*):=\sum_i u P_i(y-y_*)(X_i(y_*)-X_i(y))
\]
uniformly on this product, up to errors at most
$\exp(-R^{.67}/2)$ after adding the terms on $\mathcal U$.
The norms for these errors are Euclidean or Frobenius.
For each trial require $h_0\in[0,h_*]$ with
\[
 \sum_{\mathcal M}\omega_i\nu_i^c X_i(0,h_0)\le \exp(R^{.26}).
\]
\end{definition}

\begin{definition}[Bounds on the unmarked rows]
\label{def:unmarked_bounds}
Define $\delta_0:=\exp(-R^{.66})$, $b_i:=a'p_i$ and
$j_i:=|g^\top Q^\top z_i|$ with a common independent standard
Gaussian $g$ drawn before the split. On $\mathcal U$ require
\[
 q_i^s(Y_i(a'))+|F_i|+\nu_i^c+j_i\le C\delta_0 .
\]
Except on rows of total $b_i+X_i(y_*)$ mass at most
$\exp(-cR^{.66})$, require
$\|Q^\top z_i\|\le\delta_0^{1/4}$ and
$X_i(y)/b_i=1+O(\exp(-cR^{.66}))$ uniformly there.
\end{definition}

\begin{definition}[Substitutions on the unmarked rows]
\label{def:unmarked_sample}
On the unmarked rows $\mathcal U$ of Definition~\ref{def:unmarked_bounds} let $b_i:=a'p_i$.
Require error at most $\exp(-c'R^{.66})$ in each substitution.
\begin{itemize}
 \item[(a)] Replace $X_i(y)$ by $b_i$ in both Gram matrices with rows $z_i$ or $\Gamma^\top a_i/k_i$ and in the sum with multiplier $\nu_i^c$.
 \item[(b)] In the vector sum with rows $z_i$ replace $X_i(y)$ by $b_i(1+RtF_i-\beta\sqrt D z_i^\top Qx)$. In the angular derivative matrix at zero angular argument use $-b_i$ for the derivative of $X_i$ in the subtracted tilt.
 \item[(c)] In the sum of $(Y_i(a')-X_i(y))/\alpha$ use $-b_i(L_i'+(L_i')^2/2)/\alpha$ with $L_i':=RtF_i-\beta P_i(y)$.
\end{itemize}
\end{definition}

\begin{lemma}[Marked trials]
\label{lem:marked_pilot}
For fixed $A_*>0$, one split of Definition~\ref{def:marked_selectors} retains all prescribed trials on enlarged caps and gives $h_0$ and the sample of Definition~\ref{def:marked_sample} except with probability $R^{-A_*}$.
\end{lemma}
\begin{proof}
One product with $U_H$ gives all the $j_i$. We may use
$\|g\|\le\poly(R)$ by the Gaussian tail.
On the active rows take an independent scalar sample with
probabilities $\pi_i:=\min(1,\exp(R^{.88})\chi p_i)$.
Its length is at most $C\sqrt n\exp(R^{.88})$ except with
negligible probability, by $\chi\sum p_i\le q_0\sqrt n$
and exponential Markov. For a polynomial list of nonnegative
summands $s_i\le\exp(O(R^{.65}))\chi p_i$ estimate $S':=\sum s_i$
by dividing each selected summand by $\pi_i$. Conditional on
the summands the variance is at most
$\exp(-R^{.88}+O(R^{.65}))S'$. Chebyshev gives error
$\exp(-R^{.8})(1+S')$ simultaneously with the required probability.
The row work is polynomial only on this packed list.

Apply this estimate to
\[
 B(a'):=\sum_i Y_i(a')
       (q_i^s(Y_i(a'))+f_i^2+n^{-1}+j_i^2+\nu_i^c).
\]
Indeed $Y_i(a')\le a'p_i$ and $Y_i(a')q_i^s(Y_i(a'))\le a'p_i$
by the response equation. For a trial satisfying the enlarged
caps the ratio of $Y_i(a')$ to $X_i(y_*)$ in either direction is
at most $\exp(O(D))$ by the exponent bounds and the log
derivative in Lemma~\ref{lem:scalar_response}. The corresponding
charges have this ratio bound as well by the comparison with
$m_i$. Thus $B(a')\le \exp(O(D))$ by
Lemma~\ref{lem:angular_force} and the bounds on $L_c,\sum X_i$.
Take as $a_0$ the largest grid amplitude with estimate at most
$\exp(R^{.63})$. Reject larger amplitudes and report failure
if the set is empty. The enlarged-cap trials are retained,
and $B(a_0)\le 2\exp(R^{.63})$.

Mark a row if any of
\[
 q_i^s(Y_i(a_0)),\quad |f_i|,\quad n^{-1/2},\quad
 j_i,\quad \nu_i^c
\]
exceeds $\delta_0$. This gives $\mathcal M$ and the complementary
$\mathcal U$. The marked mass is at most $B(a_0)/\delta_0^2$.
The bound on $X_i(y)$ and its derivatives follows by monotonicity
of $Y_i$, the same ratio estimate and the polynomial bound on
the coefficients of the linear tilt. This also proves the bound
on the length of the sampled list by Markov's inequality.
For transfer on $\mathcal M$ use the uniform sampling calculation
in the proof of Lemma~\ref{lem:marked_caps}.
Indeed the norm and Lipschitz constant of every summand in the
indicated sums are bounded by $\exp(O(R^{.6}))Y_i(a_0)$.
The independent signs proof there applies in the direct sum of
these Euclidean spaces and the same net of spacing
$\exp(-R^{.68})$ suffices. This yields the asserted errors.
All estimates are conditional on the data before this selection.

Use a grid of $[0,L_y]$ of polynomial size so that the mesh
times $\alpha\max_i\nu_i^c$ is at most one. Take $h_0$ to be
the first grid point satisfying the required bound, reporting
a failed trial if none does. At the point rounded down from
$h_*$ the row ratios to $X_i(y_*)$ are at most
$\exp(O(\sqrt D))$ by the angular tilt bound. Since
$\sum\omega_i\nu_i^c X_i(y_*)\le C$ and
$\sqrt D=R^{1/4}$, this point passes.
\end{proof}

\begin{lemma}[Unmarked trials]
\label{lem:unmarked_pilot}
For the same split and failure bound as in Lemma~\ref{lem:marked_pilot}, the substitutions on the unmarked rows satisfy Definition~\ref{def:unmarked_sample} simultaneously for all prescribed trials.
\end{lemma}
\begin{proof}
For any fixed trial let $l_i':=\|Q^\top z_i\|$ locally. For
$l_i'>\delta_0^{1/4}$ the probability of $j_i\le\delta_0$ is
at most $C\delta_0/l_i'\le C\delta_0^{1/4}(l_i')^2$.
Multiply by $X_i(y_*)$ and use the last root bound in
Lemma~\ref{lem:angular_setup}. This calculation is before
choosing the cutoff and holds for all admissible trials
simultaneously by Markov and a union bound. Thus the exceptional
mass on $\mathcal U$ is at most $\delta_0^{1/8}$ with the
required probability. On $\mathcal U$ always
$b_i/Y_i(a')\le e^{\delta_0}$ by monotonicity.
The exceptional mass bound extends to $b_i$ and $X_i(y)$
by the ratio estimates with a loss $\exp(O(D))$.
Elsewhere $|L_i'|/\alpha\le\poly(R)\delta_0^{1/4}$, proving
the relative estimate.

Call errors of size $\exp(-c'R^{.66})$ negligible in the three
estimates below, allowing fixed polynomial factors by decreasing $c'$.
An exceptional row contributes at most
$\poly(R)\exp(O(D))b_i$ to each of the errors, including for
the mass divided by $\alpha$, since $|L_i'|/\alpha$ is polynomial
and the log slope is at most one.

On the remaining unmarked rows the ratio estimate gives the two
Gram assertions by domination, using bounded Frobenius norms at
the root. It gives the assertion for $\nu_i^c$ by the bound on $h_*$.

On the same set of unmarked rows we have
\[
 \sum b_i q_i^s(Y_i(a'))\le C\alpha,\qquad
 \sum b_i (L_i')^2/\alpha\le\poly(R).
\]
The first inequality uses the charge bound at the root and the
relative estimates on $Y_i(a')$ and $X_i(y_*)$. For the second
use the force square bound, $\sum b_i (\nu_i^c)^2\le C\delta_0$
and the root bound on $\sum X_i(y_*)\|Q^\top z_i\|^2$.

As a function of the added argument $L$, the response has
derivative $X/(1+X(q_i^s)'(X))$.
On the interval between zero and $L_i'$ this equals
$b_i e^L(1+O(q_i^s(Y_i(a'))))$ by the derivative comparison
in Lemma~\ref{lem:scalar_response}.
Differentiation with respect to the subtracted tilt reverses the
sign. At zero angular argument the substitution of $-b_i$ therefore
gives the matrix bound by the same domination as in Definition~\ref{def:unmarked_sample}(a).
For the vector sum the absolute error in the coefficient of $z_i$
is at most
\[
 C b_i(q_i^s(Y_i(a'))+(L_i')^2+\alpha\nu_i^c),
\]
where the first two terms bound the error of the linear approximation
by the derivative estimate and the last term bounds
$b_i\alpha\nu_i^c |h_c|$ since $|h_c|\le L_y$.
The sum of $b_i$ times the square of the parenthesis is negligible
by its negligible maximum and polynomial weighted sum. Apply
Cauchy--Schwarz against any unit vector using the bounded
$b_i$ Gram. This proves the vector assertion.

Integrating the derivative estimate for the vector substitution from zero to $L_i'$
gives
\[
 |X_i(y)-Y_i(a')-b_i(L_i'+(L_i')^2/2)|
 \le C b_i(q_i^s(Y_i(a'))|L_i'|+|L_i'|^3).
\]
The sum divided by $\alpha$ is negligible by the two sum
bounds for the vector substitution.
\end{proof}

\begin{lemma}[Sample cost]
\label{lem:scalar_pilot}
Lemmas~\ref{lem:marked_pilot} and~\ref{lem:unmarked_pilot} cost $O(1)$ time for shared sums and a fixed number of independent lists with Frobenius Gram error $R^{-J'}$ on the arrays for fixed $J'>0$.
\end{lemma}
\begin{proof}
For $a_0$ prepare the sums on $\mathcal U$ with weights
$a_0p_i$ against $1,\nu_i^c$ and the scalar force coefficients,
including all products of two of these quantities. Use the same
weights times $z_i$ against $1,\nu_i^c$ and the force coefficients.
These vector sums in the original coordinates use a fixed
number of products by $A^\top$, with the common $\Gamma^\top$
implemented on the Gaussian arrays as in
Lemma~\ref{lem:frame_insert}. The remaining quadratic terms use
the common matrix
$C_z:=\sum_{\mathcal U}a_0p_i z_i z_i^\top$.
For this and the unmarked Gram without $\zeta_i$ use
Lemma~\ref{lem:frame_sampling_error}, since $a_0\sum p_i\le C\sqrt n$ and
$\|\Gamma^\top a_i/k_i\|\le C$.
All the sums for each trial now use just $a'/a_0\le1$ and the
fixed number of separated coefficients.
Products of $D_p:=I-\Gamma^\top M\Gamma$ in the angular
calculations use Lemmas~\ref{lem:public_frame}, \ref{lem:frame_row_changes}
and~\ref{lem:frame_sampling_error} to the same precision on $M-M_0$.
For $P_0:=(I-D_p)Q=\Gamma^\top M U_H/u$ use the exact product
of Lemma~\ref{lem:sampled_correction}. None of these computations
uses a full sum for each trial.

The scalar sample and the marked lists can be packed by
Lemma~\ref{lem:sparse_packing}. For the lists used with the
Gaussian arrays attach the selected row images as in
Lemma~\ref{lem:frame_work}. After packing, use $\poly(R)$
work per entry for the entire collection of trials. All the
scalar calculations use Lemma~\ref{lem:scalar_response}.
The choices of $a_0$ and of $h_0$ use parallel reductions.
Check lengths before copying the records and discard an
oversize list. An excess on a single trial gives a missing
estimate only on that trial. These operations take
$O(1)$ time as asserted.
\end{proof}

\subsection{A parallel calculation on the short list}
\label{subsec:parallel_calculation_on_the_short_list}

\begin{definition}[Compressed field]
\label{def:compressed_field}
Write $y:=(x,h_c)$ and
$\mathcal Y:=\{y:\|x\|\le L_y,\ h_0\le h_c\le L_y\}$
with $L_y>0$ fixed and $0\le h_0\le L_y$. Use dimension
$\poly(R)$ and at most $\exp(O(R^{.32}))$ records.
Use the following local notation for a compressed field
as in Lemma~\ref{lem:angular_field},
\[
 \mathcal F(y):=\mathcal P(y)-
   \sum_i (a_i,c_i)\sum_{j=1}^s \kappa_j
                 \xi_{ij}(b_{ij}^\top x+c_i h_c).
\]
Here $s,\sum|\kappa_j|$ are bounded, $\mathcal P$ is the
polynomial part, and constant shifts are included in $\xi_{ij}$.
The coefficient bounds and scalar derivative conditions are
\[
 \begin{gathered}
 \|a_i\|\le C R^{1/4},\quad \|b_{ij}-a_i\|\le C,\quad |c_i|\le\poly(R),\\
 \xi_{ij}>0,\quad 0<d_{ij}:=-\xi_{ij}'\le C\xi_{ij},\qquad
 |(\log d_{ij})'|\le C .
 \end{gathered}
\]
\end{definition}

\begin{definition}[Polynomial part of the field]
\label{def:compressed_polynomial}
Use scalar evaluations as in Lemma~\ref{lem:scalar_response}
and a polynomial of fixed degree given by its coefficients or
by sums on the records. On $\mathcal Y$ let the polynomial and
its first derivatives be polynomially bounded in norm.
Write $\mathcal P_x$ for its first component. For a known symmetric
$K$ with $cI\preceq K\preceq\poly(R) I$ require
\[
 \|K^{-1/2}(\pa_x\mathcal P_x-K)K^{-1/2}\|_{\op}\le\epsilon'
\]
on this product, for sufficiently small fixed $\epsilon'$.
\end{definition}

\begin{definition}[Compressed solution]
\label{def:grid_solution}
Let $\mathcal F$ be the compressed field on $\mathcal Y$ with polynomial part $\mathcal P$ satisfying Definitions~\ref{def:compressed_field} and~\ref{def:compressed_polynomial}. Let $y^\circ\in\mathcal Y$ satisfy $\mathcal F(y^\circ)^\top(v-y^\circ)\ge0$ for all $v\in\mathcal Y$. At $y^\circ$ alone require $\sum_{ij}\xi_{ij}\le\poly(R)$, $\sum_{ij}d_{ij}\le CR^{3/4}$, $\sum_j\kappa_jd_{ij}\ge c d_{i1}$ and $d_{ij}\le C d_{i1}$.
\end{definition}

\begin{lemma}[Angular branch]
\label{lem:angular_branch}
For $y^\circ$ of Definition~\ref{def:grid_solution} and fixed $A>0$, a polynomial grid contains $(h_c,\lambda)$ with $\|\mathcal F_x(x^\circ,h_c)+\lambda x^\circ\|\le\poly(R)R^{-B}$ for sufficiently large fixed $B$.
\end{lemma}
\begin{proof}
Write $y^\circ=(x^\circ,h^\circ)$.
For a nonzero angular dimension, the ball inequality gives
$\mathcal F_x(y^\circ)+\lambda^\circ x^\circ=0$ with
$\lambda^\circ\ge0$, zero unless $\|x^\circ\|=L_y$.
The value of $\lambda^\circ$ is polynomially bounded by the
hypotheses, since a nonzero multiplier is the angular norm of
the field divided by $L_y$. Moreover the field and derivative
have polynomial bounds in a sufficiently small inverse polynomial
neighborhood of $y^\circ$ inside the product. Indeed the change
of each scalar argument there is at most one, so the values
and derivatives change by bounded factors by the log estimates.
Thus a sufficiently close inverse polynomial approximation in
the product passes the direct test
\begin{equation}
\label{eq:angular_product_gap}
 \mathcal F_x^\top x+L_y\|\mathcal F_x\|
 +h_c\mathcal F_h-\min\{h_0\mathcal F_h,L_y\mathcal F_h\}
 \le D^{-A},
\end{equation}
where $\mathcal F_h$ denotes the last component.
The left side is exactly the maximum violation.

Enumerate $h_c$ on the interval, including both endpoints,
and $\lambda\ge0$ up to a sufficiently large polynomial.
Use spacing at most $R^{-B}$, taking $B$ sufficiently large
compared with $A$, all the above polynomial bounds and the
required precision in Eq.~\eqref{eq:angular_product_gap}.
This alone suffices in angular dimension zero.
Analyze a pair of grid values within $R^{-B}$ of the two
true values. The angular equation at $x^\circ$ has error at
most $\poly(R)R^{-B}$ with these values. In what follows $h_c$
and $\lambda$ are fixed on a branch.
\end{proof}

\begin{definition}[Tangent continuations]
\label{def:angular_centers}
On the branch of Lemma~\ref{lem:angular_branch} draw $c_0\sim\mathcal N(0,R^{-.9}I)$ and set $\delta':=R^{-.02}$. At $s_{ij}:=b_{ij}^\top c_0+c_i h_c$ set $w_i:=d_{i1}(s_{i1})$. Continue $\xi_{ij}$ by tangents outside $[s_{ij}-2\delta',s_{ij}+2\delta']$. Let $\mathcal B(x)$ be the angular component of the resulting negative sum in Definition~\ref{def:compressed_field}.
\end{definition}

\begin{definition}[Derivative matrices]
\label{def:angular_derivative_matrices}
For $\mathcal B,w_i,c_0$ of Definition~\ref{def:angular_centers}, set $e_{ij}:=b_{ij}-a_i$, $U:=\sum_i w_i a_i a_i^\top$, $G:=\sum_{ij}w_i e_{ij}e_{ij}^\top$ and $J:=K+\pa_x\mathcal B(c_0)$.
\end{definition}

\begin{lemma}[Derivative]
\label{lem:angular_derivative}
With probability $\ge\exp(-CR^{.9})$, the matrices of Definition~\ref{def:angular_derivative_matrices} satisfy $\tr[G]\le CR^{3/4}$ and $v^\top Jv\ge v^\top(K+c_2U-C_2G)v$ for every $v$.
\end{lemma}
\begin{proof}
Draw $c_0\sim N(0,R^{-.9}I)$ in the angular dimension.
With probability at least $\exp(-C R^{.9})$,
\[
 \|c_0\|\le R^{C_1},\qquad
 \max_{ij}|b_{ij}^\top(c_0-x^\circ)|\le\delta',\qquad
 \delta':=R^{-.02},
\]
where $C_1$ is sufficiently large. Indeed the centered event
with the radius halved and $x^\circ$ replaced by zero has
probability at least $.9$ by the Gaussian tail and a union
bound, since each standard deviation is $O(R^{-.2})$.
Translating this symmetric event by $x^\circ$ decreases its
probability by at most a factor $\exp(R^{.9}\|x^\circ\|^2/2)$.
To see this integrate the translated Gaussian density and
average the two signs of the linear term in its exponent.

Use a draw with these properties. For each argument center at
$b_{ij}^\top c_0+c_i h_c$. Continue $\xi_{ij}$ from the closed
interval of radius $2\delta'$ about this center by the two
tangent lines outside the interval. This leaves the angular
equation at $x^\circ$ unchanged. Let $w_i$ be $d_{i1}$ at its
center and $e_{ij}:=b_{ij}-a_i$. Define
\[
 U:=\sum_i w_i a_i a_i^\top,\qquad
 G:=\sum_{ij}w_i e_{ij}e_{ij}^\top .
\]
The derivative hypotheses at $y^\circ$ and the log estimate
give $\tr[G]\le C R^{3/4}$ and $\|U\|_{\op}\le\poly(R)$.
At all centers the signed derivative sum is at least $c w_i/2$
for large $R$. Each continued negative derivative differs from
its value at that center by at most $C\delta' w_i$ globally.

For $J$ of Definition~\ref{def:angular_derivative_matrices}, expand $b_{ij}=a_i+e_{ij}$ in the derivative. The part with $a_i$ uses the signed lower bound, and the mixed
part is bounded by a small multiple of $U$ plus a fixed multiple
of $G$ by the square inequality. This gives $v^\top Jv\ge v^\top(K+c_2 U-C_2 G)v$.
\end{proof}

\begin{lemma}[Derivative variation]
\label{lem:angular_variation}
On the same center event as in Lemma~\ref{lem:angular_derivative}, for all $x,v,z$ we have $|v^\top(\pa_x\mathcal B(x)-\pa_x\mathcal B(c_0))z|\le C\delta'\|v\|_{K+U+G}\|z\|_{K+U+G}$.
\end{lemma}
\begin{proof}
By the tangent construction of Definition~\ref{def:angular_centers}, the derivative change in each term is at most $C\delta'w_i$. Weighted Cauchy--Schwarz bounds the sum by $C\delta'(v^\top Uv)^{1/2}(z^\top(U+G)z)^{1/2}$, since $b_{ij}=a_i+e_{ij}$ and the number of terms per row is bounded. The claim follows from $K\succeq0$.
\end{proof}

\begin{definition}[Regularization matrices]
\label{def:angular_regularizer}
For $G,U$ on the event of Lemma~\ref{lem:angular_derivative} choose an integer $q$ with $q/10>B+C_1+4$, where $\|c_0\|\le R^{C_1}$. Let $L_G:=C_3G^q$ and $H':=K+U+G+L_G$ for sufficiently large fixed $C_3$.
\end{definition}

\begin{lemma}[Regularization]
\label{lem:angular_coercivity}
For $L_G,H'$ of Definition~\ref{def:angular_regularizer}, $z^\top(J+L_G+\lambda I)z\ge c_3\|z\|_{H'}^2$ for all $z$, with $c_3>0$ independent of $q$.
\end{lemma}
\begin{proof}
Use $C_1,C_2,G,U$ from Lemma~\ref{lem:angular_derivative}.
Choose an integer $q$ with $q/10>B+C_1+4$. Set
\[
 L_G:=C_3 G^q,\qquad H':=K+U+G+L_G .
\]
Take $C_3$ a sufficiently large fixed constant so that
$C_2 G\preceq cI/4+L_G/2$, by testing on each eigenvalue.
We may take $C_2\ge1$. For all vectors $z$,
\[
 z^\top(J+L_G+\lambda I)z\ge c_3\|z\|_{H'}^2
\]
with $c_3>0$ independent of $q$.
Thus the inverse maps the dual norm of $H'$ into its norm
with bound $1/c_3$, by Cauchy--Schwarz.
All matrices here have polynomial norms.
\end{proof}

\begin{lemma}[Regularization draw]
\label{lem:angular_center_draw}
Given $L_G$ of Definition~\ref{def:angular_regularizer}, an independent $z_0\sim\mathcal N(0,I)$ satisfies $\|z_0\|\le R^{C_1}$ and $\|L_G(z_0-x^\circ)\|\le R^{-B}$ with probability at least $\exp(-CR^{.85}\log R)$.
\end{lemma}
\begin{proof}
For an independent standard Gaussian vector $z_0$,
\[
 \|z_0\|\le R^{C_1},\qquad
 \|L_G(z_0-x^\circ)\|\le R^{-B}
\]
with probability at least $\exp(-C R^{.85}\log R)$.
Indeed at most $C R^{.85}$ eigenvalues of $G$ exceed $R^{-.1}$
by the trace bound. In those directions require coordinates
within $R^{-C_4}$ of $x^\circ$, with $C_4$ sufficiently large
compared with $B$ and the polynomial bounds on dimension and
$\|L_G\|_{\op}$. Each constraint has probability at least
$c'R^{-C_4}$ by boundedness of $x^\circ$. In the remaining
directions the norm bound with radius halved holds with
probability at least $.9$ and suffices by the choice of $q$.
Use independence in the eigenbasis. This argument requires
no computation of that basis.
\end{proof}

\begin{lemma}[Grid search]
\label{lem:angular_grid}
For fixed $A>0$, the field of Definition~\ref{def:grid_solution} admits $y\in\mathcal Y$ with $\max_{v\in\mathcal Y}\mathcal F(y)^\top(y-v)\le D^{-A}$ in $e^{O(R^{.93})}$ work and $O(R^{.94})$ depth with failure probability $\le e^{-R}$.
\end{lemma}
\begin{proof}
Take the branch and draws of Lemmas~\ref{lem:angular_branch}, \ref{lem:angular_derivative}--\ref{lem:angular_variation} and~\ref{lem:angular_coercivity}--\ref{lem:angular_center_draw}.
For the fixed scalar coordinate, let $\pi$ denote projection
onto the angular ball in the $K$ norm. Extend the remainder
of the polynomial part to the whole space by
\[
 \mathcal D(x):=\mathcal P_x(\pi(x),h_c)-K\pi(x).
\]
Its Lipschitz constant from the $K$ norm to the dual norm is
at most $\epsilon'$. Indeed $\pi$ is nonexpansive in that norm
by adding its two variational inequalities, and the derivative
bound applies throughout the ball.

Starting at $x=c_0$ repeat the update
\[
 x^+:=x-(J+L_G+\lambda I)^{-1}
       (Kx+\mathcal D(x)+\mathcal B(x)+L_G(x-z_0)+\lambda x).
\]
On the indicated events it gives
\[
 \|x^+-x^\circ\|_{H'}\le C(\delta'+\epsilon')\|x-x^\circ\|_{H'}
                                +\poly(R)R^{-B}.
\]
Indeed the expression in parentheses at $x^\circ$ has the
grid error and the error $L_G(x^\circ-z_0)$. The difference
of the expressions minus $(J+L_G+\lambda I)(x-x^\circ)$ is
bounded in the dual norm by integrating the derivative estimate of Lemma~\ref{lem:angular_variation} for $\mathcal B$ and using the extension bound on $\mathcal D$.
Apply the inverse bound from Lemma~\ref{lem:angular_coercivity}. Since $H'\succeq cI$, the polynomial
in the additive term is independent of $q$. Choose $\epsilon'$
small enough for contraction by $1/2$. The initial norm can be
polynomial with exponent depending on $q$. Thus $O(\log R)$
iterations suffice for the prescribed accuracy.
The estimates apply even if an iterate leaves all original
scalar intervals. Project the final angular point onto the
ordinary Euclidean ball and test Lemma~\ref{lem:angular_branch}
with the original field.

For implementation all the linear systems above have polynomial
order and can be solved exactly in polylogarithmic depth by the
determinant calculation of Lemma~\ref{lem:price_clock}.
Abort a branch with a singular system or invalid operation.
For $\pi(x)$ with $\|x\|>L_y$ solve for $\mu>0$ with
$\|(K+\mu I)^{-1}K x\|=L_y$. The norm is decreasing by
diagonalization and $\|K x\|/L_y$ is an upper bracket.
Bisection to inverse polynomial precision takes $O(\log R)$
iterations on the branch analyzed above, since the iterates
are polynomially bounded by the contraction. The derivative
of this vector in $\mu$ has polynomial norm by $K\succeq cI$.
Taking the feasible side of the bracket, we can thus incur
at most $R^{-B}$ additional error per update in the $H'$ norm
by requesting sufficiently high precision. This uses the
derivative bound on the ball and the inverse bound. These
iteration counts can be fixed in advance, increasing the polynomial
radius from the contraction by one. Thus they
also bound the cost on arbitrary branches.

Run $2^{\lceil R^{.92}\rceil}$ independent pairs of draws in
parallel with all scalar grid pairs and return any passing
answer. A pair has probability at least $\exp(-C'R^{.9})$
of meeting the two requirements on the chosen grid pair.
Hence the probability of no passing answer is at most $\exp(-R)$
for sufficiently large $R$. All record sums and polynomial
operations per branch have $\exp(O(R^{.32}))\poly(R)$ work
and $O(R^{.32}\log^{O(1)}(eR))$ depth, including the iterations.
The last selection has depth $O(R^{.92})$. This proves the
claimed bounds.
\end{proof}

\subsection{The angular equation}
\label{subsec:angular_equation}

\begin{definition}[Angular domain and error]
\label{def:angular_domain}
Use the preliminary records of Lemma~\ref{lem:scalar_pilot}
at a trial satisfying the enlarged caps of
Lemma~\ref{lem:angular_setup}. For $y=(x,h_c)$ in the coordinates of
that lemma define $a_i^\circ:=(\sqrt D Q^\top z_i,\nu_i^c/u)$. Then
$P_i(y)=(a_i^\circ)^\top y$. Define
\[
 H(\Delta):=\sum_i uP_i(\Delta)(X_i(y_*)-X_i(y_*+\Delta)).
\]
Let
\[
 \mathcal Y:=\{(x,h_c):\|x\|\le L_y,\ h_0\le h_c\le L_y\},
\]
where $L_y$ is a fixed constant with $\|x_*\|+1\le L_y$,
$h_*\le L_y$, and $h_0\le h_*$ is from
Lemma~\ref{lem:marked_pilot}.
\end{definition}

\begin{definition}[Input to the angular calculation]
\label{def:angular_input}
Let $\mathcal Y:=\{(x,h_c):\|x\|\le L_y,\ h_0\le h_c\le L_y\}$ as in
Definition~\ref{def:angular_domain} and $W(y):=u\sum_i X_i(y)z_i$ as in
Definition~\ref{def:scaled_impulse}.
In the initial calculation set
$y_c:=0$, $W_c:=0$. In a subsequent calculation use the preceding
answer $y_c\in\mathcal Y$ and $W_c:=W(y_c)$. Define
\[
 m_0:=\|W(y_*)-W_c\|+\|y_*-y_c\|.
\]
\end{definition}

\begin{definition}[Accuracy of the angular calculation]
\label{def:angular_accuracy}
For fixed $B>0$ and $c>0$ require $y\in\mathcal Y$ with
\[
 \begin{gathered}
 y-y_*=e+r,\qquad e=(e_x,0),\qquad
 \|e\|\le \tfrac14\|W(y_*)-W_c\|,\\
 \|r\|^2+H(y-y_*)\le D^{-c}m_0^2+D^{-B},\\
 \|W(y)-W(y_*)\|\le C(\sqrt{H(y-y_*)}+H(y-y_*)).
 \end{gathered}
\]
For a fixed unit vector $f$ prescribed independently of the new
arrays require also $|f^\top e|\le D^{-c}m_0$.
The auxiliary vectors $e,r$ occur only in the estimates.
\end{definition}

\begin{definition}[Angular trials]
\label{def:angular_short_list}
For the input $y_c,W_c$ of Definition~\ref{def:angular_input}, assume that
$m_0:=\|W(y_*)-W_c\|+\|y_*-y_c\|$ is bounded by a fixed constant. Fix $A,B>0$. Condition on the data before the independent arrays. For a polynomial list allow failure probability $D^{-A}$ in total. Negligible errors are at most $D^{-J}$ for any required fixed $J$.
\end{definition}

\begin{definition}[Marked sample]
\label{def:angular_short_sample}
With the precision and failure bounds of Definition~\ref{def:angular_short_list}, set $\delta_s:=\exp(-R^{.27})$ and $\mathcal J:=\{i\in\mathcal M:j_i>\delta_s\text{ or }\nu_i^c>\delta_s\}$. Use $\omega_i$ of Definition~\ref{def:marked_sample}, with $\omega_i=1$ on $\mathcal U$. Retain $i\in\mathcal J$ independently with probability $\min(1,\exp(R^{.32})Y_i^+)$ for $Y_i^+:=\omega_i X_i(0,h_0)$.
\end{definition}

\begin{definition}[Root weights]
\label{def:angular_weights}
For the sample from $\mathcal J$ in Definition~\ref{def:angular_short_sample}, set $\Omega_i$ to $\omega_i$ divided by the retention probability on retained rows, zero on omitted rows including zero records and $\omega_i$ outside $\mathcal J$. Set $\pi_i:=\Omega_i X_i(y_*)$. The root moments at $y_*$ are the angular vector, the $\nu_i^c$ sum and the $z_i z_i^\top$ sum in Frobenius norm.
\end{definition}

\begin{lemma}[Retained rows]
\label{lem:angular_selection}
For trials of Definition~\ref{def:angular_short_list}, at most $e^{2R^{.32}}$ records from $\mathcal J$ preserve $H(y-y_*)$ uniformly on $\mathcal Y$ and the root moments of Definition~\ref{def:angular_weights} up to negligible error.
\end{lemma}
\begin{proof}
Let $\Omega_i$ be the sampling multipliers and $\pi_i:=\Omega_i X_i(y_*)$ as in Definition~\ref{def:angular_weights}.
We have
\[
 \sum_{i\in\mathcal J}Y_i^+\le \exp(O(R^{.27})),\qquad
 \omega_i X_i(y)\le \exp(O(\sqrt D))Y_i^+
           \quad(i\in\mathcal J,\ y\in\mathcal Y).
\]
Indeed the mass on $\nu_i^c>\delta_s$ is at most
$\exp(R^{.26})/\delta_s$ by the choice of $h_0$. On the rest,
the ratio between $X_i(0,h_0)$ and $X_i(y_*)$ is at most
$\exp(O(\sqrt D))$ by the log derivative bound in
Lemma~\ref{lem:scalar_response}. The Gaussian test has
$j_i\le\poly(R)\|Q^\top z_i\|$ and
$\sum_i\omega_i X_i(y_*)\|Q^\top z_i\|^2\le C D^{1/3}$ by
Frobenius Cauchy--Schwarz on the two matrices
$\sum_i\omega_i X_i(y_*)z_i z_i^\top$ and $QQ^\top$.
The second estimate follows by monotonicity in $h_c$ and
the same angular log derivative bound.

The length retained from $\mathcal J$
is at most $\exp(2R^{.32})$ except with negligible probability,
by the first estimate and Markov's inequality.

This selection
transfers $H(y-y_*)$ uniformly on $\mathcal Y$ up to a
negligible additive error. At $y_*$ it also transfers the
angular vector, the sum with coefficients $\nu_i^c$, and the
matrix with coefficients $z_i z_i^\top$ in Frobenius norm.
In fact the summands before the new selection, including
the first derivative of the summand of $H$, are bounded by
$\exp(O(\sqrt D))Y_i^+$ in the corresponding norms. At a
fixed $y$ the expected squared norm of the sampling error is
at most $\exp(-R^{.32}+O(R^{.27}))$, by independence. For
the uniform assertion each randomized scalar summand is
bounded by $\exp(-R^{.32}+O(\sqrt D))$. The symmetrization
and count argument of Lemma~\ref{lem:matrix_weights}
gives error $\exp(-R^{.29})$ with failure probability
at most $\exp(-\exp(cR^{.32}))$ at a fixed point. Use a net of
mesh $\exp(-R^{.30})$ in the polynomial dimensional domain.
The log cardinality is polynomial in $R$ and the selected
envelope mass is at most $\exp(R^{.28})$ by Markov's
inequality. The derivative bound gives the uniform assertion.
These estimates combine with the first selection in
Lemma~\ref{lem:scalar_pilot}.
\end{proof}

\begin{lemma}[Root moments]
\label{lem:angular_root_moments}
For the retained weights $\pi_i$ of Lemma~\ref{lem:angular_selection}, $\|u\sum_i\pi_i z_i\|\le C$, $\sum_i\pi_i\nu_i^c\le C$ and $\|\sum_i\pi_i z_i z_i^\top\|_\F\le C$.
\end{lemma}
\begin{proof}
The enlarged caps bound the angular vector, the scalar sum and the Frobenius norm of the Gram matrix before sampling. Lemma~\ref{lem:angular_selection} transfers all three bounds to the retained weights with negligible error.
\end{proof}

\begin{lemma}[Projected moment]
\label{lem:angular_projected_moment}
For the weights $\pi_i$ of Lemma~\ref{lem:angular_root_moments} and $Q$ satisfying Definition~\ref{def:correction_quality}, $\sum_i\pi_i\|Q^\top z_i\|^2\le CD^{1/3}$.
\end{lemma}
\begin{proof}
Let $M_z:=\sum_i\pi_i z_i z_i^\top$. Lemma~\ref{lem:sampled_correction} gives the bounds on $Q$ in Definition~\ref{def:correction_quality}. For each eigenvalue $\lambda$ of $QQ^\top$, $\lambda^2\le\|Q\|_{\op}^{4/3}\lambda^{4/3}$. Thus $\|QQ^\top\|_\F^2\le CD^{2/3}$ by summation. We obtain
\[
 \sum_i\pi_i\|Q^\top z_i\|^2
 =\tr[M_zQQ^\top]
 \le\|M_z\|_\F\|QQ^\top\|_\F
 \le CD^{1/3},
\]
where the equality follows by expanding $M_z$, the first inequality by Frobenius Cauchy--Schwarz and the last by Lemma~\ref{lem:angular_root_moments} and the bound just proved. All $z_i$ have bounded norm.
\end{proof}

\begin{lemma}[Omitted coordinates]
\label{lem:angular_omission}
Outside $\mathcal J$ of Lemma~\ref{lem:angular_selection}, omitting the last coordinate and retaining the scalar constant changes the root equation and pairing on $\mathcal Y$ by negligible errors.
\end{lemma}
\begin{proof}
Let $\mathcal J$ be the set of marked rows subject to resampling and $\Omega_i$ the
multipliers in Definitions~\ref{def:angular_short_sample} and~\ref{def:angular_weights}.
Before the random maps we simplify the rows outside
$\mathcal J$. On these rows
$\nu_i^c\le\delta_s$ and, except on a set of exponentially small
$\pi_i$ mass, $\|Q^\top z_i\|\le\delta_s^{1/4}$. Indeed on
$\mathcal M\setminus\mathcal J$ use the Gaussian density estimate
\[
 \E[\sum_{i:j_i\le\delta_s,\ \|Q^\top z_i\|>\delta_s^{1/4}}
            X_i(y_*)]
 \le C\delta_s^{1/4}\sum_i X_i(y_*)\|Q^\top z_i\|^2 .
\]
The probability of a miss at norm $l>\delta_s^{1/4}$ is
at most $C\delta_s/l\le C\delta_s^{1/4}l^2$. The first
selection is unbiased conditionally on its input, so Markov's
inequality gives the assertion also after selection. We include
this estimate in the event for the preliminary data, before
conditioning on that data in the remaining calculations. On
$\mathcal U$ use Lemma~\ref{lem:scalar_pilot}. On the exceptional
rows a factor $\poly(D)\exp(O(\sqrt D))$ still leaves negligible
mass.

For $i\notin\mathcal J$ discard the last component of $a_i^\circ$.
Keep the constant $\sum_{i\notin\mathcal J}\Omega_i
\nu_i^c X_i(0,0)$ in the last component of the sum in the
equation. The estimates are unchanged up to negligible errors
in the equation at $y_*$ and the pairing on $\mathcal Y$.
In fact $\sum_{i\notin\mathcal J}\pi_i(\nu_i^c)^2\le C\delta_s$.
Omitting the scalar tilt changes the angular moment negligibly
by Cauchy--Schwarz against the angular Gram matrix in Lemma~\ref{lem:angular_root_moments}. Freezing the last component
costs at most
\[
 C\exp(C\sqrt D)
 \sum_{i\notin\mathcal J}\pi_i\nu_i^c
       (\nu_i^c+\sqrt D\|Q^\top z_i\|).
\]
This is negligible by Cauchy--Schwarz and Lemma~\ref{lem:angular_projected_moment}. The same bound applies to
the discarded scalar part in $H$ and to the change in its
angular part, by the log derivative bound. A fixed polynomial
factor is harmless here. We use the simplified rows in what
follows, keeping their constant separately and using $\pi_i$
for their corresponding root masses. Thus Lemmas~\ref{lem:angular_selection}--\ref{lem:angular_projected_moment} remain valid.
\end{proof}

\begin{definition}[Independent maps]
\label{def:angular_maps}
Set $D_p:=I-\Gamma^\top M\Gamma$ and $P_0:=(I-D_p)Q$. Take independent copies of $W_X$ in Definition~\ref{def:inverse_arrays} with width $K_a:=\lceil C_aD^2\rceil$ for large $C_a$ depending on small $\eta>0$. Set $R_j:=W_XP_0$ and $E_j:=R_j-Q$ for copy $j$. For moments use $W_X^\circ$ with disagreement probability at most $\exp(-\Omega(K_a))$ per array by Lemma~\ref{lem:inverse_smooth}.
\end{definition}

\begin{lemma}[Fixed vectors]
\label{lem:angular_map_estimates}
For the auxiliary map $E_j$ of Definition~\ref{def:angular_maps}, fixed $d,v$ and $2\le q\le K_a$, $\|d^\top E_j^\top v\|_{L^q}\le C\eta\sqrt q\|Qd\|\|v\|/D$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:inverse_width} with $P=P_0d$, $\mathcal V=\{v\}$ and $p=q$. Since $(I-D_p)^{-1}P_0=Q$ and $\|P_0d\|\le C\|Qd\|$, the bound is $C\sqrt{q/K_a}\|Qd\|\|v\|$. The choice of $C_a$ in Definition~\ref{def:angular_maps} gives the claim.
\end{proof}

\begin{lemma}[Matrix inputs]
\label{lem:map_matrix}
For $E_j,q$ of Lemma~\ref{lem:angular_map_estimates} and fixed $V,v$, the $L^q$ norm of $\|V^\top E_j^\top v\|$ is at most $C\eta(\sqrt q\|QV\|_{\op}+\|QV\|_\F)\|v\|/D$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:inverse_width} to $P=P_0V$ and $\mathcal V=\{v\}$. Multiplication by $I-D_p$ increases both norms of $QV$ by at most a constant. Now use $K_a\ge C_a D^2$ as in Definition~\ref{def:angular_maps}.
\end{proof}

\begin{lemma}[Images of sets]
\label{lem:map_width}
For fixed bounded $\mathcal V$ and the auxiliary map of Definition~\ref{def:angular_maps}, $\|\sup_{v\in\mathcal V}\|\sqrt D E_j^\top v\|\|_{L^D}\le C\eta(r(\mathcal V)+w(\mathcal V)/\sqrt D)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:inverse_width} with $P=P_0$ and $p=D$. The operator and Frobenius norms of $P_0$ are $O(1)$ and $O(\sqrt D)$, respectively, by the bounds on $Q$ and $D_p$. Multiplying the width estimate by $\sqrt D$ gives the claim since $K_a\ge C_aD^2$ with $C_a$ sufficiently large.
\end{proof}

\begin{lemma}[Operator norm]
\label{lem:map_operator}
For fixed $U$ and $E_j$ of Definition~\ref{def:angular_maps}, except with probability $e^{-\Omega(D)}$ we have $\|\sqrt D E_j^\top U\|_{\op}\le C\eta(\|U\|_{\op}+\|U\|_\F/\sqrt D)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:map_width} to the image of the unit ball under $U$. Its radius is $\|U\|_{\op}$ and its Gaussian width is at most $\|U\|_\F$ by Cauchy--Schwarz. Markov's inequality at moment $D$ and the disagreement bound in Definition~\ref{def:angular_maps} give the result.
\end{proof}

\begin{lemma}[Frobenius norm]
\label{lem:map_frobenius}
For fixed $U$ and $E_j$ of Definition~\ref{def:angular_maps}, $\|\sqrt D E_j^\top U\|_\F\le C\eta\|U\|_\F$ except with probability $e^{-\Omega(D)}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:map_width} to each column and use Minkowski's inequality in $L^{D/2}$ for the sum of squared column norms. Apply Markov's inequality as in Lemma~\ref{lem:map_operator}.
\end{proof}

\begin{lemma}[Fixed input tail]
\label{lem:map_vector_tail}
For fixed $U,d$, $2\le q\le K_a$ and auxiliary $E_j$ of Definition~\ref{def:angular_maps}, $\|\sqrt D U^\top E_j d\|\le C\eta D^{-1/2}(\sqrt q\|U\|_{\op}+\|U\|_\F)\|d\|$ except with probability $e^{-q}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:inverse_width} with $P=P_0d$, $p=q$ and the image of the unit ball under $U$. Its radius and width are bounded as in Lemma~\ref{lem:map_operator}. Since $\|P_0d\|\le C\|d\|$, the stated threshold bounds $e$ times the $L^q$ norm after increasing $C$. Apply Markov's inequality.
\end{proof}

\begin{lemma}[Computed maps]
\label{lem:map_precision}
For independent negligible Frobenius error in $D_p$ and precise middle inverses, Lemmas~\ref{lem:angular_map_estimates}--\ref{lem:map_vector_tail} incur negligible error with exceptions as in Definition~\ref{def:angular_maps}.
\end{lemma}
\begin{proof}
These bounds allow a fixed negligible Frobenius error in $D_p$,
independent of the Gaussian columns. The resulting deterministic
error in $(I-D_p)^{-1}P_0$ has the form $TQ$ with negligible
$\|T\|_{\op}$ by the inverse identity. Also use the computed
middle matrix in $W_X$ to arbitrary inverse polynomial precision
as in Lemma~\ref{lem:inverse_bisection}. Indeed its error, cut
off at the indicated precision, contributes at most that
precision times
$\|X^\top P_0 V\|_{\op}\sup_{v\in\mathcal V}\|X^\top v\|$
to the test with input $P_0V$. The Gaussian column estimates
of Lemma~\ref{lem:gaussian_columns} at moment $2q$ give bounds
$C(\|QV\|_{\op}+\|QV\|_\F/\sqrt{K_a})$ and
$C(r(\mathcal V)+w(\mathcal V)/\sqrt{K_a})$, respectively.
Thus the same estimates hold for the actual maps, using
auxiliary versions for moments and charging the common
exceptional events only once. We always use the same computed
map for all occurrences of a given index $j$.
\end{proof}

\begin{definition}[Partition]
\label{def:angular_partition}
On the retained $\mathcal J$ take $\delta_1:=1/50$, $\delta_2:=1/25$, an independent preliminary map $R'$ and $k_0$ fresh standard Gaussian vectors $g_l$ shared across trials for large fixed $k_0$. Include $i$ in $\mathcal I$ if $\sqrt D\|(R')^\top z_i\|>1$, $\nu_i^c/u>D^{-\delta_1}$ or $\max_l|g_l^\top Q^\top z_i|>D^{-1/2-2\delta_1}$. Set $\mathcal S:=\mathcal I^c$, $\mathcal S_m:=\mathcal S\cap\mathcal J$.
\end{definition}

\begin{lemma}[Row partition]
\label{lem:angular_separation}
For the partition $\mathcal I,\mathcal S$ of Definition~\ref{def:angular_partition} with failure budget from Definition~\ref{def:angular_short_list}, $\sum_{\mathcal I}\pi_i\le CD^{3/2-1/25}$ and $\|a_i^\circ\|\le CD^{-1/50}$ on $\mathcal S$ outside negligible mass.
\end{lemma}
\begin{proof}
Let $\mathcal I$ be the records selected by the tests in Definition~\ref{def:angular_partition}
and $\mathcal S:=\mathcal I^c$ on the retained rows. Let $\delta_1:=1/50$ and $\delta_2:=1/25$.
The retained records satisfy the sampling bounds of Lemma~\ref{lem:angular_selection}.
By
Lemma~\ref{lem:map_operator} and the length bound, with
high probability this test misses no row with
$\sqrt D\|Q^\top z_i\|>2$ and only accepts rows with
$\sqrt D\|Q^\top z_i\|>1/2$.
We prove
\[
 \sum_{i\in\mathcal I}\pi_i\le C D^{3/2-\delta_2},\qquad
 \|a_i^\circ\|\le C D^{-\delta_1}\quad(i\in\mathcal S)
\]
where the second assertion allows negligible exceptional mass.
For the first assertion the scalar test contributes at most
$CD^{\delta_1}$. Rows with $l_i:=\|Q^\top z_i\|
\ge D^{-1/2-3\delta_1}$ contribute at most $CD^{4/3+6\delta_1}$
by Lemma~\ref{lem:angular_projected_moment}. For smaller $l_i$
the Gaussian acceptance probability is at most
$C l_i^2\exp(-cD^{2\delta_1})$ by the scalar Gaussian tail,
absorbing a polynomial factor.

For the second assertion the
probability of missing a row with $l_i>D^{-1/2-\delta_1}$ is
at most $(C D^{-\delta_1})^{k_0}$ by the Gaussian density
bound. Such rows have polynomial total mass. Markov's
inequality proves both assertions. The exceptions on
$\mathcal S_m$ have bounded $\|a_i^\circ\|$ by the preliminary
test. Hence even their zero-tilt values cost negligible mass.

On the shorter records all new maps satisfy
$\sqrt D\|E_j^\top z_i\|\le C\eta$ by
Lemma~\ref{lem:map_operator}. In estimates below we may
therefore ignore the exceptions on $\mathcal S_m$. Outside
$\mathcal J$ the earlier exponential estimate covers the larger
tilts.
\end{proof}

\begin{definition}[Root response]
\label{def:angular_response}
After Lemma~\ref{lem:angular_omission} omit zero weights. Set $G_i(P_i(y)):=u\Omega_iX_i(y)$, $\pi_i\psi_i(p):=G_i(P_i(y_*)+p)$, $d_i:=-\psi_i'(0)$ and $\mu_i:=\pi_i d_i$. For $p:=P_i(y-y_*)$ set $H_\Lambda:=\sum_{i\in\Lambda}\pi_i p(u-\psi_i(p))$.
\end{definition}

\begin{lemma}[Response derivatives]
\label{lem:angular_slopes}
For $\psi_i,d_i$ of Definition~\ref{def:angular_response}, $\psi_i(0)=u$ and $0<d_i\le C$. On fixed bounded intervals $\log\psi_i,\log(-\psi_i')$ are uniformly Lipschitz and $|\psi_i^{(l)}|\le C_ld_i$ for fixed $l\ge1$.
\end{lemma}
\begin{proof}
Since $u\beta=\tau\le C$, we have
$0<d_i\le C$ and both $\log\psi_i$ and $\log(-\psi_i')$
are Lipschitz with a fixed constant, by
Lemma~\ref{lem:scalar_response}. On any fixed bounded interval
$|\psi_i^{(l)}|\le C_l d_i$ for every fixed $l\ge1$.
These estimates require no lower bound on $\beta$.
In particular the selected pairing is the sum of the
nonnegative quantities $\pi_i p(u-\psi_i(p))$ at
$p=P_i(y-y_*)$. We use $H_{\mathcal S},H_{\mathcal I}$ for
the corresponding partial sums.
\end{proof}

\begin{definition}[Perturbed arguments]
\label{def:angular_arguments}
Let $y_c=(x_c,\bar h_c)$ and use the independent arrays
$R_0,R_1,\ldots,R_k$ with $k\ge2$ fixed below. Define
\[
 \begin{aligned}
 n_{ij}(x)&:=\sqrt D z_i^\top E_j x,\qquad
 a_{ij}:=a_i^\circ+(\sqrt D E_j^\top z_i,0),\\
 T_{ij}(y)&:=P_i(y_c)+a_{ij}^\top(y-y_c)
            =P_i(y)+n_{ij}(x-x_c).
 \end{aligned}
\]
\end{definition}

\begin{definition}[Paired response]
\label{def:angular_pair_response}
Let $a_{i0}:=a_i^\circ+(\sqrt D E_0^\top z_i,0)$ be the left factor as in Definition~\ref{def:angular_arguments}. On $\mathcal I$ set

\[
 \widehat G_i(y):=2G_i((T_{i1}(y)+T_{i2}(y))/2)
                     -(G_i(T_{i1}(y))+G_i(T_{i2}(y)))/2 .
\]
\end{definition}

\begin{definition}[Polynomial response]
\label{def:angular_lists_response}
On $\mathcal S$ extend Definition~\ref{def:angular_pair_response} with $b_{il}:=G_i^{(l)}(0)/l!$ by

\[
 \widehat G_i(y):=b_{i0}+b_{i1}T_{i1}(y)
   +{\bf1}_{i\in\mathcal S_m}\sum_{l=2}^k
                             b_{il}\prod_{j=1}^l T_{ij}(y).
\]
\end{definition}

\begin{definition}[The field for the angular calculation]
\label{def:angular_field}
Let $c_0$ be the retained scalar constant outside $\mathcal J$.
For the responses $\widehat G_i(y)$ of Definition~\ref{def:angular_lists_response}, define
\[
 \mathcal F(y):=y-(0,c_0)+(\sqrt D E_0^\top W_c,0)
                  -\sum_i a_{i0}\widehat G_i(y).
\]
We seek a point of $\mathcal Y$ with
$\mathcal F(y)^\top(v-y)\ge-D^{-J}$ for all $v\in\mathcal Y$.
\end{definition}

\begin{lemma}[Compressed field]
\label{lem:angular_field}
For the compressed field $\mathcal F$ of Definition~\ref{def:angular_field} there is $y\in\mathcal Y$ with $\mathcal F(y)^\top(v-y)\ge0$ for every $v\in\mathcal Y$ of Definition~\ref{def:angular_domain}.
\end{lemma}
\begin{proof}
The field in Definition~\ref{def:angular_field} is continuous by Lemma~\ref{lem:angular_slopes}. The exact inequality with zero error has a solution by Lemma~\ref{lem:brouwer}
applied to Euclidean projection of
$y-\mathcal F(y)$ onto $\mathcal Y$.
\end{proof}

\begin{definition}[Appended coordinate]
\label{def:angular_appended}
Fix a sublist $\Lambda$ of
rows with $\nu_i^c\le u\sqrt D$. For this purpose append
$\nu_i^c/(u\sqrt D)$ to $z_i$, append a diagonal block $1$
to $Q$ and a zero block to $E_j$. In the next estimates use
$z_i,Q,E_j$ for these extended objects, so
$a_i^\circ=\sqrt D Q^\top z_i$ and we may write $n_{ij}(y)$
for $n_{ij}(x)$.
\end{definition}

\begin{definition}[Matrices on a sublist]
\label{def:angular_matrices}
For the extended rows $z_i$ and map $Q$ of Definition~\ref{def:angular_appended}, take standard Gaussian $g$ and set
\[
 \begin{gathered}
 C_\Lambda:=\sum_{\Lambda}\mu_i z_i z_i^\top,\quad
 K_\Lambda:=I+D Q^\top C_\Lambda Q,\quad
 L_\Lambda:=K_\Lambda^{-1/2},\quad
 T_\Lambda:=\sqrt D C_\Lambda^{1/2} Q L_\Lambda,\\
 J_\Lambda:=C_\Lambda^{1/2}T_\Lambda,\qquad
 C_g:=\sum_\Lambda\mu_i(g^\top z_i)^2 z_i z_i^\top .
 \end{gathered}
\]
\end{definition}

\begin{lemma}[Left perturbation]
\label{lem:angular_left_map}
For fixed $\Lambda$ of Definitions~\ref{def:angular_appended}--\ref{def:angular_matrices} with the failure budget of Definition~\ref{def:angular_short_list}, $\|DE_j^\top C_\Lambda Qv\|\le C\eta(\|(K_\Lambda-I)^{1/2}v\|+D^{-1/16}\|v\|_{K_\Lambda})$ uniformly in $v$.
\end{lemma}
\begin{proof}
For the sublist $\Lambda$ and matrices $C_\Lambda,L_\Lambda,C_g$ of
Definition~\ref{def:angular_matrices}, let $T_\Lambda:=\sqrt D C_\Lambda^{1/2}Q L_\Lambda$.
The norm and Gram bounds of Definition~\ref{def:correction_quality} and Lemma~\ref{lem:angular_root_moments} persist with a constant
change. Indeed the added diagonal entry of the Gram is at most
$C/(u\sqrt D)$ and the mixed block is bounded by Cauchy--Schwarz.
The map estimates apply by projection to the old coordinates.
We have
$\|T_\Lambda\|_{\op}\le1$,
$\|T_\Lambda\|_\F^2\le D\tr[C_\Lambda QQ^\top]\le CD^{4/3}$
and $\E[\|C_g\|_\F^2]\le C$, the latter by expanding the
squared norm and bounding each fourth Gaussian moment.

For any
fixed $|c_i|\le C$ and $C_\phi:=\sum_\Lambda\mu_i c_i z_i z_i^\top$
we have
\[
 \|\sqrt D C_\phi Q L_\Lambda\|_{\op}\le C,\qquad
 \|\sqrt D C_\phi Q L_\Lambda\|_\F\le C D^{1/3}.
\]
Indeed $C_\phi=C_\Lambda^{1/2} B C_\Lambda^{1/2}$ for
some $\|B\|_{\op}\le C$ by comparison of quadratic forms.
Frobenius Cauchy--Schwarz bounds the squared Frobenius norm by
$\|C_\Lambda\|_\F\|B T_\Lambda T_\Lambda^\top B^\top\|_\F$.

In particular by splitting $J_\Lambda$ at singular value
$D^{-1/16}$, uniformly in $v$,
\[
 \|D E_j^\top C_\Lambda Q v\|
 \le C\eta(\|(K_\Lambda-I)^{1/2}v\|
                    +D^{-1/16}\|v\|_{K_\Lambda}).
\]
For the larger singular values apply Lemma~\ref{lem:map_operator} on the left singular isometry,
of rank $O(D^{2/3+1/8})$, and use
$\|J_\Lambda K_\Lambda^{1/2}v\|\le
 C\|(K_\Lambda-I)^{1/2}v\|$. For the other part use the same
estimate directly with the Frobenius bound on $J_\Lambda$.
\end{proof}

\begin{lemma}[Mixed moments]
\label{lem:angular_width_estimates}
For $\Lambda$ of Lemma~\ref{lem:angular_left_map}, $\sum_\Lambda\mu_i\min(1,P_i(v)^2)n_{ij}(d)^2\le C\eta^2\|d\|^2$ for $\|v\|\le C$. If $\sum_\Lambda\pi_i\le CD^{3/2}$, then $\sum_\Lambda\mu_i|n_{ij}(d)|^3\le C\eta^3\|d\|^3$.
\end{lemma}
\begin{proof}
Assume $\|v\|\le C$. For the sublist $\Lambda$ let $C_\Lambda$ be its weighted Gram matrix
and $L_\Lambda:=K_\Lambda^{-1/2}$ as in Definition~\ref{def:angular_matrices}.
Use the extended coordinates and Gaussian moment bound of Lemma~\ref{lem:angular_left_map}.
For $\|v\|\le C$ and all $d$,
\[
 \sum_\Lambda\mu_i\min(1,P_i(v)^2)n_{ij}(d)^2
                       \le C\eta^2\|d\|^2 .
\]
To prove it take for $\mathcal V$ in
Lemma~\ref{lem:map_width} the union, over these $v$,
of the images of the unit ball under the matrices with columns
$\sqrt{\mu_i}\min(1,|P_i(v)|)z_i$. The radius is bounded by
$\|C_\Lambda\|_{\op}^{1/2}$. The squared width is at most
$CD\E[\|Q^\top C_g Q\|_{\op}]\le CD$. When
$\sum_\Lambda\pi_i\le C D^{3/2}$ also
\[
 \sum_\Lambda\mu_i |n_{ij}(d)|^3\le C\eta^3\|d\|^3.
\]
Here take the images $\sum_\Lambda\mu_i t_i z_i$ with
$\sum_\Lambda\mu_i |t_i|^{3/2}\le1$. The radius is bounded by
duality since for every unit $v$ the sum
$\sum_\Lambda\mu_i |v^\top z_i|^3$ is bounded by the pointwise
norm and the Gram bound. The width is at most
$(\sum_\Lambda\mu_i\E[|g^\top z_i|^3])^{1/3}\le C\sqrt D$.
\end{proof}

\begin{lemma}[Independent maps]
\label{lem:double_width}
For fixed $\Lambda$ of Definitions~\ref{def:angular_appended}--\ref{def:angular_matrices} and fixed uniformly bounded Lipschitz $f_i$, $\|DE_j^\top(\sum_\Lambda\mu_i f_i(P_i(v))z_i z_i^\top)E_l\|_{\op}\le C\eta^2$ for $j\ne l$ and $\|v\|\le C$.
\end{lemma}
\begin{proof}
For two distinct indices $j,l$ and fixed bounded Lipschitz
functions $f_i$ with uniformly bounded Lipschitz constants,
uniformly in $\|v\|\le C$,
\begin{equation}\label{eq:angular_double_width}
 \|D E_j^\top C(v)E_l\|_{\op}\le C\eta^2,\qquad
 C(v):=\sum_\Lambda\mu_i f_i(P_i(v))z_i z_i^\top .
\end{equation}
For the constant part $f_i(0)$ use
Lemma~\ref{lem:map_frobenius} twice, first on the constant
matrix of bounded Frobenius norm and then on its product with
$\sqrt D E_l$. For the rest assume $f_i(0)=0$.
Conditional on $E_l$ take for $\mathcal V$ the vectors
$\sqrt D C(v)E_l d$ with $\|d\|\le1$. Their radius is
$O(\eta)$ by Lemma~\ref{lem:angular_width_estimates} and
Cauchy--Schwarz with the Gram bound. To bound their width
fix $g$ and define $\mathcal W_g:=\{C(v)g:\|v\|\le C\}$. Then
\[
 r(\mathcal W_g)\le C\sqrt D\|C_g\|_{\op}^{1/2},\qquad
 w(\mathcal W_g)\le C\sqrt D\|C_g^{1/2}Q\|_\F .
\]
The first assertion follows by Cauchy--Schwarz with the same
Gram bound. For the second, the squared Gaussian increment
between $v$ and $v'$ is at most
$CD\|C_g^{1/2}Q(v-v')\|^2$ by the Lipschitz and Gram bounds.
Apply the Gaussian comparison in the proof of
Lemma~\ref{lem:gaussian_bilinear} to the two signs separately,
using zero at $v=0$. Consequently
\[
 \|w(\mathcal V)\|_{L^D}
 \le \E_g[\|\sup_{b\in\mathcal W_g}
                        \|\sqrt D E_l^\top b\|\|_{L^D}]
 \le C\eta\sqrt D ,
\]
where the first step follows from Minkowski's inequality and
the second follows from Lemma~\ref{lem:map_width},
$\|Q\|_\F\le C\sqrt D$ and the fourth moment bound for $C_g$.
Apply Lemma~\ref{lem:map_width} to $E_j$ conditionally
to obtain Eq.~\eqref{eq:angular_double_width}.
\end{proof}

\begin{definition}[Clipped linear cost]
\label{def:linear_cost}
For a sublist $\Lambda\subset\mathcal I$ as in Lemma~\ref{lem:angular_left_map}, set $A_\Lambda(v):=\sum_{i\in\Lambda}\mu_i\min(P_i(v)^2,|P_i(v)|)$.
\end{definition}

\begin{lemma}[Linear terms]
\label{lem:linear_width}
Let $A:=A_\Lambda(v)$ be the cost of Definition~\ref{def:linear_cost}. For every $\|v\|\le C$ and every $d$, $|\sum_\Lambda\mu_i P_i(v)n_{ij}(d)|\le C\eta\|d\|(\sqrt A+\|v\|+A)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:linear_cost} it suffices to bound the linear form for $\|v\|\le C$ and all $d$.
Take $\varphi$ to be clipping to $[-1,1]$ and use the set
of vectors
\[
 \frac{\sum_\Lambda\mu_i z_i\varphi(P_i(v))}
              {\sqrt{A_\Lambda(v)}+\|v\|}\qquad(v\ne0).
\]
Its radius is bounded by Cauchy--Schwarz. The linear part
before clipping has width at most
$\sqrt D\|C_\Lambda Q\|_\F\le C\sqrt D$. For the remainder,
before division the absolute inner product with $g$ is at most
\[
 \sqrt{A_\Lambda(v)}
 (\sum_\Lambda\mu_i P_i(v)^2(g^\top z_i)^2)^{1/2}
 \le C\sqrt{D A_\Lambda(v)}\|v\|\|C_g\|_{\op}^{1/2}.
\]
Indeed $|P_i(v)|\le P_i(v)^2$ on the support of the remainder.
Hence the width is $O(\sqrt D)$. Apply
Lemma~\ref{lem:map_width} and undo the clipping at cost
$C\eta\|d\| A_\Lambda(v)$ by the individual short record bounds.
\end{proof}

\begin{definition}[Comparison point]
\label{def:angular_comparison_point}
With unextended coordinates let $C_x:=\sum_i\mu_i z_i z_i^\top$, $K_x:=I+DQ^\top C_xQ$, $T_x:=\sqrt D C_x^{1/2}QK_x^{-1/2}$, $v_0:=W(y_*)-W_c$ and $e_0:=(\sqrt D E_0^\top v_0,0)$. Set $\Pi:=\mathbf1_{[0,D^{-1/20}]}(K_x-I)$, $e:=(\Pi(e_0)_x,0)$ and $b_i:=P_i(e)$.
\end{definition}

\begin{lemma}[Comparison point]
\label{lem:angular_displacement}
The left array with projection $\Pi$ of Definition~\ref{def:angular_comparison_point} gives $y_*+e\in\mathcal Y$ with the directional bounds of Definition~\ref{def:angular_accuracy} and $\|e-e_0\|\le D^{-1/20}m_0$.
\end{lemma}
\begin{proof}
Let $v_0:=W(y_*)-W_c$, $e_0:=(\sqrt D E_0^\top v_0,0)$ and
$e:=(\Pi\sqrt D E_0^\top v_0,0)$, where $\Pi$ is the spectral projection of
Definition~\ref{def:angular_comparison_point}. Let $b_i:=P_i(e)$ and take $\eta$ sufficiently small.
The vectors $e_0,e$ and the scalars $b_i$ depend only on the left array and prior data.
We first prove
\begin{equation}\label{eq:angular_reference}
 \|e\|\le C\eta\|v_0\|,\qquad \|e-e_0\|\le D^{-1/20}m_0.
\end{equation}
The first bound in Eq.~\eqref{eq:angular_reference} follows from Lemma~\ref{lem:map_operator}.
We have $\|T_x\|_{\op}\le1$ and
$\|T_x\|_\F^2\le C D^{4/3}$ as above.

For $\|B'\|_{\op}\le2$, split $Q$ according to whether its squared
singular values $\lambda$ exceed $D^{-1/2}$. Above this threshold,
$\lambda\le D^{1/6}\lambda^{4/3}$ and $\|T_x B'\|_{\op}\le2$.
The remaining part of $Q$ has operator norm at most $D^{-1/4}$,
and $\|T_x B'\|_\F\le2\|T_x\|_\F$.
We have
\[
 \|T_x B'Q^\top\|_\F^2
 \le 4D^{1/6}\tr[(QQ^\top)^{4/3}]
                   +4D^{-1/2}\|T_x\|_\F^2
 \le C D^{5/6},
\]
where the first step follows by adding the squared Frobenius norms
of the two parts, which are orthogonal. The second step follows from
$\tr[(QQ^\top)^{4/3}]\le CD^{2/3}$ in Definition~\ref{def:correction_quality}
and $\|T_x\|_\F^2\le CD^{4/3}$, since
$1/6+2/3=4/3-1/2=5/6$.
As $I-\Pi\preceq2D^{1/20}T_x^\top T_x$ this
gives $\|Q(I-\Pi)\|_\F^2\le C D^{5/6+1/20}$. Apply Lemma~\ref{lem:map_matrix} with $V=I-\Pi$ at
$q=D^{1/4}$ and use Markov's inequality for the bound on $\|e-e_0\|$. The fixed-vector estimate of Lemma~\ref{lem:angular_map_estimates}
with $d=\Pi f_x$ gives the assertion for $f=(f_x,f_h)$.

Choose $\eta$ sufficiently small so that $y_*+e\in\mathcal Y$.
This uses angular clearance only.
\end{proof}

\begin{lemma}[Weighted displacement]
\label{lem:angular_weighted_shift}
For $b_i=P_i(e)$ of Definition~\ref{def:angular_comparison_point} and any fixed $C'>0$, $\sum_i\mu_i b_i^2\exp(C'|b_i|)\le a_0^2$ with $a_0:=D^{-1/16}m_0$ under the failure convention of Definition~\ref{def:angular_short_list}.
\end{lemma}
\begin{proof}
With $v_0,\Pi$ as in Definition~\ref{def:angular_comparison_point}, define $\sigma_i:=\|Q\Pi Q^\top z_i\|$.
We have
\[
 \|b_i\|_{L^q}\le C\sqrt q\,\sigma_i\|v_0\|,\qquad
 \sum_i\mu_i\sigma_i^2
   = D^{-1}\|T_x K_x^{1/2}\Pi Q^\top\|_\F^2\le CD^{-1/6},
\]
where the bound on $b_i$ follows from Lemma~\ref{lem:angular_map_estimates}.
In the sum, the first step follows by expanding $C_x=\sum_i\mu_i z_i z_i^\top$
in Definition~\ref{def:angular_comparison_point}. The second step follows
by applying the $CD^{5/6}$ bound proved in Lemma~\ref{lem:angular_displacement} with $B'=K_x^{1/2}\Pi$, whose operator
norm is at most two.

Clip the normalized variables
$b_i/(\sigma_i\|v_0\|)$ to magnitude $C''\sqrt{K_a}$, taking
zero for a zero denominator. At $q=K_a$ a union bound over
$m\le\exp(O(D^2))$ rows shows that this changes no entry except
with negligible probability. The clipped variables have tails
at most $C\exp(-c s^2)$ at magnitude $s$ by Markov's inequality
at varying $q\le K_a$. Thus $b_i^2\exp(C'|b_i|)$ after clipping
has every fixed $L^p$ norm bounded by
$C_p\sigma_i^2\|v_0\|^2$, since $\sigma_i$ and $\|v_0\|$ are
bounded. Minkowski and Markov at a sufficiently large fixed
$p$ give the stated bound since $D^{-1/6}=o(D^{-1/8})$.
\end{proof}

\begin{definition}[Row errors]
\label{def:angular_row_errors}
For $y\in\mathcal Y$ in Lemma~\ref{lem:angular_displacement}, set $r:=y-y_*-e$, $d_*:=y_*+e-y_c$, $p:=P_i(y-y_*)$, $s:=P_i(r)=p-b_i$, $l:=n_{i0}(r_x)$, $t_j:=n_{ij}(r_x)$, $f_j:=n_{ij}((d_*)_x)$, $n_j:=t_j+f_j$ and $\widehat\psi_i:=\widehat G_i(y)/\pi_i$.
\end{definition}

\begin{lemma}[Pairing identity]
\label{lem:angular_pair}
For $y\in\mathcal Y$ with $r,s,l,\widehat\psi_i$ of Definition~\ref{def:angular_row_errors}, $r^\top\mathcal F(y)=\|r\|^2+r^\top(e-e_0)+\sum_i\pi_i(s+l)(u-\widehat\psi_i)$ up to negligible error.
\end{lemma}
\begin{proof}
Conditional on $E_0$, the vector $d_*:=y_*+e-y_c$ of Definition~\ref{def:angular_row_errors} is fixed with $\|d_*\|\le Cm_0$.
The scalar tilt is $\beta P_i(y)$ and $y_*=\sum_i uX_i(y_*)a_i^\circ$ by Lemma~\ref{lem:angular_identity}.
For $y\in\mathcal Y$ we have, up to negligible error,
\[
 r^\top\mathcal F(y)=\|r\|^2+r^\top(e-e_0)
                      +\sum_i\pi_i(s+l)(u-\widehat\psi_i).
\]
This is Definition~\ref{def:angular_field} with the
selected equation at $y_*$ subtracted. The fixed negligible
error in its angular moment passes through $E_0$ by
Lemma~\ref{lem:map_operator}. The same left array for all
rows is important here.
\end{proof}

\begin{definition}[Polynomial field]
\label{def:angular_small_field}
With the appended coordinate as above use $K_{\mathcal S}$
and $L_{\mathcal S}$ on the small rows. Write
$S_{\rm pol}(y):=y-\sum_{i\in\mathcal S}a_{i0}\widehat G_i(y)$
locally for the polynomial field.
\end{definition}

\begin{lemma}[Polynomial derivative]
\label{lem:small_derivative}
On a fixed ball containing $\mathcal Y$ and zero, the field and matrices of Definitions~\ref{def:angular_small_field} and~\ref{def:angular_matrices} satisfy $\|L_{\mathcal S}(S_{\rm pol}'-K_{\mathcal S})L_{\mathcal S}\|_{\op}\le C_k(\eta+D^{-\delta_1})$.
\end{lemma}
\begin{proof}
Let $S_{\rm pol}(y):=y-\sum_{i\in\mathcal S}a_{i0}\widehat G_i(y)$ as in Definition~\ref{def:angular_small_field}.
We prove uniformly on a fixed
ball containing $\mathcal Y$ and zero that
\begin{equation}\label{eq:angular_small_derivative}
 \|L_{\mathcal S}(S_{\rm pol}'(y)-K_{\mathcal S})
                         L_{\mathcal S}\|_{\op}
                   \le C_k(\eta+D^{-\delta_1}).
\end{equation}
First set all $E_j$ equal to zero. The true derivatives differ
from those at $y_*$ by a relative $O(D^{-\delta_1})$ on the
nonexceptional rows by Lemma~\ref{lem:angular_separation} and log
derivative comparison. The noiseless Taylor error on
$\mathcal S_m$ is bounded by
$C_k\mu_i |P_i(y)|^{k+1}$, with exponent $k$ for the derivative
in the scalar argument. Since
$\sum_{\mathcal S}\mu_i P_i(y)^2\le CD\|y\|^2$, choosing $k$
sufficiently large gives negligible value and derivative errors
after multiplication by any required polynomial factors.
Outside $\mathcal J$ we retain just the affine term. Its
derivative discrepancy has negligible Frobenius norm in the
ambient Gram by the exponentially small tilt bound. The value
error before the left map also has negligible norm, since
\[
 \|\sum_{i\notin\mathcal J}z_i O(\mu_i P_i(y)^2)\|
 \le C(\sum_{i\notin\mathcal J}\mu_i P_i(y)^4)^{1/2}
\]
on the nonexceptional rows by the Gram bound. The exponential
exceptional mass accounts for the other rows. We only apply a
random left map to this value error at a fixed argument.

For the remaining terms expand the differentiated products in
true and random factors. Each coefficient is $\mu_i$ times a
bounded fixed scalar, since $|b_{il}|\le C_k\mu_i$ for $l\ge1$
on the retained small records. The first derivative coefficient
off $\mathcal J$ may be used as a fixed weight, equal to
$-\mu_i$ up to a negligible Gram error. Each random slot has
a distinct array in a product. We use the following observation.
For $b\ge2$ and $|c_i|\le C_k$,
\[
 \begin{aligned}
 \|\sum_{\mathcal S}\mu_i c_i z_i^{\otimes b}\|_\F&\le C_k,\\
 \|\sum_{\mathcal S_m}\mu_i c_i a_i^\circ
                         \otimes z_i^{\otimes b}\|_\F
                      &\le C_k D^{-\delta_1}.
 \end{aligned}
\]
Indeed in the squared norm the sum of
$\mu_i\mu_j |z_i^\top z_j|^b$ is at most
$C_k\|C_{\mathcal S}\|_\F^2$, and in the second line the extra
inner product is $O(D^{-2\delta_1})$. Multiplying an ambient
slot by $\sqrt D E_j^\top$ costs a factor $C\eta$ in
Frobenius norm by flattening and
Lemma~\ref{lem:map_frobenius}. Evaluating this slot at a
vector $d$ fixed before the array costs at most
$C D^{-1/2+\epsilon}\|d\|$ for any fixed $\epsilon>0$, by
Lemma~\ref{lem:angular_map_estimates} at moment $D^{2\epsilon}$ and
Minkowski on the squared entries. These bounds can be applied
successively by independence.

Test the derivative on two directions of unit
$K_{\mathcal S}$ norm. All other input directions have bounded
Euclidean norm. A true test factor has weighted $\ell_2(\mu)$
norm at most one. On $\mathcal S_m$ the product of one ordinary
true factor and one random factor has weighted $\ell_2(\mu)$
norm $O(\eta)$ by Lemma~\ref{lem:angular_width_estimates}.
For terms with a random factor and at least two true factors
use Cauchy--Schwarz on both true test factors if present.
With one true test factor pair an ordinary true factor with
a random one for the other side of Cauchy--Schwarz. With no
true test factor use two such pairs. Extra factors are
pointwise bounded, with $O(\eta)$ for a random one.
Terms with at most one true factor and at least two random
ones use the tensor estimates above. For the affine term with
one true factor and one random one use
Lemma~\ref{lem:map_operator} on
$\sqrt D C_\phi Q L_{\mathcal S}$, whose operator norm is
bounded and whose Frobenius norm is $O(D^{1/3})$.
The purely random affine term uses the first tensor estimate
also off $\mathcal J$. For the negligible fixed Gram discrepancy
there apply Lemma~\ref{lem:map_frobenius} to the matrix
itself and then to its product with the first random map. This proves
Eq.~\eqref{eq:angular_small_derivative}.
\end{proof}

\begin{lemma}[Small rows]
\label{lem:angular_polynomial_terms}
For $y\in\mathcal Y$, the $\mathcal S$ sum of Lemma~\ref{lem:angular_pair} is at least $c_1H_{\mathcal S}-\epsilon\|r\|^2-C_\epsilon D^{-1/8}m_0^2$ up to negligible error for fixed small $\epsilon>0$ and sufficiently small $\eta$.
\end{lemma}
\begin{proof}
Let $r:=y-y_*-e$ and $s:=P_i(r)$ as in Definition~\ref{def:angular_row_errors}.
On the small rows let $S_{\rm pol}(y):=y-\sum_{i\in\mathcal S}a_{i0}\widehat G_i(y)$
be the field of Definition~\ref{def:angular_small_field}.
Use the notation of Lemmas~\ref{lem:angular_displacement} and~\ref{lem:angular_pair}.
We next bound the error at $y_*+e$. Up to negligible error,
\begin{equation}\label{eq:angular_small_value}
 \|L_{\mathcal S}\sum_{\mathcal S}a_{i0}
                   (u\pi_i-\widehat G_i(y_*+e))\|
 \le C_k D^{-1/16}m_0 .
\end{equation}
First use no right error. The true left output changes by at
most $C a_0$ in this norm by Cauchy--Schwarz applied to $b_i$
and the true test factors. For the random left output use the
linearization at $y_*$ on $\mathcal S_m$ and the actual
affine term outside $\mathcal J$. The linear term is bounded
by Lemma~\ref{lem:angular_left_map} at $e$, since
$\|(K_{\mathcal S}-I)^{1/2}e\|\le a_0$ by Lemma~\ref{lem:angular_weighted_shift}. The negligible Gram error
outside $\mathcal J$ is fixed before $E_0$ and obeys
Lemma~\ref{lem:map_frobenius}. On $\mathcal S_m$ the
remainder costs $C\eta\sum\mu_i b_i^2\le C\eta a_0^2$ by
the individual row bound, besides negligible Taylor error.
Outside $\mathcal J$ there is only the fixed value error at
$y_*$, which passes through $E_0$ by
Lemma~\ref{lem:map_operator}.

For terms with right errors condition on $E_0$. With a true
output and one right error apply Lemma~\ref{lem:map_vector_tail} with $d=d_*$,
$q=D^{1/4}$ and $U=\sqrt D C_\phi Q L_{\mathcal S}$.
This gives $O(D^{-1/6}m_0)$ by the same Frobenius bound.
For two or more right errors use the second tensor estimate
and evaluate each slot at $d_*$. With a random output and
$b\ge1$ right errors, the tensor before the right contractions
has the form
\[
 \sum_{\mathcal S} \mu_i c_i(\sqrt D E_0^\top z_i)
                                      \otimes z_i^{\otimes b}.
\]
At $y_*$ the coefficients are fixed before $E_0$ and this
tensor has bounded Frobenius norm by the first tensor estimate
and a left contraction. Their changes at $y_*+e$ vanish off
$\mathcal S_m$ and are $O(|b_i|)$ there. The matrix with
columns $\sqrt{\mu_i}z_i^{\otimes b}$ has bounded operator
norm, by the Gram bound for $b=1$ and the squared Gram
expansion for $b\ge2$. Thus these changes add at most
$C\eta(\sum\mu_i b_i^2)^{1/2}$ in Frobenius norm. Evaluating
the remaining independent slots at $d_*$ proves
Eq.~\eqref{eq:angular_small_value}.

Integrating Lemma~\ref{lem:small_derivative} from
$y_*+e$ to $y$, we obtain, up to negligible error,
\[
 \begin{aligned}
 \sum_{\mathcal S}\pi_i(s+l)(u-\widehat\psi_i)
 &\ge r^\top(K_{\mathcal S}-I)r
    -C_k(\eta+D^{-\delta_1})\|r\|_{K_{\mathcal S}}^2\\
 &\quad-C_k D^{-1/16}m_0\|r\|_{K_{\mathcal S}},\\
 H_{\mathcal S}&\le C(r^\top(K_{\mathcal S}-I)r+a_0^2).
 \end{aligned}
\]
The first bound uses Eq.~\eqref{eq:angular_small_value} for
the endpoint term. The second uses log derivative comparison
on the bounded tilts and $p=s+b_i$.
Apply Young's inequality to the last product. Since $\|r\|_{K_{\mathcal S}}^2=\|r\|^2+r^\top(K_{\mathcal S}-I)r$, small $\eta$ and large $D$ give the claim.
\end{proof}

\begin{lemma}[Row energy]
\label{lem:angular_energy}
For $\Lambda\subseteq\mathcal I$, $H_\Lambda$ of Definition~\ref{def:angular_response} and $a_0$ of Lemma~\ref{lem:angular_weighted_shift}, $\sum_\Lambda\mu_i\min(p^2,|p|)\le C H_\Lambda$ and $\sum_\Lambda\mu_i\min(s^2,|s|)\le C(H_\Lambda+a_0^2)$.
\end{lemma}
\begin{proof}
Use $a_0$ from Lemma~\ref{lem:angular_weighted_shift}.
\[
 \sum_{\Lambda}\mu_i\min(p^2,|p|)\le C H_\Lambda,\qquad
 \sum_{\Lambda}\mu_i\min(s^2,|s|)\le C(H_\Lambda+a_0^2).
\]
The first bound integrates $-\psi_i'$ on the initial interval
of length $\min(1,|p|)$, and the second follows from
$s=p-b_i$ and Lemma~\ref{lem:angular_weighted_shift}. Here
$H_\Lambda:=\sum_\Lambda\pi_i p(u-\psi_i(p))$.
\end{proof}

\begin{definition}[Signed sums]
\label{def:angular_signed_terms}
For the row errors $p,s,l,n_j$ of Definition~\ref{def:angular_row_errors}, let $\Lambda:=\{i\in\mathcal I:\nu_i^c\le u\sqrt D\}$. Let $S$ be the sum of the absolute values of the $\mu_i$-weighted sums over $\Lambda$ of $lp,sn_j,ln_j,c_i pln_j,c_i sn_1 n_2$ for $j=1,2$, with the fixed bounded Taylor coefficients for the last two terms. Fix small $\epsilon'>0$ and $0<c'\le\min(1/8,\delta_2/2)$.
\end{definition}

\begin{lemma}[Large rows]
\label{lem:angular_reduction}
For $S,\epsilon',c'$ of Definition~\ref{def:angular_signed_terms} the $\mathcal I$ sum in Lemma~\ref{lem:angular_pair} is at least $H_{\mathcal I}-CS-O((\epsilon'+\eta)H_{\mathcal I}+C_{\epsilon'}(D^{-c'}m_0^2+D^{-1/2}\|r\|^2)+\eta^3\|r\|^3)$.
\end{lemma}
\begin{proof}
Compare the sum with $H_{\mathcal I}$ using Lemma~\ref{lem:angular_energy}. Choose fixed small $\epsilon'>0$ and $0<c'\le\min(1/8,\delta_2/2)$.
First handle $|p|\ge1/2$. If $|b_i|\le\epsilon'|p|$ with
$\epsilon'>0$ small, each actual term is at least
$1-C(\epsilon'+\eta)$ times the true one. Indeed $|l|,|n_j|$
are at most $C\eta$ and changing a right argument by $C\eta$
changes $u-\psi_i(p)$ by at most $C\eta|u-\psi_i(p)|$.
The slope at $p$ is controlled by the integral over the last
interval of length $1/4$ by log derivative comparison.
Apply this to the three arguments, whose coefficients sum to
one. For $|b_i|>\epsilon'|p|$ the moduli of both the true
and actual contributions are at most
$C_{\epsilon'}\mu_i b_i^2\exp(C_{\epsilon'}|b_i|)$, by
$|b_i|\ge\epsilon'/2$ and the slope bound. The same estimate
holds when $|p|<1/2$ and $|b_i|\ge1$. Their total cost is
$O_{\epsilon'}(a_0^2)$ by Lemma~\ref{lem:angular_weighted_shift}.

It remains to compare the terms on
$\mathcal I_0:=\{i\in\mathcal I:|p|<1/2,\ |b_i|<1\}$.
On rows with $\nu_i^c>u\sqrt D$ the absolute error here is
bounded by
\[
 C\mu_i[|p|(|b_i|+|l|+N_i)+(|b_i|+|l|)N_i],\qquad
 N_i:=|n_1|+|n_2|,
\]
by the bounded-interval slope estimate. These rows have total
$\pi_i$ mass at most $C/(u\sqrt D)$ and the noise maps have
individual norm $O(\eta)$. Cauchy--Schwarz and
Lemma~\ref{lem:angular_energy} bound the cost by
$\epsilon' H_{\mathcal I}+C_{\epsilon'}(a_0^2+D^{-1/2}
(\|r\|^2+m_0^2))$.

For the remaining estimates let
$\Lambda:=\{i\in\mathcal I:\nu_i^c\le u\sqrt D\}$ and use
the appended coordinate. In particular
\[
 (\sum_\Lambda\mu_i(p^2+s^2))^{1/2}
 \le C(D^{1/4}\sqrt{H_\Lambda}+a_0).
\]
Indeed $|p|\le C\sqrt D$, so
Lemma~\ref{lem:angular_energy} and $s=p-b_i$ give the bound.
At points of $\Lambda\cap\mathcal I_0$ the expansion is
\[
 \widehat\psi_i
  =\psi_i(p)+\psi_i'(p)(n_1+n_2)/2
              +\psi_i''(p)n_1 n_2/2+O(d_i N_i^3).
\]
The pure squares cancel by the three coefficients in
$\widehat G_i$. Terms containing at least three noises cost
in total at most
\[
 C\eta^3\|r\|^3+C D^{-\delta_2/2}m_0^3 .
\]
For $l,t_j$ this follows from Lemma~\ref{lem:angular_width_estimates}
and for $f_j$ from
$\sum_\Lambda\mu_i|f_j|^3\le C D^{-\delta_2/2} m_0^3$.
For the latter use Lemma~\ref{lem:angular_map_estimates} on each
row conditional on $E_0$. At any fixed moment the norm of the
sum is at most $C D^{-3/2}m_0^3\sum_\Lambda\mu_i$ by
Minkowski. Apply Lemma~\ref{lem:angular_separation} and Markov at
a sufficiently large fixed moment. Mixed products use
H\"older's inequality.

In the term multiplying $l$ replace $u-\psi_i(p)$ by $d_i p$.
In the terms multiplying $s n_j$ and $s n_1 n_2$ replace the
derivatives at $p$ by their values at zero. In the term
multiplying $l n_j$ retain also the linear term of
$\psi_i'(p)$. These replacements cost
$C\eta(H_\Lambda+a_0^2)$ by
$\sum_{\Lambda\cap\mathcal I_0}\mu_i(p^2+|p s|)
 \le C(H_\Lambda+a_0^2)$ and the individual noise bounds.
Replacing $s$ by $p$ in the term $s(u-\psi_i(p))$ costs at
most $C a_0\sqrt{H_\Lambda}$. Thus the signed sums remaining
to be bounded, with weights $\mu_i$, are those of
\[
       l p,\qquad s n_j,\qquad l n_j,\qquad
       c_i p l n_j,\qquad c_i s n_1 n_2 ,
\]
where $c_i$ denotes a bounded fixed coefficient. We can extend
these sums to $\Lambda$ with cost $C\eta(H_\Lambda+a_0^2)$.
Indeed on the complement of $\mathcal I_0$,
$1+|p|+|s|\le C(\min(p^2,|p|)+b_i^2)$.
For the last two sums we may instead clip $p,s$ to $[-2,2]$
at the same cost. By Definition~\ref{def:angular_signed_terms} their total contribution is at least $-CS$. Absorb $C a_0\sqrt{H_\Lambda}$ into $\epsilon' H_{\mathcal I}+C_{\epsilon'}a_0^2$ to obtain the stated bound.
\end{proof}

\begin{lemma}[Nonlinear terms]
\label{lem:angular_nonlinear_terms}
For $y\in\mathcal Y$, the $\mathcal I$ sum of Lemma~\ref{lem:angular_pair} is at least $H_{\mathcal I}/2-\epsilon\|r\|^2-C_\epsilon D^{-c'}m_0^2$ up to negligible error for small fixed $\epsilon>0$, sufficiently small $\eta$ and some $c'>0$.
\end{lemma}
\begin{proof}
For $y\in\mathcal Y$ let $r:=y-y_*-e$, $s:=P_i(r)$, $l:=n_{i0}(r_x)$ and
$\widehat\psi_i:=\widehat G_i(y)/\pi_i$ as in Definition~\ref{def:angular_row_errors}.
We prove for any sufficiently small fixed $\epsilon>0$ and
$\eta$ sufficiently small, up to negligible error,
\begin{equation}\label{eq:angular_large_pair}
 \sum_{\mathcal I}\pi_i(s+l)(u-\widehat\psi_i)
 \ge \tfrac12 H_{\mathcal I}-\epsilon\|r\|^2-C_\epsilon D^{-c'}m_0^2
\end{equation}
for a fixed $c'>0$. Use $\Lambda,\mathcal I_0$ and the five sums of Lemma~\ref{lem:angular_reduction}.
For $l s$ and $s t_j$ apply Lemma~\ref{lem:linear_width}
with $v=d=r$. Their cost is $C\eta(\|r\|^2+H_\Lambda+a_0^2)$
by Lemma~\ref{lem:angular_energy} and boundedness of $r$.
The remaining $l b_i$ in $l p$ costs at most
$C\eta(a_0+D^{-1/16}m_0)\|r\|$ by
Lemma~\ref{lem:angular_left_map} at $e$.

For $s f_j$ the sum is $D r^\top Q^\top C_\Lambda E_j d_*$.
Split $C_\Lambda$ into $C_>,C_\le$ at eigenvalue
$\lambda:=D^{-2/5}$. We have
\[
 \|\sqrt D C_> Q L_\Lambda\|_{\op}\le C,\qquad
 \|\sqrt D C_> Q L_\Lambda\|_\F^2\le \tr[C_>]\le C/\lambda,
\]
where the operator bound and the first step in the Frobenius bound
follow by factoring out $C_>^{1/2}$ on the left of the contraction
$\sqrt D C_>^{1/2}Q L_\Lambda$. The second step follows by bounding
each eigenvalue $x>\lambda$ by $x^2/\lambda$ and using
$\|C_\Lambda\|_\F\le C$.

Apply the fixed-vector bound in
Lemma~\ref{lem:angular_map_estimates} at $q=C_A\log D$
conditionally on $E_0$. The high part is at most
\[
 C D^{-1/2}(\sqrt q+\lambda^{-1/2})
       (\|r\|+D^{1/4}\sqrt{H_\Lambda}+a_0)m_0
\]
by Lemma~\ref{lem:angular_reduction}. For the other part,
\[
 \|C_\le Q\|_\F^2
  \le \tr[(QQ^\top)^{4/3}]^{3/4}\tr[C_\le^8]^{1/4}
  \le C D^{1/2}\lambda^{3/2}.
\]
The first step is scalar H\"older in an eigenbasis of $C_\le$
and convexity for the diagonal of $QQ^\top$. The second uses the bounds on $Q$ in Definition~\ref{def:correction_quality} and the Frobenius bound on
$C_\Lambda$. Apply the same fixed input estimate with
$U=C_\le Q$ to get
$C(\lambda\sqrt q+D^{1/4}\lambda^{3/4})\|r\|m_0$.
The two parts together cost at most
$C D^{-1/20}(\|r\|+\sqrt{H_\Lambda}+a_0)m_0$.

Use Lemma~\ref{lem:double_width} with constant
coefficients for $l t_j$, and with the indicated clipped
functions for $c_i p l t_j$ and $c_i s t_1 t_2$. This costs
$C\eta^2\|r\|^2$. It is valid for both $p$ and $s$ since the
bound is uniform in the argument. For $l f_j$ apply
Lemma~\ref{lem:map_vector_tail} to
$U=\sqrt D C_\Lambda E_0$ conditionally on $E_0$. This matrix has bounded Frobenius norm by Lemma~\ref{lem:map_frobenius} and the cost
is $C D^{-1/2}\sqrt q\,m_0\|r\|$.

Finally consider any remaining term with one fixed factor
$f_j$ and one other noise. Outside rows of negligible total
$\pi_i$ mass,
$|f_j|\le D^{-1/2+\delta_2/4}m_0$. Indeed
Lemma~\ref{lem:angular_map_estimates} gives failure
$\exp(-\Omega(D^{\delta_2/2}))$ on a fixed row after a
constant adjustment of the moment. Apply Markov to the
exceptional mass using Lemma~\ref{lem:angular_separation}. Each
exceptional term has polynomially bounded factors. For the
other noise,
\[
 (\sum_\Lambda\mu_i n_{il}(d)^2)^{1/2}
 \le C(1+\sqrt{\tr[C_\Lambda]/D})\|d\|
 \le C D^{1/4-\delta_2/2}\|d\|,
\]
where the first step follows from
Lemma~\ref{lem:map_operator} on $C_\Lambda^{1/2}$ and
the second follows from Lemma~\ref{lem:angular_separation}.
Cauchy--Schwarz and Lemma~\ref{lem:angular_reduction} now
bound the cost by
$C D^{-\delta_2/4}m_0(\sqrt{H_\Lambda}+a_0)(\|r\|+m_0)$.
This finishes all five sums. Applying Young's inequality,
taking $\epsilon'$ and $\eta$ small and then $D$ sufficiently
large gives Eq.~\eqref{eq:angular_large_pair}.
\end{proof}

\begin{lemma}[Angular accuracy]
\label{lem:angular_comparison}
For trials of Definition~\ref{def:angular_short_list}, any $y\in\mathcal Y$ of compressed violation $\le D^{-J}$ meets Definition~\ref{def:angular_accuracy} for large $J$ and absolute $c>0$.
\end{lemma}
\begin{proof}
Let $\mathcal F$ be the angular field on $\mathcal Y$ in Definition~\ref{def:angular_field}.
Choose $k$ sufficiently large and then $\eta$ sufficiently small.
Test the variational inequality against $y_*+e$.
Lemmas~\ref{lem:angular_pair}, \ref{lem:angular_polynomial_terms} and~\ref{lem:angular_nonlinear_terms}
give, after absorbing the errors,
\[
 \|r\|^2+H_{\mathcal S}+H_{\mathcal I}
                       \le C D^{-c'}m_0^2+O(D^{-J})
\]
for some fixed $c'>0$. Here
$|r^\top(e-e_0)|\le D^{-1/20}m_0\|r\|$ by
Lemma~\ref{lem:angular_displacement}, and
$C_k(\eta+D^{-\delta_1})$ can be made sufficiently small
after $k$ is fixed. Transfer the pairing to the original
rows and reduce the exponent to obtain the claimed bound.
For the original angular moment, on $|p|\le1/2$ the change
in each normalized response is at most $C d_i|p|$.
Cauchy--Schwarz against the original Gram and
the initial slope bound of Lemma~\ref{lem:angular_energy},
applied directly to the original rows, give cost
$C\sqrt{H(y-y_*)}$.
On the remaining rows the pairing pays the absolute change
since $|p|>1/2$ and $z_i$ is bounded. This proves the estimate
for $W$.
\end{proof}

\begin{lemma}[Compressed solution]
\label{lem:angular_field_solution}
Conditional on the estimates of Lemma~\ref{lem:angular_comparison}, finding $y\in\mathcal Y$ of violation $\le D^{-J}$ costs $\exp(O(R^{.93}))$ work and $O(R^{.94})$ depth with failure probability $\le e^{-R}$.
\end{lemma}
\begin{proof}
Let $\mathcal F$ be the compressed field of Definition~\ref{def:angular_field}. Apply the estimates of Lemma~\ref{lem:angular_comparison} to the exact solution of Lemma~\ref{lem:angular_field}.
We verify the premises of Lemma~\ref{lem:angular_grid}.
Take the polynomial part of $\mathcal F$,
including the constants, and take the angular block of the
symmetric part of its derivative at zero for the matrix of
that lemma. Lemma~\ref{lem:small_derivative} shows
that this block is comparable to the angular block of
$K_{\mathcal S}$ and gives the required relative derivative
bound by taking $\eta$ small. The full derivative is
polynomially bounded. For a value bound first evaluate at
$y_*+e$. Lemma~\ref{lem:angular_polynomial_terms} gives a
polynomial bound on the difference from the sum on the
small rows at the root with the same left factors. The latter
sum is polynomially bounded because the full root moment and
its left image are bounded before multiplication by
$\sqrt D$, by Lemma~\ref{lem:angular_root_moments} and the fixed vector estimate. The removed large list has polynomial
mass by Lemma~\ref{lem:angular_separation}. Integrating the
derivative proves the value bound throughout $\mathcal Y$.

At an exact solution of the compressed inequality the
comparison just proved applies. On $\mathcal I$ the total
mass $\sum\pi_i\psi_i(p)/u$ at this point is
$O(D^{3/2})$. For $|p|\le1/2$ use log derivative comparison
and Lemma~\ref{lem:angular_separation}. For $|p|>1/2$ the sum of
absolute changes is at most $2H_{\mathcal I}/u$.
All three perturbed responses have bounded ratios to the
unperturbed ones there. Their sum is polynomially bounded,
and their negative derivatives sum to $O(D^{3/2})$ since
$|\psi_i'|\le C\beta\psi_i$ and $u\beta\le C$. At each
record the three negative derivatives differ by factors
$1+O(\eta)$ by the individual map bounds and log derivative
comparison. The signed derivative condition follows from
$2-1/2-1/2=1$. The angular coefficients have norms
$O(\sqrt D)$ and pairwise differences $O(\eta)$, and the
scalar coefficients are polynomially bounded. The constant
shifts in the right arguments are included in the scalar
functions. These facts verify all premises, so the required
point can be found in $\exp(O(R^{.93}))$ work and $O(R^{.94})$
depth.
\end{proof}

\begin{lemma}[Angular calculation]
\label{lem:angular_round}
For the prescribed trials of Definition~\ref{def:angular_short_list}, the outputs $y\in\mathcal Y$ satisfy the bounds of Definition~\ref{def:angular_accuracy} for absolute $c>0$ except with total probability $D^{-A}$.
\end{lemma}
\begin{proof}
Fix $A,B>0$. For the initial or subsequent input $(y_c,W_c)$ of
Definition~\ref{def:angular_input}, suppose $m_0:=\|W(y_*)-W_c\|+\|y_*-y_c\|$
is bounded by a fixed constant.
Sample and simplify the rows by Lemmas~\ref{lem:angular_selection} and~\ref{lem:angular_omission}.
Use the maps of Definition~\ref{def:angular_maps} and the partition of
Lemma~\ref{lem:angular_separation} to form the field of Definition~\ref{def:angular_field}.
Lemma~\ref{lem:angular_field_solution} supplies the point and Lemma~\ref{lem:angular_comparison}
gives the required accuracy. Choose the failure exponents of Definition~\ref{def:angular_short_list}
large enough for the union bound, including the preliminary selections and the fixed number of arrays.
Conditionally on the prescribed data, the total failure probability is therefore at most $D^{-A}$.
\end{proof}

\begin{lemma}[Cost of angular trials]
\label{lem:angular_trial_cost}
Given the public root columns, a polynomial list of initial trials or $O(1)$ successive calculations in Lemma~\ref{lem:angular_round} take $O(1)$ time even on failure.
\end{lemma}
\begin{proof}
We compute the field in Definition~\ref{def:angular_field}
without a full pass per trial. The columns of $\Gamma X$ are
given by Lemma~\ref{lem:frame_insert}, using $O(R)$ time at
the root for a fixed number of independent arrays.
The small products $X^\top P_0=(\Gamma X)^\top M U_H/u$
use the representation of Lemma~\ref{lem:sampled_correction}.
Compute $X^\top D_p X$ using the same sampled diagonal
and thin terms as in Lemmas~\ref{lem:frame_sampling_error}
and~\ref{lem:public_frame}, at negligible Frobenius error in $D_p$
before applying the independent columns. Thus each row image
$R_j^\top z_i$ on a selected list needs only its stored
images by $A\Gamma X$ and small products. The preliminary
map and all maps for the polynomial terms use the same
access. The $k_0$ additional Gaussian tests use a fixed
number of true forward products and are done just once.
All first selections and the shorter lists are formed
before the new maps used in the field. The calculations on
$\mathcal M$ use the preliminary records with their stored
images, in particular for the affine reductions on
$\mathcal M\setminus\mathcal J$ before calling
Lemma~\ref{lem:angular_grid}. A fixed order of differentiation
costs a fixed number of scalar operations by
Lemma~\ref{lem:scalar_response}.

For the appended coordinate define
$R'_j:=\diag(R_j,1)$ and
$C'_S:=-\sum_{\mathcal S} b_{i1}z_i z_i^\top$.
The whole affine contribution of the small rows to the
subtracted sum is
\[
 \sqrt D (R'_0)^\top\sum_{\mathcal S}
                  z_i(b_{i0}+b_{i1}P_i(y_c))
      -D(R'_0)^\top C'_S R'_1(y-y_c).
\]
For the initial computations $y_c=0$.
On $\mathcal U$ use the fixed reductions of
Lemma~\ref{lem:scalar_pilot} for the constant angular vector
and the scalar constant. For the derivative use its common
sampled Gram with the scalar multiplier prescribed there.
The ideal angular constant has negligible fixed vector error.
The derivative error matrix has negligible Frobenius norm.
The former passes through the left array by
Lemma~\ref{lem:map_frobenius}. For the latter use the
same estimate on each side successively, conditionally on the
other side for the second application. Terms with a true
side use also $\|Q\|_{\op}\le C$. These perturbations change
the field and derivative negligibly on the entire domain.
The fixed point, comparison and grid arguments apply directly
to the field so implemented. No bound on the sum of absolute
values of all polynomial coefficients is needed.

For a prescribed subsequent computation one true forward
product gives $P_i(y_c)$ on all rows. Use a full pass for
$W_c=W(y_c)$ and the exact affine vector above, including
the $b_{i1}P_i(y_c)$ term. Use an exact transpose product for
$Q^\top W_c$ and the stored image for $R_0^\top W_c$.
These full vector products in the formal $\Gamma$ coordinates
use $A,A^\top$ and Lemma~\ref{lem:sampled_correction}, since
$z_i=\zeta_i\Gamma^\top a_i/k_i$. In particular no explicit
square root of the Gram is needed. Only the term multiplying
$y-y_c$ needs the sampled Gram, and all higher powers use
the short list. Polynomially many initial trials with
common columns, or a fixed number of prescribed successive
computations, take $O(1)$ time by Lemma~\ref{lem:frame_work}
and the list length bounds. Reject any branch exceeding the
length or operation bounds. For prescribed trials use fresh
independent arrays at successive computations. The operation cap also applies on failure.
\end{proof}

\begin{lemma}[Angular refinement]
\label{lem:angular_refine}
For fixed $A,B>0$ and a trial of Definition~\ref{def:angular_short_list}, $O_{A,B}(1)$ worst-case time gives $\|y-y_*\|\le D^{-B}$ except with probability $D^{-A}$.
\end{lemma}
\begin{proof}
Repeat the calculation of Lemma~\ref{lem:angular_round} with fresh arrays, increasing the precision and failure exponents. Each repetition takes $O(1)$ time by Lemma~\ref{lem:angular_trial_cost}.
If $m_0'$ denotes the next value of $m_0$, Definition~\ref{def:angular_accuracy}
and the triangle inequality give
\[
 m_0'\le \tfrac14\|W(y_*)-W_c\|
                +C D^{-c/2}m_0+C D^{-B/2},\qquad
 \|W(y)-W(y_*)\|\le C D^{-c/2}m_0+C D^{-B/2}.
\]
Thus two successive computations reduce $m_0$ to at most
$C D^{-c/2}m_0+C D^{-B/2}$. The initial value is bounded by
the enlarged caps. Taking a sufficiently high internal
precision and a fixed number of pairs proves the last
assertion.
\end{proof}

\subsection{Estimating the scalar terms}
\label{subsec:estimating_the_scalar_terms}

\begin{definition}[Scalar quantities on the trials]
\label{def:scalar_targets}
Use the trials and preliminary calculations of
Lemmas~\ref{lem:angular_setup} and~\ref{lem:scalar_pilot}.
The three scalar quantities for a trial are
\[
    \min\{Dg_0,\exp(R^{.75})\},\qquad D M_2,\qquad D b_L^2.
\]
For a single trial use $Dg_0$ without clipping.
\end{definition}

\begin{definition}[Scalar trials]
\label{def:scalar_trials}
For the three scalar targets $Dg_0,D M_2,D b_L^2$ with the clipping rule of Definition~\ref{def:scalar_targets}, use the given root columns and independent arrays for each type of estimate, shared across polynomial lists. Condition on the preliminary data. Allow failure probability $D^{-A}$ for any fixed $A>0$ and use negligible errors as in Definition~\ref{def:angular_short_list}.
\end{definition}

\begin{definition}[Scalar pairing]
\label{def:scalar_pair}
For the trials of Definition~\ref{def:scalar_trials}, take $y\in\mathcal Y$ with $H':=H(y-y_*)\le1$, where $H(\cdot)$ is the pairing of Definition~\ref{def:angular_domain} and $H:=L^2$ is the scalar parameter. Set $a':=vt$, $b_i:=a'p_i$, $q_i^s(x):=R r_i(x)$ and $J_i^s(x):=xq_i^s(x)-\int_0^x q_i^s(z)\d z$.
\end{definition}

\begin{definition}[Change of argument]
\label{def:scalar_argument}
On the original active rows in Definition~\ref{def:scalar_pair}, set $\pi_i:=X_i(y_*)$, $X_i':=X_i(y)$, $\ell_i(x):=\sqrt D z_i^\top Qx$, $s_i':=\beta P_i(y-y_*)$, $\lambda_i':=X_i'/\pi_i$ and $d_i':=(1+\pi_i(q_i^s)'(\pi_i))^{-1}$.
\end{definition}

\begin{lemma}[Scalar variation]
\label{lem:scalar_argument_change}
For $X_i':=X_i(y)$ and $\pi_i:=X_i(y_*)$ as in Definition~\ref{def:scalar_argument}, $|\sum_i(X_i'-\pi_i)+\alpha y_*^\top(y-y_*)|+\sum_i|J_i^s(X_i')-J_i^s(\pi_i)|\le C\alpha(\sqrt{H'}+H')$.
\end{lemma}
\begin{proof}
For $y\in\mathcal Y$ let $\pi_i:=X_i(y_*)$ and $X_i':=X_i(y)$ as in
Definition~\ref{def:scalar_argument}. Suppose $H':=H(y-y_*)\le1$.
The normalizations also apply for very small $t$. We have
\[
 \begin{aligned}
 \sum_i\pi_i s_i'(1-\lambda_i')&=\alpha H(y-y_*),&
 \sum_i\pi_i s_i'&=\alpha y_*^\top(y-y_*),\\
 D g_0&=\frac{\gamma H}{\alpha}\sum_i(b_i-\pi_i),&
 D M_2&=\frac{\gamma}{\alpha}\sum_i J_i^s(\pi_i)
                          +\frac\gamma2\|y_*\|^2 .
 \end{aligned}
\]
The first line uses $\beta=\alpha u$ and the angular
equation at the solution, including its last coordinate.
The second uses $R=D^2$ and $y_*=\sqrt D B_{\rm aug}$.

By Lemma~\ref{lem:scalar_response},
$q_i^s(x)$ and $x(q_i^s)'(x)$ are comparable to $R m_i(x)$
and $\sum_i\pi_i q_i^s(\pi_i)\le C\alpha$ by the caps.
On $|\lambda_i'-1|\le1/2$ integrate $1/x+(q_i^s)'(x)$
between $\pi_i$ and $X_i'$. This gives
\[
 s_i'(1-\lambda_i')\ge
 c((1-\lambda_i')^2/d_i'+d_i'(s_i')^2).
\]
Here $s_i'=\log(\pi_i/X_i')+q_i^s(\pi_i)-q_i^s(X_i')$.
On the complementary rows the absolute displacement $|s_i'|$
is at least a constant times
$1+q_i^s(\pi_i)+q_i^s(X_i')$, by the derivative comparison
and the fixed ratio gap. There $\pi_i |1-\lambda_i'|$
controls $\pi_i+X_i'$ up to constants. This pays both charges
on these rows out of $C\alpha H'$.
On the comparable rows the change of either $J_i^s(x)$ or
$xq_i^s(x)$ costs $C\pi_i q_i^s(\pi_i)|1-\lambda_i'|$.
Cauchy--Schwarz and
$\sum_i\pi_i d_i' q_i^s(\pi_i)^2\le C\alpha$
give $C\alpha\sqrt{H'}$ for the sum.

For the signed mass,
\[
 |\lambda_i'-1+d_i's_i'|\le C s_i'(1-\lambda_i').
\]
For $|s_i'|\le1$, the logarithm of the response derivative
has bounded slope by Lemma~\ref{lem:scalar_response}.
Thus Taylor's remainder is $O(d_i'(s_i')^2)$ and
$|1-\lambda_i'|\ge c d_i'|s_i'|$. For larger arguments,
integrating over the initial interval of length one gives
$|1-\lambda_i'|\ge c d_i'$ and the claim follows directly.
Replacing $d_i'$ by one costs $O(\alpha H')$ on the
complementary rows above. On the comparable rows use
$\sum_i\pi_i(1-d_i')^2/d_i'\le C\alpha$ and Cauchy--Schwarz
to get $O(\alpha\sqrt{H'})$. Summing with weights $\pi_i$ and using the two identities in the first line gives the signed estimate.
\end{proof}

\begin{lemma}[Charge]
\label{lem:scalar_charge}
For the responses $X_i':=X_i(y)$ of Definition~\ref{def:scalar_argument}, $\sum_i X_i' q_i^s(X_i')\le C\alpha$, $\|\sum_i X_i' z_i z_i^\top\|_\F\le C$ and $\|W(y)\|\le C$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:scalar_argument_change}, split at $|\lambda_i'-1|=1/2$.
On the comparable rows the total change of $xq_i^s(x)$ is at most $C\alpha\sqrt{H'}$ by Cauchy--Schwarz.
On the remaining rows $\pi_i s_i'(1-\lambda_i')$ controls $X_i'(1+q_i^s(X_i'))$.
Since $\sum_i\pi_i q_i^s(\pi_i)\le C\alpha$ and $H'\le1$, the total charge is at most $C\alpha$.
For the Gram matrix use
$X_i'\le2\pi_i$ on the comparable set, the cap at the solution,
and $\sum X_i'\le C\alpha H'$ on the complement.
For $W(y)$ use the bound in Lemma~\ref{lem:angular_round}.
The same bound on its change follows directly for any such $y$
by testing against unit vectors and applying Cauchy--Schwarz
with the Gram at the solution on the comparable set, since
$u\sqrt\alpha$ is bounded.
\end{proof}

\begin{lemma}[Independent answers]
\label{lem:scalar_two_answers}
For independent initial answers $y,\widetilde y$ in Definition~\ref{def:scalar_trials}, $H'+|y_*^\top(y-y_*)|+|y^\top\widetilde y-\|y_*\|^2|\le D^{-c_0}$ for fixed $c_0>0$.
\end{lemma}
\begin{proof}
Take two independent initial angular calculations with answers
$y,\widetilde y$. By Lemma~\ref{lem:angular_round}, except
with the stated failure probability,
\[
 H'+ |y_*^\top(y-y_*)|+
          |y^\top\widetilde y-\|y_*\|^2|\le D^{-c_0}
\]
for a fixed $c_0>0$. Use the fixed direction estimate against
$y_*$, then against the first answer with the second arrays,
normalizing nonzero vectors. Shared preliminary data are fixed
before these arrays. Thus Lemma~\ref{lem:scalar_argument_change}
allows $X_i'$ in the two scalar sums and $y^\top\widetilde y$
in place of the squared norm.
\end{proof}

\begin{definition}[Deficit terms]
\label{def:scalar_deficit}
For the original row weights $X_i'$ of Definition~\ref{def:scalar_argument}, set $Y_i:=Y_i(a')$, $B_0:=\sum_i(b_i-Y_i)/\alpha$ and $L:=\sum_i(Y_i-X_i')/\alpha$. Thus $\sum_i(b_i-X_i')/\alpha=B_0+L$.
\end{definition}

\begin{lemma}[Matrix comparison]
\label{lem:scalar_matrix_comparison}
For answers of Lemma~\ref{lem:scalar_two_answers}, independent estimates give the matrix bounds of Lemma~\ref{lem:matrix_weights} with $d_i^*:=\pi_i$, $d_i(y):=X_i'$ and $q_i'(y):=s_i'$.
\end{lemma}
\begin{proof}
For the matrix estimates use $d_i^*=\pi_i$, $d_i(y)=X_i'$ and
$q_i'(y)=s_i'$ in Lemma~\ref{lem:matrix_weights}, so its
pairing is $\alpha H'$. Its two fresh estimates use
$\kappa'=\beta$ and the selected scalar coordinate held fixed.
The baseline on $\mathcal U$ is $b_i$ and the marked list is
that of Lemma~\ref{lem:scalar_pilot}. Its hypotheses follow
from that lemma, Lemma~\ref{lem:scalar_charge}, the scalar derivative bounds and
$z_i=\zeta_i u_i^\circ$, $|\zeta_i|\le1$.
Take the evaluation arrays and matrix estimates independent
of the angular answer.
\end{proof}

\begin{definition}[Tilt of the response]
\label{def:scalar_tilt}
For $y=(x,h_c)$ fixed before the fresh arrays, set $A_i':=Rt F_i-\alpha\nu_i^c h_c$, $L_i':=A_i'-\beta\ell_i(x)$ and $g_i(s):=X_i^{\rm sc}(\log b_i+A_i'-s)$ for the inverse of Lemma~\ref{lem:scalar_response}. Then $X_i'=g_i(\beta\ell_i(x))$.
\end{definition}

\begin{lemma}[Unmarked moments]
\label{lem:scalar_unmarked_moments}
For $Y_i,L_i'$ of Definitions~\ref{def:scalar_deficit} and~\ref{def:scalar_tilt}, off $e^{-\Omega(R^{.66})}$ exceptional $b_i+\pi_i$ mass in $\mathcal U$, $\sum b_iq_i^s(Y_i)\le C\alpha$ and $\sum b_i(L_i')^2/\alpha\le\poly(R)$.
\end{lemma}
\begin{proof}
Fix $y$ as in Definition~\ref{def:scalar_argument} with $H(y-y_*)\le1$. On $\mathcal U$ we have $q_i^s(Y_i)\le\delta_0=\exp(-R^{.66})$.
Off an exception of $b_i+\pi_i$ mass $\exp(-\Omega(R^{.66}))$
we have $|L_i'|/\alpha\le\exp(-\Omega(R^{.66}))$
by Lemma~\ref{lem:scalar_pilot}. On the other rows $b_i$ and $Y_i$ are within
a factor $1+\exp(-\Omega(R^{.66}))$ of $\pi_i$.
There we have
\[
 \sum b_i q_i^s(Y_i)\le C\alpha,\qquad
 \sum b_i(L_i')^2/\alpha\le\poly(R).
\]
The first estimate follows by Lemma~\ref{lem:scalar_charge}. The second
uses $\beta^2/\alpha\le C$ and the squared force and row
bounds on the trial.
\end{proof}

\begin{lemma}[Unmarked rows]
\label{lem:scalar_unmarked}
For the deficit $L$ and tilts $L_i'$ of Definitions~\ref{def:scalar_deficit} and~\ref{def:scalar_tilt}, the sum of $(Y_i-X_i')/\alpha$ on $\mathcal U$ equals $-\sum_{\mathcal U} b_i(L_i'+(L_i')^2/2)/\alpha$ up to negligible error.
\end{lemma}
\begin{proof}
Fix $y\in\mathcal Y$ with $H':=H(y-y_*)\le1$ as in Definition~\ref{def:scalar_argument}.
Let $B_0:=\sum_i(b_i-Y_i)/\alpha$ and $L:=\sum_i(Y_i-X_i')/\alpha$ be the two parts
of the deficit in Definition~\ref{def:scalar_deficit}.
The term $\epsilon_c\nu_i^c/D$ in $F_i$ and
the last coordinate of the tilt are both included, also when
the angular argument is zero. We have
\[
 |L_i'|+|A_i'|\le C R^{.6},\qquad
 (|L_i'|+|A_i'|)/\alpha\le\poly(R)
\]
by Lemma~\ref{lem:angular_force}, since $\beta/\alpha=u$
and $Rt/\alpha=D/\gamma$. Hence
$|Y_i-X_i'|/\alpha\le\exp(O(R^{.6}))Y_i(a_0)$ by the log
derivative bound. This already gives the bound for the part
of $L$ on $\mathcal M$.

On $\mathcal U$ use the approximation
\begin{equation}
\label{eq:baseline_signed_mass}
 \frac1\alpha\sum_{\mathcal U}(Y_i-X_i')
       =-\frac1\alpha\sum_{\mathcal U} b_i(L_i'+(L_i')^2/2)
            +\text{negligible error}.
\end{equation}
Use the exceptional set of Lemma~\ref{lem:scalar_unmarked_moments}. On the exception both sides
are negligible by the preceding normalized bound and
$Y_i\le b_i$. As the log input changes by $s$ from
$\log b_i$, the derivative of the response is
$b_i(1+s+O(s^2+q_i^s(Y_i)))$ for $|s|\le |L_i'|$.
Indeed the response is $b_i\exp(s-q_i^s(X))$ at value $X$,
and the derivative is $X/(1+X(q_i^s)'(X))$.
Integration gives Eq.~\eqref{eq:baseline_signed_mass} by the two bounds of Lemma~\ref{lem:scalar_unmarked_moments}.
\end{proof}

\begin{lemma}[Unmarked vectors]
\label{lem:scalar_unmarked_vector}
For unmarked rows and tilts $L_i'$ of Definition~\ref{def:scalar_tilt}, either $X_i'$ or $-g_i'(\beta\ell_i(x))$ can replace $b_i(1+L_i')$ in $u\sum_{\mathcal U} b_i(1+L_i')z_i$ with negligible error.
\end{lemma}
\begin{proof}
We have
\[
 \begin{gathered}
 u\sum_{\mathcal U} X_i' z_i
      =u\sum_{\mathcal U} b_i(1+L_i')z_i+\text{negligible error},\\
 u\sum_{\mathcal U} g_i'(\beta\ell_i(x))z_i
      =-u\sum_{\mathcal U} b_i(1+L_i')z_i+\text{negligible error}.
 \end{gathered}
\]
For these estimates each coefficient before the factor $u$
has error $O(b_i(q_i^s(Y_i)+(L_i')^2))$ off the exception.
Use Cauchy--Schwarz against the bounded Gram
$\sum_{\mathcal U}b_i z_i z_i^\top$ and the two bounds in Lemma~\ref{lem:scalar_unmarked_moments}
with the small uniform bound on the other factor.
\end{proof}

\begin{lemma}[Deficit bound]
\label{lem:scalar_deficit_bound}
The deficit term $L:=\sum_i(Y_i-X_i')/\alpha$ of Definition~\ref{def:scalar_deficit} satisfies $|L|\le\exp(O(R^{.66}))$.
\end{lemma}
\begin{proof}
The marked contribution has this bound by the normalized estimate in Lemma~\ref{lem:scalar_unmarked}. On $\mathcal U$ the quadratic term is polynomially bounded. The signed linear term in Lemma~\ref{lem:scalar_unmarked}
has magnitude at most $\exp(O(R^{.66}))$.
In fact $\sum_i\pi_i L_i'/\alpha$ is polynomially bounded
by the equation at the solution, the bound on
$\sum_i\pi_i\nu_i^c$ and the signed force bound.
For the latter use $\sum_i\pi_i |L_i|\le C$ from
the proof of Lemma~\ref{lem:trial_mass} and Lemma~\ref{lem:trial_bounds} and pair the direction with $b_X$.
Removing $\mathcal M$ costs at most $\exp(O(R^{.66}))$ by
the marked envelope. Replacing $\pi_i$ by $b_i$ on the
remaining rows costs at most a polynomial by
$|b_i-\pi_i|\le C b_i(q_i^s(Y_i)+|L_i'(y_*)|)$
off the exception and the same squared bounds at both
arguments. Here $L_i'(y_*)$ uses the solution in both parts
of the tilt. This completes the bound on $L$.
\end{proof}

\begin{lemma}[Clipped deficit]
\label{lem:scalar_baseline}
On clipped trials of Definition~\ref{def:scalar_targets}, we estimate $B_0$ of Definition~\ref{def:scalar_deficit} to negligible absolute error or certify $Dg_0\ge\exp(R^{.75})$.
\end{lemma}
\begin{proof}
The nonnegative summands of $B_0$ are bounded by
$v p_i/(\gamma D)\le C\chi p_i$. Use the sampling rule of
Lemma~\ref{lem:scalar_pilot} with probabilities
$\min\{1,\exp(R^{.88})\chi p_i\}$ and inverse probability
weights. The inclusion variance is at most $C\exp(-R^{.88})B_0$ by the
summand bound. Chebyshev's inequality gives error at most $\exp(-R^{.8})(1+B_0)$
except with negligible probability.

Use $|L|\le\exp(O(R^{.66}))$ from Lemma~\ref{lem:scalar_deficit_bound}
and the signed mass comparison in Lemma~\ref{lem:scalar_argument_change}.
Thus if the estimate of $B_0$ exceeds $2\exp(R^{.75})$
we may report the upper clipping value for $Dg_0$.
Otherwise the absolute error for $B_0$ is negligible.
Here $\gamma H$ is a fixed large constant.
\end{proof}

\begin{definition}[Fresh arguments]
\label{def:scalar_fresh}
Fix $y$ as in Definition~\ref{def:scalar_tilt}. Take independent maps $Q+E_j$ of Definition~\ref{def:angular_maps} for $0\le j\le k:=100$. Set $\ell_i:=\ell_i(x)$, $n_{ij}:=\sqrt D z_i^\top E_j x$ and $l_{ij}:=\ell_i+n_{ij}$. For $\mathcal J$ of Definition~\ref{def:angular_short_sample} set $\mathcal I':=\{i\in\mathcal J:|l_{i0}|\ge D^{-1/10}\}$ and $\mathcal S':=\mathcal M\setminus\mathcal I'$.
\end{definition}

\begin{lemma}[Angular noise]
\label{lem:scalar_noise_moments}
For the errors $n_{ij}:=\sqrt D z_i^\top E_j x$ in Definition~\ref{def:scalar_fresh}, clipping at $C'\sqrt D$ gives $\||n_{ij}|^l e^{C''|n_{ij}|}\|_{L^p}\le C_{p,l,C''}D^{-l/2}$ for fixed $p,C''$ and integer $l\ge0$.
\end{lemma}
\begin{proof}
Suppose $H':=H(y-y_*)\le1$. For the independent maps $Q+E_j$ let
$n_{ij}:=\sqrt D z_i^\top E_jx$ and $l_{ij}:=\ell_i+n_{ij}$, with the partition
$\mathcal I',\mathcal S'$ of Definition~\ref{def:scalar_fresh}.
Use the auxiliary maps for moment estimates as in
Lemma~\ref{lem:map_precision}, charging their common
exceptional events separately. In particular for any fixed $v$
\[
 \|\sqrt D v^\top E_j x\|_{L^p}\le C\sqrt{p/D}\|v\|
 \qquad(2\le p\le R).
\]
This also applies to the computed maps with their middle
matrix error of Lemma~\ref{lem:map_precision}. At $p=R$ a union bound gives
$|n_{ij}|\le C'\sqrt D$ on all rows except with probability
$m^{-A'}$ for any fixed $A'$ by choosing $C'$ large enough.
If we clip the variables at this bound for the analysis,
then for fixed $p,C''$ and integer $l\ge0$,
\[
 \||n_{ij}|^l\exp(C''|n_{ij}|)\|_{L^p}\le C_{p,l,C''}D^{-l/2}.
\]
Indeed varying the moment up to $R$ gives a tail
$C\exp(-cD s^2)$ up to the clipping point, by Markov with
order a sufficiently small multiple of $D s^2$.
\end{proof}

\begin{lemma}[Tensor contraction]
\label{lem:scalar_contraction}
For $2\le p\le R$, contracting a fixed tensor against $\sqrt D E_j x$ of Definition~\ref{def:scalar_fresh} in one slot multiplies its $L^p$ Frobenius norm by at most $C\sqrt{p/D}$.
\end{lemma}
\begin{proof}
For tensor calculations use the unclipped auxiliary maps.
For any fixed coefficient tensor, contracting one slot
against $\sqrt D E_j x$ has Frobenius norm in $L^p$ at most
$C\sqrt{p/D}$ times the old Frobenius norm. Apply the fixed-vector estimate of Lemma~\ref{lem:angular_map_estimates} to each slice and Minkowski to the
sum of squares. Repeat conditionally for distinct indices.
\end{proof}

\begin{lemma}[Threshold test]
\label{lem:angular_threshold}
For the partition $\mathcal I',\mathcal S'$ of Definition~\ref{def:scalar_fresh}, outside negligible $X_i'$ mass, $|\ell_i|\le2D^{-1/10}$ on $\mathcal S'$ and $|\ell_i|\ge D^{-1/10}/2$ on $\mathcal I'$. Also $\sum_i X_i'\ell_i^2\le CD$ and $\sum_{\mathcal I'}X_i'\le CD^{1.2}$.
\end{lemma}
\begin{proof}
Except on rows of negligible total $X_i'$ mass,
$|\ell_i|\le2D^{-1/10}$ on $\mathcal S'$ and
$|\ell_i|\ge D^{-1/10}/2$ on $\mathcal I'$.
More precisely the exceptional mass remains negligible after
multiplication by $\exp(C\sqrt D)$ for any fixed $C$.
Outside $\mathcal J$ use the Gaussian small interval estimate
in Lemma~\ref{lem:angular_omission} before the selectors.
The scalar coefficient is tiny there and the change from
$\pi_i$ to $X_i'$ costs at most $\exp(O(\sqrt D))$.
On $\mathcal J$ we have $\sum\pi_i\le\exp(O(R^{.27}))$
by the test defining $j_i$, the bound on the norm of its
Gaussian vector and the two root moments for $Q^\top z_i$
and $\nu_i^c$. The same holds for $\sum X_i'$ by
$H'\le1$, separating $|s_i'|\le1$ from its complement.
By the tail estimate in Lemma~\ref{lem:scalar_noise_moments}, conditional on $y$, a fixed row has probability at most
$\exp(-\Omega(D^{.8}))$ of $|n_{i0}|>D^{-1/10}/2$.
Sum with the $X_i'$ weights and use Markov, since
$R^{.27}=D^{.54}$. Consequently
\[
 \sum_i X_i'\ell_i^2\le C D,\qquad
 \sum_{\mathcal I'}X_i'\le C D^{1.2},
\]
by the Gram estimate in Lemma~\ref{lem:scalar_charge}
and the lower threshold off the exception.
\end{proof}

\begin{definition}[Averages of products]
\label{def:scalar_averages}
For $v=(v_1,\ldots,v_k)$ with $k:=100$ as in Definition~\ref{def:scalar_fresh}, let $A_d(v)$ be the mean of $\prod_{j\in S}v_j$ over all $S\subseteq[k]$ of size $d$. Set $A_0(v):=1$ and $\bar n_i:=A_1(n_i)$.
\end{definition}

\begin{definition}[Marked responses]
\label{def:scalar_marked_estimate}
With the averages $A_d$ of Definition~\ref{def:scalar_averages}, set $\widehat X_i:=\sum_{d=0}^k g_i^{(d)}(0)\beta^d A_d(l_i)/d!$ on $\mathcal S'$. On $\mathcal I'$ take $\widehat X_i$ to be the average of $2g_i(\beta(l_{ij}+l_{ij'})/2)-(g_i(\beta l_{ij})+g_i(\beta l_{ij'}))/2$ over $1\le j<j'\le k$.
\end{definition}

\begin{definition}[Scalar estimate]
\label{def:scalar_linear_estimates}
Expand the unmarked approximation of Lemma~\ref{lem:scalar_unmarked} in $\ell_i$ and replace $\ell_i,\ell_i^2$ by $A_1(l_i), A_2(l_i)$, respectively. Add $\sum_{\mathcal M}(Y_i-\widehat X_i)/\alpha$ from Definition~\ref{def:scalar_marked_estimate} to estimate $L$.
\end{definition}

\begin{definition}[Vector estimate]
\label{def:scalar_vector}
With $\bar E:=k^{-1}\sum_{j=1}^k E_j$ and the same $\widehat X_i$, estimate $W(y)$ by
\[
\widehat W:=u\sum_{\mathcal M}\widehat X_i z_i
       +u\sum_{\mathcal U} b_i(1+A_i')z_i
       -u\beta\sqrt D(\sum_{\mathcal U} b_i z_i z_i^\top)
                    (Q+\bar E)x.
\]
\end{definition}

\begin{lemma}[Joint error]
\label{lem:scalar_linear_errors}
For the partition of Lemma~\ref{lem:angular_threshold}, $L,W(y)$ of Definitions~\ref{def:scalar_linear_estimates}--\ref{def:scalar_vector} attain absolute and Euclidean errors $\le D^{-c}$ for fixed $c>0$ under Definition~\ref{def:scalar_trials}.
\end{lemma}
\begin{proof}
On $\mathcal I'$ the Taylor expansion about $\beta\ell_i$ gives
\[
 \widehat X_i=X_i'+\beta g_i'(\beta\ell_i)\bar n_i
    +\tfrac12\beta^2 g_i''(\beta\ell_i)A_2(n_i)+r_i'',
 \qquad
 |r_i''|\le C X_i'\beta^3
        \sum_{j=1}^k |n_{ij}|^3\exp(C|n_{ij}|).
\]
The square terms of a single index cancel in each pair.
The remainder uses Lemma~\ref{lem:scalar_response} at the
fixed last coordinate. By Lemma~\ref{lem:scalar_noise_moments}
and Minkowski, the sum of its absolute values times
$1/\alpha+u$ has $L^p$ norm $O_p(D^{1.2-1.5})$ at any fixed
$p$ on the clipped variables, since
$\beta^2/\alpha=u\beta\le C$.
For $\mathcal S'$ use
\[
 A_d(l_i)=\sum_{j=0}^d \binom{d}{j}\ell_i^{d-j}A_j(n_i).
\]
The constant differs from $X_i'$ by
$O(X_i'|\beta\ell_i|^{k+1})$. The linear coefficient differs
from $\beta g_i'(\beta\ell_i)$ by
$O(X_i'\beta|\beta\ell_i|^k)$. All remaining coefficients of
$\beta^j A_j(n_i)$ are bounded by $C_k X_i'$.
These estimates hold off the exceptional rows by Taylor's
formula and the derivative bounds. For the first two errors,
after multiplication by $1/\alpha+u$ use
$\sum X_i'\ell_i^2\le C D$, the threshold on $\mathcal S'$
and $|n_{ij}|\le C\sqrt D$. Their sums cost $O(D^{-2})$.
On the exceptional rows all function differences from $X_i'$
have an explicit factor $\beta$ by the mean value theorem.
The remaining factors cost at most
$\poly(R)\exp(O(\sqrt D))X_i'$, since the scalar coordinate
does not change. Thus their normalized contribution is negligible.

In the following estimates set the coefficients of the
exceptional rows of $\mathcal S'$ to zero at degree at least
two. This is only for the analysis, and the resulting error
is covered by the preceding estimate. The linear coefficient
can be extended to every row with the same negligible error.
For degree $j\ge2$ the tensor
$\sum_i c_i z_i^{\otimes j}$ has bounded Frobenius norm
whenever $|c_i|\le C(X_i'+{\bf1}_{i\in\mathcal U}b_i)$.
Indeed expand its squared norm and bound
$|z_i^\top z_{i'}|^j\le C_j |z_i^\top z_{i'}|^2$.
Then apply the two Frobenius Gram bounds.
The coefficients above, including the quadratic term on
$\mathcal U$, are fixed before arrays $1,\ldots,k$.
Lemma~\ref{lem:scalar_contraction} gives $O_p(D^{-j/2})$ in $L^p$
after the contractions for each degree, since
$\beta^j/\alpha\le C_j$. The same argument works for
Definition~\ref{def:scalar_vector} with an additional
uncontracted slot, now also for $j=1$ since $u\beta\le C$.

Only the scalar linear error remains.
It uses exactly the same $\bar n_i$ in all three formulas.
In particular the linear coefficient in the unmarked
estimate comes from $A_2(l_i)=\ell_i^2+2\ell_i\bar n_i+A_2(n_i)$.
By Lemma~\ref{lem:scalar_unmarked_vector} the vector contracted
with $\sqrt D\bar E x$ is, up to sign and negligible error,
\[
 (\beta/\alpha)\sum_i g_i'(\beta\ell_i)z_i .
\]
Its norm is bounded, since $\beta/\alpha=u$,
$|g_i'(\beta\ell_i)+X_i'|\le C X_i' q_i^s(X_i')$,
$u\alpha\le C$ and Lemma~\ref{lem:scalar_charge}
holds for the combined vector. The contraction therefore costs
$O_p(D^{-1/2})$. By choosing $p$ sufficiently large and applying
Markov, the scalar and vector estimates each have error
at most $D^{-c}$ for some $c>0$ with any required polynomial
failure exponent. We may decrease $c$ a fixed number of times.
\end{proof}

\begin{lemma}[Compression]
\label{lem:scalar_linear_computation}
An independent marked list and shared unmarked sums give the $L,W(y)$ bounds of Lemma~\ref{lem:scalar_linear_errors} and give $D b_L^2$ to error $O(D^{-c})$ at the initial answer.
\end{lemma}
\begin{proof}
Use the angular answer of Lemma~\ref{lem:scalar_two_answers}.
On $\mathcal M$ implement the last estimates only on a
second, independent list with probabilities
$\min\{1,\exp(R^{.72})Y_i(a_0)\}$ and inverse probability
weights. Conditional on the arguments including the fresh
maps, each normalized summand is bounded in norm by
$\exp(O(R^{.6}))Y_i(a_0)$. Indeed $Y_i-g_i(0)$ has a
factor $A_i'$ with $|A_i'|/\alpha\le\poly(R)$ and the
changes due to angular arguments have a factor $\beta$.
Use the derivative bounds and the simultaneous noise bound.
The total second moment of the error is at most
$\exp(-R^{.72}+O(R^{.66}))$ by independence and the marked
mass bound. Hence the additional error is negligible also for
the Euclidean vector norm.

On $\mathcal U$ the scalar first and second moments of $A_i'$
and the vector sums against $z_i$ use just the separated
forces in Lemma~\ref{lem:scalar_pilot}, including the term
$-\alpha\nu_i^c h_c$. Use its independent sampled Gram for
$(a'/a_0)C_z=\sum_{\mathcal U} b_i z_i z_i^\top$ at each trial.
All uses of its negligible Frobenius error involve either
one argument $(Q+E_j)x$ or two such arguments with distinct
indices. The true parts $Qx$ are bounded, and the independent
slot estimates for each noise part keep the error negligible.
Only polynomial factors remain after dividing the quadratic
term by $\alpha$.

For $F_M:=(\Gamma^\top M\Gamma)^{-1}$ we have
\[
 D b_L^2=W(y_*)^\top F_M W(y_*) .
\]
By Lemma~\ref{lem:angular_round} and the vector estimate,
our approximation of $W(y_*)$ has norm $O(1)$ and error
$O(D^{-c})$. Use an independent array of width $C R$ in
Lemma~\ref{lem:inverse_width} with
$D_p:=I-\Gamma^\top M\Gamma$. Conditional on the computed
vector, its quadratic form has error $O(D^{-c})$ by the
fixed-vector bound. Here one uses the same sampled input and
precision convention as for Lemma~\ref{lem:map_precision}.
Only projections of $\widehat W$ from Definition~\ref{def:scalar_vector}
on this new array are needed. The marked part uses its row
images, the constant terms use projections on a fixed number
of full vectors and the last part uses cross products on
the sampled Gram. Similarly the scalar quadratic terms use
the cross products between the evaluation arrays. These
products and the first moment projections all have the
costs in Lemma~\ref{lem:frame_work}.
\end{proof}

\begin{lemma}[Primitive cost]
\label{lem:scalar_positive_primitive}
At the answer of Lemma~\ref{lem:scalar_two_answers}, a fresh angular array and an independent sample estimate $\sum_i J_i^s(X_i')/\alpha$ to error $D^{-c}$ for fixed $c>0$.
\end{lemma}
\begin{proof}
Let $g_i(s):=X_i^{\rm sc}(\log b_i+A_i'-s)$ as in Definition~\ref{def:scalar_tilt}.
Estimate $\sum_i J_i^s(X_i')/\alpha$ using one fresh angular
evaluation $X_i'':=g_i(\beta l_{i1})$ and an independent
copy of the list with probabilities
$\min\{1,\exp(R^{.88})\chi p_i\}$, with inverse probability
weights. Since $J_i^s(x)$ is comparable to $x q_i^s(x)$
and has derivative $x(q_i^s)'(x)$, its logarithmic derivative
in $\log x$ is bounded on nonzero terms. Consequently
\[
 |J_i^s(X_i'')-J_i^s(X_i')|
 \le C J_i^s(X_i') |\beta n_{i1}|\exp(C|\beta n_{i1}|).
\]
By Lemma~\ref{lem:scalar_noise_moments} and
$\sum J_i^s(X_i')\le C\alpha$, the total normalized error is
$O_p(D^{-1/2})$ in each fixed moment on the clipped variables.
Further
\[
 J_i^s(X_i'')/\alpha
 \le C X_i'' q_i^s(X_i'')/\alpha
 \le\exp(O(R^{.6}))\chi p_i ,
\]
where the first bound uses the primitive comparison and
the second uses $z e^{-z}\le1$ for $z\ge0$ in the response
equation, with $b_i/\alpha=v p_i/(\gamma D)$.
The normalized sum is bounded on the event just proved.
Thus the sampling error is negligible by the second moment
bound for independent inclusion, conditioning on the maps.
With $y^\top\widetilde y$ this estimates $D M_2$.

On that list the true $J_i^s(X)$ at any positive argument
can be evaluated to relative error $D^{-B'}$ for any fixed
$B'$ at polynomial work per entry. For $0<z\le X$, bracket
$q_i^s(z)$ between $.9R m_i(z)$ and $R m_i(z)$.
Bisect by comparing $X_i^{\rm sc}(\log z+q)$ with $z$
at the trial value $q$. By Lemma~\ref{lem:scalar_response}
this is a monotone test. With $O_{B'}(\log D)$ iterations
the error is at most $D^{-B'-2}q_i^s(z)$ independently of
its size. Use the rectangle sum with $\lceil D^{B'+2}\rceil$
equal subintervals, computing all values in parallel.
The quadrature error is at most $D^{-B'-2}X q_i^s(X)$ by
monotonicity, and the errors of evaluation cost at most twice
this quantity. The desired accuracy follows by the primitive
comparison. Zero terms are returned directly.
\end{proof}

\begin{lemma}[One trial]
\label{lem:angular_single}
For fixed $B>0$, one trial of Definition~\ref{def:scalar_trials} on enlarged caps gives unclipped $Dg_0,DM_2,Db_L^2$ to error $D^{-B}$ in $O_B(1)$ time except with probability $D^{-A}$.
\end{lemma}
\begin{proof}
Use the quadrature of Lemma~\ref{lem:scalar_positive_primitive}.
Use Lemma~\ref{lem:angular_refine} for a sufficiently accurate
answer at that pair. If $\|y-y_*\|\le D^{-J}$, then
$|s_i'|\le\alpha\poly(R)D^{-J}$ and
$H'\le\poly(R)D^{-2J}$ by the root moments of
$\ell_i$ and $\nu_i^c$ and the log derivative bound.
In detail, for $J$ large enough each $|s_i'|\le1$,
so $\alpha H'\le C\sum\pi_i(s_i')^2$.
Here $\sum\pi_i(\nu_i^c)^2$ is bounded by
$\max_i\nu_i^c$ times the last coordinate of $y_*$,
and the angular part uses the bounded Gram as above.
Evaluate the actual rows $X_i'$ by one full angular product
and Lemma~\ref{lem:scalar_response}. Use the exact signed
sum $\sum_i(b_i-X_i')$ and the actual vector norm with one
$M$ solve. By Lemmas~\ref{lem:scalar_argument_change} and~\ref{lem:scalar_charge}
their normalized errors can be made at most $D^{-B}$ by
choosing $J$ large. For $D M_2$ use $\|y\|^2$ and the
independent positive sample with these actual rows and
the quadrature of Lemma~\ref{lem:scalar_positive_primitive}. There is no angular estimation
error in that sample at the supplied $y$.
The argument is uniform down to the smallest $t$ and $v$,
since each signed comparison at the solution retains the
factor $\alpha$ and the positive sampling bound uses
$v\le\chi$.
\end{proof}

\begin{lemma}[Trial estimates]
\label{lem:angular_estimates}
On the trial list of Definition~\ref{def:scalar_trials}, $Dg_0,DM_2,Db_L^2$ and Eq.~\eqref{eq:normalized_search_caps} attain error $D^{-c}$ for fixed $c>0$ in $O(1)$ time, clipping $Dg_0,d$ at $e^{R^{.75}},e^{R^{.74}}$, respectively.
\end{lemma}
\begin{proof}
Take the two answers of Lemma~\ref{lem:scalar_two_answers}.
For $Dg_0$ combine the baseline of Lemma~\ref{lem:scalar_baseline}
with the estimate of $L$ in Lemma~\ref{lem:scalar_linear_errors}.
Lemma~\ref{lem:scalar_argument_change} and the bound on $y_*^\top(y-y_*)$
give error $D^{-c}$ after decreasing $c$, since $\gamma H$ is fixed.
Clipping cannot increase this error. Lemmas~\ref{lem:scalar_linear_computation}
and~\ref{lem:scalar_positive_primitive} give the other two estimates.

For the matrix terms apply Lemma~\ref{lem:scalar_matrix_comparison}. The same time caps apply to every trial.

All short lists use the count cutoffs and packing of
Lemmas~\ref{lem:frame_work} and~\ref{lem:scalar_pilot}.
The two scalar lists have length
$O(\sqrt n\exp(R^{.88}))$ since $\chi\sum p_i\le C\sqrt n$.
The marked evaluation list has length $\exp(O(R^{.72}))$.
A polynomial number of trials and polynomial work per record
on these lists cost $O(m)$ work, with depth $O(R)$ for
parallel local evaluations and reductions. All arrays and
full products occur a fixed number of times. We use direct
cost cutoffs on unsuccessful inputs.

Finally $D h=a^2$ is fixed,
so the stated normalized estimates follow by substitution.
When $D g_0$ is clipped the other terms in $D g$ are bounded
by a polynomial on the enlarged caps, which suffices for the
stated clipping of $d$. A union bound over the prescribed
trials completes the proof.
\end{proof}

\subsection{Accuracy at the selected trial}
\label{subsec:accuracy_at_the_selected_trial}

\begin{definition}[Prescribed trials]
\label{def:pilot_trials}
At a fixed input of Lemma~\ref{lem:angular_setup} prescribe a polynomial list. Require accuracy on the enlarged caps, clipping $d$ above $\exp(R^{.74})$. Use randomness independent of the decision arrays with total failure probability at most $R^{-A_*}$ for any fixed $A_*>0$.
\end{definition}

\begin{lemma}[Trial estimates]
\label{lem:prescribed_trial_estimates}
For the polynomial list of Definition~\ref{def:pilot_trials}, $C_1',\ldots,C_4',d$ attain error $R^{-b}$ for some fixed $b>0$ in $O(1)$ time after $O(R)$ setup except with total probability $R^{-A_*}$.
\end{lemma}
\begin{proof}
Draw the sample of Lemma~\ref{lem:scalar_pilot}. For simultaneous estimates apply Lemmas~\ref{lem:angular_round}, \ref{lem:angular_trial_cost}
and~\ref{lem:angular_estimates}. After the two fresh estimates
of the angular argument, Lemma~\ref{lem:matrix_weights} supplies
a signed vector and a positive envelope with bounded Gram norm.
Its common baseline has mass at most $C\sqrt n$ at $a_0$ and
the rest is on the packed marked list. Condition on this list,
these weights and the scalar and angular computations. Use
independent columns for the estimates of Lemma~\ref{lem:matrix_pilot}.
At accuracy $R^{-1/4}$ the failure probability is at most
$C\exp(-c\sqrt R)$ for each fixed trial. By
Lemma~\ref{lem:matrix_precision} we can compute the estimates
on these columns to error $R^{-1}$ in $O(1)$ time after
$O(R)$ time at the segment root. Adding the change of weights
gives the claimed accuracy for some $b>0$ since $Dh=a^2$.
Increase the individual failure exponents and take a union bound over the list.
\end{proof}

\begin{lemma}[Refined trial]
\label{lem:pilot_single}
For fixed $J>0$, refining one trial of Lemma~\ref{lem:prescribed_trial_estimates} to error $R^{-J}$ in $y_*$ and the three scalar terms of Definition~\ref{def:scalar_targets} costs $O(1)$ additional time.
\end{lemma}
\begin{proof}
For one prescribed trial apply Lemmas~\ref{lem:angular_refine}
and~\ref{lem:angular_single} with exponent $2J+2$ for the
nonlinear point and the scalar terms, respectively. Since
$D=\sqrt R$, both errors are at most $R^{-J}$ and the further
calculation takes $O(1)$ time. Choose the failure exponents
sufficiently large and take a union bound over the prescribed
trials. All these random choices are independent of the decision
matrices.
\end{proof}

\begin{lemma}[Refinement]
\label{lem:pilot_refinement}
For fixed $J>0$ and success in Lemma~\ref{lem:pilot_single} at large $J'$, four independent root arrays estimate $P_0,P_1,P_2$ at $X$ within $R^{-J}$ except with probability $e^{-\Omega(R)}$.
\end{lemma}
\begin{proof}
Fix a successful approximation to the nonlinear point in
Lemma~\ref{lem:pilot_single}, independently of the four matrices.
Form its weights $X'$ in one full pass. By
Lemma~\ref{lem:impulse_accuracy} we may require relative error
$R^{-J'}$ on every positive weight for any fixed $J'$. Thus
$\sum_i X_i'\le C\sqrt n$ and
$\|C(|X'-X|)\|_\F\le C R^{-J'}$, where $u_i^\circ:=\Gamma^\top a_i/k_i$ and
$C(d):=\sum_i d_i u_i^\circ(u_i^\circ)^\top$ as in Definition~\ref{def:matrix_inputs}.

Use fresh row selectors and Lemma~\ref{lem:matrix_precision}
with exponent $J+1$ to compute the three values $P_j(X')$
to error at most $R^{-J}/2$.
The comparison in Lemma~\ref{lem:matrix_pair}, applied to $X'$ and $X$ on the same four matrices, gives
$\max_{0\le j\le2}|P_j(X')-P_j(X)|\le R^{-J}/2$ for sufficiently
large $J'$. Both estimates hold except with probability
$e^{-\Omega(R)}$ by a union bound. The triangle inequality gives
the stated error relative to $P_j(X)$ even when its difference
from the true trace exceeds $R^{-J}$.
\end{proof}

\begin{lemma}[Rounding]
\label{lem:implicit_mesh}
For fixed $A_*,J>0$ and precise input of Lemma~\ref{lem:pilot_single}, fresh shifts give exact $B_{\rm aug}$ rounding and Euclidean error $\le R^{-J}$ in $O(1)$ time except with probability $R^{-A_*}$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:pilot_single} to compute $y_*/\sqrt D$ to accuracy
$R^{-J'}$. Round each coordinate down on a grid of step
$R^{-J-2}$ shifted by an independent uniform fraction of a step.
Project the last coordinate onto the nonnegative half-line.
By the norm bound in Lemma~\ref{lem:angular_setup} use only
a bounded interval with fixed slack and report failure on
overflow. Polynomially many grid values suffice, and comparisons
and reductions take $O(\log R)$ depth. The error at the exact
point is at most $O(\sqrt R)R^{-J-2}\le R^{-J}$. Couple by using
the same shifts at the exact point. For a prescribed successful
approximation the two answers can differ only if a boundary
falls between two corresponding coordinates. Thus the failure
probability besides the approximation is at most
$C R^{J+3-J'}$. Take $J'$ sufficiently large. With $J$
sufficiently large, Lemma~\ref{lem:impulse_accuracy} gives
the residual test of Definition~\ref{def:trial_response} with slack, and
all true normalized quantities change by at most $R^{-10}$.
\end{proof}

\section{Linear programming}
\label{sec:linear_programming}

\subsection{The algorithm and its cost}
\label{subsec:main_algorithm_cost}

\begin{theorem}[Linear programming, formal version of Theorem~\ref{thm:main}]
\label{thm:main_formal}
Let $A\in\R^{m\times n}$ have full column rank and no zero row, let $b\in\R^n$,
$c\in\R^m$ and let $l,u\in\overline{\R}^m$, where $\overline{\R}:=\R\cup\{-\infty,+\infty\}$.
Assume $l_i<u_i$ and $(l_i,u_i)\ne\R$ for $i\in[m]$.
Let $\Omega:=\{x\in\R^m:A^\top x=b,\ l\le x\le u\}$ be bounded.
Let $\Omega^\circ:=\{x\in\R^m:A^\top x=b,\ l<x<u\}$. Suppose the input includes
$x_0\in\Omega^\circ$ and a finite certified bound $U$ satisfying Eq.~\eqref{eq:input_magnitude}.

For $\epsilon\in(0,1)$, let $m_*:=\max\{m,m_0\}$, $\ell:=\log(4m_*)$ and
$\kappa:=\log(emU/\epsilon)$. Let $\mathcal T_w\ge\nnz(A)+m$ and $\mathcal T_d\ge1$ bound the work and
parallel depth of one permitted solve as in Definition~\ref{def:permitted_systems}.
For Eq.~\eqref{eq:intro_lp}, Algorithm~\ref{alg:main} returns $x\in\Omega$ with
$c^\top x\le\mathrm{OPT}+\epsilon$ with probability at least $2/3$.
On every outcome the number of permitted systems is at most
\[
 O(\sqrt n\ell^{1/2}\kappa).
\]
The work and total parallel depth are, respectively,
\[
 O(\sqrt n\ell^{1/2}\kappa\cdot\mathcal T_w)
 \quad\text{and}\quad
 O(\sqrt n\ell^{1/2}\kappa\cdot\mathcal T_d).
\]
\end{theorem}
\begin{proof}
Lemma~\ref{lem:main_algorithm} gives the feasibility, objective and
probability guarantees. Lemma~\ref{lem:main_algorithm_time} gives the
number of permitted systems and the running time. The work and
depth bounds follow from Definition~\ref{def:permitted_systems}.
\end{proof}

\begin{algorithm}[!ht]
\caption{\textsc{Main}: implementation}\label{alg:main}
\begin{algorithmic}[1]
\Procedure{Main}{$A\in\R^{m\times n},b\in\R^n,c\in\R^m,l,u\in\overline{\R}^m,$\Comment{Lemmas~\ref{lem:main_algorithm} and~\ref{lem:main_algorithm_time}}\newline
  $x_0\in\Omega^\circ,U\in[4,\infty),\epsilon\in(0,1)$}
  \State $m_*\gets\max\{m,m_0\}$, $\ell\gets\log(4m_*)$, $\kappa\gets\log(emU/\epsilon)$. \Comment{$U$ satisfies Eq.~\eqref{eq:input_magnitude}}
  \If{the initial reduction returns a point $x$}\Comment{Lemma~\ref{lem:regime_reduction}}
    \State \Return $x$.
  \EndIf
  \State $R\gets C_\lambda\ell$, $D\gets\sqrt R$.
  \If{$n\le C_n R$}
    \State \Return the point obtained by the deterministic algorithm. \Comment{Lemma~\ref{lem:small_dimension_solver}}
  \EndIf
  \State \textsc{PathStepper} {\rm pStepper}. \Comment{Algorithms~\ref{alg:path_stepper_private} and~\ref{alg:path_stepper_public}}
  \State $\mathsf{status}\gets$ {\rm pStepper}.\Call{Initialize}{$x_0$}. \Comment{Theorem~\ref{thm:path_stepper}(a)}
  \State \textbf{if} $\mathsf{status}=\textsc{Fail}$ \textbf{then} \Return $x_0$.
  \State $N\gets\lceil m^{10}/D\rceil$, $N_{\rm rem}\gets100\lfloor C\sqrt n\kappa/m^{10}\rfloor$. \Comment{Lemma~\ref{lem:group_termination}}
  \While{{\rm pStepper}.\textsc{RemainingTime}() $>4m^{10}$}\Comment{Theorem~\ref{thm:path_stepper}(b)}
    \State \textbf{if} $N_{\rm rem}=0$ \textbf{then} \Return $x_0$.
    \State $N_{\rm rem}\gets N_{\rm rem}-1$.
    \State $\mathsf{status}\gets$ {\rm pStepper}.\Call{OneStep}{$N,\textsc{Nonfinal}$}. \Comment{Theorem~\ref{thm:path_stepper}(c)}
    \State \textbf{if} $\mathsf{status}=\textsc{Fail}$ \textbf{then continue}.
  \EndWhile
  \State $T_{\rm last}\gets\min\{5m^{10},C\sqrt n\kappa\}$, $N_{\rm last}\gets\lceil T_{\rm last}/D\rceil$. \Comment{Lemma~\ref{lem:group_termination}}
  \State $\mathsf{ans}\gets$ {\rm pStepper}.\Call{OneStep}{$N_{\rm last},\textsc{Final}$}. \Comment{Theorem~\ref{thm:path_stepper}(c)}
  \State \textbf{if} $\mathsf{ans}=\bot$ \textbf{then} \Return $x_0$.
  \State $(x,r,\pi)\gets\mathsf{ans}$.
  \State \textbf{if} $(x,r,\pi)$ passes the feasibility and gap tests \textbf{then} \Return $x$. \Comment{Lemma~\ref{lem:group_termination}}
  \State \Return $x_0$.
\EndProcedure
\end{algorithmic}
\end{algorithm}

\begin{lemma}[Correctness of \textsc{Main} in Algorithm~\ref{alg:main}]
\label{lem:main_algorithm}
Under the assumptions of Theorem~\ref{thm:main_formal},
\textnormal{\textsc{Main}} returns a feasible $x$ with
$c^\top x\le\mathrm{OPT}+\epsilon$ with probability at least $2/3$.
\end{lemma}
\begin{proof}
We distinguish the true
Gram matrix $M$ from the delayed Gram matrix $G$. We estimate the row
quadratic forms of $G^{-1}$. The proof controls $M-G$ in relative
operator norm so that these estimates also bound the row lengths
for $M$. Define $R:=C_\lambda\ell$ and $D:=\sqrt R$ as in
Definition~\ref{def:delayed_parameters}. Apply
Lemma~\ref{lem:regime_reduction} first and use Lemma~\ref{lem:small_dimension_solver}
on the remaining inputs with $n\le C_n R$.
In either terminating branch the corresponding lemma gives the claim.

On the delayed path call {\rm pStepper}.\textsc{Initialize}$(x_0)$ once.
On \textsc{Fail} return $x_0$. By Theorem~\ref{thm:path_stepper}(a) and
Lemma~\ref{lem:path_state_initialize}, on the initialization event the
private state $\mathcal X$ satisfies the bounds of Lemma~\ref{lem:path_start}
and Definition~\ref{def:mass_start}.

Use this same {\rm pStepper} in the loop. By Theorem~\ref{thm:path_stepper}(b),
\textsc{RemainingTime}() reads the last accepted state.
By Theorem~\ref{thm:path_stepper}(c), a nonfinal pass replaces this state by
the checked endpoint. A failure preserves its weights, clocks and scores.
Hence by induction the next call starts at the last accepted boundary,
including after a failed reset. Each retry uses fresh randomness and
consumes one of the allowed attempts.

In the final call Theorem~\ref{thm:path_stepper}(c) gives $\bot$ or
$(x,r,\pi)$ at termination. On the valid path the point is the one in
Lemma~\ref{lem:path_endpoint}.
Return $x$ only after checking feasibility and the gap with this $r,\pi$.
If the call returns $\bot$ or either test fails, return $x_0$.
The probability bound, including initialization and all retries,
follows from Lemma~\ref{lem:group_termination}.

We explain the choices of constants. Fix $K,\rho$ as in
Definition~\ref{def:spectral_energy}, take $k_0$ sufficiently small in
Theorem~\ref{thm:period_progress}, then $d_0$ sufficiently large and
$\theta$ sufficiently small in Lemma~\ref{lem:mass}.
Choose $\eta,\eta_*$ small compared with $k_0,\theta^2$.
The absolute constants in Lemma~\ref{lem:energy_change} permit choosing
$C_*$ of Lemma~\ref{lem:motion_prefix_bounds} now. Take $C_S$ large
and $L$ sufficiently large, with path rates as in
Lemmas~\ref{lem:clock} and~\ref{lem:gram_motion}. Fix the displacement
cap $\tau_0$ and the constants for the inverse estimates in
Lemmas~\ref{lem:inverse_event}--\ref{lem:inverse_mean} and~\ref{lem:inverse_smooth}--\ref{lem:normalized_inverse}. Take $C_\lambda$ sufficiently
large for the pressure and inactive and capped row estimates,
using $C_1=1000$ in Lemma~\ref{lem:mass}, and take $\omega,\delta$
sufficiently small for the frame, price and boundary estimates.
In particular require $\delta+2\omega<1/C_\lambda$.

Choose the residual constants $l,C_0,\Lambda$ in this order
and the constants for Lemmas~\ref{lem:trusted_projection}
and~\ref{lem:sampled_correction}. Take $\epsilon_c$ small,
$c_3,c_4$ large, then $\gamma$ and $\gamma_{\rm r}$ in
Lemmas~\ref{lem:energy_change} and~\ref{lem:score_noise} large.
Take $C_b,C_{\rm time}$ sufficiently large in Lemma~\ref{lem:period_step_count}.
The comparison of $b_j$ to $1+\|P\|_\F$ is uniform for small
tracking errors. Choose $K_F$ large, $C_s$ large after $\delta$,
then $\eta_0$ small for the score and comparison estimates.
Take $\eta_f,\eta_z$ sufficiently small, then $a$ sufficiently
small after all these choices. In particular the width
coefficients in the correction procedures may depend on both
tracking tolerances. The fixed precision and failure exponents
can now be used to choose the array widths, the integer constants
of the scalar procedures, the degree thresholds and the routing
bounds. Finally choose $C_n$ sufficiently large in
Lemma~\ref{lem:mass}, $C_m$ sufficiently large for the work
bounds of Lemma~\ref{lem:frame_work} and $m_0$ sufficiently
large for all asymptotic estimates.
\end{proof}

\begin{lemma}[Running time of \textsc{Main} in Algorithm~\ref{alg:main}]
\label{lem:main_algorithm_time}
Under the assumptions of Theorem~\ref{thm:main_formal},
\textnormal{\textsc{Main}} uses $O(\sqrt{n\ell}\kappa)$ permitted
systems and takes $O(\sqrt{n\ell}\kappa)$ time on every outcome.
\end{lemma}
\begin{proof}
We measure time as in Definition~\ref{def:permitted_systems}
and count each permitted solve separately.
Lemma~\ref{lem:regime_reduction} gives the bound for the initial reduction.
For $n\le C_nR$ the remaining deterministic algorithm takes
$O(n\kappa)$ time and uses no solves by Lemma~\ref{lem:small_dimension_solver}.
Here $n=O(\sqrt{n\ell})$ since $R=C_\lambda\ell$.

On the remaining branch compute $N$ and $N_{\rm last}$ by doubling
and binary search in $O(\ell)$ scalar operations since both are
$O(m^{10})$. By Theorem~\ref{thm:path_stepper}(a) and (b), the single
initialization takes $O(R)$ time and each loop test takes $O(1)$ time.
There is at most one more test than nonfinal attempts.
Computing the retry limit by successive subtractions takes
$O(1+\sqrt n\kappa/m^{10})$ time.

For each nonfinal call take $T=2m^{10}$. By Theorem~\ref{thm:path_stepper}(c)
the call takes $O(R+T\sqrt R+n)=O(T\sqrt R)$ time since $n\le m\le T$
and $D=\sqrt R\le T$. This includes the reset and all its solves
even if the check fails. Lemma~\ref{lem:group_termination} allows at most
$100\lfloor C\sqrt n\kappa/m^{10}\rfloor$ such calls.
The final call uses $T=\min\{5m^{10},C\sqrt n\kappa\}$ and takes
$O(R+T\sqrt R)$ time without a reset. The output tests use a constant
number of sparse products, parallel row passes and reductions.
Thus the total running time on every outcome is
\[
 O(R+\sqrt n\kappa\sqrt R)=O(\sqrt{n\ell}\kappa),
\]
where the equality uses $R=C_\lambda\ell$ and $\kappa=\Omega(\ell)$.
The same sum bounds the number of permitted solves.
\end{proof}

\begin{definition}[Reduced range]
\label{def:unit_range}
For fixed $C_\lambda,C_m$ set $R:=C_\lambda\ell$ and require $m\ge m_0$, $m\ge nR^{C_m}$ and $\mathcal T_d=\Omega(R)$.
\end{definition}

\begin{lemma}[Reduction]
\label{lem:regime_reduction}
Under Theorem~\ref{thm:main_formal}, $O(\sqrt{n\ell}\kappa)$ worst-case time gives the regime of Definition~\ref{def:unit_range} or a feasible point of objective error $\le\epsilon$ with probability $\ge2/3$.
\end{lemma}
\begin{proof}
For $m<m_0$ use Lemma~\ref{lem:unit_path} directly.
For $m\le nR^{C_m}$ use Lemma~\ref{lem:aspect}.
Otherwise if $n<m/d$ for $d$ in Lemma~\ref{lem:solve_depth}
the depth bound follows from that lemma. For $n\ge m/d$
apply Lemma~\ref{lem:components}. Failure gives the depth
bound. On success solve the components by Lemma~\ref{lem:component_solve}.
The respective running times are $O(d^6(1+\ell)^3)$ and $O(d^4\kappa)$.
Both fit the claimed bound since $d<2m^{1/100}$ and $n\ge m/d$.
\end{proof}
\subsection{Restarting at verified states}
\label{subsec:linear_restarting_at_verified_states}

\begin{lemma}[Termination]
\label{lem:group_termination}
After initialization by Theorem~\ref{thm:path_stepper}(a), the groups of Algorithm~\ref{alg:main} reach termination within the resource bounds of Theorem~\ref{thm:main_formal} with probability at least $2/3$.
\end{lemma}
\begin{proof}
Use groups of ordinary periods with fresh public observations.
At each loop test, {\rm pStepper}.\textsc{RemainingTime}() estimates the
remaining ordinary time from the accepted state with error $O(D+1)$
by Lemma~\ref{lem:stepper_remaining}.
If the estimate exceeds $4m^{10}$, take a nonfinal group of
$N=\lceil m^{10}/D\rceil$ periods. Its duration lies in
$[m^{10},2m^{10}]$. Otherwise finish in one final group. For {\rm pStepper}
in Theorem~\ref{thm:path_stepper}(c) use physical time bounds $2m^{10}$ in
\textsc{Nonfinal} mode and $\min\{5m^{10},C\sqrt n\kappa\}$ in \textsc{Final} mode.
In the latter case the remaining time is at most $4m^{10}+O(D+1)$
and at most $C\sqrt n\kappa$ by Lemma~\ref{lem:clock} for sufficiently large $C$.
Each completed period lasts at least $D$, so $N_{\rm last}$ periods suffice.
The number of committed
steps and attempted segments per group is below $m^{15}$ by the
caps there. Lemma~\ref{lem:mass} and Theorem~\ref{thm:path_stepper}(c)
bound the conditional probability of any failed requirement of
an attempt by $1/50$ for suitable constants. More explicitly,
stop just before the first candidate violating a deterministic
precondition. Up to that point the input bounds propagate by
Lemma~\ref{lem:mass}, and each new period starts with the
strict energy bound of Theorem~\ref{thm:period_progress}. An erroneous
certificate or an excess of discarded work is included in
Theorem~\ref{thm:path_stepper}(c). Thus neither probability estimate
conditions on subsequent success.
By Lemma~\ref{lem:path_state_initialize} the initial state meets
Definition~\ref{def:mass_start} except with probability $m_*^{-50}$.
On every passed reset, Lemma~\ref{lem:path_state_reset} gives the same
starting requirements without conditioning on the accuracy of earlier estimates.

We verify that a valid nonfinal endpoint passes the internal check of
\textsc{OneStep}. Its record contains
exactly the committed durations and transitions by Lemma~\ref{lem:step_commit}.
The remaining time estimate and the duration bound above exclude termination
in this group. Hence the clock test of Definition~\ref{def:path_state_clock} passes.
Substituting the forcing of Definition~\ref{def:path_clock} into
Definition~\ref{def:path_step} gives $z^+=r^+\tilde c^+-A\pi^+$.
Since $w_i^+=e^{-\sigma t}(w_i+e_i')$ with $e_i'\ge0$, the floor
$w_i\ge e^{-\sigma T_{\rm elapsed}}w_i^{(0)}$ holds by induction. Lemmas~\ref{lem:virtual_point_cost} and~\ref{lem:row_residual}
give the virtual point and residual tests. The group lasts at least $m^{10}$,
so Lemma~\ref{lem:mass} gives $\sum_i w_i\le6n/5$ and $S\le KD+2J_0$.

Write $G$ for the matrix just before the reset.
We have
\[
 \log(a_i^\top M^{-1}a_i)\le\log(a_i^\top G^{-1}a_i)-\log(1-\omega)
 \le l_i'+\delta+2\omega,
\]
where the first step follows by inverting $M\succeq(1-\omega)G$
and evaluating the quadratic forms at $a_i$. The second step follows
from the deficit bound $\log(a_i^\top G^{-1}a_i)\le l_i'+\delta$
in Lemma~\ref{lem:mass}, since $-\log(1-\omega)\le2\omega$ for
$\omega\le1/2$.
The reset of Lemma~\ref{lem:path_state_scores}
does not change $k$. Thus each $p_i$ in Definition~\ref{def:mass_start}
increases by a factor of at most $\exp(R(\delta+2\omega)/2)$.
The logarithmic term in $S$ increases by at most $H Q_0R(\delta+2\omega)/2\le J_0$.
Indeed, multiplying $\Phi$ by a factor $B\ge1$ multiplies $1+\Phi/Q_0$
by at most $B$. The reset removes the nonnegative term $E_m$ and preserves $E_e$.
Theorem~\ref{thm:period_progress} gives $E\le KD/4$ at this period end, and the new
$S$ is at most $KD+3J_0\le KD/2+4J_0$ by the choice of $C_n$.
This proves the endpoint tests of Definition~\ref{def:path_state_endpoint}.

On output verify $A^\top x=b$ and membership in the truncated
box. With the final $r>0,\pi$ recompute $z=rc-A\pi$ and require
\[
 z^\top x-\sum_i\min\{z_i l_i,z_i u_i\}\le r\epsilon .
\]
This test passes at the endpoint of Lemma~\ref{lem:path_endpoint}.
For any feasible optimizer $x_*$, the left hand side is at
least $z^\top(x-x_*)=r(c^\top x-\mathrm{OPT})$, since the
truncation preserves every feasible point.
The nonfinal check fits its separate allowance by Lemma~\ref{lem:one_step_time}.

Within each call to {\rm pStepper}.\textsc{OneStep}, the segment restarts
of Lemma~\ref{lem:step_commit} use the same attempt budget.
A nonfinal \textsc{Fail} leaves the accepted state unchanged, so the
next loop test gives the same estimate. A \textsc{Pass} advances it
by one verified group. A final $\bot$, a failed output test or
exhaustion of the global budget returns $x_0$.
There are at most $J:=\lfloor C\sqrt n\kappa/m^{10}\rfloor$ long
groups by Lemma~\ref{lem:clock}. Conditional on a valid initialization,
each retry from an accepted state uses fresh randomness. Given the
history before that retry its failure probability is at most $1/50$.
Thus the expected number of attempts per long group is at most
$\sum_{i\ge0}50^{-i}=50/49$. For $J>0$ Markov's inequality bounds the
probability of exhausting $100J$ attempts by $1/49$. For $J=0$ no
long group is needed. Use one last attempt. Together with the
initialization error, the total failure probability is below
$1/3$. The work caps sum to the bound in Theorem~\ref{thm:main_formal}.
Check costs before each operation. An undefined operation
is treated as failure of its innermost calculation under
these rules, or of the algorithm outside an attempt.
\end{proof}

\subsection{The path with unit weights}
\label{subsec:unit_path}

\begin{lemma}[Row gap]
\label{lem:row_gap}
For the scales $s_i,\zeta_i$ of Definition~\ref{def:barrier_scales_projection}, if $x_i\in(l_i,u_i)$, $z_i\in\R$ and $r_i:=s_i z_i+\zeta_i$ with $|r_i|\le1$, then $(x_i-x_i')z_i\le1+|r_i|$ for $x_i'\in[l_i,u_i]\cap\R$.
\end{lemma}
\begin{proof}
Let $x_i\in(l_i,u_i)$ and $z_i\in\R$. Let $s_i:=1/\sqrt{\phi_i''(x_i)}$ and
$\zeta_i:=s_i\phi_i'(x_i)$ as in Definition~\ref{def:barrier_scales_projection}.
For $z_i>0$ the lower endpoint is finite, since on an upper
half-line $r_i=1+s_i z_i>1$. It suffices to take $x_i'=l_i$.
On a lower half-line $z_i(x_i-l_i)=1+r_i$. On a finite interval
define $v:=c_i^b(x_i-l_i)\in(0,\pi)$. Then
\[
 z_i(x_i-l_i)=\frac{v(\cos v+r_i)}{\sin v}
 \le\frac{v(\cos v+|r_i|)}{\sin v}\le 1+|r_i|,
\]
where the first step follows from $s_i=\sin v/c_i^b$ and
$\zeta_i=-\cos v$, the second step uses $\sin v>0$, and the
third step uses $|r_i|(v-\sin v)\le\sin v-v\cos v$.
Indeed $|r_i|\le1$ and $v-\sin v\le\sin v-v\cos v$ by
$\tan(v/2)\ge v/2$. Reflect the interval for $z_i<0$.
The zero case is immediate.
\end{proof}

\begin{definition}[Independent blocks]
\label{def:unit_blocks}
Use independent coordinate blocks of size at most $d'$ with local equalities $B^\top(x-x_0)=0$, where $B$ has independent columns. Require each local feasible point to extend to a feasible point by fixing the other coordinates at $x_0$. A single block allows $d'=m$.
\end{definition}

\begin{lemma}[Unit weights]
\label{lem:unit_path}
For the blocks of Definition~\ref{def:unit_blocks}, the unit-weight path gives a combined feasible point of objective error at most $\epsilon$ in $O(\sqrt{d'}\kappa)$ steps.
\end{lemma}
\begin{proof}
Write $B$ for the local equality matrix, with independent
columns, and $d'$ for a common upper bound on the number of
local coordinates. The equalities are $B^\top(x-x_0)=0$.
We may replace $d'$ by $\min\{d',m\}$.
We only use a decomposition for which every local feasible
point can be extended to a feasible point by keeping the other
coordinates at $x_0$. Thus the bounds on $U$ still apply.

Write $S:=\operatorname{Diag}(s)$ for the interval scales
of Definition~\ref{def:barrier_scales_projection},
$z:=tc_{\rm path}-B\pi$ and $r:=Sz+\zeta$.
Begin at $x_0$ with $t:=1$, $\pi:=0$ and
$c_{\rm path}:=c_{\rm aux}:=-\phi'(x_0)$, so $r=0$.
Fix a sufficiently small absolute $\delta_s>0$.
Multiply $t$ by $\gamma:=1-\delta_s/\sqrt{d'}$
until $t\le\delta_s/(4\sqrt{d'} U^2)$.
Switch the cost to $c$ with $\gamma:=1$, then use
$\gamma:=1+\delta_s/\sqrt{d'}$ until $t\ge16m/\epsilon$.
At each moving step define $r^0:=\gamma r-(\gamma-1)\zeta$.
At the switch define $r^0:=r+tS(c-c_{\rm aux})$.
Use the updates
\[
 \begin{aligned}
 y&:=(B^\top S^2 B)^{-1}B^\top S r^0,&
 r'&:=r^0-SBy,\\
 \pi^+&:=\gamma\pi+y,&
 x^+&:=x-S r',\qquad t^+:=\gamma t .
 \end{aligned}
\]
If $\|r\|_2\le\delta_s$, then
$\|r'\|_2\le\|r^0\|_2\le3\delta_s$, where the first
inequality uses orthogonal projection and the second uses
$|\zeta_i|\le1$, $s_i\le U$ and
$\|c\|_\infty+\|c_{\rm aux}\|_\infty\le2U$.
We have $B^\top S r'=0$ and the new point is interior
by the endpoint bound in Lemma~\ref{lem:endpoint_distance}.
In the old scales $S z^++\zeta=r'$. Moreover
\[
 \phi_i'(x_i^+)-\phi_i'(x_i)
 =-r_i'/s_i+O((r_i')^2/s_i)
\]
by integrating $\phi_i''=1/s_i^2$ and using $|s_i'|\le1$.
Thus $\|r^+\|_2\le C\|r'\|_2^2\le\delta_s$,
since $s_i(x_i^+)/s_i=1+O(|r_i'|)$.
At termination Lemma~\ref{lem:row_gap} gives
$(x_i-x_i')z_i\le 2$ for any feasible $x'$. The local equalities
cancel the multiplier terms on each set. Thus for a minimizer $x'$
we have $t(c^\top x-\mathrm{OPT})=\sum_i(x_i-x_i')z_i\le 2m$.
The stopping rule gives objective error at most $\epsilon$.
The two geometric progressions take $O(\sqrt{d'}\,\kappa)$ steps.
\end{proof}

\begin{lemma}[Unit step cost]
\label{lem:unit_step}
Each step of Lemma~\ref{lem:unit_path} on one block of Definition~\ref{def:unit_blocks} takes one local solve for $B$, sparse products and linear work with scalar depth $O(\ell)$.
\end{lemma}
\begin{proof}
The local projection in Lemma~\ref{lem:unit_path} uses one system with the local equality matrix and sparse products. The other operations are coordinate updates and reductions, of linear work and depth $O(\ell)$.
\end{proof}

\subsection{Solve depth and independent components}
\label{subsec:components}

\begin{definition}[Projection graph]
\label{def:component_graph}
For a symmetric matrix, join distinct indices with nonzero entry and take the connected components.
Let $P:=A(A^\top A)^{-1}A^\top$ and $d$ be the least power of
two with $d^{100}\ge m$.
\end{definition}

\begin{lemma}[Depth bound]
\label{lem:solve_depth}
For $m\ge m_0$ in Definition~\ref{def:component_graph}, $\mathcal T_d=\Omega(\ell)$ if $n<m/d$ or some component of $P$ has more than $d$ rows.
\end{lemma}
\begin{proof}
For positive diagonal $D$ define
$N(D):=(A^\top DA)^{-1}$, $K(D):=AN(D)A^\top$
and $P:=K(I)$. Relate two indices if $K_{ij}(D)$ is
nonzero as a rational function of the diagonal entries.
This relation is reflexive by the nonzero rows and symmetric
by definition. It is transitive since
\[
 \partial_{D_{rr}} K_{ij}(D)=-K_{ir}(D)K_{rj}(D)
\]
by differentiating the inverse. In particular every connected
component of the graph of nonzero entries of $P$ lies in one
class.

Let $C$ be a class. Fix $i\in C$ and a coordinate $\alpha$
such that $(N(D)a_{[i]})_\alpha$ is not identically zero.
For $j\in C$,
\[
 \begin{aligned}
 \partial_{D_{ii}} (N(D)a_{[j]})_\alpha
   &=-(N(D)a_{[i]})_\alpha K_{ij}(D),\\
 \partial_{D_{jj}} (N(D)a_{[i]})_\alpha
   &=-(N(D)a_{[j]})_\alpha K_{ji}(D).
 \end{aligned}
\]
The first identity shows that $(N(D)a_{[j]})_\alpha$ is
not identically zero, so the derivative in the second identity
is nonzero as a rational function. These derivatives are
simultaneously nonzero on a nonempty open set of positive
diagonals, since a nonzero polynomial cannot vanish on an
open set.

Use right hand side $a_{[i]}$ in a permitted system.

For a randomized exact solve fix a tape correct at
a countable dense set of positive diagonals, which holds
almost surely. On any open set with fixed computation,
continuity gives agreement everywhere on the set.

Restrict the open set successively for each comparison in
the computation. If equality holds throughout the current
set keep that answer, and otherwise take a nonempty open
subset with a strict answer, by continuity on the fixed
branch. The arithmetic operations and scalar functions of
Section~\ref{sec:preliminaries} are continuous on their
domains. There are finitely many operations under the work
bound. Thus on a nonempty open set the fixed output
coordinate depends on all $|C|$ diagonal inputs in a fixed
computation. Preprocessing of $A$ is independent of these
inputs. With fan-in at most $a_0\ge2$ the number of input
ancestors of one output at depth $h$ is at most $a_0^h$
by induction. It follows that $|C|\le a_0^{\mathcal T_d}$.

Choose $d$ to be the smallest power of two with $d^{100}\ge m$.
If any component of $P$ has more than $d$ rows, then
$\mathcal T_d=\Omega(\ell)$. In particular this holds when
$n<m/d$, since every diagonal entry of $P$ is positive and
each diagonal block has rank at least one, whereas $P$ has
rank $n$.
\end{proof}

\begin{lemma}[Components]
\label{lem:components}
If $n\ge m/d$ in Definition~\ref{def:component_graph}, $O(d^6(1+\ell)^3)$ time suffices to recover $P$ with components of size at most $d$ or certify a larger component.
\end{lemma}
\begin{proof}
For $n\ge m/d$ we test whether $P$ has only components of
size at most $d$. Compute the $2d$ products
$P(j^r)_{j=1}^m$ for $0\le r<2d$, each with a permitted
system and sparse products. Work separately on each row.
If the row has $k\le d$ nonzeros $w_1,\ldots,w_k$ at
distinct indices $t_1,\ldots,t_k$, its entries in these
products are the moments $M_r=\sum_v w_v t_v^r$.
For $1\le h\le d$ form $H_h:=(M_{a+b})_{0\le a,b<h}$.
The largest $h$ for which $H_h$ is nonsingular is exactly $k$.
Indeed $H_h$ factors through the columns $(t_v^a)_{a<h}$
with diagonal weights $w_v$. At $h=k$ these columns form
an invertible Vandermonde matrix $V$, and larger matrices
have rank at most $k$.

Define $H':=(M_{a+b+1})_{0\le a,b<k}$ and
$S_r:=\tr[(H' H_k^{-1})^r]$ for $0\le r<2k$.
Then $S_r=\sum_v t_v^r$ since
$H' H_k^{-1}=V\operatorname{Diag}(t)V^{-1}$.
At a half-integer cut $u$, the number of indices above $u$
is the number of positive squares of the form with matrix
\[
 (S_{a+b+1}-u S_{a+b})_{0\le a,b<k}
 =V\operatorname{Diag}(t-u\mathbf1)V^\top .
\]
Indeed an invertible change of variables preserves the
maximum dimension of a subspace with positive definite
restriction. For a diagonal form this is the number of
positive entries, by intersecting with the span of the
nonpositive coordinates. To find the number, eliminate a
nonzero diagonal entry by completing a square. If all
diagonal entries vanish and an off-diagonal entry is nonzero,
first use the sum of the corresponding basis vectors in place
of one of them. Stop on the zero matrix.
Binary subdivision of the integer range from one to the next
power of two above $m$ now recovers all indices in $O(\ell)$
levels with at most $d$ nonempty intervals per level.
Solve the Vandermonde system using the first $k$ moments
to recover the entries. This argument allows both signs of
the nonzero entries.

Cap the computations at these sizes, reporting failure for
any invalid operation or inconsistent count. Verify that
the candidate $\widehat P$ is symmetric, that
$\widehat P^2=\widehat P$, $\tr[\widehat P]=n$ and
$\widehat P A=A$. These conditions imply $\widehat P=P$
since both are orthogonal projections onto the column
space of $A$. Propagate the smallest row index along the
nonzero entries for $d$ rounds, starting with the index of
each row. Check that adjacent labels agree and each label
occurs at most $d$ times. Equal final labels identify a
component, since each such label comes from a single row
connected to every row carrying that label. If all components
of $P$ have size at most $d$, all rows have at most $d$
nonzeros and every test passes. Hence failure certifies
$\mathcal T_d=\Omega(\ell)$.

We detail the scalar work with bounded fan-in. Row recovery
uses $O(d^4(1+\ell))$ operations per row by ordinary dense
elimination, powering by successive products and counting at
most $d$ cuts at each level. Rows run in parallel.
The verification products use at most $md^2$ and
$d\nnz(A)$ scalar products of entries, respectively, by
expanding along the shared index. For the second product
copy the list of at most $d$ neighbors of each row to each
nonzero of that row of $A$. Group products by their pair
of output indices, also inserting the entries of the matrix
being compared with negative sign, and check zero sums.
Likewise propagate labels by grouping edges by their
endpoints and computing minima. Records can be copied
within sorted groups by successive doubling in $O(\ell)$
parallel rounds, as can sums, minima and counts. At each
doubling only combine consecutive runs with the same key.

Use Lemma~\ref{lem:sorting_network} for the groupings. The number
of records is polynomial in $m$, so each sort takes $O(\ell)$ layers.
Including the $d$ propagation rounds and grouping the
components, a bound for all auxiliary work and scalar depth
is $O((\nnz(A)+m)d^6(1+\ell)^3)$ and $O(d^6(1+\ell)^3)$,
respectively. The $2d$ products with $P$ take as many systems and
$O(d(\nnz(A)+m))$ additional work with $O(d\ell)$ depth.
These costs give the stated time by Definition~\ref{def:permitted_systems}.
\end{proof}

\begin{lemma}[Component solution]
\label{lem:component_solve}
If Lemma~\ref{lem:components} returns $P$ with components of size $\le d$, $O(d^4\kappa)$ time suffices for a feasible point of value at most $\mathrm{OPT}+\epsilon$.
\end{lemma}
\begin{proof}
Since $P$ is the orthogonal projection onto the column space of $A$,
the equalities $A^\top(x-x_0)=0$ are equivalent to
$P(x-x_0)=0$. On each component $C$ take $B$ to be independent
columns spanning the column space of $P_{CC}$, found by
elimination. Then $B^\top(x_C-x_{0,C})=0$ is the local
equality. The intervals and objective also separate over the components.
Use the step of Lemmas~\ref{lem:unit_path} and~\ref{lem:unit_step} with $d':=d$ on the
components in parallel. Gather each list by sorting by label and
row index with Lemma~\ref{lem:sorting_network} and reading the next
$d$ positions from the group start with matching label. This takes
$O(m(\ell+d))$ work and $O(\ell+d)$ depth. Dense solution and
vector arithmetic on one component take $O(d^3)$ work and depth
per step. There are $O(\sqrt d\,\kappa)$ steps. Thus the total work
is $O(md^4\kappa)$ and the depth is $O(d^4\kappa)$. The claim follows
from $\mathcal T_w\ge m$ and $\mathcal T_d\ge1$.
\end{proof}

\subsection{The case of small aspect ratio}
\label{subsec:aspect_path}

\begin{definition}[Bounded aspect ratio]
\label{def:aspect_input}
Use Eq.~\eqref{eq:intro_lp}, $x_0,U,\epsilon$ of Subsection~\ref{subsec:our_results} with $R:=C_\lambda\ell$ and $n\le m\le nR^{C_m}$. The time unit is that of Definition~\ref{def:permitted_systems}, with constants allowed to depend on fixed $C_m,C_\lambda$.
\end{definition}

\begin{definition}[Aspect ratio parameters]
\label{def:aspect_scales}
For the inputs of Definition~\ref{def:aspect_input}, fix a sufficiently large absolute $K_0$ and let $K:=K_0+\log(m/n)$, $\nu:=n/m$, $a:=1+1/K$, $\alpha:=K^{-20}$ and $\delta:=K^{-8}$. Set $s_i:=1/\sqrt{\phi_i''(x_i)}$, $\zeta_i:=s_i\phi_i'(x_i)$, $D:=\diag(sw^{-a/2})$, $P:=P(D)$ and $\sigma:=\operatorname{diag}(P)$.
\end{definition}

\begin{definition}[Discrepancy and norms]
\label{def:aspect_norms}
With the scales of Definition~\ref{def:aspect_scales} and stored correction $b^e$, set $d_i':=1-(\nu+\sigma_i)/w_i-b_i^e$ and $r:=s(tc_{\rm path}-A\pi_*)/w+\zeta$. Let $\|v\|_*:=\max\{\|v\|_w,\|v\|_\infty\}$ and $\|(p',q')\|_{*,1}:=\|p'\|_*+\|q'\|_*$. Here $O_*(b)$ denotes a vector of mixed norm at most $Cb$ in the input weights.
\end{definition}

\begin{definition}[Valid input]
\label{def:aspect_valid}
For $d',r$ of Definition~\ref{def:aspect_norms}, check $x\in\Omega^\circ$, $\nu/2\le w_i\le3$, $\sum_i w_i\le3n$, $\|r\|_*\le\alpha$ and $\|b^e\|_*\le\alpha$ directly. A valid input passes these checks and also satisfies $\|d'\|_\infty\le\delta$.
\end{definition}

\begin{lemma}[Bounded ratio]
\label{lem:aspect}
For $n\le m\le nR^{C_m}$ in Definition~\ref{def:aspect_input}, $O(\sqrt{nR}\kappa)$ worst-case time gives feasible $x$ with $c^\top x\le\mathrm{OPT}+\epsilon$ with probability at least $2/3$.
\end{lemma}
\begin{proof}
Let $K$ be as in Definition~\ref{def:aspect_scales}. We prove a running time of $O(\sqrt n K^{49}\kappa)$
as in Definition~\ref{def:permitted_systems}. This suffices
since $K\le K_0+C_m\log R$ and
$(K_0+C_m\log R)^{49}=O(\sqrt R)$.

For $m<m_0$ apply Lemma~\ref{lem:unit_path} directly.
Otherwise use $d$ of Lemma~\ref{lem:solve_depth}.
When $n\ge m/d$ perform the component test in
Lemma~\ref{lem:components}. On success solve the components
in parallel by Lemma~\ref{lem:component_solve}.
The respective running times are $O(d^6(1+\ell)^3)$ and
$O(d^4\kappa)$. Both are
$O(\sqrt n\kappa)$ since $d<2m^{1/100}$ and $n\ge m/d$.
In all remaining cases $\mathcal T_d=\Omega(\ell)$ by
Lemma~\ref{lem:solve_depth}. Thus a permitted system together
with a constant number of sparse products, vector operations
and reductions takes $O(1)$ time.

Let $\Pi$ be the weighted projection of Definition~\ref{def:barrier_scales_projection} and $X:=\|r\|_\infty$ as in Definition~\ref{def:centrality_residual}. Use the discrepancy and validity conditions of Definitions~\ref{def:aspect_norms} and~\ref{def:aspect_valid}.
We use the actual weights in the barrier and reserve $b^e$ for the
next change of weights. The algorithm checks the change of the discrepancy between
the endpoints of successively longer sequences.

At $x_0$ set $b^e:=0$ and initialize $w$ to give
$\|d'\|_\infty\le\delta/10$. In log coordinates damp the map
$w\mapsto\nu\mathbf 1+\sigma(D)$ with step $1/(1+a)$.
The Jacobian of the damped map is
\[
 \frac{a}{1+a}
 (I-\diag(\nu\mathbf1+\sigma)^{-1}(\diag(\sigma)-P\circ P)).
\]
This follows by differentiating the inverse in the projection.
The entries are nonnegative and each row sums to $a/(1+a)$.
The map is a contraction and the fixed point lies in $[\nu,2]^m$
in weight coordinates.
Start at $\mathbf1$ and use $O(\log(eK))$ iterations with estimates of
$\sigma_i$ to relative accuracy $\delta/1000$.
Indeed the initial log distance is at most $2K$, and the perturbations
in log coordinates sum with geometric weights to at most $\delta/200$.
The undamped map in log coordinates has Lipschitz constant at most $2a$.
At each iteration use the average squared entries of $P g$
for $\lceil C\ell K^{16}\rceil$ fresh independent standard
Gaussian vectors $g$. Each entry of $P g$ has variance $\sigma_i$.
The chi-square estimate in the proof of
Lemma~\ref{lem:aspect_products} and a union bound over the
rows and iterations give the estimates with failure probability
at most $m^{-40}$. The running time is $O(\ell K^{16}\log(eK))$.
The weight bounds follow from the discrepancy and
$\sum_i\sigma_i=n$. Check the weight bounds before continuing.

Use $c_a:=-w\phi'(x_0)$, $t:=1$ and $\pi_*:=0$ at the start, so $r=0$.
Let $\lambda:=\alpha/(10\sqrt n)$.
Decrease $t$ by factors $1-\lambda$ with cost $c_a$
until $t\le\alpha\nu/(100\sqrt m U^2)$. Change to cost $c$ at
this $t$. Increase $t$ by factors $1+\lambda$ until $t\ge16n/\epsilon$.
Scale $\pi_*$ by the same factor as $t$ before each Newton step.
Let $N$ denote the number of instructions, including the cost
change. We have $N=O(\sqrt n K^{20}\kappa)$ by the two geometric
progressions, since $\log(1/\nu)+\log K=O(\kappa)$. The
instructions can be generated successively. After each change,
before moving $x,w$, the resulting residual $r^0$ satisfies
$\|r^0\|_*\le 3\alpha$. For a factor $\gamma$ the residual is
$\gamma r-(\gamma-1)\zeta$, with $\|\zeta\|_*\le\sqrt{3n}$.
At the switch the additional term is $ts(c-c_a)/w$ and the
bound follows from $s_i\le U$, $w_i\ge\nu/2$ and
$\|c_a\|_\infty\le 3U$. A step at fixed parameter and cost is
also allowed. Check all directly observable conditions on every step.
At termination apply Lemma~\ref{lem:row_gap} with
$z_i:=(tc_i-(A\pi_*)_i)/w_i$. For a feasible minimizer $x'$,
\[
 t(c^\top x-\mathrm{OPT})=\sum_i w_i(x_i-x'_i)z_i
 \le4\sum_i w_i\le12n,
\]
where the identity uses $A^\top(x-x')=0$, the first bound
is the row bound and the second uses the direct weight test.
Thus the objective error is at most $\epsilon$.

Use Lemmas~\ref{lem:aspect_step} and~\ref{lem:aspect_audit}
to carry out the instructions. The total cost is
\[
 O(\ell K^{16}\log(eK)+(N+1)K^{29})
   =O(\sqrt n K^{49}\kappa),
\]
where the two terms count initialization and the steps including
all checks and retries, and the equality uses the bound on $N$
and $\ell=O(\kappa)$. The probability of a valid final state
is at least $.9-m^{-40}>2/3$ by the initialization estimate
and Lemma~\ref{lem:aspect_audit}. Return $x_0$ on any reported
failure or exhaustion of the budget.
\end{proof}

\subsection{A Newton direction}
\label{subsec:aspect_newton}

\begin{definition}[Direction operator]
\label{def:aspect_operator}
At a valid input of Definition~\ref{def:aspect_valid} with the pair norm of Definition~\ref{def:aspect_norms}, the weighted projection of Definition~\ref{def:barrier_scales_projection} is $\Pi:=W^{-1}A_x(A_x^\top W^{-1}A_x)^{-1}A_x^\top$. Set $\Pi_0:=I-\Pi$, $J:=\diag(\sigma/w)$, $U':=W^{-1}(P\circ P)$ and $T:=J-U'$. For $\|r^0\|_*\le3\alpha$ set $\mathcal M(y,v):=(y+\Pi_0 Zv,v+T(2Zy+av))$ and $f:=(-\Pi_0r^0,-b^e)$.
\end{definition}

\begin{lemma}[Exact direction]
\label{lem:aspect_inverse}
For $\mathcal M,f$ as in Definition~\ref{def:aspect_operator}, $\|\mathcal M^{-1}\|_{w\to w}\le CK$ and $(y_*,v_*):=\mathcal M^{-1}f$ satisfies $\|y_*\|_*+\|v_*\|_*\le CK^2\alpha$.
\end{lemma}
\begin{proof}
The definition of $d'$ gives $\sigma_i/w_i\le1+\delta+\alpha$.
Define $\delta':=\delta+\alpha$. By Lemma~\ref{lem:diagonal_compression},
$T$ is self-adjoint in the $w$ inner product and
$0\preceq_w T\preceq_w (1+\delta')I$.
We first show that for every $z$,
\[
 \|\Pi z\|_\infty+\|U'z\|_\infty\le C\|z\|_w .
\]
Define $D_1:=\diag(s w^{-1/2})$. The diagonal entries of
$D_1 D^{-1}$ are $w_i^{1/(2K)}$, bounded above and below by
positive absolute constants since $\nu/2\le w_i\le3$ and
$\log(1/\nu)\le K$. Thus $M(D_1)\succeq c M(D)$ and
$\sigma_i(D_1)\le C\sigma_i$ by Definition~\ref{def:projection_scores}.
Since $W^{1/2}\Pi W^{-1/2}=P(D_1)$, row $i$ of this last matrix
has norm $\sqrt{\sigma_i(D_1)}$, proving the first bound.
For the second,
\[
 |(U'z)_i|\le\frac{\sqrt{\sigma_i}}{w_i}
               (\sum_j P_{ij}^2z_j^2)^{1/2}
 \le\frac{\sigma_i}{w_i}(\sum_j\sigma_j z_j^2)^{1/2},
\]
where the first step follows from Cauchy--Schwarz and
$\sum_j P_{ij}^2=\sigma_i$, and the second from
$P_{ij}^2\le\sigma_i\sigma_j$. In particular $\Pi_0$ and $T$
have bounded operator norm in $\|\cdot\|_*$ by
Lemma~\ref{lem:centrality_projection} and the weighted bound on $T$.

On pairs use the sum of the two weighted inner products, with
norm also denoted by $\|\cdot\|_w$. Define
\[
 \mathcal M(y,v):=(y+\Pi_0 Zv,\ v+T(2Zy+av)),\qquad
 f:=(-\Pi_0 r^0,-b^e).
\]
We have $\|\mathcal M\|_{w\to w}\le C$ by the projection bound
and $\|Z\|_{\op}\le1$ from Lemma~\ref{lem:interval_scales}.
To bound its inverse define
\[
 B:=(I+aT)^{-1},\qquad H':=I-2ZBTZ .
\]
The eigenvalues of $BT$ lie in
$[0,(1+\delta')/(1+a(1+\delta'))]$ by diagonalizing $T$
in the weighted inner product. Thus $H'\succeq_w(c/K)I$ since
\[
 1-\frac{2(1+\delta')}{1+a(1+\delta')}
 =\frac{1/K-(1-1/K)\delta'}{1+a(1+\delta')}\ge c/K ,
\]
where the identity uses $a=1+1/K$ and the inequality uses
$\delta'=K^{-8}+K^{-20}$.
For an arbitrary right-hand side $(p,q)$ the equations give
\[
 \Pi y=\Pi p,\qquad
 \Pi_0 H' y=\Pi_0(p-ZBq),\qquad v=B(q-2TZy).
\]
The first equation determines the component of $y$ in the range
of $\Pi$. Subtract its contribution in the second equation.
The compression of $H'$ to the range of $\Pi_0$ has inverse norm
at most $K/c$, and all operators on the right have bounded norm.
The last equation recovers $v$. This proves invertibility and
$\|\mathcal M^{-1}\|_{w\to w}\le C K$.

Write $f=(f_1,f_2)$ and $(y_*,v_*):=\mathcal M^{-1}f$. The weighted norm of this
pair is $O(K\alpha)$. Define
\[
 E':=aI-2Z^2,\qquad e_*:=f_1+\Pi Zv_*,\qquad z_*:=2Zy_*+av_* .
\]
Then
\[
 y_*=e_*-Zv_*,\qquad
 (I+JE')v_*=f_2-2JZe_*+U'z_* .
\]
Indeed the first identity follows from $\Pi_0=I-\Pi$ and the
second follows by substituting $z_*=2Ze_*+E'v_*$ in the term
$Jz_*$. Each diagonal entry of $I+JE'$ is at least $c/K$
since $0\le J_{ii}\le1+\delta'$ and $E'_{ii}\ge-1+1/K$.
By the bounds on $\Pi,U'$ we have
$\|e_*\|_*+\|U'z_*\|_*\le C K\alpha$. The two identities give
$\|y_*\|_*+\|v_*\|_*\le C K^2\alpha$.
\end{proof}

\begin{definition}[Sampled products]
\label{def:aspect_draws}
For $P$ of Definition~\ref{def:aspect_scales}, even $p\ge2K$ and $z\in\R^m$, take $\lceil CpK^{24}\rceil$ independent copies of $g=Pg_0$ with $g_0\sim\mathcal N(0,I_m)$. Let $\widehat U'z$ average $W^{-1}(g\odot P(z\odot g))$. For diagonal $\widehat J$, clip the average of $g_i^2/w_i$ to $[0,1+\delta+\alpha]$ at entry $i$.
\end{definition}

\begin{lemma}[Products]
\label{lem:aspect_products}
For fixed $z\in\R^m$, $\widehat U',\widehat J$ of Definition~\ref{def:aspect_draws} and $\lambda\in\{*,w\}$, $\|(\widehat U'-U')z\|_*\le K^{-12}\|z\|_w$ and $\|(\widehat J-J)z\|_\lambda\le K^{-12}\|z\|_\lambda$ except with probability $e^{-p}$.
\end{lemma}
\begin{proof}
Use $\delta':=\delta+\alpha$ as in Lemma~\ref{lem:aspect_inverse}.
We next give the products used to approximate this solution.
Define $\eta:=K^{-12}$. For an even integer $p\ge 2K$ use
$N:=\lceil C p/\eta^2\rceil$ independent copies of
$g:=P g_0$ with $g_0$ a standard Gaussian vector.
For a fixed input $z$ average the two vectors
\[
 W^{-1}(g\odot P(z\odot g)),\qquad (g^2/w)\odot z .
\]
Their expectations are $U'z,Jz$ respectively since
$\E[gg^\top]=P$. Write $\widehat U'z$ for the first average.
For the second take $\widehat J$ diagonal with the averages
of $g_i^2/w_i$ clipped to $[0,1+\delta']$. This can only decrease
the coordinate errors on multiplication by $z$.
We claim that except with probability $e^{-p}$,
\[
 \begin{gathered}
 \|(\widehat U'-U')z\|_*\le\eta\|z\|_w,\qquad
 \|(\widehat J-J)z\|_w\le\eta\|z\|_w,\qquad
 \|(\widehat J-J)z\|_*\le\eta\|z\|_* .
 \end{gathered}
\]

To verify the claim define
\[
 \gamma_i:=\|P\diag(z)P e_i\|_2^2,\qquad
 u_i:=\sqrt{\sigma_i\gamma_i}/w_i,\qquad
 u_i':=\sigma_i|z_i|/w_i .
\]
The $L^p$ norms of the two coordinate errors are at most
$C\sqrt{p/N}$ times $u_i,u_i'$ respectively.
Indeed normalize the Gaussian factors of the product to unit
variance and express their product as a quarter of the difference
of the squares of their sum and difference. Each of these two
Gaussian variables has variance at most four. Zero variances
give zero terms. For a sum $X$ of $N$ independent standard
Gaussian squares we have
\[
 \Pr[|X/N-1|\ge t]\le 2\exp(-cN\min\{t^2,t\})
\]
by exponential Markov applied to
$\E[\exp(sX)]=(1-2s)^{-N/2}$ with $s=\pm\min\{t,1\}/8$.
Integration against $p t^{p-1}$ gives a $p$-th root at most
$C(\sqrt{p/N}+p/N)$, using $(p/2)!\le(p/2)^{p/2}$ and
$p!\le p^p$. This proves the coordinate estimates since
$N\ge p$ and the variances of the original factors are
$\sigma_i,\gamma_i$ in the first product.

We have
\[
 \gamma_i\le\sum_j P_{ij}^2 z_j^2\le \sigma_i\sum_j\sigma_j z_j^2 ,
 \qquad
 \sum_i\gamma_i\le\sum_j\sigma_j z_j^2 ,
\]
where the first step uses contraction by $P$, the second uses
$P_{ij}^2\le\sigma_i\sigma_j$, and the sum bound follows by
summing the first estimate before the second step.
Consequently $\|u\|_*\le C\|z\|_w$, while $u_i'\le C|z_i|$.
For either error vector the $L^p$ norm of its weighted norm
is bounded by $C\sqrt{p/N}$ times the weighted norm of its
scale vector, by the triangle inequality in $L^{p/2}$ on the
squares. For the maximum norm use, for either scale vector $u''$,
\[
 \sum_i |u_i''|^p\le (2/\nu)\|u''\|_\infty^{p-2}\|u''\|_w^2 .
\]
The $p$-th root of $2/\nu$ is bounded since $\log(1/\nu)\le K$.
Sum the coordinate moments and apply Markov with $C$ in the
choice of $N$ sufficiently large. This proves the claim.
\end{proof}

\begin{lemma}[Approximate direction]
\label{lem:aspect_direction}
For $H\ge K$ and $\mathcal M$ of Definition~\ref{def:aspect_operator}, $O(HK^{28})$ time gives $\Pi_0y=y$, $\|(y,v)\|_{*,1}\le CK^2\alpha$ and $\|\mathcal M(y,v)-f\|_{*,1}\le K^{-5}\alpha$ except with probability $e^{-H}$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:aspect_inverse} and~\ref{lem:aspect_products} with $\eta:=K^{-12}$. Set $E':=aI-2Z^2$. Use the pair norm of Definition~\ref{def:aspect_norms} and let $f=(f_1,f_2)$.
Use the weighted adjoint
\[
 \mathcal M^*(p',q'):=(p'+2ZTq',\ Z\Pi_0 p'+q'+aTq').
\]
For each application of $\mathcal M$ or $\mathcal M^*$ use
the estimate $\widehat J-\widehat U'$ in place of $T$,
with fresh samples. Conditional on its input each application
has weighted error at most $C\eta$ times the input norm except
with probability $e^{-p}$. Starting at $x_0':=0$ take
$\lceil K^4\rceil$ iterations
\[
 x_{j+1}':=x_j'-c_1\widehat{\mathcal M^*}
                         (\widehat{\mathcal M}x_j'-f)
\]
with a sufficiently small absolute $c_1>0$. On success of these
products define $e_j':=\|x_j'-(y_*,v_*)\|_w$. Then
\[
 e_{j+1}'\le (1-c_2/K^2)e_j'+C\eta(e_j'+K\alpha) .
\]
Indeed the exact iteration has error operator
$I-c_1\mathcal M^*\mathcal M$ of norm at most $1-c_2/K^2$
by the two bounds on $\mathcal M$ and its inverse. The first
product error is at most $C\eta(e_j'+K\alpha)$ by the weighted
solution bound. The second input has norm $O(e_j'+K\alpha)$
by the bound on the first product. Absorb $C\eta e_j'$ in
half the contraction and sum the geometric series. The resulting
pair $(\widetilde y,\widetilde v)$ has weighted error $O(K^{-9}\alpha)$ since
$e_0'\le C K\alpha$ and $\eta K^3=K^{-9}$.

To obtain the maximum norm guarantee define
$\widetilde e:=f_1+\Pi Z\widetilde v$ and $\widetilde z:=2Z\widetilde y+a\widetilde v$.
With fresh samples set
\[
 v:=(I+\widehat J E')^{-1}(f_2-2\widehat J Z \widetilde e+\widehat U'\widetilde z),
 \qquad y:=f_1-\Pi_0 Zv .
\]
Each diagonal entry of $I+\widehat J E'$ is at least $c/K$ by clipping.
Subtract the exact diagonal identity to get
\[
 \begin{aligned}
 (I+\widehat J E')(v-v_*)
   ={}&(\widehat U'-U')\widetilde z+U'(\widetilde z-z_*)-2\widehat J Z(\widetilde e-e_*)-(\widehat J-J)z_* .
 \end{aligned}
\]
Apply the product estimates to $\widetilde z$ for the first term and to
$z_*$ for the last. The exact vector $z_*$ is fixed before this
draw and is needed only in the analysis. These two terms cost
$O(\eta K\alpha)$ and $O(\eta K^2\alpha)$ in $\|\cdot\|_*$
respectively. The other terms cost $O(K^{-9}\alpha)$ by the
bounds on $U',\Pi$ from the weighted norm to the maximum norm
and their weighted bounds. Therefore
$\|v-v_*\|_*+\|y-y_*\|_*\le C K^{-8}\alpha$ by the diagonal
inverse and the bound on $\Pi_0$. The first equation holds
exactly and $\Pi_0 y=y$. The second residual has the claimed
bound by boundedness of $T$ in $\|\cdot\|_*$ for sufficiently
large $K_0$.

Take $p:=2\lceil 2H\rceil$. A union bound over $O(K^4)$
applications, including the two final estimates, gives failure
probability at most $\exp(-H)$ since $H\ge K$. Each sample uses a
constant number of applications of $P$ and vector operations.
Each application of $P$ or $\Pi$ uses one permitted system and
two sparse products by Definition~\ref{def:projection_scores}
and Lemma~\ref{lem:centrality_projection_time}. Accumulate the samples
successively. The $O(K^4)$ applications use
$O(H K^{24})$ samples each, giving $O(H K^{28})$ time in all.
\end{proof}

\subsection{Transport of the discrepancies}
\label{subsec:aspect_transport}

\begin{definition}[Discrepancy increment]
\label{def:aspect_increment}
Before a valid instruction fix signed $q$ with $\|q\|_*\le\alpha/20$ in the input weights. Include $q$ in the new $b^e$. Set $z_i:=(|d_i'|-\delta/10)_+$, $f:=(d')^+-d'+q$ and $Z_f:=\|((|d'+f|-\delta/10)_+-z)_+\|_2$. Take real $H\ge K$. For a direction $(y,v)$ set $u:=e^v-\mathbf1$, $\Delta\sigma:=\sigma^+-\sigma$ and $L:=K^2\alpha$.
\end{definition}

\begin{lemma}[Projection change]
\label{lem:aspect_projection}
On success in Lemma~\ref{lem:aspect_direction}, $\|r^+\|_*\le\alpha$ in the new weights. For $u,\Delta\sigma,L$ of Definition~\ref{def:aspect_increment} we have $b^e+u-\Delta\sigma/w=O_*(K^{-5}\alpha+L^2)$ in the old weights.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:aspect_direction} after the parameter change
with confidence parameter $2H$. Define
\[
 \begin{gathered}
 x^+:=x+s y,\qquad w^+:=w e^v,\qquad u:=e^v-\mathbf1,\qquad
 p:=r^0+Zv,\\
 \pi_*^+:=\pi_*^0+
 (A_x^\top W^{-1}A_x)^{-1}A_x^\top p ,
 \end{gathered}
\]
where $\pi_*^0$ is the scaled multiplier. Set $L:=K^2\alpha$.
Require $\|y\|_*+\|v\|_*\le C L$ and the direct checks of Definition~\ref{def:aspect_valid}.
The formula $y=-\Pi_0(r^0+Zv)$ is used exactly, irrespective of
the accuracy of $v$. Thus $A_x^\top y=0$ on every update. The
size check and $s_i$ at most the distance to either finite
endpoint give $x^+\in\Omega^\circ$. On the event of
Lemma~\ref{lem:aspect_direction} we have
\[
 r^+=y+\Pi_0 p+O_*(L^2),\qquad
 l':=\log(D^+/D)=-Zy-av/2+O_*(L^2),
\]
where the first expansion follows by rescaling the slack and adding
$\zeta^+$. The second follows by expanding the diagonal entries of
$\log(D^+/D)$ using $D=\diag(s w^{-a/2})$.
Here $O_*(b)$ denotes
a vector of mixed norm at most $Cb$ in the old weights.
Indeed the normalized slack before changing scales is
$r^0-\zeta-\Pi p$. The relative change of $s$ is
$-Zy+O(y^2)$ and the additive change in $\zeta$ is
$(I-Z^2)y+O(y^2)$ by Lemma~\ref{lem:interval_scales}.
Multiplying the slack by $(s^+/s)e^{-v}$ gives the first formula
after adding $\zeta^+$. Each quadratic product uses a maximum
bound on one factor and a mixed norm bound on the other. In particular
$\Pi p=O_*(L)$ by the direction proof. This gives the residual test
since changing to the new mixed norm costs at most $e^{O(L)}$.

Write $\Delta P:=P^+-P$, $\Delta\sigma:=\sigma^+-\sigma$ and
$\xi_i:=\|\Delta P e_i\|_2/\sqrt{w_i}$.
We will use
\[
 \|\xi\|_*\le C L,\qquad
 \Delta\sigma/w=-T(2Zy+a v)+O_*(L^2).
\]
To verify both statements follow the diagonal path
$D(t'):=D\exp(t'\diag(l'))$, $0\le t'\le1$.
With $B:=\diag(l')$ the projection $P(t')$ satisfies
\[
 \dot P=(I-P)BP+PB(I-P)
\]
along this path, by differentiating the inverse. The diagonal of
$P(t')$ is bounded by $e^{4\|l'\|_\infty}\sigma$ by comparing Grams.
Thus $\|\dot P\|_\F\le C\|l'\|_w$,
$\|\dot P\|_{\op}\le 2\|l'\|_\infty$ and
$\|\dot P e_i\|_2\le C\|l'\|_\infty\sqrt{w_i}$, the last by
expanding both occurrences of $I-P$.
Differentiating once more gives
$\|\ddot P\|_\F\le C\|l'\|_\infty\|l'\|_w$ and
$\|\ddot P e_i\|_2\le C\|l'\|_\infty^2\sqrt{w_i}$.
Indeed $\ddot P=B\dot P+\dot P B-2\dot P B P-2P B\dot P$.
In $\sigma_i(t')=\|P(t')e_i\|_2^2$ the second derivative is
$2\langle P(t')e_i,\ddot P e_i\rangle+2\|\dot P e_i\|_2^2$.
Dividing by $w_i$ gives a mixed norm bound $O(L^2)$ by the
column and Frobenius bounds. Its first derivative at zero divided
by $w_i$ is $2(T l')_i$. This proves both assertions by integration
since $T$ has bounded mixed norm. In particular
\[
 b^e+u-\Delta\sigma/w=O_*(K^{-5}\alpha+L^2)
\]
by the second equation of the direction lemma.
\end{proof}

\begin{lemma}[Instruction accuracy]
\label{lem:aspect_step}
For a valid instruction with increment $q$ as in Definition~\ref{def:aspect_increment}, all direct checks pass and $Z_f\le e^{-H}$ except with conditional probability at most $e^{-H}$.
\end{lemma}
\begin{proof}
Use the update and the bounds on $u,\xi,\Delta P$ of Lemma~\ref{lem:aspect_projection} with direction confidence $2H$.
Use fresh standard Gaussian columns $g$ and compute
$P g,P^+ g$ on the same columns. For each row, let
$\widehat\sigma_i$ be the mean of $(P g)_i^2$,
$\widehat m_i$ the mean of $(P^+g)_i^2-(P g)_i^2$, and
$\widehat\xi_i$ the square root of the mean of
$(\Delta P g)_i^2/w_i$. Use
\[
 \widehat d_i:=1-(\nu+\widehat\sigma_i)/w_i-b_i^e,\qquad
 A_i:=|u_i|+\xi_i,\quad \widehat A_i:=|u_i|+\widehat\xi_i .
\]
For the analysis call a row accurate when
\[
 |\widehat d_i-d_i'|\le\delta/1000,\quad
 |\widehat m_i-\Delta\sigma_i|\le\delta w_i\xi_i/1000,\quad
 \xi_i/2\le\widehat\xi_i\le2\xi_i .
\]
Use $\lceil C H/\delta^2\rceil$ columns. Conditional on the
input and the direction on the event above, each fixed row is
accurate except with probability at most $\exp(-16H)$.
Indeed both scores are $O(w_i)$ by the input and the Gram comparison.
Use the chi-square tail for the two square estimates and polarization
as in Lemma~\ref{lem:aspect_products} for the product
$(\Delta P g)_i((P^++P)g)_i$.
Its two factors have standard deviations $\sqrt{w_i}\xi_i$
and at most $C\sqrt{w_i}$.

Use the update
\[
 (b_i^e)^+:=
 \frac{b_i^e+u_i-\widehat m_i/w_i-\widehat d_i u_i
       +(\delta/50)\widehat A_i\operatorname{sgn}(\widehat d_i)}{1+u_i}
 +q_i.
\]
Since $w_i^+=w_i(1+u_i)$, substitution in the definition of $d_i'$
gives $(d_i')^+=d_i'+f_i-q_i$ with
\[
 f_i=
 \frac{(\widehat m_i-\Delta\sigma_i)/w_i+
       (\widehat d_i-d_i')u_i
       -(\delta/50)\widehat A_i\operatorname{sgn}(\widehat d_i)}{1+u_i}.
\]
This identity holds on all rows. On an accurate row
$A_i/2\le\widehat A_i\le2A_i$, and the first two terms in the
numerator have sum of magnitude at most $\delta A_i/1000$.
Thus $|f_i|\le\delta A_i/10\le\delta/1000$ for sufficiently
large $K_0$. If $|d_i'|\ge\delta/20$, then $\widehat d_i$ has
the same sign as $d_i'$ and $d_i'f_i\le0$. If $|d_i'|<\delta/20$,
then $|d_i'+f_i|<\delta/10$. This proves
$(|d_i'+f_i|-\delta/10)_+\le z_i$ on every accurate row.

Let $\mathcal I$ be the inaccurate rows. Conditional on the input
and direction as above, $\|f_i\|_{L^4}\le C A_i$ for each fixed
row, without conditioning on accuracy. Indeed the $L^4$ norms of the two
Gaussian products divided by $w_i$ are $O(1)$ and $O(\xi_i)$
respectively by Gaussian eighth moments and Cauchy--Schwarz.
The same bounds hold on averaging, and the triangle inequality
in $L^2$ on the squares gives
$\|\widehat\xi_i\|_{L^4}\le C\xi_i$.

For each $i$, Cauchy--Schwarz gives
$\E[\mathbf1_{\{i\in\mathcal I\}}|f_i|^2]
\le\Pr(i\in\mathcal I)^{1/2}\|f_i\|_{L^4}^2$.
The probability bound $e^{-16H}$ thus gives a contribution of at most
$Ce^{-8H}A_i^2$ per row.
By Lemma~\ref{lem:aspect_projection} with $L=K^2\alpha$,
$\|(A_i)_i\|_w\le\|u\|_w+\|\xi\|_w\le CL$.
The weight floor $w_i\ge\nu/2$ gives $A_i^2\le(2/\nu)w_i A_i^2$.

We have
\[
 \E[\sum_{i\in\mathcal I}|f_i|^2]
 \le C e^{-8H}\sum_i A_i^2
 \le C e^{-8H}\nu^{-1}L^2,
\]
where the first step follows by summing the row expectations.
The second step follows from
$\sum_i A_i^2\le(2/\nu)\|(A_i)_i\|_w^2$.
Since $\nu^{-1}\le e^K$ and $K\le H$, Markov's inequality
gives $\sum_{i\in\mathcal I}|f_i|^2\le e^{-2H}$ except with
probability at most $e^{-2H}$. On this event the asserted
bound on the upward change follows by the one-Lipschitz
property of $x\mapsto(|x|-\delta/10)_+$ on these rows.
We use as the success event both the direction guarantee
and this squared error bound on the inaccurate rows. Their
combined conditional failure probability is at most $e^{-H}$.

To verify the test on $b^e$, rewrite the update as
\[
 (b^e)^+=\frac{b^e+u-\Delta\sigma/w-d'u}{1+u}-f+q .
\]
The fraction has mixed norm $O(K^{-5}\alpha+L^2+\delta L)$
by the direction estimate and $\|d'\|_\infty\le\delta$.
On the accurate rows $f$ has mixed norm $O(\delta L)$, and
on the remaining rows it has mixed norm $O(e^{-H})$ since
$w_i\le3$. These bounds are $o(\alpha)$ as $K_0$ increases.
Adding the supplied $q$ costs at most $\alpha/20$ in the old
mixed norm regardless of its signs. Passing to the new weights
costs a factor $e^{O(L)}$, so the test passes.
The identity $w_i=(\nu+\sigma_i)/(1-b_i^e-d_i')$ gives the
input weight bounds with fixed slack since $\sigma_i\le1$ and
$\sum_i\sigma_i=n$. The new weights differ by factors $1+O(L)$,
so the weight tests pass.
\end{proof}

\begin{lemma}[Passed instructions]
\label{lem:aspect_pass}
Every pass of the direct tests in Lemma~\ref{lem:aspect_step} gives $Z_f\le C\nu^{-3}$ even without the input discrepancy bound of Definition~\ref{def:aspect_valid}.
\end{lemma}
\begin{proof}
Use the path of Lemma~\ref{lem:aspect_projection}.
For the deterministic estimate only the observable tests are
needed. Along the preceding projection path one always has
$\|\dot P\|_\F\le 2\|l'\|_2\le C\nu^{-1/2}$ by the direction
size test, the scale derivative and $w_i\ge\nu/2$.
Thus $\|\Delta\sigma\|_2\le C\nu^{-1/2}$.
The changes of $b^e$ and of $\log w$ have Euclidean norms
$O(\nu^{-1/2})$ by the same tests.
Also $\|q\|_2\le\sqrt{2/\nu}\|q\|_w$.
In the difference of $(\nu+\sigma_i)/w_i$, the coefficient
of $\Delta\sigma_i$ is at most $2/\nu$, and the change due to
the denominator is at most $C|v_i|/\nu$ since $\sigma_i\le1$.
Since $f=(d')^+-d'+q$, these estimates give
$\|f\|_2\le C\nu^{-3/2}$, proving the stated deterministic
bound by the same Lipschitz property.
\end{proof}

\begin{lemma}[Instruction cost]
\label{lem:aspect_step_cost}
One instruction of Lemma~\ref{lem:aspect_step}, including all direct checks, takes $O(HK^{28})$ time.
\end{lemma}
\begin{proof}
Each Gaussian column
uses two permitted systems and a constant number of sparse
products and vector operations. The $O(H K^{16})$ columns
and the remaining direct checks take $O(H K^{16})$ time in
addition to the $O(H K^{28})$ time for the direction.
\end{proof}

\begin{definition}[Endpoint differences]
\label{def:aspect_endpoints}
From a valid start take at most $2L$ accepted steps of Lemma~\ref{lem:aspect_step}, $L\ge1$, requiring only the direct checks. At the second endpoint set $F_i:=P^+e_i/\sqrt{w_i^+}-Pe_i/\sqrt{w_i}$, $\xi_i:=\|F_i\|_2$ and $A_i:=\xi_i+|\nu/w_i^+-\nu/w_i|+|(b_i^e)^+-b_i^e|$.
\end{definition}

\begin{lemma}[Valid endpoints]
\label{lem:two_point_change}
If the second endpoint of Definition~\ref{def:aspect_endpoints} is valid, then $\|A\|_\infty\le C$ and $\|A\|_{w^+}\le CL$.
\end{lemma}
\begin{proof}
Write $t_i:=\sqrt{w_i}$ at each state and use $\Delta$ for a
single step. Define
\[
 \begin{aligned}
 h_i&:=\log(D_{ii}^+/D_{ii}),& g_i&:=\min\{1,|h_i|\},\\
 B_i&:=\sum_{\rm steps}|\Delta t_i|,&
 C_i'&:=\sum_{\rm steps} t_i|\Delta\log D_{ii}|,
 \end{aligned}
\]
using the input weight of each step in the last sum.
The update $w_i^+=w_i e^{v_i}$ gives
$|\Delta t_i|=t_i|e^{v_i/2}-1|\le Ct_i|v_i|$.
For $D_{ii}=s_i w_i^{-a/2}$, the scale derivative in
Lemma~\ref{lem:interval_scales} gives
$|\Delta\log D_{ii}|\le C(|y_i|+|v_i|)$.
Both estimates use $\|y\|_\infty+\|v\|_\infty\le CK^2\alpha$.
We have
\[
 \|B\|_2+\|C'\|_2
 \le C\sum_{\rm steps}(\|v\|_w+\|y\|_w)
 \le C L,
\]
where the first step follows by the triangle inequality over the steps,
using $\|(t_i v_i)_i\|_2=\|v\|_w$ and the same equation for $y$.
The second step follows from the size test
$\|v\|_w+\|y\|_w\le CK^2\alpha=O(1)$ over at most $2L$ steps
in Definition~\ref{def:aspect_endpoints}.

For either endpoint value $t_i'$ of $t_i$, if $B_i<t_i'/2$
then every intermediate value is at least $t_i'/2$, so
$t_i' g_i\le2 C_i'$. Otherwise $t_i' g_i\le2B_i$.
Consequently
\[
 \|g\|_{w+w^+}+\|t^+-t\|_2\le C L .
\]

We next show that
\[
 \|P^+-P\|_\F\le C\|g\|_{\sigma+\sigma^+}.
\]
Let $X,Y$ have orthonormal columns spanning the ranges of
$DA,D^+A$, respectively, with $A$ here the constraint matrix.
Then $Y=D^+D^{-1}X M'$ for some invertible matrix $M'$.
By rotating the columns of $X,Y$ by the two orthogonal factors
in a singular value decomposition of $M'$, we may take $M'$
diagonal with entries $\lambda_j>0$. Define
$f(u):=(e^u-1)/(e^u+1)$. Entrywise we have
\[
 Y_{ij}-X_{ij}=f(h_i+\log\lambda_j)(Y_{ij}+X_{ij}).
\]
Define $c_{ij}:=f(h_i+\log\lambda_j)-f(\log\lambda_j)$.
We have $|c_{ij}|\le2g_i$ since $|f|\le1$ and $|f'|\le1/2$.
Taking the inner product with $Y-X$ gives
\[
 \begin{aligned}
 \|Y-X\|_\F^2
 &=\sum_{i,j}c_{ij}(Y_{ij}+X_{ij})(Y_{ij}-X_{ij})\\
 &\le 2\sum_{i,j}g_i|Y_{ij}+X_{ij}|\,|Y_{ij}-X_{ij}|\\
 &\le 2\|\diag(g)(Y+X)\|_\F\|Y-X\|_\F\\
 &\le C\|g\|_{\sigma+\sigma^+}\|Y-X\|_\F ,
 \end{aligned}
\]
where the equality uses $\sum_i(Y_{ij}^2-X_{ij}^2)=0$ in
each column, the first inequality uses the bound on $c_{ij}$,
the second follows from Cauchy--Schwarz, and the third from
$\sum_j(Y_{ij}+X_{ij})^2\le2(\sigma_i+\sigma_i^+)$.
The projection bound follows by expanding
$YY^\top-XX^\top=(Y-X)Y^\top+X(Y-X)^\top$.

At both valid endpoints $\sigma_i\le(1+\alpha+\delta)w_i$
by the definition of $d_i'$. This proves $\|P^+-P\|_\F\le C L$.
It also bounds $\|\xi\|_\infty$ by an absolute constant since
$\|P e_i\|_2^2=\sigma_i$ at each endpoint. The direct bounds
on $w,b^e$ give the rest of the maximum norm estimate.
For the weighted norm use
\[
 \begin{aligned}
 t_i^+ F_i&=(P^+-P)e_i-(t_i^+-t_i)P e_i/t_i,\\
 t_i^+|\nu/w_i^+-\nu/w_i|
 &=\nu |t_i^+-t_i|(1/(t_i^+t_i)+1/t_i^2)
 \le 4|t_i^+-t_i| ,
 \end{aligned}
\]
where the identities follow by subtraction and the inequality
uses the lower weight bound at both endpoints.
Also
\[
 \|(b^e)^+-b^e\|_{w^+}
 \le \|(b^e)^+\|_{w^+}+\|b^e\|_w
                +\|t^+-t\|_2\|b^e\|_\infty
 \le 2\alpha+C L\alpha ,
\]
where the first step follows by writing $t^+=t+(t^+-t)$
in the product with $b^e$, and the second from the direct
checks and the bound on $B$. Taking Euclidean norms in the
two preceding identities now gives $\|A\|_{w^+}\le C L$.
\end{proof}

\begin{lemma}[Checked endpoints]
\label{lem:aspect_crude}
Under the direct checks alone at the second endpoint of Definition~\ref{def:aspect_endpoints}, $\|A\|_2\le CL\nu^{-3}$.
\end{lemma}
\begin{proof}
Use the scale comparison and the identity for $t_i^+ F_i$ in Lemma~\ref{lem:two_point_change}.
Suppose the second endpoint passes only the direct checks, as in Lemma~\ref{lem:aspect_pass}.
On each step write $u_i:=\Delta\log D_{ii}$. We have
\[
 \|\Delta P\|_\F\le 2\|u\|_2
 \le 2\sqrt{2/\nu}\,\|u\|_w
 \le C\nu^{-1/2}(\|y\|_w+\|v\|_w),
\]
where the first step follows by integrating the projection derivative
in the proof of Lemma~\ref{lem:aspect_projection} and using that orthogonal
projections are contractions, the second follows from $w_i\ge\nu/2$
at the step input, and the third follows from the scale bound above.
Summing over the steps gives $\|P^+-P\|_\F\le C L\nu^{-1/2}$.
The identity for $t_i^+F_i$ uses the score bound only at the
first endpoint. Hence $\|A\|_{w^+}\le C L\nu^{-1/2}$, and
$w_i^+\ge\nu/2$ gives $\|A\|_2\le C L\nu^{-1}$, which suffices.
\end{proof}

\subsection{Checking longer sequences of steps}
\label{subsec:aspect_audit}

\begin{definition}[Scales for the endpoint tests]
\label{def:endpoint_scales}
Let $K$ be as in Definition~\ref{def:aspect_scales}. Set $L_0:=\lceil K^{1000}\rceil$ and
$L_j:=L_{j-1}^2$ for $j\ge1$. For $j\ge0$ define
\[
 \begin{gathered}
 \rho_j:=(e^K L_j)^{-100},\qquad
 \tau_j:=\delta/5-\delta/(10\cdot 2^j),\qquad
 B_j:=\delta/2+\delta/(8\cdot 2^j),\\
 V_j(d):=(|d|-\tau_j)_+,\qquad
 F_j(d,f):=\|(V_j(f)-V_j(d))_+\|_2 .
 \end{gathered}
\]
\end{definition}

\begin{definition}[Endpoint test]
\label{def:upgrade_inputs}
For $j\ge1$ let $L:=L_j$ and let $B_j,\rho_j,\tau_j$ be the endpoint scales of Definition~\ref{def:endpoint_scales}. From a valid start with $\|d_s\|_\infty\le B_j$ take at most $2L$ steps passing the observable checks. Let $d_s,d_e,d_{\rm out}$ denote discrepancies at the start, the end and after correction. Set $N':=\lceil L^{.98}\rceil$.
\end{definition}

\begin{definition}[Endpoint estimates]
\label{def:endpoint_draws}
For $b=s,e$ in Definition~\ref{def:upgrade_inputs} set $p_{i,b}:=P_b e_i/\sqrt{w_{i,b}}$, $r_{i,b}:=\|p_{i,b}\|_2$, $\beta:=L^{-1/10}$ and $H:=C_0'(K+\log L)$. Use the same $\lceil CH/\beta^2\rceil$ independent standard Gaussian vectors to estimate $r_{i,b}^2,\xi_i^2$ by mean squared products with $p_{i,b}$ and $p_{i,e}-p_{i,s}$, respectively.
\end{definition}

\begin{definition}[Endpoint tests]
\label{def:endpoint_tests}
Substitute the estimates of Definition~\ref{def:endpoint_draws} in $d_{i,b}:=1-\nu/w_{i,b}-b^e_{i,b}-r_{i,b}^2$ and in $A_i$ of Definition~\ref{def:aspect_endpoints} to get $\widehat d_{i,b},\widehat A_i$. Let $g:=\tau_j-\tau_{j-1}$ and $Q_i:=\mathbf1_{\{|\widehat d_{i,e}|\ge\tau_j-g/3\}}(|\widehat d_{i,e}|-|\widehat d_{i,s}|+C_1'\beta\widehat A_i/\delta)_+$ for large $C_1'$. Require $\|Q\|_\infty\le L^{-.05}$ and $\|Q\|_{w_e}\le L^{.94}$.
\end{definition}

\begin{definition}[Measurement event]
\label{def:endpoint_event}
For the estimates of Definition~\ref{def:endpoint_draws}, a row is accurate if all relative errors of the squared norms are at most $\beta$ (zeros exact) and $|\widehat d_{i,e}-\widehat d_{i,s}-d_{i,e}+d_{i,s}|\le\beta\xi_i(r_{i,s}+r_{i,e})$. On the measurement event all inaccurate rows have $A_i\le\rho_j^3$ and the vector $(|d_{i,e}-d_{i,s}|+Q_i)_i$ restricted to them has norm at most $\rho_j/10$.
\end{definition}

\begin{lemma}[Endpoint accuracy]
\label{lem:measurement_probability}
For the sequence of Definition~\ref{def:upgrade_inputs}, the measurement event of Definition~\ref{def:endpoint_event} holds except with conditional probability at most $\rho_j^2/2$.
\end{lemma}
\begin{proof}
Take $H,\beta$ and the endpoint estimates of Definition~\ref{def:endpoint_draws}, with $C_0'$ sufficiently large. Use $Q$ of Definition~\ref{def:endpoint_tests}.
At each row the failure probability is at most $e^{-H}$,
by the chi-square estimate and polarization in
Lemma~\ref{lem:aspect_products}. This uses the product of the
Gaussian evaluations of the sum and the difference of the two vectors.
We have $\|A\|_2\le CL\nu^{-3}$ even for an invalid end
by Lemma~\ref{lem:aspect_crude}.
With probability at least $1-\rho_j^2/4$ all inaccurate rows
are in the set $A_i\le\rho_j^3$. Indeed there are at most
$C L^2\nu^{-6}\rho_j^{-6}$ other rows, and $\nu^{-1}\le e^K$.

On this set of small $A_i$ we have $r_{i,e}\le r_{i,s}+\xi_i\le2$.
Moreover
\[
 |d_{i,e}-d_{i,s}|\le5 A_i,\qquad
 \|Q_i\|_{L^4}\le C A_i,
\]
where the first bound follows from
$|r_{i,e}^2-r_{i,s}^2|\le(r_{i,e}+r_{i,s})\xi_i\le4\xi_i$
and the definition of $A_i$. For the second bound, use
$\big||\widehat d_{i,e}|-|\widehat d_{i,s}|\big|
\le|\widehat d_{i,e}-\widehat d_{i,s}|$.
The estimated
difference of squares is an average of products whose two
Gaussian factors have standard deviations at most
$\xi_i$ and $4$. Use Gaussian eighth moments, the triangle
inequality and $\beta/\delta=o(1)$.
For the set $\mathcal I$ of inaccurate rows with $A_i\le\rho_j^3$,
\[
 \E[\sum_{i\in\mathcal I}
        (|d_{i,e}-d_{i,s}|+Q_i)^2]
 \le C e^{-H/2} L^2\nu^{-6}.
\]
This follows from Cauchy--Schwarz on each row and the crude
Euclidean bound. By Markov and the preceding count, except
with probability $\rho_j^2/2$, the set $\mathcal I$ includes
all inaccurate rows and the Euclidean norm of these sums on
$\mathcal I$ is at most $\rho_j/10$.
\end{proof}

\begin{lemma}[Endpoint measurements]
\label{lem:aspect_measure}
On the event of Lemma~\ref{lem:measurement_probability}, $F_{j-1}(d_s,d_e)\le\sqrt L\rho_{j-1}$ implies $\|Q\|_\infty\le L^{-.05}$ and $\|Q\|_{w_e}\le L^{.94}$ for $Q$ of Definition~\ref{def:endpoint_tests}.
\end{lemma}
\begin{proof}
Use $Q$ of Definition~\ref{def:endpoint_tests} and the accurate rows of Definition~\ref{def:endpoint_event}. Reject if either test fails. Consider now an accurate row. We analyze either a sequence satisfying
the bound on $F_{j-1}$ or a sequence passing the tests on
$Q$. In the first case $|d_{i,e}|\le B_j+\sqrt L\rho_{j-1}$ since
$\tau_{j-1}\le B_j$ and the increase of each coordinate of
$V_{j-1}$ is at most $\sqrt L\rho_{j-1}$.

In the second case the test gives $Q_i\le L^{-.05}$.
When $|\widehat d_{i,e}|\ge\tau_j-g/3$, the correction
$C_1'\beta\widehat A_i/\delta$ is nonnegative, so
$|\widehat d_{i,e}|-|\widehat d_{i,s}|\le Q_i$.
We have
\[
 |\widehat d_{i,e}|
 \le \max\{\tau_j,|\widehat d_{i,s}|+L^{-.05}\}
 \le B_j+2\beta+L^{-.05},
\]
where the first step follows by separating this case from
$|\widehat d_{i,e}|<\tau_j-g/3$.
The second step follows from $\tau_j\le B_j$ and the accurate
start estimate $|\widehat d_{i,s}|\le B_j+\beta r_{i,s}^2\le B_j+2\beta$.
Since $|\widehat d_{i,e}-d_{i,e}|\le\beta r_{i,e}^2$
and $r_{i,e}^2\le1+\alpha+|d_{i,e}|$, we have in either case
$|d_{i,e}|\le 3\delta/4$ and both squared norms are at most two.
Here $\beta+L^{-.05}=o(g)$ uniformly in $j$, since
$K_0$ can be taken arbitrarily large, $g=\delta/(10\cdot 2^j)$ and $L\ge K^{1000\cdot 2^j}$.
In particular the end is valid, including the inaccurate rows
by the preceding Euclidean estimate.

If the indicator in $Q_i$ is one, $|d_{i,e}|\ge\tau_j-g/2$
and $\widehat d_{i,e}$ has the correct sign. We claim that
\[
 \lvert |\widehat d_{i,e}|-|\widehat d_{i,s}|
                   -|d_{i,e}|+|d_{i,s}| \rvert
 \le C\beta A_i/\delta .
\]
When both true discrepancies have the same sign and
$|d_{i,s}|\ge\delta/20$, apply the accurate difference estimate.
Otherwise $|d_{i,e}-d_{i,s}|\ge\delta/20$ and
$|d_{i,e}-d_{i,s}|\le 5 A_i$. Use the individual error bounds
in this case. On these rows we have
\[
 (|d_{i,e}|-|d_{i,s}|)_+\le Q_i
       \le (|d_{i,e}|-|d_{i,s}|)_++C\beta A_i/\delta,
\]
where the first bound follows because $C_1'\beta\widehat A_i/\delta$
covers the difference error when $\widehat A_i\ge A_i/2$.
The second bound follows from $\widehat A_i\le2A_i$ and the
$1$-Lipschitz property of the positive part.
If the indicator vanishes then
$|d_{i,e}|\le\tau_j$.

Assume the bound on the positive change of $V_{j-1}$. An accurate
row with nonzero indicator has $|d_{i,s}|\ge\tau_{j-1}$, since
$g/2>\sqrt L\rho_{j-1}$. Thus on these rows the positive
difference on the right has Euclidean norm at most
$\sqrt L\rho_{j-1}$. Consequently
\[
 \|Q\|_\infty\le C(\sqrt L\rho_{j-1}+\rho_j+\beta/\delta),
 \qquad
 \|Q\|_{w_e}\le C(\sqrt L\rho_{j-1}+\rho_j+\beta L/\delta),
\]
by Lemma~\ref{lem:two_point_change} and $w_{i,e}\le3$.
Both tests therefore pass.
\end{proof}

\begin{definition}[Fixed correction]
\label{def:endpoint_correction}
After both tests of Definition~\ref{def:endpoint_tests} pass, take $N':=\lceil L^{.98}\rceil$ steps at fixed parameter and cost with $q_i:=Q_i\operatorname{sgn}(\widehat d_{i,e})/N'$. Let $u_i'$ sum the nonnegative upward errors in Lemma~\ref{lem:aspect_step} before subtracting $q_i$.
\end{definition}

\begin{lemma}[Fixed parameter steps]
\label{lem:aspect_correction}
On the measurement event, after both tests pass the $N'$ steps of Definition~\ref{def:endpoint_correction} remain valid with $\|u'\|_2\le N'e^{-H}$ except with conditional probability $\rho_j^2/2$.
\end{lemma}
\begin{proof}
Use the estimates for accurate and exceptional rows of Lemma~\ref{lem:measurement_probability}.
Whenever both tests pass, take $N':=\lceil L^{.98}\rceil$ steps of
Lemma~\ref{lem:aspect_step} with parameter $H$, no change of cost
or path parameter, and the same vector
\[
 q_i:=Q_i\operatorname{sgn}(\widehat d_{i,e})/N'
\]
throughout. Check its mixed norm at every use. It is small enough
since on a prefix
\[
 \|q\|_w\le L^{.94}/N'+
 \|q\|_\infty\sum_{\rm steps}\|\Delta\sqrt w\|_2
 \le L^{-.04}+C L^{-.05}K^2\alpha\le\alpha/20 ,
\]
where the first step follows by the triangle inequality from
the test at the end of the given sequence, the second from
$\|\Delta\sqrt w\|_2\le C K^2\alpha$ by the direct checks, and
the third from $L\ge K^{2000}$. Also
$\|q\|_\infty\le L^{-.05}/N'$. By successive conditioning the
probability of a failed step guarantee at a valid input is at most
$N'e^{-H}<\rho_j^2/2$.

Write $u_i'$ for the sum of the nonnegative upward errors in
Lemma~\ref{lem:aspect_step} before subtracting $q_i$ on these
steps. Its Euclidean norm is at most $N'e^{-H}$.
At any prefix the absolute discrepancy is at most
$\max\{|d_{i,e}|,\delta/10\}+Q_i+u_i'$. This is below $\delta$,
which proves validity through the steps by induction. Thus all
additional steps pass their checks on the same event.
\end{proof}

\begin{lemma}[Correction bound]
\label{lem:aspect_output}
On the events of Lemmas~\ref{lem:measurement_probability} and~\ref{lem:aspect_correction}, every accepted correction of Definition~\ref{def:endpoint_correction} preserves the observable checks and gives $F_j(d_s,d_{\rm out})\le\rho_j$.
\end{lemma}
\begin{proof}
Use the correction and $u_i'$ of Lemma~\ref{lem:aspect_correction}. On an accurate row with nonzero indicator the correction points toward zero
initially. Whenever the absolute discrepancy falls
below $\delta/10$, before or after a subtraction, its final
value is at most $\delta/10+Q_i+u_i'<\tau_j$. Otherwise
the sign does not change. Indeed the proof of
Lemma~\ref{lem:aspect_step} bounds the change before subtraction
by $\delta/1000$ on each row with accurate one-step estimates,
and by $e^{-H}$ on each remaining row on its success event.
The subtraction also has magnitude at most $L^{-.05}$.
Thus unless the magnitude falls below $\delta/10$, the
absolute discrepancy decreases by $|q_i|$ per step up to the
upward errors. Its final value in this case is at most
$|d_{i,e}|-Q_i+u_i'\le |d_{i,s}|+u_i'$.
With zero indicator we have $Q_i=0$ and the final value is
at most $\tau_j+u_i'$.

Thus on accurate rows the positive change of $V_j$ is at most
$u_i'$. On $\mathcal I$ it is at most
$|d_{i,e}-d_{i,s}|+Q_i+u_i'$, so the claimed bound follows.
\end{proof}

\begin{lemma}[Endpoint guarantee]
\label{lem:aspect_upgrade}
For $\le2L$ steps of Definition~\ref{def:upgrade_inputs}, the estimates, tests and corrections of Lemmas~\ref{lem:measurement_probability}--\ref{lem:aspect_measure} and~\ref{lem:aspect_correction}--\ref{lem:aspect_output} hold jointly except with conditional probability $\rho_j^2$.
\end{lemma}
\begin{proof}
For $j\ge1$ let $L:=L_j=L_{j-1}^2$, $\rho_j:=(e^K L_j)^{-100}$ and
$V_j(d):=(|d|-\tau_j)_+$, with scales $L_j$ and thresholds $\tau_j,B_j$ as in
Definition~\ref{def:endpoint_scales}.
Combine Lemmas~\ref{lem:measurement_probability}--\ref{lem:aspect_measure} and~\ref{lem:aspect_correction}--\ref{lem:aspect_output}.
The endpoint estimates and the additional steps each contribute
at most $\rho_j^2/2$ to the failure probability. A union bound gives
the stated probability $\rho_j^2$.
\end{proof}

\begin{lemma}[Endpoint cost]
\label{lem:endpoint_test_cost}
Endpoint testing and correction of Lemma~\ref{lem:aspect_upgrade} take $O(L^{.99}K^{29})$ time.
\end{lemma}
\begin{proof}
Use $H$ of Definition~\ref{def:endpoint_draws} and the instruction cost of Lemma~\ref{lem:aspect_step_cost}. The initial measurements take $O(H L^{.2})$ time. The additional
steps use $O(N'H K^{28})$ time. The total is
$O(K^{29}L^{.99})$ since $N'\le2L^{.98}$ and
$H=O(K+\log L)=O(KL^{.01})$.
\end{proof}

\begin{definition}[Calls and retries]
\label{def:aspect_calls}
A level-$j$ call processes $L_j$ instructions with the scales of Definition~\ref{def:endpoint_scales}. At level zero run the instructions once. At $j\ge1$, an attempt runs $\sqrt{L_j}$ successive child calls and then the endpoint test of Lemma~\ref{lem:aspect_upgrade}. On rejection restore the state and position. Stop at acceptance or after eight rejections, using fresh randomness on each attempt.
\end{definition}

\begin{lemma}[One audit call]
\label{lem:audit_call}
At level $j$ of Definition~\ref{def:aspect_calls}, from a directly checked input with $\|d'_{\rm in}\|_\infty\le B_j$, the call accepts with $F_j(d'_{\rm in},d'_{\rm out})\le\rho_j$ except with probability $\rho_j$.
\end{lemma}
\begin{proof}
For discrepancy vectors $d,f$ let $V_j(d):=(|d|-\tau_j)_+$ and
$F_j(d,f):=\|(V_j(f)-V_j(d))_+\|_2$ as in Definition~\ref{def:endpoint_scales}.
For any third discrepancy vector $h$ and $k\ge j$ we have
\[
 \begin{gathered}
 F_j(d,h)\le F_j(d,f)+F_j(f,h),\qquad
 F_k(d,f)\le F_j(d,f),\\
 \|f\|_\infty\le\max\{\tau_j,\|d\|_\infty\}+F_j(d,f),
 \end{gathered}
\]
where the first bound follows from subadditivity of the positive
part and the triangle inequality. The second follows since applying
$x\mapsto(x-(\tau_k-\tau_j))_+$ to the entries of $V_j$ cannot
increase a positive difference. For the third bound, each coordinate
of $V_j(f)$ is at most the corresponding coordinate of $V_j(d)$
plus $F_j(d,f)$.

A call at level $j$ takes $L_j$ instructions. Save the starting
state and the position in the list. Use fresh randomness at
every call and every retry. Require the direct checks at every
step and reject before performing an undefined operation.
Call a return good if it accepts and
\[
 F_j(d'_{\rm in},d'_{\rm out})\le\rho_j .
\]
This condition is used only in the analysis. We prove that from
any input satisfying the direct checks and
$\|d'_{\rm in}\|_\infty\le B_j$, the probability of a return
which is not good is at most $\rho_j$.

Since $\tau_0=\delta/10$, $V_0(d')$ is the vector $z$ of
Lemma~\ref{lem:aspect_step}. At level zero use that lemma with
$H:=200(K+\log L_0)$ and $q:=0$. Reject on a failed
direct check. Up to the first failure of that lemma
the upward change measured by $F_0$ on any prefix is at most
$L_0 e^{-H}\le\rho_0$. Thus each next input is valid since
$B_0+\rho_0\le\delta$. Successive conditioning bounds the
failure probability by $L_0 e^{-H}$. The running time is
$O(L_0 K^{29})$ since $H=O(K)$.

For $j\ge1$ define $L:=L_j$. In one attempt take $\sqrt L$
successive calls at level $j-1$. A rejection ends this attempt.
If all accept, apply Lemma~\ref{lem:aspect_upgrade} to their
combined sequence including the additional steps. Return its
output on passage. On rejection restore the saved input and
position. Allow eight attempts in all and reject the call if
all eight reject.

On every outcome an accepted call at level $j$ keeps at most
\[
 L_j\prod_{i=1}^j(1+2L_i^{-.02})\le 2L_j
\]
steps. Indeed the child lengths add and the final check adds
at most $2L_j^{.98}$ steps. The bound follows by induction
since $\sum_{i\ge1}2L_i^{-.02}<\log 2$ for large $K_0$.
In particular the length bound for invoking
Lemma~\ref{lem:aspect_upgrade} holds even after erroneous
acceptances. Use only the sequence kept by the children.

Through any prefix of good child calls the upward change
measured by $F_{j-1}$ is at most $\sqrt L\rho_{j-1}$.
We have
\[
 \sqrt L\rho_{j-1}=e^{-100K} L^{-49.5}
 \le\delta/(8\cdot 2^j)=B_{j-1}-B_j ,
\]
where the first identity uses $L_{j-1}=\sqrt L$, the inequality
uses $L=L_0^{2^j}$ and the second identity follows from the
definition of $B_j$. Thus each child through the first one
which is not good has an input covered by the induction.
The probability of a first such failure is at most $\sqrt L\rho_{j-1}$.
When all are good the final check passes on its guarantee.
Even if a child accepts erroneously the check still has the
stated guarantee on passage, conditionally on the entire
sequence supplied to it.

Consequently an attempt rejects with probability at most
$p_j:=\sqrt L\rho_{j-1}+\rho_j^2$, and accepts erroneously
with probability at most $\rho_j^2$. The probability of a
return which is not good is at most
\[
 8\rho_j^2+p_j^8\le\rho_j .
\]
Here the two terms allow an erroneous acceptance on any attempt
and eight consecutive rejections, respectively. The inequality
uses $p_j\le 2e^{-100K}L^{-49.5}$. This proves the induction.
\end{proof}

\begin{lemma}[One attempt]
\label{lem:aspect_attempt}
For the inputs of Lemma~\ref{lem:audit_call} and $j\ge1$, each fresh attempt rejects with conditional probability at most $p_j:=\sqrt{L_j}\rho_{j-1}+\rho_j^2$.
\end{lemma}
\begin{proof}
Until the first bad child return, the discrepancy stays within $B_{j-1}$ by the scale bound of Lemma~\ref{lem:audit_call}. That lemma at level $j-1$ bounds the probability of such a return by $\sqrt{L_j}\rho_{j-1}$ over all children. Otherwise Lemmas~\ref{lem:aspect_measure} and~\ref{lem:aspect_upgrade} bound the probability of rejection at the endpoint by $\rho_j^2$. A retry restores the same input by Definition~\ref{def:aspect_calls}.
\end{proof}

\begin{lemma}[Expected cost]
\label{lem:audit_cost}
Before the global cutoff, a call including retries from the inputs of Lemma~\ref{lem:audit_call} has expected cost $O(L_j K^{29})$ uniformly in $j$.
\end{lemma}
\begin{proof}
Use the retry rule of Definition~\ref{def:aspect_calls}, the rejection bound $p_j$ of Lemma~\ref{lem:aspect_attempt} and the cost of Lemma~\ref{lem:endpoint_test_cost}.
For the cost first omit the overall budget. Let $W_j$ bound
the cost of a call on every outcome, including calls at inputs
outside the induction. Impose the individual operation limits
of the two lemmas also at such inputs. Save and restore states
by a constant number of vector operations, retaining the endpoints
for the check. We may take
\[
 W_j\le 8(\sqrt L W_{j-1}+C K^{29} L^{.99}),
 \qquad W_j\le C' K^{29} 8^j L_j .
\]
The first bound charges all eight attempts. For the second
divide the recurrence by $8^j L_j$ and sum the geometric
upper bounds on the added terms. The levels are formed once
by squaring. Integer ceilings for the sample counts and
lengths can use doubling and binary search. The logarithmic
cost in $L$ of forming the parameters of a check fits in
the displayed allowance.

Let $E_j$ bound the expected cost from the inputs covered by
the induction. In the first attempt count the child calls up
to and including the first one which is not good. Their total
expected cost is at most $\sqrt L E_{j-1}$ by conditioning
before each such call. Charge one check regardless of whether
it is reached. Further work is needed only if a child was
not good or the check rejected after good children. This has
probability at most $p_j$, and all further work costs at most
$W_j$ even if the next input violates the discrepancy bound.
Thus
\[
 \frac{E_j}{L_j}
 \le \frac{E_{j-1}}{L_{j-1}}+
       C K^{29}(L_j^{-.01}+8^j p_j).
\]
Both series converge with an absolute bound by $L_j=L_0^{2^j}$.
This gives $E_j=O(L_j K^{29})$ uniformly in $j$.
\end{proof}

\begin{lemma}[Audit]
\label{lem:aspect_audit}
For valid input of Definition~\ref{def:aspect_valid} with $\|d'\|_\infty\le\delta/10$, $N$ instructions of Lemma~\ref{lem:aspect} cost $O((N+1)K^{29})$ worst-case time and end valid with probability $\ge.9$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:audit_call} and~\ref{lem:audit_cost}, allowing extra steps at fixed parameter.
Finally count the instructions by generating the parameter
changes once. Use the largest length $L_j$ fitting the
remaining list, continuing in decreasing order of lengths.
There are fewer than $L_j$ calls of each level since
$L_{j+1}=L_j^2$. Use fewer than $L_0$ single instructions
at the end with the level zero precision. Stop on a rejection
of any of these calls or instructions. The counting and
partition take $O((N+1)K^{29})$ time by successive subtraction.
Through any prefix of good returns and successful single
instructions the maximum absolute discrepancy is at most
\[
 \delta/5+\sum_{j\ge0} L_j\rho_j+L_0e^{-H}\le\delta/4 .
\]
Indeed all the thresholds are at most $\delta/5$ and each
call adds at most its own allowance above this bound.
Thus every next input is covered by the corresponding guarantee.
The probability of a first failure is at most
$\sum_{j\ge0} L_j\rho_j+L_0 e^{-H}<1/100$ by successive
conditioning. The expected cost through that first failure,
including its call, is $O((N+1)K^{29})$ by the same
conditioning and the bounds on $E_j$. Impose a sufficiently
large constant times this upper bound as an overall cap,
stopping before any excess. By Markov's inequality the stopped
cost exceeds this cap with probability at most $1/20$. Together
with the first failure bound this leaves probability at least
$.9$ of completing the list in a valid state. The cap holds on
every outcome.
For the list in Lemma~\ref{lem:aspect} this is $O(\sqrt n\kappa K^{49})$ time.
\end{proof}

\subsection{A deterministic algorithm}
\label{subsec:linear_a_deterministic_algorithm}

\begin{lemma}[Small dimension]
\label{lem:small_dimension_solver}
For $n\le C_n R$ in Theorem~\ref{thm:main_formal}, a deterministic scalar algorithm gives feasible $x$ with $c^\top x\le\mathrm{OPT}+\epsilon$ in $O(n\kappa)$ time.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:vol} to the box $\pm y_j\le D$ with $D,L_*$ of Definition~\ref{def:scalar_cuts}.
At each query $y$ obtain a vector $v$ and $g$ by
Lemma~\ref{lem:oracle}. If $g=0$, return $x_0+v$.
Otherwise supply the central cut
$-g^\top y'\le-g^\top y$ in variable $y'$. Retain $v$ implicitly with its
relaxed inequality until that inequality is removed. Lemma~\ref{lem:vol} terminates after
$O(n\log(2+DL_*))=O(n\kappa)$ operations of adding or
deleting one inequality, or earlier on an exact answer.

At termination apply Lemma~\ref{lem:recover} using the balanced
coefficients of Lemma~\ref{lem:vol}. Each retained normal has
norm at most $mU$ by Lemma~\ref{lem:oracle}. Hence $A_*\le mU$ and Lemma~\ref{lem:vol} gives total coefficient at least $\theta L_*/(4A_*)\ge Z$. Lemma~\ref{lem:small_dimension_cost} gives the cost.
\end{proof}

\begin{lemma}[Scalar cost]
\label{lem:small_dimension_cost}
For $n\le C_nR$, the scalar solver of Lemma~\ref{lem:small_dimension_solver} takes $O(n\kappa(\nnz(A)+m))$ work and $O(n\kappa\ell)$ depth.
\end{lemma}
\begin{proof}
For the $O(n\kappa)$ changes in Lemma~\ref{lem:small_dimension_solver}, Lemma~\ref{lem:scalar_solver_implementation} supplies the work
and depth bounds, including the final recovery. For sufficiently
large $m$, $n<m/d$ with $d$ the least power of two
for which $d^{100}\ge m$, so
$\mathcal T_d=\Omega(\ell)$ by Lemma~\ref{lem:solve_depth}.
For bounded $m$ use $\mathcal T_d\ge1$. This proves the claim.
\end{proof}

\subsection{The dual cuts}
\label{subsec:linear_the_dual_cuts}

\begin{definition}[Translated oracle]
\label{def:oracle_box}
Intersect all coordinate intervals with
$[x_{0,i}-U/2,x_{0,i}+U/2]$ and let $K$ denote the resulting box
translated by $-x_0$. Choose $Q=AR_0$ with orthonormal columns
and square invertible $R_0$. At $y\in\R^n$ set
\[
 v\in\arg\min_{w\in K}(c+Qy)^\top w,\qquad
 g:=Q^\top v,\qquad f(y):=c^\top v+g^\top y .
\]
\end{definition}

\begin{lemma}[Oracle cut]
\label{lem:oracle}
At $y\in\R^n$ of Definition~\ref{def:oracle_box}, $f(y)\le\mathrm{OPT}-c^\top x_0$, $|c^\top v|\le mU^2$ and $\|g\|_2\le\sqrt m U$. If $g=0$, $x_0+v$ is optimal. Otherwise $-g$ gives a central cut.
\end{lemma}
\begin{proof}
The diameter bound preserves the feasible set under truncation, and
$[-1/U,1/U]^m\subseteq K\subseteq[-U/2,U/2]^m$.
We have
\[
 f(y)\le\mathrm{OPT}-c^\top x_0\le0,\quad
 |f(0)|\le M,\quad |c^\top v|\le M,\quad
 \|g\|_2\le\sqrt m U,\qquad M:=mU^2,
\]
where the first step follows by testing the minimum in
Definition~\ref{def:oracle_box} at an optimal translated vector $w$,
which satisfies $Q^\top w=0$. The second step follows from
feasibility of $x_0$.
The other bounds
follow by the box containment, $\|c\|_\infty\le U/4$ and
$\|Q^\top\|_{\rm op}=1$. Coordinatewise minimization gives $v$,
choosing zero on ties. If $g=0$, this vector realizes the lower
bound and is feasible. Otherwise the central cut has right-hand
side $-g^\top y=c^\top v-f(y)$, which can only increase upon
relaxation.
\end{proof}

\subsection{A balanced combination of the cuts}
\label{subsec:linear_a_balanced_combination_of_the_cuts}

\begin{definition}[Scalar cuts]
\label{def:scalar_cuts}
For the translated box $K$ and matrix $Q$ of Definition~\ref{def:oracle_box} set $M:=mU^2$, $D:=8UM$, $W_*:=4n/\epsilon$, $Z:=4W_*(1+2M/D)+4n/D$ and $L_*:=4mUZ/\theta$ with $\theta:=10^{-40}$. Retain the surviving rows of $\pm y_j\le D$ and the relaxed cuts with normals $-g$ from Lemma~\ref{lem:oracle}, each with its optimizer $v$.
\end{definition}

\begin{definition}[Cut coefficients]
\label{def:cut_coefficients}
For inequalities $a_i^\top y\le\beta_i$ and threshold $Z>0$, require $\alpha_i\ge0$, $\sum_i\alpha_i a_i=0$, $\sum_i\alpha_i\beta_i\le2n$ and $\sum_i\alpha_i\ge Z$.
\end{definition}

\begin{lemma}[Recovery]
\label{lem:recover}
If the retained rows of Definition~\ref{def:scalar_cuts} admit coefficients as in Definition~\ref{def:cut_coefficients}, we can recover $w\in K$ with $Q^\top w=0$ and $c^\top w\le\mathrm{OPT}-c^\top x_0+\epsilon$.
\end{lemma}
\begin{proof}
Let $K,Q$ be as in Definition~\ref{def:oracle_box} and $M,D,Z,W_*$ as in Definition~\ref{def:scalar_cuts}. Suppose the remaining inequalities have
normals $a_i$ and right-hand sides $\beta_i$. Each is an initial
box inequality or a relaxed oracle cut.
Let $I$ be the oracle indices,
$W:=\sum_{i\in I}\alpha_i$ and $S:=\sum_{i\notin I}\alpha_i$.
Write $F_0$ for the largest of $f(0)$ and the retained oracle
values. Thus $-M\le F_0\le\mathrm{OPT}-c^\top x_0\le0$.
We have
\[
 2n\ge DS+\sum_{i\in I}\alpha_i(c^\top v_i-F_0)
      \ge DS-2MW,
\]
where the first step follows from $\sum_i\alpha_i\beta_i\le2n$
in Definition~\ref{def:cut_coefficients}, since each relaxed cut has
$\beta_i\ge c^\top v_i-F_0$. The second step follows from
$|c^\top v_i|\le M$ and $|F_0|\le M$ by Lemma~\ref{lem:oracle}.
Hence $Z\le W+S\le(1+2M/D)W+2n/D$, so $W\ge W_*$.
Set
\[
 v_*:=\frac1W\sum_{i\in I}\alpha_i v_i,\qquad
 h:=QQ^\top v_*,\qquad r:=\|h\|_\infty,\qquad
 w:=\frac{v_*-h}{1+Ur}.
\]
Cancellation of the normals shows that $WQ^\top v_*$ is a
nonnegative combination of signed coordinate vectors of total
weight $S$. It follows that $r\le\|Q^\top v_*\|_2\le S/W$.
Clearly $Q^\top w=0$. For $r>0$, $w$ is a convex combination
of $v_*\in K$ and $-h/(Ur)\in K$. At $r=0$ it equals $v_*$.
Moreover,
\[
 \begin{aligned}
 c^\top w
 &\le c^\top v_*+(UM+mU)r\\
 &\le F_0+2n/W-(D-UM-mU)S/W\\
 &\le \mathrm{OPT}-c^\top x_0+\epsilon/2 ,
 \end{aligned}
\]
where the first step uses $|c^\top v_*|\le M$ and
$|c^\top h|\le mUr$, the second uses the first displayed
inequality and $r\le S/W$, and the last uses $D=8UM$ and
$W\ge4n/\epsilon$. Thus $x_0+w$ obeys the original equalities
exactly.
\end{proof}

\subsection{Parallel implementation}
\label{subsec:linear_parallel_implementation}

\begin{lemma}[Implementation]
\label{lem:scalar_solver_implementation}
For $n\le C_nR$ let $W:=\nnz(A)+m$. The solver of Lemma~\ref{lem:small_dimension_solver} takes $O(nW)$ work for setup and recovery and $O(W)$ per change, each at depth $O(\ell)$.
\end{lemma}
\begin{proof}
For determinants and inverses use Lemma~\ref{lem:small_matrix_arithmetic}.

Form $A^\top A$ using $n$ parallel sparse products with the
columns of $A$. To obtain the $j$th column of $R_0$, subtract
from the $j$th coordinate vector its orthogonal projection onto
the first $j-1$ coordinate vectors in the $A^\top A$ inner
product and normalize in that inner product. The leading principal
systems are nonsingular by full rank. All these columns can be
computed in parallel. Thus the columns of $AR_0$ are orthonormal.
Use $AR_0 y$ and $R_0^\top A^\top v$ by applying the two factors
successively. There is no need to materialize a dense $m$ by $n$
orthonormal matrix. The initial formation is charged in full.

Lemmas~\ref{lem:vol} and~\ref{lem:vol_cost} give the per-change cost and storage of $O(n)$ inequalities. Store only the
generating $y$ and $f(y)$ with each oracle inequality. Compute the
retained endpoints in parallel at termination. This uses polynomial
work in $n$ for each change to the list. Recovery then takes
$O(n(\nnz(A)+m))$ work by parallel sparse products and reductions.
Every dense calculation in dimension $O(n)$ uses polynomial work
in $n$, hence $O(m)$ for this range of $n$, and
$O(\log^2(2n))=O(\ell)$ depth. All other operations in a query
use a constant number of sparse products, coordinate operations
and bounded-fan-in reductions. These have the asserted bounds.
\end{proof}

\subsection{Termination and positive coefficients}
\label{subsec:linear_termination_and_positive_coefficients}

\begin{definition}[Central cuts]
\label{def:central_cut}
Start with $\pm y_j\le D$ in dimension $n$, $D,L_*>0$ and $\theta:=10^{-40}$. At $y$ the oracle answers or gives $a^\top y'\le a^\top y$ with $a\ne0$. For the retained list let $A_*:=\max_i\|a_i\|_2$ and require positive coefficients in Definition~\ref{def:cut_coefficients} with $Z:=\theta L_*/(4A_*)$.
\end{definition}

\begin{lemma}[Volumetric cuts]
\label{lem:vol}
The oracle of Definition~\ref{def:central_cut} needs $O(n\log(2+DL_*))$ changes for an answer or $O(n)$ rows with positive balancing coefficients of total mass at least $\theta L_*/(4A_*)$.
\end{lemma}
\begin{proof}
Fix $\theta:=10^{-40}$ and $D,L_*>0$. In dimension $n$ start
with $\pm y_j\le D$ for all $j$. At a query $y$, an oracle can
stop with an answer or supply a nonzero normal $a$ for a cut
$a^\top y'\le a^\top y$. We use the volumetric barrier of
Lemma~\ref{lem:volumetric_gradient}. We maintain a list of inequalities
$a_i^\top y'\le\beta_i$ by adding relaxations of the supplied cuts
and deleting inequalities. Define $A_*:=\max_i\|a_i\|_2$ for the current list.

Use the quantities of Lemmas~\ref{lem:local} and~\ref{lem:inverse_update}.
At zero the opposite pairs give gradient zero and scores $1/2$.
Start the inverse estimates $W,Z$ at the exact inverses of $H,K$,
both scalar matrices. Maintain the bounds in
Lemma~\ref{lem:volumetric_row_changes}. Write
$\widehat\sigma_i:=b_i^\top Wb_i$ and
$\widehat\rho:=\min_i\widehat\sigma_i$.
If $\widehat\rho<\theta$, delete a minimizer, using the first
index on ties. Otherwise, with $p$ the number of additions made,
stop if
\begin{equation}\label{eq:count_stop}
 \frac{n}{2}\log(2/D^2)+4\theta p-2\theta n\ge n\log L_*.
\end{equation}
If neither rule applies, query the oracle and, if it supplies a
normal $a$, add the inequality with
$\beta:=a^\top y+\sqrt{a^\top W a/(16\theta)}$.
Apply Lemma~\ref{lem:volumetric_row_changes} after each change. In particular
the rank stays $n$. Just before an addition there are at most
$2n/\theta$ rows, since the scores sum to $n$ and the estimated
scores differ from the true scores by a relative error below $1/2$.

After $p$ additions and $q$ deletions we have
\[
 V\ge\frac{n}{2}\log(2/D^2)+6\theta p-2\theta q
 \ge\frac{n}{2}\log(2/D^2)+4\theta p-2\theta n,
\]
where the first step follows by summing the changes in
Lemma~\ref{lem:volumetric_row_changes} from $H=(2/D^2)I$. The second step follows
from $q\le p+n$, since the $2n+p-q$ remaining rows span $\R^n$.
This proves the count by considering the last possible addition.
The test in Eq.~\eqref{eq:count_stop} ensures $\det H\ge L_*^{2n}$.
Apply Lemma~\ref{lem:balance} at termination.
\end{proof}

\begin{lemma}[Cut cost]
\label{lem:vol_cost}
Each change in Lemma~\ref{lem:vol} takes $O(n^{19/8})$ work and $O(\log(2n))$ depth besides the oracle.
\end{lemma}
\begin{proof}
Each change uses an absolute constant number of matrix products
of order $O(n)$, coordinate operations and bounded-fan-in
reductions. Choose $b,r$ from Lemma~\ref{lem:bilinear_product}.
Pad the dimension to a power of $b$ and apply the bilinear
algorithm recursively. At dimension $k$ there are $r$ products
of order $k/b$ and $O(k^2)$ other operations in constant depth.
The work is $O(n^{19/8})$ since $r/b^{19/8}<1$, and the depth is
$O(\log(2n))$ since $b$ is fixed.
The stopping test in Lemma~\ref{lem:vol} uses no determinant
calculation and satisfies the same bounds. If the coefficients are
requested, apply Lemma~\ref{lem:balance} once at the end. The inverse
calculation in Lemma~\ref{lem:small_matrix_arithmetic} gives
polynomial work in $n$ and $O(\log^2(2n))$ depth.
\end{proof}

\subsection{Local estimates}
\label{subsec:linear_local_estimates}

\begin{lemma}[Barrier metric]
\label{lem:local_metric}
For $B,H,K,\sigma$ of Definition~\ref{def:volumetric_rows} with nonzero normals and $\rho:=\min_i\sigma_i$, $\nabla V=B^\top\sigma$, $K\preceq\nabla^2V\preceq3K$ and $\max_i\|b_i\|_{K^{-1}}\le\rho^{-1/4}$.
\end{lemma}
\begin{proof}
Let $B$ have rows $b_i^\top$ with $b_i:=a_i/(\beta_i-a_i^\top y)$. Let
$H:=B^\top B$, $\sigma_i:=b_i^\top H^{-1}b_i$ and $K:=B^\top\diag(\sigma)B$
as in Definition~\ref{def:volumetric_rows}. Define
$P:=BH^{-1}B^\top$, $\rho:=\min_i\sigma_i$ and
$\|v\|_K^2:=v^\top K v$. We claim that
\[
 \nabla V=B^\top\sigma,\qquad
 K\preceq\nabla^2V\preceq3K,\qquad
 \max_i\|b_i\|_{K^{-1}}\le\rho^{-1/4}.
\]

In direction $h$ let $v:=Bh$.
We have
\[
 \dot B=\diag(v)B,\qquad
 \dot H=2B^\top\diag(v)B,\qquad
 \dot\sigma=2(\diag(\sigma)-P\circ P)v,
\]
where the first equation follows by differentiating
$b_i=a_i/(\beta_i-a_i^\top y)$, and the second follows from the
product rule for $H=B^\top B$. The third follows by differentiating
$\sigma_i=b_i^\top H^{-1}b_i$ with
$\d(H^{-1})=-H^{-1}(\d H)H^{-1}$.

Lemma~\ref{lem:volumetric_gradient} gives the gradient and the lower
Hessian bound. Differentiating the gradient gives
\[
 \nabla^2V=B^\top(3\diag(\sigma)-2P\circ P)B\preceq3K,
\]
where the first step follows from the three derivatives above and
the second uses $P\circ P\succeq0$ since it is a Gram matrix of
tensor squares.
Finally $K\succeq\rho H$ and $K\succeq\sigma_i b_i b_i^\top$,
so
$\|b_i\|_{K^{-1}}^2\le\min\{\sigma_i/\rho,1/\sigma_i\}
\le\rho^{-1/2}$.
\end{proof}

\begin{lemma}[Local stability]
\label{lem:local}
At a strict $y$ of Lemma~\ref{lem:local_metric}, $\|Bh\|_\infty\le1/100$ preserves strictness, changes scores by factors in $[.9,1.1]$ and gives $K(y)/2\preceq\nabla^2 V(y+h)\preceq4K(y)$.
\end{lemma}
\begin{proof}
Set $v:=Bh$. Each row $b_i$ is multiplied by $(1-v_i)^{-1}$
between $1/1.01$ and $1/0.99$. Compare $H$ in the two orders
and invert. The leverage ratios lie between $(0.99/1.01)^2$
and $(1.01/0.99)^2$. Substitution in $K$ and
Lemma~\ref{lem:local_metric} proves the bounds.
\end{proof}

\subsection{Updating two inverse estimates}
\label{subsec:linear_updating_two_inverse_estimates}

\begin{definition}[Inverse errors]
\label{def:inverse_errors}
For symmetric estimates $W,Z$ at the point of Lemma~\ref{lem:local}, set $e_H(W):=\|I-H^{1/2}WH^{1/2}\|_{\rm F}$ and $e_K(Z):=\|I-K^{1/2}ZK^{1/2}\|_{\rm op}$. Take $0<r\le\theta$, $e_H(W)\le r^2$ and $e_K(Z)\le r$. Set $\widehat\sigma_i:=b_i^\top Wb_i$ and $\widehat g:=B^\top\widehat\sigma$.
\end{definition}

\begin{lemma}[Approximate gradient]
\label{lem:approx_gradient}
For $\widehat\sigma,\widehat g$ of Definition~\ref{def:inverse_errors}, $\max_i|\widehat\sigma_i/\sigma_i-1|\le e_H(W)$ and $\|\widehat g-\nabla V\|_{K^{-1}}\le e_H(W)$.
\end{lemma}
\begin{proof}
For $\widehat\sigma_i:=b_i^\top W b_i$,
$\widehat K:=B^\top\diag(\widehat\sigma)B$
and $\widehat g:=B^\top\widehat\sigma$ we have
\[
 \max_i|\widehat\sigma_i/\sigma_i-1|\le e_H(W),\qquad
 \|\widehat g-\nabla V\|_{K^{-1}}\le e_H(W).
\]
Define $u_i:=H^{-1/2}b_i$, $E:=H^{1/2}WH^{1/2}-I$.
Then $\sum_i u_i u_i^\top=I$ and $\|u_i\|_2^2=\sigma_i$.
We have
\[
 |\widehat\sigma_i-\sigma_i|=|u_i^\top E u_i|
 \le\sqrt{\sigma_i}\|E u_i\|_2,\qquad
 \sum_i(\widehat\sigma_i-\sigma_i)^2/\sigma_i
 \le\sum_i\|Eu_i\|_2^2=\|E\|_{\rm F}^2,
\]
where the first step in the pointwise bound follows from the definitions
of $E$ and $u_i$, and the second step follows from Cauchy--Schwarz.
In the sum, the first step follows by squaring the pointwise bound and
dividing by $\sigma_i$. The second step follows from
$\sum_i u_i u_i^\top=I$.
The relative bound follows from the operator norm of $E$.
Pair the gradient error with any direction and use weighted
Cauchy--Schwarz and the definition of $K$ for the second bound.
In particular $(1-e_H(W))K\preceq\widehat K
\preceq(1+e_H(W))K$.
\end{proof}

\begin{definition}[Metric change]
\label{def:metric_change}
For $H,K,W,Z$ of Definition~\ref{def:inverse_errors}, primes denote the matrices after a scaled row change, insertion or deletion. The required bound is $\max\{\|H^{-1/2}(H'-H)H^{-1/2}\|_{\rm F},\|K^{-1/2}(K'-K)K^{-1/2}\|_{\rm op}\}\le10^5\sqrt r$.
\end{definition}

\begin{lemma}[Inverse update]
\label{lem:inverse_update}
For the metric changes $H',K'$ satisfying Definition~\ref{def:metric_change}, a constant number of matrix products independent of $r$ gives $e_{H'}(W')\le r^2/16$ and $e_{K'}(Z')\le r/4$.
\end{lemma}
\begin{proof}
For a positive definite target $C$ perform four iterations
$X\gets2X-XCX$. Each iteration squares $I-C^{1/2}XC^{1/2}$.
If $A$ is the previous target and $F:=C^{1/2}A^{-1/2}$, then
\[
 I-C^{1/2}XC^{1/2}
   =I-FF^\top+F(I-A^{1/2}XA^{1/2})F^\top .
\]
In either norm the first term has the norm of $I-F^\top F$.
For $A=H$, $C=H'$, $X=W$, Definition~\ref{def:metric_change}
thus gives initial Frobenius error at most $10^6\sqrt r$.
After four iterations the error is at most
$(10^6\sqrt r)^{16}\le r^2/1000$.

Compute $\widehat K'$ using this new $W'$. The relative
operator error of $\widehat K'$ with respect to $K'$ is at
most $r^2/1000$ by Lemma~\ref{lem:approx_gradient}. Thus for $A=K$,
$C=\widehat K'$ and $X=Z$ the initial operator error is at
most $10^6\sqrt r$ by the same identity and
Definition~\ref{def:metric_change}. The resulting $Z'$ differs
from $(\widehat K')^{-1}$ in relative operator norm by at
most $r^2/1000$. Comparing the two targets in matrix order
gives $e_{K'}(Z')\le 3r^2/1000\le r/4$.
All square roots of matrices in this argument are for analysis.
\end{proof}

\begin{definition}[Centering input]
\label{def:center_input}
At a strict point $y_0$ in Definition~\ref{def:inverse_errors} take $\rho_0\ge r/2$, $\|\nabla V(y_0)\|_{K_0^{-1}}\le128r^{3/4}$, $e_{H_0}(W_0)\le r^2/16$ and $e_{K_0}(Z_0)\le r/4$.
\end{definition}

\begin{definition}[Centering steps]
\label{def:center_steps}
Start from $y_0,W_0,Z_0$ of Definition~\ref{def:center_input}. For $0\le j<512$ set $y_{j+1}:=y_j-Z_0\widehat g_j/8$ with $\widehat g_j$ computed from $W_j$ as in Definition~\ref{def:inverse_errors}. Update $W_j,Z_j$ by Lemma~\ref{lem:inverse_update} after each step, keeping $Z_0$ fixed in the step formula. Set $z:=y_{512}$.
\end{definition}

\begin{lemma}[Centering]
\label{lem:center}
The steps of Definition~\ref{def:center_steps} stay strict, preserve the inverse bounds and give $\rho(z)\ge r/3$, $V(z)\ge V(y_0)-r/2$ and $\|\nabla V(z)\|_{K(z)^{-1}}\le\min\{\rho(z),\theta\}^{3/4}/100$.
\end{lemma}
\begin{proof}
Keep $Z_0$ fixed in the step formula and perform $512$ steps
\[
 y_{j+1}:=y_j-Z_0\widehat g_j/8 ,
\]
updating the estimates $W_j,Z_j$ after each step by
Lemma~\ref{lem:inverse_update}. Here $\widehat g_j$ uses $W_j$.

For $\|y-y_0\|_{K_0}\le512r^{3/4}$ we have
$\|B_0(y-y_0)\|_\infty\le512(2/r)^{1/4}r^{3/4}<1/100$.
Lemma~\ref{lem:local} and its row comparisons give
$K_0/2\preceq K(y)\preceq2K_0$ and
$K_0/2\preceq\nabla^2 V(y)\preceq4K_0$.

Define $a_j:=\|\nabla V(y_j)\|_{K_0^{-1}}$.
While the point and the estimates satisfy the stated bounds,
the difference of the proposed step from the exact step
$-K_0^{-1}\nabla V(y_j)/8$ has $K_0$ norm at most
$(r a_j+2r^2)/8$ by Lemma~\ref{lem:approx_gradient}.
If the step stays in the ball, we have
\[
 a_{j+1}\le(15/16)a_j+(r a_j+2r^2)/2
          \le0.94a_j+r^2,
\]
where the first step follows by integrating the normalized Hessian
along the step. Its spectrum lies in $[1/2,4]$, so the exact step
contracts by at most $15/16$ and the gradient error is at most four
times the step error. The second step follows from $15/16+r/2\le0.94$.
The proposed step length is at most $0.13a_j+r^2$.
The sum of these bounds through any proposed step among the
$512$, using the recurrence only on preceding steps, is at most
\[
 0.13(128r^{3/4}+512r^2)/0.06+512r^2< 300r^{3/4}.
\]
This gives the required ball condition inductively.

To check the simultaneous induction on the estimates define
$v:=B_j(y_{j+1}-y_j)$ and $\delta:=\|v\|_\infty$.
The step has $K_j$ norm at most $32r^{3/4}$ and
$\rho_j\ge r/3$, so $\delta\le50\sqrt r$ by
Lemma~\ref{lem:local}. With $U_j:=B_jH_j^{-1/2}$ the normalized
change of $H_j$ is $U_j^\top\diag(p)U_j$,
where $p_i:=(1-v_i)^{-2}-1$. Its Frobenius norm is at most
\[
 \|\diag(p)U_j\|_{\rm F}
 \le3(\sum_i\sigma_{j,i}v_i^2)^{1/2}\le96r^{3/4}.
\]
The first step uses the orthonormal columns and the second
uses $|p_i|\le3|v_i|$. The ratios of the new scores to the old
are between $((1-\delta)/(1+\delta))^2$ and its reciprocal.
Including row scaling, $K_{j+1}$ is between
$(1-10\delta)K_j$ and $(1+10\delta)K_j$.
Lemma~\ref{lem:inverse_update} therefore supplies the estimates needed
for the next step.

Finally $a_{512}\le128(0.94)^{512}r^{3/4}+r^2/0.06$.
Use $K(z)\succeq K_0/2$ and $\rho(z)\ge r/3$ to obtain the
centering bound. Convexity bounds the loss in $V$ by
$128\cdot512r^{3/2}\le r/2$.
\end{proof}

\subsection{Adding and deleting inequalities}
\label{subsec:linear_adding_and_deleting_inequalities}

\begin{definition}[Centered point]
\label{def:centered_point}
At a strict point take $r:=\min\{\rho,\theta\}$ in Definition~\ref{def:inverse_errors} and require $\|\nabla V\|_{K^{-1}}\le r^{3/4}/100$.
\end{definition}

\begin{definition}[Row rule]
\label{def:row_change}
At a centered point $y$ of Definition~\ref{def:centered_point} delete the first minimizer of $\widehat\sigma_i$ if $\min_i\widehat\sigma_i<\theta$. Otherwise, unless the stopping test of Eq.~\eqref{eq:count_stop} holds, query the oracle of Definition~\ref{def:central_cut}. If it returns a normal $a$, add the row $a^\top y'\le a^\top y+\sqrt{a^\top W a/(16\theta)}$.
\end{definition}

\begin{lemma}[Row changes]
\label{lem:volumetric_row_changes}
After a change by Definition~\ref{def:row_change}, updating and recentering restore Definition~\ref{def:centered_point}. An addition raises $V$ by at least $6\theta$ and a deletion lowers it by at most $2\theta$.
\end{lemma}
\begin{proof}
Primes denote values just after changing the rows at the old
point. On addition $\rho\ge0.99\theta$ by
Lemma~\ref{lem:approx_gradient}. For the added scaled row $b$, let
$t:=b^\top H^{-1}b$. The choice of slack and the error of $W$
give $15\theta\le t\le17\theta\le18r$. We have
\[
 V'-V=\frac{1}{2}\log(1+t)\ge7\theta,\qquad
 \sigma'_{\rm new}=t/(1+t),
\]
where the first step follows from the matrix determinant lemma for
$H+bb^\top$, and the second step follows from
$\log(1+t)\ge t-t^2/2$ with $15\theta\le t\le17\theta$.
The new score follows from the rank-one inverse formula.
Every old score decreases weakly and remains
at least its old value divided by $1+t$. The decreases sum
to $\sigma'_{\rm new}$ by the trace identity.
Thus $\rho'\ge r/2$. Since
$\|b\|_{K^{-1}}^2\le t/\rho\le18$,
\[
 (1-18r)K\preceq K'\preceq(1+324r)K,\qquad
 \|\nabla V'-\nabla V\|_{K^{-1}}
 \le18r(r^{-1/4}+\sqrt{18}),
\]
where the lower bound follows from $1/(1+t)\ge1-18r$ on the old scores.
The upper bound follows from $\sigma'_{\rm new}bb^\top\preceq18tK$.
For the gradient bound, the old rows lose total score at most $18r$
and have dual norms at most $r^{-1/4}$ by Lemma~\ref{lem:local_metric}.
The new row has dual norm at most $\sqrt{18}$.

On deletion the selected row $b$ has score
$t:=b^\top H^{-1}b\le1.1r$ by Lemma~\ref{lem:approx_gradient},
since it minimizes the estimated score and that estimate is
below $\theta$. Then $H-bb^\top$ is positive definite and
$V'-V=\log(1-t)/2\ge-t$. The remaining scores increase
weakly, in total by $t$ and each by a factor at most $1/(1-t)$.
In particular $\rho'\ge r$. Since $\|b\|_{K^{-1}}^2\le1.1$,
\[
 (1-2r)K\preceq K'\preceq(1+3r)K,\qquad
 \|\nabla V'-\nabla V\|_{K^{-1}}\le 2t r^{-1/4},
\]
where the lower bound follows by removing $tbb^\top\preceq1.1tK$
and the upper bound follows from $1/(1-t)\le1+3r$.
The gradient bound follows by summing the absolute score changes,
which total $2t$, and using the row bound in Lemma~\ref{lem:local_metric}.

In both cases the relative Frobenius change of $H$ is exactly
$t$ since the update has rank one. Hence
Definition~\ref{def:metric_change} holds and the gradient has new
dual norm at most $128r^{3/4}$. Apply
Lemmas~\ref{lem:inverse_update} and~\ref{lem:center}. The final minimum
score is at least $r/3$, so the new thresholds dominate $r^2/16$
and $r/4$ for the respective inverse errors. The additional loss
of at most $r/2$ proves the bounds on $V$.
\end{proof}

\subsection{The stopping certificate}
\label{subsec:linear_the_stopping_certificate}

\begin{lemma}[Balance]
\label{lem:balance}
At a centered point of Definition~\ref{def:centered_point} with $\rho\ge\theta/2$ and $\det H\ge L_*^{2n}$, two order-$n$ inverses and matrix and vector operations give positive $\alpha_i$ as in Definition~\ref{def:central_cut}.
\end{lemma}
\begin{proof}
Compute the true scores using $H^{-1}$, then form $K$.
Define $h:=K^{-1}B^\top\sigma$, $\lambda_i:=\sigma_i(1-b_i^\top h)$
and $\alpha_i:=\lambda_i/s_i$. By Lemma~\ref{lem:local_metric} and
centering, $\|Bh\|_\infty\le\theta^{1/2}/100$. Thus
$\sigma_i/2\le\lambda_i\le2\sigma_i$ and
\[
 \sum_i\alpha_i a_i=B^\top\sigma-Kh=0,\qquad
 \sum_i\alpha_i\beta_i=\sum_i\lambda_i\le2n,
\]
where the first step in the first equation follows by substituting
$\lambda_i=\sigma_i(1-b_i^\top h)$ and the second follows from
$Kh=B^\top\sigma$. In the second equation, the first step follows
from $\beta_i=s_i+a_i^\top y$ and the cancellation of the normals.
The second step follows by summing $\lambda_i\le2\sigma_i$ and using
$\sum_i\sigma_i=n$.
By the determinant condition,
$L_*\le\sqrt{\tr[H]}=(\sum_i\|b_i\|_2^2)^{1/2}
 \le A_*\sum_i1/s_i$. Since every $\lambda_i\ge\theta/4$,
we obtain $\sum_i\alpha_i\ge\theta L_*/(4A_*)$.
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

\section*{Acknowledgements and AI Disclosure}
The author would like to thank  Yin Tat Lee, Eleanor M. Song, Omri Weinstein and Lichen Zhang for very helpful discussions.

The author has been working on this project since January 2025. The first version of this draft was completed on September 2, 2026 (10.5281/zenodo.22242576). The ideas of the first version are from the human author. The AI tools used in preparing the first version were mainly ChatGPT Pro 5.6 and Codex Sol 5.6, and the author used them only to improve the grammar and presentation of the paper. 

The 2nd version of this paper obtains a $\log^4$ factor with the help of ChatGPT Pro 6 and Codex 6. The major ideas from AI tools. The 2nd version was completed on September 22, 2026. The second version of this paper can be found here (https://arxiv.org/pdf/2609.30853v1).  

This is the third version of this paper. It obtains a $\sqrt{\log}$ factor. The major ideas for improving the factor from $\log^4$ to $\log^2$ came from AI tools. The $\log^2$ result was obtained by November 15, 2026. The major ideas for improving the factor from $\log^2$ to $\sqrt{\log}$ came from the human author. The $\sqrt{\log}$ result was obtained on November 29, 2026. Some of the ideas came from the author's SDP papers \cite{sz26_sdp_1,sz26_sdp_2} and KLS papers \cite{sz26_kls,sz26_mls}. The AI tools used to obtain the result in the third version were Codex 6 and 6.2. The author wrote most of the theorem and lemma statements on his own and used AI tools to help finish the proofs in the paper. The data structure in the algorithm block was mostly written by the human author. The author then used AI tools to verify its correctness.

All of the proofs have been completely rewritten by the author. All of the proofs have been carefully verified by the human author and different AI models. The author takes full responsibility for the correctness of the proofs in this paper.

\end{document}